\documentclass[oneside,openany]{report}

\newif\ifoutline
\newif\ifpartialcopy
\newif\ifpartone
\newif\ifparttwo
\newif\ifpartthree
\newif\ifpartfour
\newif\ifpartfive
\outlinefalse
\partialcopyfalse
\partonefalse
\parttwofalse
\partthreefalse
\partfourfalse
\partfivefalse
\ifpartone\parttwotrue\fi
\ifparttwo\partthreetrue\fi
\ifpartthree\partfourtrue\fi
\ifpartfour\partfivetrue\fi
\ifpartfive\partialcopytrue\fi
\ifoutline\partialcopyfalse\fi
\ifpartialcopy\else
  \partonefalse\parttwofalse\partthreefalse\partfourfalse\partfivefalse
\fi
\usepackage[letterpaper, margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmr.tex}{}{}
\fi
\usepackage{amsmath,amssymb,mathrsfs}
\usepackage{booktabs,tabularx,array}
\usepackage[shortlabels]{enumitem}
\usepackage[amsmath,thmmarks,framed]{ntheorem}
\usepackage{authblk}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,backgrounds,shapes.geometric}
\usepackage{fancyhdr}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[numbers,square,comma,sort&compress]{natbib}
\usepackage[hyphens]{url}
\definecolor{Ink}{HTML}{192F42}
\definecolor{Accent}{HTML}{285F64}
\definecolor{darkgreen}{rgb}{0.0,0.5,0.0}

\newcommand{\PaperKeywords}{graph isomorphism, bounded maximum degree, fixed-parameter tractability, quasipolynomial time, automorphism groups, coset intersection, vector transport}

\makeatletter
\renewcommand{\maketitle}{%
  \begin{titlepage}
    \renewcommand{\thefootnote}{\fnsymbol{footnote}}%
    \centering
    \null\ifoutline\vspace*{.16\textheight}\else\vspace*{.075\textheight}\fi
    \ifoutline
      {\color{Accent}\large\scshape Manuscript outline\par}
    \else
      \ifpartfive
        {\color{Accent}\large\scshape
         \ifpartone Part I\quad The graph problem\else
           \ifparttwo Parts I and II\else
             \ifpartthree Parts I--III\else\ifpartfour Parts I--IV\else Parts I--V\fi\fi\fi\fi\par}
      \fi
    \fi
    \vspace{20pt}
    {\color{Ink}\fontsize{25}{31}\selectfont\bfseries\@title\par}
    \vspace{21pt}
    {\color{Accent}\rule{4em}{.6pt}\par}
    \vspace{19pt}
    {\renewcommand{\Authfont}{\Large}\@author\par}
    \vspace{20pt}
    {\large\@date\par}
    \vfill
    \ifoutline\else
      \begin{minipage}{.85\textwidth}
        \centering{\large\bfseries\color{Ink}\abstractname\par}
        \medskip
        \begin{minipage}{\linewidth}
          For two simple undirected $n$-vertex graphs of maximum degree at most $d$, \ifpartfive we seek\else we give\fi\ a deterministic algorithm that decides isomorphism, returns a generating set for each automorphism group and finds an isomorphism if one exists. For $n\Ge2$ and $d\Ge1$, \ifpartfive the target bit bound is\else the bit cost is\fi
\begin{equation*}
                d^{O(\log d)}\,n^{O(1)}.
\end{equation*}
\ifpartfive
We reduce the computation to at most $4n^2$ string stabilizations in permutation groups whose simple composition factors embed in the symmetric group on $\max(5,d)$ letters.
\fi
\ifpartone Part~I proves the reduction and specifies the time bound still required for the group computation.\fi
\ifpartfour\ifpartone\else
\ifparttwo
We show how to compare local choices while retaining all the ways to extend a partial match. For $H\Le S_t$ acting projectively over a finite field of characteristic $p$, we compute the coset carrying one subspace to another up to a unit in a commuting algebra, or decide it is empty. Each of at most $t!$ tests has cost polynomial in $p$ and the length of the explicit data. The global group algorithm and the improvements to the degree bound are reserved for later parts.
\else
\ifpartthree
For the resulting coset intersections we keep the two candidate permutations together. A failed comparison on a quotient restricts the pair. On a nonabelian layer we extend a map from one root in each connected component, and on an elementary abelian layer we compare projected translations. The global count and the three successive bounds are developed in Parts~IV--VI.
\else
We prove fixed-parameter tractability with a bound of $2^{O(d\log(d+2))}(n+2)^{O(1)}$. On $s$ points we split the orbits into blocks of size at most $\sqrt{s}$ and group the resulting labels by parent. A separate count of the resulting requests permits a factorial search inside one subspace comparison. Parts~V and VI will reduce this local cost.

\fi
\fi
\fi\fi
\ifpartfour\else
\ifpartfive
Local enumeration gives fixed-parameter tractability, and comparison of subspaces up to a common unit reduces the degree factor to $2^{O(d)}$. Part~VI supplies the last improvement.
\else
A square-root cut in the block trees controls the degrees of the recursive coset intersections. Comparisons of short lists of vectors and linear forms control the cost of the local actions.
\fi
\fi

          \medskip
          {\raggedright\noindent\textbf{\color{Accent}Keywords}\quad\PaperKeywords.\par}
        \end{minipage}
      \end{minipage}
      \vfill
    \fi
    \@thanks
  \end{titlepage}
  \setcounter{footnote}{0}%
}
\makeatother

\usepackage[colorlinks=true,linkcolor=red,linktoc=all,bookmarksnumbered=true,bookmarksdepth=1,citecolor=darkgreen,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={Graph Isomorphism at Bounded Maximum Degree is FPT},
  pdfauthor={Xuda Ye, Deming Chu and Guang Lin},
  pdfkeywords={\PaperKeywords}
}

\usepackage{bookmark}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newtheorem{maintheorem}{Theorem}
\newtheorem{lemma}{Lemma}[chapter]
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theorembodyfont{\normalfont}
\newtheorem{definition}[lemma]{Definition}

\newenvironment{proof}[1][Proof]{\par\medskip\noindent\textit{#1.}\ }{\unskip\nobreak\hfill\enskip\mbox{$\square$}\par\medskip}

\newcommand{\Le}{\leqslant}
\newcommand{\Ge}{\geqslant}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\eps}{\varepsilon}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\PSU}{\operatorname{PSU}}
\newcommand{\CI}{\operatorname{CI}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\soc}{\operatorname{soc}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\cD}{\mathcal{D}}

\newcommand{\cH}{\mathcal{H}}

\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}

\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sgn}{\operatorname{sgn}}

\renewcommand{\Authfont}{\large}

\makeatletter

\newlength{\OutlineIndent}
\newcommand{\NextContentsPage}{%
  \ifoutline\else
    \newpage
    \noindent{\color{Ink}\Huge\bfseries\contentsname\par}
    \vspace{7pt}\hrule\vspace{4pt}
  \fi}
\renewcommand{\l@part}[2]{%
  \par\ifoutline\addvspace{5pt}\else\addvspace{10pt}\fi\noindent
  {\color{Ink}\large\bfseries\@tempdima=\OutlineIndent #1\hfill #2\par}\nobreak\ifoutline\vskip 1pt\else\vskip 2pt\fi}
\renewcommand{\l@chapter}[2]{%
  \begingroup
    \parindent=0pt\leftskip=2em\@tempdima=\dimexpr\OutlineIndent-2em\relax
    \normalsize\baselineskip=13.5pt\relax #1\ifoutline\else\hfill #2\fi\par
  \endgroup}
\renewcommand{\tableofcontents}{%
  \noindent{\color{Ink}\Huge\bfseries\contentsname\par}
  \vspace{7pt}\hrule\vspace{4pt}
  \@starttoc{toc}}
\makeatother
\ifoutline\else% Chapter openings and running heads for the paper.
\RequirePackage{needspace}
\RequirePackage{placeins}
\RequirePackage{multicol}
\RequirePackage{longtable}
\RequirePackage{tcolorbox}
\tcbuselibrary{skins,breakable}
\tcolorboxenvironment{definition}{
  enhanced,breakable,lines before break=16,
  frame hidden,boxrule=0pt,sharp corners,colback=Accent!7,
  borderline west={1.2pt}{0pt}{Accent!68},
  boxsep=0pt,left=10pt,right=10pt,top=7pt,bottom=7pt,
  before skip=9pt,after skip=9pt,parbox=false
}
\hypersetup{linkcolor=Accent,urlcolor=Accent,citecolor=Accent}
\hypersetup{pdfsubject={Graph isomorphism in fixed-parameter time with quasipolynomial dependence on maximum degree}}
\ifpartone
  \hypersetup{pdfsubject={Part I. The graph problem}}
\else
  \ifpartialcopy
    \ifparttwo
      \hypersetup{pdfsubject={Parts I and II. The graph problem. Groups, algebras and tables}}
    \else
      \ifpartthree
        \hypersetup{pdfsubject={Parts I through III. The graph problem. Groups, algebras and tables. The structure of an intersection}}
      \else\ifpartfour
        \hypersetup{pdfsubject={Parts I through IV. A uniform polynomial exponent for bounded-degree graph isomorphism}}
      \else\ifpartfive
        \hypersetup{pdfsubject={Parts I through V. The single-exponential bound}}
      \fi\fi\fi
    \fi
  \fi
\fi
\renewcommand{\sectionmark}[1]{}
\makeatletter
\renewcommand{\chaptermark}[1]{\markboth{\@chapapp~\thechapter\quad #1}{}}
\renewcommand{\part}[1]{%
  \clearpage\refstepcounter{part}%
  \addcontentsline{toc}{part}{\protect\numberline{Part \thepart}#1}%
  \pagestyle{fancy}}
\renewcommand{\l@chapter}[2]{%
  \par\addvspace{14pt}\noindent
  {\large\bfseries\color{Ink}\@tempdima=2.6em #1\hfill #2\par}%
  \nobreak\vskip 5pt}
\renewcommand{\l@section}[2]{%
  \@dottedtocline{1}{3.1em}{3.1em}{#1}{#2}\nobreak\vskip 5pt}
\renewcommand{\@makechapterhead}[1]{%
  \begingroup
  \parindent\z@\raggedright
  {\large\scshape\color{Accent}\@chapapp\space\thechapter}\hfill
  \hyperlink{contents.-1}{\small\scshape Contents}\par
  \vspace{10pt}%
  {\color{Ink}\LARGE\bfseries #1\strut\par}%
  \vspace{8pt}\hrule\vspace{18pt}%
  \endgroup}
\renewcommand{\@makeschapterhead}[1]{%
  \noindent{\color{Ink}\Huge\bfseries #1}\hfill
  \hyperlink{contents.-1}{\small\scshape Contents}\par
  \vspace{7pt}\hrule\vspace{13pt}}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-3.1ex \@plus -1ex \@minus -.2ex}{1.45ex \@plus .2ex}%
  {\normalfont\Large\bfseries\color{Ink}}}
\renewcommand{\@makecaption}[2]{%
  \vskip\abovecaptionskip
  \begingroup
    \small
    \setbox\@tempboxa\hbox{\textbf{\color{Ink}#1.}\enspace #2}%
    \ifdim\wd\@tempboxa>\hsize
      \noindent\textbf{\color{Ink}#1.}\enspace #2\par
    \else
      \global\@minipagefalse
      \hbox to\hsize{\hfil\box\@tempboxa\hfil}%
    \fi
  \endgroup
  \vskip\belowcaptionskip}
\makeatother
\tikzset{
  gi edge/.style={draw=Ink,line width=.72pt,line cap=round},
  gi point/.style={circle,minimum size=5.5pt,inner sep=0pt,draw=Ink,fill=white,line width=.75pt},
  gi root/.style={diamond,inner sep=0pt,minimum size=9pt,draw=Ink,fill=Accent},
  gi arrow/.style={-{Stealth[length=4pt,width=4pt]},draw=Accent,line width=.7pt},
  gi label/.style={font=\small,text=Ink}
}\fi
\ifoutline% Compact table of contents. The regular manuscript uses the report class
\hypersetup{linkcolor=Ink,urlcolor=Accent,pdfsubject={Manuscript outline}}

\newcommand{\OutlineHeading}[2]{%
  \noindent{\color{Accent}\large\scshape #1}\hfill
  \hyperlink{contents.-1}{\small\scshape Contents}\par
  \vspace{8pt}
  \noindent{\color{Ink}\huge\bfseries #2\strut\par}
  \vspace{9pt}\hrule\vspace{3pt}}
\renewcommand{\part}[1]{%
  \clearpage
  \refstepcounter{part}%
  \addcontentsline{toc}{part}{\protect\numberline{Part \thepart}#1}%
  \OutlineHeading{Part \thepart}{#1}}

\renewcommand{\chapter}[1]{%
  \par\addvspace{17pt}
  \refstepcounter{chapter}%
  \addcontentsline{toc}{chapter}{\protect\numberline{\thechapter}#1}%
  \noindent{\Large\bfseries\color{Ink}%
    \makebox[.45in][l]{\thechapter}#1\par}
  \nobreak\vskip 6pt}
\renewcommand{\section}[1]{%
  \refstepcounter{section}%
  \addcontentsline{toc}{section}{\protect\numberline{\thesection}#1}%
  \noindent\hspace*{.45in}%
  {\large\makebox[3.2em][l]{\color{Accent}\thesection}#1\strut\par}%
  \vskip 2pt}
\newcommand{\OutlineEndMatter}[1]{%
  \par\addvspace{11pt}
  \phantomsection
  \addcontentsline{toc}{chapter}{#1}%
  \noindent{\large\bfseries\color{Ink}#1\par}}\fi

\title{Graph Isomorphism at\\Bounded Maximum Degree is FPT}
\author[1]{Xuda Ye\thanks{\href{mailto:ye481@purdue.edu}{\texttt{ye481@purdue.edu}}}}
\author[2]{Deming Chu\thanks{\href{mailto:chu292@purdue.edu}{\texttt{chu292@purdue.edu}}}}
\author[1]{Guang Lin\thanks{\href{mailto:guanglin@purdue.edu}{\texttt{guanglin@purdue.edu}}}}
\affil[1]{Department of Mathematics, Purdue University, West Lafayette, IN 47907, USA}
\affil[2]{Department of Computer Science, Purdue University, West Lafayette, IN 47907, USA}
\date{\today}

\begin{document}
\hypersetup{pageanchor=false}
\maketitle
\pagenumbering{roman}
\hypersetup{pageanchor=true}
\ifoutline\else
  \pagestyle{fancy}
  \begingroup
    \linespread{1.065}\selectfont
    \chapter*{Preface}
\addcontentsline{toc}{part}{Preface}
\markboth{Preface}{}

Suppose someone hands us a bijection between two drawings of a graph and we have checked every edge. How many choices did the person who found it have? Even a drawing with very few edges can admit so many answers that we could spend far longer writing them down than we spent checking the first one.

Before we can count the ways to join a set of points, we have to decide when two drawings show the same arrangement. In 1874 Arthur Cayley \citep{Cayley1874} faced this question in the study of chemical isomers. He drew points for atoms and links for bonds, with a limit on the number of links at a point. A carbon atom could have four. For the hydrocarbons he considered, one could erase all the hydrogen atoms and recover them afterwards by filling the vacant places at each carbon. What remained to be counted, in the case of an open chain with possible branches and only single bonds, were trees of degree at most four.

Here are three drawings on six points. How many trees do they represent?
\begin{center}
  \begin{tikzpicture}[x=7.4mm,y=7.4mm,font=\small,
    joint/.style={gi point,fill=Accent,draw=Accent,minimum size=6pt},
    tip/.style={gi point,minimum size=5pt}]
  \foreach \k/\branch/\tag in {0/1/A,6/2/B}{
    \begin{scope}[shift={(\k,0)}]
      \draw[gi edge] (0,0)--(4,0) (\branch,0)--(\branch,1);
      \foreach \i in {0,1,...,4}{
        \ifnum\i=\branch \node[joint] at (\i,0) {};
        \else \node[tip] at (\i,0) {};\fi}
      \node[tip] at (\branch,1) {};
      \node[text=Ink] at (2,-.7) {$\tag$};
    \end{scope}}
  \begin{scope}[shift={(12,0)}]
    \draw[gi edge] (0,1)--(1,1)--(1,0)--(2,0)--(3,1) (2,0)--(3,0);
    \foreach \pt in {(0,1),(1,1),(1,0),(3,1),(3,0)} \node[tip] at \pt {};
    \node[joint] at (2,0) {};
    \node[text=Ink] at (1.5,-.7) {$C$};
  \end{scope}
\end{tikzpicture}
\space
\end{center}
Each has a unique point of degree three, shown as a filled circle. From that point in $A$ the three ends are one, one and three edges away. In $B$ the distances are one, two and two. No redrawing can change these distances. In $C$ we find the distances of $A$ again, and this time we can give an exact correspondence. Follow the long arm from the marked point in each drawing. The two short arms can be paired either way. Thus there are two trees here, and there are two ways to identify the first drawing with the last.

The distinction between these two counts is useful. A graph is a set of vertices together with a record of which pairs are adjacent. An isomorphism is a one-to-one correspondence between the vertices that preserves this record in both directions. The enumeration problem asks how many graphs remain when we identify isomorphic ones. We are given two graphs and ask for a description of \emph{all} their correspondences. Even if the drawings represent different graphs, we ask which rearrangements of each drawing preserve it.

Why keep so much information? In a tree, removing a vertex separates its branches. We can compare the branches recursively, beginning at their tips, and exchange branches of the same shape at will. In a graph two branches can meet again. A decision at one end of a long path may then oblige us to make a particular choice at the other. It is easy to imagine having to try all the combinations of the earlier choices. Even a connected graph of degree three can have a great many symmetries.

To see how many, start with a square and draw one diagonal. The two ends of the diagonal can be interchanged while the other two corners stay fixed. Take $k\Ge3$ copies in a ring, joining a free corner of each square to a free corner of the next, using each free corner once. Every vertex now has three neighbors. The $k$ interchanges are independent, giving at least $2^k$ symmetries of a graph on $4k$ vertices.

An idea from permutation groups changes what it means to keep a choice open. Suppose we have found one correspondence. Any symmetry of the first graph, followed by this correspondence, gives another. Conversely, following any other correspondence by the inverse of the first gives a symmetry of the first graph. A few permutations whose products generate the symmetries can therefore stand for a long list of answers. The algorithmic question is whether we can update these generators efficiently each time we learn something new.

In 1979 Babai \citep{Babai79} gave a randomized algorithm for graphs whose vertices have colors, with a bounded number of vertices of each color. A match must preserve colors. Here the sets of vertices that might be interchanged are visible from the outset. Furst, Hopcroft and Luks \citep{FHL80} developed deterministic polynomial-time procedures for permutation groups that gave a deterministic test in this setting. Luks \citep[pp.~42--43]{Luks82} describes the influence of this work on the problem of bounded valence, the older name for bounded degree.

The change from colors to degrees is substantial. In a connected graph in which every vertex has degree three, the degree alone permits the first vertex to go anywhere. Once its image is fixed, however, the set of possible images for its neighbors is small. Luks showed how to make use of this succession of small sets. His bounded-valence theorem, published in 1982, gave a polynomial-time test for every fixed bound on the degree \citep{Luks82}. The proof brought a question about the symmetries of a growing neighborhood into contact with the structure of finite groups.

\Needspace{13\baselineskip}
There is a second question hidden in the word \emph{fixed}. Suppose we have proved a bound of $n^{g(d)}$ on graphs of order $n$ and maximum degree at most $d$. We can let the graphs grow while keeping $d$ fixed. But if we ask for one exponent $b$ to serve for every degree, then even a very slow unbounded growth of $g$ matters. Choose a degree with $g(d)>b$. No finite allowance depending on that degree alone can bound $n^{g(d)-b}$ as $n$ grows. Could a different analysis or a different algorithm give a bound of the form
\begin{equation*}
                                  f(d)\,n^b,
\end{equation*}
with $f$ computable and $b$ absolute? This is the question of fixed-parameter tractability. As Neuen \citep[p.~1]{Neuen26} recalls, Downey and Fellows \citep{DF99} asked it for graph isomorphism parameterized by maximum degree in 1999.

Two lines of work bear on this question. In the 1980s, bounds on permutation groups obtained with the classification of finite simple groups reduced the exponent in the bounded-degree algorithm \citep{BKL83,BL83}. In 2016 Babai \citep{Babai16} presented a quasipolynomial-time algorithm for arbitrary graphs. Grohe, Neuen and Schweitzer \citep{GNS23} brought ideas from that algorithm back to graphs of small degree. Their exponent grows only as a fixed power of the logarithm of the degree. Chapter~\ref{ch:introduction} compares these bounds with recent results on both the bounded-degree and the unrestricted problems.

The difficulty can arise even when all the operations on a single neighborhood are inexpensive. Suppose, for instance, that at each level of a calculation we halve the number of vertices and try $d\Ge2$ possibilities, following each to the next level until one vertex remains. For $n$ a power of two the number of final trials is
\begin{equation*}
                                d^{\log_2 n}=n^{\log_2 d}.
\end{equation*}
No individual trial need be expensive for the degree to enter the exponent this way. Conversely, quite a costly local search may be affordable if its answer lets the rest of the calculation proceed just once.

Return to the subgroup generated by the $k$ independent exchanges in the ring of squares. Require that we make the exchange at the first square exactly when we make it at the second. Either choice is still possible at either square, yet half the possibilities have disappeared. We can describe the remaining group by replacing the first two exchanges in our list by their product. Each time we find such a restriction we can ask our next question of a smaller group. Part~III develops this idea for the comparisons inside the permutation algorithm.

This observation suggests separating two questions. How often do we have to solve a local problem? How much does it cost to solve one? By the end of Part~IV we can afford to try every permutation in a local comparison. The exponent of $n$ is already independent of $d$. Part~V shows how to examine many permutations at once. Part~VI starts with an apparent loss. Describing the action of a matrix on a basis can take as many bits as describing the whole matrix. We shall specify the images of a few vectors and linear forms and ask what can still move. Repeating this question on smaller groups leads to a bound quadratic in the number of bits of the degree, in the exponent of two. All three arguments meet at a precise requirement on the output of a local comparison. Whatever method we use to find one match, we must be able to tell the next comparison exactly how much freedom remains.

Return to the three drawings. If a later condition singles out a tip of a short arm in $A$ and one in $C$, a correspondence chosen earlier might fail. Knowing that we can exchange the two short arms answers the new question without a fresh comparison of the trees. In a graph the available exchanges may be linked to one another, and the proof must keep track of the links as well.

What becomes of these exchanges when two branches meet again? We begin with a graph on six vertices.
\space
    \clearpage
  \endgroup
  \pagestyle{plain}
\fi
\ifoutline\else\setcounter{tocdepth}{1}\fi
\begingroup
  \hypersetup{linkcolor=black}
  \pdfbookmark[-1]{Contents}{contents}
  \tableofcontents
\endgroup
\clearpage
\pagenumbering{arabic}
\ifoutline\else\linespread{1.065}\selectfont\fi

\part{The graph problem}\label{part:problem}
\chapter{Graph isomorphism and the degree parameter}\label{ch:introduction}
\ifoutline\else
How much does it help to know that each vertex has at most $d$ neighbors? Once we have matched two vertices, there are at most $d!$ ways to pair their neighbors. Branching on those pairings at every vertex could give a search tree of exponential size even for $d=3$. Our aim is to confine the cost of these choices to a single factor depending on $d$, leaving a fixed polynomial in the number of vertices. We begin with a choice among six possible pairings.
\fi

\section{Rooted neighborhoods}\label{sec:rooted-neighborhoods}
\ifoutline\else
% PP Pseudo-Proofs/12_graph/1_main.md#12_graph/1_main::def::frontier
Cover the bottom row of Figure~\ref{fig:common-neighbor} with a slip of paper. How many ways can we permute the three neighbors of $r$ while keeping $r$ fixed? All six permutations work so far. Even the degrees in the whole graph cannot distinguish $a,b,c$. Each has one edge to $r$ and one edge still out of sight.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm,font=\small,
    vertex/.style={circle,draw=Ink,fill=white,text=Ink,line width=.65pt,
                    inner sep=0pt,minimum size=18pt},
    level/.style={text=Ink,anchor=west,font=\footnotesize}]
  \coordinate (r) at (0,0);
  \coordinate (a) at (-2,-1.3);
  \coordinate (b) at (0,-1.3);
  \coordinate (c) at (2,-1.3);
  \coordinate (x) at (-1,-2.94);
  \coordinate (y) at (2,-2.94);
  \foreach \i in {a,b,c} \draw[gi edge] (r)--(\i);
  \foreach \i in {-2,0,2} \draw[gi edge] (\i,-1.3)--(\i,-2.01);
  \draw[gi edge] (2,-2.01)--(y);
  \draw[Accent,line width=1.4pt] (-2,-2.01)--(x)--(0,-2.01);
  \draw[Ink!46,densely dashed] (-3.0,-2.01)--(5.6,-2.01);
  \node[vertex,fill=Ink,text=white] at (r) {$r$};
  \foreach \i in {a,b,c,x,y} \node[vertex] at (\i) {$\i$};
  \node[level] at (3.1,0) {Root};
  \node[level] at (3.1,-1.3) {Six choices};
  \node[level] at (3.1,-2.94) {Two choices};
\end{tikzpicture}
\space
  \caption{The dashed line separates the two layers around $r$. The edges below $a$ and $b$ meet at $x$.}
  \label{fig:common-neighbor}
\end{figure}

Uncover the last row. The vertices $a$ and $b$ have a second common neighbor, and neither has a second common neighbor with $c$. The pair $\{a,b\}$ must stay together. This fixes $c$ and leaves us free to exchange $a$ and $b$. Both choices extend, each in just one way, since $x$ and $y$ are now determined. To record the whole answer it suffices to give the exchange $(a\,b)$. Doing it twice gives the identity.

Put a second drawing of this graph beside the first and suppose we have found one way of matching the drawings. We get the other by making the exchange before following our match. These are all the possibilities, since following any match out and the first one back gives a symmetry of the first drawing. Here the root itself can be recognized by its degree. For other graphs we shall try possible images of a chosen root.

At radius $i$ we see the subgraph induced by the vertices at distance at most $i$ from the root, with the root distinguished and the vertices labeled by their degrees in the whole graph. A match of the drawings taking root to root restricts to a match of these neighborhoods at every radius. Here four of the six matches at radius one fail to extend. Keeping only the first match we found might have cost us both solutions.

How much space does it take to keep all the choices? Consider a perfect rooted binary tree with $m$ internal vertices. We can keep the branches in place or exchange them at the root, then choose the two branch maps independently. If $A_j$ counts the root-preserving automorphisms of a tree of height $j$, we obtain
\begin{equation*}
  A_0=1,\qquad A_j=2A_{j-1}^2=2^{\,2^j-1}\quad (j\Ge1).
\end{equation*}
There are $2^j-1$ internal vertices, so this gives $2^m$ maps in a graph of maximum degree at most three. We can describe all of them by specifying just one exchange at each internal vertex. To make the exchanges definite, label the two edges downwards at each vertex by zero and one. Exchange the two subtrees by matching the remaining sequences of edge labels. Composing with the exchange at the root if necessary reduces any given automorphism to a pair of automorphisms of the smaller trees. Induction proves that these $m$ exchanges generate the full group. Their order in a product can matter, since an exchange can carry a vertex to a different branch.

This distinction between the number of matches and the length of a description of them underlies Luks's method \citep[Sections~2.1 and~3.1]{Luks82}. The algorithm retains all permissible maps at a given radius by computing generators. At any one vertex the degree limits the number of new edges that can be permuted. In a tree these edges lead to disjoint branches. In a graph, edges from two old vertices may lead to the same new vertex. The cost of keeping track of these coincidences, as the radius grows, is the subject of this paper.
\fi

\section{The main theorem}\label{sec:main-statement}
\ifoutline\else
% PP Pseudo-Proofs/1_model/1_target.md#1_model/1_target::def::uniform
All graphs are finite, simple and undirected. We are given two graphs $G,H$ on $n$ vertices each. An isomorphism is a bijection $\sigma$ from the vertices of $G$ onto those of $H$ such that
\begin{equation}\label{eq:adjacency}
  \{u,v\}\in E(G)\quad\Longleftrightarrow\quad
  \{\sigma(u),\sigma(v)\}\in E(H),
\end{equation}
for every pair of vertices. Each input gives the neighbors of each vertex in arbitrary order. An automorphism of $G$ is an isomorphism of $G$ to itself. We write $\Aut(G)$ for the group of these permutations. We want a generating set for each of the two groups, even if the graphs have no isomorphism between them. The graphs may be disconnected, and vertices in the same graph may have different degrees.

For a given algorithm let $T(n,d)$ denote the maximum cost over all presentations of pairs of this kind with both maximum degrees at most $d$. We count bit operations, including address bits and the lengths of the input and output. Chapter~\ref{ch:computation} specifies the words and the charges. All logarithms have base two.

% PP Pseudo-Proofs/12_graph/1_main.md#12_graph/1_main::thm::main
\begin{maintheorem}\label{thm:main}
\ifpartfive\textup{(Statement for the full paper)}\enspace\ignorespaces\fi
There is a single deterministic algorithm and there are absolute integers $C>0$ and $a,b\Ge0$ with the following property. For all integers $n,d\Ge0$ the algorithm decides isomorphism of two graphs on $n$ vertices of maximum degree at most $d$ and gives generators of $\Aut(G)$ and $\Aut(H)$ on every input. If the graphs are isomorphic it also gives one isomorphism. The number of bit operations satisfies
\begin{equation}\label{eq:main-bound}
              T(n,d)\Le C\,2^{a\lceil\log(d+2)\rceil^2}(n+2)^b.
\end{equation}
The input consists solely of the two graph presentations. Equivalently, for $n\Ge2$ and $d\Ge1$ there are absolute positive integers $a',b'$ such that
\begin{equation*}
                     T(n,d)\Le d^{a'\lceil\log d\rceil}n^{b'}=d^{O(\log d)}n^{O(1)}.
\end{equation*}
\end{maintheorem}

The row lengths give the maximum degree. The same run must satisfy \eqref{eq:main-bound} for every admissible $d$. In the second form of the bound the degree factor is one at $d=1$, where a fixed polynomial in $n$ absorbs all constants. The first form also covers edgeless graphs and the empty bijection at order zero.

To see what the two lists record, compose maps from left to right. If $\sigma$ is one match, then another match $\tau$ gives automorphisms $\tau\sigma^{-1}$ of $G$ and $\sigma^{-1}\tau$ of $H$. Conversely, composing with any automorphism gives a match. Thus the set of isomorphisms satisfies
\begin{equation}\label{eq:all-graph-maps}
   \operatorname{Iso}(G,H)=\Aut(G)\sigma=\sigma\Aut(H),\qquad
   \Aut(H)=\sigma^{-1}\Aut(G)\sigma.
\end{equation}
When the set on the left is empty, neither of the two groups can be recovered from the other by this formula. We shall compute them in the course of sorting the connected components of the two graphs.

The three rows of Table~\ref{tab:stages} correspond to different ways of making a local comparison. In the first we can afford to examine all the permutations of a small set. This alone gives an exponent of $n$ independent of the degree. The next two calculations reduce the price of the comparison while leaving its answer unchanged.

\begin{table}[htbp]
  \centering
  \small
  \renewcommand{\arraystretch}{1.28}
  \begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
    \toprule
    Local calculation & Bit operations on the graphs & Proof \\
    \midrule
    Enumerate a batch & $2^{O(d\log(d+2))}(n+2)^{O(1)}$ &
      \ifpartthree Part IV\else\hyperref[proof:first-fpt]{Theorem~\ref*{thm:first-fpt}}\fi\\
    Compare spans up to a unit & $2^{O(d)}(n+2)^{O(1)}$ &
      \ifpartfour Part V\else\hyperref[proof:linear]{Theorem~\ref*{thm:linear}}\fi\\
    Refine coordinates and change groups & $2^{O(\log^2(d+2))}(n+2)^{O(1)}$ &
      \ifpartfive Part VI\else\hyperref[proof:main]{Theorem~\ref*{thm:main}}\fi\\
    \bottomrule
  \end{tabular*}
  \caption{Three algorithms with the output of Theorem~\ref{thm:main}. The last column locates each proof.}
  \label{tab:stages}
\end{table}

\ifpartfive
This reading copy ends before the last proof. Each entry in the last column gives the theorem proved here or the part in which the argument will be completed.
\fi

\Needspace{6\baselineskip}
Consider the bijection in a positive answer. The drawing on the left in Figure~\ref{fig:petersen} has an outer pentagon, an inner star and five spokes. Write the vertices in the order $u_0,\ldots,u_4,v_0,\ldots,v_4$, with subscripts read modulo five. On the right, nine vertices form the outer cycle. One bijection is
\begin{equation}\label{eq:petersen}
  \bigl(\sigma(u_0),\ldots,\sigma(u_4),\sigma(v_0),\ldots,\sigma(v_4)\bigr)
  =(4,3,2,6,5,10,8,1,7,9).
\end{equation}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[font=\footnotesize,
    letter/.style={circle,draw=Ink,fill=white,inner sep=0pt,minimum size=16pt,
                    text=Ink,line width=.6pt},
    chosen/.style={draw=Accent,line width=1.45pt},
    pivot/.style={letter,fill=Ink,text=white}]
  \begin{scope}
    \foreach \i in {0,...,4} {
      \coordinate (a\i) at ({90-72*\i}:2.16);
      \coordinate (b\i) at ({90-72*\i}:1.05);
    }
    \draw[gi edge] (a0)--(a1)--(a2)--(a3)--(a4)--cycle;
    \draw[gi edge] (b0)--(b2)--(b4)--(b1)--(b3)--cycle;
    \foreach \i in {0,...,4} \draw[gi edge] (a\i)--(b\i);
    \draw[chosen] (a0)--(b0)--(b2) (b0)--(b3);
    \foreach \i in {0,...,4} {
      \node[letter] at (a\i) {$u_{\i}$};
      \ifnum\i=0 \node[pivot] at (b\i) {$v_0$};
      \else \node[letter] at (b\i) {$v_{\i}$};\fi
    }
  \end{scope}
  \draw[gi arrow,line width=.85pt] (3.05,.05)--node[above] {$\sigma$} (4.48,.05);
  \begin{scope}[xshift=7.55cm]
    \foreach \i in {1,...,9} \coordinate (p\i) at ({130-40*\i}:2.16);
    \draw[gi edge] (p1)--(p2)--(p3)--(p4)--(p5)--(p6)--(p7)--(p8)--(p9)--cycle;
    \draw[gi edge] (p2)--(p6) (p3)--(p8) (p5)--(p9);
    \foreach \i in {1,4,7} \draw[chosen] (0,0)--(p\i);
    \foreach \i in {1,...,9} \node[letter] at (p\i) {$\i$};
    \node[pivot] at (0,0) {$10$};
  \end{scope}
\end{tikzpicture}
\space
  \caption{Two drawings of the Petersen graph. The filled vertices are $v_0$ and $10$. The heavier edges are the three edges incident with each of them.}
  \label{fig:petersen}
\end{figure}

For instance, the three neighbors $u_0,v_2,v_3$ of $v_0$ go to $4,1,7$, precisely the neighbors of $10$. To check all the edges of \eqref{eq:petersen}, follow the outer pentagon and then the star, taking steps of two on the inner subscripts. Their images are the cycles
\begin{equation*}
  (4,3,2,6,5),\qquad (10,1,9,8,7).
\end{equation*}
The spokes give the pairs $\{4,10\},\{3,8\},\{2,1\},\{6,7\},\{5,9\}$. These account for all fifteen edges in the second drawing, nine around the outside, three to the center and three chords. The ten images are distinct, so distinct pairs map to distinct pairs. This verifies both directions of \eqref{eq:adjacency}. The order in which the three neighbors of any vertex happened to be written in an input row played no role. We will return to these drawings to find all the choices for the ten images in \eqref{eq:petersen}.
\fi

\section{What the bound changes}\label{sec:what-the-bound-changes}
\ifoutline\else
% PP Pseudo-Proofs/12_graph/1_main.md#12_graph/1_main::cor::window
Suppose first that we test only graphs of degree at most three. A bound of the form $n^{g(d)}$ gives a polynomial in $n$, and so does \eqref{eq:main-bound}. If we pass to degree four, the former estimate may ask us to pay an extra power of $n$ on every input. In all three rows of Table~\ref{tab:stages}, the change affects only a multiplicative constant independent of $n$. This order of the quantifiers is what matters in fixed-parameter tractability.

What distinguishes the three estimates is how far the degree can grow while the guarantee remains polynomial. The first two give polynomial time, for instance, when $d\log(d+2)=O(\log(n+2))$ and $d=O(\log(n+2))$, respectively. In the last the exponent of two is quadratic in the binary length of the degree.

\Needspace{11\baselineskip}
\begin{corollary}\label{cor:window}
\ifpartfive Assume Theorem~\ref{thm:main}. For each fixed $c>0$, its algorithm\else For each fixed $c>0$ the algorithm of Theorem~\ref{thm:main}\fi\ runs in polynomial time whenever
\begin{equation}\label{eq:polynomial-window}
                 \log(d+2)\Le c\bigl(\log(n+2)\bigr)^{1/2}.
\end{equation}
The algorithm does not need $c$ as input.
\end{corollary}
\begin{proof}
The ceiling in \eqref{eq:main-bound} increases the left side of \eqref{eq:polynomial-window} by less than one. Its square is at most $(c+1)^2\log(n+2)$, so the same program has cost at most $C(n+2)^{b+a(c+1)^2}$.
\end{proof}

For instance let $n=2^{k^2}$ and $d=2^k$ with $k\Ge1$. The degree is already larger than any fixed power of $\log n$ for all sufficiently large $k$. Yet $\log(d+2)\Le k+1$ and the corollary applies with $c=2$. The exponent of $n$ stays bounded as $k$ grows. The expression $n^{\log d}$ would now give $n^k$.

At the other end of the range, take $d=n-1$ for $n\Ge2$. The degree restriction excludes no graphs. In \eqref{eq:main-bound} the exponent of two is now $O(\log^2(n+2))$. Substitution alone gives no polynomial guarantee there. We shall return to this gap at the end of the paper.
\fi

\section{Previous approaches}\label{sec:previous-approaches}
\ifoutline\else
% PP Pseudo-Proofs/references.md#references::ref::Luks
Luks \citep{Luks82} reduced the comparison of neighborhoods to the preservation of colors under a group of permutations. The group that occurs at one radius is part of the input to the calculation at the next. There is a second use of this idea inside the group algorithm. If the group leaves a set of positions invariant, first match the colors there. The remaining matches are found by imposing the other colors on the entire set of answers to the first comparison. We shall see in Chapter~\ref{ch:graph-reduction} how a list of generators and a single permutation suffice to carry that set of answers from one comparison to the next.

The difficult case in this approach occurs when every position can be carried to every other position. One can then look for a partition into smaller sets permuted among themselves. A coarsest such partition with at least two parts gives a \emph{primitive} action on its parts, meaning that the only invariant partitions of the parts are the two trivial ones. A bound on the order of this action bounds the number of ways one may have to arrange the parts before recursing inside them. The estimate $n^{O(d)}$ for the bounded-degree method and the distinction between its original graph reduction and a reduction polynomial uniformly in the degree are discussed by \citet[p.~5, Lemma~4.5 and subsequent discussion]{Neuen26}. The use of primitive group bounds from the classification of finite simple groups in this line of work \citep{BKL83,BL83} led to the estimate $n^{O(d/\log d)}$ for $d\Ge2$.

% PP Pseudo-Proofs/references.md#references::ref::Babai
Another possibility is to extract information about the colors without trying all permutations of the parts. Babai's algorithm \citep{Babai16} uses local certificates to study large alternating actions. The theorem we use concerns arbitrary permutation groups. Given two strings on the same set of $m$ positions and a permutation group there by generators, it decides in quasipolynomial time whether some group element takes one string to the other. Here we take the generating list and the colors to have length polynomial in $m+2$. A string assigns a color to each position. Even the unrestricted graph problem has this form. Color each unordered pair of vertices by its adjacency bit and use the action of all vertex permutations on these pairs. This action loses the degree restriction, so we keep the groups from the neighborhood construction.

For the first two rows of Table~\ref{tab:stages} we use \citet[Theorem~1.1.1]{BabaiMS} with the analysis of \citet[Appendix~A.2]{HBD17}. The resulting bound for strings with a compact description is $2^{O(\log^3(m+2))}$. Taking $m=\binom{n}{2}$ gives the first entry in Table~\ref{tab:comparison}. We use this result on a small domain at the end of a recursion. If its size is polynomial in $d+2$, this contributes $2^{O(\log^3(d+2))}$, which fits either of the first two degree factors.

Grohe, Neuen and Schweitzer \citep{GNS23} made the degree restriction useful in this setting by constructing a sequence of invariant partitions on a suitable permutation domain. Their almost $d$-ary sequences let the local analysis use the sizes and actions of the successive refinements. In the resulting bound the exponent of $n$ is polynomial in $\log d$. A preprint of \citet[version~2, Theorem~1.1 and Corollary~1.2]{HJ26} reports an exponent linear in $\log(d+2)$ by retaining decompositions in auxiliary coloring problems. We use their graph theorem for comparison. A different result of the same preprint enters the proof of Theorem~\ref{thm:main}.

% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::cor::square_strings
For an arbitrary permutation group given by generators, \citet[version~2, Proposition~7.2]{HJ26} give a string algorithm with time $2^{O(\log^2(m+2))}$ times a polynomial in the description length. On success it gives a match and generators of the entire color stabilizer. We use this estimate at the small domains in the last row of Table~\ref{tab:stages}. After allowing polynomial work in the explicit data, a domain of size polynomial in $d+2$ costs $2^{O(\log^2(d+2))}$. We must obtain the same bound for our calculations between calls.

\begin{table}[htbp]
  \centering
  \small
  \renewcommand{\arraystretch}{1.23}
  \begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
    \toprule
    Graphs & Running time & Source \\
    \midrule
    Unrestricted & $n^{O((\log n)^2)}$ & \citet{Babai16}, \citet[Appendix~A.2]{HBD17} \\
                  & $n^{O(\log n)}$ & \citet{HJ26}, preprint \\
                  & $n^{o(\log n)}$ & \citet{HJSub26}, preprint \\
    \midrule
    Maximum degree $d$ & $n^{O(d)}$ & \citet{Luks82}, see also \citet{Neuen26} \\
                  & $n^{O(d/\log d)}$ & \citet{BL83}, \citet{BKL83} \\
                  & $n^{O((\log d)^c)}$ & \citet{GNS23} \\
                  & $n^{O(\log d)}$ & \citet{HJ26}, preprint \\
    \midrule
    Maximum degree $d$ & $d^{O(\log d)}\,n^{O(1)}$ & Theorem~\ref{thm:main} \\

    \bottomrule
  \end{tabular*}
  \caption{Deterministic bounds for graph isomorphism on $n\Ge2$ vertices. The degree parameter in the table is at least two and $c$ is an absolute constant.}
  \label{tab:comparison}
\end{table}

Let $\delta$ be the larger of the two maximum degrees. Write $L=\log(\delta+2)$ and $X=\log(n+2)$. Since $1\Le L\Le X$, the two degree-sensitive estimates at the bottom of Table~\ref{tab:comparison} have logarithmic scales related by
\begin{equation}\label{eq:comparison-scales}
   \frac{L^2+X}{LX}=\frac{L}{X}+\frac{1}{L}\Le2.
\end{equation}
The ratio tends to zero whenever $L$ tends to infinity with $L=o(X)$. At bounded degree both scales give a polynomial. At the largest degree both give a quadratic logarithm.

For unrestricted graphs, \citet[Theorem~1.1]{HJSub26} give a deterministic algorithm with running time $n^{O(\log n/(\log\log n)^{1/6})}$ for sufficiently large $n$. On a positive instance they return an isomorphism and a generating set for the automorphism group of the first graph. Otherwise they report nonisomorphism. In Appendix~Z they combine this result with our Theorem~\ref{thm:main}. Taking the smaller bound gives a decision algorithm with running time $2^{O(X+LX/(\log X)^{1/12})}$, since
\begin{equation*}
     \min\bigl\{L^2,X^2/(\log X)^{1/6}\bigr\}
          \Le LX/(\log X)^{1/12}.
\end{equation*}
Theorem~\ref{thm:main} is an input to the result in Appendix~Z. For the proof of our theorem we use the earlier string bound of \citet[Proposition~7.2]{HJ26}.

% PP Pseudo-Proofs/references.md#references::ref::ADS
In the quantum model, \citet[Theorem~1.1]{ADS26} give a bounded-error decision algorithm with the same asymptotic dependence on $d$ and $n$ as in Theorem~\ref{thm:main}. Their treatment of simultaneous choices in a list of comparisons led us to simplify the classical proof in Parts~III and~IV. The point of contact lies in deciding what to ask of a smaller group. We describe it below.

\fi

\section{A guide to the proof}\label{sec:a-guide-to-the-proof}
\ifoutline\else
% PP Pseudo-Proofs/12_graph/1_main.md#12_graph/1_main::thm::flags
It helps to follow one choice of a neighbor from the beginning of the calculation to the end. Suppose an old vertex $a$ is to go to $a'$. For each edge from $a$ to the next layer, write down its incidence at $a$ on a separate slip, and do the same at $a'$. There are equally many slips in the two lists. Indeed, the original degrees agree and we have already matched the neighbors in the old graph. We can therefore try any bijection between the lists. If $b$ is another old vertex, we can provisionally do the same at $b$. Where do the two choices first meet?

Suppose the slips at $a$ and $b$ refer to edges ending at the same new vertex. Their images have to refer to one new vertex too. This condition is a color on an ordered pair of slips. In the same color we can record the original degree of the first new endpoint and whether the two new endpoints are adjacent. The slips are called \emph{flags}. We allow an old permutation and all bijections on its flag lists, and ask for the subgroup preserving the resulting string on pairs. A new vertex may occur on many lists, but it can be recovered from any one of its flags. This gives a way of passing from a group on a graph with a split boundary to the exact group on the next neighborhood.

To recover a connected graph group, we can keep one root fixed in the first copy and try all its possible images in a second copy. The trial in which the two roots agree supplies the stabilizer of the root. The other successful trials tell us how to leave it. The graph calculation will make only polynomially many requests in all. It needs an answer on a particular set. Some permutations of the old vertices might move no flags at all. They disappear if we describe the answer only by its effect on pairs of flags. We must keep them when we restore the old vertices. This small example of a kernel recurs throughout the argument whenever a calculation takes place in a smaller action.

% PP Pseudo-Proofs/11_bounds/4_intersection.md#11_bounds/4_intersection::thm::faithful
To see what can be lost in reducing a group calculation, let $T$ be any nontrivial group. The diagonal in $T\times T$ projects onto $T$ in each coordinate. The whole product gives exactly the same two projections. Yet a choice of the first coordinate on the diagonal determines the second, whereas in the product every second coordinate is available. This difference arises even when all questions about one coordinate at a time have been answered completely.

One way to express a joint restriction is to specify two cosets in the same group and ask for their intersection. An answer must give all the possibilities that remain, since one of the surviving coordinates may still have to agree with a third. Another description puts the possibilities in a table. In row $i$ and column $j$ we store the maps allowed to send $i$ to $j$. We ask for \emph{one} element satisfying every row. In the string case the colors say which entries to erase. In a general table the surviving entries can impose further conditions on the elements themselves. A compatibility law on three corners of a rectangle ensures that a nonempty answer again has a description by generators and a representative.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[font=\small, text=Ink, x=1cm,y=1cm,
   line/.style={gi arrow,shorten >=1pt,shorten <=1pt},
   stage/.style={inner sep=2pt, align=center},
   side/.style={font=\footnotesize,align=center,inner sep=2pt,text=Accent}]
  \node[stage,font=\bfseries] (graph) at (0,4.4) {Both automorphism groups and a bijection when one exists};
  \node[stage] (str) at (0,3.23) {Full stabilizers on the original permutation domains};
  \node[stage] (int) at (0,2.07) {Matching tables and intersecting cosets};
  \node[stage] (sub) at (0,.90) {Carry one vector to another, keeping all solutions};
  \draw[line] (str)--node[side,right=3pt]{Chapter 3} (graph);
  \draw[line] (int)--node[side,right=3pt]{Chapters 4--6 and 12} (str);
  \draw[line] (sub)--node[side,right=3pt]{Chapters 7--12} (int);
  \node[stage] (left) at (-4.65,-.8) {Enumerate the\\permutations\\[3pt]$2^{O(d\log(d+2))}$};
  \node[stage] (mid) at (0,-.8) {Restrict the\\permutation group\\[3pt]$2^{O(d)}$};
  \node[stage] (right) at (4.65,-.8) {Refine the coordinates\\and change groups\\[3pt]$2^{O(\log^2(d+2))}$};
  \draw[line] (left.north)--([xshift=-2.55cm]sub.south);
  \draw[line] (mid.north)--(sub.south);
  \draw[line] (right.north)--([xshift=2.55cm]sub.south);
  \node[side] at (-4.65,-1.85) {Parts II--IV};
  \node[side] at (0,-1.85) {Part V};
  \node[side] at (4.65,-1.85) {Part VI};

\end{tikzpicture}
\space
  \caption{The argument read from the local problem up to the graph problem. The lower entries give three ways of answering the same vector question. They indicate the dependence on the degree after accounting for the sizes of all local data. Polynomial factors in the input size are omitted.}
  \label{fig:argument}
\end{figure}

Suppose for a moment that we are comparing two permutations of $s$ points and have already arranged for them to send each block to the same destination. We need the two maps to agree on the points of every block. Must we find a pair satisfying all these requirements in order to make progress? One failed comparison can give a proper subcoset containing every successful pair. Passing to it discards at least half the candidates. We can then ask the original question on the same blocks, keeping both members of each pair together. This is the use we make of the restriction argument of \citet[Definition~5.2, Lemma~5.3 and Sections~5.2--5.3]{ADS26}.

The rows themselves can move while we compare them. In a product of nonabelian simple groups a choice in one factor can determine the choice in a second. We follow these links from one root in each connected component, checking that two paths with the same endpoint give the same map, even when the candidate permutation moves the paths. In an elementary abelian section the changes allowed in separate rows form a vector space. The changes that one group element can make in all the rows form a subspace. On taking the quotient, the obstruction to a common choice becomes an affine comparison. Chapter~7 reduces these affine comparisons to ordinary vector comparisons and table matches, keeping track of the translation terms. This brings us to the bottom of Figure~\ref{fig:argument}.

% PP Pseudo-Proofs/6_auxiliary/18_algorithm.md#6_auxiliary/18_algorithm::lem::span
The number of letters in the local question can be small even when the dimension of the space is large. There is a permutation group on $t$ letters. In the first two algorithms $t$ is bounded in terms of the working degree and the dimension of the current module. The part of the cost due to the dimension will be polynomial. Each permutation acts also on a vector space, up to multiplication by a nonzero scalar. We are given two subspaces. The space is over a finite field, and we count its characteristic $p$ by value in the size of the explicit data. For each generating permutation we have a matrix inducing its action. A unital matrix algebra is also given, each of whose elements commutes with those matrices. After applying a permutation to the first subspace, we may apply any one unit of this algebra to carry its image to the second. The units need not commute with one another. One and the same correction must work on the entire subspace. Testing the vectors of a basis independently would neglect this requirement, just as the separate flag lists neglected the common endpoint.

Even when the permutation group is trivial this distinction matters. Write $e_1,e_2,e_3$ for the standard basis of $\F_2^3$ and take the algebra of all linear maps sending the line spanned by $e_2$ into itself. Consider the planes with ordered bases
\begin{equation*}
   (e_1,e_1+e_2),\qquad (e_1,e_1+e_3).
\end{equation*}
The identity matches the first vectors. The map fixing $e_2,e_3$ and sending $e_1$ to $e_1+e_2+e_3$ matches the second vectors and is its own inverse. Yet no unit carries the first plane to the second. Every unit fixes $e_2$, the only nonzero vector on the distinguished line. The first plane contains this vector and the second misses it.

One could enumerate the $t!$ permutations, discard those outside the group and solve the remaining fixed-permutation tests by linear algebra and module algorithms. The bound $t!\Le t^t$ for $t\Ge1$ accounts for the logarithm multiplying the degree in the first algorithm. The other approach imposes restrictions on whole sets of permutations before solving for the correction. The two procedures have the same output specification, including a short description of \emph{all} successful permutations and a correction for one of them. This common output is what lets the rest of the algorithm use either procedure.

How large should the blocks be? On $s$ points we stop splitting a block as soon as its size is at most $\sqrt{s}$. There may still be $s$ blocks. To see what we have gained, group the terminal blocks that came from the same split. Their parents are disjoint and each contains more than $\sqrt{s}$ points, so we have at most $\sqrt{s}$ such families. The stabilizer of a parent acts primitively on its children. Here we use the fact that every simple composition factor of the groups under consideration embeds in the symmetric group on $\max(5,d)$ letters. It bounds the logarithm of the order of each primitive group by a polynomial in $d+2$ and $\log(s+2)$. We can then compare the children locally, leaving just one label per family alongside the points needed inside a single block.

There is a qualification to the substitution of one local algorithm for another. If an expensive test produces one recursive call for each ordering that it tries, its cost may recur as a branching factor. If instead we combine the successful orderings before making any further requests, we can charge the enumeration to work done at a single vertex of the recursion tree. To allow for the polynomial factors accompanying $\sqrt{s}$, we admit only children of degree at most $s^{3/4}$ to the recursion. When a proposed child is larger, the bounds on its degree will let us solve it directly. Along a path the logarithms of the degrees at the internal vertices then sum to at most $4\log s$. If a vertex of degree $u$ produces at most $u^k$ children, the product of these bounds along the path is at most $s^{4k}$. A fresh factor depending exponentially on $d$ at every branching could accumulate even along such a short path. Chapter~\ref{ch:computation} develops the counting argument. Part~IV must justify the degree decrease and the separate branching estimate for the calls actually made.

% PP Pseudo-Proofs/6_auxiliary/20_scalar.md#6_auxiliary/20_scalar::thm::scalar
The third algorithm asks a different question about the same vector. Suppose for a moment that the local choices are invertible matrices on $h$ binary coordinates. Describing such a matrix uses $h^2$ bits. Describing the image of one given vector takes only $h$. Can we prescribe the images of a few vectors and linear forms and still keep all possible extensions? To answer this we need both the structure of the simple factors and a bound on how many of them can act together. We also need the subspace algorithm of Part~V for the comparisons that remain after some of the images have been prescribed.

The first twelve chapters give a route to fixed-parameter tractability. A reader interested primarily in the sharper estimates can first read the graph reduction in Chapter~3 and the transfer in Chapter~12, taking the group algorithm between them for granted. Chapters~13--16 develop the subspace algorithm. Chapters~17--22 show how to make a succession of comparisons under smaller matrix groups. Chapter~23 constructs the coordinates to which this method applies. Chapter~24 returns to the two drawings of Figure~\ref{fig:petersen}. For the subspace problem alone one can pass from the preliminaries in Chapters~2--6 directly to Chapter~13.

\fi
\chapter{Computation and fixed-parameter tractability}\label{ch:computation}
\ifoutline\else
To say that the degree enters the running time only through a separate factor, we must specify what counts as work. Our graph algorithm will ask for whole families of permutations, then use the answer to decide which question to ask next. We specify how to charge for these exchanges and how to count the questions in a run. This will let us check that the exponent of the graph size stays independent of the degree.
\fi

\section{Problems and witnesses}\label{sec:problems-and-witnesses}
\ifoutline\else
% PP Pseudo-Proofs/1_model/1_target.md#1_model/1_target::def::instance
In Figure~\ref{fig:petersen} we can check the proposed map by following fifteen edges. Finding the map and checking it are different computational problems. Even the form of the answer matters. If all we knew about the two drawings was that they were isomorphic, we would still have to find ten images before we could perform that check. If we are partway through a comparison of two neighborhoods, a single list of images may itself be too little information.

Write $[n]=\{0,\ldots,n-1\}$, with $[0]=\varnothing$. A presentation of a graph $G$ on $[n]$ consists of a row $r_i$ for each $i\in[n]$. This row lists each neighbor of $i$ exactly once, in any order. Thus $i$ does not occur in its own row and membership of $j$ in $r_i$ is equivalent to membership of $i$ in $r_j$. Use $s_i$ for the rows of a second graph $H$ on the same label set. The rows specify sets, although their order will affect the input word.

For a pair of presentations the graph isomorphism decision problem asks whether there exists a permutation satisfying \eqref{eq:adjacency}. Equivalently, one can regard its positive instances as a language of finite binary words, rejecting words that fail the format checks below. The \emph{search relation} pairs each valid input with the lists of images of all its isomorphisms. A solver for the problem in Theorem~\ref{thm:main} must halt also on inputs for which the relation has no witness. A negative decision asserts exactly that the search relation has no witness on this input. In both cases the solver must also exhibit generators of the two automorphism groups. Checking that every proposed generator preserves adjacency verifies one inclusion. To prove that we have all the generators we need, we will describe the successive stabilizers of the choices we make.

A verifier checks that the list has length $n$ and contains each label in $[n]$ exactly once. It then checks
\begin{equation}\label{eq:row-test}
   \{\sigma(j):j\text{ occurs in }r_i\}
       =\{k:k\text{ occurs in }s_{\sigma(i)}\}
       \qquad (i\in[n]).
\end{equation}
If $\sigma$ is an isomorphism, adjacency in each direction gives one inclusion. Conversely, if $\sigma(j)$ occurs in the target row, the set equality supplies a neighbor $j'$ of $i$ with $\sigma(j')=\sigma(j)$. Injectivity gives $j'=j$. This verifies the reverse implication in \eqref{eq:adjacency}, and the forward implication follows directly. It would suffice to check edges in one direction after verifying equality of the two edge counts. Without the count, every bijection from an edgeless graph to a graph of the same order passes that one-sided test.

Here is a small example which will also fix our encoding conventions. Take the paths with consecutive vertices $0,2,1,3$ and $0,1,2,3$. We have written the entries of each of the longer rows of the first graph in decreasing order.
\begin{equation}\label{eq:two-lists}
 \begin{array}{c|cccc}
   i&0&1&2&3\\ \hline
   r_i &(2)&(3,2)&(1,0)&(1)\\
   s_i &(1)&(0,2)&(1,3)&(2)\\
   \sigma(i)&0&2&1&3
 \end{array}
 \,.
\end{equation}
The image of row $r_1$ in its given order is $(3,1)$, while the target row $s_2$ is $(1,3)$. Likewise the image of $r_2$ is the reverse of $s_1$. All four equalities in \eqref{eq:row-test} hold. Reordering either input list of neighbors leaves the entire set of witnesses unchanged.

With the encoding below the verifier has polynomial cost. It can first form the two adjacency matrices, using a single bit per position, then check every ordered pair. This places the decision language in $\mathsf{NP}$, the class of languages with polynomial-length positive certificates verifiable in deterministic polynomial time. A verifier given a bad permutation rejects that certificate. It has said nothing about the possible success of another permutation. Our algorithm will justify a negative answer by accounting for whole sets of permutations at a time.

% Keep the destination on the same page as the heading.
\Needspace{5\baselineskip}
\fi

\section{Encodings and bit cost}\label{sec:encodings-and-bit-cost}
\ifoutline\else
% PP Pseudo-Proofs/1_model/1_target.md#1_model/1_target::def::words
A binary word is read from left to right. Write $|w|$ for its length and denote concatenation by juxtaposition. For a natural number $j$ and a vertex label $i$ set
\begin{equation}\label{eq:unary}
   u(j)=1^j0,\qquad \lambda(i)=u(i+1).
\end{equation}
A list begins with $u(k)$, where $k$ is its length, followed by the encodings of its $k$ entries. This applies also to a vector whose length is known in advance. In particular a vector of rows has its own length field in addition to those of the individual rows. Denote the code of a list by $L$ applied to the list, with the entry type determined by the position in the input. A row is a list of labels. The two vectors of rows, in increasing order of their vertex labels, give the input word
\begin{equation}\label{eq:input-word}
   u(n)\,L\bigl((r_i)_{i\in[n]}\bigr)\,L\bigl((s_i)_{i\in[n]}\bigr).
\end{equation}
Write $P(\pi)$ for the list code of the images of a permutation $\pi$ in vertex order. Use this same code for every member of two lists $S_G,S_H$ generating $\Aut(G),\Aut(H)$, respectively. Each list has length at most $(n+1)^2$. An empty list generates the identity group. The output word is
\begin{equation}\label{eq:graph-output}
  \begin{cases}
    1\,P(\sigma)\,L(S_G)\,L(S_H),&\text{if $\sigma$ is a returned isomorphism},\\
    0\,L(S_G)\,L(S_H),&\text{if there is no isomorphism}.
  \end{cases}
\end{equation}
The first bit determines whether the next field is a permutation or a list of permutations. Every field has to be read, with no trailing bits.

For the paths in \eqref{eq:two-lists} the size field and each vector length are $11110$. The row $(3,2)$ has code $110\,11110\,1110$, with the spaces marking the length field and the two labels. In each graph the four row lengths cost ten bits in all. The neighbor labels take another $2+2\cdot3+2\cdot4+5=21$ bits, since each vertex label occurs as often as its degree. The input thus has $3\cdot5+2\cdot31=77$ bits. For the indicated permutation the answer begins with
\begin{equation*}
    1\;\;11110\;\;10\;\;1110\;\;110\;\;11110 .
\end{equation*}
These twenty bits describe just one choice of images. On either path an automorphism is determined by the image of an endpoint. In both labelings the nonidentity choice reverses the path and has image vector $(3,2,1,0)$. It generates each group. A list then needs two bits for its length and nineteen for the permutation. This gives a reply of $20+2\cdot21=62$ bits. At the other extreme, the pair of empty graphs has input $000$ and admits the output $1000$, with the empty bijection followed by two empty lists.

% PP Pseudo-Proofs/1_model/1_target.md#1_model/1_target::def::uniform
\begin{definition}\label{def:bit-model}
A \emph{deterministic bit machine} has finite control, a fixed finite number of bit stacks and memory indexed by finite binary words. Each memory cell holds one bit, initially zero. The first stack initially carries the input, with the first bit on top. All other stacks start empty. The second stack gives the output at termination in the same reading order. The instructions name their stacks in the fixed program. A push of one bit, a pop, a test of emptiness or of the top bit, and an elementary control step each cost one. A pop on an empty stack leaves it empty, and reading its top bit gives zero.

A memory instruction uses the whole word $w$ in its address stack, read from the top. A load pushes the bit at that address onto the destination stack. A store writes the top bit of its source stack at the address. Both operations use the stack contents before the instruction, cost $|w|+2$ and leave the address intact unless the load pushes onto that same stack. The \emph{total charge} is the sum of the input length, the execution cost and the output length.
\end{definition}

The address is itself supplied as bits, and constructing it uses the elementary operations. For example, to write a matrix entry one may concatenate fixed-width binary row and column numbers with a tag for the matrix. Access to a bit of an $n$ by $n$ matrix in this layout costs $O(\log(n+2))$ once the address is available. Multiplying two integers is a sequence of bit operations, even when the integers denote indices. Ordinary digit algorithms for addition, comparison, multiplication and division run in polynomial time in the lengths of their operands. When an algorithm writes a long list of permutations, we charge for every bit of the list.

The unary fields make the change between this input model and more familiar graph data particularly transparent. They are confined to the input and output conventions. Internally we will normally store the image of a point by its binary index.

% PP Pseudo-Proofs/1_model/1_target.md#1_model/1_target::lem::padding
\begin{lemma}\label{lem:padding}
Let $m$ be the length of a valid input \eqref{eq:input-word} and let $q$ be the length of a correct answer. Then
\begin{equation}\label{eq:lengths}
 n+1\Le m\Le 3(n+1)^3,\qquad q\Le 3+3(n+1)^2+2(n+1)^4.
\end{equation}
Conversion to working labels $1,\ldots,n$ in binary and conversion of the output back to the specified words have deterministic cost polynomial in $n+2$. During the first conversion one can compute
\begin{equation}\label{eq:working-degree}
  \delta=\max\bigl(\{0\}\cup\{|r_i|,|s_i|:i\in[n]\}\bigr),\qquad
  D=\max(5,\delta),
\end{equation}
where $|r_i|,|s_i|$ count entries. Let $f$ be a positive nondecreasing function with $f(0)\Ge1$. A calculation on the working labels of cost $f(D)(n+2)^{O(1)}$ gives an algorithm of cost $f(d)(n+2)^{O(1)}$ on the input words. The front constant may depend on $f(5)$.
\end{lemma}

\begin{proof}
Read the ones up to the first zero in each field of \eqref{eq:unary}. The count in a length field specifies exactly how many entries to read next. At a label field the count must be between one and $n$. Including the size and both vector lengths, the total length is at most
\begin{equation*}
  3(n+1)+2n\bigl((n+1)+n(n+1)\bigr)\Le 3(n+1)^3.
\end{equation*}
The size field alone gives the lower bound. Each permutation in \eqref{eq:graph-output} costs at most $b_0=(n+1)+n(n+1)=(n+1)^2$ bits. Each generator list costs at most $b_0+1+b_0^2$, including its own length field. Allowing for the decision bit and one further permutation gives the asserted bound on $q$.

The count for a label is already its one-based working index. Store it in binary as it is read, maintain a running maximum of the row lengths, and check the two vector lengths against $n$. A matrix initialized to zero lets us reject a repeated neighbor or a loop as we insert a row. Pairwise comparison of transposed entries then checks symmetry. These operations take polynomial time in $n+2$, even if binary counters are scanned from end to end at each update. On an arbitrary input, a premature end, a length in excess of the permitted size or trailing data cause rejection. A decoder can fail as soon as a bound is exceeded, so the format checks take polynomial time in the word length on invalid inputs as well.

Write $\iota(i)=i+1$. If the calculation returns $\tau$ on the working labels, the output image of $i$ is $\iota^{-1}(\tau(\iota(i)))$. This relabeling preserves \eqref{eq:row-test}. To produce the word, emit its length fields and labels into a spare stack and reverse it onto the output stack. Use the same relabeling on every generator. It conjugates the two generated groups to the required automorphism groups. When the decision bit is zero we omit just the field for the witness. The length estimates give polynomial cost, including the extra charges for the external words.

Finally, every row length in a valid presentation is an original degree, so $\delta\Le d$. Even when $d=0$ we have
\begin{equation}\label{eq:padding-factor}
    f(D)\Le\max\{f(5),f(d)\}\Le f(5)f(d).
\end{equation}
Increasing the absolute constant and the polynomial exponent absorbs both conversions. In particular the logarithmic exponent in Theorem~\ref{thm:main} obeys
\begin{equation}\label{eq:padding-square}
        \lceil\log(D+2)\rceil^2\Le 9+\lceil\log(d+2)\rceil^2 .
\end{equation}
Here $\lceil\log 7\rceil=3$ accounts for the lower threshold in $D$.
\end{proof}

The fixed lower threshold in \eqref{eq:working-degree} permits uniform group-theoretic conventions at small degrees. The exact degree is still available for testing a proposed match. A vertex of degree two must match a vertex of degree two even in a calculation performed with $D=5$.
\fi

\section{Polynomial and quasipolynomial bounds}\label{sec:polynomial-and-quasipolynomial-bounds}
\ifoutline\else
% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::def::graph_time
The number of vertices, the length of the input and the degree of an action will all occur as arguments of running times. The first two are polynomially related by \eqref{eq:lengths}. The third may be very small even when a long list of generators has been supplied. An algorithm that uses a small action has to explain how the data for that action are obtained.

A deterministic time bound is polynomial in the size $m$ if it is at most $K(m+2)^b$ for fixed constants $K,b$. We call a bound quasipolynomial if it is at most
\begin{equation}\label{eq:qp}
   2^{K(\log(m+2))^c},
\end{equation}
for constants $K>0$ and $c\Ge1$. The case $c=1$ gives a polynomial. For $c>1$ the displayed function exceeds every fixed polynomial for sufficiently large $m$. A polynomial change in the size enlarges $\log(m+2)$ by at most a constant factor. It consequently preserves both kinds of time bound. For example, in the action on unordered pairs described in Section~\ref{sec:previous-approaches}, the number of positions is at most $n^2$. One can pass from a quasipolynomial bound in that number to the same form of bound in $n$.

For a fixed graph program the maximum defining $T(n,d)$ includes the work on negative instances, every labeling, and every ordering of the rows' entries. It exists for a terminating program because there are only finitely many such presentations for given $n$. For $n\Ge1$ one has $n+2\Le3n$. We keep the shift to include the empty graph. The shift in $d+2$ allows us to take logarithms and absorb rounding errors even at degree zero. In multivariate bounds, constants are independent of all variables unless stated otherwise.

We will use quasipolynomial algorithms on domains that may be much smaller than the original input. In this use it is useful to keep the cost of preparing the domain separate from the cost of solving the problem on it. Suppose a computation taking time polynomial in $M$ prepares an input of length polynomial in $t+2$. A solver with bound \eqref{eq:qp} on the prepared input gives a total bound
\begin{equation}\label{eq:small-qp}
    (M+2)^{O(1)} + 2^{O((\log(t+2))^c)}.
\end{equation}
We get the second term in this form only if the solver can work on the prepared data alone. Information needed later for recovery can stay with the caller. A polynomial number of such calls requires a further count, since the two terms in this estimate concern just one call.

% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::lem::absorb
\begin{lemma}\label{lem:presentations-absorb}
For fixed $A,j>0$ and $\eps>0$ there is a constant $B$ such that
\begin{equation}\label{eq:absorb}
   A\bigl(\log(x+2)\bigr)^j\Le \eps x+B\qquad(x\Ge0).
\end{equation}
In particular any fixed polynomial in $\log(d+2)$ and $\log(1+\log M)$ is $O(d+\log M)$ in absolute value for $d\Ge0$ and $M\Ge2$.
\end{lemma}

\begin{proof}
Set $y=\log(x+2)$. The ratio of $y^j$ to $2^y$ tends to zero, for example by comparing successive integer values and using monotonicity of the numerator between integers. This proves the desired inequality with $B=0$ for large enough $x$, and continuity supplies $B$ on the remaining compact interval. For the application take $x=\max(d,\log M)$. Each monomial in absolute value is at most a constant times a fixed power of $\log(x+2)$, and $1\Le x\Le d+\log M$.
\end{proof}

For instance, with $t\Le2^{\lceil\log(d+2)\rceil^2}$ the second term of \eqref{eq:small-qp} costs $2^{O((\log(d+2))^{2c})}$, at most $2^{O(d+1)}$ by \eqref{eq:absorb}. For the last row of Table~\ref{tab:stages} even $c=2$ would allow the fourth power of the logarithm. The cases we can afford with this exponent include $t\Le(d+2+\log M)^a$ for a fixed $a$ and $M\Ge2$. Indeed
\begin{equation}\label{eq:string-scale}
      \log^2(t+2)=O\bigl(\log^2(d+2)+\log^2(2+\log M)\bigr)
                 =O\bigl(\log^2(d+2)+\log M\bigr).
\end{equation}
A list may fit the local budget yet be too large a domain for string isomorphism.
\fi

\section{XP and FPT}\label{sec:xp-and-fpt}
\ifoutline\else
% PP Pseudo-Proofs/1_model/1_target.md#1_model/1_target::def::uniform
An instance of a parameterized problem has a size $m$ and a parameter $k$. In our case the parameter is the larger of the two maximum degrees. It can be computed from the input, so we never need to supply a separate parameter tape. The question of uniformity concerns which parts of the algorithm and its analysis are fixed before $k$ is known.

A parameterized decision problem is in $\mathsf{XP}$ if a single deterministic algorithm solves every instance in time at most $(m+2)^{g(k)}$ for a computable function $g$. On each fixed-parameter slice this is a polynomial bound. A computable factor depending only on $k$ can be absorbed by increasing $g(k)$. The problem is \emph{fixed-parameter tractable}, or in $\mathsf{FPT}$, if for some computable function $f$ with positive integer values and some constant $b$, a single deterministic algorithm solves every instance in time at most
\begin{equation}\label{eq:fpt}
  f(k)(m+2)^b.
\end{equation}
The same running-time convention applies to an algorithm solving a search problem. In particular such a search algorithm with a correct failure output also decides the underlying language on valid instances. Invalid words can be handled by the polynomial format test.

The order of choice in \eqref{eq:fpt} is essential. The program, $f$ and $b$ are chosen before the input, and increasing $k$ cannot increase $b$. The function can be taken nondecreasing, since the maximum of its values on $0,\ldots,k$ is again computable. This explains why we may use a degree allowance $d$ in a worst-case estimate even though the parameter of an individual input is $\delta$ from \eqref{eq:working-degree}. By the two bounds in \eqref{eq:lengths} we may also exchange $m+2$ and $n+2$ at the cost of changing the absolute constants. Thus each of the three estimates in Chapter~\ref{ch:introduction} gives fixed-parameter tractability in the word model.

Consider three candidate costs, with $n\Ge2$,
\begin{equation}\label{eq:three-costs}
   d!\,n^3,\qquad n^d,\qquad 2^d n^3 .
\end{equation}
Hold $n$ fixed and increase $d$ by one. The ratios of consecutive values are $d+1$, $n$ and $2$, respectively. To distinguish the first two costs it is better to fix a large $d$ and then let $n$ grow. Both are polynomials for this fixed $d$. But if $n^d$ were bounded by $f(d)(n+2)^b$ for all admissible $n,d$, we could fix an integer $d>b$ and let $n$ tend to infinity through values at least $d+1$. The required inequality $n^{d-b}\Le 2^b f(d)$ would fail. These degree values occur, for example, on a star together with isolated vertices.

The first and third expressions in \eqref{eq:three-costs} both satisfy \eqref{eq:fpt}. Even so, we cannot hide the factorial in a bound of the form $C2^{ad}(n+2)^b$. For even $d\Ge2$, the last $d/2$ factors give $d!\Ge(d/2)^{d/2}$. Taking $n=d+1$ makes its logarithm grow faster than $ad+b\log(n+2)+\log C$ for any fixed $a,b,C$. Conversely $d!\Le(d+2)^d$ shows that the factorial contributes at most $O(d\log(d+2))$ to the logarithm of the time. This is the distinction between the first two procedures in Figure~\ref{fig:argument}. The third goes further. At $n=d+1$ even $2^d$ grows faster than the right side of \eqref{eq:main-bound} for any fixed choice of its constants.

All these comparisons concern functions of the two variables. An analysis giving $n^d$ as an upper bound leaves open the possibility that the same program admits a stronger analysis. Proving a separation of parameterized complexity classes would require a statement about every algorithm for a problem, which none of the preceding comparisons supplies.
\fi

\section{Adaptive reductions}\label{sec:adaptive-reductions}
\ifoutline\else
% PP Pseudo-Proofs/1_model/2_machine.md#1_model/2_machine::def::dialogue
A reduction may need the answer to one question even to know how to write the next. The new colors at the next layer of a graph can be prepared directly from the edges, but the permutations we are allowed to use there depend on the full answer at the preceding layer. The cost of asking a question will accordingly be kept separate from the cost of solving it.

Consider a small illustration. On the path with consecutive vertices $0,1,2$, let a question $i\mapsto j$ ask for any automorphism with this value, or a failure reply if there is none. We seek an automorphism moving $0$. Suppose we try images of the middle vertex in order, examining the automorphism returned on the first success. The question $1\mapsto0$ fails, since the degrees differ. The question $1\mapsto1$ admits the identity and the reversal $\rho$ exchanging $0$ and $2$. If the answer is $\rho$ we are done. If the answer is the identity, we ask $0\mapsto2$ and receive $\rho$. A deterministic implementation chooses one of the two possible runs in Figure~\ref{fig:adaptive}. A cost estimate which relies on receiving the reversal on the second call would constrain the implementation in a way the question did not specify.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[font=\small,text=Ink,x=1cm,y=1cm,
    query/.style={draw=Ink,fill=white,rounded corners=2pt,inner xsep=8pt,inner ysep=5pt},
    reply/.style={font=\footnotesize,fill=white,inner sep=2pt},
    finish/.style={inner sep=3pt,align=center}]
  \node[query] (q0) at (-5,0) {$1\mapsto 0$};
  \node[query] (q1) at (-1.7,0) {$1\mapsto 1$};
  \node[query] (q2) at (2.3,-.86) {$0\mapsto 2$};
  \node[finish] (end) at (5.3,0) {return $\rho$};
  \draw[gi arrow] (q0)--node[reply,above] {failure} (q1);
  \draw[gi arrow] (q1.east) to[out=35,in=150]
       node[reply,above] {$\rho$} (end.west);
  \draw[gi arrow] (q1.south east)--node[reply,below] {identity} (q2.west);
  \draw[gi arrow] (q2.east)--node[reply,below] {$\rho$} (end.west);
\end{tikzpicture}
\space
  \caption{Questions and replies on the three-vertex path. Each rectangle specifies the image of one vertex. The arrow labels give the reply to the preceding question, with $\rho=(0\ 2)$.}
  \label{fig:adaptive}
\end{figure}

\begin{definition}\label{def:dialogue}
A \emph{computation with requests} performs local operations and may pause to submit a question. A question specifies a problem and an input word. The problem specifies the admissible reply words. On receiving a reply the computation continues from its saved state with that word. On every valid input and every history of admissible replies we require that all questions asked are valid and that the computation terminates with a correct answer.

\emph{Bounds} $(w,c,b)$ mean that the computation uses at most $w$ local operations, asks at most $c$ questions, and each question has length at most $b$. These bounds hold on every such execution. Each occurrence is counted, including repetitions and questions receiving a failure reply.
\end{definition}

Here and below a failure reply is admissible only on the instances specified by the question, for example when no map satisfies a prescribed constraint. The cost of the local work includes the construction of the question, the act of calling, reading the reply and restoring the final answer. The solver is charged for producing and writing its answer. Thus a returned string of length $\ell$ can cost the solver at least $\ell$ steps to write and the caller at least $\ell$ more to read in full. Passing a reference to the word does not pay for these reads. If an admissible answer can be arbitrarily long, a bound on question length alone need not give any uniform bound for reading the reply. We will limit the lengths as part of the specification of group outputs.

% PP Pseudo-Proofs/1_model/2_machine.md#1_model/2_machine::lem::substitution
\begin{lemma}\label{lem:substitution}
Suppose a computation has bounds $(w,c,b)$. Implement each question by a procedure returning an admissible reply. Assume common bounds $(w',c',b')$ for these procedures on all relevant questions of length at most $b$, with their own requests still unresolved. Then the combined computation is correct and has bounds
\begin{equation}\label{eq:substitution}
      \bigl(w+cw',\;cc',\;b'\bigr).
\end{equation}
If each procedure instead solves its question completely at cost at most $F(q)$ on input $q$, an execution with successive questions $q_1,\ldots,q_j$ costs at most
\begin{equation}\label{eq:solved-requests}
       w+\sum_{\nu=1}^{j} F(q_\nu).
\end{equation}
\end{lemma}

\begin{proof}
Run the combined procedure until the outer computation returns or asks its first question. In the latter case the installed procedure terminates on all admissible replies to its own questions and returns a word allowed by the outer specification. Record this word and resume the outer computation. Repeating this operation produces a history of the original computation. In particular it cannot encounter an invalid outer question or continue past $c$ questions. Termination of each inserted calculation and of the outer computation proves termination of the combined one. The returned value is correct for the history just recorded.

The local operations of the outer computation contribute at most $w$. Those of the inserted computations contribute at most $jw'$, including the work of writing the replies. The list of requests left to solve is the concatenation, in execution order, of the $j$ inner lists. Each list has length at most $c'$ and every entry has size at most $b'$. This gives \eqref{eq:substitution}, including the case of an empty list. Keeping the individual times when there are no remaining questions gives \eqref{eq:solved-requests}.
\end{proof}

In Figure~\ref{fig:adaptive} the sum in \eqref{eq:solved-requests} has two or three terms. Both sums include the failed first call. If two different generators of a group are possible answers, the continuation may ask different questions of different sizes. The proof follows the answer actually given. It does not first fix a preferred sequence of questions and then substitute procedures into that sequence.

There is a useful consequence of the middle coordinate in \eqref{eq:substitution}. Suppose a procedure examines $t!$ permutations, one at a time, before issuing a single question about a set it has built. The enumeration contributes to $w'$, and this use of the procedure contributes one to the count of remaining requests. If instead it asks a question for each permutation, the same factorial may occur in $c'$. Even if the two accounts give comparable bounds for a single use, they can give very different bounds when the remaining requests call the original procedure recursively.
\fi

\section{Counting visits}\label{sec:counting-visits}
\ifoutline\else
% PP Pseudo-Proofs/1_model/2_machine.md#1_model/2_machine::lem::tree
After the procedures have been installed, consider a single terminating run. Make one vertex for the initial invocation and a child for each invocation made directly by it, and repeat inside each child. This tree records a question every time it is asked. Two calls with the same arguments in different parts of the tree are distinct visits. In particular the tree of one run is different from the diagram of alternative replies in Figure~\ref{fig:adaptive}. The latter includes choices which do not occur together.

We first bound the number of visits using only information along individual paths. Choosing a child uniformly is convenient when the number of children is the only information available. When their sizes differ greatly, it may be preferable to assign more weight to a large child.

\begin{lemma}\label{lem:tree}
In a finite rooted tree give each edge $e$ a positive share $q_e$ so that the shares of the edges from each internal vertex to its children sum to one. Suppose every path $\pi$ from the root to a leaf has
\begin{equation}\label{eq:path-charge}
    \sum_{e\in\pi}\log(1/q_e)\Le B .
\end{equation}
There are at most $2^B$ leaves. If the depth is at most $h$, counting edges, there are at most $(h+1)2^B$ vertices.
\end{lemma}

\begin{proof}
Give the root weight one, and give each child its parent's weight times the share on the edge to it. Replacing the weight of a vertex by the sum of the weights of its children preserves the total. Thus the leaf weights sum to one. The weight of a leaf is the product of the shares on its path, which by \eqref{eq:path-charge} is at least $2^{-B}$. This includes the empty product when the root is the only vertex. The bound on leaves follows. Each vertex lies on a path to at least one leaf, and each path has at most $h+1$ vertices. Summing these lengths with multiplicity gives the second assertion.
\end{proof}

A single child receives share one and has zero charge in \eqref{eq:path-charge}. Thus a succession of calls having one child each may be very long without increasing the bound on leaves. This is why a separate depth argument is needed. Conversely, bounding the depth alone by a logarithm and using a polynomial bound on the branching at the root for every level could give a quasipolynomial estimate where a polynomial one is available.

\begin{proposition}\label{prop:degree-tree}
Suppose the vertices of a finite call tree carry integer sizes $s_v\Ge0$. The root has size $s\Ge2$. At each internal vertex $v$ assume $s_v\Ge2$, the number of children is at most $(s_v+2)^a$ for an absolute constant $a\Ge0$, and every child $u$ satisfies
\begin{equation}\label{eq:child-degree}
    s_u\Le\lfloor s_v^{3/4}\rfloor .
\end{equation}
There are at most $(s+2)^{O(1)}$ visits. If the local work at each vertex, including a leaf, is bounded by $A(s_v+2)^b$ for the same $A>0$ and an absolute $b\Ge0$, the total work is at most
\begin{equation}\label{eq:tree-local}
                       A\,(s+2)^{O(1)} .
\end{equation}
\end{proposition}

\begin{proof}
At a split into $k$ children give each share $1/k$. The charge of traversing one edge from $v$ is $\log k\Le a\log(s_v+2)$. Let $s_0,\ldots,s_{\ell-1}$ be the sizes of the internal vertices of a path starting at the root. By \eqref{eq:child-degree} their logarithms decrease at least geometrically. Since $s_i+2\Le s_i^2$ at each such vertex, we have
\begin{equation*}
  \sum_{i=0}^{\ell-1}\log(s_i+2)
      \Le 2\sum_{i=0}^{\ell-1}\log s_i
      \Le 2\log s\sum_{i=0}^\infty(3/4)^i
      =8\log s .
\end{equation*}
By Lemma~\ref{lem:tree} the leaf count is at most $s^{8a}$. Each internal size strictly exceeds its children's sizes, so every path has length at most $s$. Each vertex lies on a path to a leaf. This proves the visit bound. Multiplication by the maximum local cost gives \eqref{eq:tree-local}.

\end{proof}

A single allowance $A$ may pay for quite different searches at different vertices. Its size enters the bound on total work only once. Suppose instead that an extra factor $2^{r^2}$ enters the child count. Along a path with $\ell$ internal vertices we would pay $r^2\ell$ in the logarithm. Even though $\ell=O(1+\log\log(s+2))$, this estimate need not be $O(r^2+\log(s+2))$ when the two parameters vary together. Take for instance $\log s=r^2$ and sizes obtained by iterating the upper limit in \eqref{eq:child-degree} down to one. Their logarithms decrease by a factor $3/4$ up to a rounding loss of at most one per step, so the depth is unbounded as $r$ grows. An algorithm can inspect a long list of proposed children yet solve many of them on the spot. It has to include these solutions in the local cost and check \eqref{eq:child-degree} on the children to which it really recurses. We will use this distinction when the size is the degree of a faithful permutation action.

% PP Pseudo-Proofs/1_model/2_machine.md#1_model/2_machine::lem::realization
It remains to relate the accounting by procedures to the fixed machine of Definition~\ref{def:bit-model}. Each routine can be written as a finite program on explicit bits with elementary operations as in that definition. We allow invocations to have their own initially empty work regions and to suspend their caller. In the following lemma the number of routines in the text of the program is fixed. The number of times they run is unrestricted.

\begin{lemma}\label{lem:realization}
Suppose all requests in a finite collection of deterministic procedures are implemented, possibly by terminating recursive calls. On one input let $L$ bound the total number of charged bit and control operations in the closed calculation, including calls, returns, addresses, input and output. One deterministic bit machine executes the calculation at cost $(L+2)^{O(1)}$, with an exponent depending only on the fixed programs.
\end{lemma}

\begin{proof}
Number the program locations and give successive invocations consecutive numbers. A stack of records stores each return location, the suspended invocation number and references to the data to be resumed. At most $L$ calls occur. To encode a bit string on a stack together with a delimiter we can replace $0,1$ by $00,01$ and use $11$ for the delimiter, reading pairs from the top. Memory in an invocation can be represented by a list of writes, each carrying the invocation number, the local address and the bit written. A read searches backwards for the last write with this key, using zero if none is present. A new invocation thus sees empty local memory without our having to clear an array. Persistent data, such as a prepared input, can be read by saving its address together with its owner's number. We charge for each bit copied.

For an explicit polynomial simulation we can scan these lists in either direction with two stacks. Each local address has length at most $L$, by the charge for its use. There are at most $L$ writes and at most $L+1$ invocation numbers, each of which can be stored using $O(\log(L+2))$ bits. Store the finitely many local stacks of each suspended invocation as delimited bit strings. Their total length is polynomial in $L+2$, since each push and the original input are charged. One scan, comparison, insertion or deletion in these records, even by copying them in full, costs a fixed polynomial in $L+2$. A shared list of instructions can similarly be stored by giving earlier results indices. On a return we keep the data giving the result, restore the caller's location and resume the computation. Induction on the steps shows that each read and return gives the prescribed bits. The polynomial cost per operation and at most $L$ operations prove the claim.
\end{proof}

We apply Lemma~\ref{lem:realization} to the sum over the entire execution. For example, if this sum $L$ is at most $Kf(D)(n+2)^b$ with $K,f(D)\Ge1$, raising $L+2$ to a fixed positive integer power $e$ gives at most $(K+2)^e f(D)^e(n+2)^{eb}$. Together with \eqref{eq:padding-factor} this preserves the form of each graph bound, since taking a fixed power multiplies the logarithm of the parameter factor by a constant. Applying a separate polynomial simulation at every level of a recursion could instead raise the exponent to a power depending on its depth. The direct count of requests in \eqref{eq:substitution} and the visit estimate in \eqref{eq:tree-local} let us postpone the simulation until no requests remain.
\fi
\chapter{From neighborhoods to permutation groups}\label{ch:graph-reduction}
\ifoutline\else
We now turn the comparison of neighborhoods into an algorithm. At each radius we keep all the matches still possible and impose the conditions revealed by one more layer. We shall see why this takes only polynomially many group computations, where the degree bound enters those computations, and how to read a bijection and two generating sets from the answers. A failed comparison will be just as useful as a successful one in assembling the two groups.
\fi

\section{Orbits and transporters}\label{sec:orbits-and-transporters}
\ifoutline\else
Suppose the two marked vertices have already been matched. We would like to use this information in matching the next pair of vertices. The first map we found may be wrong at both of them. What we need from the first comparison is a description of how much we can still change the map. We begin with two constraints on a permutation, since they determine the order of every product used below.

A right action of a group $H$ on $\Omega$ assigns each $g\in H$ a permutation $x\mapsto x^g$ of $\Omega$ with $x^1=x$ and
\begin{equation}\label{eq:right-action}
     x^{gh}=(x^g)^h .
\end{equation}
Thus we apply $g$ first in a product $gh$. The group of all permutations of $\Omega$ with this convention is $\Sym(\Omega)$, and we write $S_v=\Sym(\{1,\ldots,v\})$. Actions on sets and tuples are obtained by moving every entry. A string $c$ on $\Omega$ takes values in a set of colors. Its transported string satisfies $c^g(x^g)=c(x)$ for every $x$. Thus $c^g=c'$ means that the color at each source position agrees with the target color at its image.

The \emph{orbit} of $x$ is $x^H=\{x^h:h\in H\}$. Its \emph{stabilizer} $H_x=\{h\in H:x^h=x\}$ is a subgroup. A set stabilizer permits permutations inside the set, while a pointwise stabilizer must fix every member. For example, exchanging two roots preserves the pair as a set but fixes neither root. A \emph{transporter} consists of all elements taking one specified object to another in a given action.

Suppose $x^z=y$. Then $x^g=y$ if and only if $gz^{-1}$ fixes $x$. In particular the transporter is a right coset,
\begin{equation}\label{eq:transporter}
    \{g\in H:x^g=y\}=H_xz .
\end{equation}
If $y$ is outside the orbit, the transporter is empty. As $y$ ranges over the orbit the nonempty cosets partition $H$, each with $|H_x|$ elements. For finite $H$ this proves the orbit formula $|H|=|x^H|\,|H_x|$. The formula applies equally to a point, a string or a subspace once its action is specified.

Now require $u^g=v$ as well. Write $g=hz$ using \eqref{eq:transporter}. By \eqref{eq:right-action} the remaining problem is
\begin{equation}\label{eq:translate}
    h\in H_x,\qquad u^h=v^{z^{-1}} .
\end{equation}
If $h_0$ is one solution the full answer is $(H_x)_u h_0 z$. The second constraint can belong to a different action of the same group. Only the target of this constraint is moved when we remove $z$.

For example, in $S_3$ require $1^g=2$ and $3^g=1$. One witness for the first equation is $z=(1\ 2)$. It leaves $3$ fixed, so keeping just this witness would fail the second equation. The stabilizer of $1$ consists of the identity and $(2\ 3)$. No member takes $3$ to $1$, but the actual target in \eqref{eq:translate} is $1^{z^{-1}}=2$. Taking $h_0=(2\ 3)$ gives $g=(2\ 3)(1\ 2)$, which sends $1$ to $2$, $2$ to $3$ and $3$ to $1$. This shows why we must restore $z$ on the right.

Given a generating list for $H$ and the permutations it induces on a finite set, one can obtain the orbit of $x$ without knowing $|H|$. Start with $x$, apply each generator and inverse to each newly found point, and retain a point the first time it is seen. The resulting set is closed under every generator and inverse, contains $x$ and lies in the orbit, so it equals the orbit. Along with the point $a$ store a word $r_a$ carrying $x$ to $a$, starting with $r_x=1$. If $a^s$ is new, record $r_{a^s}=r_a s$. A breadth-first traversal gives words of length at most $|x^H|-1$. Where the group acts also on another set we can evaluate the same words there.

\subsection*{Invariant partitions}

If there is more than one orbit, every permutation in $H$ preserves each orbit as a set. Its restrictions to the orbits need not be independent. For instance, on the disjoint union of two copies of $\{1,2\}$, a group of order two can interchange the two points on each copy simultaneously. It allows either permutation on either copy, and no exchange on just one of them. We shall always keep track of the group that supplied the restrictions.

When there is only one orbit we say the action is \emph{transitive}. A partition of $\Omega$ is invariant if every element of $H$ permutes the parts. In a transitive action the parts of such a partition, called blocks, all have the same size. For any two blocks, take a point in each and move the first point to the second. The first block must go to the second. An action on more than one point is \emph{primitive} if it is transitive and the only invariant partitions are the singleton partition and the one-part partition.

For example, in a cycle on six vertices numbered consecutively, every symmetry preserves the partition into the three pairs of opposite vertices. The rotation by one place permutes the three blocks cyclically. The action on these three blocks is primitive because three has no proper divisor greater than one. Rotation by three places is invisible on the blocks. This illustrates why an action obtained by passing to blocks can be a quotient of the group we started with.

% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::lem::blocks
\begin{lemma}\label{lem:presentations-blocks}
Given generators of a group acting transitively on a set of size $m>1$, one can find an invariant partition into at least two blocks with primitive induced action, and the induced generator permutations, in time polynomial in the explicit input size and $m$. Blocks of size one are allowed.
\end{lemma}

\begin{proof}
Start with the singleton partition. Try merging two distinct current classes and close the resulting equivalence relation under the generators and their inverses. More explicitly, whenever $u$ and $v$ are equivalent and $u^s,v^s$ lie in different classes, merge those classes. Every invariant coarsening containing the proposed merger must contain each subsequent merger. When the process stops, images of equivalent points are equivalent in both directions, so the resulting partition is invariant. This proves that the closure is the least invariant coarsening containing the proposed merger.

Keep the result if it still has at least two classes and restart from it. If the result has only one class, discard the trial and try a different pair in the original partition. When every pair fails, there is no proper invariant coarsening with at least two classes. Indeed, such a coarsening would merge at least one pair and would contain the entire closure of that trial. A nontrivial invariant partition of the blocks would yield just such a coarsening. This proves primitivity.

Each restart reduces the number of classes. There are fewer than $m$ restarts, at most $\binom m2$ trials between restarts, and fewer than $m$ mergers in any closure. Scanning all pairs and generator images thus takes polynomial time. The image of one point per class determines the induced generator permutation.
\end{proof}

The calculation just described returns representatives of the block permutations in the sense that we know which original generators induced them. To find all elements acting trivially on the blocks we need a way of computing kernels from generators. We develop it next, together with a bound on the amount of information that has to pass from one calculation to another.
\fi

\section{Compact descriptions}\label{sec:compact-descriptions}
\ifoutline\else
There are two ways in which a permutation description can be small. A short list may generate a very large group, as on the binary tree in Section~\ref{sec:rooted-neighborhoods}. Also, a large group may act on a small set where different elements induce the same permutation. A generating list is an exact description of the original group. The small action by itself describes only an image of it.

The \emph{kernel} of an action is the subgroup fixing all its points. It is normal, since conjugating an element which fixes every point again gives one which fixes every point. The action is \emph{faithful} when its kernel is trivial. If $L$ acts on a set with kernel $K$, two elements of $L$ induce the same permutation exactly when they belong to the same coset of $K$. The action thus identifies $L/K$ faithfully with its image group. We use this observation in two directions. Sometimes we pass to an image to do a calculation on fewer points. Sometimes a quotient is most easily handled by keeping a permutation group from which it is obtained.

\Needspace{5\baselineskip}
% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::def::presentation
\begin{definition}\label{def:presentations-presentation}
A \emph{permutation presentation} of $H=L/K$ consists of a \emph{cover} $L\Le\Sym(\Omega)$ and a normal subgroup $K\trianglelefteq L$, each specified by generators. Write $\pi:L\to H$ for the quotient map. We store an element of $H$ by a lift in $L$, a subgroup $A\Le H$ by generators of $\pi^{-1}(A)$, and a nonempty right coset $Az$ by these generators and one lift of $z$. A separate symbol denotes the empty set. A homomorphism or additional action given by generator images is required to respect the relations of the cover and to kill $K$.
\end{definition}

If $\widetilde z$ is any chosen lift of $z$, this convention gives
\begin{equation}\label{eq:full-preimage}
    \pi^{-1}(Az)=\pi^{-1}(A)\widetilde z .
\end{equation}
Indeed $g\widetilde z^{-1}$ maps into $A$ precisely when $\pi(g)$ belongs to $Az$. All lifts give the same answer, since the subgroup on the right contains $K$. For $K=1$ we have a faithful permutation group, which may still have other actions with nontrivial kernels. The degree of the cover is $v=|\Omega|$, including fixed points.

We use $U\Ge16$ as an upper bound on the entire explicit input length of an elementary calculation and on the degrees of its permutation domains. A permutation is a list of point images. Lists are explicit, with at least one bit charged for each entry even on an empty domain. A string includes its positions and colors, and an additional action is specified by the images of the generators on its domain. A repeated list of generators can be stored once, with indices pointing to the list. When the input includes linear data, $U$ also bounds the dimensions. Field elements are given in coordinates over a prime field, with the arithmetic specified. Whenever a bound charges the characteristic by value, $U$ includes that value. A polynomial in $U$ in this chapter has a fixed exponent independent of any restriction on composition factors.

A subgroup answer on a cover of degree $v$ must contain at most $(v+1)^2$ generators of its full preimage. A positive coset answer adds one representative. The callee pays for compression and writing. The caller pays for reading and any further lifting. Excluding the domain specifications, the bit length of one answer is
\begin{equation}\label{eq:reply-size}
    O\bigl((v+1)^3\log(v+2)\bigr).
\end{equation}
In particular a group of very large order is allowed, whereas a list with one element per group member would in general exceed the allowed length.

\subsection*{Finding a permutation in a generated group}

A word expressing a permutation in the original generators need not be expanded. A \emph{straight-line program} is a list of instructions, each taking a generator, the identity, a product of two earlier elements or the inverse of an earlier element. Each instruction can be used many times. For example, $j$ squarings evaluate a power with exponent $2^j$. A program for a group element provides a way to evaluate any specified homomorphism on that element by performing the instructions on the generator images. When we speak of \emph{constructive membership}, we ask for such a program in the positive case.

% PP Pseudo-Proofs/references.md#references::ref::FHL
% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::lem::sift
\begin{lemma}\label{lem:presentations-sift}
For a permutation group given by generators on $v$ points one can compute its order and pointwise stabilizers, decide membership constructively and compress a generating list to at most $v^2$ members in $U^{O(1)}$ bit operations. One can also construct a presentation on the supplied generators by relators given as straight-line programs. The corresponding operations on a permutation quotient, with pointwise stabilizers taken in explicit actions, have polynomial cost on the cover.
\end{lemma}

\begin{proof}
We use the stabilizer-chain method of \citet{FHL80}. We give the details since we need both constructive membership and a presentation. Number the points from $1$ to $v$. The subgroup fixing $1,\ldots,i-1$ acts on the remaining points. If we know its orbit of $i$ and one permutation taking $i$ to each point in this orbit, we can test a proposed member by successively bringing its images back to their places. The issue is to find all these orbits without writing down large generating sets for the successive stabilizers.

Begin with the supplied generating list, omitting identity permutations. For each omitted letter record the relation setting it equal to the identity. We enlarge the list by elements of the same group. At each stage let $\cL_i$ be the list of current letters and their inverses fixing $1,\ldots,i-1$, and put $L_i=\langle \cL_i\rangle$. Thus $L_1=L$ is the original group and $L_{v+1}=1$. At this stage we only know $L_{i+1}\Le (L_i)_i$. Compute the orbit $\Delta_i=i^{L_i}$ by the traversal of Section~\ref{sec:orbits-and-transporters}. For $a\in\Delta_i$ choose the recorded representative $r_{i,a}$ taking $i$ to $a$, with $r_{i,i}=1$.

The stabilizer $(L_i)_i$ is generated by
\begin{equation}\label{eq:schreier-element}
      r_{i,a}\,s\,r_{i,a^s}^{-1}
      \qquad(a\in\Delta_i,\ s\in \cL_i).
\end{equation}
Each product fixes $i$ and all earlier points. Conversely, write an element of the stabilizer as $s_1\cdots s_k$ and let $a_j$ be the image of $i$ under its prefix of length $j$. Then $a_0=a_k=i$. The product over $j$ of $r_{i,a_{j-1}}s_jr_{i,a_j}^{-1}$ equals the given word by cancellation. This proves generation.

Take each element of \eqref{eq:schreier-element} in turn and start reducing it at level $i+1$. If the current residue $p$ fixes the points before $j$, test whether $j^p$ belongs to $\Delta_j$. When it does, replace $p$ by
\begin{equation}\label{eq:sift-update}
     p\,r_{j,j^p}^{-1}.
\end{equation}
The new residue fixes $j$ as well. If we pass the last point the residue is the identity, since the action of the cover is faithful. The reduction has expressed the original element as a product of representatives from lower levels, in reverse order of their removal. These representatives all belong to $L_{i+1}$.

If an image is missing at level $j$, add the current residue $p$ as a new letter, recording the program just used to construct it. Recompute the lists, orbits and representatives and restart the tests. The new letter belongs to $L$, fixes all points before $j$ and sends $j$ outside the old $\Delta_j$. Thus $|\Delta_j|$ increases. No orbit decreases, as we have retained every earlier letter. The sum of the orbit sizes is at most $v^2$, so there are at most $v^2$ additions. When a complete pass succeeds, the generating formula \eqref{eq:schreier-element} gives $(L_i)_i=L_{i+1}$ at every level. The orbit formula and this chain now give
\begin{equation*}
     |L|=\prod_{i=1}^{v}|\Delta_i|.
\end{equation*}
Reordering the points to put a specified set first gives its pointwise stabilizer.

To test a new permutation begin at level one. A member which has been reduced through level $j-1$ belongs to $L_j$ by the stabilizer equalities, so a missing image proves nonmembership. Conversely a successful reduction proves membership by \eqref{eq:sift-update} and supplies a program in the original letters. For compression, scan the given generators in order and retain one only if it does not belong to the subgroup generated by its retained predecessors. Each retention at least doubles the order. Thus at most $\log(v!)\Le v^2$ letters are needed, with the empty list sufficient when $v=0$ or $1$.

For the presentation, keep temporary letters with their defining relations. At termination the successful reductions give words $w_{i,a,s}$ in the letters of $\cL_{i+1}$ with relations
\begin{equation}\label{eq:chain-relations}
     r_{i,a}s=w_{i,a,s}\,r_{i,a^s}.
\end{equation}
Here each $r_{i,a}$ is a fixed word in $\cL_i$. To see that these relations suffice, take a word in $\cL_i$ and read it from the left. Start with the empty representative $r_{i,i}$. If the prefix has already been written as a lower-level word followed by $r_{i,a}$, use \eqref{eq:chain-relations} to absorb the next letter. Thus there are at most $|\Delta_i|$ possible final representatives at this level. Repeating down to the empty list at level $v+1$ gives at most $\prod_i|\Delta_i|$ possible elements in the presented group. All relations hold in the permutation image, which has precisely that order. The surjection onto the image is therefore an isomorphism. Substituting the defining programs of temporary letters, with intermediate products shared, gives the asserted relators on the supplied letters.

Each rebuild uses at most $v$ levels, a list of length $O(U+v^2)$ before adjoining inverses, and at most $v$ orbit points per level. Each test uses at most $v$ updates with permutations on $v$ points. Each product or inverse is obtained by scanning and indexing explicit arrays. We can retain every intermediate instruction in chronological order, since the total number of tests and rebuilds is polynomial. The order calculation uses integers with $O(1+v\log(v+2))$ bits. Even rebuilding a chain for each compression test has polynomial cost.

For $L/K$ test membership using full preimages and divide the order of the preimage by $|K|$. If an expression in specified quotient generators is wanted, adjoin generators of $K$ to their lifts during membership and replace these extra letters by the identity on passage to the quotient. Adding relators trivializing generators of $K$ to a presentation of $L$ presents $L/K$, since $K$ is normal. For an explicit additional action, use the disjoint union of the cover domain and the additional points, pairing each generator with its given action. Projection back to the cover is an isomorphism, and the stabilizers of the additional points contain $K$. Compress the resulting preimages on the original cover. All these constructions have polynomial cost.
\end{proof}

The first iteration need not give the right stabilizer even for $S_3$. Start from $(1\ 2)$ and $(1\ 2\ 3)$. Neither letter fixes $1$, so initially $L_2=1$. Choose $r_{1,2}=(1\ 2)$. The element of \eqref{eq:schreier-element} for $a=1$ and $s=(1\ 2\ 3)$ is $(1\ 2\ 3)(1\ 2)=(2\ 3)$. Its image of $2$ is missing from the singleton orbit at level two. Once it is added, the three orbit lengths are $3,2,1$, accounting for all six permutations. The original generating set was sufficient for the group. The extra letter makes the subgroup fixing the first point visible in the list.

\subsection*{Images and kernels}

% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::lem::maps
\begin{lemma}\label{lem:presentations-maps}
For a homomorphism between permutation quotients given by generator images, one can compute the image, the kernel and lifts of elements of the image in $U^{O(1)}$ bit operations. The same bound holds for the full inverse image of a subgroup supplied inside the image. On the same presentations one can compute normal closures, commutators of normal subgroups, derived series, intersections of two subgroups when one normalizes the other, and coordinates and induced actions on a specified elementary abelian section.
\end{lemma}

\begin{proof}
Consider $\phi:L/K\to M/N$. Pair each generating lift of the source with a lift of its image. Adjoin generators of $K\times1$ and $1\times N$. On the disjoint union of the cover domains these pairs generate exactly
\begin{equation}\label{eq:map-graph}
    \{(a,b)\in L\times M:\phi(aK)=bN\}.
\end{equation}
All the generators satisfy the stated equation. Conversely, a word for $aK$ gives a pair with the desired coordinates modulo $K$ and $N$. Multiplying by the two extra subgroups corrects the coordinates independently. The projection onto $M$ now gives the full preimage in $M$ of the image of $\phi$.

Fix the second domain pointwise in \eqref{eq:map-graph} by Lemma~\ref{lem:presentations-sift}. The remaining pairs have the form $(a,1)$ with $\phi(aK)=N$. Their first projections therefore generate the full preimage of the kernel. For a lift of $bN$ in the image, use constructive membership for $b$ in the second projection and evaluate the same program on the pairs. The first coordinate of the result is a lift. To pull back a subgroup of the image, lift a generating list and adjoin the kernel. Indeed, dividing any preimage element by a word in the chosen lifts for its image leaves a kernel element.

For a normal closure, begin with the supplied subgroup and add conjugates of its current generators by ambient generators and inverses whenever they enlarge the subgroup. At termination all generators normalize the result. Every added element belongs to the required closure, so this proves equality. A strict enlargement at least doubles the order of the subgroup on the cover. There are at most $\log(v!)$ strict enlargements in degree $v$. For normal subgroups $A,B$, the normal closure in the ambient group of the commutators of their generators is $[A,B]$. It is contained in $[A,B]$ by normality, and modulo that closure all generators of one subgroup commute with all generators of the other. Taking the commutator of a group with itself and iterating until equality yields the derived series, with the same bound on strict decreases. If $A$ normalizes $B$, then $B$ is normal in $\langle A,B\rangle$ and the kernel of $A\to\langle A,B\rangle/B$ is $A\cap B$.

Finally suppose $A/B$ is elementary abelian, that is, a vector space under addition over a prime field $\F_p$. The zero section has the empty basis. Otherwise $p$ is the order of any nonzero vector, computable by taking the order of the cyclic subgroup it generates. Adjoin successive generators of $A$ to $B$ whenever they increase the subgroup so far. The selected images are linearly independent because subgroup generation in this section is exactly linear span, and they span when the scan is complete. To obtain coordinates, express a lift of an element in the selected generators together with generators of $B$. Evaluate its program by replacing the selected generators by basis vectors and the others by zero, products by addition and inverses by negation in $\F_p$. Applying this calculation to the images of the basis vectors gives the matrices of the specified actions.

The paired domain has at most $2U$ points. In repeated subgroup operations we compress on the fixed covers before continuing and evaluate the required action of each new generator while its program is available. The number of strict changes and the bit cost of each calculation are polynomial in $U$.
\end{proof}

In particular the action on blocks in Lemma~\ref{lem:presentations-blocks} has a computable kernel, and elements of the induced group can be lifted. The containment condition for inverse images in Lemma~\ref{lem:presentations-maps} matters. If we are given an arbitrary subgroup of the codomain, we first need its intersection with the image. The cost of this intersection can be the main cost of a problem.

\subsection*{From a decision to the full transporter}

The distinction between finding one match and keeping all matches has an elementary illustration for strings. Suppose we are offered a decision procedure. We can ask whether a subgroup of the given permutation group contains a map between two strings, and can change both the subgroup and the target from call to call. This freedom suffices to recover all the information required in \eqref{eq:transporter}.

% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::lem::binary
\begin{lemma}\label{lem:string-recovery}
Let $H$ act on $t$ explicitly listed positions and let $a,b$ be strings there. Given a string isomorphism decision procedure for subgroups of the permutation image, the full transporter from $a$ to $b$ can be computed with at most $(t+1)^4$ decisions and polynomial additional work in $U$. All decision inputs have length polynomial in $t+2$. The output is compressed on the original cover of $H$.
\end{lemma}

\begin{proof}
Compute the image $Q$ on positions. Replace the colors in both strings by numbers in one common list of their distinct values. There are at most $2t$ such values, and the replacement preserves every color equality across the two strings. When $t=0$ both strings are empty, so return $H$. Otherwise the following search is made entirely in $Q$.

For any right coset $Bz$ with $B\Le Q$, testing for a match in $Bz$ amounts to asking whether some $h\in B$ satisfies $a^h=b^{z^{-1}}$. This follows from \eqref{eq:translate}, applied to the action on strings. Test $Q$ first and stop if the answer is negative. Given a coset known to contain a match, prescribe the images of the positions one at a time. For the next position $x$, partition $B$ into its right cosets of $B_x$, using the orbit of $x$ to choose the representatives. Multiplying these cosets on the right by $z$ partitions $Bz$ according to the image of $x$. Keep any part with a positive test. There are at most $t$ tests at each of $t$ positions. When all images are fixed there is just one image permutation left, since $Q$ acts faithfully. This yields a witness $z_0$.

To find generators, compare $a$ with itself. Number the positions $1,\ldots,t$. For each $i$, restrict the ambient group to the pointwise stabilizer $Q_i$ of the first $i-1$ positions. For every $y$ in the orbit of $i$ under $Q_i$, test the coset in $Q_i$ carrying $i$ to $y$. On a positive answer find a witness in that coset by the preceding search. The witnesses comprise one representative for each image of $i$ under the subgroup of $Q_i$ fixing the string $a$. To see that their union over $i$ generates $Q_a$, take $g\in Q_a$ and multiply it on the right by the inverse of the representative having the same first image. The result belongs to $Q_a$ and fixes the first point. Repeating at each position reduces $g$ to the identity. All representatives fix $a$, so generation holds in both directions.

The first search costs at most $1+t^2$ decisions. The computation of generators considers at most $t^2$ cosets at a cost of at most $1+t^2$ decisions each. This gives at most $(1+t^2)^2\Le(t+1)^4$ calls. We compress the groups on the $t$ positions by Lemma~\ref{lem:presentations-sift} before each call. The strings, labels and generating lists thus use $O((t+2)^3\log(t+2))$ bits, regardless of the size of the cover. Finally pull $Q_a z_0$ back to $H$ by Lemma~\ref{lem:presentations-maps}, including the kernel of the action on positions. All the work outside the decisions is polynomial in $U$.
\end{proof}

A quasipolynomial decision bound on this small domain gives a full answer at a cost of the form \eqref{eq:small-qp} with $M=U$. The polynomial number of decisions is absorbed by increasing the constant in the quasipolynomial exponent. In particular the cubic logarithm in the analysis of \citet[Appendix~A.2]{HBD17} remains cubic in this passage. It is important here that the number of decisions depends on $t$ alone. Only the separate polynomial term pays for the cover and the recovery of its kernel. For the graph reduction we count requests for full stabilizers. If only a decision procedure is available, the extra decisions in this lemma must be charged inside each such request.

\subsection*{Intersection and agreement}

% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::def::intersection
\begin{definition}\label{def:presentations-intersection}
The \emph{internal coset intersection problem} $\CI(H)$ takes two right cosets $Az$ and $Bw$ of subgroups of $H$. It returns the empty answer if they are disjoint, and otherwise a representative $y$ in their intersection and compressed generators for $A\cap B$ on the given cover.
\end{definition}

Indeed, once $y$ is known, $Az=Ay$ and $Bw=By$, so that
\begin{equation}\label{eq:coset-intersection}
      Az\cap Bw=(A\cap B)y .
\end{equation}
The subgroup is part of the output. A program for the yes or no question alone would require an additional argument before it could be used here. For example, to impose agreement in just one projection we need the freedom to vary both lifts after that first test.

% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::lem::agreement
\begin{lemma}\label{lem:presentations-agreement}
Let $\pi_i:H_i\to Q$ be homomorphisms and let $A_i z_i$ be cosets in $H_i$ for $i=1,2$. One call to $\CI(Q)$ and polynomial work suffice to return, as an empty set or a coset in $H_1\times H_2$, all pairs $(x_1,x_2)$ in the specified cosets for which $\pi_1(x_1)=\pi_2(x_2)$.
\end{lemma}

\begin{proof}
Intersect $\pi_1(A_1)\pi_1(z_1)$ and $\pi_2(A_2)\pi_2(z_2)$ in $Q$. An empty answer excludes every pair. Otherwise write the answer as $Dw$, with $D=\pi_1(A_1)\cap\pi_2(A_2)$ by \eqref{eq:coset-intersection}. In each $A_i$ lift $w\pi_i(z_i)^{-1}$ to $a_i$ and put $w_i=a_i z_i$. Both $w_i$ have image $w$. Translating by this pair gives the answer
\begin{equation}\label{eq:paired-coset}
    \{(h_1,h_2)\in A_1\times A_2:\pi_1(h_1)=\pi_2(h_2)\}\,(w_1,w_2).
\end{equation}
Lift each generator of $D$ in both $A_i$ and record the resulting pair. Include also the kernels of the restricted maps in their separate coordinates. From any pair in the subgroup in \eqref{eq:paired-coset} we can remove a word in the paired lifts for its common image. The remainder belongs to the product of the two kernels. This proves generation. Lemmas~\ref{lem:presentations-sift} and~\ref{lem:presentations-maps} implement these operations on the disjoint union of the covers.
\end{proof}

Taking the two preimages of $Dw$ separately and then their direct product would be wrong. For example, if both maps are the identity on a nontrivial group and both input cosets are the whole group, that procedure returns the whole square. The answer in \eqref{eq:paired-coset} is the diagonal. The use of the same generator of $D$ for each pair of lifts is what imposes agreement.

\subsection*{A common permutation for a table}

A useful way to organize many constraints is to put a set of allowed maps at each possible source and target pair. For a string comparison the color decides whether to keep all maps between two positions or to discard them all. A more general comparison may retain only part of a transporter.

% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::def::table
\begin{definition}\label{def:presentations-table}
Let $H$ act on a finite set $\Lambda$. A \emph{compatible table} has an entry $T_{ij}\subseteq H$ for $i,j\in\Lambda$, either empty or a right coset, such that
\begin{equation}\label{eq:table-law}
  g\in T_{ij}\ \Longrightarrow\ i^g=j,\qquad
  T_{ij}T_{i'j}^{-1}T_{i'j'}\subseteq T_{ij'}
  \quad(i,i',j,j'\in\Lambda).
\end{equation}
Products and inverses of sets are taken elementwise. A \emph{solution} is an $h\in H$ with $h\in T_{i,i^h}$ for every $i$. The required output is the full set of solutions, in the form of Definition~\ref{def:presentations-presentation}.
\end{definition}

Read the second condition in \eqref{eq:table-law} along the path $i\to j\leftarrow i'\to j'$. For two strings $a,b$ on $\Lambda$, retain the entry $\{g\in H:i^g=j\}$ exactly when $a(i)=b(j)$, taking the empty set otherwise. If all three entries on the path are nonempty, their colors satisfy $a(i)=b(j)=a(i')=b(j')$. The product along the path sends $i$ to $j'$, so it belongs to the required entry. If any entry on the path is empty the inclusion is automatic. Formula \eqref{eq:transporter} gives the coset in every nonempty entry. The solutions are precisely the elements with $a^h=b$. For $a=b$ they form the string stabilizer.

% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::lem::solution_coset
\begin{lemma}\label{lem:presentations-solution-coset}
The solution set of a compatible table is empty or a right coset in $H$ for any action on $\Lambda$.
\end{lemma}

\begin{proof}
Let $S$ be the solution set. For $g,h,k\in S$ and a row $i$, put $j=i^g$, $i'=j^{h^{-1}}$ and $j'=(i')^k$. Then $g\in T_{ij}$, $h\in T_{i'j}$ and $k\in T_{i'j'}$. By \eqref{eq:table-law} their product $gh^{-1}k$ belongs to $T_{ij'}$, where $j'=i^{gh^{-1}k}$. As this holds in every row,
\begin{equation}\label{eq:ternary}
       SS^{-1}S\subseteq S .
\end{equation}
If $w\in S$, the set $Sw^{-1}$ contains the identity and is closed under taking the quotient of two elements. Indeed,
\begin{equation*}
     (gw^{-1})(hw^{-1})^{-1}=(gh^{-1}w)w^{-1}\in Sw^{-1}
     \qquad(g,h\in S).
\end{equation*}
Thus $Sw^{-1}$ is a subgroup and $S=(Sw^{-1})w$. This works for any nonempty set satisfying \eqref{eq:ternary}.
\end{proof}

Even when there is just one position the table may impose a genuine restriction. On a singleton all of $H$ acts trivially. A nonempty coset placed in the sole entry satisfies the compatibility law and is itself the answer. For a string on that position with the same source and target color, the answer would be all of $H$. This is the distinction between a condition on the induced permutations and a condition on the elements inducing them.

\subsection*{Restricting a set of answers}

% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::lem::cosets
\begin{lemma}\label{lem:presentations-cosets}
A compatible table can be restricted to a right coset and translated to a table in its subgroup using at most one internal intersection per entry and polynomial work. When the group permutes a partition of the positions, the sets of maps matching whole blocks form a compatible table on the blocks. A union of explicitly given cosets promised to be empty or a single coset can be combined in polynomial time.
\end{lemma}

\begin{proof}
For a restriction to $Bz$ write a candidate as $hz$ with $h\in B$. The target of $i$ under $h$ is the previous target acted on by $z^{-1}$, as in \eqref{eq:translate}. Thus on the same set of positions the new table in $B$ is
\begin{equation}\label{eq:restrict-table}
      T'_{ik}=(T_{i,k^z}\cap Bz)z^{-1}.
\end{equation}
An intersection of cosets is empty or a coset by \eqref{eq:coset-intersection}. The restricted entries still satisfy the rectangle condition because $(Bz)(Bz)^{-1}(Bz)=Bz$. In a product of three translated entries the two interior translations cancel. The result lies in the translated fourth entry. Membership in every required entry of \eqref{eq:restrict-table} is equivalent to $hz$ solving the original table. Each nonempty intersection supplies the needed generators and representative, so translating the output and compressing it are polynomial operations.

For blocks $P,Q$ use the entry
\begin{equation*}
      \{g\in H:P^g=Q,\ g\in T_{i,i^g}\ \text{for all }i\in P\}.
\end{equation*}
To check a rectangle of blocks, follow a point of the first source block through the first map, the inverse of the second and the third. The inverse takes the image point into the second source block because the second map sends that entire block bijectively onto the first target block. We can therefore apply \eqref{eq:table-law} to the three point entries. The product matches every point of the first block and takes that block onto the last target block. Using the same block entry three times gives \eqref{eq:ternary} for that entry, proving the coset assertion. A solution for all the blocks is exactly a solution for all the points. This argument concerns the form of a block entry. Finding it is itself a matching problem, whose cost must be counted.

For the union discard empty answers and return failure if none remain. Write the surviving cosets as $B_jz_j$ and choose $w$ among the $z_j$. If the union is a coset, its translate by $w^{-1}$ is a subgroup. This subgroup contains $z_jw^{-1}$ and all of $B_j$ for every $j$, the latter by removing $z_jw^{-1}$ from each translated coset. Conversely these elements generate a group containing every $B_jz_jw^{-1}$. Consequently the desired union is
\begin{equation*}
     \bigl\langle B_j,\ z_jw^{-1}\ \text{for all surviving }j\bigr\rangle w.
\end{equation*}
We use the generators of the $B_j$ in this expression and compress once more. The promise about the union is indispensable to the first inclusion.
\end{proof}

Two additional consequences of the full-preimage convention will be used repeatedly. Given $\phi:H\to Q$ and a nonempty coset $Bz$ contained in the image, $z$ and $B$ lie in the image. Lift $z$, lift generators of $B$, and adjoin the kernel to the latter list. This gives the full inverse image by \eqref{eq:full-preimage} applied to the map onto $\phi(H)$. When containment is unknown, the necessary intersection with $\phi(H)$ is a separate operation.

A \emph{section} of $H$ is a quotient $A/B$ with $B\trianglelefteq A\Le H$. To intersect two cosets in this section, take their full preimages in $A$, intersect in $H$ and project. This uses just one call to $\CI(H)$, since inverse images commute with intersection and the quotient map is onto. Likewise, suppose a coset in $(A/B)^2$ is to be intersected with the diagonal, the set of pairs with equal coordinates. Take its full preimage in $A^2$ and test the diagonal in $H^2$. Every equal pair in the quotient has a lift of the form $(x,x)$ in the full preimage, and every equal pair found upstairs projects to an equal pair. This last fact could fail for an arbitrarily chosen subset of the lifts. It is one reason for including the denominator in stored subgroups.
\fi

\section{Quotients and composition factors}\label{sec:quotients-and-composition-factors}
\ifoutline\else
The group generated at one layer of the graph may permute far more than $d$ points. There may be many vertices, each with its own set of new neighbors. The group at a single vertex only permutes at most $d$ new edges. We need a way to recognize this local restriction after taking products, passing to a subgroup and changing the set on which the group acts.

A group is \emph{simple} if it is nontrivial and has no proper nontrivial normal subgroup. A composition series of a finite group $H$ is a chain
\begin{equation}\label{eq:composition-chain}
     1=H_0\triangleleft H_1\triangleleft\cdots\triangleleft H_\ell=H,
\end{equation}
with each $H_{i-1}$ normal in $H_i$ and each quotient $H_i/H_{i-1}$ simple. These quotients are the composition factors, counted with multiplicity. Only normality in the next group is required. Choosing maximal proper normal subgroups successively gives a composition series, starting from the top. The trivial group has the empty list of factors. A simple abelian group is cyclic of prime order, since every subgroup is normal and every nonidentity element must generate the whole group.

For completeness, the factors are independent of the choices up to order and isomorphism. Here is the finite Jordan--Hölder argument. Use induction on $|H|$ and take two possible penultimate subgroups $M,N$. If they agree, induction there suffices. Otherwise $MN$ is a normal subgroup properly containing $M$, so it is $H$. With $J=M\cap N$ we have
\begin{equation*}
       M/J\simeq H/N,\qquad N/J\simeq H/M,
\end{equation*}
by restricting the two quotient maps. Both groups on the right are simple. A composition series of $J$ thus extends to one of $M$ and one of $N$ by a single step in each case. By induction these series have the same factors as the given series up to $M$ and $N$, respectively. On appending the final steps both lists consist of the factors of $J$, one copy of $H/M$ and one of $H/N$. This proves the assertion. In particular, for any normal subgroup, the factors below it and those of the quotient together give the factors of the group. To see this, lift a composition series of the quotient and insert a series of the normal subgroup underneath.

% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::def::composition
\begin{definition}\label{def:presentations-composition}
For an integer $d\Ge1$, let $\widehat\Gamma_d$ consist of the finite groups whose simple composition factors \emph{all} embed in $S_d$. For $\Gamma_d$ require this only of the \emph{nonabelian} composition factors.
\end{definition}

A cyclic group of prime order $p$ embeds in $S_d$ precisely when $p\Le d$. A $p$-cycle proves sufficiency, and a nonidentity permutation of order $p$ has a cycle of length $p$. Thus the hat imposes a restriction on primes even for abelian groups. On the other hand, no bound on the number of factors is imposed. Products of arbitrarily many groups of order two lie in $\widehat\Gamma_2$. This is consistent with the many independent choices in a binary tree.

% PP Pseudo-Proofs/references.md#references::ref::Luks
For the restriction on all composition factors, the following closure argument goes back to \citet[Section~3.1, Lemmas~3.1--3.3]{Luks82}. We include the variant for the nonabelian factors. The subgroup assertion calls for some care. A subgroup of $S_d$ already acts on $d$ points. A quotient need not inherit that action, since the denominator may move the points. For a simple quotient we can find a different action by looking at just one point stabilizer in a suitably chosen subgroup.

% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::lem::section
\begin{lemma}\label{lem:presentations-section}
Every simple section of $S_d$ embeds in $S_d$. Both $\Gamma_d$ and $\widehat\Gamma_d$ are closed under taking subgroups, quotients and extensions.
\end{lemma}

\begin{proof}
Let $T$ be a simple section of $S_d$. Among the subgroups of $S_d$ admitting a surjection onto $T$, choose one, say $J$, of least order and fix such a map $\phi$. Since $T$ is nontrivial, some point $x$ is moved by $J$. The subgroup $J_x$ is proper, so minimality gives $\phi(J_x)<T$. Moreover,
\begin{equation}\label{eq:simple-section-index}
  [T:\phi(J_x)]=[J:J_x\ker\phi]\Le[J:J_x]=|x^J|\Le d .
\end{equation}
Let $T$ act by right multiplication on the right cosets of $\phi(J_x)$. The kernel is normal in $T$ and lies in this proper subgroup, hence is trivial by simplicity. Add fixed points as needed to obtain the embedding.

Now let $A\Le H$. Intersect \eqref{eq:composition-chain} with $A$ and omit repeated terms. For each original link the inclusion of $A\cap H_i$ into $H_i$ induces an injection
\begin{equation}\label{eq:restricted-link}
    (A\cap H_i)/(A\cap H_{i-1})\ \hookrightarrow\ H_i/H_{i-1},
\end{equation}
since the map into $H_i/H_{i-1}$ has kernel exactly $A\cap H_{i-1}$. Refining this link gives simple sections of the old factor. For a factor embedded in $S_d$, the first part of the proof puts all these sections in $S_d$ as well. A cyclic factor of prime order contributes at most a copy of itself. Hence either restriction is inherited by $A$. The description of factors above and below a normal subgroup proves the quotient and extension assertions.
\end{proof}

In particular both classes are closed under sections and finite direct products. The proof of \eqref{eq:simple-section-index} is an existence argument. When constructing the graph queries we will need to know that the class restriction holds, and will not have to search over the subgroups $J$ in that proof.

For the group calculations it is useful to record separately the size of a largest nonabelian factor and the combined orders of all such factors. Two groups can have the same largest factor and quite different numbers of independent copies of it.

% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::def::parameters
\begin{definition}\label{def:presentations-parameters}
Let $\cT(H)$ be the \emph{multiset of nonabelian composition factors} of $H$. Put
\begin{equation}\label{eq:factor-parameters}
   \eta(H)=\max\bigl(\{2\}\cup\{\lceil\log |T|\rceil:T\in\cT(H)\}\bigr),
   \qquad
   \beta(H)=\prod_{T\in\cT(H)} |T| .
\end{equation}
An empty product is one. Write $\eta_d=\max(2,\lceil\log(d!)\rceil)$.
\end{definition}

For $N\trianglelefteq H$, the composition series through $N$ gives
\begin{equation*}
  \eta(H)=\max\{\eta(N),\eta(H/N)\},\qquad
  \beta(H)=\beta(N)\beta(H/N).
\end{equation*}
Both quantities in \eqref{eq:factor-parameters} can only decrease or stay the same on passing to a section. For a subgroup, the product of the orders of \emph{all} factors refining \eqref{eq:restricted-link} is the order of its source, hence at most $|H_i/H_{i-1}|$. If the old factor is abelian there are no new nonabelian factors in this link. For each nonabelian old factor, multiplying just the nonabelian orders therefore contributes at most its order to $\beta$, and no one new order exceeds it. This proves both monotonicity statements for subgroups. The formulas for a normal subgroup give them for quotients. Finally $H\in\Gamma_d$ implies $\eta(H)\Le\eta_d$ by the embedding requirement.

When $H$ is specified by a quotient $L/K$, it is $H$ whose factors are being restricted. For example $L=S_7\times S_2$ and $K=S_7\times1$ present a group of order two, although the order of the cover is divisible by seven. If all factors of the cover embedded in $S_2$, their orders would be powers of two, which is impossible. In the graph reduction the group will already be given on a faithful domain and the restriction will hold there.
\fi

\section{One layer of flags}\label{sec:one-layer-of-flags}
\ifoutline\else
Return to the problem of matching a prescribed vertex of one connected graph with a prescribed vertex of another. Take disjoint copies of the two graphs, even if they happen to have the same labels or the same edges. A bijection between the components carrying one root to the other is an isomorphism if and only if it and its inverse together define an automorphism of the union. More generally, any automorphism of the union exchanging the roots gives such a bijection by restriction. Indeed, it carries the set of all vertices reachable from the first root onto the set reachable from the second. This converts the search for a map between two components into a question about one group.

% PP Pseudo-Proofs/12_graph/1_main.md#12_graph/1_main::def::frontier
Let the two components have the same positive size, let $E$ denote the edge set of their disjoint union and let $R$ be the two-element set of roots. Color each vertex by its degree in the whole union, written $\deg x$. With distance measured from the nearer root, put
\begin{equation}\label{eq:layer-sets}
  X_i=\{x:\operatorname{dist}(x,R)\Le i\},\qquad
  Y_i=X_{i+1}\setminus X_i .
\end{equation}
Write $G_i$ for the full group of automorphisms of the graph induced on $X_i$ preserving these colors and stabilizing $R$ as a set. The word \emph{full} is important. An automorphism of the smaller graph can disappear when we enlarge the radius, as happens to $(a\,c)$ in Figure~\ref{fig:common-neighbor}. We retain all those permitted by the information up to the current radius.

A shortest path from a vertex of $X_i$ to $R$ stays in $X_i$. Hence distances to $R$ computed there are the original distances. In particular every member of $G_{i+1}$ preserves $X_i$ and $Y_i$ separately and restricts on $X_i$ to a member of $G_i$. For the computation in the other direction, assume we have generators of $G_i$. Each edge from an old vertex $a\in X_i$ to a vertex outside $X_i$ ends in $Y_i$, by the distance inequality for adjacent vertices. Make one \emph{flag} for each such incidence, and write
\begin{equation}\label{eq:flag-sets}
    F_i(a)=\{(a,y):y\in Y_i,\ \{a,y\}\in E\},\qquad
    F_i=\bigsqcup_{a\in X_i}F_i(a) .
\end{equation}
The size of each fiber is known before we identify any of the new endpoints. In fact
\begin{equation}\label{eq:flag-count}
    |F_i(a)|=\deg a-\deg_{X_i}a ,
\end{equation}
where the second degree counts neighbors within $X_i$. Both terms are invariant under $G_i$. It is for this identity that we retained the degree in the whole graph as a color.

\subsection*{The action before identifying equal endpoints}

Form a permutation group $W$ on the disjoint union of $X_i$ and the flags. It consists of the permutations which act on $X_i$ as some $g\in G_i$ and carry $F_i(a)$ onto $F_i(a^g)$ for every $a$. At this point we have imposed no consistency on the second endpoints of flags in different fibers. Equation~\eqref{eq:flag-count} ensures that every $g$ has a lift. Number each fiber in the order of its new vertex labels and let $\widetilde g$ preserve these numbers as it carries each fiber to its required target. This definition gives $\widetilde{gh}=\widetilde g\,\widetilde h$ because both sides take a numbered flag to the flag with the same number in the same final fiber.

Restriction onto $X_i$ maps $W$ onto $G_i$. Its kernel permutes each flag fiber independently and every choice of these permutations occurs. Thus we have an exact sequence
\begin{equation}\label{eq:flag-extension}
    1\longrightarrow\prod_{a\in X_i}\Sym(F_i(a))
        \longrightarrow W\longrightarrow G_i\longrightarrow 1.
\end{equation}
In particular we can generate $W$ by lifting the given generators and adding adjacent transpositions within the numbered fibers. To see that this suffices, follow any permutation in $W$ by the inverse of the numbered lift of its restriction. What remains lies in the displayed kernel. Empty fibers and singleton fibers require no extra generators.

Suppose $G_i\in\widehat\Gamma_D$ for $D$ as in \eqref{eq:working-degree}. We have $|F_i(a)|\Le\delta\Le D$, so every symmetric group in the product embeds in $S_D$. Lemma~\ref{lem:presentations-section}, first for these groups and their product and then for the extension \eqref{eq:flag-extension}, gives $W\in\widehat\Gamma_D$. There is no restriction on how many old vertices contribute fibers. The product is described by the separate generators just given, even when its order is exponential in the number of old vertices.

\subsection*{One string for the entire extension}

For $f=(a,y)$ and $g=(b,z)$ in $F_i$ write a single color at each ordered pair,
\begin{equation}\label{eq:flag-color}
  c_i(f,g)=\bigl([y=z],\ \deg y,\ [\{y,z\}\in E]\bigr).
\end{equation}
Brackets denote truth values. The domain is $F_i\times F_i$, including the diagonal. In this additional action of $W$ the same element permutes both coordinates. We still represent $W$ faithfully on $X_i\sqcup F_i$.

For a small example it suffices to draw one of the two components. Let $r$ have neighbors $a,b$, each adjacent to both $y$ and $z$, and include the edge $\{y,z\}$. These seven edges give the whole component. From radius one to radius two order the flags as
\begin{equation*}
   f_1=(a,y),\qquad f_2=(b,y),\qquad f_3=(a,z),\qquad f_4=(b,z).
\end{equation*}
The two degrees in the new layer are both three. In Figure~\ref{fig:flag-layer} we use the letter $\mathsf E$ in the matrix for the color $(1,3,0)$ of equal endpoints, and $\mathsf A$ for $(0,3,1)$, the color of distinct adjacent endpoints.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[font=\small,text=Ink,
   vertex/.style={circle,draw=Ink,fill=white,minimum size=15pt,inner sep=1pt,line width=.7pt},
   title/.style={font=\small\bfseries,text=Ink},
   yend/.style={circle,draw=Ink,fill=Accent!15,minimum size=13pt,inner sep=1pt},
   zend/.style={rectangle,draw=Ink,fill=white,minimum size=12pt,inner sep=1pt}]
 \node[title] at (1.7,2.6) {New layer};
 \node[title] at (6.5,2.6) {Split incidences};
 \node[title] at (11.7,2.6) {String on pairs};
 \draw[Accent,dashed] (2.47,-1.72)--(2.47,1.72);
 \node[vertex,fill=Ink,text=white] (r) at (0,0) {$r$};
 \node[vertex] (a) at (1.48,1.05) {$a$};
 \node[vertex] (b) at (1.48,-1.05) {$b$};
 \node[yend] (y) at (3.48,1.05) {$y$};
 \node[zend] (z) at (3.48,-1.05) {$z$};
 \draw[gi edge] (a)--(r)--(b) (a)--(y)--(b) (a)--(z)--(b) (y)--(z);
 \node[vertex] (aa) at (5.18,1.03) {$a$};
 \node[vertex] (bb) at (5.18,-1.03) {$b$};
 \foreach \i/\s/\t/\ypos/\style in {1/aa/y/1.51/yend,3/aa/z/.56/zend,2/bb/y/-.56/yend,4/bb/z/-1.51/zend}{
   \node[\style] (f\i) at (7.03,\ypos) {$\t$};
   \draw[gi edge] (\s)--node[midway,above,sloped,font=\footnotesize] {$f_{\i}$} (f\i);
 }
 \draw[Accent,line width=.8pt,{Stealth[length=3pt]}-{Stealth[length=3pt]}]
   (7.44,1.51) to[out=0,in=0,looseness=1.9] (7.44,.56);
 \node[font=\footnotesize,anchor=west] at (7.96,1.035) {$\alpha$};
 \begin{scope}[shift={(9.91,1.18)},x=.79cm,y=-.79cm]
   \foreach \i in {1,...,4}{
     \node at (\i-.5,-.48) {$f_{\i}$};
     \node at (-.51,\i-.5) {$f_{\i}$};
     \foreach \j in {1,...,4}{
       \pgfmathtruncatemacro{\same}{(\i<3)==(\j<3)}
       \ifnum\same=1
         \fill[Accent!17] (\j-1,\i-1) rectangle (\j,\i);
         \node at (\j-.5,\i-.5) {$\mathsf E$};
       \else
         \fill[black!3] (\j-1,\i-1) rectangle (\j,\i);
         \node at (\j-.5,\i-.5) {$\mathsf A$};
       \fi
     }
   }
   \foreach \i in {0,...,4}
     \draw[Ink!40,thin] (0,\i)--(4,\i) (\i,0)--(\i,4);
   \draw[gi edge] (2,0)--(2,4) (0,2)--(4,2);
 \end{scope}
\end{tikzpicture}
\space
  \caption{The four incidences at a new layer and the string on their ordered pairs. The dashed line separates the layers. Circles and squares in the middle panel distinguish the two endpoints. The arrow denotes the exchange $\alpha$ at $a$.}
  \label{fig:flag-layer}
\end{figure}

The transposition $\alpha=(f_1\ f_3)$ is allowed at $a$ in the product in \eqref{eq:flag-extension}. It sends the pair $(f_1,f_2)$ to $(f_3,f_2)$, turning an $\mathsf E$ into an $\mathsf A$. More generally each pair with one flag at $a$ and one at $b$ changes color. There are eight such ordered pairs, since either fiber may come first. Pairs within a single fiber keep their colors. The simultaneous exchange $(f_1\ f_3)(f_2\ f_4)$ preserves the matrix and interchanges $y$ with $z$. A choice which is impossible by itself at $a$ is therefore possible if accompanied by a particular choice at $b$.

When both components are present, the string also includes pairs of flags in different components. The two truth values for such a pair are both zero. This is part of the same definition \eqref{eq:flag-color}. No preliminary decision about which component goes to which is required.

% PP Pseudo-Proofs/12_graph/1_main.md#12_graph/1_main::lem::extension
\begin{lemma}\label{lem:flag-extension}
Assume $Y_i\ne\varnothing$ and $G_i\in\widehat\Gamma_D$. Let
\begin{equation}\label{eq:flag-stabilizer}
   \cS_i=\{w\in W:c_i(f^w,g^w)=c_i(f,g)
                     \text{ for all }f,g\in F_i\}.
\end{equation}
There is a natural isomorphism from $\cS_i$ onto $G_{i+1}$. Given compressed generators of $G_i$, one string stabilization in $W\in\widehat\Gamma_D$ returning compressed generators of $\cS_i$ on $X_i\sqcup F_i$, and polynomial work, suffice to obtain compressed generators of $G_{i+1}\in\widehat\Gamma_D$.
\end{lemma}

\begin{proof}
On the flags in \eqref{eq:flag-sets} write $p:F_i\to Y_i$ for the second endpoint map. It is onto, since a shortest path to a new vertex passes through an old neighbor. By the first coordinate of \eqref{eq:flag-color}, a permutation $w\in \cS_i$ preserves in both directions the equivalence relation $p(f)=p(g)$. Thus $w$ induces a permutation of $Y_i$ by
\begin{equation}\label{eq:descend-flags}
     p(f)^{\bar w}=p(f^w).
\end{equation}
It does not depend on the choice of $f$ and its inverse is the rule obtained from $w^{-1}$. On $X_i$ take $\bar w$ to agree with $w$. Applying the rule successively to two permutations shows that $w\mapsto\bar w$ is a homomorphism.

On the old vertices $\bar w$ belongs by restriction to $G_i$. On a new vertex $y$ take any flag $f$ with $p(f)=y$. The middle entry of the color at $(f,f)$ gives preservation of $\deg y$. For two new vertices take a flag at each. The last entry of the color on that pair gives preservation of adjacency and nonadjacency within $Y_i$. Finally, by the definition of $W$ and by \eqref{eq:descend-flags},
\begin{equation}\label{eq:flag-endpoints}
      (a,y)^w=(a^{\bar w},y^{\bar w})\qquad ((a,y)\in F_i).
\end{equation}
The crossing edges correspond bijectively to the flags. They are mapped onto themselves as a set, so no crossing nonedge can become an edge. Thus $\bar w$ preserves the entire induced graph, its colors and the root pair.

In the other direction, any $u\in G_{i+1}$ restricts to a member of $G_i$ because distances from $R$ in \eqref{eq:layer-sets} are preserved. Act on $X_i$ by this restriction and on each flag by $(a,y)\mapsto(a^u,y^u)$. The resulting permutation belongs to $W$ and preserves all three entries of \eqref{eq:flag-color}. It induces $u$ by \eqref{eq:descend-flags}. Conversely, lifting $\bar w$ by both endpoints recovers $w$ by \eqref{eq:flag-endpoints}. The two operations are inverse. Here simplicity of the graphs is used explicitly, since there is only one flag for a given pair of adjacent endpoints.

Equation~\eqref{eq:flag-extension} and Lemma~\ref{lem:presentations-section} give the class restriction for $W$ and hence for its subgroup $\cS_i$ and the isomorphic group $G_{i+1}$. To compute the generators on $X_{i+1}$, select one flag at each new vertex and apply \eqref{eq:descend-flags} to every returned generator. Their images generate the entire next group by surjectivity. Lifting, constructing the string, taking these images and compressing them by Lemma~\ref{lem:presentations-sift} are polynomial operations on the explicit arrays.
\end{proof}

\subsection*{Which kernel is retained?}

The isomorphism in Lemma~\ref{lem:flag-extension} concerns the subgroup of $W$ in \eqref{eq:flag-stabilizer}. It does not assert that $W$ acts faithfully on the string positions. For instance let a root have three children, two of them leaves and the third the parent of a further leaf. At radius one the two old leaves may be exchanged while every flag at the boundary is fixed. This exchange belongs to $G_2$ and has to survive the computation. On the set of flag pairs it induces the identity.

Let $\psi$ denote the action homomorphism of $W$ on $F_i^2$. If we perform a stabilization in the permutation image $\psi(W)$, and it returns a group $B$ there, the required answer is $\psi^{-1}(B)$. We can lift the returned generators and adjoin $\ker\psi$ by Lemma~\ref{lem:presentations-maps}. A further compression on $X_i\sqcup F_i$ restores the output bound \eqref{eq:reply-size}. The calculation can equally be done in $W$ from the outset, with the positions regarded as an additional action. There is no need to list the elements of either kernel.
\fi

\section{Components and their automorphisms}\label{sec:component-matching-and-witnesses}
\ifoutline\else
Suppose we have matched two connected components. We could remove them and go on looking for a match of the remainder. That would lose the exchanges between a component we have removed and one we have yet to see. Instead we keep one component of each type and record how to reach all its copies, including those on the same side of the comparison.

% PP Pseudo-Proofs/12_graph/1_main.md#12_graph/1_main::lem::root
\begin{lemma}\label{lem:root-trial}
For components of the same order $m\Ge1$ and prescribed roots we can find a rooted isomorphism or certify that none exists with at most $m-1$ string stabilizations in groups in $\widehat\Gamma_D$ and polynomial additional work. On two copies of one component $C$ rooted at the same vertex $x$ we can also obtain generators of $\Aut(C)_x$ within this allowance.
\end{lemma}

\begin{proof}
For a fixed choice of roots in two components of size $m\Ge1$, start with their two-element set $R$. There is no edge between the two roots. Thus $G_0$ is the full group on two points if the degrees are equal and is trivial otherwise. It belongs to $\widehat\Gamma_D$ because $D\Ge5$. If the degrees differ we may already reject this rooted comparison. Otherwise generate $G_0$ by the transposition, and for every nonempty new layer apply Lemma~\ref{lem:flag-extension} once. This maintains the entire group specified after \eqref{eq:layer-sets} and its class restriction. Every shortest path in a component of $m$ vertices has length at most $m-1$. Hence there are at most $m-1$ calls. The test for an empty next layer is a scan of the edges.

When both components have been exhausted, scan the returned generators for one which exchanges the two roots. If each generator fixes both roots, so does every word in them. Otherwise the restriction of a generator exchanging the roots gives a rooted isomorphism by preservation of paths. Conversely, any rooted isomorphism together with its inverse is an automorphism of the two components preserving the root set and all degree colors, so it lies in the last group. The generator test therefore decides the rooted question for \emph{every} generating list of that group. For $m=1$ the initial transposition suffices with no stabilization.

For the additional assertion compute the pointwise stabilizer of the two roots in the last group by Lemma~\ref{lem:presentations-sift}. Discarding the exchanging generators could lose products of two of them. Restrict the stabilizer generators to the first component, which they preserve by connectedness. They fix $x$ there, and every member of $\Aut(C)_x$ extends by the identity on the other copy. This proves equality.
\end{proof}

% PP Pseudo-Proofs/12_graph/1_main.md#12_graph/1_main::lem::connected
Fix $x$ and try every $y\in C$ as root of the second copy. A successful trial gives an automorphism $g_y$ with $x^{g_y}=y$ after we identify the copies. Take $g_x=1$ and retain the stabilizer from that trial. For any $\alpha\in\Aut(C)$ the trial with $y=x^\alpha$ succeeds and $\alpha g_y^{-1}$ fixes $x$. Thus \eqref{eq:transporter} gives
\begin{equation}\label{eq:root-cosets}
       \Aut(C)=\coprod_{y\text{ successful}}\Aut(C)_x g_y .
\end{equation}
The retained maps and the stabilizer generators suffice. On a five-vertex path, rooting at an end gives two successes and a trivial stabilizer. Rooting at the middle gives one success and a stabilizer of order two. Both choices recover the reversal. A single vertex needs no calls and admits only the identity.

% PP Pseudo-Proofs/12_graph/1_main.md#12_graph/1_main::lem::copies
\begin{lemma}\label{lem:equal-copies}
Suppose the components of one type in a graph are $C_1,\ldots,C_k$, with $k\Ge1$. Given maps $\tau_i:C\to C_i$ identifying them with a representative and generators of $\Aut(C)$, we can generate the group of their union in polynomial time in these data. Its order is $|\Aut(C)|^k k!$.
\end{lemma}

\begin{proof}
The action on the components has kernel consisting of the independent internal automorphisms. For each generator $a$ on $C$ use $\tau_i^{-1}a\tau_i$ on $C_i$ and the identity elsewhere. For each $i<k$ use $\tau_i^{-1}\tau_{i+1}$ from $C_i$ to $C_{i+1}$, its inverse on the return journey and the identity on the other components. No edge joins different components. Thus each exchange is an automorphism, and their images generate $S_k$ by adjacent transpositions. Given any automorphism, a word in these exchanges has the same permutation of components. Multiplying by its inverse leaves a member of the kernel. This proves both generation and the order formula. All these permutations are written by composition and inversion on the original vertices, even if $C$ was taken from a different graph.
\end{proof}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=1.5cm,y=1cm,font=\small,text=Ink,
   swap/.style={Accent,line width=.85pt,<->,>=Stealth,shorten <=3pt,shorten >=3pt}]
  \foreach \row/\name/\last in {0/G/2,-1.55/H/3} {
    \node at (-.6,\row) {$\name$};
    \foreach \i in {0,...,\last}{
      \draw[gi edge] (\i,\row)--({\i+.52},\row);
      \node[gi point] at (\i,\row) {};
      \node[gi point] at ({\i+.52},\row) {};
    }
  }
  \foreach \i in {4.5,5,5.5} \node[gi point] at (\i,0) {};
  \node[gi point] at (4.5,-1.55) {};
  \draw[swap] (0,0) to[bend left=78] (.52,0);
  \draw[swap] (1.26,.10) to[bend left=54] (2.26,.10);
  \draw[Accent,rounded corners=4pt,dashed] (2.80,-1.88) rectangle (3.72,-1.22);
  \draw[Ink!36] (4.02,.58)--(4.02,-1.99);
\end{tikzpicture}
\space
  \caption{A flip within one edge and an exchange of two edges. The last edge of $H$ has no partner in $G$. The isolated vertices also form a class of their own in each graph.}
  \label{fig:copies}
\end{figure}

Figure~\ref{fig:copies} shows two graphs on nine vertices. The first has three independent edges and three isolated vertices. The second has four edges and one isolated vertex. Their groups have orders $2^3\cdot3!\cdot3!=288$ and $2^4\cdot4!=384$, respectively. A discrepancy in the numbers of copies settles the comparison, but there is still work to do on both sides of it.

% PP Pseudo-Proofs/12_graph/1_main.md#12_graph/1_main::thm::flags
\begin{proposition}\label{prop:flags}
Let $\kappa(X)$ count all connected components of $X$, including the isolated vertices. The full answer \eqref{eq:graph-output} reduces deterministically to string stabilizations in groups in $\widehat\Gamma_D$, with $D$ as in \eqref{eq:working-degree}. The number of stabilizations is at most
\begin{equation}\label{eq:filter-count}
       2n\bigl(2n-\kappa(G)-\kappa(H)\bigr)\Le 4n^2.
\end{equation}
Each call returns compressed generators of the full stabilizer on the given faithful domain. Every request has length polynomial in $n+2$, and all work outside the requests is polynomial in $n+2$, with absolute exponents.
\end{proposition}

\begin{proof}
Find the components by following edges from the first unvisited vertex until no new vertex is reached and repeating. List the components of $G$ followed by those of $H$, remembering their origins. Take the first unclassified component $C$, root it at its least vertex $x$, and compute the generators in \eqref{eq:root-cosets}. For every other unclassified component of order $|C|$, try its possible roots in order up to the first success of Lemma~\ref{lem:root-trial}. These tests find every copy since an isomorphism must take $x$ somewhere. Save one map $\tau_i$ for each success and the identity for $C$. Mark this type classified and continue until the list is exhausted.

Apply Lemma~\ref{lem:equal-copies} separately to each side on which a type occurs. Extend the generators by the identity outside that type. Every automorphism preserves types and there are no edges between them, so we obtain both full groups. Compress the lists on $n$ vertices by Lemma~\ref{lem:presentations-sift}. Only the groups in the rooted calculations need belong to $\widehat\Gamma_D$. Already the permutations of the isolated vertices could give a symmetric group of arbitrarily large degree.

Unequal multiplicities for any type preclude an isomorphism. In this case return the negative answer with both lists. Otherwise pair the copies of each type in order and use $\tau_i^{-1}\tau_j$ on a source copy paired with a target copy $j$. The union of these maps is an isomorphism, describing all of them by \eqref{eq:all-graph-maps}. For $n=0$ there is no trial and the union is the empty bijection.

For each representative we try at most $2n$ roots, including the self trials. Each trial costs at most $|C|-1$ stabilizations. Summing this quantity over \emph{all} components on the two sides gives $2n-\kappa(G)-\kappa(H)$, which proves \eqref{eq:filter-count}. The number of trials, including those using no calls, is at most $4n^2$.

For a single nonempty layer the two components together contain at most $2n$ vertices and at most $n(n-1)$ edges. Each flag uses a different crossing edge. For the faithful degree $v$ and the number $t$ of string positions we consequently have
\begin{equation}\label{eq:flag-degrees}
     v=|X_i|+|F_i|\Le 2n+n(n-1),\qquad
     t=|F_i|^2\Le n^2(n-1)^2 .
\end{equation}
By \eqref{eq:flag-count} the number of extra adjacent transpositions is at most $|F_i|$. Lifting the compressed old list and forming the induced permutations on pairs uses polynomially many bits and operations. The entries of \eqref{eq:flag-color} have $O(\log(n+2))$ bits each. Compress the generators on the faithful domain, evaluating the actions on pairs for the retained generators. Each returned list has size bounded by \eqref{eq:reply-size}. After applying \eqref{eq:descend-flags}, compress the new list again on at most $2n$ vertices. These bounds hold afresh at every layer. In particular, the length of a list is bounded in terms of the current domain independently of the number of earlier calls. Together with the counts of trials and calls this proves the polynomial local bound.
\end{proof}

\subsection*{A comparison that fails at the last layer}

The two graphs in Figure~\ref{fig:eight-flags} agree in their degree counts even at each distance from the root. To construct the first graph, join a root $r$ to four vertices $a_0,\ldots,a_3$. Add a vertex $y_j$ adjacent to $a_j$ and $a_{j+1}$ for each $j$, taking subscripts modulo four. For the second graph start with the same star, with primed labels. This time give $y'_0,y'_1$ the same two neighbors $a'_0,a'_1$ and give $y'_2,y'_3$ the neighbors $a'_2,a'_3$. There are no further edges. The root is the unique vertex of degree four in each graph, so a single choice of target root matters.

\begin{figure}[htbp]
  \centering
  % The circles are at distance one from the omitted root, the squares at two.
\begin{tikzpicture}[font=\small,text=Ink,
   old/.style={circle,draw=Ink,fill=white,line width=.75pt,minimum size=17pt,inner sep=1pt},
   new/.style={rectangle,draw=Accent,fill=Accent!13,line width=.75pt,minimum size=15pt,inner sep=1pt}]
  \foreach \i in {0,1,2,3}{
    \node[old] (a\i) at ({90-90*\i}:1.59) {$a_{\i}$};
    \node[new] (y\i) at ({45-90*\i}:1.59) {$y_{\i}$};
  }
  \foreach \i/\j in {0/1,1/2,2/3,3/0}
     \draw[gi edge] (a\i)--(y\i)--(a\j);
  \foreach \shift/\i/\j in {5.1/0/1,8.85/2/3}{
    \begin{scope}[xshift=\shift cm]
      \node[old] (p) at (-1.05,1.05) {$a'_{\i}$};
      \node[new] (q) at ( 1.05,1.05) {$y'_{\i}$};
      \node[old] (s) at ( 1.05,-1.05) {$a'_{\j}$};
      \node[new] (t) at (-1.05,-1.05) {$y'_{\j}$};
      \draw[gi edge] (p)--(q)--(s)--(t)--(p);
    \end{scope}
  }
  \draw[thin,Ink!42] (2.84,-1.6)--(2.84,1.6);
\end{tikzpicture}
\space
  \caption{The two graphs with their roots removed. Restore a root on each side of the vertical line by joining it to the four circles on that side. The squares form the last layer.}
  \label{fig:eight-flags}
\end{figure}

At radius one the two stars may be exchanged and their leaves permuted freely. There are $2(4!)^2$ elements in $G_1$. Each of the eight leaves has two flags, so \eqref{eq:flag-extension} gives $2(4!)^2\,2^8$ possibilities before the string test. The last two entries of \eqref{eq:flag-color} are constant, equal to $2$ and $0$. Only equality of endpoints can prevent the exchange.

Identify the flags in each equality class. An exchange would now carry the eight-cycle on the left onto the two four-cycles on the right, which is impossible by connectedness. We can even count what survives. On the left the image of $a_0$ has four choices and the image of its neighbor $y_0$ has two. These determine the rest of the cycle in order, and all eight choices work. On the right we may exchange the two cycles and, within each, independently permute the two circles and the two squares. This gives $2\cdot4^2=32$ choices. By Lemma~\ref{lem:flag-extension} the stabilizer has order $8\cdot32=256$. Every one of these maps fixes both roots.

Now compare the first graph with a second copy of itself. There are $8^2$ ways to fix the roots and act on the two copies. One particular exchange, taking each label to its copy, carries this subgroup onto the set of all exchanges by right multiplication. Thus the final group has order $2\cdot8^2=128$. The positive instance has the smaller group. What decides the comparison is its action on the two roots.

\subsection*{The remaining group problem}

Each request of Proposition~\ref{prop:flags} can be passed to an algorithm for compatible tables. To see how, return to the four flags of Figure~\ref{fig:flag-layer}. Consider the row indexed by the ordered pair $(f_1,f_2)$. The column $(f_3,f_2)$ is reachable by the exchange at $a$ alone, but we must erase the entry because the color changes. The column $(f_3,f_4)$ is reachable by the simultaneous exchange at $a$ and $b$, and here the color agrees. We retain every element of $W$ taking the row to this column. Other rows will impose their own conditions on those elements.

There is one economy in writing the table. In a given row every retained entry is a translate of the same subgroup, so we can store its generators just once. We count the resulting bits to make explicit the size of the problem handed to the group algorithm.

% PP Pseudo-Proofs/12_graph/1_main.md#12_graph/1_main::lem::service
\begin{lemma}\label{lem:flag-table}
For every request of Proposition~\ref{prop:flags} one can construct, in polynomial time, a compatible table in the same group $W$ with solution set $\cS_i$ and with an explicit representation of length $O((n+2)^{10}\log(n+2))$ bits. The construction requires no restriction on the kernel of the action on positions.
\end{lemma}

\begin{proof}
Let $\Lambda=F_i^2$, with $v$ and $t$ as in \eqref{eq:flag-degrees}. For each position $p\in\Lambda$ compute the stabilizer $W_p$ in $W$ and the orbit of $p$. For $q$ in that orbit find one $z_{pq}\in W$ carrying $p$ to $q$. The orbit traversal of Section~\ref{sec:orbits-and-transporters} gives the representatives, and Lemma~\ref{lem:presentations-sift} on the disjoint union of the faithful and position domains gives the stabilizer. Project the resulting generators back to the faithful domain and compress there. The table is
\begin{equation}\label{eq:flag-table}
   T_{pq}=
   \begin{cases}
      W_pz_{pq},& q\in p^W\ \text{and}\ c_i(p)=c_i(q),\\
      \varnothing,&\text{otherwise}.
   \end{cases}
\end{equation}
Here $c_i(p)$ denotes the color of the ordered pair $p$. This is the string case of \eqref{eq:table-law}. For each $w\in W$ and each row $p$, the entry at $q=p^w$ contains $w$ precisely when the two colors agree. Thus the solutions are exactly the elements of \eqref{eq:flag-stabilizer}. In particular they include the kernel of the action on $\Lambda$.

Store the generators of $W_p$ once per row of \eqref{eq:flag-table}. With at most $(v+1)^2$ permutations per row and at most one representative per entry, the row lists and entries have at most $O(t(v+1)^3+t^2(v+1))$ indices and flags. The ambient generators also give their permutations of the $t$ positions. Including these and the domain specifications, the length in bits is at most
\begin{equation}\label{eq:graph-record}
  O\Bigl(\bigl(t(v+1)^3+t^2(v+1)+(v+1)^2(v+t+1)\bigr)\log(n+2)\Bigr).
\end{equation}
Indeed each index uses $O(\log(n+2))$ bits by \eqref{eq:flag-degrees}, even if it refers to a location in the representation just described. The two leading terms there have respective degrees at most $4+3\cdot2$ and $2\cdot4+2$ in $n+2$. This proves the claimed bound. The orbit, lifting and compression routines have polynomial cost for every row, and writing all $t^2$ entries does also.
\end{proof}

The tenth power here is a storage bound for a convenient representation. The important point is that its exponent is fixed before the graphs are given. We can now separate the cost of the graph construction from the dependence on the degree in the table algorithm.

\begin{proposition}\label{prop:graph-transfer}
Let $f$ be a nondecreasing computable function on the nonnegative integers with positive integer values. Suppose a single deterministic procedure, given $D\Ge5$, solves compatible tables on explicit actions of faithfully presented groups in $\widehat\Gamma_D$. Suppose it returns the empty answer or the full coset, compressed on the given faithful domain, using at most $f(D)N^b$ charged operations for an absolute $b\Ge0$. Here $N\Ge16$ is the explicit input size including the permutation degrees and the parameter. Then the graph problem with witness and generators as in \eqref{eq:graph-output} has a deterministic bound
\begin{equation}\label{eq:graph-transfer}
       T(n,d)\Le C f\bigl(\max(5,d)\bigr)^e(n+2)^k,
\end{equation}
for absolute constants $C,e,k$ independent of $n,d$. It suffices to solve the tables of Lemma~\ref{lem:flag-table}.
\end{proposition}

\begin{proof}
Decode the input and form $D$ by Lemma~\ref{lem:padding}. In the graph requests $D\Le n+5$, so even a unary field for $D$ has polynomial length. Apply Lemma~\ref{lem:flag-table} at each stabilization. The identity solves the table, so its answer coset is a subgroup. More explicitly, if a coset $Bz$ contains $1$, then $z\in B$ and $Bz=B$. Thus the subgroup generators returned with any representative are precisely generators of $\cS_i$. No further search for a representative fixing the string is needed.

By \eqref{eq:graph-record} and \eqref{eq:flag-degrees}, all request sizes are at most $(n+2)^r$ for a fixed integer $r$ large enough. Let $P(n+2)$ be a fixed polynomial covering the outer work, the construction of the tables, reading the replies, and recovery and encoding of the output. The calculation of Proposition~\ref{prop:flags} works for any valid compressed lists returned. We can therefore substitute the procedure on the actual requests using \eqref{eq:solved-requests}. The resulting cost before the final simulation is bounded by
\begin{equation*}
     P(n+2)+4n^2 f(D)(n+2)^{rb}.
\end{equation*}
All requests are resolved. Apply Lemma~\ref{lem:realization} once. Since $f(D)\Ge1$ and $D\Le\max(5,d)$, its fixed polynomial overhead gives \eqref{eq:graph-transfer}.
\end{proof}

The monotonicity convention costs nothing for fixed-parameter tractability. Given a computable bound $g$, one can take $f(D)=\max\{1,g(0),\ldots,g(D)\}$ for integer-valued $g$. This maximum is used only in the estimate. In particular, \eqref{eq:graph-transfer} would already give \eqref{eq:fpt} without an explicit formula for $f$.

For the three applications of \eqref{eq:graph-transfer}, write a bound on the cost of a table in the form $2^{O(g(D))}N^{O(1)}$. In the order in which we shall prove them the possible values are
\begin{equation*}
         g(D)=D\log(D+2),\qquad D,\qquad \lceil\log(D+2)\rceil^2 .
\end{equation*}
Each admits a nondecreasing integer majorant for the time factor of the same asymptotic form. Taking the fixed power in \eqref{eq:graph-transfer} multiplies its logarithm by a constant. By \eqref{eq:padding-factor} we may then use $d$ in place of $D$ with an absolute front constant. The program receives neither a degree promise nor a table of allowances for the three computations.

The task that remains is to find all simultaneous matches in a compatible table, or to certify that none exist. For a table obtained from the graph, exhibiting one solution would tell us nothing, since the identity is available before we start. The information we need is which other permutations survive with it. In Figure~\ref{fig:common-neighbor} the equality test on the two flags ending at $x$ detects the pair $\{a,b\}$. Their exchange survives to the end, and it is one of the maps the answer must let us recover.

\fi

\ifpartone\else
\ifoutline\else\addtocontents{toc}{\protect\NextContentsPage}\fi
\part{Groups, algebras and tables}\label{part:tools}
\chapter{Finite simple groups and effective quotients}\label{ch:finite-groups}
\ifoutline\else
The degree bound now limits the simple factors of a permutation group. We study the relations between these factors, the estimates supplied by the classification of finite simple groups, and the calculations we can perform in a quotient without listing its elements.
\fi

\section{Minimal normal subgroups}\label{sec:minimal-normal-subgroups}
\ifoutline\else
Let $T$ be a nonabelian simple group. An observer seeing one coordinate cannot distinguish the two subgroups
\begin{equation}\label{eq:two-copies}
       T\times T,\qquad \{(t,t):t\in T\}.
\end{equation}
Both show the whole of $T$. Fixing the first coordinate leaves $|T|$ choices in the product and only one in the diagonal. We saw this distinction for $S_2$ in Figure~\ref{fig:flag-layer}. The independent flag permutations at two old vertices in \eqref{eq:flag-extension} gave four choices. Requiring both lists to describe the same new vertices left two. For nonabelian simple groups the example has a strong converse. In any number of coordinates, copies and independent choices account for \emph{all} subgroups with full projections.

Why expect to meet \eqref{eq:two-copies} in a general group? A composition series has simple quotients, but conjugation can move its intermediate subgroups. Requiring every step to be invariant under the whole group changes the shape of the quotients in a controlled way.

\begin{definition}\label{def:chief}
A \emph{minimal normal subgroup} of $H$ is a nonidentity normal subgroup containing no smaller nonidentity subgroup normal in $H$. A \emph{chief series} of $H$ is a chain of normal subgroups of $H$
\begin{equation*}
      1=H_0<H_1<\cdots<H_\ell=H,
\end{equation*}
in which $H_i/H_{i-1}$ is minimal normal in $H/H_{i-1}$. These quotients are the \emph{chief factors}. The subgroup generated by all minimal normal subgroups of $H$ is its \emph{socle} $\soc(H)$.
\end{definition}

A finite group has a chief series, by successively inserting normal subgroups until no further insertion is possible. A chief factor may have many proper normal subgroups of its own. For example, interchange of the coordinates normalizes $T^2$ and exchanges its two simple factors. In the group generated by $T^2$ and this interchange neither coordinate group is normal. The full product is minimal normal, as the following argument will also show.

\begin{lemma}\label{lem:chief-shape}
Every minimal normal subgroup $M$ of a finite group $H$ is either an elementary abelian group, irreducible under conjugation over its prime field, or a direct product of isomorphic nonabelian simple groups. In the second case conjugation by $H$ permutes the simple direct factors transitively.
\end{lemma}

\begin{proof}
Two distinct minimal normal subgroups of a group intersect trivially. They commute, since the commutator $[a,b]=a^{-1}b^{-1}ab$ of elements of two normal subgroups belongs to their intersection. Apply this observation inside $M$. Choose a minimal normal subgroup $S$ of $M$. Its $H$-conjugates are again minimal normal in $M$ and together generate a nontrivial normal subgroup of $H$ contained in $M$, hence all of $M$.

Adjoin conjugates one by one, omitting each that is already contained in the product so far. Its intersection with that product, being normal in $M$, is otherwise trivial. As it commutes with the preceding factors, each adjunction gives an internal direct product. Now every normal subgroup of $S$ is normal in this direct product, so minimality in $M$ makes $S$ simple. If it is cyclic of prime order $p$, the product is a vector space over $\F_p$. A conjugation-invariant subspace would be normal in $H$, proving irreducibility.

For nonabelian $S$, every normal subgroup of $S^r$ is the product of some of the factors. Indeed, if it projects nontrivially to $S_i$, the projection is normal and hence full. Commuting with elements supported in $S_i$ puts $[S_i,S_i]=S_i$ into the subgroup. Here the derived group is the whole simple group since it is normal and nontrivial. This proves the assertion about normal subgroups and identifies the factors intrinsically as the minimal normal subgroups of $M$. A proper nonempty orbit of factors under $H$ would give a proper nontrivial normal subgroup of $H$ inside $M$.
\end{proof}

A group equal to its derived group is called \emph{perfect}. The feature we need from perfectness concerns several homomorphisms on the same group. If each of their kernels separately leaves us all the choices in a simple quotient, can we still make these choices after imposing every kernel condition at once?

% PP Pseudo-Proofs/2_groups/2_sections.md#2_groups/2_sections::lem::normal_images
\begin{lemma}\label{lem:perfect-image}
Let $f:J\to T$ be onto a perfect group. If each member of a finite family of normal subgroups of $J$ maps onto $T$, so does their intersection. In particular a surjection from a subgroup of a finite direct product onto a nonabelian simple group factors through one of the coordinate projections.
\end{lemma}

\begin{proof}
For two of the subgroups $A,B$ we have
\begin{equation*}
     T=[f(A),f(B)]=f([A,B])\Le f(A\cap B).
\end{equation*}
Iterate this argument, starting with $J$ for the empty family. For the second assertion take the kernels of the projections restricted to $J$. Their intersection is trivial. At least one kernel therefore has proper image, which must be trivial by normality and simplicity. Projection on that coordinate loses no information about $f$.
\end{proof}

% PP Pseudo-Proofs/2_groups/2_sections.md#2_groups/2_sections::lem::diagonals
\begin{proposition}\label{prop:diagonals}
Let $I$ be finite and let $D\Le\prod_{i\in I}T_i$, where the $T_i$ are finite nonabelian simple groups. If every projection is onto, $I$ has a partition into parts on each of which the coordinates are identified by isomorphisms. The choices on different parts are independent.

If all $T_i$ are isomorphic to $T$ and only some projections are full, the projection onto all the full coordinates splits off from the projection onto the remaining ones. A product with full simple projections also splits off from an additional abelian projection, without the equal-type hypothesis.
\end{proposition}

\begin{proof}
A subgroup with every coordinate projection onto is called a \emph{subdirect product}. Project away its last coordinate and write $A$ for the image. The kernel, viewed in the last simple group, is normal there by surjectivity. A full kernel adds one independent factor. A trivial kernel expresses the last coordinate as an epimorphism from $A$. By induction $A$ is a direct product of simple groups, one for each part already formed. By Lemma~\ref{lem:perfect-image} the epimorphism factors through projection onto one of these groups. The remaining map is an isomorphism by simplicity, so we adjoin the last coordinate to the corresponding part. The empty product starts the induction. We call a part with these identifications a \emph{diagonal}, allowing different names for the elements in its different copies.

For the splitting assertions divide the coordinates into two sets with images $A$ and $B$. Define
\begin{equation}\label{eq:common-quotient}
     A_0=\{a:(a,1)\in D\},\qquad B_0=\{b:(1,b)\in D\}.
\end{equation}
Conjugating pairs shows that $A_0\trianglelefteq A$ and $B_0\trianglelefteq B$. A pair $(a,b)\in D$ identifies $A_0a$ with $B_0b$. Indeed two pairs agree modulo $A_0$ in the first coordinate exactly when they agree modulo $B_0$ in the second. Multiplication of pairs now gives $A/A_0\simeq B/B_0$. With no common nontrivial quotient, $D$ contains both factors.

Take $A$ to be the product of diagonals on the full coordinates. In the equal-type case every nonidentity quotient of $A$ has a factor $T$ by the normal subgroup description in Lemma~\ref{lem:chief-shape}. In $B$ successively set the remaining coordinates equal to the identity. Each link of this series embeds in a proper subgroup of $T$, so its order is too small to have $T$ as a composition factor. Thus the common quotient defined by \eqref{eq:common-quotient} is trivial. When $B$ is abelian the same conclusion follows since $A$ is perfect.
\end{proof}

When $T$ is abelian, even three coordinates can defeat the description. The solutions to $x+y+z=0$ in $\F_p^3$ project onto every pair of coordinates, although only two entries are free. This is one reason the algorithm will have to solve linear equations as well as recognize diagonals.

% PP Pseudo-Proofs/2_groups/5_compact.md#2_groups/5_compact::def::minimum
For a nonabelian simple group $T$ let
\begin{equation}\label{eq:min-index}
      \mu(T)=\min_{J<T}[T:J].
\end{equation}
The action on the right cosets of a subgroup attaining the minimum is faithful, since its kernel is normal and lies in the proper subgroup. It is primitive, since a block containing the identity coset would give an intermediate subgroup by taking its setwise stabilizer. Indeed that stabilizer contains $J$ and acts transitively on the block. Conversely any nontrivial permutation action of $T$ has a moved point. The orbit of that point has size at least $\mu(T)$. Thus $\mu(T)$ is also the smallest faithful permutation degree.

% PP Pseudo-Proofs/2_groups/2_sections.md#2_groups/2_sections::lem::transitive_product
\begin{lemma}\label{lem:product-point}
Suppose $M=T_1\times\cdots\times T_r\simeq T^r$ acts faithfully and transitively on $b$ points. For a point $x$, every diagonal of full projections of $M_x$ has width at least two, and
\begin{equation}\label{eq:factor-count}
                  2^r\Le b,\qquad \mu(T)^{r/2}\Le b .
\end{equation}
If an overgroup normalizes $M$ and acts transitively on its factors, $M_x$ has all projections full or all proper.
\end{lemma}

\begin{proof}
A factor contained in $M_x$ would fix $x^M$ pointwise by normality. Proposition~\ref{prop:diagonals} therefore excludes a singleton among the full projections. Each proper projection contributes at least $\mu(T)$ to the index $[M:M_x]$, even when the proper projections are dependent. A diagonal of width $w\Ge2$ contributes $|T|^{w-1}$, at least both $2^w$ and $\mu(T)^{w/2}$, since $|T|\Ge4$ and $w-1\Ge w/2$. Multiplying gives \eqref{eq:factor-count}. For the last assertion write the overgroup as $H_xM$, using transitivity of $M$. The elements of $M$ fix the factor indices. Thus $H_x$ is still transitive on them and normalizes $M_x$, so fullness is the same at every index.
\end{proof}

In \eqref{eq:two-copies} one can see the cost of a diagonal without computing an index. On the set $T$ let $(a,b)$ send $z$ to $a^{-1}zb$. This is a right action, transitive by the second coordinate. The stabilizer of $1$ is the diagonal. The kernel consists of pairs $(a,a)$ with $a$ central, hence is trivial. Two factors have used just $|T|$ points. We shall need to remember the possibility that they have used those points together.
\fi

\section{The classification theorem}\label{sec:the-classification-theorem}
\ifoutline\else
The small number in the graph problem is the size of a neighborhood. The simple groups encountered in the calculation can be much larger. Even $A_d$, which acts on just such a neighborhood, has order $d!/2$. To decide which objects we can afford to write out, it is useful to have the entire list of simple groups in view.

Write $q$ for a prime power. The determinant-one matrices over $\F_q$ form $\SL_m(q)$. Every nonzero scalar matrix preserves each one-dimensional subspace setwise. Conversely a matrix preserving all such subspaces sends each basis vector to a multiple of itself, and applying it to the sums of pairs of basis vectors shows that all the multiples agree. Thus the action on projective points has kernel the scalar matrices in $\SL_m(q)$. These matrices form the center, since a central matrix must commute with every $I+E_{ij}$ for $i\ne j$, where $E_{ij}$ has a single $1$ in position $(i,j)$ and zeros elsewhere. Factoring out the center gives
\begin{equation}\label{eq:psl}
     \PSL_m(q)=\SL_m(q)/\{\lambda I:\lambda\in\F_q^\times,\ \lambda^m=1\}.
\end{equation}
The letters in this action are the $(q^m-1)/(q-1)$ lines. For $m=2$ they form a projective line with $q+1$ points, one for each slope and one more for the vertical direction.

The other classical families arise by preserving a form. The unitary groups use a nondegenerate Hermitian form over $\F_{q^2}$ with involution $a\mapsto a^q$, the symplectic groups a nondegenerate alternating bilinear form, and the orthogonal groups a nonsingular quadratic form. For the unitary groups take the determinant-one subgroup. In the orthogonal notation $\Omega$ denotes the derived subgroup of the full isometry group in the dimensions in the table. In dimension $2r$ the signs $+$ and $-$ give maximal totally singular subspaces of dimensions $r$ and $r-1$, respectively. The prefix $\mathrm P$ takes the image modulo scalar matrices. These conventions select the simple group from among several related matrix groups.

The exceptional families can likewise be specified using the root system of an algebraic group and a map defining its finite group of fixed points. In the untwisted case this map is the usual field Frobenius in split coordinates. A diagram symmetry combined with Frobenius gives the twisted types $^2E_6$ and $^3D_4$. The Suzuki and Ree families use exceptional endomorphisms in characteristics two and three. The superscript is part of the type, and the allowed field sizes in these families are important. We use the conventional simple versions, taking derived groups and removing centers as appropriate. For the constructions and the statement of the classification see \citet[Chapters~1--5]{Wilson09}.

\begin{table}[tbp]
\centering\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}l l X@{}}
\toprule
Family & Simple groups & Parameters \\
\midrule
Cyclic & $C_p$ & $p$ prime \\
Alternating & $A_j$ & $j\Ge5$ \\
\midrule
Linear & $\PSL_m(q)$ & $m\Ge2$, except $(2,2),(2,3)$ \\
Unitary & $\PSU_m(q)$ & $m\Ge3$, except $(3,2)$ \\
Symplectic & $\mathrm{PSp}_{2r}(q)$ & $r\Ge2$, except $(r,q)=(2,2)$ \\
Odd orthogonal & $\mathrm P\Omega_{2r+1}(q)$ & $r\Ge3$, $q$ odd \\
Even orthogonal & $\mathrm P\Omega_{2r}^{\pm}(q)$ & $r\Ge4$, either sign \\
\midrule
Exceptional & $G_2(q)$ & $q\Ge3$ \\
 & $F_4(q),E_6(q),E_7(q),E_8(q)$ & all $q$ \\
 & $^2E_6(q),{}^3D_4(q)$ & all $q$ \\
Suzuki and Ree & $^2B_2(q),{}^2F_4(q)$ & $q=2^{2a+1}$, $a\Ge1$ \\
 & $^2G_2(q)$ & $q=3^{2a+1}$, $a\Ge1$ \\
Tits & $^2F_4(2)'$ & derived subgroup at $q=2$ \\
\midrule
Sporadic & 26 sporadic simple groups & no parameters \\
\bottomrule
\end{tabularx}
\caption{The finite simple groups, allowing isomorphic entries. In the first two classical rows the excluded pair is $(m,q)$. A field parameter with no further restriction runs over all prime powers.}
\label{tab:cfsg}
\end{table}

% PP Pseudo-Proofs/references.md#references::ref::Guo
% PP Pseudo-Proofs/references.md#references::ref::DKST
% PP Pseudo-Proofs/2_groups/2_sections.md#2_groups/2_sections::lem::outer
\begin{proposition}[Classification of finite simple groups]\label{prop:cfsg}
Up to isomorphism every finite simple group occurs in Table~\ref{tab:cfsg}, and all the indicated groups are simple. In the last row we use the names
\begin{equation}\label{eq:sporadic}
\begin{gathered}
 M_{11},\,M_{12},\,M_{22},\,M_{23},\,M_{24},\qquad
 J_1,\,J_2,\,J_3,\,J_4,\qquad
 \mathrm{Co}_1,\,\mathrm{Co}_2,\,\mathrm{Co}_3,\\
 \mathrm{Fi}_{22},\,\mathrm{Fi}_{23},\,\mathrm{Fi}_{24}',\qquad
 \mathrm{HS},\,\mathrm{McL},\,\mathrm{He},\,\mathrm{Ru},\,\mathrm{Suz},\,\mathrm{O'N},\\
 \mathrm{HN},\,\mathrm{Ly},\,\mathrm{Th},\,\mathbb B,\,\mathbb M .
\end{gathered}
\end{equation}
\end{proposition}

We use this classification as an external theorem. Table~\ref{tab:cfsg} follows the standard list in \citet[Chapter~1]{Wilson09}, with the Tits group on a separate line and the names in \eqref{eq:sporadic} as in the \emph{Atlas} \citep{Atlas85}. The group $\mathrm{Suz}$ is the sporadic Suzuki group. The infinite Suzuki family occurs several lines above it. At $q=2$ the group $^2F_4(2)$ has a simple derived subgroup of index two. That subgroup must be included separately. Some other small parameters give familiar names on taking a derived subgroup, for example $\mathrm{Sp}_4(2)'\simeq A_6$, $G_2(2)'\simeq\PSU_3(3)$ and $^2G_2(3)'\simeq\PSL_2(8)$.

It is worth following one coincidence in the table through the action \eqref{eq:psl}. For $q$ even the only scalar of determinant one in $\SL_2(q)$ is the identity. The first row can be any nonzero vector and the determinant condition leaves $q$ choices for the second. For $q=4$ the resulting faithful group of degree five has order $15\cdot4=60$. It has index two in $S_5$ and hence is $A_5$, since the transpositions are conjugate and generate $S_5$. The same abstract group occurs as $\PSL_2(5)$, acting on six points. Thus recognition of the abstract group does not even determine how many letters we started with.

The other familiar overlaps include
\begin{equation}\label{eq:overlaps}
  \PSL_2(9)\simeq A_6,\quad \PSL_4(2)\simeq A_8,\quad
  \PSL_3(2)\simeq\PSL_2(7),\quad \PSU_4(2)\simeq\mathrm{PSp}_4(3).
\end{equation}
In even characteristic the odd-dimensional orthogonal family repeats the symplectic family, which accounts for the parity restriction in the table. These identifications and the small parameters are discussed in \citet[Chapters~2--4]{Wilson09}. We test for alternating type up to isomorphism, so in particular a group recognized as $\PSL_4(2)$ qualifies as $A_8$. On the other hand equality of orders alone is inconclusive. Both $A_8$ and $\PSL_3(4)$ have order $20160$ and they are not isomorphic \citep{Atlas85}.

There is a second issue beyond the choice of an action of $T$. A calculation with a normal subgroup $T$ must represent conjugation by elements outside it. Even when $T$ acts faithfully on a short list of points, an automorphism can carry a point stabilizer to a subgroup in a different conjugacy class. We therefore turn to actions that accommodate all automorphisms at once.
\fi

\section{Automorphisms and faithful actions}\label{sec:automorphisms-and-faithful-actions}
\ifoutline\else
For $t\in T$ conjugation sends $u$ to $u^t=t^{-1}ut$. These maps form the normal subgroup $\Inn(T)$ of $\Aut(T)$, and the kernel of $t\mapsto(u\mapsto u^t)$ is $Z(T)$, the center. If $T$ is nonabelian simple this center is trivial. Thus we can identify $T$ with the inner automorphisms and measure the remaining freedom by
\begin{equation*}
             \Out(T)=\Aut(T)/\Inn(T).
\end{equation*}
A group is \emph{solvable} if its derived series $D^{(0)}=D$, $D^{(i+1)}=[D^{(i)},D^{(i)}]$ reaches the identity. The least such index is its derived length. Subgroups and quotients inherit the same upper bound. In an extension the two lengths add as upper bounds, since the derived series first enters the kernel and then continues inside it. In particular, a finite group is solvable exactly when all its composition factors are cyclic of prime order.

% PP Pseudo-Proofs/2_groups/2_sections.md#2_groups/2_sections::lem::outer
\begin{lemma}\label{lem:outer}
For a nonabelian finite simple group $T$ the group $\Out(T)$ has derived length at most four. Moreover $T$ is generated by two elements, so that
\begin{equation}\label{eq:automorphism-order}
                   |\Aut(T)|\Le |T|^2 .
\end{equation}
For $j\Ge7$ conjugation gives an isomorphism $S_j\to\Aut(A_j)$.
\end{lemma}

\begin{proof}
For the first assertion use the bound three recorded by \citet[Theorem~A.5]{BT26} for the alternating groups of degree at least five and the finite simple groups of Lie type. For the sporadic groups and the Tits group the outer group has order at most two \citep{Atlas85,AtlasWeb}. These cases cover the list in Table~\ref{tab:cfsg}. We keep four as a uniform bound. For the generating pair apply the corollary of \citet[p.~745]{GK00} to $T$ itself. Each automorphism is determined by the two images, giving \eqref{eq:automorphism-order}.

We give the letter argument because it explains where the restriction $j\Ge7$ enters. An element of order three with $a$ disjoint three-cycles has centralizer in $A_j$ of order
\begin{equation}\label{eq:three-centralizer}
             3^a a!(j-3a)!/2.
\end{equation}
In the symmetric group we can rotate and permute the cycles and permute the unused letters. Exactly half the choices are even, since we can exchange two unused letters for $a=1$ or exchange two cycles for $a\Ge2$. The centralizer is strictly largest at $a=1$. For $a=2$ this uses $(j-3)(j-4)(j-5)>6$. For $a\Ge3$ we have
\begin{equation*}
       (j-3)!/(j-3a)!\Ge(3a-3)!>3^{a-1}a!,
\end{equation*}
where the strict inequality starts at $a=3$ and persists on multiplying the left side by $(3a-2)(3a-1)3a$ and the right by $3(a+1)$.

We can therefore recognize the cyclic subgroups on the triples of letters using the group law alone. Two distinct such subgroups commute exactly for disjoint supports. If the supports meet in two letters they generate $A_4$ on the four letters involved. Conjugation of one three-cycle by the other gives, together with their original supports, all four triples. If they meet in one letter they generate $A_5$ on the union. Indeed conjugating one triple by the other gives two triples meeting in two letters, and the resulting $A_4$ moves the pair on the remaining triple through every pair of its four letters. We have used here that three-cycles generate the alternating group, as follows by grouping transpositions in pairs and expanding a disjoint pair into two three-cycles.

It follows that the relation of meeting in two letters is preserved. Fix two adjacent triples. Every triple adjacent to both contains their common pair or lies in their four-letter union. If a member of a mutually adjacent family omits a letter of that pair, all members are confined to the union. There are only four triples there. Since $j-2>4$, the largest mutually adjacent families consist exactly of all triples through a fixed pair. This recovers the pairs, with two distinct pairs intersecting precisely when their families share a triple. A family of pairwise intersecting pairs is contained in a star or a triangle. Its largest possibilities are thus the stars, one for each letter.

Every automorphism has now induced a permutation of the letters, and the incidence relations just recovered determine its permutation of the triples. Remove the conjugation induced by that letter permutation. The resulting automorphism fixes every triple subgroup. For $g\in A_j$, conjugation by $g$ and by its new image then induce identical permutations of those subgroups. The action on triples is faithful even for $S_j$, since it recovers the letters. Thus the new image is $g$ itself. This also proves uniqueness of the letter permutation.
\end{proof}

At degree six the centralizer orders in \eqref{eq:three-centralizer} for one and two cycles coincide. For $A_6\simeq\PSL_2(9)$ in \eqref{eq:overlaps}, the group $\Out(A_6)$ has order four \citep[entry for $A_6$]{Atlas85}, whereas $S_6/A_6$ has order two. Conjugation by permutations of the six letters misses automorphisms. On the set of the 360 elements of $A_6$ every automorphism acts by definition. We use this last convention also for $A_5$ to keep the two small groups together.

% PP Pseudo-Proofs/2_groups/3_services.md#2_groups/3_services::lem::letters
\begin{definition}\label{def:letters}
For a nonabelian simple section $T$ of a group in $\Gamma_d$, use the following \emph{automorphism domain}, choosing an identification with the alternating group in the first case.
\begin{equation}\label{eq:letters}
      \Delta(T)=
      \begin{cases}
        \{1,\ldots,j\},&T\simeq A_j,\quad j\Ge7,\\
        T,&\text{otherwise}.
      \end{cases}
\end{equation}
Use the unique permutation of Lemma~\ref{lem:outer} in the first case and evaluation in the second.
\end{definition}

This action is faithful in both cases. We shall bound its degree in the next section. First we ask what can be detected in an action that is already given. A simple quotient of $Y\Le S_b$ need not act on the $b$ points. Nonetheless, a small number of those points suffice to put a restriction on the quotient.

A \emph{base} is a set of points with trivial pointwise stabilizer. We write $Y_{(B)}$ for the pointwise stabilizer of a set $B$ and $Y_B$ for its setwise stabilizer. A point test below asks only that the pointwise stabilizer have proper image. In $S_b$ a base needs at least $b-1$ letters, since two unmarked letters can still be exchanged. For $A_b$ with $b\Ge5$, marking one letter already gives a proper subgroup of the simple group itself.

% PP Pseudo-Proofs/2_groups/2_sections.md#2_groups/2_sections::thm::short_points
\begin{proposition}\label{prop:short-points}
If $Y\Le S_b$ maps onto a nonabelian simple group $T$ by $f$, there is a nonempty set $B$ with
\begin{equation}\label{eq:short-points}
        |B|\Le1+\lfloor\log b\rfloor,\qquad f(Y_{(B)})<T .
\end{equation}
\end{proposition}

\begin{proof}
We reduce the degree until the action is primitive. In the intransitive case $Y$ is a subgroup of the product of its orbit images. Lemma~\ref{lem:perfect-image} lets us work on one orbit, where the point test pulls back unchanged. In a transitive imprimitive action take the kernel $J$ on a nontrivial system of blocks. If $f(J)=1$, use the block action, replacing each selected block by any point in it. Fixing such a point preserves its block.

Otherwise $f(J)=T$. Since $J$ acts within the blocks, the same lemma factors $f|_J$ through the action on one block $A$. Put $D=Y_{(A)}$. We know that $D\cap J\Le\ker f$, but the test we want must work for all of $Y$. Both $D$ and $J$ are normal in $Y_A$, so
\begin{equation*}
      [D,J]\Le D\cap J,\qquad [f(D),T]=1 .
\end{equation*}
It follows that $f(D)=1$. As $J\Le Y_A$, the map on $Y_A$ is onto and factors through its permutation image on $A$. A nonempty point test there works in $Y$, since fixing even one of those points forces membership in $Y_A$. All these reductions strictly decrease the degree, and degree one cannot carry the required quotient.

Let $Y$ now be primitive and choose a minimal normal subgroup $M$. Its orbits form an invariant partition. It must be transitive, since otherwise it fixes all points. If $M$ is abelian, its point stabilizers coincide by transitivity, hence are trivial. Such a transitive action is called \emph{regular}. Choose generators $m_1,\ldots,m_e$ of $M$ with $e\Le\log b$, possible since $|M|=b$ and each proper enlargement at least doubles the order. Mark $x$ and $x^{m_i}$ for all $i$. Any element fixing these points centralizes the $m_i$, because there is only one member of $M$ sending $x$ to $x^{m_i}$. It fixes $x^M$ pointwise. This gives even a base.

By Lemma~\ref{lem:chief-shape} the remaining case is $M=S_1\times\cdots\times S_r$ with all factors isomorphic to a nonabelian simple group $S$. If $f(M)=T$, precisely one factor maps onto $T$, since the images are commuting normal subgroups of $T$. Transitivity on the factors implies $r=1$, and $f|_M$ is an isomorphism. If $M_x\ne1$, its image is a nontrivial proper subgroup normalized by $f(Y_x)$. Thus $f(Y_x)<T$. If $M$ is regular take $x,x^m$ with $1\ne m\in M$. Their stabilizer centralizes $m$ by uniqueness, so its image lies in the proper centralizer of $f(m)$.

Suppose then that $f(M)=1$. The centralizer $C=C_Y(M)$ is normal and acts \emph{semiregularly}, meaning that a member fixing one point is the identity. Indeed it then fixes the whole $M$-orbit. If $f(C)\ne1$, choose $c\in C$ with $f(c)\ne1$. The stabilizer of $x,x^c$ centralizes $c$, since among elements of $C$ at most one sends $x$ to $x^c$. Again two marks suffice.

We are left with $MC\Le\ker f$. Let $R$ be the kernel on the $r$ factor indices. An element of $R$ acts by an automorphism on each factor. If all these automorphisms are inner, they are effected simultaneously by a member of $M$, leaving a member of $C$ on cancellation. Hence
\begin{equation}\label{eq:outer-kernel}
                 R/(MC)\ \lhook\joinrel\longrightarrow\ \Out(S)^r .
\end{equation}
By Lemma~\ref{lem:outer} the image $f(R)$ is solvable, and being normal in $T$ it is trivial. Only the action on the indices now matters to $f$.

To mark those indices using points of the original action, choose $1\ne g_i\in S_i$ outside the projection of $M_x$ whenever that projection is proper. Mark
\begin{equation}\label{eq:mark-factors}
                         x,\quad y_i=x^{g_i}\quad(1\Le i\Le r).
\end{equation}
For $i\ne j$, membership $y_i\in x^{S_j}$ would give $g_i u^{-1}\in M_x$ for some $u\in S_j$. This is impossible at a proper projection on $i$. At a full projection the nonidentity $i$-coordinate must be accompanied by nonidentity entries throughout its diagonal. By Lemma~\ref{lem:product-point} the only possibility is a diagonal of width two with partner $j$.

An element fixing the points in \eqref{eq:mark-factors} and taking $i$ to $j$ sends $x^{S_i}$ onto $x^{S_j}$. It can therefore move indices only within the disjoint pairs just found. These permutations form an abelian group, whose image cannot be $T$. Finally \eqref{eq:factor-count} gives $r\Le\lfloor\log b\rfloor$, proving \eqref{eq:short-points}.
\end{proof}

This is an existence assertion. It bounds the length of a search over point tests without requiring a procedure to find a distinguished minimal normal subgroup or a preferred tuple in advance. When the running time depends on the number of tuples tried, we shall charge that search explicitly.
\fi

\section{Primitive groups}\label{sec:primitive-groups}
\ifoutline\else
A point test restricts the possible images of a group. An order estimate tells us how long we can go on making restrictions and how much it would cost to try all the remaining elements. For a primitive group the relevant estimate depends on which of these questions we are asking. We first separate the actions where a large alternating group can be concealed in a different action. Then we count all composition factors, including small ones that occur many times.

% PP Pseudo-Proofs/2_groups/3_services.md#2_groups/3_services::lem::primitive_order
\begin{lemma}\label{lem:primitive-order}
For a primitive group $D\Le S_b$, $b\Ge2$, at least one of the following holds. Either
\begin{equation}\label{eq:small-primitive}
                     \log |D|\Le512\log^2 b ,
\end{equation}
or, after a relabeling, there are $v\Ge5$, $1\Le k\Le v/2$ and $1\Le r\Le\log b$ with
\begin{equation}\label{eq:product-primitive}
       A_v^r\trianglelefteq D\Le S_v\wr S_r,\qquad b=\binom vk^r .
\end{equation}
The action in \eqref{eq:product-primitive} is on ordered $r$-tuples of $k$-subsets of a $v$-set. In this case $A_b\nleq D$ implies $v\Le2\sqrt b$. In all cases $A_b\nleq D$ implies $|D|\Le4^b$.
\end{lemma}

\begin{proof}
Apply \citet[Theorem~1.1]{Maroti02}. The four exceptional Mathieu actions have degrees $11,12,23,24$ and satisfy \eqref{eq:small-primitive} even by $24!$. The order alternative there gives $|D|\Le b^{1+\log b}$. In the product alternative the base group acts separately on each subset and the top group permutes the coordinates. We may replace each subset by its complement and take $k\Le v/2$. There are at least two choices per coordinate, giving $r\Le\log b$. For $v\Le4$ the order has logarithm at most $r\log24+r\log r$, which again suffices. Otherwise the alternating product is normal even in the whole wreath product.

For $r\Ge2$ we have $b\Ge v^2$. With one coordinate, $k=1$ gives the natural action containing $A_b$, and $k\Ge2$ gives $b\Ge\binom v2\Ge v^2/4$. For the final assertion we use the Praeger--Saxl estimate as recorded in \citet[Introduction and Corollary~1.2]{Maroti02}. The corollary there even gives $3^b$.
\end{proof}

% PP Pseudo-Proofs/2_groups/3_services.md#2_groups/3_services::lem::letters
\begin{lemma}\label{lem:small-letters}
The domain of \eqref{eq:letters} satisfies $\log|\Delta(T)|\Le512\log^2(d+2)$. More precisely, $\mu(A_j)=j$ for $j\Ge5$, and outside the family $A_j$ with $j\Ge7$ one has
\begin{equation}\label{eq:simple-order}
                         \log |T|\Le512\log^2\mu(T).
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{lem:presentations-section} gives an embedding in $S_d$, so $\mu(T)\Le d$. The natural alternating action is minimal since $j!/2>(j-1)!$. This proves the degree assertion for the letter action. The two alternating exceptions in \eqref{eq:simple-order} have orders $60,360$. For any nonalternating $T$ use the primitive action of degree $\mu(T)$ following \eqref{eq:min-index}. In \eqref{eq:product-primitive} the normal product would have to be $T$, forcing $r=1$ and $T\simeq A_v$. Only \eqref{eq:small-primitive} remains, as required.
\end{proof}

In particular the natural degree can be much more useful than the order of a simple group. For other groups it is the total contribution of composition factors that matters. Write $c(D)$ for composition length and $a(D)$ for the product, with multiplicities, of the orders of the abelian composition factors. Thus $a(D)\beta(D)=|D|$ by \eqref{eq:factor-parameters}. A linear action is \emph{irreducible} if its space is nonzero and has no proper nonzero invariant subspace. It is \emph{completely reducible} if the space is a direct sum of irreducible subspaces.

% PP Pseudo-Proofs/2_groups/2_sections.md#2_groups/2_sections::lem::primitive
\begin{lemma}\label{lem:primitive-bounds}
For $D\Le S_b$ primitive of degree $b\Ge2$ and $\eta\Ge\eta(D)$,
\begin{equation}\label{eq:primitive-bounds}
\begin{aligned}
              c(D)&\Le3\log b, & a(D)&\Le b^4,\\
           \log |D|&\Le14\eta\log b, &\log |D|&\Le100b+\eta .
\end{aligned}
\end{equation}
For every $D\Le S_b$ with $b\Ge1$ and the same parameter bound, $\log|D|\Le14\eta(b-1)$. If $D$ acts faithfully and completely reducibly on a finite vector space $V$, then $\log|D|\Le14\eta\log |V|$.
\end{lemma}

\begin{proof}
The result of \citet[Theorem~1.3]{GPRV18} gives $c(D)\Le(8\log b-4)/3$ in the primitive case. Taking any prime divisor of $b$ in \citet[Corollary~6.7]{GMP17} gives
\begin{equation*}
      a(D)\Le24^{-1/3}b^{1+\log_9(48\cdot24^{1/3})}\Le b^4 .
\end{equation*}
Here the base nine belongs to that constant only, and $48\cdot24^{1/3}<9^3$. Each nonabelian factor contributes at most $\eta$ to the logarithm of the order. Adding gives $(4+3\eta)\log b\Le14\eta\log b$. For the other estimate use $\log|D|\Le2b$ from Lemma~\ref{lem:primitive-order} when $A_b$ is absent. If $b\Ge5$ and $A_b$ is present, then $A_b$ is a composition factor and $[D:A_b]\Le2$, giving $\log|D|\Le\eta+1$. For $b<5$ use $b!$.

For an arbitrary permutation group start the induction at degree one. On two or more orbits, project onto one orbit of size $u$. The kernel acts faithfully on the remaining $b-u$ points. In a transitive imprimitive action use $k$ blocks of size $u$. After projection to the block action, take the kernel and fix one block pointwise at a time. Each successive image acts on $u$ points, and the last kernel is trivial. The indices telescope. All the groups charged are sections, so the same $\eta$ works by Lemma~\ref{lem:presentations-section} and \eqref{eq:factor-parameters}. The two degree calculations are
\begin{equation}\label{eq:block-account}
    (u-1)+(b-u-1)=b-2,\qquad (k-1)+k(u-1)=b-1 .
\end{equation}
At a primitive node use $\log b\Le b-1$. This proves the permutation bound.

For an irreducible action over the prime field, adjoin all translations of $V$. A block containing zero in this affine action is invariant under $D$. Translation by the negative of one of its members takes it to a block still containing zero and hence to itself. Thus it is closed under differences, making it a prime-field subspace. Irreducibility gives primitivity of the affine action. Translations contribute only abelian factors, so \eqref{eq:primitive-bounds} in degree $|V|$ gives the stated bound.

For an irreducible action over an extension field take a minimal nonzero invariant prime-field subspace. Its nonzero scalar multiples are again irreducible prime-field subspaces, and their sum is invariant over the larger field, hence the entire space. From this sum we can select a direct sum by adjoining each simple summand whose intersection with the current sum is zero. Every omitted summand is contained in the sum by irreducibility. Apply this argument to each original summand. On the resulting prime-field summands $V_i$ take the images of $D$. Each image satisfies the bound already proved, the joint action is faithful, and $\sum_i\log|V_i|=\log|V|$. This proves the assertion, also for the zero space where the faithful group is trivial.
\end{proof}

The point test in Proposition~\ref{prop:short-points} used solvability of the outer automorphism group at exactly one place, \eqref{eq:outer-kernel}. It is instructive to see how far one can proceed by counting points alone. The next two results give a second proof with a cubic logarithm in place of the logarithm. Even this length will suffice for the separation argument of Section~\ref{sec:supports-and-lifts}. We retain the primitive order estimate $4^b$, so the change concerns the use of outer automorphisms only.

% PP Pseudo-Proofs/2_groups/2_sections.md#2_groups/2_sections::lem::double
\begin{lemma}\label{lem:double-base}
Let $Y\Le S_b$ be doubly transitive, that is, transitive on ordered pairs of distinct points, with $A_b\nleq Y$. Put $h=1+\lfloor\log b\rfloor$ and $k=(64h)^2$. Then $Y$ has a base of size at most $12hk$.
\end{lemma}

\begin{proof}
We give the estimates for the stabilizer and splitting argument of Babai and Pyber \citep{Babai82,Pyber93,HS14}. Let $a\ne1$ move as few points as possible and denote this number by $m$. We have $m\Ge4$. Indeed the conjugates of a transposition in a primitive group generate $S_b$, and those of a three-cycle generate $A_b$. In either case the supports are connected by overlaps, since their connected components form an invariant partition. Transpositions along a connected graph generate all transpositions. For triples, two with an overlap generate the alternating group on their union as in Lemma~\ref{lem:outer}. More generally one can adjoin a triple meeting a set on which all three-cycles are already present. If it meets in two points, conjugation gives all triples through the new point and a pair of the old set. If it meets in one point, move that point within the old set to get two triples meeting in two points. The four letters so obtained supply a triple meeting the old set in two points, and the preceding argument applies twice.

Fix a point $x$ moved by $a$. Conjugate $a$ by a uniform element of $Y_x$ to get $u$, and let $I$ be the intersection of their supports. Transitivity away from $x$ gives
\begin{equation*}
   \mathbb E|I|=1+\frac{(m-1)^2}{b-1},\qquad
   \Pr\bigl((x^a)^u\ne x^a\bigr)=\frac{m-1}{b-1}.
\end{equation*}
If $u$ fixes $x^a$ then $a$ and $u$ cannot commute, since $u$ moves $x$. The products $au$ and $ua$ can differ only at points of $I$ or points sent into $I$ by $a$ or $u$. Hence their commutator moves at most $3|I|$ points. Taking expectations and using minimality of $m$ on the event just described gives
\begin{equation*}
   m\Bigl(1-\frac{m-1}{b-1}\Bigr)
        \Le3\Bigl(1+\frac{(m-1)^2}{b-1}\Bigr),\qquad
   (b-1)(m-3)\Le(m-1)(4m-3).
\end{equation*}
Since $m-3\Ge m/4$, we obtain $b\Le16m$.

Now take an element $g$ of order $q$. For each prime $p\mid q$, at least $b/16$ points are moved by $g^{q/p}$. Their cycle lengths under $g$ contain the full $p$-part of $q$. Comparing valuations at every prime yields
\begin{equation}\label{eq:order-by-support}
              q^b\ \bigm|\ \Bigl(\prod_x |x^{\langle g\rangle}|\Bigr)^{16},
              \qquad q\Le b^{16}.
\end{equation}
An element in any section has order dividing that of a lift. Consequently no section contains $A_v$ for $v\Ge k$. In fact, for $u=64h$ the disjoint cycles of lengths $2,\ldots,u$ fit on $u^2$ letters, and the square of their product is even with order at least $\lcm(1,\ldots,u)/2$. Each binomial coefficient $\binom uj$ divides this least common multiple. In the factorial formula for its valuation, each power of a prime up to $u$ contributes at most one. Summing the binomial coefficients gives
\begin{equation*}
            \lcm(1,\ldots,u)/2\Ge2^{u-1}/(u+1)
                 \Ge2^{32h-1}>b^{16},
\end{equation*}
contradicting \eqref{eq:order-by-support}.

It follows that the order of any section acting faithfully on $v\Ge1$ points is at most $k^{v-1}$. For a primitive image containing $A_v$ use $v<k$ and $v!\Le v^{v-1}$. For a primitive image missing $A_v$ use $4^v\Le16^{v-1}\Le k^{v-1}$ for $v\Ge2$. The orbit and block argument in \eqref{eq:block-account} proves the assertion for every action.

While the pointwise stabilizer of the chosen points has an orbit of size greater than $b/2$, add one point from that orbit. After $j\Ge1$ choices denote the pointwise and setwise stabilizers by $D$ and $E$. The group $E/D$ acts faithfully on the $j$ chosen points. On the other hand each choice has multiplied the index of $D$ by at least $b/2$. Thus
\begin{equation*}
        (b/2)^j\Le[Y:D]=[Y:E][E:D]\Le\binom bj k^j\Le b^jk^j/j!.
\end{equation*}
The estimate $j!\Ge(j/3)^j$, obtained by integrating $\log x$ from $1$ to $j$, gives $j\Le6k$.

At termination every orbit of $D$ has size at most $b/2$. Of the $b(b-1)$ ordered pairs at most $b(b/2-1)$ lie in a common orbit. By double transitivity a fixed ordered pair therefore lies in one part of a uniformly translated orbit partition with probability at most $1/2$. Take $2h$ independent translates. The expected number of pairs left together each time is at most $b(b-1)2^{-2h}<1$. Some choice separates every pair. A permutation fixing the union of the translated point sets preserves each part of every translated partition, hence fixes every point. This union has size at most $12hk$. The averaging argument merely proves existence.
\end{proof}

% PP Pseudo-Proofs/2_groups/2_sections.md#2_groups/2_sections::thm::cubic
\begin{proposition}\label{prop:cubic-point}
Without using an estimate on outer automorphisms, one can replace the length bound in \eqref{eq:short-points} by $\kappa(b)=12\cdot4096(1+\lfloor\log b\rfloor)^3+1$.
\end{proposition}

\begin{proof}
Repeat the initial orbit and block reductions of Proposition~\ref{prop:short-points}. In the primitive case one point suffices unless every point stabilizer maps onto $T$. If $Y$ is doubly transitive, use Lemma~\ref{lem:double-base} when $A_b$ is absent. For $b<5$ the entire set fits the bound. For $b\Ge5$ and $A_b\Le Y$ every nonidentity normal subgroup contains $A_b$, by simplicity and the trivial centralizer of $A_b$ in $S_b$. The latter follows by fixing the supports of all three-cycles. Thus a nontrivial kernel would give an image of order at most two. For a trivial kernel one point suffices.

In the remaining case take an orbit of ordered distinct pairs with smallest number $v$ of outgoing neighbors at a point. Its reverse has the same size and hence the same valency. Since there are at least two such orbits, $v\Le b/2$. For every $x$ choose a normal subgroup $J_x$ of $Y_x$ minimal among those mapping onto $T$. Even a normal subgroup of $J_x$ mapping onto $T$ must equal $J_x$. Indeed intersect its $Y_x$-conjugates, which are normal in $J_x$ and map onto $T$. Lemma~\ref{lem:perfect-image} makes the intersection map onto $T$, so minimality applies.

Consider the kernels of the $Y_x$-actions on the incoming and outgoing neighbors. Each kernel is killed by $f$ or contains $J_x$, by intersecting it with $J_x$ and using Lemma~\ref{lem:perfect-image} in $Y_x$. In the first case apply induction to the image on those $v$ neighbors and add $x$, using $\kappa(v)+1\Le\kappa(b)$. Otherwise for each edge $(x,y)$ the groups $J_x$ and $J_y$ fix both endpoints and normalize each other. Their commutator lies in their intersection and maps onto $T$, whence the minimality just proved gives $J_x=J_y$. The underlying undirected graph is connected by primitivity. The common subgroup fixes every point, contradicting its image.
\end{proof}

We have used permutation representations of several different degrees in these arguments. A bound such as \eqref{eq:simple-order} tells us when we could afford a list of elements. We still need to recover the elements, or a shorter action, from the particular generators that reached the calculation.
\fi

\section{Algorithms in quotients}\label{sec:algorithms-in-quotients}
\ifoutline\else
Return to the presentation $L=S_7\times S_2$ at the end of Section~\ref{sec:quotients-and-composition-factors}. Write $s$ for the transposition in the second factor and $z=(1,s)$. If we work modulo $K=S_7\times1$, the question of lifting $s$ has $7!$ correct answers. The projection of $Kz$ is a single element. In the other direction, a subgroup calculation made on the two elements on the right of Figure~\ref{fig:quotient} must include the shaded kernel on its return. For example, the stabilizer of a letter in the natural action of $S_2$ pulls back to $K$.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[font=\small,text=Ink, x=1cm, y=1cm,
  strip/.style={draw=Ink,line width=.75pt,minimum height=.97cm,minimum width=4.55cm},
  q/.style={circle,draw=Ink,inner sep=1pt,minimum size=7mm,line width=.8pt}]
  \node at (-2.0,1.65) {$L=S_7\times S_2$};
  \node at (3.05,1.65) {$H=L/K\simeq S_2$};
  \node[strip,fill=Accent!13] (K) at (-2,.76) {$K=\{(\sigma,1):\sigma\in S_7\}$};
  \node[strip] (C) at (-2,-.76) {$Kz=\{(\sigma,s):\sigma\in S_7\}$};
  \node[q,fill=Accent!13] (a) at (3.05,.76) {$1$};
  \node[q] (b) at (3.05,-.76) {$s$};
  \draw[gi arrow] (K)--node[above]{$\pi$}(a);
  \draw[gi arrow] (C)--node[below]{$\pi$}(b);
  \draw[gi arrow] (K.west) to[out=170,in=190,looseness=1.6] node[midway,left]{$\cdot\,z$} (C.west);
  \draw[gi arrow] (a.east) to[out=10,in=-10,looseness=1.6] node[midway,right]{$\cdot\,s$} (b.east);
  \node at (-2,-1.7) {two cosets of size $7!$};
  \node at (3.05,-1.7) {two elements};
\end{tikzpicture}
\space
  \caption{Multiplication by $z$ on the cover and by $s$ on the quotient. The shaded coset is the kernel. Its factor $A_7$ disappears in the quotient, which belongs even to $\widehat\Gamma_2$.}
  \label{fig:quotient}
\end{figure}

The original flag calculation gave more information. We proved that its independent symmetric groups, and hence the whole extension \eqref{eq:flag-extension}, meet the factor restriction. A later calculation can present an action as a quotient of a larger group. A theorem with hypotheses on that larger group must then be checked anew.

% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::def::string_bound
% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::cor::cubic_strings
% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::cor::square_strings
\begin{proposition}\label{prop:string-exponents}
Let $Q$ be an arbitrary permutation group on $t$ letters given by generators. For two binary strings on these letters one can compute the whole transporter, including a generating set for the stabilizer of the source in the nonempty case, in deterministic time
\begin{equation}\label{eq:string-exponents}
                      2^{O(\log^\nu(t+2))}U^{O(1)},
\end{equation}
on an input of length $U$. We shall use two results giving $\nu=3$ and $\nu=2$, respectively.
\end{proposition}

\begin{proof}
For the first estimate use the string theorem of \citet[Theorem~1.1.1]{BabaiMS} with the analysis of \citet[Appendix~A.2]{HBD17}. The power three comes from the latter analysis. Decision on subgroups suffices by Lemma~\ref{lem:string-recovery}. The extra factor $(t+1)^4$ in the running time is absorbed in \eqref{eq:string-exponents}.

For the second estimate use \citet[version~2, Proposition~7.2]{HJ26}. Their string algorithm takes the group by generators and already gives a match and the color stabilizer on success. If the stabilizer is given on the target side, conjugate by the match to obtain the source stabilizer as in \eqref{eq:all-graph-maps}. In either case we can first compress the given generators on the $t$ letters, so that the string algorithm itself receives a word of length polynomial in $t+2$. The work involving the original list is polynomial in its length and the degree. These bounds also cover the empty domain directly.
\end{proof}

The first two graph estimates in Table~\ref{tab:stages} will use only the first string result. The last will use the second. The graph theorem of the latter authors, cited in Chapter~\ref{ch:introduction}, plays no role in the algorithm.

% PP Pseudo-Proofs/2_groups/3_services.md#2_groups/3_services::def::sizes
\begin{definition}\label{def:cost-scales}
In the group calculations take $d\Ge5$ and let $N\Ge16$ bound the explicit size, including $d$, permutation degrees, explicit dimensions and field characteristics by value. Use the conventions for $U$ in Section~\ref{sec:compact-descriptions}. Put
\begin{equation}\label{eq:cost-scales}
   r_d=\lceil\log(d+2)\rceil,\quad
   \mathfrak q_d=2^{r_d^2},\quad
   \mathfrak s(d,N)=(d+2)(1+\lceil\log N\rceil).
\end{equation}
A \emph{short domain} has degree at most $\mathfrak s(d,N)^{O(1)}$. Pair the \emph{local exponent} $\mathsf F(d)$ with the string exponent $\nu$ in \eqref{eq:string-exponents} according to
\begin{equation}\label{eq:three-exponents}
       (\mathsf F(d),\nu)
          \in\{(d\log(d+2),3),\ (d,3),\ (r_d^2,2)\}.
\end{equation}
For \emph{count parameter} $a$, where $d\Le a\Le N$, the three bounds of Definition~\ref{def:dialogue} are
\begin{equation}\label{eq:work-requests}
 \bigl(2^{O(\mathsf F(d))}N^{O(1)},\quad (a+2)^{O(1)},\quad
                      (\mathfrak q_d N)^{O(1)}\bigr).
\end{equation}
These bound the work outside requests, the number of requests and the maximum length of any one request. A request asks for the full coset intersection of Definition~\ref{def:presentations-intersection} unless a table is specified.
\end{definition}

Why give the middle entry a parameter of its own? A list with $\mathfrak q_d$ entries may fit on a work tape. Recursing on each entry could multiply the work by this factor at every level. We shall bound the number of continuing calls in terms of the original degrees, dimensions and row counts, even when one record has grown much longer. In a calculation that finishes locally only the first entry matters.

% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::lem::absorb
% PP Pseudo-Proofs/2_groups/3_services.md#2_groups/3_services::lem::rates
In all three cases $r_d^\nu=O(\mathsf F(d))$ by Lemma~\ref{lem:presentations-absorb}. If $m$ is short, so is $m^2$. As in \eqref{eq:string-scale},
\begin{equation}\label{eq:short-absorption}
\begin{aligned}
       \log^\nu(m^2+2)
         &=O\bigl(r_d^\nu+\log^\nu(2+\log N)\bigr)\\
         &=O\bigl(\mathsf F(d)+\log N\bigr).
\end{aligned}
\end{equation}
Thus the string calculation fits the first entry of \eqref{eq:work-requests}. On a domain of size $\mathfrak q_d$ the same estimate with $\nu=2$ would give a fourth power of $r_d$. Hence we give a simple factor a second domain for some tests.

With $d$ and the pair in \eqref{eq:three-exponents} fixed, a bounded number of substitutions preserves \eqref{eq:work-requests} if the successive count parameters are polynomial in $a+2$ and the intermediate inputs have size at most $N'=C\mathfrak q_d^uN^v$ for fixed constants. Indeed $\mathfrak q_d^h(N')^k=C^k\mathfrak q_d^{h+uk}N^{vk}$ and $\mathfrak q_d\Le 2^{O(\mathsf F(d))}$. Also $1+\log N'=O(1+r_d^2+\log N)$ gives $\mathfrak s(d,N')\Le\mathfrak s(d,N)^{O(1)}$. In \eqref{eq:substitution} we multiply counts and add local work once per occurrence. Longer sequences of substitutions will need separate estimates.

\subsection*{What we obtain from a quotient presentation}

% PP Pseudo-Proofs/2_groups/3_services.md#2_groups/3_services::lem::basic
\begin{proposition}\label{prop:quotient-algorithms}
On a permutation presentation of $H$, with arbitrary denominator, the following calculations take deterministic time $N^{O(1)}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Compute a chief series, a composition series, the solvable radical and a Sylow subgroup for a specified prime. Find the normalizer in $H$ of a Sylow subgroup of a normal subgroup. Compute the kernel of a given linear action and the centralizer of a section normalized by the acting group.
\item Inside a specified nontrivial normal subgroup find a minimal normal subgroup of $H$. If the solvable radical is trivial, list all minimal normal subgroups and decompose them into simple direct factors.
\item Given $B\trianglelefteq H$, find $J\Le H$ with $JB=H$ and $J\cap B$ nilpotent. Find a solvable subgroup of $H$ of index at most $\beta(H)$.
\end{enumerate}
The subgroups are returned by generators of full preimages on the given cover.
\end{proposition}

\begin{proof}
For a permutation group $L$ on $v$ points and $K\trianglelefteq L$, both given by generators, we use the deterministic polynomial algorithms of \citet[pp.~526--527]{KL90} on $L/K$. Problems P10(iii) and P11(iii) supply composition and chief series. P13(i) constructs a Sylow subgroup. P13(iii) computes its normalizer in an ambient group when the subgroup is Sylow in a normal subgroup of that group. P6(i) computes $C_A(B)$ for $A$ normalizing $B$. These operations impose no fixed bound on the composition factors of $L$. The distinction between P6(i) and normalizing an arbitrary subgroup is essential here.

For clarity, suppose $D$ normalizes $A$ and $B$, with $B\trianglelefteq A$. In $\langle D,A\rangle/B$ compute the centralizer of $A/B$ inside $DB/B$. Pull back to $D$ by Lemma~\ref{lem:presentations-maps}. The result is exactly
\begin{equation}\label{eq:section-centralizer}
                    C_D(A/B)=\{g\in D:[g,A]\Le B\}.
\end{equation}
For groups presented in a quotient, lift the calculation to the cover, keeping the preimage of $B$ as denominator. For a linear action of $L/K$ take the composite representation of the permutation group $L$. Apply \citet[Lemma~3.16, Problem~16]{LM11} to its generator matrices. This linear-kernel theorem allows arbitrary permutation groups. Its answer contains $K$ and so gives precisely the required quotient kernel.

The \emph{solvable radical} is the largest solvable normal subgroup. Compute the intersection $D$ of the centralizers of the nonabelian chief factors, taking $D=H$ for an empty list. These centralizers are normal in $H$. Every solvable normal subgroup $R$ lies in $D$, since for a nonabelian chief factor $A/B$ the group $[R,A]\Le R\cap A$ has trivial image there. Indeed the image of $R\cap A$ is solvable and normal in the ambient quotient and cannot be the whole chief factor. Conversely $D\cap A$ has central image in each such $A/B$, which has trivial center by Lemma~\ref{lem:chief-shape}. On intersecting the chief series with $D$ only abelian links remain. This proves solvability of $D$ and the assertion about the radical.

To find one minimal normal subgroup inside $B\ne1$, take the first term $H_i$ of an ascending chief series with $B\cap H_i\ne1$. Projection of this intersection onto $H_i/H_{i-1}$ is injective by the choice of $i$ and surjective by minimality of the chief factor. A smaller nonidentity $H$-normal subgroup would still map onto it, which is impossible. The intersections are available from Lemma~\ref{lem:presentations-maps}.

When the radical is trivial, start with $D=H$. While $D\ne1$ find such an $M$ inside $D$ and replace $D$ by $D\cap C_H(M)$, using \eqref{eq:section-centralizer} with trivial denominator. Since $M$ is centerless, the order drops by at least half. All other minimal normal subgroups commute with $M$ and remain available. This lists them all. For each $M$ find a minimal normal subgroup of $M$ itself. By Lemma~\ref{lem:chief-shape} it is one simple factor. Its conjugates under $H$ are all the factors, in an orbit of size at most $\log|M|$. Compute it by generator traversal, comparing subgroups by mutual membership of generators. Without the radical hypothesis even the number of answers could be too large. The group $C_2^e$ has $2^e-1$ minimal normal subgroups and acts faithfully on $2e$ points.

For a supplement begin with $J=H$ and maintain $JB=H$. Set $D=J\cap B\trianglelefteq J$. For each prime divisor of $|D|$ find a Sylow subgroup of $D$. Trial division through $v$ finds all primes, since $|D|$ divides $v!$. If each chosen Sylow subgroup is normal in $D$, conjugacy makes it unique for its prime. They commute pairwise and give a direct product, the nilpotence criterion for a finite group. Otherwise let $Q$ be one that is not normal in $D$. For $j\in J$, conjugacy inside $D$ gives $Q^j=Q^u$ for some $u\in D$, whence $ju^{-1}\in N_J(Q)$. Therefore
\begin{equation}\label{eq:supplement}
                    J=N_J(Q)D,\qquad N_J(Q)B=H .
\end{equation}
Replace $J$ by this proper normalizer, which P13(iii) computes because $D$ is normal in $J$. At most $\log|H|$ replacements are possible.

Finally lift a solvable subgroup down a chief series, starting with the trivial quotient. At an abelian link take the full preimage. At a nonabelian link work inside the preimage and apply \eqref{eq:supplement} to the kernel of the link. The supplement has nilpotent kernel and solvable image, so is solvable. Its index in the preimage is at most the order of the link. The product of the latter costs is $\beta(H)$ by Lemma~\ref{lem:chief-shape}. All these iterations have polynomial length since $\log|H|\Le\log(v!)$. We keep the original cover for each section and compress after every operation by Lemma~\ref{lem:presentations-sift}.
\end{proof}

There is a subtlety in the last conclusion. A solvable subgroup of a quotient is given by its full preimage. The preimage in the cover may be nonsolvable. For instance the subgroup of order two in Figure~\ref{fig:quotient} has preimage $S_7\times S_2$. This will matter when we use an algorithm whose class restriction concerns the input permutation group itself.

% PP Pseudo-Proofs/2_groups/3_services.md#2_groups/3_services::lem::basic
\begin{proposition}
For a presented nonabelian simple section $T$ in $\Gamma_d$,\label{prop:effective-letters} the action of $T$ and the action of given automorphisms on $\Delta(T)$ can be constructed in $\mathfrak{q}_d^{O(1)}N^{O(1)}$ time. Within the same bound one can identify isomorphic copies, find an isomorphism between them and express a given isomorphism as a bijection of their chosen domains.
\end{proposition}

\begin{proof}
Apply P10(iii) of \citet{KL90} to the simple section as a group in its own right. This gives generator images on a faithful domain of degree $b$ at most the cover degree. P12 identifies the simple type. Allow for the coincidences in Section~\ref{sec:the-classification-theorem}. In the finitely many ambiguous small cases one can compare multiplication tables directly.

For $T\simeq A_j$, $j\Ge7$, we know $j\Le d$ by Lemma~\ref{lem:small-letters}. If $|T|>b^8$, the replacement theorem \citep[Theorem~9.1(ii)]{Kantor85}, proved in \citet{KantorPrime85}, takes the faithful permutation group just obtained and constructs its action on $j$ letters in polynomial time. Otherwise both $T$ and the standard $A_j$ have at most $b^8$ elements. List them by traversal from the generators and form their multiplication tables. Find a generating pair in $T$ by trying all pairs, which succeeds by Lemma~\ref{lem:outer}. Try all pairs of images in $A_j$. Propagating along the two generators assigns candidate images to all elements. Check consistency, bijectivity and the multiplication table. At least one trial works. All these operations are polynomial in $b$ and the original input length.

After two copies have been identified with $A_j$, matching their letter names gives one isomorphism. To implement a specified isomorphism, Lemma~\ref{lem:outer} gives a unique bijection of letters effecting it. Guess the image of one letter in turn among the $j$ possibilities, and propagate along the generators, requiring the bijection to intertwine each generator with its specified image. Transitivity determines the whole map for each trial. Check the equations and keep the successful bijection. This includes automorphisms as a special case.

For every other $T$, \eqref{eq:simple-order} gives $|T|\Le \mathfrak{q}_d^{512}$. Enumerate its elements and use the same pair and table procedure between copies. It now also lists all automorphisms if desired. Given images of generators, an automorphism acts on the list by evaluating those images along the traversal. In every case the action of $T$ itself is obtained by using inner automorphisms. The cost of storing group elements, evaluating words and lifting the results is polynomial in the list sizes and $N$ by Lemmas~\ref{lem:presentations-sift} and~\ref{lem:presentations-maps}.
\end{proof}

\subsection*{Two domains for a simple factor}

% PP Pseudo-Proofs/2_groups/5_compact.md#2_groups/5_compact::def::compact
For a factor $T$ given by its multiplication table we can label an element by the element itself. Yet to check whether two automorphisms agree we need only a set on which they act faithfully. Consider the effect of an automorphism on the subgroups of smallest index. It preserves the index and can permute several conjugacy classes. Taking the full orbit of one subgroup will handle even these changes of class.

\begin{definition}\label{def:compact-action}
Choose one model for each isomorphism type of nonabelian simple group $T$ and identify all its copies with that model. Its \emph{compact domain} $Y(T)$ for $\Aut(T)$ consists of the natural $j$ letters for $T\simeq A_j$, $j\Ge7$. For all other types take the orbit under $\Aut(T)$ of one subgroup $U<T$ of index $\mu(T)$. We continue to use $\Delta(T)$ from \eqref{eq:letters} for local calculations.
\end{definition}

% PP Pseudo-Proofs/2_groups/5_compact.md#2_groups/5_compact::lem::small_action
\begin{lemma}\label{lem:compact-action}
The action of $\Aut(T)$ on $Y(T)$ is faithful and
\begin{equation}\label{eq:compact-action}
       |Y(T)|\Le3\mu(T)\log\mu(T),\qquad |\Out(T)|\Le3\log\mu(T).
\end{equation}
For a simple section of a group in $\Gamma_d$ we have $\mu(T)\Le d$. For such a presented simple section we can construct the domain and the permutations for given automorphisms in $(\mathfrak{q}_d N)^{O(1)}$ bit operations.
\end{lemma}
\begin{proof}
The bound for $\Out(T)$ is Theorem~A(4) of \citet{BEJ22}. This part of the theorem applies to every nonabelian simple group. The degree bound $\mu(T)\Le d$ follows from Lemma~\ref{lem:presentations-section} and \eqref{eq:min-index}. In the natural case Lemmas~\ref{lem:outer} and~\ref{lem:small-letters} give the action and $\mu(A_j)=j$.

In the remaining cases $U$ is maximal and nonnormal, so $N_T(U)=U$. Its orbit under $\Inn(T)$ has size $\mu(T)$ and the full orbit consists of at most $|\Out(T)|$ such orbits. The inner action is faithful by simplicity. The kernel of the full action and $\Inn(T)$ are normal subgroups of $\Aut(T)$ with trivial intersection. Thus every kernel element commutes with every inner automorphism. As $Z(T)=1$, it fixes every element of $T$.

Use Proposition~\ref{prop:effective-letters} to identify copies with the model. For the listed groups a subgroup of maximum proper order occurs among those generated by ordered quadruples, since every maximal subgroup of a finite simple group has at most four generators \citep[Theorem~1]{BLS13}. Allow repetitions and the identity. Enumerate the quadruples and compute their subgroups by traversal in the multiplication table. Take one of maximum order among the proper subgroups. Apply the list of automorphisms obtained from generating pairs to its characteristic function to get the orbit. The identity $1_{U^\alpha}(x)=1_U(x^{\alpha^{-1}})$ gives the required permutations. The calculation is polynomial in the table size and the identification data, so \eqref{eq:simple-order} gives the asserted time. In the natural case the action is already available. A map between two copies now gives a particular automorphism of the common model and the same domain works for every such map.
\end{proof}

% PP Pseudo-Proofs/2_groups/5_compact.md#2_groups/5_compact::lem::translated
\begin{lemma}\label{lem:compact-translations}
Allow the $h$ copies of $T$ to be permuted, with local maps $x\mapsto x^\alpha b$ for $\alpha\in\Aut(T)$ and $b\in T$. These transformations have an explicit faithful permutation action of degree $2h|Y(T)|$.
\end{lemma}
\begin{proof}
Write $i_b(x)=b^{-1}xb$. Use two copies of the compact domain at each factor and act by the pair $(\alpha,\alpha i_b)$. Applying the local parameters $(\alpha,b)$ and then $(\gamma,c)$ gives $(\alpha\gamma,b^\gamma c)$, and
\begin{equation*}
             (\alpha i_b)(\gamma i_c)=\alpha\gamma i_{b^\gamma c}.
\end{equation*}
Both copies travel with their factor, so the product follows the same coordinate path in the two actions. The factor permutation can be read from the images of the domains. By Lemma~\ref{lem:compact-action} the two local permutations determine $\alpha$ and $i_b$ uniquely, and $Z(T)=1$ then determines $b$. This proves faithfulness also on a subgroup imposing relations between factors.
\end{proof}

\subsection*{Two simultaneous images}

% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::lem::binary
% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::lem::product
% PP Pseudo-Proofs/2_groups/3_services.md#2_groups/3_services::lem::basic
\begin{lemma}\label{lem:small-domain}
Binary string transport for a given action on $m$ points, including recovery on its original presentation, has bit cost
\begin{equation}\label{eq:binary-cost}
                  N^{O(1)}+2^{O(\log^\nu(m+2))}.
\end{equation}
If $Z$ acts faithfully on those points, the same estimate holds for testing equality of two $Z$-coordinates in a given coset in $Z^2$ and for $\CI(Z)$. An intersection in a subgroup of $H\times Z$ needs at most one request to $\CI(H)$ and the work in \eqref{eq:binary-cost}.
\end{lemma}

\begin{proof}
Pass to the permutation image and compress the generators before using Proposition~\ref{prop:string-exponents}. The resulting polynomial in $m+2$ is absorbed by the exponential term of \eqref{eq:binary-cost}. For a coset restriction $Bz$, move the target back by $z^{-1}$. Lift the representative, take full preimages of the subgroup in $B$, then restore $z$. This keeps every element of the kernel of the action in $B$, with only polynomial work on the original presentation.

On the square of the faithful domain $E$ of $Z$ take the binary string with support $\{(x,x):x\in E\}$. The pair $(u,v)$ preserves this string exactly when $x^u=x^v$ for all $x$, or equivalently $u=v$. The $m^2$-point test meets \eqref{eq:binary-cost} after changing the absolute constant. To intersect $Au$ with $Bv$ take the coset $(A\times B)(u,v)$, apply the test and project the answer to the first coordinate. For an empty domain faithfulness forces $Z=1$.

For two input cosets in a subgroup of $H\times Z$, first retain the \emph{pairs} of elements agreeing on $H$, using Lemma~\ref{lem:presentations-agreement}. It costs one intersection of the images in $H$. Project this pair coset to $Z^2$, impose the diagonal there, and pull the resulting coset back inside the pair coset. Concretely, for a pair coset $Dw$ and map $\phi$, translate the answer in $\phi(D)\phi(w)$ by $\phi(w)^{-1}$, take the full preimage under $\phi|_D$, and restore $w$. Now the two elements agree in both coordinates. Projection to either element gives the required intersection.
\end{proof}

For a short domain all the local work in this lemma fits \eqref{eq:work-requests} by \eqref{eq:short-absorption}. Observe where the equality of two images was used. After the first test we kept the relation between the two elements that realized a given image. If we simply projected onto each of the two remaining coordinates separately, we could pair elements realizing different first images. Even the two groups in \eqref{eq:two-copies} have the same individual projections.

\subsection*{One intersection for many rows}

% PP Pseudo-Proofs/2_groups/3_services.md#2_groups/3_services::def::wreath
\begin{definition}\label{def:short-wreath}
On a set $I$ of $q$ indices the \emph{wreath product} $H\wr S_q$ consists of a tuple $u\in H^I$ followed by a permutation $\pi$ of $I$. With right actions its law is
\begin{equation}\label{eq:wreath-law}
        (u,\pi)(v,\sigma)=\bigl((u_i v_{i^\pi})_{i\in I},\,\pi\sigma\bigr).
\end{equation}
A \emph{short wreath request over $H$}, for $H\in\widehat\Gamma_d$, is internal intersection in a section of
\begin{equation}\label{eq:short-wreath}
       (H\times Z)\wr W,\qquad W\Le S_q,\qquad 1\Le q\Le(d+2)^{O(1)},
\end{equation}
where $W,Z\in\widehat\Gamma_d$ and $Z$ is supplied with a faithful short domain. The \emph{top group} $W$ restricts the permutations in \eqref{eq:wreath-law}. We allow $Z=1$ and $q=1$. When $q\Le d$ we can take $W=S_q$.
\end{definition}

To realize \eqref{eq:wreath-law} as permutations, take $q$ copies of a domain for the local group. Apply $u_i$ inside copy $i$ and then move it to copy $i^\pi$. This is the imprimitive action, distinct from the action on tuples in \eqref{eq:product-primitive}. Use disjoint domains for a direct product, and add one marker per copy to see the block permutation even for an empty domain. A cover of $H$ works in the same construction. For $B\trianglelefteq A\Le H$ we have
\begin{equation}\label{eq:wreath-quotient}
                      (A/B)\wr W\simeq (A\wr W)/B^q ,
\end{equation}
since the componentwise quotient keeps the block permutation. This shows how to store the groups and lift a request over a section to the original group. In particular, \eqref{eq:short-wreath} belongs to $\widehat\Gamma_d$ by Lemma~\ref{lem:presentations-section}.

% PP Pseudo-Proofs/2_groups/3_services.md#2_groups/3_services::lem::one
\begin{proposition}\label{prop:one-wreath}
A compatible table for $H$ on $q\Ge1$ positions can be solved by one intersection in $H\wr S_q$ and polynomial work in the explicit data. For $q\Le d$ and $H\in\widehat\Gamma_d$ this gives a short wreath request. Alternatively, given a list of the elements of the actual row image $W$, one may use $H\wr W$ at polynomial cost in the enlarged input. This gives a short wreath request also for $q\Le(d+2)^{O(1)}$ when $H\in\widehat\Gamma_d$. Both versions work over sections by taking full preimages.
\end{proposition}

\begin{proof}
Use two copies of $I$ as source and target. Join $i$ on the left to $j$ on the right when $T_{ij}$ is nonempty. By \eqref{eq:table-law} three successive edges in a path give an edge joining its endpoints. Shortening paths shows that each component with an edge is complete bipartite. A solution maps each left side bijectively onto the corresponding right side. Reject unequal sizes, including isolated vertices.

In a remaining component with sides $I_c,J_c$ choose an entry $T_{i_cj_c}=U_c z_c$, and elements $a_i\in T_{ij_c}$, $b_j\in T_{i_cj}$. For every $i\in I_c,j\in J_c$ we have
\begin{equation}\label{eq:table-coordinates}
                  T_{ij}=a_i z_c^{-1}U_c b_j .
\end{equation}
The right side is contained in the left by composition through the chosen entry. Conversely, if $t\in T_{ij}$ then $b_jt^{-1}a_i\in U_c z_c$. Inverting and multiplying by $a_i$ on the left and $b_j$ on the right gives the reverse inclusion.

Set $x_i^{-1}=a_i z_c^{-1}$ and $y_j=b_j$. Choose a permutation $\tau$ taking every $I_c$ to $J_c$. Regard tuples and permutations as elements of the wreath product. If different rows could choose their local elements independently, all allowed tuples and target permutations would form the single coset
\begin{equation}\label{eq:wreath-coset}
   x^{-1}L\tau y,\qquad
   L=\Bigl(\prod_c U_c^{I_c}\Bigr)\rtimes\Bigl(\prod_c S_{I_c}\Bigr).
\end{equation}
Indeed the outer permutation $\pi$ ranges over all maps taking $I_c$ onto $J_c$ for every $c$, and the entry at $i$ ranges independently through $x_i^{-1}U_c y_{i^\pi}$ by \eqref{eq:wreath-law}. This is exactly \eqref{eq:table-coordinates}. Copies of generators at each row and transpositions within each $I_c$ generate $L$. The source subgroup is $x^{-1}Lx$ and a representative is $x^{-1}\tau y$.

In the restricted version search the list of $W$ for a $\tau$ carrying every $I_c$ onto its prescribed $J_c$ at once, rejecting if none exists. List the subgroup $W_0$ preserving each $I_c$ setwise. The permitted permutations are exactly $W_0\tau$. Replace the product of symmetric groups in $L$ by $W_0$. This subgroup normalizes the independent base because the assignment $i\mapsto U_c$ is constant on each $I_c$. The preceding calculation of the entries therefore holds in $H\wr W$. We have used a list only for the top, whose elements can impose quite strong correlations among the rows.

Finally let $\pi(h)$ denote the actual row permutation induced by $h\in H$. Intersect \eqref{eq:wreath-coset} with the image of
\begin{equation}\label{eq:constant-row}
                  h\longmapsto\bigl((h)_{i\in I},\pi(h)\bigr).
\end{equation}
This is a homomorphism by \eqref{eq:wreath-law}, injective since $q\Ge1$. It enforces both the common choice of a label and the correct permutation of its rows. Read any local coordinate on this image to recover the solutions, including the subgroup. Formula \eqref{eq:wreath-quotient} and the full-preimage rule of Section~\ref{sec:compact-descriptions} give the section version.
\end{proof}

% PP Pseudo-Proofs/2_groups/3_services.md#2_groups/3_services::lem::paired
\begin{lemma}\label{lem:wreath-pair}
An intersection in a section of $(H_1\times H_2)\wr W$ takes one intersection in $H_1\wr W$ and a diagonal test on a coset in $(H_2\wr W)^2$, with polynomial additional work. In particular a short wreath request over $H$ reduces to one intersection in $H\wr W$ within the local work allowance in \eqref{eq:work-requests}.
\end{lemma}

\begin{proof}
Take full preimages before doing anything else. Map the two local coordinates to the two wreath products, using the \emph{same} outer permutation in both. This is an injection by \eqref{eq:wreath-law}. Apply the pair construction of Lemma~\ref{lem:small-domain} to the actual two input cosets in this image. Its second test is on the pairs that survived the first. When $H_2=Z$ in \eqref{eq:short-wreath} and $Z$ has faithful degree $m$, the second wreath product has faithful degree at most $q(m+1)$, again short. Now \eqref{eq:short-absorption} applies.
\end{proof}

The cost of the remaining intersection in $H\wr W$ is still outstanding. The merit of the reduction is that $q$ independent coordinates can describe a large set of choices without listing its elements. To count how often a group can become strictly smaller during a sequence of choices we need one more estimate.
\fi

\section{Mass and subgroup chains}\label{sec:mass-and-subgroup-chains}
\ifoutline\else
Starting from $S_b$, fix one letter after another until only the identity remains. The first step divides the order by $b$, the second by $b-1$, and the last by two. There are $b-1$ steps. Charging a single bit of $\log(b!)$ for each step would leave most of the account unused. We want a quantity that still pays for every strict subgroup, whatever choice is made at each step, but starts at order $b$ even for the full symmetric group.

% PP Pseudo-Proofs/2_groups/4_mass.md#2_groups/4_mass::def::mass
\begin{definition}\label{def:mass}
Give a finite simple group $T$ the \emph{mass}
\begin{equation}\label{eq:mass-simple}
 \tau(T)=
 \begin{cases}
     \min\{\log|A_j|,10(j-1)-3\}, & T\simeq A_j,\quad j\Ge5,\\
     \log|T|,&\text{otherwise}.
 \end{cases}
\end{equation}
For finite $H$ list the composition factors $T_i$ with multiplicity. Its \emph{mass} and \emph{integral mass} are
\begin{equation}\label{eq:mass}
              \tau(H)=\sum_i\tau(T_i),\qquad
              \tau_0(H)=\sum_i\lfloor\tau(T_i)\rfloor .
\end{equation}
The trivial group has both masses zero.
\end{definition}

The rounding in \eqref{eq:mass} takes place before addition. In this way a computation can assign integral charges to separate factors and combine them across any normal subgroup without accumulating a rounding error.

% PP Pseudo-Proofs/2_groups/4_mass.md#2_groups/4_mass::lem::size
\begin{proposition}\label{prop:mass}
Both masses are additive in normal extensions and monotone on sections, and both decrease by at least one on passage to a proper subgroup. We have $\tau_0(H)\Le\tau(H)\Le\log|H|$ and
\begin{align}
   \tau(H)&\Le10(b-1)-2 &&(H\Le S_b,\ b\Ge2),\label{eq:mass-permutation}\\
   \tau(H)&\Le4r\tau(T) &&(H\Le\Aut(T)\wr S_r,\ T\text{ nonabelian simple}).\label{eq:mass-wreath}
\end{align}
In particular, every strictly descending subgroup chain beginning in $H$ has at most $\tau_0(H)$ strict inclusions.
\end{proposition}

\begin{proof}
Jordan--Hölder gives additivity and the upper bounds by the logarithm of the order. Each term of the integral mass is at least one. The only difficulty is to ensure that cutting down the weight of a large alternating group in \eqref{eq:mass-simple} still leaves room for all its proper subgroups. We first prove \eqref{eq:mass-permutation} without assuming any monotonicity under taking subgroups.

Induct on the degree, assigning zero to degree one. At a primitive group containing $A_b$ with $b\Ge5$, the alternating term contributes at most $10(b-1)-3$ and the quotient contributes at most one. For $2\Le b<5$ the factorial bound suffices. Other primitive groups have mass at most $2b$ by Lemma~\ref{lem:primitive-order}. For an intransitive group apply additivity to the action on one orbit and its kernel. Even dropping the saving of two on both pieces costs at most $10(b-2)$ by \eqref{eq:block-account}. For $k$ blocks of size $u$, with $k,u\Ge2$, keep the savings at every projection of the kernel. The total is at most
\begin{equation}\label{eq:mass-savings}
           10(k-1)-2+k\bigl(10(u-1)-2\bigr)=10(b-1)-2(k+1).
\end{equation}
All the smaller groups here are measured by their own faithful degrees.

Now take $J<A_b$ with $b\Ge5$. The primitive case containing $A_b$ is excluded. By \eqref{eq:mass-savings} the imprimitive case saves at least four, as do the bounds $2b$ and $10(b-2)$ in the other cases. We have both $\tau(J)\Le10(b-1)-4$ and $\tau(J)\Le\log|J|\Le\log|A_b|-1$. Thus \emph{both} entries in the minimum in \eqref{eq:mass-simple} allow a drop of one. For every other simple type the logarithmic estimate alone suffices. In either case a proper subgroup $J$ of a simple group $T$ satisfies
\begin{equation*}
   \tau(J)\Le\tau(T)-1,\qquad
   \tau_0(J)\Le\lfloor\tau(J)\rfloor\Le\lfloor\tau(T)\rfloor-1 .
\end{equation*}
Intersect a composition series of $H$ with an arbitrary subgroup. Each link embeds into the corresponding old simple factor by \eqref{eq:restricted-link}, and at least one embedding is proper for a proper subgroup, by multiplication of orders. Additivity gives the two drops for $H$. Quotients can only remove terms, proving the section assertion and the chain bound.

Finally, when $\tau(T)=\log|T|$, inequality \eqref{eq:automorphism-order} gives $\tau(\Aut(T))\Le2\tau(T)$. When the other entry in the minimum is strictly smaller we have $T\simeq A_j$ with $j\Ge7$, and Lemma~\ref{lem:outer} gives an outer group of order two. Its mass is one, again giving $\tau(\Aut(T))\Le2\tau(T)$. The base of the wreath product now costs at most $2r\tau(T)$ and the permutation of the factors costs at most $10r$. The least order of a nonabelian simple group is $60$ \citep[Chapter~1]{Wilson09}, so \eqref{eq:mass-simple} gives $\tau(T)\Ge5$. This proves \eqref{eq:mass-wreath} for the product and hence for its subgroups.
\end{proof}

The integral mass is also accessible on a quotient presentation. Use Proposition~\ref{prop:quotient-algorithms} and simple-type recognition, read the floor of a binary logarithm from the bit length of the order, and take the smaller integer where \eqref{eq:mass-simple} requires it. Exact real logarithms never enter this calculation.

In the group of \eqref{eq:flag-extension}, a restriction on one set of flags can change the choices on every other set. The diagonals of Proposition~\ref{prop:diagonals} describe one way this happens. The equation $x+y+z=0$ showed a different kind of dependence. At an elementary abelian chief factor a whole space of choices is available, and the remaining group acts on that space by linear maps. We next develop the calculations needed to describe these choices and to find a single change of coordinates satisfying several conditions at once.
\fi
\chapter{Finite fields, algebras and modules}\label{ch:algebras}
\ifoutline\else
When a layer of the group is elementary abelian, the available changes of a partial match form a vector space. The permutations still allowed act on it by matrices. We need to compare several such actions in one choice of coordinates and to recover the changes that disappear on passing to a quotient. This chapter develops the finite field and algebra computations that make these two operations effective. The same fields give us a second way to present a simple group. In its matrix presentation the stabilizers of successive vectors will divide a large orbit into much smaller pieces.
\fi

\section{Explicit fields}\label{sec:explicit-fields}
\ifoutline\else
Consider a row vector with two coordinates. In a field $F$, the matrices
\begin{equation}\label{eq:first-shear}
       u_c=\begin{pmatrix}1&c\\0&1\end{pmatrix}
       \quad\text{give}\quad
       (1,0)u_c=(1,c),\qquad (0,1)u_c=(0,1).
\end{equation}
They fix the second coordinate line pointwise and act trivially on the quotient by that line. If we recorded the two actions separately, every value of $c$ would give exactly the same record. Yet the first vector in \eqref{eq:first-shear} has $|F|$ possible images. To reconstruct a map from a calculation on successive quotients we have to recover the freedom represented here by $c$.

Two issues already appear in this example. The field might be far too large to list, even if an element takes little space to write. And a map with a given effect on the quotients must work on the original space, where it can be subject to additional equations. We begin with the first issue. The algorithms below will eventually be applied to algebras of matrices as well as to single vectors.

% PP Pseudo-Proofs/3_algebra/1_fields.md#3_algebra/1_fields::def::field_data
\begin{definition}\label{def:field-data}
An \emph{explicit field} $F$ of characteristic $p$ and degree $e$ over $\F_p$ is given by structure constants for multiplication in a prime-field basis, or by a monic irreducible polynomial and the associated power basis. An \emph{explicit embedding} is specified on a basis. Write $U\Ge16$ for a size bound including the data, $p$ by value, the degrees of input polynomials and requested extensions, and the total dimensions of the given spaces. For a supplied tower we include the prime-field degree of its top field.
\end{definition}

A multiplication table here has $e^2$ products of basis elements, each with $e$ coordinates. In a power basis we compute the same products by reducing powers of the generator. In either case, multiplying by a fixed element is a linear map, and solving for the preimage of $1$ inverts a nonzero element. We can therefore use elimination over $F$ in polynomial bit cost. Binary powering to an exponent $m>0$ takes $O(1+\log m)$ field multiplications. For instance $|F|=p^e$ has $O(1+e\log p)$ bits. Trying all $p$ elements of the prime field is allowed, while trying all $p^e$ elements of $F$ is generally too expensive.

We recall the finite-field facts behind the algorithms \citep[Chapter~2]{LN97}. For a field of size $q$, its extension of degree $m$ is the set of roots of $X^{q^m}-X$ in an algebraic closure. These are distinct by the derivative, and the power law in characteristic $p$ gives closure under field operations. Conversely every element of a field with $q^m$ elements satisfies this equation by the order of its multiplicative group. The $q$-power map, the relative \emph{Frobenius}, has order $m$ on this extension. For $a\mid m$ its $a$th power fixes the unique subfield of size $q^a$. Indeed these roots are also roots of $X^{q^m}-X$. Every intermediate field occurs this way by multiplication of degrees. In particular the length of the Frobenius orbit of an element is its degree over the base. The product of $X$ minus the distinct orbit elements is fixed by Frobenius, and any polynomial over the base vanishing at one element vanishes throughout that orbit.

For $L/D$ of degree $m$ with $|D|=q$ use
\begin{equation}\label{eq:field-trace-norm}
    \Tr_{L/D}(a)=\sum_{i=0}^{m-1}a^{q^i},\qquad
    N_{L/D}(a)=\prod_{i=0}^{m-1}a^{q^i}=a^{(q^m-1)/(q-1)} .
\end{equation}
Both values lie in $D$. The trace is a nonzero $D$-linear functional, since the polynomial defining it is nonzero of degree less than $|L|$. This proves surjectivity even if $p$ divides $m$ and the trace of $1$ vanishes. The group $L^\times$ is cyclic. Indeed a finite abelian group has an element whose order is its exponent, obtained by multiplying elements attaining the largest prime powers after removing their coprime parts. If this exponent $h$ were less than $|L^\times|$, the polynomial $X^h-1$ would have too many roots. The norm in \eqref{eq:field-trace-norm} thus maps $L^\times$ onto $D^\times$. This existence proof gives no efficient way of finding a generator of $L^\times$. We shall avoid needing one.

\subsection*{Splitting with only prime-field searches}

An element $a$ with $a^2=a$ is an \emph{idempotent}. In a field the only such elements are zero and one. In a product of fields we may choose zero or one separately in each coordinate. A nonzero idempotent is called primitive if it cannot be written as a sum of two nonzero orthogonal idempotents, where orthogonality means that both products vanish. In a product of fields primitive idempotents single out individual factors. The following calculation finds the factors without knowledge of the coordinates.

% PP Pseudo-Proofs/3_algebra/1_fields.md#3_algebra/1_fields::lem::field_factors
\begin{lemma}\label{lem:field-factors}
In deterministic time $U^{O(1)}$ one can separate the primitive idempotents of a given product of finite fields of characteristic $p$, factor a nonzero polynomial over $F$ with multiplicities, convert the two field descriptions, and construct embeddings over a specified common subfield when relative degrees permit.
\end{lemma}

\begin{proof}
The empty product has no primitive idempotents. In a product of $s\Ge1$ fields of characteristic $p$ the fixed space of the $p$-power map is $\F_p^s$. Compute it by prime-field linear equations. If its dimension is one the product has a single factor. Otherwise take a fixed element $a$ outside the prime-field span of $1$. The indicators of the coordinates where $a$ has value $c$ are
\begin{equation}\label{eq:split-idempotents}
                   1-(a-c1)^{p-1}\qquad(c\in\F_p).
\end{equation}
The nonzero ones split the algebra into at least two pieces. Multiply the algebra basis by each such idempotent to obtain the corresponding ideal, and continue there with that idempotent as identity. The number of final pieces is at most the starting dimension.

For polynomial factorization first remove the leading coefficient. A constant needs no further work. For a monic $f$ of degree $n>0$ work in $A=F[X]/(f)$. It may contain nilpotents, so we cannot simply assume a product of fields. For a prime-field basis of $A$ form successively
\begin{equation}\label{eq:trace-test}
     T_0(w)=0,\qquad T_k(w)=\sum_{i=0}^{k-1}w^{p^i},\qquad
     T_{k+1}(w)=w+T_k(w)^p .
\end{equation}
For each basis vector $w$, each $0\Le k<en$ and $c\in\F_p$, take the gcd of $f$ with a polynomial representing $T_k(w)-c$. On finding a proper factor of positive degree recurse on that factor and the exact quotient.

Suppose all tests fail although $f$ has a proper irreducible factor $g$. Write $\pi:A\to D=F[X]/(g)$ and take $k=e\deg g$. Modulo $g$, $T_k(w)$ is the absolute trace of $\pi(w)$. With this trace as $c$ the gcd contains $g$ and must therefore be $f$. Thus equality with the scalar holds already in $A$. Both sides are prime-field linear, giving
\begin{equation}\label{eq:trace-contradiction}
             T_k(w)=\Tr_{D/\F_p}(\pi(w))\,1_A\qquad(w\in A).
\end{equation}
For $0\ne z\in\ker\pi$ we get $T_k(z)=0$, so $z^{p^k}-z=T_k(z)^p-T_k(z)=0$. The element $u=z^{p^k-1}$ belongs to the kernel, satisfies $zu=z$ and is a nonzero idempotent, as follows on multiplying $zu=z$ by $z^{p^k-2}$. Lift an element of $D$ of absolute trace one to $x\in A$. We have $T_k(ux)=0$ by \eqref{eq:trace-contradiction}, whereas $u^{p^i}=u$ gives $T_k(ux)=uT_k(x)=u$. This contradiction proves irreducibility at every unsplit leaf. The tests in \eqref{eq:trace-test} therefore handle repeated factors too. There are at most $2n-1$ nodes because a split divides the degree additively, and at most $p(en)^2$ gcd tests per node.

We next find a field generator in given coordinates. For an extension $L/K$ of degree $m>1$, put $q=|K|$. For each prime $r\mid m$ write $r^a$ for its exact power in $m$. By linear equations choose an element $u_r$ fixed by the $q^{r^a}$-power map and moved by the $q^{r^{a-1}}$-power map. The two fixed spaces have dimensions $r^a$ and $r^{a-1}$ over $K$. The sum of the $u_r$ generates $L$ over $K$, since the $q^{m/r}$-power map moves exactly the term $u_r$. Thus the sum lies in no maximal proper intermediate field. The first dependence among its powers gives its minimal polynomial. A root in the target field gives the embedding by evaluation. Find one by the factorization above, using the given map on the base coefficients. Such a root exists exactly when $m$ divides the target degree. For $m=1$ use the given map on $K$. All integer factorizations here are of degrees at most $U$.
\end{proof}

\begin{lemma}\label{lem:field-extension}
One can construct an extension of $F$ of any prescribed positive degree $m$ in deterministic time $U^{O(1)}$. The intermediate fields and polynomial quotient algebras in the construction have prime-field dimension at most $em^2$.
\end{lemma}

\begin{proof}
% PP Pseudo-Proofs/3_algebra/1_fields.md#3_algebra/1_fields::lem::field_extension
Factor $m$ by trial division and construct one prime degree $r$ at a time over the current field $K$. If $r=p$, choose $a\in K$ of nonzero absolute trace by testing a basis. For a root $\alpha$ of $X^p-X-a$ the successive $p$-power translates of the equation telescope, giving
\begin{equation*}
              \alpha^{|K|}-\alpha=\Tr_{K/\F_p}(a).
\end{equation*}
The $|K|$-power map translates $\alpha$ by a nonzero prime-field element. Its first return occurs after $p$ iterations, so the polynomial is irreducible over $K$.

Suppose $r\ne p$. Factor $X^r-1$ over $K$ and adjoin a root other than one. The field $D$ obtained has degree at most $r-1$ over $K$. In $D$ extract successive $r$th roots of this root by Lemma~\ref{lem:field-factors} until no root exists. Each extraction multiplies its order by $r$, so there are at most $\log |D|$ extractions. Call the last element $a$. If $\alpha^r=a$ in an algebraic closure, the $|D|$-power map sends $\alpha$ to $\zeta\alpha$ with $\zeta^r=1$. All these roots of unity lie in $D$ and $\zeta\ne1$ by the stopping rule. Hence the orbit has length $r$, so $X^r-a$ is irreducible over $D$.

The extension so constructed has degree $r[D:K]$ over $K$. Take the fixed space of the $|K|^r$-power map by linear equations. It is the required field of degree $r$ over $K$. Store its multiplication in a basis before the next step. Since $[K:\F_p]\Le em/r$ at this step, even the degree-$r$ quotient over $D$ has prime-field dimension at most $em^2$. The exponent lengths and the number of field operations are polynomial in $U$.
\end{proof}

The remaining field calculation reverses the norm. A search for a generator of a large multiplicative group would raise the question of factoring its order. Only primes dividing the relative degree are needed.

% PP Pseudo-Proofs/3_algebra/1_fields.md#3_algebra/1_fields::lem::norm_preimage
\begin{lemma}\label{lem:norm-preimage}
Given $L/D$ of degree $m$ and $v\in D^\times$, one can construct $z\in L^\times$ with $N_{L/D}(z)=v$ in deterministic time $U^{O(1)}$.
\end{lemma}

\begin{proof}
Put $q=|D|$. Remove from $q-1$ the full powers $r^b$ of all primes $r$ dividing $m$, leaving a factor $s$ coprime to $m$. For each nontrivial factor $a$ of this pairwise coprime decomposition, take an exponent congruent to one modulo $a$ and zero modulo $(q-1)/a$. Raising $v$ to these exponents gives components of orders dividing the respective $a$, with product $v$. The component $w$ for $s>1$ is the norm of $w^i$ where $mi\equiv1\bmod s$, because on $D^\times$ the norm is the $m$th power. An empty product gives $1$.

For $r\mid\gcd(q-1,m)$ find the exact $r$-part $r^a$ of $q^m-1$. In $L$ take a nonidentity root of $X^r-1$ and extract $r$th roots until obtaining an element $g$ of order $r^a$. This succeeds by cyclicity of the $r$-primary subgroup, in which every element of order less than $r^a$ is an $r$th power. By \eqref{eq:field-trace-norm} the exponent of the norm has $r$-part $r^{a-b}$. Thus $h=N_{L/D}(g)$ has order $r^b$ and generates the subgroup containing the desired component.

To write that component as $h^j$, raise it to $r^{b-1}$ and compare with the $r$ powers of $h^{r^{b-1}}$. This determines a digit $j_0\equiv j\bmod r$. Divide by $h^{j_0}$ and repeat with generator $h^r$ and an exponent having one fewer digit. The preimage is $g^j$. Multiply these preimages and the one for $s$. There are at most $\log(q^m)$ extractions or digits for any prime and each search has degree or length at most $r\Le m$. We factored $m$ and used divisions by its primes on larger integers, all of polynomial bit length.
\end{proof}
\fi

\section{Classical groups on short vectors}\label{sec:classical-covers}
\ifoutline\else
% PP Pseudo-Proofs/3_algebra/3_models.md#3_algebra/3_models::def::classical
Let $T$ be a nonabelian simple group and let $\mu(T)$ be the minimum index in \eqref{eq:min-index}. In Chapter~\ref{ch:graph-reduction} the graph degree bounded the number of flags with a specified first endpoint. A simple factor on these flags has $\mu(T)\Le d$. To keep the number of choices polynomial in $d+2$ we can spend $O(\log\mu(T))$ bits on one choice. For example, a point of the projective space of $\F_q^h$ is determined by a nonzero vector up to a scalar. To use that vector as a position, we need a lower bound on the degree of \emph{every} faithful permutation action of the simple group. We obtain one from the characters of a single row.

\begin{definition}\label{def:large-classical}
For a \emph{large classical model} consider the classical groups in Table~\ref{tab:cfsg} with natural dimension $h\Ge16$ and field parameter $q$. Let $Q=q^2$ in the unitary case and $Q=q$ otherwise. Before taking scalar classes let $\widetilde T$ be the special linear group, the special unitary group, the symplectic group or the derived group of the full isometry group of a nonsingular quadratic form, respectively. The symplectic case requires even dimension. In odd orthogonal dimension we use $q$ odd. Both signs occur in even dimension. For these groups and their defining forms see \citet[Chapters~2 and~3]{Wilson09} and \citet[Definitions~0.2.7 and~0.2.8]{Harrigan21}. We take $T$ to be the image of $\widetilde T$ modulo scalars as in Table~\ref{tab:cfsg}.
\end{definition}

% PP Pseudo-Proofs/3_algebra/3_models.md#3_algebra/3_models::lem::hyperbolic
\begin{lemma}\label{lem:classical-row}
For these groups the map $\widetilde T\to T$ has scalar kernel and
\begin{equation}\label{eq:classical-efficiency}
                h^2\log Q\Le64\log|T|,\qquad h\log Q=O(\log\mu(T)).
\end{equation}
\end{lemma}
\begin{proof}
In the linear case use the whole $j=h$ dimensional space. In all other cases take $j$ hyperbolic pairs. We have $j=h/2$ in the symplectic and split even orthogonal cases, $j=\lfloor h/2\rfloor$ in the unitary and odd orthogonal cases, and $j=h/2-1$ in the nonsplit even orthogonal case. In particular $j\Ge(h-2)/2$. In the paired coordinates $(x,y)$ the symplectic, Hermitian and quadratic forms are respectively
\begin{equation*}
 x(y')^{\mathsf T}-y(x')^{\mathsf T},\qquad
 x((y')^q)^{\mathsf T}+y((x')^q)^{\mathsf T},\qquad xy^{\mathsf T}.
\end{equation*}
Any remainder is a nonsingular line or an anisotropic plane. On the plane use the norm from $\F_{q^2}$ to $\F_q$.

In the linear case let $A\in\SL_j(q)$ act naturally. In the paired cases let it act by $A$ on the first space and by $(A^{-1})^{\mathsf T}$ on the second, fixing the remaining part. This preserves the forms, since the entries in the Hermitian case lie in the fixed field. The determinant is one. In the unitary case the natural matrices of $\SL_j(q)$ are extended to the larger field. For the quadratic forms the image lies in the derived group by perfection of $\SL_j(q)$. The elementary additions $E_{uv}(a)$ generate by elimination. On two rows we have
\begin{equation*}
 E_{12}(a)E_{21}(-a^{-1})E_{12}(a)
     =\begin{pmatrix}0&a\\-a^{-1}&0\end{pmatrix}\qquad(a\ne0).
\end{equation*}
This gives signed interchanges and, by taking products, reciprocal scalings. Each addition is a commutator of additions through a third row.

Only the identity in the upper unitriangular subgroup acts as a scalar. The definition of the projective group gives the kernel assertion and
\begin{equation*}
                |T|\Ge q^{j(j-1)/2}.
\end{equation*}
Since $j-1\Ge h/4$ and $Q\Le q^2$, this proves the first inequality.

Now retain only the entries above the diagonal in the first row. Their group $U$ is the additive group of $\F_q^{j-1}$. The copy of $\SL_{j-1}(q)$ in the last $j-1$ rows normalizes it. For any fixed nontrivial additive character $\chi$ of $\F_q$, the characters of $U$ are
\begin{equation*}
                   x\longmapsto\chi(xz),\qquad z\in\F_q^{j-1},
\end{equation*}
with $z$ a column. Distinct columns give distinct characters because every nonzero linear functional is onto, and the number of columns is $|U|$. The normalizing group acts transitively on the nonzero columns. Extend one column to a basis and adjust the determinant on a second column.

Restrict a faithful complex permutation representation of degree $\mu(T)$ to $U$. Its matrices are simultaneously diagonalizable, and at least one nontrivial character occurs because $U$ acts faithfully. The normalizer carries its eigenspace to one for every nontrivial character. Thus
\begin{equation}\label{eq:row-index}
                           \mu(T)\Ge q^{j-1}-1 .
\end{equation}
Together with $j-1\Ge h/4$ this gives the second estimate of \eqref{eq:classical-efficiency}.
\end{proof}

% PP Pseudo-Proofs/3_algebra/3_models.md#3_algebra/3_models::lem::families
% PP Pseudo-Proofs/3_algebra/3_models.md#3_algebra/3_models::prop::models
\begin{proposition}\label{prop:linear-model}
Given a multiplication table of a nonabelian simple group $T$ other than $A_j$ for $j\Ge7$, we can make one of the following choices in time polynomial in $|T|$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Use the bound $\log|T|=O(\log\mu(T))$.
\item Give a listed group $\widetilde T\Le\GL_h(Q)$ satisfying \eqref{eq:classical-efficiency}, with an explicit surjection onto $T$ and scalar kernel.
\end{enumerate}
The constant in the first choice is absolute.
\end{proposition}
\begin{proof}
Write $t=|T|$. Try the four classical families of Lemma~\ref{lem:classical-row} for the parameters satisfying $h\Ge16$ and $Q^{h^2}\Le t^{64}$. It suffices to try $h\Le64\lceil\log(t+1)\rceil$ and prime powers $q\Le t^{64}$. All these tests can be made with integers. Construct the fields by Lemma~\ref{lem:field-extension}. In particular the characteristic charged by value is at most $t^{64}$.

There are at most $t^{64}$ matrices per candidate. Test invertibility and the required determinant and form conditions. For the orthogonal groups test the quadratic values on the basis vectors as well as the polar form on pairs. This determines the quadratic form also in characteristic two. Form the derived group of the isometry group by generating from its commutators. We now have the full multiplication tables and can divide out the scalar matrices. A generating pair of $T$ exists by Lemma~\ref{lem:outer}. Find one by trying pairs, and try every pair of images in a candidate quotient of order $t$. Propagate along the two generators and their inverses, rejecting inconsistent or nonbijective assignments. Check every surviving bijection on the two multiplication tables. Every isomorphism occurs in this search. A success supplies the second choice, including a list of the lifts of each element.

If there is no success, \eqref{eq:classical-efficiency} excludes all the large classical cases. For a simple group of Lie type of rank $s$, let $e$ be the least degree of a nontrivial irreducible complex representation. By \citet[Proposition~2.3]{GPS20},
\begin{equation}\label{eq:rank-index}
                           |T|<e^{8s^2}\Le\mu(T)^{8s^2}.
\end{equation}
Indeed the action on the cosets of a subgroup of index $\mu(T)$ gives a nontrivial complex permutation representation. Complete reducibility gives a nontrivial constituent. In even characteristic the odd-dimensional orthogonal series is accounted for by the symplectic series. The remaining classical ranks are bounded by fifteen, and the exceptional types have rank at most eight. The Tits group, the sporadic groups, $A_5,A_6$ and the finitely many exceptional small parameters are covered by increasing the constant, since $\mu(T)\Ge2$. This proves the first choice.
\end{proof}

Here we paid for matrix enumeration with a multiplication table. Proposition~\ref{prop:effective-letters} supplies that table in the cases where we shall use the search. Observe the two different expenses in \eqref{eq:classical-efficiency}. Listing matrices may cost a polynomial in $|T|$, but a single vector has at most $Q^h=\mu(T)^{O(1)}$ possible images. In the next chapter we shall arrange to branch on objects of the second size. We first develop the algebra needed for actions supplied only by generators.
\fi

\section{Modules and endomorphisms}\label{sec:modules-and-endomorphisms}
\ifoutline\else
Return to the two-dimensional space of \eqref{eq:first-shear}. The set of shear matrices is a group, and adding the diagonal matrices and taking linear combinations gives the algebra
\begin{equation}\label{eq:triangular}
      A=\biggl\{\begin{pmatrix}a&c\\0&b\end{pmatrix}:a,b,c\in F\biggr\},
      \qquad
      J=\biggl\{\begin{pmatrix}0&c\\0&0\end{pmatrix}:c\in F\biggr\}.
\end{equation}
Here $J$ is an ideal, meaning a subspace closed under multiplication by $A$ on both sides. We have $J^2=0$, and reading the diagonal entries gives a surjective homomorphism $A\to F\times F$ with kernel $J$. Exactly the matrices with $ab\ne0$ are units. In particular every lift of $(1,1)$ is a unit. The lifts differ on the first vector by elements of the invariant line $F(0,1)$, as shown in Figure~\ref{fig:triangular}.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[font=\small,text=Ink,x=1cm,y=1cm,
   copy/.style={draw=Ink,line width=.7pt,inner sep=4.6pt,align=center},
   note/.style={font=\footnotesize,align=center,text=Accent}]
  \node[copy] (left) at (-3.6,1.15) {$u_0=\begin{pmatrix}1&0\\0&1\end{pmatrix}$};
  \node[copy] (right) at (3.6,1.15) {$u_c=\begin{pmatrix}1&\color{Accent}c\\0&1\end{pmatrix}$};
  \node[note] at (0,1.47) {modulo $J$};
  \node[copy,fill=Accent!9] (d) at (0,.87) {$(1,1)$};
  \draw[gi arrow] (left.east)--(d.west);
  \draw[gi arrow] (right.west)--(d.east);
  \node (v) at (-3.6,-1.06) {$(1,0)$};
  \node (w) at (3.6,-1.06) {$(1,c)$};
  \draw[gi arrow] (left)--node[left]{$(1,0)u_0$} (v);
  \draw[gi arrow] (right)--node[right]{$(1,0)u_c$} (w);
  \draw[gi arrow,dashed] (v.east)--node[above]{$+\,(0,c)$} (w.west);
  \node[note] at (0,-1.57) {difference in $F(0,1)$};
\end{tikzpicture}
\space
  \caption{Two lifts with identical diagonal data in $A/J$. The solid arrows toward the middle read the diagonal. The vertical arrows evaluate the two maps at the same row vector. The dashed arrow gives the adjustment still available after passing to the quotient.}
  \label{fig:triangular}
\end{figure}

% PP Pseudo-Proofs/3_algebra/1_fields.md#3_algebra/1_fields::prop::module_factors
\begin{definition}\label{def:modules}
An \emph{algebra} is an associative finite-dimensional $F$-algebra $A$ with identity. Its group of \emph{units} is $A^\times$. A \emph{right module} $V$ is a finite-dimensional $F$-space with an $F$-bilinear operation $(v,a)\mapsto va$ satisfying $v1=v$ and $(va)b=v(ab)$. A \emph{submodule} is an invariant subspace. A nonzero module is \emph{simple} if its only submodules are zero and itself. A \emph{semisimple module} is a direct sum of simple modules. A nonzero module is \emph{indecomposable} if it has no direct sum decomposition into two nonzero submodules.
\end{definition}

Use row vectors and multiply their maps in order of application, including in endomorphism algebras. Left modules can be read as right modules over the opposite algebra, whose multiplication is reversed. This preserves submodules and module maps. A matrix action of a group gives a module over the span of the matrices. Indeed the span is closed under multiplication by the group law, and invariance under the group is equivalent to invariance under the span. For more general lists of matrices, adjoin the identity and close their span under right multiplication by the generators. At stability this space contains all words, and a strict enlargement raises its dimension by at least one. On an $n$-dimensional space we obtain the \emph{action algebra} in at most $n^2$ enlargements without enumerating a matrix group.

A \emph{composition series} of $V$ is a filtration by submodules with nonzero simple successive quotients. For the natural module of \eqref{eq:triangular} we obtain the series
\begin{equation}\label{eq:triangular-series}
                0<F(0,1)<F^2.
\end{equation}
The two links carry the actions of $b$ and $a$, in that order. The series does not split. Any complementary line would have to be spanned by $(1,x)$ for some $x$, but $u_1$ takes this vector to $(1,x+1)$ off the line. In fact every invariant line is $F(0,1)$, so this module is indecomposable. The two diagonal characters alone describe the split module as well. A comparison of modules must be able to distinguish them.

For right modules $V,W$ a \emph{module map} is an $F$-linear map $u$ with $(va)u=(vu)a$ for all $a\in A$. We store an algebra by structure constants or by matrices generating it, and a module by the matrices of the specified generators. With the same generator labels on both sides, the equations for a map are
\begin{equation}\label{eq:intertwiners}
             M_i u=u N_i\qquad(1\Le i\Le l).
\end{equation}
Their solution space is $\Hom_A(V,W)$. They imply all the corresponding equations for sums and products of the generators. If only two lists of matrices are given, one may use the algebra generated on $V\oplus W$ by their simultaneous block diagonal actions. For $V=W$ the solution space is itself an algebra $\End_A(V)$, the \emph{commutant} of the action. Its idempotents give invariant splittings
\begin{equation*}
                     V=Ve\oplus V(1-e).
\end{equation*}
Conversely the projection onto one summand along the other is a module idempotent.

\subsection*{From a simple module to its scalars}

Every nonzero map between simple modules is an isomorphism, since its kernel and image are submodules. Thus for a simple module $S$ the algebra $E=\End_A(S)$ is a division ring. In our setting it is a field. We recall the short counting proof of this finite division ring theorem, also known as Wedderburn's little theorem. The general structure theory underlying the discussion can be found in \citet[Chapters~1--2]{Lam01}.

Let the center of a finite division ring have $q$ elements and let the dimension over it be $m$. For a noncentral element its centralizer is a division subring of size $q^a$ where $a$ is a proper divisor of $m$, by taking dimensions over that subring. The class equation for the multiplicative group therefore reads
\begin{equation*}
         q^m-1=q-1+\sum_i\frac{q^m-1}{q^{a_i}-1},
                 \qquad a_i\mid m,\quad a_i<m .
\end{equation*}
The sum is over the noncentral conjugacy classes. If $m>1$, the cyclotomic factor $\Phi_m(q)$ divides the left side and every term of the sum by the factorization of $X^m-1$ into the polynomials for roots of each exact order. These polynomials have integral coefficients by successively dividing by monic factors of smaller order. Hence $\Phi_m(q)$ divides $q-1$. But every primitive $m$th root of unity $\zeta$ has $|q-\zeta|>q-1$, so their product in absolute value exceeds $q-1$. This contradiction proves $m=1$.

If $V$ is semisimple, group its simple summands according to isomorphism type. Distinct types have no nonzero maps between them. Therefore the sum of all simple submodules of type $S_i$, called the \emph{isotypic component} of that type, is exactly the sum of the chosen copies of $S_i$. To see independence of the decomposition, project any other copy onto each chosen summand and apply the assertion about maps. Choosing isomorphisms within each type gives
\begin{equation}\label{eq:semisimple-commutant}
          V\simeq\bigoplus_i S_i^{m_i},\qquad
          \End_A(V)\simeq\prod_i\Mat_{m_i}(E_i),
          \qquad E_i=\End_A(S_i).
\end{equation}
The $(j,k)$ entry of a block records the map from copy $j$ to copy $k$. The primitive idempotents of the center project onto the whole isotypic components, while diagonal matrix units project onto individual copies.

We record why semisimple modules admit enough complements. Given a submodule $W$ of a sum of simple submodules, start with $W$ and adjoin the simple summands one at a time whenever they are not already contained in the sum. Each adjunction is direct by simplicity, and at the end the adjoined pieces complement $W$. Projection onto $W$ now expresses it as a sum of images of simple modules. Each nonzero image is simple, and the same selection argument starting at zero makes the sum direct. Quotients are likewise semisimple. In particular a finite sum of simple submodules need not already be direct, but it is always semisimple.

\subsection*{Tensor coordinates and change of field}

Bases $e_i$ of $X$ and $f_j$ of $W$ give the basis $e_i\otimes f_j$ of the tensor product $X\otimes_F W$. A pair of maps $a,b$ acts by
\begin{equation}\label{eq:tensor-action}
              (x\otimes w)(a\otimes b)=xa\otimes wb .
\end{equation}
The pure tensors span, so the formula determines the map. Applying it to matrix units on the two factors gives every matrix unit on the product basis. In particular $\End_F(X)\otimes_F\End_F(W)$ identifies with $\End_F(X\otimes_F W)$. In the coordinates of a single isotypic component over a splitting field, one factor will carry the action on a simple module and the other will index its copies.

There is a useful way to recognize these coordinates. Let $\Mat_a(F)$ act on the right of a space $V$ with matrix units $e_{ij}$. Put $W=Ve_{11}$. For the standard rows $e_j$ of $F^a$ consider the map
\begin{equation}\label{eq:matrix-tensor}
       F^a\otimes_F W\longrightarrow V,\qquad
                         e_j\otimes w\longmapsto w e_{1j}.
\end{equation}
It is a bijection since $V$ is the direct sum of $Ve_{jj}$ and $e_{j1}$ gives the inverse on the $j$th piece. The identity $e_{1j}e_{kl}=[j=k]e_{1l}$ gives the action on the first factor in the convention of \eqref{eq:tensor-action}. A map commuting with all $e_{ij}$ must preserve $W$ and is determined by its restriction there. Conversely every endomorphism of $W$ acts on the second factor and commutes with the first. This is the precise sense in which one set of coordinates can be changed without disturbing the other.

For a finite extension $D/F$ the \emph{extension of scalars} $V_D=V\otimes_F D$ uses the same basis of $V$ with coefficients now in $D$. Extend each action matrix by the field embedding. On forgetting the extra scalars, a basis of $D$ over $F$ gives $[D:F]$ copies of the old module under the original action. Equations \eqref{eq:intertwiners} have coefficients in $F$, so elimination gives
\begin{equation}\label{eq:hom-extension}
      \Hom_A(V,W)\otimes_F D
           \simeq \Hom_{A\otimes_F D}(V_D,W_D).
\end{equation}
Indeed pivot positions are unchanged and the old basis of solutions spans all the new ones. In particular the same holds for commutants and, by taking commutation equations inside an algebra, for centers.

A subspace of $D^n$ is spanned by rows from $F^n$ exactly when it is invariant under coordinatewise $|F|$-power Frobenius. The forward direction follows by applying Frobenius to coefficients. For the converse its unique reduced row echelon matrix must be fixed entry by entry, since applying Frobenius gives another such matrix for the same subspace. This supplies a basis over $F$. Individual summands can fail this test while their sum passes it. For example, if $E/F$ has degree $m$ and $D$ contains a copy of $E$, then
\begin{equation}\label{eq:split-center}
                E\otimes_F D\simeq\prod_{\sigma:E\hookrightarrow D}D ,
\end{equation}
where the $m$ embeddings fix $F$. The minimal polynomial of a generator of $E$ splits into distinct linear factors over $D$, so evaluation at the roots gives the isomorphism. Frobenius permutes the factors transitively.

Finally, rewriting a simple module over its own endomorphism field is a different operation from extension of scalars. Here the new scalars already act on the given vectors, and the set of vectors is unchanged. To justify and implement this change of coordinates we next describe the image algebra on a simple module.
\fi

\section{The radical and matrix blocks}\label{sec:the-radical-and-matrix-blocks}
\ifoutline\else
Let $A$ act on all its simple right modules. An element that acts as zero on each of them is invisible on every link of every composition series. In \eqref{eq:triangular} the off-diagonal entries had this property. We first identify the ideal of all such elements, then show how to recover it by linear equations from a multiplication table.

\begin{definition}\label{def:radical}
The \emph{Jacobson radical} $J(A)$ is the intersection of the annihilators of all simple right $A$-modules. A two-sided ideal $I$ is \emph{nilpotent} if $I^m=0$ for some $m$, where $I^m$ is the span of all products of $m$ members of $I$.
\end{definition}

For any nonzero vector $v$ in a simple right module $S$, the map $A\to S$ given by $a\mapsto va$ is onto and its kernel is a maximal right ideal. Conversely, for a maximal right ideal $M$, the simple module $A/M$ and the vector $1+M$ give that kernel. Thus $J(A)$ is also the intersection of the maximal right ideals. There is no need to list them.

\begin{lemma}\label{lem:semisimple}
For $A\ne0$ and $J=J(A)$ one has $J^{\dim_F A}=0$. Every nilpotent ideal lies in $J$, and the quotient is a product of full matrix algebras
\begin{equation}\label{eq:wedderburn}
                         A/J\simeq\prod_i\Mat_{a_i}(E_i),
\end{equation}
over finite extensions $E_i/F$. A module is semisimple exactly when $J$ annihilates it. An element of $A$ is a unit exactly when its residue in $A/J$ is a unit.
\end{lemma}

\begin{proof}
Use the right regular module $A$, on which $A$ acts by multiplication on the right. In a composition series of this module multiplication by $J$ moves each term into the preceding one by definition. There are at most $\dim_F A$ links, so the stated power vanishes. If $I$ is a nilpotent ideal and $S$ simple, $SI$ is a submodule and cannot equal $S$, since then $SI^m=S$ for every $m$. Thus $I$ annihilates each $S$.

Choose maximal right ideals with intersection $J$. A finite collection suffices, since while the intersection is larger than $J$ some further ideal lowers its dimension. The diagonal map embeds the module $A/J$ into the direct sum of the corresponding simple quotients. By the complement argument after \eqref{eq:semisimple-commutant} it is semisimple. Every finite module killed by $J$ is a quotient of a finite sum of copies of $A/J$, by taking one copy for each generator. The reverse implication holds by the definition of $J$.

Now put $B=A/J$. A right module endomorphism of $B$ is left multiplication by its value at $1$. With our order of composition this identifies the endomorphism algebra with the opposite of $B$. Apply \eqref{eq:semisimple-commutant} to the regular module. The opposite of a matrix algebra over a field is isomorphic to that algebra by transposition. This proves the finite-field form of the Artin--Wedderburn decomposition \eqref{eq:wedderburn}. On the component $V_i$ of a module for the $i$th block the center supplies the scalars $E_i$. Applying \eqref{eq:matrix-tensor} over this field gives $V_i\simeq E_i^{a_i}\otimes_{E_i} W_i$ with $W_i=V_i e_{11}$, using the matrix units of that block.

A unit always maps to a unit. Conversely lift an inverse of the residue. Both products with the original lift differ from $1$ by elements of $J$. For $z^m=0$ the inverse of $1-z$ is $1+z+\cdots+z^{m-1}$. Thus the two products are invertible, giving a left and a right inverse of the lift, which must agree.
\end{proof}

For the triangular algebra the ideal $J$ in \eqref{eq:triangular} is now seen to be the radical. It is nilpotent and its quotient is a product of fields with zero radical. This example also indicates why taking an arbitrary lift is enough to obtain a unit, yet insufficient to control its effect on a vector.

\subsection*{Extracting the radical in small characteristic}

The trace of multiplication is an attractive first test for the radical, since nilpotent operators have trace zero. In $\Mat_p(\F_p)$ left multiplication acts separately and identically on the $p$ columns. Its trace is zero for every matrix. Higher coefficients of the characteristic polynomial can distinguish these operators, but a determinant coefficient is usually nonlinear. The point of the next construction is the order in which we impose the equations.

% PP Pseudo-Proofs/3_algebra/1_fields.md#3_algebra/1_fields::lem::radical
\begin{lemma}\label{lem:radical}
A basis of $J(A)$ can be computed by polynomial determinants and prime-field linear equations in deterministic time $U^{O(1)}$, with the algebra dimension included in $U$.
\end{lemma}

\begin{proof}
Work over $\F_p$ and put $n=\dim_{\F_p} A$. The ring is the same, and its right ideals are unchanged because the scalars belong to $A$. With $L_z$ denoting left multiplication on columns in a fixed basis, form
\begin{equation}\label{eq:radical-filtration}
\begin{aligned}
       D_z(t)&=\det(1+t L_z),\qquad I_0=A,\\
       I_j&=\{x\in I_{j-1}:[t^j]D_{xy}(t)=0\text{ for all }y\in A\}
                                    &&(1\Le j\Le n).
\end{aligned}
\end{equation}
We use $xy$ so that the successive spaces will be right ideals. We prove this and the linearity needed to compute them by induction.

Let $I=I_{j-1}$. Then $D_z(t)\equiv1\bmod t^j$ for $z\in I$, by the preceding tests with $y=1$. Take $u,v\in I$. We compare $P=1+t(u+v)$ with $Q=(1+tu)(1+tv)$ in the ring $A[t]$ with central $t$. Starting at $k=2$ and continuing through $j$, put $z_k=[t^k](Q-P)$ and replace $P$ by
\begin{equation*}
                             (1+t^k z_k)P .
\end{equation*}
The constant term one makes the coefficient at $k$ correct and the earlier coefficients stay fixed. All positive-degree coefficients of both polynomials remain in $I$, since $I$ is a right ideal and each new term starts with $z_k\in I$. Consequently the two polynomials agree modulo $t^{j+1}$ after the last correction.

Apply the left regular representation coefficientwise and take determinants. Each correction contributes $D_{z_k}(t^k)\equiv1\bmod t^{j+1}$ since $kj\Ge j+1$. It follows that
\begin{equation}\label{eq:det-additive}
                  D_{u+v}(t)\equiv D_u(t)D_v(t)\pmod{t^{j+1}} .
\end{equation}
The degree-$j$ coefficient on the right is a sum, since the lower positive coefficients vanish. Additivity gives linearity over the prime field. As $xy\in I$ for $x\in I$, the function $(x,y)\mapsto[t^j]D_{xy}(t)$ is now bilinear on $I\times A$. Test $y$ on a basis and solve for $x$. The result is a right ideal, since $(xa)y=x(ay)$, completing the induction.

For $x\in J(A)$ every $xy$ is nilpotent. The polynomial matrix $1+tL_{xy}$ then has a polynomial inverse, so its determinant is a constant and equals one. Conversely for $x\in I_n$ every $D_{xy}$ is identically one by the degree bound. At $t=1$ this says left multiplication by $1+xy$ is bijective. The preimage of $1$ is a right inverse and injectivity makes it a two-sided inverse. If a maximal right ideal $M$ omitted $x$, then $M+xA=A$ would give $1+xy\in M$ for some $y$, impossible for a unit. Thus $I_n=J(A)$. Extract an $F$-basis by elimination.

Bilinearity from \eqref{eq:det-additive} reduces the work to at most $n^2$ determinants of size $n$ per stage. Compute each polynomial determinant by elimination over $\F_p(t)$, cancelling common factors of numerator and denominator. Leading principal minors have constant term one. After elimination of an initial square block every remaining entry is a bordered minor divided by the determinant of that block, by the block determinant formula. All reduced degrees are therefore at most $n$, and the product of pivots gives the determinant. This proves the polynomial bit bound without assuming the prime field has many evaluation points.
\end{proof}

\subsection*{Finding a nonunit without a random choice}

The quotient in \eqref{eq:wedderburn} exists abstractly. A first task in making it explicit is to find a singular element of a matrix block whose coordinates as matrices have yet to be discovered. In a large field a uniformly chosen matrix may well be invertible. We need a deterministic way of obtaining an exception.

% PP Pseudo-Proofs/3_algebra/1_fields.md#3_algebra/1_fields::lem::nonunit
\begin{lemma}\label{lem:nonunit}
Given a nonzero finite-dimensional algebra $B$ over $F$, one can either certify that $B$ is a field or find a nonzero nonunit in it, in deterministic time polynomial in the explicit size including $p$.
\end{lemma}

\begin{proof}
Start with $W=0$ over $\F_p$. While the centralizer $C_B(W)$ strictly contains $W$, adjoin a basis element of the centralizer outside $W$ to the span. The vectors in the new span still commute pairwise. After at most $\dim_{\F_p}B$ enlargements we have $W=C_B(W)$. Being a centralizer, $W$ is now a unital subalgebra.

On this commutative algebra the $p$-power map is prime-field linear. A nonzero vector in its kernel is nilpotent, hence a nonunit even in $B$. Otherwise every iterate is injective, so $W$ has no nonzero nilpotents. Its radical vanishes and \eqref{eq:wedderburn} makes it a product of fields. Split it by \eqref{eq:split-idempotents}. A proper nonzero idempotent is a nonunit in $B$ since it kills its nonzero complement. This leaves a field $L=W$. If $L=B$ the test is complete.

Suppose $L<B$. Let $h=[L:\F_p]$ and $\sigma(a)=a^p$. By prime-field linear equations compute
\begin{equation}\label{eq:twisted-spaces}
 B_i=\{y\in B:ya=\sigma^i(a)y\text{ for every }a\in L\},
                              \qquad 0\Le i<h .
\end{equation}
These spaces sum directly to $B$. Indeed right multiplication by a generator of the field $L$ on the left $L$-space $B$ satisfies the separable minimal polynomial of that generator over $\F_p$. Its roots are precisely the Frobenius conjugates in $L$. The eigenspaces are \eqref{eq:twisted-spaces}, since the equation for a field generator implies it for every polynomial in the generator. Also $B_0=C_B(L)=L$. Choose the least positive $i$ with $B_i\ne0$ and a nonzero $y\in B_i$. If left multiplication by $y$ is singular, return $y$.

We may now use $y^{-1}$. By \eqref{eq:twisted-spaces} multiplication adds indices modulo $h$ and inversion of units negates them. Thus $i\mid h$, since otherwise $y^{-\lfloor h/i\rfloor}$ would have a nonzero index $h\bmod i<i$. Put $m=h/i>1$. The element $y^m$ lies in $L^\times$ and commutes with $y$, so $\sigma^i$ fixes it. Compute the fixed field $D$ of $\sigma^i$ by linear equations. It has $[L:D]=m$. Lemma~\ref{lem:norm-preimage} gives $z\in L^\times$ of norm $y^{-m}$. Now $g=zy$ satisfies
\begin{equation}\label{eq:twisted-norm}
               g^m=\Bigl(\prod_{b=0}^{m-1}\sigma^{bi}(z)\Bigr)y^m
                    =N_{L/D}(z)y^m=1.
\end{equation}
The units $1,g,\ldots,g^{m-1}$ lie in distinct summands of \eqref{eq:twisted-spaces}. Their sum is therefore nonzero, even in characteristic dividing $m$. It annihilates $1-g$, which is nonzero by the same directness. Return $1-g$. Each $B_{ji}$ for $0\Le j<m$ contains the left $L$-line $Lg^j$, so $mh\Le\dim_{\F_p}B$. This also accounts for polynomial quotients of degree at most $m$ over $L$ in the norm calculation. We use the field procedures of Section~\ref{sec:explicit-fields} and powers with polynomial bit length.
\end{proof}

\subsection*{Constructing the decompositions}

% PP Pseudo-Proofs/3_algebra/1_fields.md#3_algebra/1_fields::prop::module_factors
\begin{proposition}\label{prop:module-factors}
In deterministic time $U^{O(1)}$ one can construct the quotient map and matrix coordinates in \eqref{eq:wedderburn}, a composition series and an indecomposable decomposition of a given module, and the isotypic components of a semisimple module. For a simple module one can compute its endomorphism field $E$ and rewrite it over $E$ as an absolutely simple module, one remaining simple after any further scalar extension.
\end{proposition}

\begin{proof}
Compute the radical by Lemma~\ref{lem:radical} and the quotient by completing a basis. The center of the quotient is obtained from commutation equations. It is a product of fields by \eqref{eq:wedderburn}. Split the center by Lemma~\ref{lem:field-factors}, and multiply by its primitive idempotents to get the individual simple blocks.

Consider one such block $B$, with center $E$. Its identity is the corresponding central idempotent. We know that $B\simeq\Mat_a(E)$ for some $a$. If $B$ is a field we already have the coordinates. Otherwise take a nonzero nonunit $x$ by Lemma~\ref{lem:nonunit}. Find $y\in B$ by solving the linear equation
\begin{equation}\label{eq:inner-inverse}
                               xyx=x.
\end{equation}
On the abstract matrix space choose an inverse to $x$ from its image to a complement of its kernel and extend the map to the entire space. Then $f=xy$ is an idempotent, nonzero since $fx=x$, and proper since a right inverse of $x$ would make it a unit. Consider the two algebras
\begin{equation*}
                        fBf,\qquad (1-f)B(1-f).
\end{equation*}
These are called corners. In the abstract matrix coordinates they are full matrix algebras on complementary spaces. Their matrix sizes are positive and add to $a$. Recurse on each, using its own identity. At the leaves we obtain mutually orthogonal primitive idempotents summing to the block identity. Only the idempotents are recovered by this splitting. The original block also has maps between their images.

For one leaf idempotent $f$ obtained by iterating \eqref{eq:inner-inverse}, take the right ideal $fB$. In the abstract coordinates $f$ has rank one, so $fB$ is the natural row module, as one sees by changing $f$ into the first diagonal matrix unit. Find an $E$-basis of $fB$ and write right multiplication by the original basis of $B$ in this basis. This gives a homomorphism onto $\Mat_a(E)$ with trivial kernel, since all matrices act on the natural module. The inverse change of coordinates is linear. Thus we have recovered even the maps between the different images. The zero algebra has no blocks and needs no splitting.

Next form the action algebra $A$ of a nonzero module $V$. It acts faithfully by construction. If $J(A)\ne0$, then $VJ(A)$ is nonzero by faithfulness and proper by nilpotence. Split the composition-series problem at this submodule, working on it and the quotient. Lift the quotient series by full inverse images above the series already obtained in the submodule. If $J(A)=0$, the module is semisimple. The central idempotents give the isotypic components $V_i$. Choose an $E_i$-basis of $W_i=V_i e_{11}$ as above. Each basis vector indexes one copy of the simple row module in \eqref{eq:matrix-tensor}. Their successive sums give a composition series. A module promised semisimple has radical zero in its image algebra, so this procedure also gives the required isotypic decomposition. For the zero module use empty lists.

For a simple module, faithfulness of its action algebra forces a single block and simplicity forces one copy of the natural module. Equations \eqref{eq:intertwiners} thus compute the scalar field $E$, as is also seen from \eqref{eq:matrix-tensor}. Choose an $E$-basis of the original space by successively adjoining a vector outside the present $E$-span, testing the span over $F$ with a basis of $E$. In these coordinates the action algebra is all of $\End_E(V)$ and remains the full matrix algebra after extending scalars. This proves absolute simplicity. The underlying vectors and all generator actions are unchanged by the passage to $E$.

For a general indecomposable decomposition, apply the block construction instead to $B=\End_A(V)$. Take a full orthogonal family of primitive idempotents in $B/J(B)$, using the individual diagonal units of all its blocks. Lift the first idempotent arbitrarily to $x$. Since $x^2-x\in J(B)$, in characteristic $p$ we have
\begin{equation}\label{eq:idempotent-lift}
             f=x^{p^j},\qquad f^2-f=(x^2-x)^{p^j}=0
                         \quad\text{for }p^j\Ge\dim_F B .
\end{equation}
Only powers of one element occur, so the power law applies, and $f$ has the required residue. Continue in the corner $(1-f)B(1-f)$, which maps onto the corresponding quotient corner by multiplying lifts on both sides by $1-f$. Its kernel is nilpotent and its image semisimple, so the kernel is exactly its radical by Lemma~\ref{lem:semisimple}. Each further lift is orthogonal to those already chosen. An idempotent in a nilpotent ideal vanishes. Applying this to the complement of the sum shows that the lifts sum to one. Applying it to a possible splitting of a lift shows that the lift stays primitive. Its image is therefore indecomposable, since a direct splitting there would split the projection inside $B$.

All spaces of operators on a module of dimension $n$ have dimension at most $n^2$ over $F$. The block splitting has at most $2a-1$ nodes in a block of matrix size $a$, and splitting a composition-series problem divides the module dimension additively. There are at most $2n-1$ such nodes for $n>0$. Corners and quotients use the current algebra basis and never increase its dimension. In \eqref{eq:idempotent-lift} take the first adequate power. This proves the stated cost including the construction of all basis changes.
\end{proof}

% PP Pseudo-Proofs/3_algebra/1_fields.md#3_algebra/1_fields::prop::module_factors
\begin{corollary}\label{cor:matrix-list}
Given a finite list of endomorphisms of a nonzero $F$-space, we can find a minimal nonzero common invariant subspace deterministically in $U^{O(1)}$ bit operations. The size convention is that of Definition~\ref{def:field-data}, including the list itself.
\end{corollary}
\begin{proof}
Form the unital action algebra by closing a span under the listed maps, as after Definition~\ref{def:modules}. Its invariant subspaces are exactly the common invariant subspaces of the list. Apply Proposition~\ref{prop:module-factors} and take the first nonzero term in the composition series. Its simplicity gives minimality under inclusion. Even an empty list is allowed, in which case any line works.
\end{proof}

There is a useful distinction between this calculation and those on permutation quotients. A list of invertible matrices can generate a very large group. To find the subspace we need neither its order nor a faithful permutation action of small degree. The same construction works with singular matrices. Later we shall apply it to maps obtained by restricting operators and imposing linear conditions, situations in which the matrices themselves are readily available.

Two further consequences will be useful when the given operators normalize an algebra. An automorphism of a product of matrix algebras permutes the primitive central idempotents, since their definition uses only addition and multiplication and the identity. On a single block $\Mat_a(F)$ every $F$-algebra automorphism is effected by conjugation. Indeed the images $f_{ij}$ of the matrix units obey the same multiplication rules. Choose $0\ne w$ in the row image of $f_{11}$. The rows $w f_{1j}$ form a basis, since multiplying a proposed dependence by $f_{j1}$ isolates its $j$th coefficient. In this basis the $f_{ij}$ act as the original matrix units. Together with \eqref{eq:matrix-tensor} this shows that for $X,W$ nonzero an invertible map normalizing $\End_F(X)\otimes1$ on $X\otimes_F W$ has the form
\begin{equation}\label{eq:normalizer-tensor}
                     a\otimes b,\qquad a\in\GL(X),\quad b\in\GL(W).
\end{equation}
After cancelling the conjugating map on $X$, what remains commutes with all matrix units and acts on $W$ alone. The first map is unique up to scalar because the center of a full matrix algebra consists of the scalars. The inverse scalar then belongs on the second map.
\fi

\section{Module isomorphism}\label{sec:module-isomorphism}
\ifoutline\else
An invertible solution of the linear system \eqref{eq:intertwiners} would give an isomorphism. Solving the linear system gives a basis of a space of maps. Each basis member may be singular even if the space contains the identity, as the matrix units in dimension two illustrate. The desired invertibility condition looks nonlinear. We can instead compare two projections in one algebra whose semisimple quotient we know how to compute.

% PP Pseudo-Proofs/3_algebra/1_fields.md#3_algebra/1_fields::lem::module_isomorphism
% New argument. Use the explicit matrix coordinates of the semisimple
% quotient to compare the two projections by rank, then lift the interchange.
% PP Pseudo-Proofs/3_algebra/1_fields.md#3_algebra/1_fields::prop::module_factors
\begin{proposition}\label{prop:module-isomorphism}
Two finite-dimensional modules $V,W$ over the same explicitly given algebra can be tested for isomorphism in deterministic time $U^{O(1)}$. On success the algorithm returns an isomorphism and its inverse. The same holds for two lists of action matrices with common generator labels.
\end{proposition}

\begin{proof}
Unequal dimensions rule out isomorphism. Two zero modules admit just one. On $V\oplus W$ compute
\begin{equation}\label{eq:iso-algebra}
     B=\End_A(V\oplus W),\qquad
     e=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad f=1-e .
\end{equation}
The two projections belong to $B$. An isomorphism from $V$ to $W$ and its inverse give the off-diagonal blocks of a unit of $B$ interchanging the two summands. Conversely, suppose a unit $u\in B$ satisfies
\begin{equation}\label{eq:exchange}
                                  eu=uf.
\end{equation}
Then $u$ maps the row image of $e$ onto that of $f$. Indeed $eu=uf$ gives containment and $fu=ue$ gives the corresponding containment on the complement. Invertibility gives both equalities of images.

Use Proposition~\ref{prop:module-factors} to write $B/J(B)$ in matrix coordinates and denote residues by bars. In block $i$ a necessary condition is
\begin{equation}\label{eq:rank-test}
                    \rk_{E_i}\bar e_i=\rk_{E_i}\bar f_i .
\end{equation}
It is sufficient in that block. The two idempotents are complementary, so their row images form a direct sum. Choose bases and exchange the corresponding basis vectors. The resulting invertible matrix $\bar u_i$ satisfies $\bar e_i\bar u_i=\bar u_i\bar f_i$. Do this independently in each block. If any rank test fails, no unit of the quotient can satisfy the exchange equation.

Lift the matrix tuple to an arbitrary element $u_0\in B$ by linear equations. Its residue solves the equation, and we impose it exactly by putting
\begin{equation}\label{eq:exchange-lift}
                            u=e u_0 f+f u_0 e .
\end{equation}
This has the same residue as $u_0$, since the two terms reduce to $\bar u_0\bar f$ and $\bar u_0\bar e$. Lemma~\ref{lem:semisimple} makes $u$ a unit. Both sides of \eqref{eq:exchange} equal $e u_0 f$, proving the assertion on the original space. Restrict $u$ to $V$ and invert the resulting matrix. All coordinates, ranks and lifts are obtained in the polynomial bounds of Section~\ref{sec:the-radical-and-matrix-blocks}.
\end{proof}

For a concrete rejection, compare the natural module $V$ of \eqref{eq:triangular} with the direct sum $W$ of the two links of \eqref{eq:triangular-series}, ordering the latter so that $a$ acts on the first coordinate and $b$ on the second. Group the four basis vectors in the order $v_1,w_1,v_2,w_2$. Commuting with the two diagonal idempotents of $A$ forces an endomorphism to have two blocks $X,Y$, one for each pair. Right multiplication by the strictly upper triangular matrix unit takes $v_1$ to $v_2$ and kills the other three basis vectors. The remaining equation and its complete solution are
\begin{equation*}
       X\begin{pmatrix}1&0\\0&0\end{pmatrix}
          =\begin{pmatrix}1&0\\0&0\end{pmatrix}Y,\qquad
       X=\begin{pmatrix}a'&b'\\0&c'\end{pmatrix},\qquad
       Y=\begin{pmatrix}a'&0\\d'&e'\end{pmatrix}.
\end{equation*}
Reading $(a',c',e')$ gives a surjection onto $F^3$ with square-zero kernel. It is therefore the semisimple quotient. The projections onto $V$ and $W$ have residues $(1,0,0)$ and $(0,1,1)$ respectively. The very first component fails \eqref{eq:rank-test}. The off-diagonal action that distinguished the modules has already affected the commutation equations, before we passed to the quotient.

Equation \eqref{eq:hom-extension} describes what happens to all module maps when we extend scalars. It leaves a question about invertible maps. Could two modules first become isomorphic over the larger field? Suppose two modules become isomorphic after a finite extension $D/F$ of degree $m$. On restriction of scalars the isomorphism gives $V^{\oplus m}\simeq W^{\oplus m}$ over $F$. The commuting algebra of $(V\oplus W)^{\oplus m}$ is $\Mat_m(B)$ with $B$ as in \eqref{eq:iso-algebra}. Its radical is $\Mat_m(J(B))$, since this ideal is nilpotent and the quotient is a product of full matrix algebras by \eqref{eq:wedderburn}. In the enlarged blocks the ranks of the two projections are exactly $m$ times the ranks in \eqref{eq:rank-test}. Equality of the enlarged ranks forces equality of the original ranks. Proposition~\ref{prop:module-isomorphism} thus constructs an isomorphism over $F$. The particular isomorphism supplied over $D$ need not have entries in $F$.

% PP Pseudo-Proofs/3_algebra/1_fields.md#3_algebra/1_fields::thm::field_cost
\begin{proposition}\label{prop:algebra-cost}
With $p$ charged by value, the field, algebra and module algorithms of Sections~\ref{sec:explicit-fields}--\ref{sec:module-isomorphism} take deterministic polynomial bit time with an absolute exponent. This includes conversion to endomorphism-field coordinates, construction of the blocks over their individual centers, and witnesses for module isomorphism.
\end{proposition}

\begin{proof}
To collect the bounds, the prime-field dimensions of the action and commuting algebras on $n$ coordinates over $\F_{p^e}$ are at most $en^2$. Multiplication tables for these algebras are obtained by expressing products on bases by linear equations. A supplied multiplication table is used directly. Coordinates in an ideal, quotient, corner or center are again obtained by elimination. For field extensions the intermediate dimensions are bounded by Lemma~\ref{lem:field-extension}, and for \eqref{eq:twisted-norm} every field is already in the algebra being tested. Lemmas~\ref{lem:field-factors} and~\ref{lem:norm-preimage} use prime-field searches and searches bounded by extension degrees. In these field and module routines large field orders enter only through their binary lengths. The separate model search in Proposition~\ref{prop:linear-model} enumerates matrices at a cost polynomial in the size of the supplied group table.

At each node of the decompositions the determinant procedure \eqref{eq:radical-filtration} has a polynomial number of stages at the current dimension, with polynomial cost per determinant. The splits in Proposition~\ref{prop:module-factors} have polynomially many nodes and only use submodules, quotients or corners of the indicated dimensions. The comparison forms one commuting algebra on the sum of the two input spaces and then uses one such decomposition. This gives a polynomial in $U$ throughout and includes writing all returned matrices.
\end{proof}

When using these bounds on a nonzero elementary abelian section of a group in $\widehat\Gamma_d$, the characteristic satisfies $p\Le d$ by Definition~\ref{def:presentations-composition}. Independently, if the section comes from a cover on $v$ points, $p$ divides $v!$ and hence $p\Le v$. A zero section requires no field search. Passing to a subfield, an endomorphism field or a splitting field preserves the characteristic. These observations pay for the prime-field searches at their source. They give no permission to list an extension field. For a problem supplied separately with arbitrary matrices we keep $p$ in the size bound as in Definition~\ref{def:field-data}.
\fi

\section{Solvable transport}\label{sec:solvable-transport}
\ifoutline\else
In the module comparison we were free to choose any invertible intertwiner. If a permutation group is acting on the space we may have to find a map in that group. Even on a single line there is a distinction. Every nonzero scalar preserves the line, whereas just one multiplier takes a given nonzero vector on it to a prescribed second vector. We first recover that multiplier under a genuine linear action. Then we specify the larger transport problems for which we use a solvable-group algorithm.

% PP Pseudo-Proofs/3_algebra/2_solvable.md#3_algebra/2_solvable::def::solvable_data
\begin{definition}\label{def:solvable-data}
Let $G\Le S_s$ be given by generators. A \emph{linear action} on $V$ is specified by generator matrices $D_g$ over an explicit field $F$, with $D_{gh}=D_gD_h$. An \emph{affine action} has the form
\begin{equation}\label{eq:affine-action}
             v^g=vD_g+f(g),\qquad f(gh)=f(g)D_h+f(h).
\end{equation}
The second identity is the \emph{cocycle law}. In the affine case the input specifies $f(g)$ as well as $D_g$ for each generator. The \emph{vector transporter} takes $x$ to $y$ under the given action. The \emph{subspace transporter} for a linear action takes a given subspace onto a second one. In both problems we require the full set of group elements, represented by the empty answer or by a right coset in $G$.
\end{definition}

For data on a quotient we let the cover act through that quotient. The size $U$ includes $s$, the generator data, the field data of Definition~\ref{def:field-data} and the prescribed vectors or bases. The image of $G$ may act with a large kernel on any one object. The answer must retain the freedom in that kernel.

% PP Pseudo-Proofs/3_algebra/2_solvable.md#3_algebra/2_solvable::lem::scalar_preimage
\begin{lemma}\label{lem:scalar-preimage}
From the generator images of a homomorphism on $G$ one can find the full preimage of an element of an additive prime-field space or of $F^\times$ in deterministic time $U^{O(1)}$. This works for any $G\Le S_s$.
\end{lemma}

\begin{proof}
In the additive case impose one coordinate at a time. If the candidates form $Lz$, subtract the image of $z$ from the target and use the homomorphism on $L$ in the next coordinate. The image acts by translations on at most $p$ points. An orbit calculation gives a representative or failure, and the stabilizer of zero gives the kernel. Restore $z$ on the right. Evaluate new generators via the programs of Lemma~\ref{lem:presentations-sift}.

For a multiplicative homomorphism $\chi$, start with $|G|$, which we can compute and factor by trial division through $s$, since it divides $s!$. For each generator image start with this bound on its order and divide out a prime whenever the power with the smaller exponent is still one. The resulting orders have least common multiple $t=|\chi(G)|$ by cyclicity. For each prime power $r^a$ exactly dividing $t$, choose a generator image attaining this $r$-part. Raise the generator to the factor of its image order coprime to $r$. The resulting image has order $r^a$. Multiply these chosen group elements, one per prime, to get $u$ with $\chi(u)$ of order $t$.

A target $z\in F^\times$ lies in the image exactly when $z^t=1$. Compute its exponent and those $j_g$ of the generator images to base $\chi(u)$. For each exact prime power $r^a$ in $t$, raise the base and the element being tested to $t/r^a$. The digit calculation in the proof of Lemma~\ref{lem:norm-preimage} gives the exponent modulo $r^a$ in at most $r\Le s$ trials per digit. Combine residues by the Chinese remainder theorem. This avoids factoring $|F^\times|$.

The kernel is the normal closure in $G$ of
\begin{equation}\label{eq:scalar-kernel}
                       u^t,\qquad gu^{-j_g}\quad(g\text{ a generator}).
\end{equation}
These elements lie in the kernel. Modulo their normal closure the group is cyclic of order at most $t$ and maps onto $\chi(G)$, proving equality. Use Lemma~\ref{lem:presentations-maps} for the closure and the indicated power of $u$ as representative. At $t=1$ use $u=1$ and zero exponents. Every exponent has bit length polynomial in $U$.
\end{proof}

% PP Pseudo-Proofs/3_algebra/2_solvable.md#3_algebra/2_solvable::lem::line
\begin{lemma}\label{lem:line-vector}
Suppose $x,y\ne0$ and every member of $Lr\subseteq G$ carries $Fx$ to $Fy$ under a linear action. The elements of $Lr$ taking $x$ to $y$ can be found as a full coset or certified absent in deterministic time $U^{O(1)}$.
\end{lemma}

\begin{proof}
Since both $kr$ and $r$ carry the first line to the second, $k$ preserves $Fx$ for every $k\in L$. Read a nonzero coordinate of $x$ to compute $\lambda$ and the generator values $\chi(k)$ given by
\begin{equation}\label{eq:line-scalar}
                 yD_r^{-1}=\lambda x,\qquad xD_k=\chi(k)x .
\end{equation}
The action law makes $\chi$ a homomorphism. The equality $xD_{kr}=y$ holds exactly for $\chi(k)=\lambda$. Use Lemma~\ref{lem:scalar-preimage} in $L$ and restore $r$. The kernel computed from \eqref{eq:scalar-kernel} consists of the elements of $L$ fixing $x$. If the action descends through a denominator, its elements in $L$ have multiplier one.
\end{proof}

The same test applies to any subcoset of the line transporter. Two zero vectors admit the whole coset and a single zero gives no solution. The homomorphism in \eqref{eq:line-scalar} requires the matrix action law. Matrices determined up to scalars still act on subspaces, but their multipliers need not compose.

% PP Pseudo-Proofs/3_algebra/2_solvable.md#3_algebra/2_solvable::thm::solvable_cost
\begin{proposition}\label{prop:solvable-transport}
For an explicitly given solvable permutation group $G\Le S_s$, linear subspace transport and affine vector transport admit deterministic algorithms with cost $U^{O(1)}$ and full coset output. The polynomial exponent is absolute.
\end{proposition}

\begin{proof}
For a linear action choose a basis $a_1,\ldots,a_e$ of $F$ over $\F_p$. Write each matrix in the expanded basis and replace a subspace basis $w_1,\ldots,w_j$ by the $ej$ vectors $a_iw_k$. The subspace and its translates are unchanged as sets. Thus the transporter is unchanged. For vector comparison just expand the coordinates.

We invoke \citet[Proposition~3.17, Problems~20 and~22]{LM11}. For a permutation group in a \emph{fixed} class $\Gamma_c$ acting linearly over the prime field, these algorithms compute the entire vector or subspace transporter in time polynomial in the permutation degree, linear dimension and prime. A positive answer gives a representative and generators of the source stabilizer. Our permutation group is solvable, hence lies in $\Gamma_2$ by Definition~\ref{def:presentations-composition} whatever primes divide its order. We thus use $c=2$, dimension $e\dim_F V$ and prime $p$ charged by value. Compression by Lemma~\ref{lem:presentations-sift} preserves the polynomial cost.

For the affine case adjoin one coordinate and use the linear maps
\begin{equation}\label{eq:affine-linear}
                       (v,z)\longmapsto (vD_g+zf(g),z).
\end{equation}
Equation \eqref{eq:affine-action} proves the action law on the enlarged space. Comparing $(x,1)$ with $(y,1)$ gives precisely the affine vector transporter, including its entire stabilizer on the source.
\end{proof}

The extra coordinate in \eqref{eq:affine-linear} changes only the vector space. Proposition~\ref{prop:solvable-transport} requires the permutation group itself to be solvable. A solvable matrix image gives no such guarantee on a cover, as Figure~\ref{fig:quotient} illustrates. By the time we construct the solvable subgroup, many positions will already be constrained. How do we retain those constraints while comparing different positions by different methods? We return to compatible tables.
\fi
\chapter{Compatible tables and local actions}\label{ch:tables}
\ifoutline\else
A permutation of the boundary of a neighborhood has to pass all the tests on pairs of incidences at once. We put the allowed choices in a table and ask when the common answer can still be given by generators and a representative. The same question will let us combine local linear calculations. We give a first algorithm for the particular subspace comparison whose cost will determine the dependence on the degree.
\fi

\section{Ternary closure}\label{sec:ternary-closure}
\ifoutline\else
In the flag calculation a row can be an ordered pair of incidences. Its color says whether the two incidences end at the same vertex, what degree the first endpoint has, and whether the endpoints are adjacent. Take two copies of this string. A row in one copy can go to a row in the other only if the colors agree. Once this equality holds we may use any member of the current group sending the first row to the second. The test on that row has just two possible outcomes, an empty entry or the entire point transporter.

In a calculation on larger objects, a row may itself contain a problem that we have solved. We would like to put the answer in its entry. A map sending a set of flags to a prescribed set can still fail a test inside that set. Hence an entry can be a proper subcoset of the point transporter. The condition we retain is the rectangle law \eqref{eq:table-law}. It allows us to pass from one level of objects to another without replacing the set of surviving maps by a list.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[font=\small,text=Ink, x=1cm,y=1cm,
  row/.style={circle,minimum size=6mm,inner sep=1pt,draw=Ink,line width=.75pt,fill=white},
  lbl/.style={fill=white,inner sep=1.5pt},
  via/.style={gi arrow,line width=.9pt}]
  \node at (0,2.94) {source};
  \node at (3.66,2.94) {target};
  \node[row] (i) at (0,2.16) {$i$};
  \node[row] (j) at (3.66,2.16) {$j$};
  \node[row] (u) at (0,0) {$i'$};
  \node[row] (v) at (3.66,0) {$j'$};
  \draw[via] (i)--node[lbl,above]{$g$} (j);
  \draw[via] (j)--node[lbl,pos=.38]{$h^{-1}$} (u);
  \draw[via] (u)--node[lbl,below]{$k$} (v);
  \draw[gi arrow,dashed,draw=Ink] (i)--node[lbl,pos=.29]{$gh^{-1}k$} (v);
  \begin{scope}[xshift=6cm]
    \fill[Accent!11] (0,1.08) rectangle (2.18,2.16);
    \fill[Accent!11] (0,0) rectangle (4.36,1.08);
    \draw[gi edge] (0,0) rectangle (4.36,2.16);
    \draw[gi edge] (0,1.08)--(4.36,1.08) (2.18,0)--(2.18,2.16);
    \node at (1.09,2.58) {$j$};
    \node at (3.27,2.58) {$j'$};
    \node at (-.44,1.62) {$i$};
    \node at (-.44,.54) {$i'$};
    \node at (1.09,1.62) {$g$};
    \node at (1.09,.54) {$h$};
    \node at (3.27,.54) {$k$};
    \node at (3.27,1.62) {$gh^{-1}k$};
  \end{scope}
\end{tikzpicture}
\space
  \caption{Three entries force a fourth. The solid path uses the middle map backwards. The shaded entries contain the forward maps $g,h,k$. The unshaded entry must contain the dashed composite.}
  \label{fig:rectangle}
\end{figure}

% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::lem::solution_coset
\begin{lemma}\label{lem:bipartite}
Suppose a group $H$ acts on a set of objects, and the two sides of a table are lists of distinct objects on each side. Require $T_{ij}$ to send object $i$ to object $j$ and require the rectangle inclusion of \eqref{eq:table-law}. For any two sublists the elements of $H$ carrying one bijectively to the other through the indicated entries form an empty set or a right coset. If we group the objects into parts on each side, the entries of complete matches between parts again satisfy the rectangle inclusion.
\end{lemma}

\begin{proof}
Let $g,h,k$ match respective sublists $I\to J$, $I'\to J$, $I'\to J'$. Starting at $i\in I$ let $j=i^g$, $i'=j^{h^{-1}}$ and $j'=(i')^k$, using the object names as indices. Since $h$ maps $I'$ onto $J$, the index $i'$ exists in $I'$. The three entries in Figure~\ref{fig:rectangle} give $gh^{-1}k\in T_{ij'}$. This holds for every $i$, and the composite is a bijection from $I$ to $J'$. It proves the assertion for parts. Taking the same two sublists in all three places gives ternary closure for their set of matches. Equation \eqref{eq:ternary} then gives the coset assertion.
\end{proof}

We will use this argument to combine branches. If the branches are proved to cover all the matches between two sublists and contain only matches, the union can be compressed by Lemma~\ref{lem:presentations-cosets}. A union of cosets without such a proof could give a strictly larger answer on taking the generated subgroup. For example, the union of the two singleton cosets $\{1\}$ and $\{(1\,2\,3)\}$ is missing the square of the cycle.

The objects need not be points on the input domain. Suppose we have a large set of equivalent ways to number the elements of a structure. After looking at some positions we want to remember all numberings still possible on these positions, including their correlations. Restricting each numbering gives a set of injections. The description below is related to the labeling cosets of \citet{SW19}. We use it for transport between two given lists.

% PP Pseudo-Proofs/4_tables/1_labels.md#4_tables/1_labels::def::labels
\begin{definition}\label{def:label-state}
Let $\pi:H\to Q\Le\Sym(E)$ be onto and let $\bar M\Le Q$ preserve each of two disjoint sets $A,C\subseteq E$. Write $D=A\cup C$. A \emph{label} is a set of injections from $D$ to $E$ of the form
\begin{equation}\label{eq:restricted-label}
                L_D(\gamma)=\{(m\gamma)|_D:m\in\bar M\},
                         \qquad\gamma\in Q .
\end{equation}
A \emph{label state} has such a list on each side and a table in $H$ as in Lemma~\ref{lem:bipartite}. Labels within a side are distinct and have a common restriction to $C$, which may differ between sides. The action is postcomposition by $\pi(h)$. Call $A$ the \emph{active set} and $C$ the \emph{common set}. A solution must biject the lists.
\end{definition}

We store $A,C$, generators of $\bar M$ and one $\gamma$ per label. Every injection in a label has image $D^\gamma$, but equality of images is too weak a test for equality of labels. With $D=E$ of size three and $\bar M=A_3$, an even and an odd representative both have image $E$. The two sets of injections are disjoint. The representation in \eqref{eq:restricted-label} contains the missing information even when the common set is empty.

% PP Pseudo-Proofs/4_tables/1_labels.md#4_tables/1_labels::lem::labels
\begin{lemma}\label{lem:label-transport}
The elements of $Q$ transporting $L_D(\gamma)$ to $L_D(\delta)$ form
\begin{equation}\label{eq:label-transporter}
                     \gamma^{-1}\bar M Q_{(D)}\delta .
\end{equation}
The condition on $H$ can be imposed on a given coset by one intersection in $H$ and polynomial work. Equality of labels is preserved by restriction to every subset of $D$.
\end{lemma}

\begin{proof}
If $g$ transports the label, then $(\gamma g)|_D=(m\delta)|_D$ for some $m\in\bar M$, so $\gamma g\delta^{-1}m^{-1}$ fixes $D$ pointwise. Conversely suppose $\gamma g\delta^{-1}=p m$ with $p\in Q_{(D)}$. For $n\in\bar M$, the images of $D$ under $n$ remain in $D$. Thus
\begin{equation*}
        (n\gamma g)|_D=(np m\delta)|_D=(nm\delta)|_D .
\end{equation*}
As $n$ varies, $nm$ runs through all of $\bar M$. This gives equality of the transported sets. The two middle subgroups in \eqref{eq:label-transporter} can be interchanged because $\bar M$ normalizes the pointwise stabilizer. Compute the latter by a stabilizer chain, take the preimage under the surjection $\pi$ and intersect with the given entry. Restriction commutes with postcomposition on each injection, proving the last assertion.
\end{proof}

The proof also shows that labels for a fixed $\bar M,D$ are either identical or disjoint. One common injection supplies the same equation after cancelling its two representatives. Thus we can recognize coincidence by testing the identity in \eqref{eq:label-transporter}. In the next section we use the two ways of changing such a description. Shrinking the domain can make labels coincide. Shrinking the subgroup can break one label into many.
\fi

\section{Sparse labels}\label{sec:sparse-labels}
\ifoutline\else
Suppose $Q$ permutes a partition of $E$ into $r\Ge1$ sets, called clusters. We shall use two kinds of information about a cluster. It might be a copy of a small group on which every local map has a known formula. We can then list the possible maps between two clusters. Or a cluster might consist of $q$ letters, on which as many as $q!$ maps are possible. In this case we shall split sets of letters without enumerating the maps. The recursion on labels is common to the two situations.

\subsection*{Grouping and splitting}

% PP Pseudo-Proofs/4_tables/1_labels.md#4_tables/1_labels::lem::split
\begin{lemma}\label{lem:label-split}
Put $M=\bar M^D$, the induced group on $D$, and suppose the lists have equal size $t\Ge2$ with $|A|\Ge2$. If $M$ is intransitive on $A$, we may split $A$ into two nonempty invariant sets and use only problems on smaller active sets. Otherwise, for any proper subgroup $M'<M$, put
\begin{equation}\label{eq:split-indices}
                       I=[M:M'],\qquad J=[M^C:(M')^C].
\end{equation}
We may use $J$ problems with the same active set, each with $tI/J$ labels per side and with the preimage of $M'$ in $\bar M$ as its new subgroup. The answers suffice to recover the entire set of matches.
\end{lemma}

\begin{proof}
Write $A=A_1\sqcup A_2$ in the intransitive case. Group labels according to their restrictions to $C\cup A_1$. By Lemma~\ref{lem:label-transport} a match sends each class into a class, and applying the same argument to the inverse sends that class back. Thus sizes must agree, and we may reject unequal distributions of class sizes. For every pair of classes of the same size, solve a problem on $A_2$ with common set $C\cup A_1$. We use the original entries, which already test the full label. Each resulting entry means that one element works on the entire source class. By Lemma~\ref{lem:bipartite} these entries form a compatible table between the distinct restricted labels. Solve it with active set $A_1$ and common set $C$. A solution works on every original label by the meaning of its class entries. Conversely a full solution works in every one of the required class entries.

For the second construction lift representatives $\tau$ of the right cosets $M'\tau$ to $\bar M$. Split the label of $\gamma$ into $I$ \emph{fragments} using the representatives $\tau\gamma$ and the smaller subgroup. They partition the old label since $M$ is the image on the full domain $D$. On $C$ they have just $J$ distinct values. Indeed the preimage in $M$ of a coset of $(M')^C$ is a coset of $M'\ker(M\to M^C)$. In each preimage the number of cosets of $M'$ is
\begin{equation}\label{eq:fragment-count}
                  [M'\ker(M\to M^C):M']=I/J.
\end{equation}
Multiplying by the parent representative gives the same count for injections. On a given side all parents have the same restriction to $C$. The partition of this restriction into sets of injections for $(M')^C$ depends only on the set itself. Indeed it is the partition into orbits under precomposition by $(M')^C$. Thus the $J$ values available are common to every parent on that side.

Choose one of these values on the source side and try the $J$ target values in turn. Keep just the fragments with the selected restrictions. Each parent retains $I/J$ fragments by \eqref{eq:fragment-count}. For a fragment pair intersect its parent entry with the preimage of \eqref{eq:label-transporter} for the two fragments. The two conditions compose around an inverse, so their intersection preserves the rectangle law.

Postcomposition by a full solution takes the entire partition into fragments to the corresponding target partition, since it commutes with precomposition. Hence the solution occurs in the branch determined by the image of the chosen source restriction. Conversely any solution on the retained fragments imposes a parent entry for every source parent, since each has at least one retained fragment. This entry carries the whole parent label to its target. Two different parents have different translates, and the list sizes agree, so the induced map on parents is a bijection. We have both inclusions for the union, which can therefore be compressed by Lemma~\ref{lem:presentations-cosets}.
\end{proof}

Before making either change we reject unequal list sizes. Two empty lists impose no condition and a single pair uses its given entry. If $A=\varnothing$, common restriction already gives at most one label on either side. The other stopping rule, $|A|=1$, deserves attention. We shall use the calculation on its own several times.

% PP Pseudo-Proofs/4_tables/1_labels.md#4_tables/1_labels::lem::terminal
\begin{lemma}\label{lem:terminal-labels}
Suppose the active set consists of a single point. The problem reduces to computing the complete matches between pairs of clusters and using at most $4^r$ pairs of cluster subsets. With at most $2^u$ listed possibilities for each local map the total work and number of requests to $\CI(H)$ are bounded by $2^{O(r+u)}$ times a polynomial in the explicit input size.
\end{lemma}

\begin{proof}
The point in $A$ is fixed by $\bar M$. Its image distinguishes labels on each side since all injections in a label have that same value there and the remaining set of restrictions is common. Mark these distinct images in $E$ and put the corresponding entries on the marked points. Add a dummy row for each unmarked point on either side. Only marked-to-marked and unmarked-to-unmarked entries are allowed, the latter with the full point transporter under $\pi$. The rectangle law holds because a nonempty path stays within one kind. A bijection on the marked sets by a permutation of $E$ already sends their complements to each other.

For two clusters and one listed bijection between them intersect the point entries at all pairs specified by the bijection. Any surviving element acts as that bijection. We need only that the list include every possible local action, since a bijection unavailable in $H$ gives an empty intersection. The union over the list gives the complete cluster entry, a coset when nonempty by Lemma~\ref{lem:bipartite}.

Write $C_{ij}$ for these entries. For two equally large subsets $R,S$ of the cluster indices compute the coset $B(R,S)$ of all complete matches. Start with $B(\varnothing,\varnothing)=H$. For a fixed $i\in R$ use
\begin{equation}\label{eq:subset-table}
   B(R,S)=\bigcup_{j\in S}
        \bigl(C_{ij}\cap B(R\setminus\{i\},S\setminus\{j\})\bigr).
\end{equation}
Every match makes one of these choices for $i$, and the intersection ensures that the same group element works on both pieces. Each union is a coset or empty by the same lemma. Fill the table in order of increasing subset size. There are at most $4^r$ subset pairs and at most $r$ choices in a union. This proves the bounds.
\end{proof}

\subsection*{The number of rows and the number of calls}

% PP Pseudo-Proofs/4_tables/1_labels.md#4_tables/1_labels::def::labels
% PP Pseudo-Proofs/4_tables/1_labels.md#4_tables/1_labels::def::natural
% PP Pseudo-Proofs/4_tables/1_labels.md#4_tables/1_labels::lem::natural
We shall compare two cluster models. In the \emph{listed model} the clusters have a common size at most $2^u$, $u\Ge1$. In fixed identifications with a common set every local bijection of $Q$ belongs to a listed group of order at most $2^u$. In the \emph{natural model} clusters have size at most $q$, with no list assumed. Only equal sizes can match. Here the terminal calculation first applies \eqref{eq:subset-table} to subsets of the points within a proposed pair of clusters. Each nonempty entry is a coset in the original $H$, so any correlations with other clusters are still present. The number of subset pairs per cluster pair is at most $4^q$. Apply \eqref{eq:subset-table} again to the clusters.

% PP Pseudo-Proofs/4_tables/1_labels.md#4_tables/1_labels::thm::sparse
% PP Pseudo-Proofs/4_tables/1_labels.md#4_tables/1_labels::lem::natural
\begin{proposition}\label{prop:sparse-labels}
For an $M$-orbit $O$ in $A$, let $s$ be the number of clusters it meets and $v$ the number of its points in each such cluster. Put
\begin{equation}\label{eq:label-weight}
     w(O)=
     \begin{cases}
       3(s-1)+u\,\mathbf 1_{\{|O|>1\}},&\text{listed model},\\
       3(s-1)+3v,&\text{natural model},
     \end{cases}
     \qquad w=\max_O w(O).
\end{equation}
With $t\Ge1$ labels per side and $|A|\Ge1$, the recursion can be organized to have at most
\begin{equation}\label{eq:label-budget}
       2^{4w}(2|A|-1)t^3\ \text{nodes},\qquad
       2^wt\ \text{rows per side at any node before dummy rows}.
\end{equation}
The work and number of requests to $\CI(H)$ are bounded by a polynomial in the input size times $2^{O(r+u)}$ or $2^{O(r+q)}$, respectively.
\end{proposition}

\begin{proof}
The number $v$ is well defined by transitivity on $O$ and preservation of the cluster partition. In a grouping step every active orbit that remains has the old weight. In a transitive step $O=A$, and we choose the subgroup in Lemma~\ref{lem:label-split} to secure a drop of at least $\log I$ in $w$.

If $s>1$, stabilize a chosen set of $\lfloor s/2\rfloor$ of the active clusters in the induced action on their intersections with $A$. The stabilizer is proper by transitivity, and its index is at most $2^s$ by counting images of the chosen subset. Each new orbit meets at most $\lceil s/2\rceil$ clusters, with at most the former number of points in each. Since $3\lfloor s/2\rfloor\Ge s$ for $s\Ge2$, the weight drop suffices. If $s=1$ in the listed model, take the pointwise stabilizer of $A$. Its index is at most $2^u$, since the active action is a restriction of the action on one cluster, and every new orbit has weight zero. In the natural model with $s=1$ and $v>1$, stabilize $\lfloor v/2\rfloor$ active points setwise. The index is at most $2^v$ and the new orbits have size at most $\lceil v/2\rceil$, again giving the required drop. All these transversals can be formed by traversal of the relevant subset orbit or, for the pointwise stabilizer, of the orbit of the ordered active tuple. The latter orbit has at most $2^u$ members. Stabilizer generators and lifts are available by the orbit and stabilizer calculations of Chapter~\ref{ch:graph-reduction}.

We prove \eqref{eq:label-budget} by induction, first on $|A|$ and at fixed size on the weight. In a grouping step let $p_j,q_j$ count the classes of size $j$ on the two sides. The total of the cubes of the row counts in the first round satisfies
\begin{equation}\label{eq:grouping-cubes}
      \sum_j p_jq_jj^3
       \Le t\Bigl(\sum_jp_jj\Bigr)\Bigl(\sum_jq_jj\Bigr)=t^3.
\end{equation}
The remaining call has at most $t$ rows. Its active set is $A_1$ and those of the first round are $A_2$. Adding the multipliers $2|A_i|-1$ gives $2|A|-2$, so \eqref{eq:grouping-cubes} leaves at least one node for the parent. At a split into fragments with indices \eqref{eq:split-indices}, the sum of the child bounds is at most
\begin{equation}\label{eq:fragment-budget}
    J\,2^{4(w-\log I)}(2|A|-1)(tI/J)^3
             =\frac{2^{4w}(2|A|-1)t^3}{IJ^2}.
\end{equation}
The denominator is at least two, which pays for the parent. Terminal states require just one node. Along any path only a fragment step increases the number of rows, by at most $I$, and the sum of the $\log I$ on the path is at most the original $w$. This gives the second bound.

All subgroups in a label description remain on the original domain, and intersections of table entries are in the original group $H$. The matrices of entries, lists of representatives and transversals have polynomial size in the current row count, the domain size and the enumerations just bounded. Compress every returned coset. Thus there is no iteration of an input-size exponent along a path. Use $w\Le3(r-1)+u$ or $w\Le3(r-1)+3q$ and the terminal calculations to obtain the stated total.
\end{proof}

The separate estimates in \eqref{eq:label-budget} are useful even when the clusters are large. A transitive split within a cluster uses only the current \emph{active} points. It can be cheap even when enumerating all subsets of the cluster at a terminal is costly. The next section changes the terminal calculation but retains \eqref{eq:fragment-budget}.

% PP Pseudo-Proofs/4_tables/1_labels.md#4_tables/1_labels::cor::orbit
\begin{lemma}\label{lem:induced-rows}
Suppose the specified row action of a compatible table in $H$ factors through an image $Q$ of $H$ supplied faithfully on $D\Ge1$ points. The table can be solved using $2^{O(D)}$ times polynomial work and that many intersections in $H$.
\end{lemma}

\begin{proof}
In each row orbit take one row and its stabilizer $\bar M$ in $Q$. Compute $\bar M$ by mapping the stabilizer in $H$ onto its image, possible because the row action factors through $Q$. Use an orbit transversal to identify each row with a right coset of $\bar M$. This is \eqref{eq:restricted-label} on the entire faithful domain with the common set empty. Apply Proposition~\ref{prop:sparse-labels} with one natural cluster of size $D$ and intersect the resulting cosets over the row orbits. Empty row sets impose no condition.
\end{proof}

% PP Pseudo-Proofs/4_tables/1_labels.md#4_tables/1_labels::lem::subsets
% New argument. Complete the entries with the actual transporters and use
% the induced-row corollary on the underlying point set.
\begin{lemma}\label{lem:subset-rows}
Let $H$ act on $D$ points. A table on their subsets, on ordered triples of subsets, or on an invariant subfamily of either, can be solved with at most $2^{O(D+1)}$ intersections in $H$ and $2^{O(D+1)}$ times polynomial local work. It suffices that the entries are cosets or empty and satisfy the rectangle inclusion. An element $g$ is tested in the entry at $(i,i^g)$ for each row $i$.
\end{lemma}

\begin{proof}
There are at most $2^{3D}$ rows. Write down the induced generator actions and intersect each entry with the actual transporter of its row to its column. The latter is available by orbit and stabilizer calculations on these explicit rows. No desired element is lost, since it was tested only at its actual image. The new entries satisfy both conditions of \eqref{eq:table-law}, since the actual transporters themselves compose around rectangles. The row action factors through the permutation image on the original $D$ points. Apply Lemma~\ref{lem:induced-rows} there. For $D\Ge1$ each orbit has $t\Le 2^{3D}$ and $w\Le3D$, so \eqref{eq:label-budget} bounds both the nodes and the rows at a node by $2^{O(D)}$. Each fragment pair requires one intersection, and each terminal uses at most $D4^D$ within its single cluster. There are at most $2^{3D}$ orbits to combine. This bounds the number of intersections independently of the length of the group input. Any fixed polynomial in the expanded table size still costs $2^{O(D)}$ times a polynomial in the initial data. For $D=0$ there is at most one row, with just its own entry to test.
\end{proof}
\fi

\section{Short wreath requests}\label{sec:short-wreath-requests}
\ifoutline\else
The factor $2^{O(D)}$ of Lemma~\ref{lem:induced-rows} can be too large when $D$ is comparable to $d$. More importantly, at a table that gives rise to further requests we must keep their number polynomial in $d$ and the number of rows. We shall spend $(\mathfrak q_d N)^{O(1)}$ operations locally, using intersections of the form \eqref{eq:short-wreath}. We begin with a single primitive action and keep one chief series throughout the calculation. Fixing the series will let us bound the number of times we pay for an abelian factor.

\subsection*{Reading a chief series from the bottom}

% PP Pseudo-Proofs/4_tables/2_wreath.md#4_tables/2_wreath::lem::fixed
\begin{lemma}\label{lem:fixed-series}
Let $H$ have a primitive permutation image of degree $b\Ge2$. Lift a chief series of the image to
\begin{equation}\label{eq:fixed-series}
 H=R_0\triangleright R_1\triangleright\cdots\triangleright R_s,\qquad
                      F_i=R_{i-1}/R_i ,
\end{equation}
where $R_s$ is the kernel on the image. Suppose a compatible table has $t\Ge1$ rows with action factoring through $H/R_j$, $0\Le j\Le s$. Its entries may be arbitrary compatible cosets in $H$. Given an operation for matching children at a nonabelian link, the algorithm below solves the table in at most $t^2 b^{16}$ visits. A visit scans at most $st^2$ pairs of parent orbits for its current row count $t$ and includes the nonabelian matches there. New visits solve tables on at most $b^4$ rows at abelian links. The other operations use only polynomial work and polynomially many intersections in $H$ per visit.
\end{lemma}

\begin{proof}
For each $R_i$ from $R_j$ up to $R_0$, store an entry between two $R_i$-orbits consisting of all elements taking the first orbit onto the second and satisfying the original table throughout the first. At $i=j$ the orbits are singletons. At $i=0$ intersect the answers on the individual $H$-orbits. By normality the intermediate partitions are $H$-invariant. Compatibility of the entries follows from Lemma~\ref{lem:bipartite}.

Consider a source parent $B$ at $R_{i-1}$ and a target parent $B'$. Their children are the $R_i$-orbits they contain. If no member of $H$ takes $B$ to $B'$, their entry is empty. Otherwise choose one such $z$ by orbit search on the parents. Translate the target children back by $z^{-1}$, intersect each corresponding entry with $H_B z$ and translate it back as in \eqref{eq:restrict-table}. The unknown now belongs to the setwise stabilizer $H_B$. A single match between all these children is exactly the desired parent entry after restoring $z$. A parent with one child requires no new match. At a nonabelian link use the stated operation in $H_B$ on the entries already computed.

Suppose $F_i$ is abelian. The group $R_{i-1}$ acts transitively on the children of $B$, through $F_i$. Fix a child $C_0$ and try its target child, making at most $|F_i|$ choices. Align this child as well, using a representative in $R_{i-1}$ and restricting to the corresponding coset as before. We are left with maps fixing $C_0$. If $f\in F_i$, the child $C_0^f$ is independent of the chosen lift because $C_0$ is an $R_i$-orbit. For $h$ fixing $C_0$,
\begin{equation}\label{eq:child-conjugation}
                         (C_0^f)^h=C_0^{h^{-1}fh}.
\end{equation}
Here $h^{-1}fh$ is computed in the section. Conjugation on $F_i$ by the \emph{original} $H$ factors through $H/R_{i-1}$ by commutativity of $F_i$.

We can therefore use all elements of $F_i$ as a new row set. In entry $(f,f')$ put the aligned entry between $C_0^f$ and $C_0^{f'}$, intersected with $H_{C_0}$ and the transporter for $h^{-1}fh=f'$. Each of these three conditions satisfies the rectangle law. Repeated names for the same child introduce no restriction, since \eqref{eq:child-conjugation} sends every name of a child to a name for its actual image. Conversely every child has a name. This proves that after both alignments the new table in $H$ has precisely the required solutions. Use the same series \eqref{eq:fixed-series} with $j$ replaced by $i-1$. Restore the representatives in reverse order and combine the complete answers for the choices of target of $C_0$. The union is the full match for the parent pair, so Lemma~\ref{lem:presentations-cosets} applies.

An orbit partition has at most $t^2$ ordered pairs of parts. For each pair at an abelian link, at most $|F_i|$ visits are started on $|F_i|$ rows. For a bound $t^2 c_j$ on the total number of visits it therefore suffices to set
\begin{equation}\label{eq:visits-abelian}
       c_j=1+\sum_{\substack{i\Le j\\F_i\ \mathrm{abelian}}}|F_i|^3 c_{i-1}
          =\prod_{\substack{i\Le j\\F_i\ \mathrm{abelian}}}(1+|F_i|^3).
\end{equation}
Taking successive differences in \eqref{eq:visits-abelian} gives the product formula with $c_0=1$. With $j=0$ only intersections of entries on fixed rows are needed. Each factor in the product is at most $|F_i|^4$. The product of abelian chief-factor orders is exactly the product of abelian composition-factor orders of the primitive image, at most $b^4$ by Lemma~\ref{lem:primitive-bounds}. This proves both asserted size bounds. In particular we can list $F_i$ at an abelian step using the elementary abelian coordinates of Lemma~\ref{lem:presentations-maps}. Stabilizers in the aligned problems are recorded as subgroups of $H$, so their intersections cost no additional change of domain.
\end{proof}

\subsection*{The letters used by a small-index subgroup}

It remains to implement a nonabelian match. If a factor is $A_v$ in its natural action, $v$ can be too large to use all the letters in \eqref{eq:label-weight}. A small number of children means that the child stabilizer has small index. We shall turn this index into a bound on the number of letters that need active consideration. Write $A_X$ for the alternating group on a subset $X$, fixing its complement.

% PP Pseudo-Proofs/4_tables/2_wreath.md#4_tables/2_wreath::lem::support
\begin{lemma}\label{lem:canonical-support}
Let $U\Le A_v$, $v\Ge7$, with $[A_v:U]\Le t$. We can choose $X$ equivariantly under relabeling with
\begin{equation}\label{eq:canonical-support}
                A_X\Le U,\qquad v-|X|=O(1+\log t).
\end{equation}
The computation takes polynomial time in the natural degree with a membership test in $U$.
\end{lemma}

\begin{proof}
Join triples supporting three-cycles in $U$ to form a hypergraph on the letters. The alternating group on each nonsingleton connected component lies in $U$ by the overlapping-triple argument in Lemma~\ref{lem:double-base}. Choose the unique component of size greater than $3v/4$ if there is one, and use $X=\varnothing$ otherwise. This construction commutes with all relabelings and needs at most $\binom v3$ membership tests, since either orientation of a triple supplies the other.

If every $U$-orbit has size at most $3v/4$, an orbit or a union of orbits has size between $v/4$ and $3v/4$. In fact, in the absence of such a single orbit, accumulate smaller orbits until the total first reaches $v/4$. The setwise stabilizer of the smaller side, of size $a$, has index $\binom va$ in $A_v$, since $A_v$ is transitive on $a$-subsets. A relabeling of the wrong parity can be corrected by swapping two letters within one side. Now $\binom va\Ge(v/a)^a\Ge2^{v/4}$, so even $v$ is $O(\log t)$.

Otherwise let a large orbit have size $w>3v/4$. If its induced action is imprimitive with $b$ blocks of size $c$, $b,c\Ge2$, the index in $S_w$ of the block system stabilizer is at least
\begin{equation*}
             \Bigl(\binom{2c}{c}/2\Bigr)^{\lfloor b/2\rfloor}
                   \Ge2^{w/6}.
\end{equation*}
Pair up blocks and repartition each pair independently. Interchanging the two new blocks has no effect. Use $\binom{2c}{c}\Ge2^c$, $c-1\Ge c/2$ and $\lfloor b/2\rfloor\Ge b/3$. If instead the action is primitive and misses $A_w$, its order is at most $4^w$ by Lemma~\ref{lem:primitive-order}. Hence its index in $S_w$ is at least $w!/4^w$, which is at least $2^w$ for $w\Ge24$ by $w!\Ge(w/3)^w$. In both cases use $(v-w)!$ as an upper bound on the action on the remaining letters and allow a factor two in passing from $S_v$ to $A_v$. This gives $v=O(1+\log t)$.

Finally suppose the image on the large orbit contains $A_w$. The subgroup of $U$ fixing its complement pointwise still induces a group containing $A_w$. Otherwise that normal image meets $A_w$ trivially by simplicity, since $w\Ge6$. The quotient of the orbit image by the normal image would contain $A_w$, making $A_w$ a section of the group on the complement. This is impossible since $w!/2>(v-w)!$. Thus every triple in the large orbit occurs and the orbit is contained in $X$. Its set stabilizer gives $t\Ge\binom v{v-w}\Ge2^{v-w}$, proving \eqref{eq:canonical-support}.
\end{proof}

\subsection*{Two columns for one coordinate}

% PP Pseudo-Proofs/4_tables/2_wreath.md#4_tables/2_wreath::def::columns
Fix a parent $B$ after aligning its target. Write $D=R_{i-1}$ and $D'=R_i$ for a nonabelian link of \eqref{eq:fixed-series}, and write $F=D/D'=T^a$. With $C_0$ a chosen child, put
\begin{equation}\label{eq:child-stabilizer}
                  L=(H_B)_{C_0},\qquad M=(D\cap L)/D',
                  \qquad t_0=[F:M].
\end{equation}
The children are the $t_0$ right cosets $Mx$ via $C_0^x$, and $H_B=LD$ by transitivity of $D$ on them. Unlike the abelian link, the conjugation action on $F$ need not factor through $H/D$. We retain a second coordinate to account for it. Use
\begin{equation}\label{eq:joint-lifts}
       \widetilde H=\{(h,l)\in H_B\times L:l^{-1}h\in D\},\qquad
           x^{(h,l)}=l^{-1}xh=(l^{-1}xl)(l^{-1}h)\pmod {D'}.
\end{equation}
The subgroup condition is equality of two images modulo $D$. The formula defines a right action, since applying $(h,l)$ and then $(h',l')$ gives $(ll')^{-1}xhh'$. The diagonal copy of $L$ and $D\times1$ generate $\widetilde H$, by writing $(h,l)=(l,l)(l^{-1}h,1)$. This avoids an intersection to construct the pair group.

Write $\theta:\widetilde H\to Z$ for the map onto the permutation image on $F$ defined by \eqref{eq:joint-lifts}. The image of the child $C_0^x$ is $C_0^{l^{-1}xh}=C_0^{xh}$, so this action induces the actual child movement of $h$. Let $S\Le Z$ stabilize $M$ as a child and write $\tau_x$ for right translation by $x\in F$. Then
\begin{equation}\label{eq:child-label}
               Mx\longleftrightarrow S\tau_x,\qquad
               S\tau_x=S\tau_y\ \Longleftrightarrow\ xy^{-1}\in M .
\end{equation}
Indeed a right translation stabilizes $M$ exactly when its translating element belongs to $M$. These labels are equivariant under $Z$, since $S$ is the stabilizer in its transitive child action. Keep the joint image $J\Le H_B\times Z$ of $(h,l)\mapsto(h,\theta(h,l))$. Its first projection is onto. Pull every child entry back through that projection, including its kernel. The second projection then handles labels, while the original child constraints still hold on the first. In particular, finding a label action has not enlarged the set of admissible $h$.

We never list the points of $F$ when $|T|^a$ is large. Obtain the factors by applying Proposition~\ref{prop:quotient-algorithms} to $F$ itself, which has trivial solvable radical. Conjugation by $l$ permutes the factors and gives isomorphisms between them. An element $f=l^{-1}h\bmod D'$ is determined in each simple factor by the conjugation it induces there, since the factor is centerless. Use Proposition~\ref{prop:effective-letters} to find these maps. For a small element domain compare conjugation with the enumerated inner actions, and for an alternating letter domain use the unique letter permutation. The child representatives $x$ are obtained by orbit search with lifts in $D$. The stabilizer $S$ is generated by the conjugations of $L$, which preserve $M$, and the translations by members of $M$, since a map of \eqref{eq:joint-lifts} fixing $M$ must have $f\in M$. Use generators of $L$ for the conjugations and generators of $D\cap L$ for the translations. The intersection is available because $D$ is normal.

For example let $H_B=S_7$ act on seven children, so $D=A_7$, $D'=1$, $L=S_6$ and $M=A_6$. A transposition of two letters different from the fixed child acts by conjugation and preserves $M$. No conjugation by an element of $D\cap L$ gives that map, by uniqueness of the conjugating permutation in Lemma~\ref{lem:outer}. Nor can a translation repair the omission, since the required map fixes the identity of $F$. The distinction between the two generating sets survives even in this small action.

For $T$ outside the family $A_v$, $v\Ge7$, we could use $a$ disjoint copies of $T$ as clusters for the label calculation. A coordinate travels to another by an automorphism followed by right translation. In the fixed identifications of the factors all local maps lie in the holomorph of $T$, the group of all such composites. Its order is at most $|T|^3$ by \eqref{eq:automorphism-order}, and the pair search of Proposition~\ref{prop:effective-letters} lists it. The action on the disjoint union is faithful for $Z$. In the tuple action the image of the identity recovers the translation, after which varying one coordinate recovers its destination and automorphism. Conversely these data determine the tuple action. Thus \eqref{eq:child-label} gives a state on the entire domain in the listed model. By \eqref{eq:simple-order} one may take $u=O(r_d^2)$. This representation is affordable locally. Feeding it directly into Proposition~\ref{prop:sparse-labels} would allow too many requests. We shall use a different merge for these factors.

For $T=A_v$, $7\Le v\Le d$, use two columns of $v$ letters per factor. Suppose coordinate $i$ goes to $j$ by
\begin{equation}\label{eq:two-columns}
           z_i\longmapsto \sigma_i^{-1}z_i\sigma_i f_j ,
                    \qquad \sigma_i\in S_v,\quad f_j\in A_v.
\end{equation}
Draw $z_i$ as a bijection between the columns. Act by $\sigma_i$ on the first column and by $\sigma_i f_j$ on the second. The edge $(b,b^{z_i})$ goes to $(b^{\sigma_i},b^{z_i\sigma_i f_j})$, exactly the graph of the map in \eqref{eq:two-columns}. This checks the action law. Uniqueness of the conjugating permutation in Lemma~\ref{lem:outer} and the same identity-tuple argument show that this is a faithful representation of $Z$. Give each column its own additional two-point cluster. Order the letters of each column and exchange the two sign points precisely for an odd map to the destination column. Signs multiply, so these extra points still give an action.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[font=\small,text=Ink,x=1cm,y=1cm,
   lettr/.style={circle,draw=Ink,fill=white,line width=.65pt,inner sep=1pt,minimum size=5mm},
   chosen/.style={fill=Accent!16,line width=1pt}]
 \foreach \x/\t in {0/{first},2.6/{second},7.35/{first},9.95/{second}}{
    \node[font=\footnotesize] at (\x,2.4) {\t};
 }
 \foreach \j in {1,2,3}{
   \node[lettr] (a\j) at (0,{2.7-.9*\j}) {\j};
   \node[lettr] (b\j) at (2.6,{2.7-.9*\j}) {\j};
   \node[lettr] (c\j) at (7.35,{2.7-.9*\j}) {\j};
   \node[lettr] (d\j) at (9.95,{2.7-.9*\j}) {\j};
 }
 \foreach \pt in {a1,b2,c2,d2}{\node[lettr,chosen] at (\pt) {\phantom{1}};}
 \node at (a1) {1};
 \foreach \pt in {b2,c2,d2}{\node at (\pt) {2};}
 \draw[gi edge] (a2)--(b3) (a3)--(b1) (c1)--(d1) (c3)--(d3);
 \draw[gi arrow,line width=1.1pt,preaction={draw=white,line width=3.4pt}] (a1)--(b2);
 \draw[gi arrow,line width=1.1pt] (c2)--(d2);
 \draw[gi arrow] (3.35,.9)--node[above]{$(1\,2),\ (1\,3)$}
       node[below,font=\footnotesize]{relabel columns} (6.6,.9);
 \node at (1.3,-.69) {$z_i$};
 \node at (8.65,-.69) {$\sigma_i^{-1}z_i\sigma_i f_j$};
\end{tikzpicture}
\space
  \caption{A coordinate $z_i=(1\,2\,3)$ with $\sigma_i=(1\,2)$ and $f_j=(1\,2\,3)$. Only the three moved letters appear. Relabel the columns by $(1\,2)$ and $(1\,3)$. The new matching is the identity. Both maps swap their sign points.}
  \label{fig:columns}
\end{figure}

In Figure~\ref{fig:columns} the edge from $1$ to $2$ becomes the edge from $2$ to $2$. A mere record of the new matching would lose the fact that each column changed by an odd permutation. We use the signs precisely when we stop keeping track of individual letters.

% PP Pseudo-Proofs/4_tables/2_wreath.md#4_tables/2_wreath::lem::active
\begin{lemma}\label{lem:active-letters}
In the alternating case there is an $S$-invariant active set $A$ with $O(1+\log t_0)$ points in each of the $4a$ clusters, counting the sign clusters. The restricted labels $L_A(\gamma)$ with $\bar M=S$ distinguish all the cosets $S\gamma$ in $Z$, also after postcomposition by any member of $Z$.
\end{lemma}

\begin{proof}
Put $U_i=M\cap A_v^{(i)}$ in the $i$th simple factor. Its index in that factor is at most $t_0$, since the natural map of cosets into $M\backslash F$ is injective. Obtain $X_i$ by Lemma~\ref{lem:canonical-support}. For the triple tests lift a three-cycle from that factor to $D$ and check whether it fixes $C_0$. This works by \eqref{eq:child-stabilizer} and requires no general subgroup intersection.

For $m\in U_i$ lift $m$ to $D\cap L$. Conjugation by that lift gives the pair $(m,m)$ on the two columns of factor $i$ alone. Translation by $m$ gives $(1,m)$. Both lie in $S$ and fix the sign points. Products and inverses give two independent copies of $A_{X_i}$ with all other points fixed. This works separately for every $i$.

By normality of $D\cap L$ in $L$, conjugation by $L$ preserves $M$ and transports $U_i$ to the corresponding $U_j$. Equivariance of \eqref{eq:canonical-support} carries $X_i$ to $X_j$ under the first column map. For $f\in M$, its $j$th component normalizes $U_j$, as is seen by conjugation inside $M$. It therefore preserves $X_j$. By \eqref{eq:two-columns} the second column has the same transport property. Take all the sign points and just the letters outside $X_i$ in the two columns of each factor. This gives the required invariant set and size bound.

If two restricted labels have an injection in common, choose representatives $\alpha,\beta$ agreeing on $A$. Then $\alpha\beta^{-1}$ fixes $A$ pointwise. Fixing the sign points fixes each column as a set and makes its permutation even. Fixing the retained letters leaves support only inside $X_i$. Thus $\alpha\beta^{-1}$ belongs to the independent alternating product already shown to lie in $S$. The full cosets coincide. Restriction commutes with postcomposition, which proves the transported assertion.
\end{proof}

\fi

\section{Refining a coset action}\label{sec:coset-refinement}
\ifoutline\else
The last construction dealt with the many letters of an alternating factor by using only a few of them at a time. There is a different difficulty when we have the multiplication table of a simple group $T$ in front of us. We could try a representative for every element of $T$. Even when the trials themselves are affordable, each trial might start another intersection problem. We would like to count those problems in terms of the number of rows on which $T$ is acting. The gap between these two counts is the reason for the next construction.

% PP Pseudo-Proofs/4_tables/3_chains.md#4_tables/3_chains::def::chain
\begin{definition}\label{def:refinement}
For $V\Le T$ of index $\ell$, a \emph{refinement} of the coset action is a chain
\begin{equation}\label{eq:refinement}
       T=T_0>T_1>\cdots>T_f=B,\qquad B\Le V.
\end{equation}
Use the right cosets of $T_i$ as level $i$ of a tree. Each coset at level $i+1$ lies in a unique parent at level $i$. The leaves carry the projection $\pi:Bg\mapsto Vg$.
\end{definition}

The projection is onto and commutes with the action of $T$. A point of the original action may have several leaves over it. This small freedom will matter. We can fix a vector, then a second vector and so on, even if $V$ itself permutes the vectors we are fixing. We shall need separate bounds on the number of children of one node and on the total number of leaves.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[font=\footnotesize,text=Ink,
    tag/.style={fill=white,draw=Ink!62,rounded corners=2pt,inner sep=4pt},
    even/.style={fill=Accent!16,draw=Accent},
    row/.style={font=\scriptsize,anchor=north,text=Ink}]
  \node[tag] (t) at (0,0) {$S_3$};
  \foreach \i/\j in {-1/1,0/2,1/3}{
    \node[tag] (m\j) at (3.65*\i,-1.1) {$1\mapsto\j$};
    \draw[gi edge] (t)--(m\j);
  }
  \foreach \j/\x/\u/\v in {1/-3.65/{1}/{(2\,3)},2/0/{(1\,2\,3)}/{(1\,2)},3/3.65/{(1\,3\,2)}/{(1\,3)}}{
    \node[tag,even] (a) at (\x-.85,-2.38) {$\u$};
    \node[tag] (b) at (\x+.85,-2.38) {$\v$};
    \draw[gi edge] (a)--(m\j)--(b);
    \node[row] at (a.south) {even};
    \node[row] at (b.south) {odd};
  }
\end{tikzpicture}
\space
  \caption{A refinement of the action of $S_3$ on the two cosets of $A_3$. The intermediate subgroup fixes $1$. Each row has three leaves over it, and each pair of siblings meets both rows.}
  \label{fig:coset-tree}
\end{figure}

For instance, in Figure~\ref{fig:coset-tree} the chain through a point stabilizer ends at the identity. No intermediate level is the given row set. If the two rows have prescribed colors, copying each color to its three leaves imposes precisely the original test on an element of $S_3$. Giving each leaf an independent choice of element would spoil the test. We shall use the same element on every leaf.

\subsection*{When no proper subspace is preserved}

For the next two lemmas $G$ denotes a matrix group before scalars are removed, in the notation of Definition~\ref{def:large-classical}. Thus $q$ is the parameter of the family and $Q$ is the size of the matrix field. We first isolate the one case where a large irreducible subgroup may force a change of form without a change of dimension.

% PP Pseudo-Proofs/4_tables/3_chains.md#4_tables/3_chains::lem::large
\begin{lemma}\label{lem:chain-large}
Suppose $h\Ge32$ and $H\Le G$ is irreducible over $\F_Q$ with proper projective image. For some absolute $c>0$ we have $[G:H]\Ge q^{ch^2}$, with the following possible exception. In even characteristic a symplectic $G$ may have $H$ preserving a quadratic form with the given polar pairing. In that case its orthogonal group $M$ and $U=[M,M]$ satisfy
\begin{equation}\label{eq:change-form}
        H\Le M<G,\qquad [G:M]=q^{h+O(1)},\qquad [M:U]=O(1).
\end{equation}
\end{lemma}

\begin{proof}
The four full group orders in dimension $j$ have base-$q$ logarithms
\begin{equation}\label{eq:classical-orders}
  j^2+O(1),\quad j^2+O(1),\quad
  \tfrac12 j(j+1)+O(1),\quad \tfrac12 j(j-1)+O(1),
\end{equation}
in linear, unitary, symplectic and orthogonal type, respectively. These estimates follow from the classical orders in \citet[Lemma~4.2 and Corollary~4.3]{AB14}. In the unitary case the base is still $q$. The factors $1\pm q^{-i}$ in the order formulas have products bounded above and away from zero, since $\sum_{i\Ge1}2^{-i}$ converges. Restricting the determinant or dividing by scalars costs $O(1)$ in this logarithm. The derived group in orthogonal type has bounded index in the full isometry group in our range. Write $c_G=1$ in the first two cases and $c_G=1/2$ in the last two.

Take a maximal proper subgroup of the projective group containing the image of $H$, and let $K$ be its full inverse image in $G$. It is irreducible. If the cube of the order of the maximal subgroup is smaller than the projective group order, we already have a loss of at least two thirds of the logarithm of that order. Otherwise we can use the lists of large subgroups in \citet[Sections~4.2--4.4]{AB14}. Corollary~4.31 there excludes the almost simple alternatives in these dimensions. For clarity we give the types needed from their Propositions~4.7, 4.17, 4.22 and~4.23, dropping restrictions on individual field sizes that can only shorten the lists. Subspace stabilizers have been excluded by irreducibility.

\begin{itemize}[leftmargin=1.6em]
\item In linear type there may be two or three equal summands, a field extension or subfield of degree two or three, or a preserved form up to a multiplier.
\item In unitary type there may be two or three equal nondegenerate summands, $\GL_{h/2}(q^2)$ on paired halves, a unitary extension or subfield of degree three, or a symplectic or orthogonal group over $\F_q$.
\item In symplectic type there may be two or three equal symplectic summands, $\GL_{h/2}(q)$ on paired halves, a symplectic extension of degree two or three, a unitary group of dimension $h/2$ with parameter $q$, a quadratic subfield or a further form.
\item In orthogonal type there may be two equal orthogonal summands, $\GL_{h/2}(q)$ on paired halves, an orthogonal extension of degree two, a unitary group of dimension $h/2$ with parameter $q$ or a quadratic subfield.
\end{itemize}

Except for the further form in symplectic type, substitution in \eqref{eq:classical-orders} gives
\begin{equation*}
                       \log_q |K|\Le c_G h^2/2+O(h).
\end{equation*}
Indeed $j$ equal summands contribute $j$ orders in dimension $h/j$ and a factor at most $j!$. For extension of degree $j$ use dimension $h/j$ and parameter $q^j$, and for a subfield use parameter $q^{1/j}$. On paired halves the action on one determines the other. A unitary form in linear type has parameter $\sqrt q$. Multipliers, interchanges and field automorphisms in these descriptions contribute only $O(1)$ in the logarithm.

We spell out why a further form in symplectic type gives either a gap of the required size or \eqref{eq:change-form}. Let $F$ be the alternating pairing. Write the additional pairing as $F(Ax,y)$ with $A$ invertible and possibly semilinear, putting a field twist in the first argument. For a quadratic form take its polar pairing. Conjugation by $K$ carries $A$ to a scalar multiple of itself. If $A$ is scalar linear, the pairing adds no condition. The only additional restriction in this case is a quadratic refinement in even characteristic. Rescale so that the polar pairing is $F$. Its multiplier must be one since $F$ is preserved, giving the containment in \eqref{eq:change-form}. The two indices follow from the orders above.

Otherwise set $k=\lfloor h/4\rfloor$. Choose successively $v_1,\ldots,v_k$ such that the $2k$ vectors $v_i,Av_i$ are independent. To justify this choice, suppose we stop early with span $D$. Then $Av\in D+\langle v\rangle$ for each $v$ outside $D$. Apply this also to $v+d$ for $d\in D$ and subtract. Intersecting over $v$ gives $AD\subseteq D$. On the quotient the induced map fixes every line. Testing the basis lines, their pairwise sums and then sums with arbitrary coefficients gives one scalar $\lambda$ and a trivial field twist. Hence $A-\lambda I$ has rank at most $\dim D<h/2$. Its kernel is the unique eigenspace of dimension greater than $h/2$, and conjugating $A$ up to a scalar must preserve that space. Irreducibility would make $A$ scalar.

Once the images of the $v_i$ and the conjugation multiplier are prescribed, the images of the $Av_i$ are determined. Complete these $2k$ vectors to a basis. After $j$ independent images have been chosen, the pairings with those images impose $j$ independent linear conditions on the next image. Consequently
\begin{equation*}
 \log_q|K|\Le hk+1+\sum_{j=2k}^{h-1}(h-j)
           \Le 3h^2/8+O(h).
\end{equation*}
This again leaves a positive gap in the quadratic coefficient. The argument gives a uniform constant for all sufficiently large $h$. On the remaining bounded range $h\Ge32$, any proper projective subgroup has index at least $\mu(T)$ for the projective group $T$. By \eqref{eq:row-index} this has logarithm $\Omega(h\log Q)$. Decreasing $c$ on that bounded range proves the assertion.
\end{proof}

\subsection*{Fixing a space one vector at a time}

% PP Pseudo-Proofs/4_tables/3_chains.md#4_tables/3_chains::lem::subspace
\begin{lemma}\label{lem:chain-space}
Suppose $h\Ge32$ and $H\Le G$ preserves a proper nonzero subspace. There are subgroups $M,U$ with $H\Le M<G$ and $U\Le M$ such that a chain from $G$ to $U$ has each step of index at most $Q^{O(h)}$ and
\begin{equation}\label{eq:space-drop}
                            [G:U]\Le[G:M]^{O(1)}.
\end{equation}
Here $U$ is trivial or a smaller classical matrix group on a complement.
\end{lemma}

\begin{proof}
In linear type replace the subspace by its annihilator in the dual if necessary, obtaining dimension $1\Le a\Le h/2$. Its stabilizer $M$ has index at least $q^{a(h-a)}$. Indeed all graphs of maps to a chosen complement are images under determinant-one shears. Fix a basis of the space and then the corresponding $a$ members of the dual basis of the full space. The remaining group is special linear on the complement. Each step costs at most $Q^h$ in index, and $Q^{2ah}$ satisfies \eqref{eq:space-drop}.

In the other types take the orthogonal complement if necessary to obtain dimension at most $h/2$. For a quadratic form use the polar pairing. If the restriction of the pairing is degenerate take its radical. This space is totally isotropic for an alternating or a Hermitian form and totally singular for a quadratic form in odd characteristic. In characteristic two the square root of the quadratic form on its polar radical is a linear functional, by additivity there and the perfectness of the field. Take its kernel if this is nonzero. The only other possibility is a line of nonzero quadratic value. Write $a$ for the dimension of the subspace now chosen and $M$ for its stabilizer in $G$.

We claim that
\begin{equation}\label{eq:space-orbit}
                          \log_q[G:M]=\Omega(ah).
\end{equation}
For a nondegenerate summand its stabilizer embeds in the product of the two isometry groups on the summands. Subtraction in \eqref{eq:classical-orders} gives a loss of $2c_G a(h-a)-O(1)$.

For a totally isotropic or totally singular space extend a basis to one side of $l\Ge(h-2)/2$ hyperbolic pairs. To split off a pair, take a partner with pairing one. Change it by a multiple of the first vector to give zero norm. The equation for this multiple is linear in quadratic type and a surjective trace equation in unitary type. Clear the other basis vectors against the partner and continue in the perpendicular space. For the remainder, a ternary diagonal quadratic form over an odd field has a nonzero zero. Set the third coordinate to one and intersect the two resulting translates of scaled sets of squares, each of size $(q+1)/2$. In even characteristic each nonsingular plane represents every field element by scaling, so two orthogonal planes give a nonzero zero. For Hermitian forms use surjectivity of the norm on two orthogonal lines.

There are two useful families of images. Acting on the first $l$ coordinates by a general linear map over $\F_q$ and on their partners by the inverse transpose gives at least $q^{a(l-a)}$ graphs over the given space. Shearing the first $a$ vectors into their partners gives at least $q^{a(a-1)/2}$ further choices, counted separately. Use zero-diagonal skew-symmetric matrices over $\F_q$ for quadratic and Hermitian forms and symmetric matrices for alternating forms. Substitution in the paired forms of Lemma~\ref{lem:classical-row} verifies these isometries. If $a\Le l/2$ the first count suffices and if $a>l/2$ the second suffices. Passing from full isometries to $G$ loses only $O(1)$ in the logarithm.

For the remaining line scale a spanning vector $v$ to quadratic value one and choose a singular $w$ with $F(v,w)=1$, where $F$ is the polar pairing. Singular vectors span, since adding a vector of prescribed value from a hyperbolic plane makes any vector in the anisotropic remainder singular. For each singular $u$ in the complement of the plane $\langle v,w\rangle$ use the transformation
\begin{equation*}
            w\longmapsto w,\qquad v\longmapsto v+u,\qquad
            x\longmapsto x+F(x,u)w\quad(x\perp\langle v,w\rangle).
\end{equation*}
Expansion shows that the quadratic values and all cross pairings are unchanged. Distinct $u$ give distinct images of the line, and the complement contains a totally singular space of dimension at least $(h-4)/2$. Again the derived group has bounded index. In all these cases $M$ is proper by irreducibility of the natural classical group. As in the preceding lemma, \eqref{eq:row-index} covers bounded dimensions because the subgroup $M$ contains the scalars in $G$. This proves \eqref{eq:space-orbit} uniformly.

Fix a basis of the nondegenerate summand, of the paired hull of dimension $2a$ in the singular case, or of the plane $\langle v,w\rangle$ in the exceptional line case. Take one vector at a time. The remaining group on the complement lies between its full isometry group and its special or derived group. In particular, commutators of isometries on the complement extend by the identity to commutators on the original space. If at least sixteen dimensions remain, pass to the smaller model at index $q^{O(1)}$. Otherwise fix a basis of the remainder as well. We have used at most $2a+15$ vector steps of index at most $Q^h$. The resulting total index $q^{O(ah)}$ proves \eqref{eq:space-drop} by \eqref{eq:space-orbit}.
\end{proof}

% PP Pseudo-Proofs/4_tables/3_chains.md#4_tables/3_chains::thm::chain
\Needspace{7\baselineskip}
\begin{theorem}\label{thm:coset-chain}
Let $T$ be a nonabelian simple group given by its multiplication table, other than $A_j$ for $j\Ge7$. Given $V\Le T$ of index $\ell$ we can construct a refinement \eqref{eq:refinement} in deterministic time polynomial in the table size. For an absolute $C$ it satisfies
\begin{equation}\label{eq:chain-bounds}
          [T:B]\Le\ell^C,\qquad [T_i:T_{i+1}]\Le\mu(T)^C.
\end{equation}
\end{theorem}

\begin{proof}
If $T=V$ there is nothing to do. In the first case of Proposition~\ref{prop:linear-model} go directly to $V$. In the second work first in the matrix group with the full preimage of $V$. At any stage write $G$ for the current matrix group and $H$ for the required subgroup, of index $t$. If $H=G$ stop. If $H$ maps onto the projective group, go directly to $H$, since the index is bounded by the scalar order. The same step works in dimension below $32$, where $Q^{h^2}\Le Q^{32h}$.

In larger dimension apply Lemma~\ref{lem:chain-space} in the reducible case. In the exceptional symplectic case of Lemma~\ref{lem:chain-large} take $M$ and $U$ from \eqref{eq:change-form}, so \eqref{eq:space-drop} holds again. In either case descend to $U$ and continue with $U\cap H$. Cosets of the intersection in $U$ inject into cosets of $H$ in $M$, giving
\begin{equation}\label{eq:chain-remaining}
              [U:U\cap H]\Le[M:H]=t/[G:M].
\end{equation}
Thus we can afford to fix vectors that $H$ moves. The symplectic step keeps the dimension but changes the type to orthogonal. Every other continuation decreases dimension. In the remaining irreducible case fix a basis to reach the identity. The total index is bounded by $Q^{h^2}\Le t^{O(1)}$ by Lemma~\ref{lem:chain-large}.

Induct on dimension, treating orthogonal groups before symplectic groups of the same dimension. With one common exponent $C$ the product of the bounds from \eqref{eq:space-drop} and \eqref{eq:chain-remaining} is at most $[G:M]^C(t/[G:M])^C=t^C$. No field has grown. Each step therefore costs at most $Q^{O(h_0)}$ in index for the initial dimension $h_0$, and this is at most $\mu(T)^{O(1)}$ by \eqref{eq:classical-efficiency}. Project the chain to $T$ and remove repetitions. The last image is contained in $V$ and none of the indices has increased.

For the algorithm, enumerate spanning matrices to find invariant subspaces and enumerate coefficients to test for a preserved quadratic refinement. Test invariance on generators. Construct bases, complements and the required subgroups from the matrix lists, taking commutator closure when needed. The maximal subgroups in the proof of Lemma~\ref{lem:chain-large} need never be found. These searches have cost $Q^{O(h_0^2)}=|T|^{O(1)}$ by \eqref{eq:classical-efficiency} and the recursion has length $O(h_0)$. Each strict step branches at least twice. The tree with $[T:B]$ leaves therefore has fewer than $2\ell^C$ nodes, including the case of a single leaf.
\end{proof}
\fi

\section{From the leaves back to the table}\label{sec:listed-merge}
\ifoutline\else
The two bounds in \eqref{eq:chain-bounds} will enter the algorithm at different places. The number of leaves controls the number of pairs of nodes that we have to compare. The number of children controls the top degree in a single application of Proposition~\ref{prop:one-wreath}. In particular, we can allow more than $d$ children at a node provided we keep track of the group that actually permutes them.

% PP Pseudo-Proofs/4_tables/4_match.md#4_tables/4_match::lem::one_factor
\begin{lemma}\label{lem:one-transitive-factor}
Let $K$ be a section of $H\in\widehat\Gamma_d$ acting on $\ell>1$ rows. Suppose the row image $Y$ contains a given transitive normal nonabelian simple subgroup $T$, other than $A_j$ for $j\Ge7$. We can solve a compatible table on these rows with $(d+\ell+2)^{O(1)}$ short wreath requests over $H$. Local work and the length of each request are $(\mathfrak q_d N)^{O(1)}$.
\end{lemma}

\begin{proof}
We first count the translates on which we can use $T$ itself. Conjugation maps $Y$ into $\Aut(T)$ with image containing $\Inn(T)$. Its kernel centralizes $T$ and acts freely on the rows. Indeed an element in that kernel fixing one point fixes the entire orbit of the point under $T$. Since $T$ is centerless, \eqref{eq:compact-action} now gives
\begin{equation}\label{eq:row-outer}
        [Y:T]\Le |C_Y(T)|\,|\Out(T)|\Le3\ell\log\mu(T).
\end{equation}
Here $\mu(T)\Le d$ by the composition restriction. Proposition~\ref{prop:effective-letters} allows us to list $T$ locally. Traverse the cosets of $T$ in $Y$ and lift the representatives to $K$. On each resulting coset of the full preimage of $T$ apply \eqref{eq:restrict-table}. The ordinary intersections on entries are short requests with $q=1$. This keeps the whole row kernel. When we have solved the separate problems, restore their representatives and combine the answers by Lemma~\ref{lem:presentations-cosets}. Their union is exactly the set of matches of the original table.

The remaining group $K_0$ has row image $T$. Identify the rows with the right cosets of a point stabilizer $V$ and apply Theorem~\ref{thm:coset-chain}. Denote the current entries by $E_{ij}$ and use the action of $K_0$ through $T$ on the whole tree. On leaves $a,b$ put
\begin{equation}\label{eq:leaf-entry}
          E'_{ab}=E_{\pi(a),\pi(b)}
                    \cap\{g\in K_0:a^g=b\}.
\end{equation}
This needs at most one ordinary intersection per pair. Both conditions compose around an inverse, so the table is compatible. If $g$ solves the original table it solves the leaf table using its own permutation of the leaves, since $\pi(a^g)=\pi(a)^g$. Conversely every original row is $\pi(a)$ for some leaf. The test for $a$ then gives the required original entry. Repetition of a row neither adds a restriction nor gives the repeated occurrences a choice of different group elements.

For each pair of nodes at the same level compute the set of elements carrying the first to the second and satisfying every leaf below the first. Start with \eqref{eq:leaf-entry}. For the next pair, align its two nodes by a transporter, rejecting an unreachable pair. Work in the stabilizer of the source node on its children, translating and restricting the computed child entries as in \eqref{eq:restrict-table}. They form a compatible table by Lemma~\ref{lem:bipartite}, applied to descendant leaves. The image $W$ on the children is an image of a subgroup of $T$. List it by restricting the appropriate permutations from the table of $T$. Its degree $q$ is at most $\mu(T)^C$ by \eqref{eq:chain-bounds}. Use Proposition~\ref{prop:one-wreath} with this $W$. This is one short intersection, even when $q>d$, since the top still belongs to $\widehat\Gamma_d$. Pull the answer back to the node stabilizer, restore the alignment and store the entry in $K_0$. No wreath product is carried to the next level.

There are fewer than $2\ell^C$ nodes. Each pair is processed once per translate of \eqref{eq:row-outer}. Each uses at most a polynomial number of ordinary restrictions in the number of children and just one further intersection after assembling the independent row choices. Listing the elements of $W$ and preparing this last intersection take polynomial work in $|T|$ and the row data. The number of intersections is independent of the time spent making that list. Compression on the original covers gives the asserted length and work bounds.
\end{proof}

For an example of a top of degree greater than $d$, take $d=5$ and $T=A_5$ acting on its six Sylow $5$-subgroups. There are $24$ five-cycles and each subgroup contains four of them. The conjugation action is faithful by simplicity. We can take the one-step chain to the normalizer of a Sylow subgroup. At the root we use the list of the $60$ permutations in the image and make one intersection with this top. Replacing it by $S_6$ would introduce a composition factor $A_6$ too large to embed in $S_5$.

The centralizer term in \eqref{eq:row-outer} is necessary. In its regular action a centerless group $T$ commutes with the regular action by translations on the other side. Their product on $|T|$ rows has index $|T|$ over the first copy. Here it is legitimate to pay for that many translates because the rows themselves already number $|T|$.

\subsection*{When the factors are permuted}

% PP Pseudo-Proofs/4_tables/4_match.md#4_tables/4_match::lem::listed
\begin{lemma}\label{lem:listed-merge}
In a nonabelian merge of Lemma~\ref{lem:fixed-series} with $t$ children and $F=T^a$, suppose that $T$ is outside the alternating family $A_j$, $j\Ge7$. If the acting group is a section of $H\in\widehat\Gamma_d$, the merge takes $(d+t+2)^{O(1)}$ short wreath requests over $H$ and $(\mathfrak q_d N)^{O(1)}$ local work and bits per request.
\end{lemma}

\begin{proof}
There is nothing to merge for one child. Otherwise use $D,D'$ as in \eqref{eq:child-stabilizer}. The image of $D$ on the children is transitive and $D'$ acts trivially. Delete the simple factors acting trivially. A normal subgroup of a product of nonabelian simple groups is a subproduct, so the resulting image $P=T^k$ acts faithfully. The parent stabilizer permutes these $k$ factors. Denote their names by $1,\ldots,k$. We have $2^k\Le t$ by \eqref{eq:factor-count}.

For $I\subseteq\{1,\ldots,k\}$ write $P_I$ for the indicated subproduct. Create a node $(I,O)$ for every orbit $O$ of $P_I$. For each $i\in I$, its descendants with tag $i$ are
\begin{equation}\label{eq:tag-partition}
       (I\setminus\{i\},O'),\qquad
       O'\text{ an orbit of }P_{I\setminus\{i\}}\text{ contained in }O .
\end{equation}
For fixed $i$ their sets $O'$ partition $O$. A node can have several parents. There are at most $2^kt\Le t^2$ nodes altogether and the parent stabilizer acts on them and their tags.

At a pair of nodes of equal level store all elements taking the first node to the second and satisfying the given child entries everywhere on its orbit. At level zero these are the given entries. For an arbitrary level these sets are empty or cosets and satisfy the rectangle inclusion. Indeed all three arrows in that inclusion carry their whole source sets onto their targets. Starting with any child in the first set, apply \eqref{eq:table-law} along the three arrows. The composite has the right image on factor names as well.

To compute a pair first align the nodes and use the stabilizer $G$ of the source node $(I,O)$. Make a table on $I$. Its entry for $i,j$ imposes the arrow $i\mapsto j$ and all conditions between the descendants tagged $i$ and those tagged $j$. To compute it, align that arrow if possible, then work in the tag stabilizer $G_i$. Its rows are the parts in \eqref{eq:tag-partition}. The lifts in $D$ of the pure $i$th factor preserve $O$ and fix the factor names. They are transitive on these rows, since $P_I$ is transitive on $O$ and its other factors act trivially on the parts. Their image is normal in the row image of $G_i$, which normalizes the $i$th factor. With more than one row the image is a copy of $T$ by simplicity. Apply Lemma~\ref{lem:one-transitive-factor} to the aligned and restricted entries from the preceding level. For one row merely restrict that entry. In either case restore the tag alignment.

The point of using all the parts for one tag is that, by \eqref{eq:tag-partition}, the resulting entry means exactly the arrow $i\mapsto j$ together with satisfaction of the conditions on \emph{all} of $O$. This proves compatibility of the tag table even when two families share descendants. Solve it by \eqref{eq:subset-table}. Prescribe the image of the first remaining tag and intersect its entry with the answer for the two remaining subsets. For empty subsets use $G$, and combine the successful pieces as cosets. Each intersection enforces a common element. The cost is at most $4^k\Le t^2$ subset pairs with at most $k$ choices at a pair. Restore the node alignment to finish the entry.

Traverse the levels in increasing order of $|I|$ and keep one compressed answer for each pair of nodes. The unique top node covers all children. All actions used here are obtained on the factors and the original children by Proposition~\ref{prop:quotient-algorithms} and orbit computations. The number of node pairs, tag pairs and subset pairs is polynomial in $t+2$. Each tag arrow invokes the preceding lemma at most once with at most $t$ rows, and the restrictions outside those calls are ordinary intersections. This proves both estimates.
\end{proof}

\subsection*{Returning to the original action}

% PP Pseudo-Proofs/4_tables/4_match.md#4_tables/4_match::thm::tables
\begin{proposition}\label{prop:short-tables}
For $H\in\widehat\Gamma_d$, a compatible table on $m$ rows in any explicit action of $H$ or of a section of $H$ can be solved with bounds
\begin{equation}\label{eq:short-table-cost}
         \bigl((\mathfrak q_d N)^{O(1)},\, (d+m+2)^{O(1)},\,(\mathfrak q_d N)^{O(1)}\bigr),
\end{equation}
using short wreath requests over $H$. Each answer is returned on its original presentation. No auxiliary action constructed in a merge is used as the base group for another merge.
\end{proposition}

\begin{proof}
Consider first a nonabelian match in Lemma~\ref{lem:fixed-series}. The multiplicity $a$ in $F=T^a$ is at most $3\log b$ by \eqref{eq:primitive-bounds}. The number of children $t_0$ is bounded by the current row count, at most the larger of the original count and $b^4$. For $T$ outside the natural alternating case use Lemma~\ref{lem:listed-merge}. For the rest of this merge suppose $T=A_v$ with $7\Le v\Le d$. In the notation of \eqref{eq:child-stabilizer} every element of $H_B$ has a lift to a pair since $H_B=LD$. Pull each child entry back through the first projection of the joint group, including the kernel. The second projection acts on the distinct child labels. The group $Z$ in \eqref{eq:joint-lifts} is a quotient of a subgroup of a product of two subgroups of the acting group. Thus $Z\in\widehat\Gamma_d$ by Lemma~\ref{lem:presentations-section}. For the faithful action of $Z$ apply Lemma~\ref{lem:compact-translations}. Its degree is
\begin{equation}\label{eq:short-label-domain}
                 2a|Y(T)|\Le6ad\log d\Le\mathfrak{s}(d,N)^{O(1)},
\end{equation}
by \eqref{eq:compact-action} and $a=O(\log N)$. This uses the actual image of the pairs $(h,l)$. There is no class hypothesis on the full automorphism group of the simple factor.

Store two permutations for each generator of $Z$, one on the compact domain and one on the clusters used for the labels. The compact action is faithful, so evaluating a membership program in the second list gives the well-defined label action of the member in the first. Keep these paired actions under restriction, taking full preimages when lifting. Thus the joint group $J\Le H_B\times Z$ admits short requests with $q=1$ by representing the joint image on the two domains.

Use the active set of Lemma~\ref{lem:active-letters} with empty common set. The ordinary columns and the sign clusters form separate invariant systems. An active orbit meets only one system, and meets its clusters in equal numbers of points. Its weight in the natural model of \eqref{eq:label-weight} is initially $O(a+1+\log t_0)$. Use the same cluster splits and then point splits as in Proposition~\ref{prop:sparse-labels}. Every orbit enumeration uses only the current active clusters or the current active points in one cluster, and their counts never increase. Thus the transversals, row counts and number of nodes in \eqref{eq:label-budget} are all at most $2^{O(a)}(t_0+1)^{O(1)}$ times a polynomial in $d+t_0+2$.

At a one-point terminal the dummy rows restore the whole domain. A column can have $v$ letters even if few were active. The $4^v$ bound for subset pairs would spoil \eqref{eq:short-table-cost}. Instead, for clusters $C,C'$ find $z\in J$ carrying $C$ to $C'$ by orbit search, rejecting an unreachable pair. Inside the stabilizer $J_C$ use the entries
\begin{equation}\label{eq:terminal-column}
                  (T_{i,j^z}\cap J_C z)z^{-1}\qquad(i,j\in C).
\end{equation}
These entries are compatible by \eqref{eq:restrict-table}. The table has $v$ rows or two rows. The constant-row embedding \eqref{eq:constant-row} of Proposition~\ref{prop:one-wreath} solves it in one request with $q\Le d$, since $J_C$ is a subgroup of $H_B\times Z$. Restore $z$ to obtain the cluster entry. The subset calculation on the clusters themselves uses at most $4^{4a}$ subset pairs. Its intersections still have $q=1$. The only use of a full column as the row set of a wreath request has thus occurred at a terminal. Project the completed matches of the joint group back to $H_B$. The full preimages in \eqref{eq:joint-lifts} guarantee that no original solution was lost in either direction.

For the general row action take each orbit separately. Within a nonsingleton orbit take an invariant subdivision with primitive induced action by Lemma~\ref{lem:presentations-blocks}. Continue inside a child using its setwise stabilizer. This stabilizer acts transitively there, since an element taking one child point to another must preserve the entire child. Transport the subdivision to the other children by chosen transporters. The result is independent of the transporter by invariance under the child stabilizer. Continuing in this way gives a forest of blocks, with fewer than twice as many nodes as rows when the row set is nonempty.

Compute matches between translates of each block starting from singleton entries. Other block pairs cannot be carried to one another. For each pair align the target and apply Lemma~\ref{lem:fixed-series} to the child action of the block stabilizer with $j=s$, using Proposition~\ref{prop:quotient-algorithms} for the series. The child entries have already been computed and are reused. In particular a terminal calculation such as \eqref{eq:terminal-column} returns a coset to the parent, which still works in its own block stabilizer. There are polynomially many pairs and polynomially many visits per pair by \eqref{eq:visits-abelian}, with primitive degrees bounded by the original row count. Intersect the resulting answers on the original orbits. On an empty row set return the whole group.

For the precise count, an initial visit at primitive degree $b\Le m$ has $b$ rows. By Lemma~\ref{lem:fixed-series} there are at most $b^{18}$ visits from this one, each on at most $b^4$ rows. The series length is at most $\log(b!)$. Scans of orbit pairs, abelian elements and pivot images thus take only polynomially many iterations in $m+2$. With fewer than $2m$ block nodes for $m>0$, the number of nonabelian merges is polynomial in $m+2$. At each the number of children is at most $\max(m,m^4)$. Lemma~\ref{lem:listed-merge} gives the required polynomial count for one branch. In the alternating branch only the $4a$ clusters, their $v$ letters or two signs, the split nodes and the expanded rows can index further requests. The transversal searches and the intersections in the subset calculation therefore take $2^{O(a)}(d+m+2)^{O(1)}$ calls in total per merge.

For a section of $H$, take full preimages using \eqref{eq:wreath-quotient}, also keeping the $Z$-coordinate unchanged. All preliminary alignments and ordinary intersections are allowed with $q=1$. The factor $2^{O(a)}$ at a merge is polynomial in $b$. Every action, table and generating list just used has size $\mathfrak{q}_d^{O(1)}N^{O(1)}$ after compression. The next block pair starts with entries in the original group, so the enumerations internal to different merges add. This proves \eqref{eq:short-table-cost}.
\end{proof}

We have treated the row of a table as a position to be moved. Sometimes a position also carries its own group of changes. An element fixing the position can still act on all the data stored there. To compare those data we must say exactly what it means to fix a position trivially.
\fi

\ifoutline\else\Needspace{7\baselineskip}\fi
\section{Supports and lifts}\label{sec:supports-and-lifts}
\ifoutline\else
Let a position carry three elements, numbered by $\Z/3\Z$. The instruction to keep the position where it is can be obeyed by adding one to every element above it. The instruction to fix the position and its local data rules out this translation. A faithful action displaying the difference is obtained by putting the whole local group above each position and using right multiplication there.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[font=\small,text=Ink,x=1cm,y=1cm,
    f/.style={draw=Ink,line width=.65pt,inner sep=0pt,minimum width=3.3cm,minimum height=1.35cm},
    rc/.style={circle,inner sep=1pt,minimum size=5.8mm,draw=Ink,fill=white},
    arr/.style={gi arrow,shorten >=1.5pt,shorten <=1.5pt}]
  \foreach \x/\i in {0/i,5/k}{
    \node[f,fill=Accent!6] at (\x,2.5) {};
    \node[f] at (\x,-.65) {};
    \node at (\x,3.58) {position $\i$};
    \foreach \z/\j in {-1/0,0/1,1/2}{
       \node[rc] (\i t\j) at (\x+\z,2.5) {$\j$};
       \node[rc] (\i b\j) at (\x+\z,-.65) {$\j$};
    }
    \node[font=\footnotesize] at (\x,-1.75) {position $\i$ fixed};
  }
  \draw[arr] (it0) -- (ib1);
  \draw[arr] (it1) -- (ib2);
  \draw[arr,dashed,preaction={draw=white,line width=2.7pt}] (it2) -- (ib0);
  \foreach \j in {0,1,2}{\draw[arr] (kt\j) -- (kb\j);}
  \node[left] at (-1.59,.96) {$+1$};
  \node[right] at (6.59,.96) {$+0$};
  \node at (0,-2.25) {local translation};
  \node at (5,-2.25) {trivial action};
\end{tikzpicture}
\space
  \caption{Two regular fibers for $\Z/3\Z$. The position permutation is the identity. Only the position on the right is fixed trivially. On the left the dashed arrow records $2+1=0$ in the fiber.}
  \label{fig:regular-fiber}
\end{figure}

% PP Pseudo-Proofs/5_positions/1_support.md#5_positions/1_support::def::slots
\begin{definition}\label{def:positions}
Let $R\Le S_D$ preserve the types of the $D$ positions. Use identical finite groups $G_i$ at positions of the same type, allowing trivial groups. The group of \emph{position permutations and local maps} is
\begin{equation}\label{eq:positions}
           \cG=\Bigl(\prod_{i=1}^D G_i\Bigr)\rtimes R,\qquad
       (i,z)^{(u,\pi)}=(i^\pi,zu_i),\qquad \ell_i=\log|G_i| .
\end{equation}
The points $(i,z)$ for $z\in G_i$ form the \emph{regular fiber} at $i$. An element \emph{fixes $i$ trivially} if $i^\pi=i$ and $u_i=1$. The \emph{support} of a subgroup consists of the positions it does not fix trivially. For $S\Le\cG$ and an integer $t\Ge1$, let $K_t(S)$ be generated by all perfect subgroups of $S$ supported on at most $t$ positions.
\end{definition}

The domain in \eqref{eq:positions} is faithful. To read off the local map it suffices to follow the identity in its fiber, as in Figure~\ref{fig:regular-fiber}. The product law is \eqref{eq:wreath-law}. Conjugation moves supports by the position permutation, so $K_t(S)\trianglelefteq S$. There is a concrete way to find it. For each set $I$ of at most $t$ positions, take the pointwise stabilizer in $S$ of all fibers outside $I$. Iterate its derived series to equality. The last term is perfect and contains every perfect subgroup supported on $I$, since each such subgroup lies in every term by induction. Generate $K_t(S)$ with these last terms. Only subsets, stabilizers and derived groups need be computed. The number of subsets must still be charged.

Why collect these particular subgroups? Suppose that after imposing some equations we can show that all of $K_t(S)$ already preserves the object being compared. We may then try to complete the comparison using a solvable subgroup and a list of representatives. For this to succeed, the number of representatives must depend on the number of positions in a much milder way than $D!$. We now prove a bound that works even for the full symmetric group on the positions.

\subsection*{Where a simple quotient acts}

% PP Pseudo-Proofs/5_positions/1_support.md#5_positions/1_support::def::forest
Use the block forest constructed in the proof of Proposition~\ref{prop:short-tables}, now for the position image of $S$. The roots are its orbits. At each internal node $U$ the setwise stabilizer $S_U$ acts primitively on $a_U$ children, each of size $e_U$, so $|U|=a_U e_U$. The children of translates are chosen by transport. Denote the action by $\pi_U:S_U\to Q_U$. At a leaf $i$ use instead the homomorphism from $S_i$ to the local group $G_i$, taking $Q_i$ to be its image. A path down the tree follows a position until even the local map can be tested.

We use a simple observation about lifting a perfect group under a surjection. If $f:B\to T$ is onto and $T$ perfect, the intersection of all normal subgroups mapping onto $T$ still maps onto it by Lemma~\ref{lem:perfect-image}. Call this subgroup $J$. If $J_0\trianglelefteq J$ maps onto $T$, the intersection of its $B$-conjugates is normal in $B$ and still maps onto $T$, by the same lemma applied in $J$. Thus $J_0=J$. Applying this to $[J,J]$ shows that $J$ is perfect. When $T$ is also simple, any nontrivial homomorphic image of $J$ has $T$ as a quotient. Indeed the kernel in $J$ has normal image in $T$, and a full image would make that kernel all of $J$.

% PP Pseudo-Proofs/5_positions/1_support.md#5_positions/1_support::lem::mark
\begin{lemma}\label{lem:mark}
Lift a composition series of $S/K_t(S)$ to $S$. For a nonabelian link $A\triangleleft B$ with $T=B/A$, let $J$ be the least normal subgroup of $B$ mapping onto $T$. There are disjoint nodes $U$ covering the support of $J$, each preserved by $J$, such that at each of these marked nodes
\begin{equation}\label{eq:mark}
          [\pi_U(B_U):\pi_U(A_U)]=|T|,\qquad
          \pi_U(J)/\pi_U(J\cap A)\simeq T .
\end{equation}
Here $B_U=B\cap S_U$ and $A_U=A\cap S_U$.
\end{lemma}

\begin{proof}
Start at the roots, which are preserved by $S$. Whenever the image $\pi_U(J)$ is nontrivial mark $U$ and go no further below it. Otherwise $J$ fixes all its children as sets and we may descend to each of them. At a leaf the image tests the local element itself. A path that reaches an unmarked leaf has therefore ended at a position fixed trivially by $J$. The marks are disjoint and cover its support.

At a mark the kernel in $J$ is contained in $A$ by the preceding observation. This proves the isomorphism in \eqref{eq:mark}. Put $N_U=\ker(\pi_U|_{B_U})$. The commutator $[N_U,J]$ is contained in $J$ by normality and acts trivially at the node, so it lies in $A$. Hence the image of $N_U$ in $T$ centralizes all of $T$ and must be trivial. We have $N_U\Le A_U$ and $B_U$ maps onto $T$ because it contains $J$. Taking the index in the node image gives \eqref{eq:mark}.
\end{proof}

% PP Pseudo-Proofs/5_positions/1_support.md#5_positions/1_support::lem::charge
\begin{lemma}\label{lem:node-charge}
Let nonnegative $w_U$ sum to at least $t$ over the marks of each nonabelian link. Then
\begin{equation}\label{eq:node-charge}
                 t\log\beta(S/K_t(S))\Le\sum_U w_U\log|Q_U| .
\end{equation}
The choice $w_U=\min(t,|U|)$ is admissible.
\end{lemma}

\begin{proof}
Write the lifted series in ascending order as $K_t(S)=B_0\triangleleft\cdots\triangleleft B_m=S$. At a fixed node the groups $Q_{U,i}=\pi_U(B_i\cap S_U)$ are nested. At a mark for link $i$ we have $\log[Q_{U,i}:Q_{U,i-1}]=\log|B_i/B_{i-1}|$ by \eqref{eq:mark}. Every other logarithmic index is nonnegative. Multiplying by the weights and adding first over links gives
\begin{equation*}
       t\log\beta(S/K_t(S))
       \Le \sum_U w_U\sum_{i=1}^m\log[Q_{U,i}:Q_{U,i-1}]
       =\sum_U w_U\log[Q_U:Q_{U,0}] .
\end{equation*}
This proves \eqref{eq:node-charge}. The telescoping uses the one original series, even though the perfect groups chosen at different links need not be nested. At each nonabelian link $J$ has support larger than $t$, since otherwise $J\Le K_t(S)\Le A$. Its support is covered by the disjoint marks, so truncating their sizes at $t$ still leaves total weight at least $t$.
\end{proof}

A node with many children can have $Q_U=S_{a_U}$. Its order would then put a logarithmic factor back into \eqref{eq:node-charge}. At certain such nodes five children will do the work of the entire node. The main point is to make the same choice of a subgroup at \emph{every} mark belonging to one link.

% PP Pseudo-Proofs/5_positions/1_support.md#5_positions/1_support::lem::five
\begin{lemma}\label{lem:five-children}
Call an internal node \emph{special} if, writing $a=a_U$ and $e=e_U$,
\begin{equation}\label{eq:special}
    a\Ge7,\qquad A_a\Le Q_U,\qquad e<a-1,\qquad
                       |G_i|<|A_{a-1}|\quad(i\in U).
\end{equation}
At every special node one may use $w_U=\min(t,5e_U)$ in \eqref{eq:node-charge}, with the preceding weights elsewhere.
\end{lemma}

\begin{proof}
Fix a nonabelian link and the group $J$ of Lemma~\ref{lem:mark}. At a special mark $\pi_U(J)$ is a nonidentity perfect subnormal subgroup of $S_a$. Indeed $J$ is normal in $B$ and $B$ is subnormal in $S$ along the lifted composition series. Intersect the chain with $S_U$ and take images. Its last term $Q_U$ is either $A_a$ or $S_a$. Every nonidentity normal subgroup of $S_a$ contains $A_a$, by simplicity and the trivial centralizer of $A_a$. Repeating down the chain, the only possible nonidentity subnormal subgroups are $A_a$ and $S_a$, of which only $A_a$ is perfect. We have $\pi_U(J)=A_a$. Thus \eqref{eq:mark} identifies $T$ with $A_a$, and $\pi_U(J\cap A)=1$.

All special marks of this link have the same $a$ by the order of $T$. Choose a copy $V$ of $A_5$ on five letters of $T$ in one of these identifications. By Lemma~\ref{lem:outer} the other identifications differ only by permutations of the children. Hence the same $V$ has five-letter support at each special mark, though the five children can have different names. If there is no special mark the old estimate suffices.

For any perfect $W\Le T$ take the least normal subgroup $J(W)$ in the preimage of $W$ in $J$ mapping onto $W$. The observation preceding Lemma~\ref{lem:mark} applies to this preimage. In particular $J(W)$ is perfect. If $V\Le W$, then $J(V)\Le J(W)$, because intersecting $J(W)$ with the preimage of $V$ gives a normal subgroup of that preimage mapping onto $V$.

At a special mark take a child outside the selected five and let $W\simeq A_{a-1}$ be its stabilizer in $T$. It contains $V$. Since the action of $J$ there factors through the indicated identification of $T$, $J(W)$ preserves this child. Any nontrivial image of $J(W)$ would have $W$ as a quotient. Its action on the $e$ positions of the child is therefore trivial, since $e!\Le(a-2)!<|W|$. Now we can take its local image at each position. The last inequality in \eqref{eq:special} forces every such image to be trivial as well. Thus $J(V)$ fixes the entire child trivially, including its local maps.

The single group $J(V)$ is supported inside the original marks, using at most $5e_U$ positions at every special one. Its image in $T$ is nontrivial, so it is outside $A$ and, being perfect, has support larger than $t$. Truncating the indicated bounds at $t$ leaves total weight at least $t$ for this link, as required.
\end{proof}

\subsection*{The remaining index}

First we choose a solvable subgroup in the original faithful action. We will want the freedom to specify a normal subgroup only later, even one defined by the solution of a comparison.

% PP Pseudo-Proofs/5_positions/1_support.md#5_positions/1_support::lem::selection
\begin{lemma}\label{lem:common-solvable}
On explicit regular fibers we can find in polynomial time a solvable subgroup $R_0\Le S$ with
\begin{equation}\label{eq:common-solvable}
                  [S:NR_0]\Le\beta(S/N)
                       \qquad\text{for every }N\trianglelefteq S .
\end{equation}
The same $R_0$ works for every $N$.
\end{lemma}

\begin{proof}
Use the last construction of Proposition~\ref{prop:quotient-algorithms}, taking a chief series $S=S_0>\cdots>S_h=1$. From the trivial quotient lift the chosen subgroup through each link, taking the full preimage at abelian links and a supplement with nilpotent kernel at nonabelian links. At every stage the next group maps onto the chosen group. Thus the final solvable group $R_0$ satisfies $S_i\Le R_0 S_{i+1}$ at every abelian link.

For fixed $N$ use bars for images modulo $N$. Multiplying ratios along the two induced series gives
\begin{equation*}
       [\bar S:\bar R_0]
       =\prod_{i=0}^{h-1}
           \frac{[\bar S_i:\bar S_{i+1}]}
           {[\bar R_0\cap\bar S_i:\bar R_0\cap\bar S_{i+1}]} .
\end{equation*}
An abelian link gives ratio one since $\bar S_i=(\bar R_0\cap\bar S_i)\bar S_{i+1}$. Bound the other ratios by their numerators. Each chief factor maps trivially or injectively to its link since the kernel is $S$-invariant. The surviving nonabelian factors are products of nonabelian simple groups. Their orders multiply to $\beta(S/N)$, proving \eqref{eq:common-solvable}.
\end{proof}

% PP Pseudo-Proofs/5_positions/1_support.md#5_positions/1_support::lem::residual
\begin{proposition}\label{prop:residual}
For an arbitrary action \eqref{eq:positions} on $D\Ge1$ positions and an integer $t\Ge1$ with $t\Ge\log D$ and $t\Ge\ell_i$ for all $i$,
\begin{equation}\label{eq:residual}
                 \log\beta(S/K_t(S))\Le245D,\qquad
                 [S:K_t(S)R_0]\Le 2^{245D}.
\end{equation}
Given $K_t(S)$, the subgroup in the second estimate is obtained in polynomial time on the regular fibers. Its quotient by $K_t(S)$ is solvable.
\end{proposition}

\begin{proof}
We bound the right side of \eqref{eq:node-charge} by $245tD$. We need to sum over the entire forest, including levels where both a block and its children are large. To see which terms are necessary, write $n=ae$ for the size of a node, with $a$ children of size $e$. At a special node the weight $5e$ makes a term of order $n\log a$ sufficient. Such terms accumulate as logarithms of successive size ratios. At other nodes of large order the local group sizes will provide a second bound. We cap that part of the sum at a multiple of $t$.

For $1\Le n\Le D$ define the integers
\begin{equation}\label{eq:node-budget}
\begin{aligned}
        b(n)&=\lfloor\log n\rfloor,\qquad c(n)=\min(24t,2n b(n)),\\
        h(n)&=10 b(n)+c(n),\\
        R(n)&=n\bigl(34t-h(n)\bigr)+t\bigl(4b(n)+210\bigr).
\end{aligned}
\end{equation}
We have $h(n)\Le34t$ and $R(n)\Ge0$. Charge each node $\lceil w_U\log|Q_U|\rceil$, using the weights of Lemma~\ref{lem:five-children}. The charge at a leaf is at most $t$, and $R(1)=244t$. We shall show that every internal charge is at most $aR(e)-R(n)$. On summing, all internal terms except for the negative terms at the roots then cancel.

Since $b(e)+b(a)\Le b(n)\Le b(e)+a$ and $c$ is nondecreasing, we have $h(n)-h(e)\Ge10 b(a)$ and
\begin{equation}\label{eq:node-difference}
\begin{aligned}
 aR(e)-R(n)
    &=n(h(n)-h(e))+t\bigl(4ab(e)-4b(n)+210(a-1)\bigr)\\
    &\Ge n(h(n)-h(e))+t\bigl(4(a-1)b(e)+206a-210\bigr)\\
    &\Ge n(h(n)-h(e))+ta\bigl(101+b(e)\bigr).
\end{aligned}
\end{equation}
The last subtraction leaves $t((3a-4)b(e)+105(a-2))\Ge0$. All the upper bounds on charges below are integers, so rounding up will be harmless.

If $\log|Q_U|\Le100a$, the charge is at most $100ta$. This includes $a\Le2^{100}$ by the factorial bound and all primitive images missing $A_a$ by Lemma~\ref{lem:primitive-order}. If $a\Le e+1$, use $a\Le2^{b(e)+1}$ to bound the charge by $ta(b(e)+1)$. In either case the last term of \eqref{eq:node-difference} suffices. At a special node use instead $w_U\Le5e$ and $\log a\Le2 b(a)$ to obtain $10n b(a)$, covered by the first term.

In the remaining case $a\Ge7$, $A_a\Le Q_U$, $e<a-1$, and some local group has order at least $(a-1)!/2$. Therefore $(a-1)!/2\Le2^t$. Write $k=\lfloor(a-1)/2\rfloor$. Then $k\Ge3$, $a\Le3k$, $a\Le k^2$ and
\begin{equation*}
              2k^k\Le k!\,k^k\Le(2k)!\Le(a-1)! .
\end{equation*}
It follows that $2^{k b(a)}\Le a^k\Le k^{2k}\Le2^{2t}$, hence $a b(a)\Le6t$. For $e=1$ this gives $c(n)-c(e)=2a b(a)$. For $e\Ge2$ both $24t$ and $2n b(n)$ are at least $4a b(a)$, while $c(e)\Le2e b(e)\Le2a b(a)$. Thus the capped term in \eqref{eq:node-budget} has enough increase in either case. Using $w_U\Le n$ we get
\begin{equation*}
       \lceil w_U\log|Q_U|\rceil
          \Le 2na b(a)\Le n(c(n)-c(e))\Le n(h(n)-h(e)).
\end{equation*}

Summing the internal differences and the leaf charges, also for trees consisting of one leaf, gives
\begin{equation}\label{eq:forest-sum}
     \sum_U\lceil w_U\log|Q_U|\rceil
       \Le D\bigl(t+R(1)\bigr)-\sum_{U\ \mathrm{root}} R(|U|)
       \Le245tD .
\end{equation}
Divide \eqref{eq:node-charge} by $t$ and use \eqref{eq:forest-sum}. The second assertion follows from \eqref{eq:common-solvable} with $N=K_t(S)$. The quotient of $K_t(S)R_0$ by $K_t(S)$ is an image of $R_0$.
\end{proof}

The assumption $t\Ge\ell_i$ may be wasteful when a few local groups are much larger than the rest. To remove it, separate the choice of $K_t(S)$ from the numerical upper bound on a single tree.

% PP Pseudo-Proofs/5_positions/1_support.md#5_positions/1_support::def::width_cost
% PP Pseudo-Proofs/5_positions/1_support.md#5_positions/1_support::cor::weighted
\begin{lemma}\label{lem:weighted-index}
For $D\Ge1$ and integer $t\Ge\max(1,\log D)$, the weighted estimates are
\begin{equation}\label{eq:weighted-index}
       \Lambda_t=\sum_{i=1}^D\max\bigl(1,\lceil\ell_i\rceil/t\bigr),
       \quad
       \log\beta(S/K_t(S))\Le245\Lambda_t,\quad
       [S:K_t(S)R_0]\Le 2^{245\Lambda_t}.
\end{equation}
Here the widths use the original local groups in \eqref{eq:positions}.
\end{lemma}
\begin{proof}
Keep the series, the forest and the marks for $K_t(S)$ exactly as they are. On an orbit $O$ of the position image all local groups have the same log order $\ell_O$. Set $T_O=\max(t,\lceil\ell_O\rceil)$. In the tree on $O$ the property \eqref{eq:special} is independent of the threshold. Both possible weights, $\min(t,|U|)$ and $\min(t,5e_U)$, can only increase if we replace $t$ by $T_O$. Use this substitution just in the numerical estimate \eqref{eq:forest-sum} for the tree. It applies since $T_O\Ge\log|O|$ and $T_O\Ge\ell_O$. Writing $w_U(t)$ for the original weights in \eqref{eq:node-charge} gives
\begin{equation*}
 t\log\beta(S/K_t(S))
    \Le\sum_O\sum_{U\subseteq O}w_U(t)\log|Q_U|
    \Le245\sum_O |O|T_O=245t\Lambda_t .
\end{equation*}
The inner sum ranges over nodes of the tree on $O$. Divide by $t$ and apply \eqref{eq:common-solvable}. In particular there has been no need to assert that a marked group has support larger than $T_O$.
\end{proof}

The role of $K_t(S)$ is now quantitative. When $t$ dominates the local log orders, \eqref{eq:residual} allows one calculation per coset at a cost singly exponential in $D$. In general \eqref{eq:weighted-index} replaces $D$ by $\Lambda_t$. What remains is a qualitative question. How can we tell, using only tests on small sets of positions, that a perfect subgroup of short support has no further effect on the object?

\Needspace{13\baselineskip}
\subsection*{Tests on positions}

% PP Pseudo-Proofs/5_positions/2_lifts.md#5_positions/2_lifts::def::tests
\begin{definition}\label{def:position-tests}
Let $\Pi$ be a group as in \eqref{eq:positions}, or a subgroup, on a set $B$ of at most $s$ positions, $s\Ge1$. For $I\subseteq B$ let $L_I\Le\Pi$ fix every position in $I$ trivially. Let $\Pi_{(J)}$ fix the positions of $J$ pointwise with no condition on their local elements. The \emph{test subgroups} for $I$ are
\begin{equation}\label{eq:position-tests}
       L(I,U_0,J)=L_{I\cup U_0}\cap\Pi_{(J)},\qquad
       |U_0|\Le1,\qquad |J|\Le \kappa(s),
\end{equation}
where $U_0,J\subseteq B$ and $\kappa(s)$ is from Proposition~\ref{prop:cubic-point}. Overlaps are allowed, and $U_0=J=\varnothing$ gives $L_I$.
\end{definition}

The intersections in \eqref{eq:position-tests} can be computed as successive point stabilizers on the regular fibers and the position image. Only $I$ and the possible extra point in $U_0$ require local maps to be fixed. Imposing this stronger condition throughout $J$ would cost an additional local group order at each point.

% PP Pseudo-Proofs/5_positions/2_lifts.md#5_positions/2_lifts::lem::slot_points
\begin{lemma}\label{lem:slot-points}
If $Y\Le\Pi$ maps onto a nonabelian simple group $T$ by $\phi$, then for some $U_0,J$ of the indicated sizes the image of $Y\cap L(\varnothing,U_0,J)$ is proper in $T$.
\end{lemma}

\begin{proof}
Let $V$ be the kernel of the position permutation in $Y$. If $\phi(V)=1$, apply Proposition~\ref{prop:cubic-point} in the position image and use only $J$. Otherwise $\phi(V)=T$. The subgroup $V$ lies in a direct product of the local groups. By Lemma~\ref{lem:perfect-image} the quotient map on $V$ factors through one coordinate $i$. Take $U_0=\{i\}$ and $J=\varnothing$. The subgroup $D_0$ of $Y$ fixing $i$ trivially is normal in the stabilizer $Y_i$, which contains $V$. Thus $[D_0,V]\Le D_0\cap V\Le\ker\phi$. The image of $D_0$ centralizes $T$ and is trivial.
\end{proof}

The next argument uses only commutation and the ability of the tests to detect a proper image. This extra generality will allow us to mark vectors and linear forms in place of entire positions.

% PP Pseudo-Proofs/5_positions/2_lifts.md#5_positions/2_lifts::lem::commuting_orbits
\begin{lemma}\label{lem:perfect-orbit}
Let $K,L\Le\Pi$ commute elementwise, with $K$ perfect. Take a family $\cL$ of subgroups of $L$ including $L$ itself. Suppose that whenever $Y\Le L$ maps onto a nonabelian simple group, some $L'\in\cL$ makes the image of $Y\cap L'$ proper under that map. Then in any action of $\Pi$, $K$ fixes every point $\lambda$ satisfying
\begin{equation}\label{eq:orbit-tests}
                 \lambda^K\subseteq\lambda^{L'}
                       \quad\text{for all }L'\in\cL.
\end{equation}
\end{lemma}
\begin{proof}
Use the external direct product $K\times L$, acting by $(u,l)\mapsto ul$. This is a homomorphism by commutation, even if the two subgroups intersect. The stabilizer $H$ of $\lambda$ in this product projects onto $K$. Indeed \eqref{eq:orbit-tests} for $L$ itself gives, for every $u\in K$, some $l\in L$ with $(u,l^{-1})\in H$. Write $Y$ for the projection onto the second coordinate and $K_0=\{u:(u,1)\in H\}$. The first projection is onto, so $K_0$ is normal in $K$.

If $K_0<K$, choose a simple quotient $T$ of $K/K_0$. It is nonabelian by perfection. For $l\in Y$ choose $(u,l)\in H$ and send $l$ to the image of $u$ in $T$. Two choices differ in the first coordinate by a member of $K_0$, so this gives a well-defined surjective homomorphism. For each $L'\in\cL$, the inclusion \eqref{eq:orbit-tests} supplies such pairs with second coordinate in $L'$ for every $u\in K$. Hence $Y\cap L'$ maps onto $T$ for all $L'$, a contradiction.
\end{proof}

% PP Pseudo-Proofs/5_positions/2_lifts.md#5_positions/2_lifts::lem::orbits
For a perfect $K$ supported on $I$, take $L=L_I$ and all the tests \eqref{eq:position-tests} for $\cL$. Disjoint supports give commutation. For $Y\Le L_I$, intersecting $Y$ with $L(I,U_0,J)$ is the same as intersecting it with $L(\varnothing,U_0,J)$. Lemma~\ref{lem:slot-points} therefore verifies the hypothesis about simple quotients.

\subsection*{Lifts determined up to a unit}

Consider a second action in which a position permutation specifies a linear map only up to an allowed change of coordinates. Scalars are the simplest example. The next argument also works when the allowed changes form the group of units of a noncommutative algebra.

% PP Pseudo-Proofs/5_positions/2_lifts.md#5_positions/2_lifts::def::lifts
\begin{definition}\label{def:lift-algebra}
Let $U$ be a finite-dimensional space over a finite field $F$ and let $A\Le\End_F(U)$ be a unital subalgebra. A system of \emph{lifts modulo $A^\times$} for $\Pi$ consists of invertible matrices $s(g)$ with
\begin{equation}\label{eq:lift-law}
      s(1)=1,\qquad s(g)^{-1}A s(g)=A,\qquad
                     s(g)s(h)\in s(gh)A^\times .
\end{equation}
For $L\Le\Pi$ define the \emph{lift algebra}
\begin{equation}\label{eq:lift-algebra}
                        D_L=\sum_{l\in L}s(l)A .
\end{equation}
\end{definition}

Indeed $A\subseteq D_L$, and products of terms for $l,l'$ belong to the term for $ll'$ by normalization and \eqref{eq:lift-law}. The algebra is unchanged by any of the permitted changes of representatives. Conjugation by $s(g)$ takes $D_L$ to $D_{g^{-1}Lg}$. We will repeatedly use the fact that an invertible matrix in a unital matrix algebra is a unit there, since its inverse is a polynomial in it by Cayley--Hamilton.

% PP Pseudo-Proofs/5_positions/2_lifts.md#5_positions/2_lifts::lem::commuting_lifts
\begin{proposition}\label{prop:algebra-separation}
Let $K,L,\cL$ and $\Pi$ satisfy the group hypotheses of Lemma~\ref{lem:perfect-orbit}. Under \eqref{eq:lift-law},
\begin{equation}\label{eq:algebra-separation}
     s(K)\subseteq D_{L'}\quad\text{for every }L'\in\cL
               \quad\Longrightarrow\quad s(K)\subseteq A^\times .
\end{equation}
No complete reducibility of the given action on $U$ is assumed.
\end{proposition}

\begin{proof}
There is nothing to prove for $U=0$. We first separate the simple types visible in the successive quotients for the radical, then the different copies of a simple type. At the end we must still account for maps such as the shears in \eqref{eq:first-shear}, which act trivially on every quotient.

Take a finite extension $k/F$ containing copies of all the centers in \eqref{eq:wedderburn} for $A$. An extension of degree the least common multiple of their degrees suffices. This extension is used only in the proof and is never constructed by the algorithm. Write $A_k=A\otimes_F k$, $U_k=U\otimes_F k$ and $J_0=J(A_k)$. By \eqref{eq:split-center} the quotient of $A_k$ by $J(A)\otimes_F k$ is a product of full matrix algebras over $k$. The ideal is nilpotent, so it equals $J_0$. Every lift preserves the spaces $U_kJ_0^j$ by normalization. Form their associated graded space
\begin{equation}\label{eq:graded-space}
               M=\bigoplus_{j\Ge0} U_kJ_0^j/U_kJ_0^{j+1}.
\end{equation}
The sum terminates by nilpotence. The kernel ideal of the $A_k$-action on $M$ contains $J_0$. Every member of the kernel moves each term of the filtration into the next. A sufficiently long product of them annihilates $U_k$ and hence vanishes in $A_k$, since the original inclusion of matrix spaces stays injective over $k$. The kernel is nilpotent and is therefore exactly $J_0$.

Put $\bar A=A_k/J_0$ in this faithful action. By \eqref{eq:matrix-tensor} we have
\begin{equation}\label{eq:graded-blocks}
         M=\bigoplus_{\lambda\in\Lambda} X_\lambda\otimes_k Z_\lambda,
         \qquad
         \bar A=\bigoplus_{\lambda\in\Lambda}
                          \End_k(X_\lambda)\otimes 1_{Z_\lambda},
\end{equation}
with all factors nonzero. The lifts permute these summands by conjugating the primitive central idempotents. They induce a genuine action of $\Pi$ on $\Lambda$, since units of $\bar A$ preserve each summand. If $s(u)\in D_{L'}$, use \eqref{eq:lift-algebra} to write it as $\sum_{l\in L'}s(l)a_l$. On $M$ the image of the $\lambda$-summand lies in the sum over $\lambda^{L'}$, because each $a_l$ preserves all the summands. The image is the full nonzero summand indexed by $\lambda^u$, so $\lambda^u\in\lambda^{L'}$. Apply this to $u\in K$ for each $L'\in\cL$. Lemma~\ref{lem:perfect-orbit} now shows that $K$ fixes every $\lambda$.

Fix such a label. By \eqref{eq:normalizer-tensor}, for $g\in\Pi_\lambda$ the restriction of its graded lift has the form $c_g\otimes d_g$ on $X_\lambda\otimes Z_\lambda$. The class of $d_g$ modulo nonzero scalars is well defined. It is a homomorphism into $\PGL(Z_\lambda)=\GL(Z_\lambda)/k^\times$ because the unit in \eqref{eq:lift-law} acts on the first factor only. For $l\in L\cap\Pi_\lambda$ and $u\in K$, the hypothesis on $K,L$ gives $lu=ul$. Therefore $d_l$ and $d_u$ commute up to a scalar. For fixed $l$ write
\begin{equation*}
                     d_l^{-1}d_u d_l=\chi_l(u)d_u.
\end{equation*}
Multiplying the equalities for $u,v\in K$ shows $\chi_l(uv)=\chi_l(u)\chi_l(v)$, since the scalar relating $d_ud_v$ and $d_{uv}$ cancels on the two sides. Perfectness of $K$ forces this character to be trivial.

Use now $L\in\cL$. Take the diagonal block at $\lambda$ in the expression for $s(u)\in D_{L}$. Only terms with $l$ fixing $\lambda$ contribute. Consequently
\begin{equation*}
          c_u\otimes d_u=\sum_{l\in L\cap\Pi_\lambda} b_l\otimes d_l,
\end{equation*}
for suitable matrices $b_l$ on $X_\lambda$. The right side commutes with $1\otimes d_v$ for every $v\in K$ by the character argument. Since $c_u$ is invertible, $d_u$ commutes with every $d_v$. Their projective image is abelian and is an image of the perfect group $K$. It is trivial. Thus each $d_u$ is scalar, and on the whole of \eqref{eq:graded-blocks} each graded lift of $K$ belongs to $\bar A^\times$.

For $u\in K$ lift this unit to $a_u\in A_k^\times$ by Lemma~\ref{lem:semisimple}. Then $s(u)a_u^{-1}$ normalizes $A_k$ and acts trivially on all the quotients in \eqref{eq:graded-space}. In a basis adapted to the filtration such matrices are block unitriangular. They generate a solvable group. For example, commutators of maps differing from the identity by at least $i$ and $j$ filtration levels differ from it by at least $i+j$ levels, as seen by multiplying modulo maps lowering by $i+j$. The derived series eventually reaches the identity.

In the normalizer of $A_k$ modulo $A_k^\times$, the cosets $s(u)A_k^\times$ thus belong to the image of a solvable group. They form a perfect group by \eqref{eq:lift-law} and perfectness of $K$. A solvable perfect group is trivial, so $s(u)\in A_k^\times$. Finally membership in $A$ is given by linear equations over $F$. A matrix over $F$ in $A_k$ already belongs to $A$, and its inverse is there by Cayley--Hamilton. This proves \eqref{eq:algebra-separation}.
\end{proof}

% PP Pseudo-Proofs/5_positions/2_lifts.md#5_positions/2_lifts::thm::separate
For a perfect subgroup supported on $I$, we can therefore apply \eqref{eq:algebra-separation} with $L=L_I$ and the family \eqref{eq:position-tests}. The argument has used a family of tests to force one conclusion about an entire group of operators. In a computation the individual tests will often return only the existence of some correction for a vector or a subspace. We next give the exact test for one such correction.
\fi

\section{A unit on a subspace}\label{sec:a-unit-on-a-subspace}
\ifoutline\else
An algebra of allowed corrections can be given by a short basis even when its unit group is very large. We need to solve two problems with it. For vectors the entire orbit under the units can be recognized from a span. For subspaces a single unit must work on all vectors simultaneously, and taking the span of all possible images loses this information.

% PP Pseudo-Proofs/5_positions/2_lifts.md#5_positions/2_lifts::lem::units
\Needspace{7\baselineskip}
\begin{lemma}\label{lem:unit-lift}
Let $C$ be a finite-dimensional unital algebra over a finite field and $J$ a right ideal. If $aC+J=C$, then $a+J$ contains a unit. In particular units lift under surjective unital algebra homomorphisms. For $v,w$ in a right $C$-module,
\begin{equation}\label{eq:cyclic-units}
                  vC=wC\quad\Longleftrightarrow\quad
                  w\in vC^\times\quad\Longleftrightarrow\quad
                  vC^\times=wC^\times .
\end{equation}
All constructions, including a unit from $v$ to $w$ on success, take polynomial time in the data of Chapter~\ref{ch:algebras}.
\end{lemma}

\begin{proof}
First reduce modulo $J(C)$, keeping the image of the specified right ideal $J$. The two ideals play different roles. The radical permits us to test invertibility in the quotient, while $J$ prescribes the changes we may make to $a$. In the product \eqref{eq:wedderburn} the image of $J$ splits into its individual block projections, by right multiplication by the central idempotents. In one block $\Mat_m(E)$ a right ideal consists exactly of matrices whose columns lie in a fixed subspace $Y\Le E^m$ of column vectors. Indeed right multiplication by a matrix unit copies any specified column into any chosen position with all other columns zero. Addition gives all columns in their span, independently.

In that block the condition on $a$ says that its columns span $E^m/Y$ after projection. Make invertible column operations putting a quotient basis first and columns in $Y$ last. There are $\dim_E Y$ of the latter. Replace them by any basis of $Y$, changing each by a member of $Y$. The resulting columns form a basis. Undo the column operations. The change still belongs to the right ideal, so this gives an invertible element in the prescribed additive coset. Perform this in every block and lift the combined change from the image of $J$ to $J$ by linear equations. The adjusted $a$ is a unit by Lemma~\ref{lem:semisimple}. If the image of $a$ under a surjection is a unit, taking $J$ to be the kernel satisfies $aC+J=C$ by lifting an inverse.

If $vC=wC$, solve $w=va$ and $v=wb$ for $a,b\in C$. The right annihilator $J=\{c:vc=0\}$ contains $1-ab$. Thus $aC+J=C$ and the unit just constructed still takes $v$ to $w$. Conversely a unit $u$ with $w=vu$ gives both $wC=vC$ and $wC^\times=vC^\times$. Equality of the unit orbits implies membership since $1$ is a unit. The zero vector is included in this reasoning. The algorithms use the explicit matrix coordinates of Proposition~\ref{prop:module-factors} and linear equations.
\end{proof}

Now let $X,W$ be spaces over $F$, and let $C\Le\End_F(X)$ be a unital algebra. Think of a second coordinate as recording where a condition was imposed. For example, let $X=F^2$ with the algebra \eqref{eq:triangular}, write $e_1,e_2$ for the two standard rows and take $w_1,w_2$ independent in $W$. Consider
\begin{equation}\label{eq:two-corrections}
\begin{aligned}
        U &=\Span_F\{e_1\otimes w_1,\ e_1\otimes w_2\},\\
        U'&=\Span_F\{e_1\otimes w_1,\ (e_1+e_2)\otimes w_2\}.
\end{aligned}
\end{equation}
The first condition can be met by $u_0$ in \eqref{eq:first-shear}, the second by $u_1$. But equality $U(b\otimes1)=U'$ would require the line of $e_1b$ to be both $Fe_1$ and $F(e_1+e_2)$. Nor do the spans generated under $C$ distinguish the two spaces. Both generate $X\otimes\Span_F\{w_1,w_2\}$. The issue is precisely that the two conditions ask for the same $b$.

% PP Pseudo-Proofs/5_positions/2_lifts.md#5_positions/2_lifts::lem::unit_test
\begin{proposition}\label{prop:unit-test}
Given subspaces $U,U'\Le X\otimes_F W$, one can find $b\in C^\times$ with
\begin{equation}\label{eq:unit-test}
                          U(b\otimes1_W)=U',
\end{equation}
or certify that none exists, by linear equations and one module isomorphism test. The deterministic cost is polynomial in the explicit input including $p$ by value.
\end{proposition}

\begin{proof}
Reject unequal ranks. At rank zero use the identity. On two copies of $X\otimes_F W$ form the algebra
\begin{equation}\label{eq:two-copy-algebra}
 E=\{z\in\Mat_2(C):(U\oplus U')(z\otimes1_W)\subseteq U\oplus U'\}.
\end{equation}
Here $\Mat_2(C)$ acts on $X\oplus X$, with $W$ unchanged. Testing a basis of $U\oplus U'$ after projection to the quotient gives homogeneous linear equations in the four blocks. The preservation condition is closed under multiplication, and $E$ contains the two coordinate projections $e_1,e_2$. Use the right ideals $e_1E,e_2E$ as right $E$-modules. We can compute their bases and action matrices by multiplication in $E$.

A module map $e_1E\to e_2E$ is determined by the image $c$ of $e_1$. We have $e_2c=c=ce_1$, and $e_1z$ maps to $cz$. Conversely each $c\in e_2Ee_1$ gives such a map by left multiplication. Its inverse, when it exists, is left multiplication by some $d\in e_1Ee_2$. The two identities for the composites are $dc=e_1$ and $cd=e_2$. Consequently the blocks have the form
\begin{equation}\label{eq:two-copy-maps}
           c=\begin{pmatrix}0&0\\a&0\end{pmatrix},
           \qquad
           d=\begin{pmatrix}0&b\\0&0\end{pmatrix},
           \qquad ab=ba=1_X .
\end{equation}
It is the upper right block of $d$ that takes the first row space to the second. Membership in \eqref{eq:two-copy-algebra} gives $U(b\otimes1)\subseteq U'$ and $U'(a\otimes1)\subseteq U$. The inverses in \eqref{eq:two-copy-maps} force equality. Conversely a unit giving \eqref{eq:unit-test} and its inverse supply both displayed matrices in $E$, proving the module isomorphism.

Apply Proposition~\ref{prop:module-isomorphism} to $e_1E,e_2E$. On success restrict the exchange \eqref{eq:exchange-lift} to $e_1E$ and invert that restriction. Evaluate the two maps at the respective projections and read off $b$ from \eqref{eq:two-copy-maps}. The dimension of $E$ is at most $4\dim_F C$ and the remaining vector spaces have polynomial dimension in the given data. In particular no list of units is used.
\end{proof}

For a single space take $W=F$. For a prescribed invertible map $a$ of $W$ the condition $U(b\otimes a)=U'$ is handled by moving $U$ first by $1\otimes a$. For several prescribed subspaces of $X$ use independent basis vectors $w_i$ of $W$ and take $\bigoplus_i U_i\otimes Fw_i$ on the source and the corresponding sum on the target. The condition \eqref{eq:unit-test} is then equivalent to $U_i b=U_i'$ for every $i$ with one common unit. This direct sum gives the condition missing from the separate tests in \eqref{eq:two-corrections}.

In the next calculation we will sometimes use this procedure for many fixed choices of a permutation. It is important to distinguish the cost of testing one choice from the number of times we pass to a smaller problem. We shall arrange for many different permutations to share a single answer to that smaller problem.
\fi

\section{Batch tables and exactness}\label{sec:batch-tables-and-exactness}
\ifoutline\else
Suppose a permutation of positions acts also on a vector space. We can examine a set of positions together and store the successful comparisons as a table. The tempting procedure is to try each permutation of these positions and, for each trial, start a new comparison on the complement. A batch of $b$ positions could then contribute $b!$ children. Even a fast computation inside each child would have to be repeated $b!$ times. Our aim is to let different permutations consult the same calculation on the complement.

We first give the group and matrix data, including the exact commutation assumptions. Then we enlarge each table entry in a controlled way. The enlargement is useful only if we can recover the exact answer after the table has been solved.

% PP Pseudo-Proofs/5_positions/3_batches.md#5_positions/3_batches::def::projective
\begin{definition}\label{def:projective}
A \emph{projective action} on a nonzero $F$-space $V$ is a homomorphism to $\PGL(V)$. We are given invertible matrices lifting the images of the generators. Write $\rho(g)$ for a lift, with $\rho(1)=1$. Thus
\begin{equation}\label{eq:projective}
            \rho(g)\rho(h)=\alpha(g,h)\rho(gh),\qquad
                         \alpha(g,h)\in F^\times .
\end{equation}
A \emph{linearization} is a choice of lifts satisfying the ordinary action law, possibly over an extension. The action is \emph{absolutely irreducible} if the lifts have no common nonzero proper invariant subspace over an algebraic closure.
\end{definition}

No linearization is assumed. A program in the generators for $g$ gives a usable lift by evaluating the same products and inverses of matrices. Any two such programs give matrices differing by a scalar. The subspace $U\rho(g)$ is well defined, as is conjugation on $\End_F(V)$. The vector $x\rho(g)$ itself can depend on the choice.

% PP Pseudo-Proofs/5_positions/3_batches.md#5_positions/3_batches::def::mixed
\begin{definition}\label{def:mixed-transport}
Partition $D$ positions into letter sets $\Omega_i$ of size at least five and sets $\Lambda_j$ of local positions, with identical local group $L_j$ on each member of $\Lambda_j$. Put
\begin{equation}\label{eq:mixed-group}
         H\Le\widehat G=
          \prod_i\Alt(\Omega_i)\times
          \prod_j\bigl(L_j\wr\Sym(\Lambda_j)\bigr).
\end{equation}
Specify each $L_j$ on its regular domain. Give generators of both $\widehat G$ and $H$ on the letters and the regular fibers. Write $\ell_v=0$ on letters and $\ell_v=\log|L_j|$ for $v\in\Lambda_j$. The \emph{position image} forgets all local elements.

Supply matrix lifts of the generators of $\widehat G$ for a projective action on $V$, and a unital algebra $C\Le\End_F(V)$ commuting with the lifts. Require that lifts of elements of the product of the local wreath factors with disjoint supports commute as matrices, including within one wreath factor. For $x,y\in V$ the \emph{mixed transport problem} asks for the full coset
\begin{equation}\label{eq:mixed-transport}
                   \{h\in H:(xC)\rho(h)=yC\}.
\end{equation}
\end{definition}

The two kinds of positions in \eqref{eq:mixed-group} play different roles. The independent moves of $\widehat G$ will be used to define subspaces even if $H$ imposes relations between the moves. The required labels are always in $H$. Since $C$ commutes with the lifts, \eqref{eq:cyclic-units} shows that \eqref{eq:mixed-transport} is equivalent to $x\rho(h)c=y$ for some $c\in C^\times$. A change of scalar in a lift is absorbed by the unit. If either vector is zero, return $H$ when both are zero and the empty set otherwise. This covers the zero space without projective notation. We assume nonzero vectors for the rest of the construction.

\subsection*{A batch and its complement}

% PP Pseudo-Proofs/5_positions/3_batches.md#5_positions/3_batches::def::batch
\begin{definition}\label{def:batches}
For an integer $t\Ge1$ choose an $H$-invariant family of nonempty sets of positions, called \emph{batches}. Every nonempty set of at most $t$ positions must be contained in some batch. For a batch $B$ let $M_B$ be the product of the alternating groups on $\Omega_i\cap B$ and the full local wreath products on $\Lambda_j\cap B$, fixing the complement trivially. Let $\widehat Y_B$ consist of the full local wreath factors on $\Lambda_j\setminus B$ and the alternating groups on those $\Omega_i\setminus B$ of size at least five. All other positions are fixed trivially. Define
\begin{equation}\label{eq:batch-groups}
     H_B^\circ=H\cap(M_B\times\widehat Y_B),\qquad
     Y_B=\operatorname{pr}_{\widehat Y_B}(H_B^\circ).
\end{equation}
The \emph{source span} at $B$ and the corresponding target span are
\begin{equation}\label{eq:batch-spans}
         U_B=\Span_F\{x\rho(v):v\in\widehat Y_B\},\qquad
         U'_B=\Span_F\{y\rho(v):v\in\widehat Y_B\}.
\end{equation}
\end{definition}

The use of three different groups in \eqref{eq:batch-groups}--\eqref{eq:batch-spans} is deliberate. For instance, in a subgroup of a product consisting of the pairs $(g,g)$, a candidate on the first coordinate determines the second. Looking only at the two projections leaves every pair available. We shall work temporarily with independent coordinates, use $Y_B$ for the actual complementary variable and impose the original relation $H_B^\circ$ before accepting a pair. In contrast the span uses the whole ambient complement $\widehat Y_B$. Future calculations on smaller sets may introduce independent moves from this larger group.

% PP Pseudo-Proofs/5_positions/3_batches.md#5_positions/3_batches::lem::products
\begin{lemma}\label{lem:batch-products}
Lifts of $M_B$ commute as matrices with lifts of $\widehat Y_B$. For the setwise stabilizer $H_B$ we have
\begin{equation}\label{eq:batch-sign}
                       H_B^\circ\trianglelefteq H_B,\qquad
                       [H_B:H_B^\circ]\Le48^{|B|}.
\end{equation}
The position image of $Y_B$ is a section of the position image of $H$. The action of $\widehat Y_B$ on $U_B$ is computable from the generator data.
\end{lemma}

\begin{proof}
For commuting group elements the commutator of their lifts is scalar. With one element fixed this scalar is multiplicative on every subgroup of its centralizer, by \eqref{eq:projective}. It is one on a perfect subgroup. In a split letter set the retained complementary group is trivial or an alternating group of degree at least five, hence perfect. Between distinct whole factors with a letter factor one can use the original perfect letter group, even when the part in the batch is very small. Between disjoint local wreath elements use the hypothesis in Definition~\ref{def:mixed-transport}. These assertions on the individual factors give commutation for their products, since scalar choices do not affect a commutator.

First compute $H_B$ by traversing the orbit of $B$ in the batch family. The cost of visiting that orbit is separate from the index bound in \eqref{eq:batch-sign}. For each letter set meeting both sides take the sign of the permutation on the batch side. The complementary sign is determined by this sign, since the full permutation is even. If fewer than five letters remain on the complementary side, also record their entire permutation. These are homomorphisms on $H_B$. Their common kernel is exactly $H_B^\circ$, because local wreath elements preserving $B$ split into independent moves on the two sides in the ambient product. There are at most $|B|$ cut letter sets, each contributing at most $2\cdot4!=48$ possibilities. This proves \eqref{eq:batch-sign}. Compute the image, kernel and coset representatives by generator traversal of this image and the stabilizer calculations of Chapter~\ref{ch:graph-reduction}.

Restrict the position permutations of $H_B^\circ$ to the retained complement. Their image is the position image of $Y_B$, giving the section assertion. To construct $U_B$ begin with $Fx$ and close the span under lifts of generators of the full $\widehat Y_B$. Use three-cycles on retained letter sets, local generators at individual positions and transpositions within each local type. The generator programs of Lemma~\ref{lem:presentations-sift} give their lifts up to scalar. At stability these matrices preserve the resulting space and so do their inverses by dimension. Restrict them to an explicit basis of this space. Apart from the batch orbit and the image in \eqref{eq:batch-sign}, this construction takes polynomial work on the given domains.
\end{proof}

\subsection*{Which changes may be left to the complement?}

We shall need all batch maps capable of returning the source span to itself after a correction. These maps can be taken from $M_B$, even when the original group would forbid some of them. For the moment put $U=U_B$.

% PP Pseudo-Proofs/5_positions/3_batches.md#5_positions/3_batches::def::entry
\begin{definition}\label{def:relaxed-entry}
Define a subgroup, a restricted algebra and lifts on the source span by
\begin{equation}\label{eq:batch-algebra}
\begin{aligned}
     P_B&=\{g\in M_B:U\rho(g)c_g=U\text{ for some }c_g\in C^\times\},\\
     A_B&=\{c|_U:c\in C,\ Uc\subseteq U\},\\
     s(g)&=(\rho(g)c_g)|_U\quad(g\in P_B),\qquad s(1)=1 .
\end{aligned}
\end{equation}
For every nonempty $I\subseteq B$ of size at most $t$, use all tests \eqref{eq:position-tests} inside $P_B$ with bound $s=|B|$. For these test subgroups $L$ put
\begin{equation}\label{eq:batch-intersection}
         D_L=\sum_{g\in L}s(g)A_B,\qquad D_{*,B}=\bigcap_L D_L.
\end{equation}
The \emph{relaxed entry} from $B$ to $B'$ consists of all $h\in H$ with $B^h=B'$ for which
\begin{equation}\label{eq:relaxed-entry}
    U_B\rho(h)c=U'_{B'},\qquad
    y=x f\rho(h)c,\qquad c\in C^\times,\quad f\in D_{*,B}^\times .
\end{equation}
The same $c$ occurs in both equalities, and the extra map $f$ acts only on $U_B$.
\end{definition}

A restriction $c|_U$ in \eqref{eq:batch-algebra} makes sense as an endomorphism only for an element preserving $U$. We find the subalgebra of such elements by requiring that the composite $U\to V\to V/U$, with first map given by $c$, vanish. These are linear equations in the coefficients of $c$. Restrict a basis of the solution space and take its span. This constructs $A_B$ without extending arbitrary endomorphisms of $U$ to $V$.

\Needspace{7\baselineskip}
% PP Pseudo-Proofs/5_positions/3_batches.md#5_positions/3_batches::lem::compatible
\begin{lemma}\label{lem:relaxation}
The choices in \eqref{eq:batch-algebra} satisfy the lift rule \eqref{eq:lift-law} modulo $A_B^\times$. All the algebras $D_L$ commute with the action of $\widehat Y_B$ on $U_B$. The relaxed entries form a compatible table containing every exact transport in its prescribed entries. Moreover for a perfect $K\Le P_B$ supported on at most $t$ positions,
\begin{equation}\label{eq:remove-relaxation}
             s(K)\subseteq D_{*,B}^\times
                   \quad\Longrightarrow\quad s(K)\subseteq A_B^\times .
\end{equation}
\end{lemma}

\begin{proof}
The subalgebra of $C$ preserving $U$ maps onto $A_B$. Its units are precisely the units of $C$ preserving $U$, since an invertible map sending $U$ into itself sends it onto itself. These units map onto $A_B^\times$ by Lemma~\ref{lem:unit-lift}. Products and inverses of the corrected maps in \eqref{eq:batch-algebra} are again allowed corrected maps, using commutation with $C$ and absorbing the scalar in \eqref{eq:projective}. Thus $P_B$ is a group. Two corrections for the same $g$ differ on the right by a unit preserving $U$, and every such change is allowed. Conjugation by $\rho(g)c_g$ preserves $C$ and the subalgebra preserving $U$, so it induces an automorphism of $A_B$. The set of restricted corrections for $g$ is therefore exactly
\begin{equation*}
                         s(g)A_B^\times=A_B^\times s(g).
\end{equation*}
This proves the lift rule. Commutation with $\widehat Y_B$ follows from Lemma~\ref{lem:batch-products} and the hypothesis on $C$. For a nontrivial $K$ use its support as $I$. The intersection in \eqref{eq:batch-intersection} includes every test for $I$, so Proposition~\ref{prop:algebra-separation} with $L=L_I$ gives \eqref{eq:remove-relaxation}. For trivial $K$ use $s(1)=1$.

It remains to check the algebra on changing the source. For an allowed map of spans $a=\rho(h)c$ from $U_B$ to $U'_{B'}$, conjugation by $a$ carries $A_B$ onto the corresponding algebra defined with the target vector. Indeed it normalizes $C$ on $V$ and takes the first span to the second. Also $h^{-1}M_B h=M_{B'}$, and conjugating a corrected lift gives a corrected lift on the target, up to the units just described. Trivial fixation of positions and ordinary pointwise fixation are both preserved by relabeling. Thus the test groups, their lift algebras and the intersection in \eqref{eq:batch-intersection} are carried to the corresponding target objects.

In particular, if $fa$ and $f'b$ are two consecutive allowed vector maps of the form in \eqref{eq:relaxed-entry}, their product is
\begin{equation}\label{eq:relaxed-composition}
               (fa)(f'b)=f(af'a^{-1})(ab).
\end{equation}
The parenthesized unit is in the first source algebra $D_{*,B}$, and $ab$ is a corrected span map. The same conjugation argument places the inverse of an allowed vector map among the allowed maps with source and target exchanged. Composing forward, backward and forward along Figure~\ref{fig:rectangle} proves the rectangle law. In particular every nonempty entry is a coset by \eqref{eq:ternary}.

Finally, if $y=x\rho(h)c$ and $B^h=B'$, then $h^{-1}\widehat Y_B h=\widehat Y_{B'}$. The images under $\rho(h)c$ of the spanning vectors of $U_B$ are nonzero scalar multiples of the corresponding spanning vectors of $U'_{B'}$. This gives equality of spans. Taking $f=1$ proves inclusion of every exact transport.
\end{proof}

\subsection*{One calculation per test coset}

Suppose we have reached a pair $B,B'$ in the same orbit of batches. Find one map between them and use \eqref{eq:batch-sign} to write the entire set of maps as cosets $H_B^\circ h_0$. We work in one such branch. The first task is a comparison of spans. It may cost as much as trying all the elements in the batch group. We want to pay this cost as local work, before counting any subproblems on the complement.

% PP Pseudo-Proofs/5_positions/3_batches.md#5_positions/3_batches::lem::entry_coset
\begin{lemma}\label{lem:test-coset}
In a fixed branch $H_B^\circ h_0$, the relaxed entry can be computed with at most one mixed transport call for each test subgroup $L$ and each coset $rL$ in $P_B$. Such a call uses the group $Y_B$ with ambient group $\widehat Y_B$ on the space $U_B$. The other work consists of enumeration in $M_B$, construction of the tests, linear algebra, the unit test of Proposition~\ref{prop:unit-test} and permutation group operations including intersections.
\end{lemma}

\begin{proof}
Pull the target back to $y_1=y\rho(h_0)^{-1}$. Its span for $\widehat Y_B$ is $U'_{B'}\rho(h_0)^{-1}$ by conjugation of the complementary groups. First allow all pairs of $M_B\times Y_B$ before the factor $h_0$. Find $g_0\in M_B$, $c_0\in C^\times$ with
\begin{equation}\label{eq:align-span}
                      U_B\rho(g_0)c_0=U'_{B'}\rho(h_0)^{-1}.
\end{equation}
Enumerate $M_B$ and use Proposition~\ref{prop:unit-test} with a one-dimensional second factor for each fixed $g_0$. If no choice works, the branch is empty. Indeed the complementary variable preserves $U_B$ and commutes with both the batch lifts and $C$. The same unit tests give $P_B$ and its lifts $s(g)$. From the lists for $P_B$ we can form bases for \eqref{eq:batch-intersection} by elimination.

Set $y_2=y_1(\rho(g_0)c_0)^{-1}\in U_B$. In the independent product, every batch element meeting the span condition belongs to $P_Bg_0$, and conversely every member of this coset works for the span. This follows by composing with the inverse of the corrected map in \eqref{eq:align-span}. Write the candidate as $g g_0 v h_0$ with $g\in P_B$ and $v\in Y_B$. To see the order of the corrections, cancel the chosen alignment on the right. By \eqref{eq:projective} and Lemma~\ref{lem:batch-products}, for some $\alpha\in F^\times$ depending on the chosen lifts,
\begin{equation*}
   \rho(g g_0 v h_0)c\,\rho(h_0)^{-1}(\rho(g_0)c_0)^{-1}
      =\rho(g)(\alpha c c_0^{-1})\rho(v).
\end{equation*}
For fixed group elements, $c'=\alpha c c_0^{-1}$ ranges bijectively over $C^\times$ as $c$ does. The maps $\rho(g)c'$ satisfying $U_B\rho(g)c'=U_B$ restrict to exactly $s(g)A_B^\times$ on $U_B$. The extra source unit can be moved to the right of $s(g)$ because conjugation by $s(g)$ permutes the tests and preserves their intersection. It commutes with $\rho(v)$. Absorbing the unit of $A_B$ and all scalar choices, we obtain exactly
\begin{equation}\label{eq:aligned-vector}
                       y_2=x s(g)\rho(v) f,\qquad f\in D_{*,B}^\times .
\end{equation}
Each cancellation is reversible. In particular every unit of $A_B$ has a lift preserving $U_B$ by Lemma~\ref{lem:unit-lift}.

Consider first just one test $L$, allowing $f\in D_L^\times$ in \eqref{eq:aligned-vector}. If $g=r l$ for $l\in L$, then
\begin{equation}\label{eq:one-test-coset}
                        s(g)D_L^\times=s(r)D_L^\times ,
\end{equation}
since $s(l)$ and the units of $A_B$ belong to $D_L^\times$. The unit on the right commutes with $\rho(v)$. By \eqref{eq:one-test-coset} the set of possible $v$ therefore depends only on $rL$. This is a left coset, and no normality of $L$ is assumed. Invert the representatives of a right transversal if necessary. For each $rL$ make the single call
\begin{equation}\label{eq:test-call}
         V_{L,rL}=
           \{v\in Y_B:((x s(r))D_L)\rho(v)=y_2 D_L\}.
\end{equation}
By \eqref{eq:cyclic-units} this gives exactly the $v$ allowed by this test. All maps act on $U_B$. The ambient lifts come from Lemma~\ref{lem:batch-products}, the algebra commutes with them, and commutation for disjoint local supports persists on restriction. This is a valid smaller mixed problem. Store its entire answer, including the empty case.

For each $g\in P_B$ let $V_g$ be the intersection of the stored cosets $V_{L,gL}$ over the tests. At first sight this would allow a different correction $f_L$ for every test. Fix $v\in V_g$. All the $f_L$ have the same value $y_2$ at
\begin{equation*}
                              w=x s(g)\rho(v).
\end{equation*}
The vectors $w\rho(u)$ for $u\in\widehat Y_B$ span $U_B$. Indeed $v$ belongs to this group, so $vu$ runs through it, scalar choices leave the span unchanged, and $s(g)$ commutes with the lifts and is invertible on $U_B$. Each $f_L$ commutes with all these lifts as well. It therefore takes every $w\rho(u)$ to $y_2\rho(u)$. Agreement on this spanning set forces one and the same matrix $f$ for all tests. Its inverse belongs to each $D_L$, so $f\in D_{*,B}^\times$. This proves the sufficiency of the intersections for \eqref{eq:aligned-vector}. Necessity follows by using the same $f$ in every test.

Finally restore the condition that the independent choices occur together. For each $g$ take
\begin{equation}\label{eq:restore-pairs}
                         \bigl((g g_0 V_g)\cap H_B^\circ\bigr)h_0 .
\end{equation}
The intersection is in $M_B\times Y_B$, before restoring $h_0$. A value $v$ accepted by every test can still fail this last membership condition. The union over all $g$ and branches is the full entry of \eqref{eq:relaxed-entry}. It is a coset when nonempty by Lemma~\ref{lem:relaxation}. The scan in \eqref{eq:restore-pairs} reuses stored answers and makes no further calls of \eqref{eq:test-call}.
\end{proof}

As a small illustration of the reuse in \eqref{eq:test-call}, take $P_B=C_2\times C_2$ acting by local translations at two positions. Consider just the two tests $L_1,L_2$ fixing the first and second fiber, respectively. The cosets of $L_1$ are indexed by the first coordinate $i$ of $g=(i,j)$ and those of $L_2$ by the second coordinate $j$. With answers $A_i,B_j$ for these tests, their contributions at the four choices of $g$ are
\begin{equation*}
                    \begin{pmatrix}
                      A_0\cap B_0&A_0\cap B_1\\
                      A_1\cap B_0&A_1\cap B_1
                    \end{pmatrix}.
\end{equation*}
Each row uses $A_i$ twice and each column uses $B_j$ twice. In larger groups the ratio between the number of elements and the number of cosets of a single test can be very large. The spanning argument after \eqref{eq:test-call} explains why a separate calculation of the correcting unit for each pair of tests would add no information.

\subsection*{Restoring exactness}

% PP Pseudo-Proofs/5_positions/3_batches.md#5_positions/3_batches::prop::exact
\begin{proposition}\label{prop:exact-batches}
Suppose $D\Ge1$ and $t$ is an integer with $t\Ge\max(1,\log D)$. With $\Lambda_t$ as in \eqref{eq:weighted-index}, the relaxed entries suffice to recover \eqref{eq:mixed-transport} with at most $2^{245\Lambda_t}$ solvable subspace transports. Up to polynomial factors in the explicit data and table lengths, the other work is at most $2^{O(\Lambda_t)}$ and the number of intersections in $H$ at most $2^{O(D)}$. The solvable subspace tests use genuine linear representations. The explicit size includes the characteristic by value.
\end{proposition}

\begin{proof}
Solve the compatible table on the invariant family of batches by Lemma~\ref{lem:subset-rows}. Failure excludes all exact transports by Lemma~\ref{lem:relaxation}. Write a nonempty answer as $Sz$. Every $u\in S$ satisfies the relaxed source-to-source conditions at every batch, since $u=(uz)z^{-1}$ and both factors before inversion solve the source-to-target problem. This uses the inverse and composition calculation \eqref{eq:relaxed-composition}.

Take any nontrivial perfect $K\Le S$ supported on at most $t$ positions. By the covering condition there is a batch $B$ containing this support. Elements of $K$ act trivially off $B$. In particular the permutation on the batch part of each letter set is even, so $K\Le M_B$. The source span condition gives $K\Le P_B$. For each $u\in K$, the vector condition gives
\begin{equation}\label{eq:cyclic-fix}
                       x=x s(u)f,\qquad f\in D_{*,B}^\times .
\end{equation}
Here one may move the extra unit past $s(u)$ since $s(u)$ normalizes $D_{*,B}$, and absorb a change of the chosen lift in $A_B^\times$. Both operators on the right commute with the full complement $\widehat Y_B$. Consequently $s(u)f$ fixes $x\rho(v)$ for every $v\in\widehat Y_B$, and \eqref{eq:batch-spans} makes $s(u)f=1$ on all of $U_B$. This argument for every $u$ gives the group inclusion $s(K)\subseteq D_{*,B}^\times$ needed in \eqref{eq:remove-relaxation}.

It follows that $s(u)\in A_B^\times$. Lift $s(u)^{-1}$ to a unit $b$ of $C$ preserving $U_B$, as in Lemma~\ref{lem:relaxation}. Then $x\rho(u)c_u b=x$. Thus $u$ preserves $xC$. Applying this to every perfect subgroup in Definition~\ref{def:positions} gives
\begin{equation}\label{eq:small-perfect-exact}
                   N_0=K_t(S)\Le\Stab_S(xC).
\end{equation}
The passage from \eqref{eq:cyclic-fix} to \eqref{eq:small-perfect-exact} has used the whole ambient complement. Its translates span $U_B$, so an equality on one vector has determined an operator on the space where the algebra tests apply.

Construct $N_0$ using at most $2^D$ subsets and find the explicit solvable permutation group $R_0\Le S$ of Lemma~\ref{lem:common-solvable}. By Lemma~\ref{lem:weighted-index} we have $[S:N_0R_0]\Le2^{245\Lambda_t}$. The intersections for the table have already been made and are independent of this index. Traverse the cosets $N_0R_0r$ using generators of $S$ and membership in $N_0R_0$ to recognize equal cosets. Impose the original subspace condition in each branch $N_0R_0 r z$. By \eqref{eq:small-perfect-exact} we can compare $xC$ with $yC$ moved back by $(rz)^{-1}$, using only $R_0$.

There is one last issue. The original action was projective. For a subspace $Z\Le V$ put
\begin{equation}\label{eq:subspace-encoding}
            \cE(Z)=\{A\in\End_F(V):VA\subseteq Z\}.
\end{equation}
This space determines $Z$ by the sum of its images, since one may send a chosen basis vector to any member of $Z$ and the others to zero. Direct substitution gives
\begin{equation}\label{eq:linear-encoding}
             \cE(Z\rho(g))=\rho(g)^{-1}\cE(Z)\rho(g).
\end{equation}
Scalar factors cancel in conjugation. Thus the maps in \eqref{eq:linear-encoding} give a genuine right linear action on $(\dim_F V)^2$ coordinates. Apply Proposition~\ref{prop:solvable-transport} to the encoded spaces with the solvable permutation group $R_0$ itself. In particular the algorithm is never asked to treat the possibly nonsolvable preimage $N_0R_0$ as solvable.

If the result in $R_0$ is $R_1w_0$ with source stabilizer $R_1$, restore the branch as $N_0R_1 w_0 r z$. The product $N_0R_1$ is a subgroup by normality of $N_0$ in $S$. Drop unsuccessful branches. All exact solutions were in $Sz$ and each branch now enforces the original equality, so the union gives precisely \eqref{eq:mixed-transport} and can be compressed. The construction uses one solvable test per coset, with the endomorphism space used only for these last tests. All traversals, linear calculations and compressions satisfy the asserted bound.
\end{proof}

\subsection*{Closing the calculation on local positions}

The construction so far specifies how to form relaxed entries by smaller mixed problems and how to recover an exact answer from them. We now give a first setting in which all these calls can be carried out within a single time estimate. The only intersections involved will be in groups on explicit positions and regular fibers. We solve them here so that no call to a larger intersection problem is hidden in the local algorithm.

% PP Pseudo-Proofs/5_positions/4_ordinary.md#5_positions/4_ordinary::lem::equalizer
\begin{lemma}\label{lem:position-intersection}
In a faithful position action with $D$ positions and explicit regular fibers, internal coset intersection can be computed in at most $2^{6D}$ recursive visits and $2^{O(D)}$ times polynomial work in the explicit data. The same holds for a product of independent groups on disjoint position sets of total size at most $D$.
\end{lemma}

\begin{proof}
Let $S$ be the acting group. In the product of the two given cosets seek pairs $g=(g_1,g_2)$ with $\delta(g)=g_1g_2^{-1}=1$. More generally, on a set $I$ of positions require $\delta(g)\in L_I$, meaning that the images of the identity points of those fibers agree. Use a coset $Kz$ in $S\times S$ whose subgroup has first projection preserving $I$ setwise. This holds initially for the whole position set. The function $\delta$ need not be a homomorphism, but the successful pairs in this coset are ternary closed. For three of them $g,h,k$, let $a=g_1 h_1^{-1}$. Cancellation gives
\begin{equation}\label{eq:agreement-identity}
         \delta(gh^{-1}k)
          =a\bigl(\delta(k)\delta(h)^{-1}\bigr)a^{-1}\delta(g)\in L_I .
\end{equation}
Indeed $gh^{-1}\in K$, so $a$ preserves $I$ and normalizes $L_I$. The second projection need not preserve $I$.

When $|I|\Ge2$ choose $J\subset I$ of size $\lfloor |I|/2\rfloor$. The orbit of $J$ under the first projection of $K$ has at most $2^{|I|}$ members. Split $Kz$ into right cosets of the subgroup of $K$ whose first projection preserves $J$, using this orbit and restoring $z$. In each branch solve first on $J$. Within a positive answer solve on $I\setminus J$. The subgroup of the answer is contained in the branch subgroup, so its first projection still preserves the other half. The two tests together are precisely agreement on $I$. Combine all successes by \eqref{eq:agreement-identity} and Lemma~\ref{lem:presentations-cosets}.

An empty $I$ imposes no condition. For a singleton take the $K$-orbit of the pair of identity points of the indicated fiber, one point in each copy. For every orbit point apply the two coordinates of $z$ and check equality. A successful point contributes its transporter under $K$ with $z$ restored. Merge the answers. The orbit has size at most the square of the total regular degree. Agreement at the identity determines the local map as well as the destination, by \eqref{eq:positions}.

For $v=|I|\Ge2$ and $j=\lfloor v/2\rfloor$ the visit count is bounded inductively by
\begin{equation*}
                   1+2^v\bigl(2^{6j}+2^{6(v-j)}\bigr)\Le2^{6v}.
\end{equation*}
Indeed $6j\Ge v+2$ for $v\Ge2$. The orbit calculations and merging use at most $2^{O(D)}$ times polynomial work per visit, including compression on entry and return. On all positions agreement is equality by faithfulness. Project the resulting coset to the first coordinate. For disjoint factors use the action on the union of their faithful domains.
\end{proof}

% PP Pseudo-Proofs/5_positions/4_ordinary.md#5_positions/4_ordinary::thm::local
\begin{proposition}\label{prop:local-transport}
Suppose all positions in \eqref{eq:mixed-group} are local. Let $R$ be the position image of $H$ and choose an integer $\ell\Ge\eta(R)$ with $\ell\Ge\ell_v$ for all positions. The exact mixed transporter can be computed without external intersection requests at a bit cost of
\begin{equation}\label{eq:local-cost}
                         2^{O(D+\ell^3)}N^{O(1)}.
\end{equation}
Here $N\Ge16$ bounds the explicit permutation, field, matrix, vector and algebra data, including the regular fibers and the characteristic by value.
\end{proposition}

\begin{proof}
With no positions the faithful group is trivial and one compares the cyclic spaces directly. For $D\Ge1$ use the original $D$ to fix the following parameters throughout the recursion. Set
\begin{equation}\label{eq:local-batch-size}
                t=\ell+\lceil\log(D+1)\rceil,\qquad b=t^2.
\end{equation}
At most $D$ positions remain at any node and the position image $R'$ is a section of $R$ by Lemma~\ref{lem:batch-products}. Thus $\eta(R')\Le\ell$. When at most $b$ positions remain, take all as one batch. Otherwise we need batches of size at least $b$ without having to try every $b$-subset.

Choose a $b$-set $B_0$ by taking whole orbits in a fixed order until the next orbit would exceed the prescribed size, stopping if exactly $b$ positions have been taken. In the one partially used orbit do the same with the children of its block tree, descending into at most one child at each level. Continue until the remainder is zero. Fixing every child setwise at each node on this partial path suffices to preserve $B_0$. Starting at the root, each new restriction costs index at most the order of the primitive image on the children, since the preceding restrictions already preserve the current node. If the child counts on the path are $a_i$, their product is at most $D$ by the equal child sizes. The primitive estimate \eqref{eq:primitive-bounds} gives
\begin{equation}\label{eq:batch-orbit}
            \log |B_0^{R'}|\Le14\ell\sum_i\log a_i\Le14\ell\log(D+1).
\end{equation}

Take all unions of a translate of $B_0$ with a nonempty subset of at most $t$ current positions. The added subset may already be in the translate. This invariant family covers every required support by containment. Its members have sizes between $b$ and $b+t$, and its size is at most
\begin{equation}\label{eq:batch-count}
             |B_0^{R'}|\sum_{j=1}^{\min(t,D)}\binom Dj
                   \Le (D+1)^{14\ell+t}=2^{O(t^2)}.
\end{equation}
To see the subset bound, use an increasing list of positions padded to length $t$ with an extra symbol. Compute the orbit in \eqref{eq:batch-orbit} and all relevant batch transporters by generator traversal. Even the number of ordered pairs of batches has the last bound in \eqref{eq:batch-count}.

For a batch of size $v\Le b+t$ and a test $L$ in $P_B$, fixing the regular identity points at $I\cup U_0$ costs at most $(v2^\ell)^{t+1}$ in index. Watching the extra positions in $J$ costs at most $v^{\kappa(v)}$, since their local values are unrestricted. The number of choices of the two kinds of sets is at most $(v+1)^{t+1+\kappa(v)}$, by padding again. Thus the logarithm of the number of tests and that of each index $[P_B:L]$ are bounded by
\begin{equation}\label{eq:local-indices}
      O\bigl((t+1)(t+\log(v+1))+(1+\log(v+1))^4\bigr)=O(t^2).
\end{equation}
Here we used the cubic point bound of Proposition~\ref{prop:cubic-point} and \eqref{eq:absorb} with $v\Le t^2+t$. There are no letter signs to handle, so $H_B^\circ=H_B$. By Lemma~\ref{lem:test-coset} there is at most one child per test coset per ordered batch pair. Equations \eqref{eq:batch-count} and \eqref{eq:local-indices} bound the number of children by $2^{O(b)}$. Each call removes at least $b$ positions unless it removes all the remaining ones. Depth is at most $\lceil D/b\rceil$, so the number of nodes is at most $2^{O(D+b)}$.

We now pay for the enumeration in \eqref{eq:align-span} and \eqref{eq:restore-pairs}. The full batch group has order at most
\begin{equation}\label{eq:batch-enumeration}
                     2^{(b+t)(\ell+\log(b+t))}=2^{O(t^3)} .
\end{equation}
This order multiplies the local work. It did not enter the number of children. Intersections in the actual group, in the complementary group or in their required independent products take $2^{O(D+\ell)}N^{O(1)}$ by Lemma~\ref{lem:position-intersection}, since all faithful domains have size at most $D2^\ell$. That lemma also implements the requests of Proposition~\ref{prop:exact-batches}. The individual tests involve subspaces of the current space, the field stays fixed, and we store fresh action matrices for the complementary generators, a basis of each algebra and compressed groups on their permutation domains. Each record passed to a child therefore has length polynomial in $N+D2^\ell$ with an exponent independent of the depth. The endomorphism space in \eqref{eq:subspace-encoding} is never passed on.

By induction on the number of remaining positions, \eqref{eq:test-call} supplies complete answers to construct the entries, and Proposition~\ref{prop:exact-batches} gives the exact answer at each return. The work per node is $2^{O(D+t^3)}N^{O(1)}$ including the final solvable tests and reading the answers. Multiplying by the node count adds $O(D+b)$ to the exponent. Finally $t^3=O(\ell^3+\log^3(D+1))=O(\ell^3+D)$ by \eqref{eq:absorb}. This proves \eqref{eq:local-cost}.
\end{proof}

\subsection*{One subspace with a correcting unit}

The preceding estimate permits us to enumerate the elements in \eqref{eq:batch-enumeration}. With a large alternating letter set this can be the most expensive part of a comparison. We isolate the question in \eqref{eq:align-span} in a form in which the method of answering it can change. The input will now consist of an arbitrary permutation action on a small number of letters and a projective action on a possibly much larger space. There is no hypothesis that the action on the space sees every permutation.

% PP Pseudo-Proofs/5_positions/4_ordinary.md#5_positions/4_ordinary::def::tasks
% PP Pseudo-Proofs/6_auxiliary/18_algorithm.md#6_auxiliary/18_algorithm::lem::span
% Only the input and output are specified here. The sharper algorithm comes later.
\begin{definition}\label{def:subspace-task}
Let a permutation quotient act projectively on $V$ over an explicit finite field $F$. Given two ordered lists of subspaces $U_i,U'_i$ of equal length, \emph{ordinary subspace transport} asks for all labels $h$ taking $U_i$ to $U'_i$ for every $i$. In \emph{transport with a correcting unit} we are given also a unital algebra $C\Le\End_F(V)$ commuting with the lifts and permit one common $c\in C^\times$ after the action.

The \emph{single-subspace problem} uses one subspace on each side and a faithful permutation group $H\Le S_t$ given by generators. Its answer is
\begin{equation}\label{eq:single-subspace}
                    \{h\in H:U\rho(h)c=U'
                                \text{ for some }c\in C^\times\}.
\end{equation}
Return the empty answer or a representative $h_0$, compressed generators for the full source subgroup in $H$, and a correcting unit for $h_0$. The input size $N$ includes $t$, the matrices of generator lifts, bases of $U,U',C$, the field data and the characteristic by value. No external requests are allowed.
\end{definition}

Here $t$ denotes the number of letters of this particular permutation group, independently of the support threshold in \eqref{eq:local-batch-size}. To see why the required output exists, put $[U]_C=\{Uc:c\in C^\times\}$. Define the action by
\begin{equation}\label{eq:unit-orbit}
                     [U]_C^h=[U\rho(h)]_C.
\end{equation}
Commutation makes the right side independent of the choice of $U$ in the orbit. Scalars are units of $C$, so the choice of lift is immaterial and \eqref{eq:projective} gives an actual action on these orbits. Consequently \eqref{eq:single-subspace} is a transporter and a nonempty answer has the form $\Stab_H([U]_C)h_0$ by \eqref{eq:transporter}. The same observation works for a list by acting diagonally, with just one orbit of the whole list under $C^\times$.

% New argument. Enumerate the faithful permutation labels, with no request
% outside the problem. Retain one unit and sift the successful differences.
% PP Pseudo-Proofs/2_groups/1_presentations.md#2_groups/1_presentations::lem::sift
% PP Pseudo-Proofs/5_positions/2_lifts.md#5_positions/2_lifts::lem::unit_test
% PP Pseudo-Proofs/3_algebra/1_fields.md#3_algebra/1_fields::lem::module_isomorphism
% PP Pseudo-Proofs/5_positions/4_ordinary.md#5_positions/4_ordinary::lem::elementary_span
\begin{proposition}\label{prop:elementary-span}
A deterministic algorithm solves the single-subspace problem without requests in time
\begin{equation}\label{eq:elementary-span}
                    t!\,N^{O(1)}\Le 2^{O(t\log(t+2))}N^{O(1)}.
\end{equation}
The output length is polynomial in $N$ with an absolute exponent.
\end{proposition}

\begin{proof}
Reject unequal ranks. For two zero subspaces return compressed generators of $H$ with the identity permutation and identity correction. This also covers $V=0$ with its unique identity map. Build a stabilizer chain on the $t$ letters. Enumerate the permutations in a fixed order, discarding those outside $H$ by sifting. For each retained $h$ evaluate a membership program in the supplied generator matrices as in Lemma~\ref{lem:presentations-sift}. It gives a lift of $h$, and the scalar ambiguity has no effect on $U\rho(h)$. Use Proposition~\ref{prop:unit-test} with $X=V$ and $W=F$ to compare $U\rho(h)$ with $U'$. This returns a correcting unit whenever the comparison succeeds. For the trivial group one test at the identity suffices, also on zero letters.

If no comparison succeeds, the answer is empty. Otherwise keep the first successful $h_0$ and its unit. For each success $h$, sift $hh_0^{-1}$ into a generating list, adjoining it only when it enlarges the group. By \eqref{eq:unit-orbit} the successful differences lie in the source stabilizer, and every member of that stabilizer occurs as a difference because its product with $h_0$ is a success. Compression therefore returns the full subgroup. The unit for $h_0$ is a single matrix and the permutation part satisfies \eqref{eq:reply-size}. Enumeration can be performed with polynomial work between successive permutations, and all operations for a retained element have polynomial cost in $N$ by Chapters~\ref{ch:graph-reduction} and~\ref{ch:algebras}. This proves \eqref{eq:elementary-span}, including recovery and compression.
\end{proof}

We have reached a useful separation between a mathematical answer and the time spent finding it. Whether the group of successful differences is generated by two permutations or by a long search through $S_t$, the next calculation receives one coset and one matrix. In particular the list of permutations examined in \eqref{eq:elementary-span} need never appear as a list of recursive calls.

The next part takes up vector transport for the groups coming from permutation actions. We shall use the same output specification with either of two local time allowances,
\begin{equation}\label{eq:two-local-rates}
          2^{O(t\log(t+2))}N^{O(1)}
                     \qquad\text{and}\qquad
          2^{O(t)}N^{O(1)} .
\end{equation}
Proposition~\ref{prop:elementary-span} supplies the first. The second requires a further argument in Part~V. The distinction already matters at $t=d$. The elementary search can visit all $d!$ permutations in a single call. In that case even a bound of one on the number of calls would leave the factorial in the running time.

For either rate in \eqref{eq:two-local-rates} the immediate question is how to reach a problem on few letters while keeping the coefficient space, the rank of the subspace and the number of calls under control. That question begins with the affine action on one elementary abelian section.
\fi
\fi

\ifparttwo\else
\ifoutline\else\addtocontents{toc}{\protect\NextContentsPage}\fi
\part{The structure of an intersection}\label{part:structure}
\chapter{Vector transport from permutation actions}\label{ch:vector-transport}
\ifoutline\else
In comparing two families of permutations we often know that their images meet in a quotient. Does a given match there lift to one in the original group? On an elementary abelian layer the question becomes an equation with a translation term. We reduce this equation to linear comparisons, following the permutation action closely enough to bound the number of letters in each local subspace problem. We shall isolate one task, linear transport on a simple module, whose cost we can reduce without changing the rest of the argument.
\fi

\section{Affine equations}\label{sec:affine-equations}
\ifoutline\else
Suppose that two permutations have already been made to agree on a quotient. To bring their lifts into agreement we have to remove a discrepancy. On an elementary abelian section the discrepancy is a vector, and changing the lifts both moves this vector linearly and adds a second vector. Even a very small action exhibits the two effects. On $\F_3$ the maps $z\mapsto-z$ and $z\mapsto z+1$ generate six permutations. The image of zero records the translation, yet its value on a product depends on the sign of the second permutation. Once we have decided where zero must go, there is still a choice of sign. We need to keep the whole set of choices for the next section.

% PP Pseudo-Proofs/7_vectors/1_slots.md#7_vectors/1_slots::def::transport_data
\begin{definition}\label{def:relative-vector}
Fix a permutation quotient $G\in\widehat\Gamma_d$ and a section $H$ of $G$. In \emph{relative vector transport} we are given the action of Definition~\ref{def:solvable-data} on a finite vector space $V$ and two vectors $x,y$. We seek all $g\in H$ with $x^g=y$. We may submit short requests over $G$ as in \eqref{eq:short-wreath}. We return the empty set or a right coset of the stabilizer of $x$ in $H$.
\end{definition}

We use $N$ for the explicit size, including the characteristic $p$ by value, and the scales of \eqref{eq:cost-scales}. We shall allow either of the two costs in \eqref{eq:two-local-rates} for the single-subspace problem of Definition~\ref{def:subspace-task}. Fix one of
\begin{equation}\label{eq:local-choice}
                  L(t)=t\log(t+2),\qquad L(t)=t .
\end{equation}
Assume a deterministic algorithm taking $2^{O(L(t))}N^{O(1)}$ bit operations on $t$ letters, with the output specified there and with no short requests of its own. Proposition~\ref{prop:elementary-span} makes the first choice available already. An invocation on $O(d)$ letters costs $2^{O(L(d))}N^{O(1)}$. We shall arrange that changing the choice affects only the work in \eqref{eq:work-requests}. In particular, a list of possible images inside this invocation must be combined into a coset before we undertake further transport.

% PP Pseudo-Proofs/3_algebra/4_affine.md#3_algebra/4_affine::def::affine_action
Write $\bar g$ for the linear part of the action. With the convention of \eqref{eq:affine-action}, a change of origin from zero to $x$ replaces $f$ by $g\mapsto x\bar g+f(g)-x$. Thus it suffices to solve
\begin{equation}\label{eq:affine-target}
             f(g)=w,\qquad f(gh)=f(g)\bar h+f(h),
\end{equation}
where $w=y-x$ and we use $f$ for the new cocycle. The linear part acts on row vectors throughout. Evaluating the matrices in \eqref{eq:affine-linear} determines the cocycle from its values on generators.

\begin{definition}\label{def:principal}
A cocycle is \emph{principal} if there is a vector $v$ such that
\begin{equation}\label{eq:principal}
                         f(g)=v\bar g-v\qquad(g\in H).
\end{equation}
The \emph{class} of a cocycle is its residue in the space of cocycles modulo the subspace of principal cocycles. Submodules and simple quotients refer to the linear part.
\end{definition}

The existence of a fixed point for the affine action is equivalent to principality. Indeed, the point is $-v$, and linear equations on the generators find such a $v$ whenever one exists. The problem then asks for all linear maps in the given action taking $v$ to $v+w$. A second simplification applies even when there is no fixed point. It is most effective after we have reduced the dimension by the following invariant-subspace argument, as in \citet{LM11}.

% PP Pseudo-Proofs/3_algebra/4_affine.md#3_algebra/4_affine::lem::simple_quotients
\Needspace{6\baselineskip}
\begin{lemma}\label{lem:affine-descent}
An affine problem reduces to a succession of equations \eqref{eq:affine-target} on simple modules over the prime field. Their dimensions sum to at most the original dimension over that field. The acting groups form a descending chain of subgroups, allowing equality.
\end{lemma}
\begin{proof}
Restrict scalars to $\F_p$. In dimension zero the answer is immediate. Otherwise use Proposition~\ref{prop:module-factors} to find an invariant subspace $W$ with $V/W$ simple. Solve the equation modulo $W$. An empty answer ends the calculation. For a nonempty answer $Sh$, the subgroup $S$ stabilizes zero in the quotient and $f(h)\equiv w\bmod W$. For $s\in S$ we have
\begin{equation}\label{eq:affine-descent}
                  f(sh)=w\quad\Longleftrightarrow\quad
                  f(s)=(w-f(h))\bar h^{-1}.
\end{equation}
Both sides of the last equality lie in $W$. We therefore solve a single equation on $W$ with group $S$ and multiply its answer by $h$ on the right. Recompute a simple quotient for this smaller group, since the old factors may have split upon restriction. The dimension paid at each stage is exactly the dimension removed from the space still to be treated.
\end{proof}

% PP Pseudo-Proofs/3_algebra/4_affine.md#3_algebra/4_affine::lem::translation_kernel
\begin{lemma}\label{lem:translation-kernel}
Let $V$ be simple over $\F_p$ and let $J\trianglelefteq H$ act trivially on $V$ under the linear part. Either $f(J)=0$ and the affine action descends to $H/J$, or $f(J)=V$ and the full answer can be computed in polynomial time by additive corrections.
\end{lemma}
\begin{proof}
The cocycle law makes $f|_J$ an additive homomorphism. Since $f(g^{-1})=-f(g)\bar g^{-1}$, it also gives
\begin{equation*}
       f(g^{-1}jg)=-f(g)\bar g^{-1}\bar j\bar g+f(j)\bar g+f(g)
                  =f(j)\bar g\qquad(j\in J).
\end{equation*}
The image is consequently invariant. Working over the prime field ensures that an additive subgroup is a subspace. Simplicity gives the two alternatives, and in the first the result on $H/J$ lifts with all of $J$.

In the second case take $j_w\in J$ with $f(j_w)=w$. For each generator $g$ of $H$ take $j_g\in J$ with $f(j_g)=-f(g)$. The corrected generators $gj_g$ fix zero and still generate modulo $J$. Together with $\ker(f|_J)$ they generate the full stabilizer of zero, since the latter subgroup is its kernel on passage to $H/J$. Right multiplication by $j_w$ gives the requested coset. Lemma~\ref{lem:scalar-preimage} supplies the kernel and all the preimages used here.
\end{proof}

In the example over $\F_3$, the translations give the second alternative. If every element with trivial linear part also has zero translation, we can pass to the faithful linear image. There remain two distinct questions. How do we solve ordinary linear transport for a group with large nonabelian factors? And when the affine action has no fixed point, where can we see the obstruction to \eqref{eq:principal}? We take up the linear problem first.
\fi

\section{Chief factors and tensor coordinates}\label{sec:chief-factors-and-tensor-coordinates}
\ifoutline\else
In a permutation representation one can follow a single point. A vector in an irreducible representation may have no distinguished coordinate at all. We can nevertheless follow a normal subgroup. Its action spans an algebra on the space, and the center of this algebra detects a system of summands. If there is no such splitting, the successive centralizers of the algebras provide a different kind of coordinate, a tensor factor for each change of algebra.

We start with a simple module over $\F_p$. It is faithful over the algebra spanned by the group. The radical annihilates the module and hence is zero. In \eqref{eq:wedderburn} precisely one matrix block can act, by simplicity, and there can be no further block, by faithfulness. Its endomorphism field $E$ gives coordinates in which the algebra is the full matrix algebra over $E$. The module is now absolutely simple, since the matrix units still span the full algebra after extension of scalars. This first change, available by Proposition~\ref{prop:algebra-cost}, is a change of coordinates on the same additive group. Later we shall actually extend scalars.

% PP Pseudo-Proofs/7_vectors/1_slots.md#7_vectors/1_slots::def::chief_algebras
\begin{definition}\label{def:chief-algebras}
Let $\rho$ be an absolutely simple linear action of $H$ on an $m$-dimensional space $V$ over $E$. To a chief series as in Definition~\ref{def:chief} associate the \emph{chief algebras}
\begin{equation}\label{eq:chief-algebras}
  1=N_0<\cdots<N_c=H,\qquad M_i=N_i/N_{i-1},\qquad
  A_i=\operatorname{span}_E\rho(N_i)\subseteq\End_E(V).
\end{equation}
Call the action \emph{homogeneous} for this series if $Z(A_i)=E$ for all $i$, viewing $E$ as scalars.
\end{definition}

% PP Pseudo-Proofs/7_vectors/1_slots.md#7_vectors/1_slots::lem::chief_split
\begin{lemma}\label{lem:chief-split}
The $A_i$ are semisimple, with $A_0=E$ and $A_c=\End_E(V)$. If the action is inhomogeneous, for some $z\Ge2$ transport reduces to at most $z^2$ absolutely simple problems of dimension $m/z$, over a field of degree at most $z$ over $E$, and one compatible table.
\end{lemma}
\begin{proof}
For each $N_i$ of \eqref{eq:chief-algebras} take a simple submodule of the restriction. Its translates are simple $N_i$-modules by normality. Their sum is nonzero and $H$-invariant, so equals $V$. Thus the restriction is semisimple, and $\rad A_i$ annihilates its faithful module $V$. This proves semisimplicity. At the final term absolute simplicity gives the full matrix algebra, since a larger endomorphism field would split upon scalar extension. Compute the series by Proposition~\ref{prop:quotient-algorithms} and the algebras by closure under multiplication by generators.

Choose the first $i$ for which $z=\dim_E Z(A_i)>1$. The center is a product of fields. Its primitive idempotents form one $H$-orbit, for the image of any orbit sum is an invariant subspace. Hence there are, say, $t$ isomorphic fields of the same degree $e$ and $z=te$. Take one of them as $D$. Each factor splits into $e$ copies of $D$ over $D$, since its $e$ conjugate roots are distinct and belong to $D$. This accounts also for a split invisible over $E$, when $t=1$. Compute the primitive central idempotents again over $D$ to obtain
\begin{equation}\label{eq:central-pieces}
                V_D=\bigoplus_{\lambda\in\Lambda}V_\lambda,\qquad
                |\Lambda|=z,\qquad \dim_D V_\lambda=m/z .
\end{equation}
Indeed, absolute simplicity gives transitivity again and thus equality of dimensions. Each $V_\lambda$ is absolutely simple for its stabilizer $H_\lambda$. Over an algebraic closure a nonzero proper submodule $U$ would give one in every summand, by taking $U\rho(g)$ in $V_{\lambda^g}$. This is well defined, since $\lambda^g=\lambda^{g'}$ implies $gg'^{-1}\in H_\lambda$. The direct sum of all these submodules would violate absolute simplicity of the original module.

Write $x_\lambda,y_\lambda$ for the components of the given vectors. A transporter $t_{\lambda\mu}$ of $\lambda$ to $\mu$ identifies the entry in row $\lambda$, column $\mu$ with the right translate by $t_{\lambda\mu}$ of
\begin{equation*}
        \{k\in H_\lambda:x_\lambda\rho(k)=y_\mu\rho(t_{\lambda\mu})^{-1}\}.
\end{equation*}
Compute this set recursively. Entries come from actual transport on pairs consisting of a summand and a vector in it, so they satisfy the compatibility laws of Chapter~\ref{ch:tables}. Submit this one table on $z$ rows in the current group. Proposition~\ref{prop:short-tables} will convert it to short requests when needed. Equality in every summand of \eqref{eq:central-pieces} is equivalent to equality in $V_D$, and scalar extension is injective on the original vectors. This proves exactness over $E$.
\end{proof}

% PP Pseudo-Proofs/7_vectors/1_slots.md#7_vectors/1_slots::cor::split_cost
If we split again, we choose the series for the current stabilizer. The number of nodes from an initial space of dimension $m$ is at most $2m^3$, since the sum of the cubes of the child dimensions is at most $z^2(m/z)^3\Le m^3/2$. Moreover, at a split the degree of the current field over $\F_p$ increases by a factor at most $z$ while the dimension falls by exactly $z$. Their product never increases. There is just one combining table on the $z$ summands at this node. Its $z^2$ comparisons have already been counted among the child nodes. We postpone the cost of solving this table until we know how many rows occur at a leaf. It remains to supply the answers at the homogeneous leaves.

% PP Pseudo-Proofs/7_vectors/1_slots.md#7_vectors/1_slots::lem::tensor_factors
\begin{lemma}\label{lem:chief-tensor}
At a homogeneous leaf put $B_i=C_{A_i}(A_{i-1})$. There are computable identifications
\begin{equation}\label{eq:chief-tensor}
       A_i=A_{i-1}\otimes_E B_i,\qquad B_i=\End_E(X_i),\qquad
       V=\bigotimes_i X_i,\qquad \prod_i d_i=m ,
\end{equation}
where $d_i=\dim_E X_i$. There are projective actions $[P_i(g)]$ on the $X_i$ with
\begin{equation}\label{eq:chief-projective}
                      [\rho(g)]=\Bigl[\bigotimes_i P_i(g)\Bigr].
\end{equation}
Here brackets denote a map up to multiplication by a nonzero scalar.
\end{lemma}
\begin{proof}
Each $A_i$ is a full matrix algebra over $E$ by semisimplicity and its center. Apply Corollary~\ref{cor:matrix-list} to a basis of $A_i$ acting on $V$ to find a simple submodule $Y_i$. We start with a line $Y_0$ and end with $Y_c=V$. The restriction of $Y_i$ to $A_{i-1}$ consists of copies of its natural module $Y_{i-1}$. Put
\begin{equation*}
        X_i=\Hom_{A_{i-1}}(Y_{i-1},Y_i),\qquad
        Y_{i-1}\otimes_E X_i\longrightarrow Y_i,\quad y\otimes f\longmapsto f(y).
\end{equation*}
The map is an isomorphism. In a decomposition into copies the coordinate inclusions form a basis of the Hom space, since the endomorphisms of one copy are the scalars. The centralizer on $Y_i$ consists precisely of matrices on this multiplicity space. As $A_i$ acts on $Y_i$ by all matrices, multiplication gives the algebra isomorphism in \eqref{eq:chief-tensor}. Iterate evaluation to obtain the asserted tensor coordinates and the product of dimensions.

Conjugation by $H$ normalizes $A_i$ and $A_{i-1}$, hence also $B_i$. By the matrix-unit argument giving \eqref{eq:normalizer-tensor}, the automorphism on $B_i$ is induced by an invertible intertwiner on $X_i$, unique up to scalar. Solve the intertwining equations on the generators. Uniqueness gives a projective action. Its tensor product acts on every $B_i$ by the same conjugation as $\rho(g)$. Together the $B_i$ generate the full matrix algebra on $V$, which gives \eqref{eq:chief-projective}.
\end{proof}

The brackets have a particular purpose here. Conjugation sees a scalar as the identity, so the factors can be described projectively even when there is no preferred linear action on any one of them. For vector equality we keep $\rho(g)$, which fixes the overall scalar once the factor lifts have been chosen.

% PP Pseudo-Proofs/7_vectors/1_slots.md#7_vectors/1_slots::lem::projective_section
\begin{lemma}\label{lem:projective-chief}
Suppose $d_i>1$. Then $M_i$ embeds projectively on $X_i$, its lifts span $B_i$ and $H$ acts by conjugation on $M_i$. For nonabelian $M_i$ the projective action factors through $H/C_H(M_i)$ and $d_i^2\Le |M_i|$. If $M_i$ is elementary abelian of exponent $r$, the scalar commutators give a nondegenerate alternating bicharacter and
\begin{equation}\label{eq:abelian-chief-size}
                     r\ne p,\qquad r\mid |E|-1,\qquad |M_i|=d_i^2 .
\end{equation}
\end{lemma}
\begin{proof}
For $x\in N_i$ the automorphism of $A_{i-1}$ by $\rho(x)$ is inner. Cancelling a matrix that implements it gives
\begin{equation*}
          \rho(x)=a_x b_x,\qquad a_x\in A_{i-1}^{\times},\quad b_x\in B_i^\times ,
\end{equation*}
with uniqueness up to reciprocal scalars. The $b_x$ must span $B_i$, since the products span $A_i$ in \eqref{eq:chief-tensor}. Commutation of the two algebras makes $x\mapsto[b_x]$ a homomorphism. It kills $N_{i-1}$ and respects conjugation by $H$. Its kernel on $M_i$ is therefore trivial by minimal normality, as a scalar span is impossible for $d_i>1$.

In the nonabelian case, an element centralizing the section conjugates each lift into a scalar multiple of itself. These multipliers depend only on the classes in $M_i$ and are multiplicative, so give a character of a perfect group. They all equal one. The lifts span $B_i$, so the element acts projectively trivially. One lift per class suffices for the span, giving the dimension bound.

For the elementary abelian case write $c(x,y)$ for the commutator of two lifts, now indexing them by $M_i$. This is scalar, independent of the lifts and multiplicative in each variable, since the commutators are central. It is alternating. A lift in the radical commutes with the entire span and is scalar, whence its class is the identity. Some commutator is thus a nonidentity $r$th root of unity in $E$, giving the first two assertions of \eqref{eq:abelian-chief-size}. Suppose the lifts are dependent and take a nonzero relation with the fewest terms. Since each lift is invertible, there are at least two terms, say those indexed by $x,y$. Choose $z$ with $c(x,z)\ne c(y,z)$. Conjugate by a lift of $z$ and subtract $c(x,z)$ times the relation. The $x$-term disappears and the $y$-term remains, contradicting minimality. Thus the lifts are a basis, proving the order formula.
\end{proof}

% PP Pseudo-Proofs/7_vectors/1_slots.md#7_vectors/1_slots::prop::simple_slots
\begin{proposition}\label{prop:simple-slots}
For a nonabelian $M_i=T_1\times\cdots\times T_k$ with $T_j\simeq T$ and $d_i>1$ one can construct
\begin{equation}\label{eq:simple-slots}
                 X_i=\bigotimes_{j=1}^k X_{ij},\qquad
                 2\Le\dim_E X_{ij}\Le\sqrt{|T|}.
\end{equation}
The group $H$ permutes the positions of this product transitively. After fixed identifications, all transitions on these positions are given projectively by a single group of order at most $2^{2\eta_d}$. Over all such chief factors there are at most $\log m$ positions.
\end{proposition}
\begin{proof}
Lifts of distinct simple factors commute as matrices. Indeed, for a fixed lift from one factor the scalar commutators on another form a character, necessarily trivial by perfectness. Write $B_{ij}$ for the span of lifts of $T_j$. These commuting unital algebras generate $B_i$ by Lemma~\ref{lem:projective-chief}. The radical of one, multiplied by the other algebras and spanned, gives a nilpotent ideal of $B_i$. It is zero and contains the original radical. The center of each $B_{ij}$ is scalar, since it commutes with all the generating algebras. Thus each is a full matrix algebra over $E$. Their tensor product is simple and maps onto $B_i$ by multiplication, so is isomorphic to $B_i$. Its natural module gives \eqref{eq:simple-slots}. Faithfulness in the projective group excludes dimension one, and $|T|$ lifts suffice to span a matrix algebra. Multiplication of dimensions in \eqref{eq:chief-tensor} bounds the number of positions.

For the construction, decompose $M_i$ itself into simple factors by Proposition~\ref{prop:quotient-algorithms}. Compute the action algebra of the preimage of $T_j$ in $N_i$. For a representative $x$ of a class in $T_j$, the span from $N_{i-1}x$ is $A_{i-1}a_x b_x=A_{i-1}b_x$. Consequently the algebra of the preimage is $A_{i-1}\otimes B_{ij}$, and centralizing $A_{i-1}$ in it gives $B_{ij}$. Closure on generators computes this span without listing the classes in $T_j$. For $X_{ij}$ take a minimal nonzero common invariant subspace of the basis matrices of $B_{ij}$ on $X_i$ by Corollary~\ref{cor:matrix-list}. These matrices need not be invertible. The resulting tensor product and $X_i$ are simple $B_i$-modules. Find an isomorphism by Proposition~\ref{prop:algebra-cost}.

An orbit product of factors is normal in $H/N_{i-1}$, so there is only one orbit. Choose transporters from the first position to all others and use their conjugations to identify the matrix algebras. On the natural spaces this determines maps up to scalars. With these identifications any transition comes from the stabilizer of the first position. An element acting trivially on $T_1$ acts projectively trivially there by the same character argument as in Lemma~\ref{lem:projective-chief}. The transition group is therefore an image of a subgroup of $\Aut(T)$ and has order at most $|T|^2\Le2^{2\eta_d}$ by \eqref{eq:automorphism-order} and \eqref{eq:factor-parameters}. Its generators are obtained by intertwining. When its order permits listing, close them under multiplication up to scalar. On a large alternating group use the generator description and its natural letters. Conjugation on the generating matrix algebras verifies the resulting tensor permutation up to a single scalar.
\end{proof}

Call the individual positions in \eqref{eq:simple-slots} \emph{slots}. The elementary abelian layers call for a different treatment. Their projective lifts need not commute, even on a group of order four. Over a field of odd characteristic the diagonal matrix with entries $1,-1$ and the matrix interchanging the two coordinates anticommute. Their classes commute. The following construction cancels all scalar commutators at once. The use of an isotropic space in a tensor power is related to the construction of \citet{GNW21}.

% PP Pseudo-Proofs/7_vectors/1_slots.md#7_vectors/1_slots::lem::isotropic_plane
\begin{lemma}\label{lem:isotropic-lines}
For $E=\F_q$ and an elementary abelian $M_i$ of exponent $r$ with $d_i>1$, the projective action on $X_i^{\otimes4}$ permutes a computable direct sum of lines spanning the space over $\F_{q^r}$.
\end{lemma}
\begin{proof}
Write $M=M_i$ additively and choose lifts $B_x$ on $X_i$ for $x\in M$. Choose $\alpha,\beta\in\F_r$ with $\alpha^2+\beta^2=-1$. For odd $r$ the squares and $-1$ minus the squares both have $(r+1)/2$ elements and must intersect. For $r=2$ take $1,0$. In $M^4$ form the invariant subspace
\begin{equation}\label{eq:isotropic-four}
         D=\{(x,y,\alpha x+\beta y,-\beta x+\alpha y):x,y\in M\}.
\end{equation}
For $z\in D$ put $B(z)=\bigotimes_{\nu=1}^4 B_{z_\nu}$. The commutator of two such tensors is the product of the four values of the bicharacter in Lemma~\ref{lem:projective-chief}. For the tuples beginning in $x,y$ and $x',y'$ the mixed terms occur with exponents $\alpha\beta$ and $-\alpha\beta$ and cancel. The product is
\begin{equation*}
                   \bigl(c(x,x')c(y,y')\bigr)^{1+\alpha^2+\beta^2}=1 ,
\end{equation*}
where the exponents are read modulo $r$. The matrices commute and are linearly independent, being members of the tensor basis formed from the $B_x$.

Each $B(z)$ has $r$th power a nonzero scalar in $E$. By \eqref{eq:abelian-chief-size}, $r\mid q-1$, so the sum $1+q+\cdots+q^{r-1}$ is divisible by $r$. In the cyclic group $\F_{q^r}^\times$ the $r$th powers therefore contain $E^\times$. The polynomials $t^r-a$ for $a\in E^\times$ split with distinct roots there, since all $r$th roots of unity already lie in $E$ and $r\ne p$. In a simultaneous eigenbasis our commuting matrices now span a diagonal algebra of dimension
\begin{equation*}
                       |D|=|M|^2=d_i^4=\dim_E X_i^{\otimes4}.
\end{equation*}
It is the full diagonal algebra. Two equal joint eigenvalue lists would force two diagonal entries to agree throughout that algebra. Thus each joint eigenspace is a line. Conjugation by $H$ preserves \eqref{eq:isotropic-four} and permutes the $B(z)$ up to scalars, so it permutes the lines.

We can enumerate $M$ since its order is $d_i^2$, choose representatives, and obtain the lifts by the intertwining calculation of Lemma~\ref{lem:chief-tensor}. Factor the separable polynomials and successively split eigenspaces by kernels, using Proposition~\ref{prop:algebra-cost}. The search for $\alpha,\beta$ also takes polynomial time since $r$ divides $d_i$.
\end{proof}

% PP Pseudo-Proofs/7_vectors/1_slots.md#7_vectors/1_slots::lem::common_field
One field suffices for every layer in the leaf. The least common multiple of the prime exponents of the contributing elementary abelian layers divides $\prod_i d_i=m$ by \eqref{eq:abelian-chief-size}. Use the extension of this degree, taking degree one for an empty list. It contains every field in Lemma~\ref{lem:isotropic-lines}. We may now take the fourth tensor power of the whole module, rearrange the four copies of each factor together and use permuted lines for the elementary abelian layers. The nonabelian slots remain. Among them an alternating group may have many more elements than we could afford to list, even on a space of quite modest dimension.
\fi

\section{Alternating representations}\label{sec:alternating-representations}
\ifoutline\else
Consider first the natural permutation space on $j$ letters. To read one entry of a vector we single out one letter. The permutations of all other letters leave the corresponding functional fixed. Reading the entries in turn separates vectors. For an arbitrary simple projective representation there need be no such list of single letters. We shall retain a set of letters instead, and show that the cost of recording the set and the cost of permuting its members can both be related to the dimension. For the latter cost we count letters, since the whole purpose is to avoid listing their permutations.

% PP Pseudo-Proofs/7_vectors/2_alternating.md#7_vectors/2_alternating::prop::short
\begin{proposition}\label{prop:alternating-line}
Let $X$ be an absolutely simple projective $A_j$-module of dimension $h\Ge2$ over a finite field, where $j\Ge7$. One can find an integer $u$ and a line in the dual invariant under the alternating group on the complement of a prescribed $u$-set, with
\begin{equation}\label{eq:alternating-letters}
       0\Le u\Le j,\qquad u=j\ \text{or}\ j-u\Ge5,\qquad
       u+\log\binom ju\Le32\log h .
\end{equation}
The calculation takes polynomial time in $j$ and the explicit generator and field data.
\end{proposition}
\begin{proof}
For $j<15$ retain all the letters and take any line. In the other cases put $k=\lfloor j/5\rfloor\Ge3$. For existence work on the dual over an algebraic closure. Choose $k$ disjoint ordered blocks of five letters. On each block take a cycle $\sigma_i$ of odd prime order $\ell$ different from the characteristic and an involution $\tau_i$ inverting it. In the numbering of a block we can take
\begin{equation*}
  (\sigma_i,\tau_i)=
  \begin{cases}
    \bigl((1\,2\,3\,4\,5),(2\,5)(3\,4)\bigr),&p\ne5,\\
    \bigl((1\,2\,3),(2\,3)(4\,5)\bigr),&p=5.
  \end{cases}
\end{equation*}
Lifts of $A_5$ on a block commute as matrices with any lift of an even permutation supported off it. For a fixed outside lift the scalar commutators give a character of $A_5$, as in Proposition~\ref{prop:simple-slots}. This explains the use of five letters even in the case of a three-cycle.

We shall distinguish the eigenvalue one. Rescaling a lift can move that eigenvalue, and we need a normalization preserved when the blocks move. If $U,R$ lift $\sigma_i,\tau_i$, then for some nonzero $c,q$,
\begin{equation*}
                 U^\ell=cI,\qquad R^{-1}UR=qU^{-1},\qquad q^\ell=c^2 .
\end{equation*}
The last identity follows by taking $\ell$th powers. Set $z=q^{(\ell-1)/2}/c$. Then $z^2q=1$ and $z^\ell c=1$. Hence the lift $D_i=zU$ satisfies
\begin{equation}\label{eq:normalized-cycle}
                  D_i^\ell=I,\qquad R^{-1}D_iR=D_i^{-1}.
\end{equation}
It is unique, since any further multiplier has square and $\ell$th power one. The choice of scalar on $R$ is immaterial. Even permutations of the ordered blocks therefore conjugate the $D_i$ to one another exactly.

The commuting $D_i$ are diagonalizable since $t^\ell-1$ has simple roots. Call the list of eigenvalues on a joint eigenspace its weight, with support the indices at which the eigenvalue differs from one. Choose a weight occurring with maximal support size $a$. Even block permutations are transitive on the $a$-subsets. Indeed an odd transporter can be corrected by a transposition in the target set or its complement, as $k\Ge3$. For each such support the $\tau_i$ invert its entries independently by \eqref{eq:normalized-cycle}. A nonidentity root of odd order differs from its inverse. Distinct weights belong to different summands, so
\begin{equation}\label{eq:weight-count}
                              h\Ge2^a\binom ka .
\end{equation}

If $a=k$ take $u=j$, since $j\Le5a+4\Le9\log h$. Suppose $a<k$ and retain the union $B$ of the $a$ blocks, of size $u=5a$. Prescribe the chosen eigenvalues \emph{only on these blocks}, and call the resulting nonzero space $W$. The alternating group on the complement preserves $W$ by commutation. Every unused $D_i$ acts on $W$ as the identity, since otherwise the joint decomposition inside $W$ would exhibit a larger support. Thus the projective action on $W$ of the complementary alternating group has a nonidentity cycle in its kernel. At least five letters remain. Simplicity implies the entire complementary group acts by scalars on $W$, so every line in $W$ is invariant. In particular $a=0$ would give an invariant line for the whole group, impossible by absolute simplicity of the dual and $h\Ge2$.

For $1\Le a<k$ we have $j<5(k+1)\Le10k$. Comparing the factors $(k-i)/(a-i)$ with $k/a$ gives $\binom ka\Ge(k/a)^a$. Using $u!\Ge(u/\mathrm e)^u$ in the other direction yields
\begin{equation*}
\begin{aligned}
  u+\log\binom ju
       &\Le 5a\bigl(1+\log(\mathrm e j/(5a))\bigr)\\
       &\Le 5a\bigl(1+\log(2\mathrm e)\bigr)+5\log\binom ka
        \Le 18\log h ,
\end{aligned}
\end{equation*}
where the last bound uses \eqref{eq:weight-count}. This proves \eqref{eq:alternating-letters} in all cases over the algebraic closure. Transitivity lets us specify the retained set in advance for a given size.

It remains to find a line over the given field. We need neither the weights nor an extension field for this purpose. Try the admissible sizes $u$, using any line for an empty complement. Otherwise for every three-cycle $s$ on the complement choose an even permutation $t$ inverting $s$ there, a transposition in its support times a transposition of two further letters. Then
\begin{equation}\label{eq:cycle-commutator}
                           s^{-1}t^{-1}st=s^{-2}=s .
\end{equation}
Evaluate lifts of $s,t$ on the dual by Lemma~\ref{lem:presentations-sift}. Their matrix commutator is independent of both scalar choices and fixes every vector on every invariant line, since the two operators restrict to scalars there. Conversely a common nonzero fixed vector of these commutators spans an invariant line by generation by three-cycles. Stack the fixed-vector equations. Their rank does not change on extending the field, so existence over the algebraic closure gives a solution over the given field. There are at most $j+1$ choices of size and at most $j^3$ cycles per test. Minimize the integer $2^u\binom ju$ over successful tests to obtain the asserted bound without numerical logarithms.
\end{proof}

Two permutations carrying $B$ to the same set may move a chosen line differently. We can avoid choosing a line by keeping the whole solution space of the fixed-vector equations.

% PP Pseudo-Proofs/7_vectors/2_alternating.md#7_vectors/2_alternating::cor::quotients
\begin{lemma}\label{lem:alternating-coordinates}
Suppose the projective action extends to $A_j\Le J\Le S_j$. For $u$ as above there are surjections $\pi_B:X\to W_B$ indexed by the $u$-subsets with joint kernel zero. Their kernels are transported by $J$. The projective action of $J_B$ on $W_B$ factors through its permutation on $B$ together with at most one sign on the complement. The maps can be found by linear algebra on at most $h^{32}$ labels.
\end{lemma}
\begin{proof}
Let $W_B^*\subseteq X^*$ be the common fixed space of the commutator lifts in \eqref{eq:cycle-commutator} on the complement of $B$, or $X^*$ if the complement is empty. By Proposition~\ref{prop:alternating-line} it is nonzero. Its nonzero vectors are precisely those spanning lines invariant under the complementary alternating group. This description is independent of the lifts and inverters. Hence each $g\in J$ carries $W_B^*$ to $W_{B^g}^*$.

Their sum is nonzero and invariant, hence the whole simple dual. Evaluation on $W_B^*$ maps $X$ onto $W_B$ with kernel the annihilator of $W_B^*$. These kernels move with $B$ and intersect trivially. The joint kernel of restriction to $B$ and the complementary sign in $J_B$ is the complementary alternating group. Its generating three-cycles have lifts fixing $W_B^*$ pointwise, so it acts projectively trivially on $W_B$. Rescaling a lift on $X$ by $c$ scales every induced quotient map by $c$. By \eqref{eq:alternating-letters} we solve at most $h^{32}$ systems.
\end{proof}

There is a limit to what \eqref{eq:alternating-letters} alone can tell us. It controls a product of numbers of labels by a power of $m$. It gives no bound on how many different nonabelian groups have to act at the same time on the spaces behind those labels. For this we return to the permutations from which the vector space arose.
\fi

\section{Two permutation orbits}\label{sec:two-permutation-orbits}
\ifoutline\else
A single elementary abelian section of a permutation group can have a very large endomorphism space. Even so, a simple constituent of that space has a small provenance. One orbit of the original points accounts for a factor of the module, and a second accounts for a factor of the dual. To exploit this observation we first need an estimate about a single transitive action. It concerns simple quotients that can be realized \emph{simultaneously}. Taking one quotient at a time would lose the estimate.

% PP Pseudo-Proofs/7_vectors/4_sources.md#7_vectors/4_sources::def::minimum
Recall from \eqref{eq:min-index} that $\mu(T)$ denotes the least index of a proper subgroup of a nonabelian simple group $T$. It is the least size of a faithful permutation domain for $T$. All products over simple groups in this section count repetitions.

% PP Pseudo-Proofs/2_groups/5_compact.md#2_groups/5_compact::lem::orbit_product
% PP Pseudo-Proofs/7_vectors/4_sources.md#7_vectors/4_sources::lem::transitive
\begin{lemma}\label{lem:transitive-product}
For transitive $R\Le S_a$ and a surjection $\psi:R\to\prod_iT_i$ with nonabelian simple factors,
\begin{equation}\label{eq:transitive-product}
                               \prod_i\mu(T_i)\Le a^2 .
\end{equation}
\end{lemma}
\begin{proof}
Induct on $a$, starting with the empty product when $a=1$. Write $\psi_i$ for the component maps. Every normal subgroup of the product is a subproduct. Indeed a nontrivial coordinate gives a nonidentity commutator with some element in that coordinate alone, and normality then supplies the whole simple factor.

Suppose first that the action is imprimitive. Choose a smallest nonsingleton proper block, of size $b$. Its stabilizer induces a primitive group on it, since a smaller block for the stabilizer would be a block for $R$. Let $D$ be the kernel on the block system. The factors absent from $\psi(D)$ are joint quotients of the transitive block action, contributing at most $(a/b)^2$ by induction. For each block $\Delta$ put $K_\Delta=D_{(\Delta)}$, its pointwise stabilizer in $D$. For a factor present in $\psi(D)$ the groups $\psi_i(K_\Delta)$ are normal in $T_i$ and conjugate as $\Delta$ varies. If all were full, take a left-associated commutator of the $K_\Delta$, using each block once. At each step the image would stay full by perfectness, while the subgroup lies in every kernel used so far by normality in $D$. The final intersection is trivial.

It follows that \emph{any one} block suffices for all the factors present in $\psi(D)$. Their joint map factors through the image of $D$ on it. When nontrivial, this image is transitive, being normal in the primitive group induced by the block stabilizer. Induction gives $b^2$ for the remaining product. Together the two bounds give \eqref{eq:transitive-product}.

Now take $R$ primitive and let $M$ be a minimal normal subgroup. It is transitive. If it is abelian, then it is regular elementary abelian and $\psi$ kills it. A point stabilizer maps onto the full product and acts faithfully and irreducibly on $M$ by conjugation. Indeed a permutation centralizing a regular group and fixing a point fixes every point, and an invariant subspace would be normal in $R$. Each orbit of a nonzero vector spans $M$ and hence is a faithful transitive domain for the stabilizer of size at most $a-1$. Induction applies.

Otherwise write $M=S^u$ for $S$ nonabelian simple and put $Z=C_R(M)$. A nontrivial $Z$ is transitive by primitivity and semiregular by commutation with $M$. Then both are regular and $Z$ is the opposite regular group of $M$, since the centralizer has order $a$. It too is minimal normal, since no proper subgroup of a regular group is transitive. If $u=1$, the quotient by $MZ$ embeds in $\Out(S)$ and is solvable by Lemma~\ref{lem:outer}. Thus $\psi(MZ)$ is the full product. Each of $M,Z$ contributes at most one factor with minimum degree at most $a$.

If $u>1$, every $\psi_i$ kills $M$ and $Z$. A nontrivial image of either would equal $T_i$ and would be isomorphic to its source by minimal normality, which is impossible. The action permuting the $u$ simple factors of $M$ is transitive, and its kernel modulo $MZ$ embeds in the solvable group $\Out(S)^u$. Its image under $\psi$ is consequently a solvable normal subgroup of the product, hence trivial. The map $\psi$ factors through this transitive permutation group of degree $u$. By \eqref{eq:factor-count}, $2^u\Le a$, so $u<a$ and induction finishes the proof.
\end{proof}

% PP Pseudo-Proofs/7_vectors/4_sources.md#7_vectors/4_sources::def::source
\begin{definition}\label{def:permutation-source}
Let $R\Le S_a$, $a\Ge1$, and let $M=A/B$ be elementary abelian, with $A,B$ normal in $R$. Give $M$ its conjugation action. We say a module has a \emph{permutation source on $a$ points} if it is obtained from such an $M$ by restrictions to subgroups, passage to images of the acting group, invariant subspaces, quotients, finite sums of copies, and extension or restriction of scalars. Group actions through images are read on the corresponding lifted subgroups of $R$.
\end{definition}

% PP Pseudo-Proofs/7_vectors/4_sources.md#7_vectors/4_sources::lem::inherit
These changes do not enlarge the set of permutation points. On the last lifted subgroup $K\Le R$, the underlying prime-field module is a subquotient of $M^{\oplus v}|_K$ for some $v$. To see this, lift restrictions through the relevant images, take preimages of subspaces of quotients, and repeat the ambient sum when taking copies. Extension of degree $e$ gives $e$ copies on restriction to the old field, by choosing a field basis. Recognizing a commuting field leaves the additive action unchanged. More explicitly, a space $U$ on which $E$ already commutes with the group is an equivariant quotient of $E\otimes_{\F_p}U$ by $c\otimes u\mapsto cu$. These observations apply successively, including across all the splittings of \eqref{eq:central-pieces}.

% PP Pseudo-Proofs/7_vectors/4_sources.md#7_vectors/4_sources::lem::two
\begin{lemma}\label{lem:two-orbits}
Let $V$ have a permutation source on $a$ points. After a further subgroup restriction and scalar extension, take any simple constituent of the conjugation action on $\End(V)$. If the image on this constituent maps onto a direct product of nonabelian simple groups $T_i$, then
\begin{equation}\label{eq:two-orbits}
                              \prod_i\mu(T_i)\Le a^4 .
\end{equation}
\end{lemma}
\begin{proof}
For the underlying prime-field space the endomorphisms linear over a larger commuting field form an invariant subspace of all endomorphisms. Duals of subquotients are subquotients of duals, and tensoring over a field is exact. Thus the desired constituents come from copies of $M\otimes M^*$, where the dual has the contragredient action. This remains true over a larger field, by extension and the equivariant quotient just described. Equivalently, over an algebraic closure all the embeddings of the commuting field occur as summands by separability.

Use the last lifted subgroup $K$. The group $A$ acts trivially on $M$, since $[A,A]\Le B$. Thus all the actions here factor through $K/(K\cap A)\simeq KA/A$ and extend to $KA$ with exactly the same image. We can now take orbits of a group \emph{containing} $A$. List the orbits of $KA$ as $\Delta_1,\ldots,\Delta_s$ and let $A_j$ consist of the elements of $A$ fixing the first $j$ orbits pointwise. Starting at $A_0=A$ this gives a filtration of $M$ with successive terms
\begin{equation}\label{eq:orbit-section}
       Q_j=(A_{j-1}B/B)/(A_jB/B),\qquad
       A_{j-1}/A_j\longrightarrow Q_j\quad\text{surjectively}.
\end{equation}
The group on the left of the map embeds into $\Sym(\Delta_j)$ by restriction. Conjugation on this image uses only the permutation on $\Delta_j$, so the action on $Q_j$ factors through that one orbit group.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=Ink,
   cell/.style={draw=Ink,line width=.65pt,minimum height=.86cm,inner xsep=8pt},
   act/.style={font=\footnotesize,text=Ink,align=center}]
  \node[cell] (M) at (0,1.95) {$M=A/B$};
  \node[cell,fill=Accent!8] (V) at (3.25,1.95) {$V$};
  \node[cell] (E) at (6.55,1.95) {$\End(V)$};
  \node[cell,fill=Accent!12] (Y) at (10.05,1.95) {$Y$};
  \draw[gi arrow] (M)--node[act,above]{module\\operations}(V);
  \draw[gi arrow] (V)--node[act,above]{tensor with\\the dual}(E);
  \draw[gi arrow] (E)--node[act,above]{simple\\constituent}(Y);
  \node[cell] (Q1) at (3.25,.44) {$Q_i$};
  \node[cell] (Q2) at (3.25,-.88) {$Q_j^*$};
  \node[cell,fill=Accent!8] (term) at (6.55,-.22) {$Q_i\otimes Q_j^*$};
  \foreach \h/\index/\target in {.44/i/Q1,-.88/j/Q2}{
    \draw[gi edge] (0,\h) ellipse (1.03cm and .43cm);
    \foreach \x in {-.64,-.24,.22,.66} \node[gi point] at (\x,\h) {};
    \node[left] at (-1.08,\h) {$\Delta_{\index}$};
    \draw[gi arrow] (1.04,\h)--(\target);}
  \node[act] at (1.81,.69) {section};
  \node[act] at (1.81,-.63) {dual};
  \draw[gi arrow] (Q1.east)--(term.north west);
  \draw[gi arrow] (Q2.east)--(term.south west);
  \draw[gi arrow,dashed] (term.east)-|node[pos=.27,act,below]{subquotient}(Y.south);
\end{tikzpicture}
\space
  \caption{An elementary abelian section and a constituent $Y$ of the conjugation module. The lower row traces one filtration term from each of the two tensor factors.}
  \label{fig:two-orbits}
\end{figure}

Filter the dual in reverse order by annihilators. The quotient of the annihilator of $A_jB/B$ by that of $A_{j-1}B/B$ is the dual $Q_j^*$ of the section in \eqref{eq:orbit-section}. Filter the tensor product first in one variable, then in the other on each successive quotient. Every simple constituent occurs in a term $Q_i\otimes Q_j^*$, allowing the same orbit twice and extending scalars as needed. Figure~\ref{fig:two-orbits} follows one such pair. Hence the acting image is a quotient of a subdirect product of the two transitive orbit groups.

The two projection kernels of that subdirect product commute and are normal. In each simple target at least one has trivial image, since two full images cannot commute in a nonabelian group. Assign the target to a projection through which it factors. Each orbit group maps onto the product of all its assigned targets by the original joint surjectivity. Applying \eqref{eq:transitive-product} twice gives \eqref{eq:two-orbits}.
\end{proof}

The two exponents four have different origins. In \eqref{eq:isotropic-four} we used four copies to make operators commute. In \eqref{eq:two-orbits} we used two orbits and a square bound on each. We apply the latter estimate to the original space $V$, before taking any tensor power. We want many simple factors to act on \emph{one} constituent of $\End(V)$.

% PP Pseudo-Proofs/7_vectors/4_sources.md#7_vectors/4_sources::lem::permutation
We shall use a consequence of the mass estimate. For $R\Le S_u$,
\begin{equation}\label{eq:permutation-log-mu}
                 \sum_{T\in\cT(R)}\log\mu(T)\Le10\max(0,u-1).
\end{equation}
Indeed $\log\mu(T)\Le\tau(T)$ by \eqref{eq:mass-simple}, using $\mu(A_j)=j$ in the alternating case. Apply \eqref{eq:mass-permutation} when $u\Ge2$. This also explains why the multiplicities in \eqref{eq:factor-parameters} must be retained.

% PP Pseudo-Proofs/7_vectors/4_sources.md#7_vectors/4_sources::def::active
\begin{definition}\label{def:active-chief}
At a homogeneous leaf call $M_i=T_i^{r_i}$ an \emph{active nonabelian layer} if $T_i$ is nonabelian simple and $d_i>1$ in \eqref{eq:chief-tensor}. Write $\psi_i:H\to\Aut(M_i)$ for conjugation. Visit these indices in increasing order and form a set $I$ of \emph{selected layers}, initially empty, adding $i$ just when
\begin{equation}\label{eq:select-inner}
                N_i\cap\bigcap_{j\in I}\ker\psi_j\nleq N_{i-1}.
\end{equation}
With $I$ now final, put $\psi=(\psi_i)_{i\in I}$, $J=\psi(H)$ and $u=\sum_{i\in I}r_i$.
\end{definition}

% PP Pseudo-Proofs/7_vectors/4_sources.md#7_vectors/4_sources::lem::selection
\begin{lemma}\label{lem:select-inner}
The product $D=\prod_{i\in I}\Inn(M_i)$ is normal in $J$. The omitted active nonabelian layers satisfy
\begin{equation*}
                       \sum_{i\notin I\ \mathrm{active}}r_i\log\mu(T_i)=O(u).
\end{equation*}
\end{lemma}
\begin{proof}
At a successful test the subgroup on the left of \eqref{eq:select-inner} is normal in $H$ and has nontrivial image on $M_i$, hence the full image. Its elements act trivially on the earlier selected layers by construction, and on all later layers since $N_i\Le N_{j-1}$ for $j>i$. Thus its image under $\psi$ is precisely the one inner group. This proves inclusion of $D$ and normality follows coordinatewise.

For every active nonabelian $i$, the final kernel on $N_i$ lies in $N_{i-1}$. For selected $i$ this follows from the trivial center of $M_i$. For omitted $i$ the kernel has only decreased since the failed test. Consequently
\begin{equation*}
    \psi(N_i)/\psi(N_{i-1})\simeq N_i/\bigl(N_{i-1}(N_i\cap\ker\psi)\bigr)
                  \simeq M_i .
\end{equation*}
Refining the image series therefore counts at least the multiset of all active nonabelian factors. Passage to $J/D$ removes precisely the multiset belonging to the selected layers, even for equal simple types. The kernel of $J/D$ on the $u$ selected slots embeds in a product of outer automorphism groups and is solvable by Lemma~\ref{lem:outer}. The omitted factors must therefore occur in the permutation image on those slots. Apply \eqref{eq:permutation-log-mu}.
\end{proof}

% PP Pseudo-Proofs/7_vectors/4_sources.md#7_vectors/4_sources::thm::cost
\begin{proposition}\label{prop:active-weight}
Suppose the homogeneous leaf has a permutation source on $a$ points. With $T_v$ the simple group of slot $v$ in \eqref{eq:simple-slots}, one has
\begin{equation}\label{eq:active-weight}
       \sum_{i\ \mathrm{active}}r_i\log\mu(T_i)=O(\log(a+2)),\qquad
       \sum_v\log\bigl(2+\log|\Aut(T_v)|\bigr)=O(\log(a+2)),
\end{equation}
where the first sum is over the active nonabelian layers.
\end{proposition}
\begin{proof}
Restrict to $H_*=\psi^{-1}(D)$ and lift this subgroup to the source. Multiply the matrix algebras of all selected slots inside $\End(V)$. Equations \eqref{eq:chief-tensor} and \eqref{eq:simple-slots} identify their tensor product with this subalgebra. The action of $H_*$ on it factors through $D$. Each simple coordinate of $D$ acts faithfully by conjugation on its own matrix algebra and trivially on the others, by Lemma~\ref{lem:projective-chief} and Proposition~\ref{prop:simple-slots}.

Over an algebraic closure choose a nontrivial simple constituent for each of these individual conjugation actions. If all constituents of one action were trivial, a basis adapted to a composition series would make the image unitriangular and hence solvable, contradicting faithfulness. Their external tensor product is a subquotient of the subalgebra just constructed. Indeed, for individual subquotients $U_v/W_v$, tensor the $U_v$ and then divide out the sum of the tensor subspaces with at least one factor $W_v$. The resulting module is simple. Each coordinate spans the full matrix algebra on its chosen simple module, by the semisimple quotient of the action algebra over an algebraically closed field. The independent products span the tensor of these matrix algebras, again a full matrix algebra. The action is faithful since every normal subgroup of $D$ is a subproduct and each factor acts nontrivially.

This gives one constituent with image $D$, so a \emph{single} application of \eqref{eq:two-orbits} gives
\begin{equation*}
                         \sum_{i\in I}r_i\log\mu(T_i)\Le4\log a .
\end{equation*}
The inequality holds also for the empty selection. It bounds $u$ by $O(\log(a+2))$, so Lemma~\ref{lem:select-inner} supplies the first estimate of \eqref{eq:active-weight}. For the second use \eqref{eq:automorphism-order} and \eqref{eq:simple-order} away from $A_j$, $j\Ge7$. For those alternating groups $\mu(A_j)=j$ and $|\Aut(A_j)|=j!$. In both cases a summand of the second sum is $O(\log\mu(T_v))$, as required.
\end{proof}

The estimate has been obtained by following the same permutation points through every operation in Definition~\ref{def:permutation-source}. We do not have to find the constituent used in its proof. The algorithm will work with the slots already constructed, and use the estimate to add up the costs of the small groups appearing in them.
\fi

\section{Two levels of tables}\label{sec:two-levels-of-tables}
\ifoutline\else
We need tables for two reasons. A vector coordinate label can move, and within the coordinate a group can still permute many letters. We first describe the coordinates. For the transport at one coordinate we shall use a table on batches of positions and, inside one batch, a second table on the small supports of Chapter~\ref{ch:tables}. Only after both have been resolved will we submit the entry on the original group.

% PP Pseudo-Proofs/7_vectors/5_entries.md#7_vectors/5_entries::def::oracle
\begin{definition}\label{def:ordinary-kernel}
In \emph{ordinary transport} the acting group $H$ is a section of $G\in\widehat\Gamma_d$. The input is a genuine simple $\F_p H$-module $V$ given by generator matrices and two vectors $x,y\in V$. Assume a permutation source as in Definition~\ref{def:permutation-source} on $a\Le(\mathfrak{q}_d N)^{O(1)}$ points. Return all $g\in H$ with $x\rho(g)=y$ as an empty answer or a compressed right coset on the original cover.

Write $u=\dim_{\F_p}V$. An implementation for a pair $(\mathsf F(d),\nu)$ of \eqref{eq:three-exponents} may ask for matches of compatible tables in sections of $G$. In the order of local work, number of tables and maximum length of one table, the required bounds are
\begin{equation}\label{eq:ordinary-budget}
       \bigl(2^{O(\mathsf F(d))}N^{O(1)},\quad
            (u+2)^{O(1)},\quad(\mathfrak q_d N)^{O(1)}\bigr).
\end{equation}
In addition, each table has at most $(u+2)^{O(1)}$ rows. All constants are uniform for the chosen implementation and the fixed polynomial source bound.
\end{definition}

The source asserts how the module arose. We use it in the proof of the cost estimate and do not require its reconstruction from the matrices. In particular the restriction on composition factors concerns $G$. The cover presenting $G$ can have other factors in its kernel. Its full description counts towards $N$.

\subsection*{The coordinates of a fourth power}

% PP Pseudo-Proofs/7_vectors/3_coordinates.md#7_vectors/3_coordinates::def::leaf
Let $V$ be a homogeneous leaf of dimension $m$, with linear action $\rho$ of $H$. Use the common field of Section~\ref{sec:chief-factors-and-tensor-coordinates}, still writing $V$ for the extended space. At a slot of dimension $h$ and type $T$ take the image $J$ of its stabilizer in $\Aut(T)$, identifying slots within a chief layer by the transporters of Proposition~\ref{prop:simple-slots}. Thus $\Inn(T)\Le J\Le\Aut(T)$, since the simple coordinate itself gives the inner automorphisms. The slot has an absolutely simple projective action of $T$ because the lifts span its full matrix algebra. Its projective stabilizer action factors through $J$.

At every slot of type $A_j$ with $j\Ge7$ apply Lemma~\ref{lem:alternating-coordinates}, using the natural letters of \eqref{eq:letters}. Here $A_j\Le J\Le S_j$ by Lemma~\ref{lem:outer}. Call these slots \emph{compressed}. We apply the same rule in every dimension. A cutoff introduced below will determine how to handle the letters that remain.

% PP Pseudo-Proofs/7_vectors/3_coordinates.md#7_vectors/3_coordinates::lem::labels
\begin{lemma}\label{lem:fourth-coordinates}
One can construct a family of surjections $\pi_\alpha$ giving an injection
\begin{equation}\label{eq:fourth-coordinates}
       V^{\otimes4}\longrightarrow\bigoplus_{\alpha\in\cA}W_\alpha,\qquad
                   z\longmapsto(z\pi_\alpha)_{\alpha\in\cA}.
\end{equation}
There are at most $m^{132}$ labels and the target has dimension at most $m^{136}$. The group permutes the labels and induces genuine linear transitions
\begin{equation}\label{eq:genuine-transitions}
 \pi_\alpha D_{\alpha,g}=\rho(g)^{\otimes4}\pi_{\alpha^g},\qquad
 D_{\alpha,g}D_{\alpha^g,k}=D_{\alpha,gk}.
\end{equation}
\end{lemma}
\begin{proof}
Group together the four copies of each factor of \eqref{eq:chief-tensor}. Project onto the permuted lines of Lemma~\ref{lem:isotropic-lines} for every contributing elementary abelian layer. These choices together contribute at most $m^4$ labels. At a compressed slot use the same family of quotient maps in each of its four copies, so the label is an ordered quadruple $(B_1,B_2,B_3,B_4)$ of $u$-sets. This gives at most $h^{128}$ choices by \eqref{eq:alternating-letters}. At an uncompressed slot take just the identity map. Dimensions multiply to $m$, giving the label bound.

Tensor the individual injections into direct sums and distribute over those sums. A left inverse as a linear map exists for each injection, and their tensor product proves injectivity of \eqref{eq:fourth-coordinates}. Each component map is surjective by tensoring surjections, so has target dimension at most $m^4$. In adapted bases the kernel is the sum of all tensor subspaces having one factor in the corresponding kernel. It follows that $\rho(g)^{\otimes4}$ transports the kernels with their labels. Use any linear section of $\pi_\alpha$, then $\rho(g)^{\otimes4}$ and then $\pi_{\alpha^g}$ to compute $D_{\alpha,g}$. The kernel condition makes the answer independent of the section. Applying the first identity in \eqref{eq:genuine-transitions} twice and using surjectivity gives the second. In particular the scalar comes from the given linear action, even though the individual factorizations were projective.
\end{proof}

% PP Pseudo-Proofs/7_vectors/3_coordinates.md#7_vectors/3_coordinates::def::projections
The identity at an uncompressed slot may leave a large space on which we still have to solve a problem. In the last part we shall sometimes exchange this one space for several one-dimensional ones. Their number will be small compared with a fixed power of the dimension. We record here just what we need to know about that change.

\begin{definition}\label{def:permitted-projections}
A \emph{family of coordinate projections} at a homogeneous leaf may be the family of Lemma~\ref{lem:fourth-coordinates}. On whole types of uncompressed slots we also allow the identity on the fourth power of the slot to be replaced by surjections onto lines. Use one surjection per distinct kernel. At each such slot the kernels must intersect in zero, and all slot arrows, including those between copies, must carry the kernels onto the corresponding family. Keep all the other local maps and take all products of the local labels.

Allow at most $(m+2)^{O(1)}$ labels, counting those that send the input vector to zero. We require the projections, linear sections and generator actions on the labels in $(\mathfrak q_d N)^{O(1)}$ bit operations.
\end{definition}

Multiplying a lift by a scalar does not change which kernel it carries to which. The labels therefore have a group action. Each local map into the sum of its outputs is injective by the kernel condition. Tensoring left inverses as in \eqref{eq:fourth-coordinates} proves joint injectivity of the product family. Each individual projection remains onto. Thus the same argument with a section gives \eqref{eq:genuine-transitions} for this family, with the scalar fixed by the original linear action. For the moment we work with the first family. The count of rows at the end of the chapter will use only Definition~\ref{def:permitted-projections}.

\subsection*{The group at one coordinate}

% PP Pseudo-Proofs/7_vectors/3_coordinates.md#7_vectors/3_coordinates::def::atoms
\begin{definition}\label{def:formal-group}
Fix $\alpha$. In a compressed slot $v$ let $R_v=B_1\cup B_2\cup B_3\cup B_4$ and $s_v=|R_v|$. The nonzero membership patterns in the four sets partition $R_v$ into at most fifteen \emph{atoms}. Take the image of the quadruple stabilizer in $J$ on $R_v$ together with its sign on the complement, omitting the sign for a complement of size at most one. This is the \emph{formal group} of the slot. For other slots use $J$.

Group the slots by chief layer and, in the compressed case, by the $J$-orbit of their ordered quadruple. For each type allow its formal groups independently and the full symmetric group permuting the slots of that type. Denote the product of the resulting wreath products by $P_\alpha$.
\end{definition}

A compressed slot uses $R_v$ and at most two sign points. For a listed $J$ use a regular domain. Give an otherwise empty slot one dummy point to detect permutations of equal slots.

% PP Pseudo-Proofs/7_vectors/3_coordinates.md#7_vectors/3_coordinates::lem::formal
\begin{lemma}\label{lem:formal-extension}
The actual stabilizer $H_\alpha$ has a computable homomorphism into $P_\alpha$. Its projective action on $W_\alpha$ is the restriction along this map of a computable projective action of $P_\alpha$. Disjoint slot moves have commuting lifts. A compressed formal group contains the independent alternating groups of all the atoms and has order at most $2(s_v!)$.
\end{lemma}
\begin{proof}
The kernel on the formal data in a compressed slot is the alternating group on the complement of $R_v$. It belongs to the complementary alternating group for each $B_i$ and hence acts projectively trivially on each quotient by Lemma~\ref{lem:alternating-coordinates}. This proves descent. Every even permutation of one atom belongs to $J$ and preserves all four sets. There are at most $s_v!$ permutations of $R_v$ and at most two signs.

Search each orbit of quadruples, storing transporters to an orbit representative and generators of its stabilizer. The search has at most $h^{128}$ labels, and uses $J$ itself so that any parity constraint is respected. The transporters identify the four quotient spaces projectively. A transition between two slots of the same type, composed with these identifications at both ends, now comes from the stabilizer of the representative. The permutations on $R_v$ and the signs compose by their group laws. For an uncompressed slot use the identifications of Proposition~\ref{prop:simple-slots}.

These maps and the slot permutations define the homomorphism. Conversely use all such local projective maps and the tensor permutations to define the ambient action. Altering a lift changes their tensor product only by a scalar, and the elementary abelian line coordinates contribute only scalars to a stabilizer. Disjoint moves can be realized on disjoint tensor factors and so commute for all choices of lifts. The intertwining maps and the sections used in \eqref{eq:genuine-transitions} compute the generator matrices.
\end{proof}

% PP Pseudo-Proofs/7_vectors/3_coordinates.md#7_vectors/3_coordinates::def::profile
How many slots can we afford to fix individually? If there are $l$ of them, the crude cost $l!$ asks for about $\log l$ bits per slot. There are at most $\log m$ slots. Thus a slot which retained more than $\log\log m$ letters has already supplied most of the information needed to name it. We also include $d$ in the cutoff so that listing the smaller groups has a uniform bound. Put
\begin{equation}\label{eq:slot-cutoff}
     \rho_*=\lceil\log(d+2+\lceil\log m\rceil)\rceil,\qquad
     u=\max\bigl(d,\lceil\sqrt{\lceil\log m\rceil}\rceil\bigr).
\end{equation}
The integer $u$ is a local degree bound in the next proposition, independent of the sizes of the subsets used in \eqref{eq:alternating-letters}. In particular $\rho_*\Le2r_u$ since $d+2+\lceil\log m\rceil\Le(u+2)^2$.

% PP Pseudo-Proofs/7_vectors/3_coordinates.md#7_vectors/3_coordinates::prop::initial
\Needspace{7\baselineskip}
\begin{proposition}\label{prop:mixed-coordinate}
Write $A_\alpha$ for the actual image of $H_\alpha$ in $P_\alpha$. We can construct a subgroup $P_\alpha^0\Le P_\alpha$ such that $A_\alpha^0=A_\alpha\cap P_\alpha^0$ has index at most $m^{198}$ in $A_\alpha$. The action of $P_\alpha^0$ is an ambient mixed action as in Definition~\ref{def:mixed-transport}, with
\begin{equation}\label{eq:mixed-coordinate}
       D\Le129\log m\Le u^{10},\qquad \ell_i\Le10^5r_u^2 .
\end{equation}
The position image of $A_\alpha^0$ lies in $\Gamma_d$. The construction, including a transversal in the actual image, takes $(\mathfrak q_d N)^{O(1)}$ bit operations without short requests.
\end{proposition}
\begin{proof}
In compressed slot $v$ write $h_v$ for the original dimension and $u_v$ for each subset size. By \eqref{eq:alternating-letters},
\begin{equation}\label{eq:retained-letters}
              s_v\Le4u_v\Le128\log h_v,\qquad
              \sum_{v\ \mathrm{compressed}}s_v\Le128\log m .
\end{equation}
Call the union in this slot long when $s_v>\rho_*$. The long slots form a union of types. Fix them individually. Their number $l$ satisfies $l\rho_*\Le128\log m$ and $l\Le\log m$. Thus for $l>0$ we have $\log(l!)\Le l\log l\Le l\rho_*\Le128\log m$. If there are no such slots the index is one.

At each fixed slot keep the alternating groups on atoms of size at least five and require identity elsewhere, including on the sign points. Their product is available by Lemma~\ref{lem:formal-extension}. Each atom costs at most two for parity or at most $4!$ for its full permutation. Allowing also for the complementary sign, the index per slot is at most $2(4!)^{15}<2^{70}$. This defines $P_\alpha^0$, keeping the other slots unchanged. Its index is at most $l!\,2^{70l}\Le m^{198}$, which bounds the index in the actual image as well. Membership requires only inspection of the slot permutation, the atom actions and the signs. Search the right cosets in $A_\alpha$ by this test, and keep Schreier generators of $A_\alpha^0$. This retains all relations between slots.

Use the retained atoms as letter sets. For each uncompressed slot or short union take one local position and allow all slot permutations within a type. In an uncompressed slot $\log|J|\Le2\log|T|\Le1024r_d^2$ by \eqref{eq:automorphism-order} and \eqref{eq:simple-order}. At a short union the log order is at most $1+\log(s_v!)\Le1+\rho_*^2$. These estimates give the width bound. The retained letters together with at most $\log m$ local positions give the first inequality in \eqref{eq:mixed-coordinate}. For the second use $\log m\Le u^2$ and $u\Ge5$. With $m=1$ there are no positions. The position image is a section of $H$ and hence belongs to $\Gamma_d$.

Lift three-cycles on the retained atoms to the quadruple stabilizers. List the local groups on their regular domains. Their lists have the stated size since
\begin{equation}\label{eq:cutoff-square}
    \rho_*^2=O\bigl(r_d^2+\log^2(2+\log m)\bigr)
                 =O\bigl(r_d^2+\log(m+2)\bigr).
\end{equation}
Use Lemma~\ref{lem:presentations-absorb} for the last equality. Together with the orbit searches and identifications in Lemma~\ref{lem:formal-extension} these operations meet the stated bound.
\end{proof}

% PP Pseudo-Proofs/7_vectors/5_entries.md#7_vectors/5_entries::prop::entries
For an ordered pair $\alpha,\gamma$ first find an actual label transporter $h$ with $\alpha^h=\gamma$. If none exists the entry is empty. Move the target coordinate back by $D_{\alpha,h}^{-1}$. Two zero coordinates impose no further condition, while just one zero precludes a solution. For nonzero vectors in $W_\alpha$ compare their lines with the scalar algebra in \eqref{eq:mixed-transport}. For each right coset of $A_\alpha^0$ in $A_\alpha$ move the target line back by its representative and restore the representative after the calculation. Combine the successful pieces and pull back the full answer to $H_\alpha$, including the kernel of the map to $A_\alpha$.

A line comparison can still leave a wrong scalar. Use Lemma~\ref{lem:line-vector} on the resulting coset in the actual stabilizer with the genuine matrices of \eqref{eq:genuine-transitions}. Restore $h$ on the right. This solves the coordinate entry exactly once we can perform mixed transport. The coefficient field may have large order, so \eqref{eq:cutoff-square} permits listing the local groups without giving permission to list all field elements.

When we use the additional projections of Definition~\ref{def:permitted-projections}, omit the slots projected onto lines from the product $P_\alpha$ only. Their labels remain in $\alpha$ and the full arrows remain in \eqref{eq:genuine-transitions}. In a basis of each line, a slot arrow has a nonzero scalar $c_{v,g}$. The tensor of those arrows, followed by the permutation of their factors, contributes the product of the $c_{v,g}$, with no sign. It disappears projectively but must be restored in the genuine comparison. The actual stabilizer may still correlate these slots with every other slot.

\subsection*{The price of the positions}

% PP Pseudo-Proofs/6_auxiliary/19_light.md#6_auxiliary/19_light::def::widths

\begin{definition}\label{def:position-weight}
In mixed transport on $D_0\Le d^{10}$ positions with image in $\Gamma_d$ and $\ell_v\Le10^5r_d^2$, set
\begin{equation}\label{eq:position-weight}
  a_v=\max(1,\lceil\ell_v\rceil),\qquad
  h(a)=1+\lfloor\log a\rfloor,\qquad
  \omega(S)=\sum_{v\in S}h(a_v).
\end{equation}
The \emph{width} $a_v$ specifies the class of position $v$, and $\omega$ denotes the \emph{weight} of the whole initial set. Throughout the recursion keep
\begin{equation}\label{eq:fixed-test-size}
           t=\max\bigl(\{1,\lceil\log(D_0+1)\rceil\}
                       \cup\{\lceil\ell_v\rceil:v\text{ initial}\}\bigr).
\end{equation}
The explicit size for this mixed problem includes the regular domains of the listed groups.
\end{definition}

A letter costs one. A local position with group order $q$ costs $\Theta(\log(2+\log q))$, which is comparable to the length of the binary expansion of the number of bits specifying a group element. All widths are computed by integer comparisons, and the classes are preserved even by the full group \eqref{eq:mixed-group}. In \eqref{eq:position-weight} we use the function $h$ only to count bits. To see why this is the right scale, suppose we have $d$ positions of equal width $a$ with $a$ dividing $d$. A total width of $d$ allows us to choose $b=d/a$ positions. Even if every such set occurs, dividing the logarithm of the number of choices by the size of the set gives $b^{-1}\log\binom db\Le\log(\mathrm e a)$. Can we still pay for the choice out of the weights of the selected positions when the domain is much larger than $d$?

% PP Pseudo-Proofs/7_vectors/4_sources.md#7_vectors/4_sources::def::weight
% PP Pseudo-Proofs/7_vectors/4_sources.md#7_vectors/4_sources::lem::width_sum
\begin{lemma}\label{lem:coordinate-weight}
In Proposition~\ref{prop:mixed-coordinate}, given a permutation source on $a$ points, $\omega=O(\log(a+2)+\log m)$.
\end{lemma}
\begin{proof}
Each local group is an image of a subgroup of the automorphism group of the original slot, even for a short union. Thus the binary lengths of the widths sum to $O(\log(a+2))$ on the local positions by the second bound of \eqref{eq:active-weight}. Each other position is a letter and there are at most $128\log m$ of them by \eqref{eq:retained-letters}. This also covers the zero weight at $m=1$.
\end{proof}

The choice of a batch will have to serve two purposes. Its elements must be few enough for the span calculation, yet numerous enough to pay for the possible images of the batch when we go on to the complement. A set of $b$ arbitrary points in an action of degree $D_0$ may have $\binom{D_0}{b}$ images. We need a choice whose cost depends principally on $d$ and $b$, with a further charge that can be paid only once along the path.

% PP Pseudo-Proofs/6_auxiliary/19_light.md#6_auxiliary/19_light::lem::choose
\begin{lemma}\label{lem:batch-choice}
Let $R\in\Gamma_d$ act on $D_0\Ge1$ positions. There is a fixed hierarchy of blocks and a function $\Phi$ on subgroups of the position image, monotone under inclusion, with $1\Le\Phi(K)\Le2^{6D_0}$. For a $K$-invariant set $E$ and $1\Le b\Le\min(d,|E|)$ one can choose $F\subseteq E$, $b\Le|F|\Le2b$, such that
\begin{equation}\label{eq:batch-choice}
     |F^K|\Phi(J)\Le D_0 Q(d,b)\,2^{|B|}\Phi(K),\qquad
                    Q(d,b)=\sum_{i=0}^b\binom di ,
\end{equation}
whenever $B$ contains a $K$-translate of $F$ and $J\Le K$ preserves $B$. Building the hierarchy and choosing $F$ take polynomial time.
\end{lemma}
\begin{proof}
Start with the orbits of $R$ as children of an extra root, even for a single orbit. Within each orbit use a block partition with primitive action on the children and repeat on the blocks, transporting the partition at each node to all its translates. Such a partition follows by taking a maximal proper block containing a point, allowing singletons, by Lemma~\ref{lem:presentations-blocks}. Its block stabilizer acts transitively on the block. The leaves are the original points and every internal node other than possibly the root has at least two children. Thus the sum of arities is at most $3D_0$.

For a node $v$ of arity $m_v$ let $K[v]$ be the action of its setwise stabilizer in $K$ on its children. Put
\begin{equation}\label{eq:batch-potential}
                             \Phi(K)=\prod_{v:\,m_v>d}|K[v]|.
\end{equation}
The root action is trivial. For another node with $m_v>d$ the primitive image $R[v]$ cannot contain $A_{m_v}$, since this would give a nonabelian simple section of order at least $(d+1)!/2>d!$. Hence $|R[v]|\Le4^{m_v}$ by Lemma~\ref{lem:primitive-order}. The arity sum gives the bound, and each factor is monotone for subgroups.

Descend as long as some child contains more than $b$ points of $E$. The stopping node contains at least $b$ such points and is internal. Take children meeting $E$ in a fixed order until at least $b$ points are covered. Use their union intersected with $E$ as $F$. At most $b$ children are used and the last adds at most $b$ points to fewer than $b$. This includes the case $D_0=1$ because of the extra root.

Now take a translate $F'\subseteq B$ and use the corresponding translated node $v$. There are at most $D_0$ images of the node, since nodes at a given level are disjoint. Within it the images of $F'$ under the stabilizer are determined by $K[v]$, as $E$ is invariant. If $m_v\Le d$ there are at most $Q(d,b)$ possibilities. Otherwise divide $K[v]$ into right cosets $J[v]s$. Within each coset the images are a translate of the $J[v]$-orbit, which has at most $2^{|B|}$ members since the stabilizer in $J$ preserves $B$. The index is at most $\Phi(K)/\Phi(J)$ by monotonicity of the other factors in \eqref{eq:batch-potential}. This proves \eqref{eq:batch-choice}. No value of $\Phi$ is needed to make the choice.
\end{proof}

\subsection*{The table inside a batch}

We return to the notation of \eqref{eq:batch-groups}--\eqref{eq:relaxed-entry}. In Lemma~\ref{lem:test-coset} we were free to scan the elements of $P_B$ when combining the tests. On a set of letters that scan could introduce a factorial. The replacement is a table whose rows carry the tests themselves. One must keep the labels of the tests, even when two labels happen to specify the same subgroup.

% PP Pseudo-Proofs/6_auxiliary/19_light.md#6_auxiliary/19_light::def::row_cost
We make the count for an arbitrary mixed problem with $D$ current positions and integer support threshold $t\Ge1$. Include all regular domains in $N$. Set $\ell_{\max}=\max_i\lceil\ell_i\rceil$, with the empty maximum zero, and put
\begin{equation}\label{eq:inner-row-price}
   \lambda_D=\lceil\log(D+2)\rceil,\qquad
   \mathsf J(D,t,\ell_{\max})=(t+1)(\lambda_D+\ell_{\max})+\lambda_D^4 .
\end{equation}
For the moment $t$ need not bound the local log orders. The letter $\mathsf J$ counts the cost in the exponent of indexing the tests.

% PP Pseudo-Proofs/6_auxiliary/19_light.md#6_auxiliary/19_light::lem::supports
\begin{lemma}\label{lem:inner-batch}
In a branch $H_B^\circ h_0$ suppose the whole coset of solutions to the span condition \eqref{eq:align-span} is given in $M_B$. With $\mathsf J$ as in \eqref{eq:inner-row-price}, the relaxed entry in this branch can be computed with at most $2^{O(\mathsf J)}$ smaller mixed calls and $2^{O(D+\mathsf J)}N^{O(1)}$ further bit operations. The space dimension does not increase, and no external intersection is used.

\end{lemma}
\begin{proof}
Reject an empty span answer. Otherwise write it as $P_Bg_0$, take a correcting unit $c_0$ for $g_0$ by Proposition~\ref{prop:unit-test} and put
\begin{equation*}
              U=U_B,\qquad z=y\rho(h_0)^{-1}(\rho(g_0)c_0)^{-1}\in U .
\end{equation*}
By \eqref{eq:aligned-vector} the problem before restoration asks for pairs $(g,v)\in P_B\times Y_B$ with $x s(g)\rho(v)f=z$ for some $f\in D_{*,B}^\times$. Construct $A_B$ by the linear conditions in \eqref{eq:batch-algebra}. Whenever a particular $s(g)$ is needed, a single unit test gives $c_g$. We need these maps only for specified group elements.

Take as rows the triples $q=(I,U_0,J)$ of \eqref{eq:position-tests} with $\varnothing\ne I\subseteq B$, $|I|\Le t$, using $s=|B|$ in that definition. Write $L_q=L(I,U_0,J)$ in $P_B$. Declare that the entry from $q$ to $q'$ requires
\begin{equation}\label{eq:inner-row}
               q^g=q',\qquad (xD_{L_q})s(g)\rho(v)=zD_{L_{q'}} .
\end{equation}
Relabeling the three subsets gives $L_{q^g}=g^{-1}L_qg$. The lift law \eqref{eq:lift-law} gives $s(g)^{-1}D_{L_q}s(g)=D_{L_{q^g}}$, since the unit factors belong to $A_B$. These units can be absorbed on the right of any cyclic space for the new test algebra. The complementary matrices commute with all the algebras and the batch lifts. The maps on a row and its cyclic space therefore compose and invert exactly, giving the rectangle law \eqref{eq:table-law}.

Fix a target row $q'$ and put $L'=L_{q'}$. Enumerate the \emph{left} cosets $g_1L'$ in $P_B$. Every such coset determines a single source row, since
\begin{equation*}
                  (q')^{(g_1l)^{-1}}=(q')^{l^{-1}g_1^{-1}}=(q')^{g_1^{-1}}
                           \qquad(l\in L').
\end{equation*}
This is where the side of the coset matters. By \eqref{eq:cyclic-units} and \eqref{eq:one-test-coset}, all $v$ for this coset come from one call of \eqref{eq:test-call} on $Y_B$ with source $xs(g_1)$, target $z$ and algebra $D_{L'}$. The space is $U$ with the restricted action of the full $\widehat Y_B$. Since $q^{g_1}=q'$ we have $g_1L'=L_qg_1$. Pair the answer with this right coset and merge the contributions to the same entry by Lemma~\ref{lem:presentations-cosets}.

For the enumeration use the marked points in the regular fibers for $I\cup U_0$ and ordinary position marks for $J$. Invert representatives of a right transversal if necessary. There are at most $t+1$ marks of the first kind with at most $D2^{\ell_{\max}}$ images each and at most $\kappa(|B|)$ of the second with at most $D$ images each. The same counts bound the choices of the triples, using ordered lists with padding. By Proposition~\ref{prop:cubic-point}, $\kappa(|B|)=O(\lambda_D^3)$. The total number of calls is at most
\begin{equation}\label{eq:inner-jobs}
          2^{O((t+1)(\lambda_D+\ell_{\max})+\kappa(|B|)\lambda_D)}
                   =2^{O(\mathsf J)} .
\end{equation}

Schreier generators of $L'$ obtained in this search suffice to construct $D_{L'}$. Close a basis of $A_B$ and lifts of the generators and their inverses under products and linear combinations. Each strict increase raises dimension, so at most $1+(\dim U)^2$ rounds of adjoining pairwise products suffice. The result is contained in $D_{L'}$ because the latter is an algebra. Conversely every generator word lifts to $s(l)a$ with $a\in A_B^\times$ by \eqref{eq:lift-law}. Multiplying by $a^{-1}$ recovers $s(l)$ and hence the entire sum of \eqref{eq:batch-intersection}.

Use Lemma~\ref{lem:subset-rows} on the triples. For a surviving pair set $w=x s(g)\rho(v)$. By \eqref{eq:inner-row} each target row supplies a unit $f_{q'}\in D_{L_{q'}}^\times$ carrying $w$ to $z$. All these units commute with the full complementary action. Thus
\begin{equation}\label{eq:common-coefficient}
                     w\rho(a)f_{q'}=z\rho(a)\qquad(a\in\widehat Y_B).
\end{equation}
The vectors on the left before applying the unit span $U$. Indeed $v$ permutes the complementary elements by multiplication, and $s(g)$ is invertible on $U$ and commutes with their lifts. The scalar choices of \eqref{eq:projective} have no effect on this span. Agreement on this spanning set forces all the units to be the same matrix. Since $g$ permutes the rows bijectively, the matrix and its inverse belong to every test algebra. This gives a unit of $D_{*,B}$, and conversely any such unit solving the aligned equation passes every row.

Let $Q$ denote the resulting independent answer, with the two coordinates identified with their product on disjoint domains. The analogue of \eqref{eq:restore-pairs} for the whole table is
\begin{equation}\label{eq:restore-inner}
                              \bigl((Qg_0)\cap H_B^\circ\bigr)h_0 .
\end{equation}
Here $g_0$ commutes with $Y_B$. With the common right factor $h_0$ removed, the intersection in $M_B\times Y_B$ restores the original relation between the coordinates. Use Lemma~\ref{lem:position-intersection} for this intersection and for those in the table on $P_B\times Y_B$. They have at most $D$ positions, using regular domains already included in $N$. The triples are subsets of three disjoint copies of the position set. Thus the subset table costs $2^{O(D)}$ times a polynomial in the data and the lengths of the lists bounded by \eqref{eq:inner-jobs}. This proves the additional work bound.
\end{proof}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=Ink,
  key/.style={font=\footnotesize,text=Ink}, focus/.style={draw=Accent,line width=.8pt}]
  \foreach \x/\tag in {0/B,8.4/{B'}} {
    \begin{scope}[shift={(\x,0)}]
      \fill[Accent!12] (.65,0) rectangle (3.25,.7);
      \draw[gi edge] (0,0) rectangle (5.2,.7);
      \foreach \j in {1,...,7} \draw[gi edge,line width=.35pt] (.65*\j,0)--++(0,.7);
      \foreach \j in {0,...,7} \node[gi point] at (.325+.65*\j,.35) {};
      \draw[focus] (.65,0) rectangle (3.25,.7);
      \node at (1.95,1.06) {$\tag$};
    \end{scope}}
  \draw[gi arrow] (5.44,.35)--node[above]{$h_0$}(8.16,.35);
  \draw[Accent,dashed] (.65,0)--(0,-1.16) (3.25,0)--(5.2,-1.16);
  \draw[focus] (0,-1.16) rectangle (5.2,-2.62);
  \foreach \x in {1.3,2.6,3.9} \draw[gi edge,line width=.35pt] (\x,-1.16)--(\x,-2.62);
  \foreach \x/\tag in {.65/I,1.95/U_0,3.25/{},4.55/J}{
    \node[key] at (\x,-1.48) {$\tag$};
    \draw[gi edge,line width=.45pt] (\x-.35,-2.1)--(\x+.35,-2.1);
    \foreach \s in {-.34,0,.34} \node[gi point] at (\x+\s,-2.1) {};}
  \foreach \x in {.31,1.61} \node[gi point,fill=Ink] at (\x,-2.1) {};
  \draw[focus,dashed] (4.55,-2.1) ellipse (.55cm and .28cm);
  \node[key] at (2.6,-3) {one row $q=(I,U_0,J)$};
  \node[draw=Accent,fill=Accent!7,align=center,minimum width=2.6cm,minimum height=1.1cm] (span) at (7.72,-1.89) {span coset\\$P_Bg_0$};
  \draw[gi arrow] (6.80,.02)--(span.north);
  \draw[gi arrow] (span.west)--(5.24,-1.89);
  \draw[gi arrow] (span)--(10.16,-1.89);
  \begin{scope}[shift={(10.4,-2.64)}]
    \fill[Accent!16] (0,.5) rectangle (2.88,1);
    \draw[gi edge] (0,0) rectangle (2.88,1.5);
    \foreach \x in {.96,1.92} \draw[gi edge,line width=.45pt] (\x,0)--(\x,1.5);
    \foreach \y in {.5,1} \draw[gi edge,line width=.45pt] (0,\y)--(2.88,\y);
    \node[key] at (1.44,1.79) {$q'$};
    \node[key] at (1.44,.75) {$g_1L_{q'}$};
    \node[key] at (1.44,-.36) {support comparisons};
  \end{scope}
\end{tikzpicture}
\space
  \caption{A batch $B$ and the tests inside it. The marks in $I\cup U_0$ specify fiber identities, while $J$ marks positions. The span coset is shared by all the rows of the inner table.}
  \label{fig:batch-detail}
\end{figure}

Figure~\ref{fig:batch-detail} shows where the two levels meet. The outer entry fixes a source batch, a target batch and, for the calculation, one of the branches of \eqref{eq:batch-sign}. The entire family of small tests uses the same span answer in that branch. If we instead made a separate copy of the inner table for every element found by the span calculation, \eqref{eq:inner-jobs} would no longer bound the number of children.

\subsection*{Counting the calls on complements}

% PP Pseudo-Proofs/6_auxiliary/19_light.md#6_auxiliary/19_light::prop::mixed
\begin{proposition}\label{prop:mixed-time}
Under Definition~\ref{def:position-weight} and the hypothesis of \eqref{eq:local-choice}, exact mixed transport takes at most
\begin{equation}\label{eq:mixed-time}
        2^{O(\omega+d)}\ \text{mixed recursive visits},\qquad
        2^{O(\omega+L(d))}N^{O(1)}\ \text{bit operations}.
\end{equation}
There are no external requests.
\end{proposition}
\begin{proof}
With no positions compare the two cyclic spaces directly. Otherwise construct the hierarchy of Lemma~\ref{lem:batch-choice} once on the initial position image $R$. Keep the original names of the positions throughout. At each node retain a subgroup $K\Le R$ preserving the current domain and inducing exactly the current position image there. Initially $K=R$. The range of the domain shrinks during recursion, but $K$ still acts on the original $D_0$ points.

Take a nonempty class $E$ of width $a$ among the current positions and set $b=\max(1,\lfloor d/a\rfloor)$. Take $F=E$ for $|E|<b$, and otherwise apply Lemma~\ref{lem:batch-choice}. Form all batches
\begin{equation}\label{eq:chosen-batches}
                   B=F^k\cup I,\qquad k\in K,\qquad 1\Le|I|\Le t,
\end{equation}
with $I$ in the current domain. This family is invariant and covers every required small subset. In particular
\begin{equation}\label{eq:batch-width}
              |B|\Le 2b+t=O(d),\qquad
              \sum_{v\in B}\ell_v\Le 2ba+t^2=O(d+r_d^4).
\end{equation}
Indeed $ba\Le\max(d,a)$, $a\Le10^5r_d^2$ and $t=O(r_d^2)$. For a child of this batch take $J\Le K$ to be the preimage of the current position image of $H_B^\circ$. It is obtained from the restriction kernel and lifts of generators, by Lemma~\ref{lem:presentations-maps}. It preserves $B$ and the retained complement. On that complement it induces exactly the position image of $Y_B$ by \eqref{eq:batch-groups}. Use $J$ as the child's group on the original domain. This works even if some elements of $J$ move only discarded positions.

We first pay for the span answer at a fixed pair of batches and a fixed branch. Let $M^\circ$ be the subgroup of $M_B$ with identity local element at each position. It acts faithfully on the positions of $B$. If $g,g'$ have the same array of local maps at the source positions, then $g^{-1}g'\in M^\circ$, since the maps cancel when going back from a target position and forward again. Thus
\begin{equation*}
                    [M_B:M^\circ]\Le\prod_{v\in B}2^{\ell_v}.
\end{equation*}
This counts left cosets. For a right transversal use coset search with $g,g'$ in the same coset precisely when $gg'^{-1}$ has identity array. Keep the resulting subgroup generators as well. In each right coset move the target span back by its representative and solve \eqref{eq:single-subspace} on the faithful group $M^\circ$ with the original commuting algebra $C$. The span is the one generated by the entire ambient complement in \eqref{eq:batch-spans}. Its dimension may be large, but the number of letters is $|B|$. By \eqref{eq:batch-width} the cost of all cosets in this branch is
\begin{equation}\label{eq:batch-span-cost}
              2^{O(d+r_d^4)}\,2^{O(L(|B|))}N^{O(1)}
                          =2^{O(L(d))}N^{O(1)} .
\end{equation}
Restore the representatives. The union is the single span transporter by \eqref{eq:unit-orbit}. Compress it by Lemma~\ref{lem:presentations-cosets} and apply Lemma~\ref{lem:inner-batch} once. In particular, neither the number of cosets tried here nor the number of permutations tried inside a subspace solver multiplies the number of recursive calls.

By \eqref{eq:fixed-test-size} we have $t=O(r_d^2)$, $\ell_{\max}\Le t$ and $\lambda_D=O(r_d)$ at every node. Hence $\mathsf J=O(r_d^4)$ in \eqref{eq:inner-row-price}. To count the calls, there are at most $|F^K|(D_0+1)^t$ batches, by padding the list for $I$ in \eqref{eq:chosen-batches}. Charge ordered pairs of batches, the at most $48^{|B|}$ branches per pair from \eqref{eq:batch-sign}, and the jobs in \eqref{eq:inner-jobs}. Write $n_K$ for the total number of children at this node. For \emph{each} child group $J$ this gives
\begin{equation}\label{eq:batch-telescope}
                   n_K\Phi(J)^2\Le
                    2^{O(|F|h(a)+r_d^4)}\Phi(K)^2 .
\end{equation}
Indeed, if $F=E$ its orbit has size one. Otherwise apply \eqref{eq:batch-choice} with the source batch of this particular child. The hypotheses hold since $J$ preserves the batch and it contains a translate of $F$. The square pays for both batch indices. To bound $Q(d,b)$ pad each subset of size at most $b$ with copies of a single extra symbol. The resulting multisets of size $b$ give
\begin{equation*}
                  Q(d,b)\Le\binom{d+b}{b}\Le\bigl(\mathrm e(1+2a)\bigr)^b ,
\end{equation*}
since $d/b\Le2a$. Thus $\log Q(d,b)=O(bh(a))$. The remaining factors in \eqref{eq:batch-choice} and the branch count cost $2^{O(|F|+r_d^4)}$ by $|B|\Le|F|+t$ and $D_0\Le d^{10}$. This proves \eqref{eq:batch-telescope} simultaneously for all its children.

At a full choice, $|F|\Ge b\Ge d/(2a)$ and $a\Le10^5r_d^2$. Hence $r_d^4=O(|F|)$ since $r_d^6=O(d)$. A shorter choice removes the entire class. There are at most $10^5r_d^2$ integer widths, so the total charge $O(r_d^4)$ for each shorter choice sums to $O(d)$ on a path. Each child discards a translate of $F$ whose weight is $|F|h(a)$. Those discarded sets are disjoint along a path. Multiplying \eqref{eq:batch-telescope} along any path $K_0=R,\ldots,K_s$ gives
\begin{equation}\label{eq:batch-path}
              \prod_{i<s}n_{K_i}
                \Le\frac{\Phi(R)^2}{\Phi(K_s)^2}\,2^{O(\omega+d)}
                \Le2^{O(\omega+d)} ,
\end{equation}
as $D_0\Le\omega$. Lemma~\ref{lem:tree} with equal shares and depth at most $D_0$ proves the visit bound.

For correctness, induct on the remaining positions. The smaller calls solve \eqref{eq:test-call}. The common matrix in \eqref{eq:common-coefficient} makes the inner table exact. Lemma~\ref{lem:inner-batch} then assembles the relaxed entries and restores the relation in \eqref{eq:restore-inner}. Merge the branches. Use Proposition~\ref{prop:exact-batches} on the outer table, whose support requirement holds by \eqref{eq:fixed-test-size} and \eqref{eq:chosen-batches}. Here $\Lambda_t=D$ in \eqref{eq:weighted-index}, and all intersections are internal by Lemma~\ref{lem:position-intersection}. Generate distinct batches and transporters by orbit search. There are at most $2^{2D_0}$ ordered pairs, so \eqref{eq:batch-span-cost} gives a per-node cost, including restoration, of $2^{O(D_0+L(d))}N^{O(1)}$.

In the child retain the hierarchy, compressed generators on the original points and on the remaining fibers, the restricted ambient lifts, a basis of the coefficient algebra and the two vectors. All matrices act on subspaces of the original space over the original field. The regular domains only shrink and bases are reduced after every operation. The record length is therefore polynomial in the initial explicit size with an absolute exponent, independently of depth. Multiplying the local work by the visit bound from \eqref{eq:batch-path} proves \eqref{eq:mixed-time}.
\end{proof}

\subsection*{Back to vectors}

At a leaf we have spent most of our time deciding what can happen at one label. We now have to impose all those answers on one element of $H$. It is useful to separate this step from the calculation inside the entries, since the latter will change again.

% PP Pseudo-Proofs/7_vectors/5_entries.md#7_vectors/5_entries::prop::leaf
\begin{proposition}\label{prop:homogeneous-leaf}
At a homogeneous leaf as in Definition~\ref{def:ordinary-kernel} take a family of Definition~\ref{def:permitted-projections}. Suppose that for every pair of labels $\alpha,\gamma$ we can compute, in $2^{O(\mathsf F(d))}N^{O(1)}$ operations without external requests, the exact set of $g\in H$ satisfying
\begin{equation}\label{eq:coordinate-entry}
       \alpha^g=\gamma,\qquad
       (x^{\otimes4}\pi_\alpha)D_{\alpha,g}=y^{\otimes4}\pi_\gamma.
\end{equation}
The leaf needs at most one compatible table in $H$, with $(m+2)^{O(1)}$ rows and $(\mathfrak q_d N)^{O(1)}$ bits. The local work has the same time bound.
\end{proposition}
\begin{proof}
Treat zero vectors directly, returning the whole group if both vanish and the empty answer if only one vanishes. For nonzero vectors put the answer of \eqref{eq:coordinate-entry} at $\alpha,\gamma$. Following one of these arrows, the inverse of another at the same target and a third at the new source gives the required composite arrow by \eqref{eq:genuine-transitions}. Thus the entries satisfy \eqref{eq:table-law}. There are polynomially many pairs in $m+2$. Store only compressed generators and a representative for each nonempty entry. A vector match passes every test. Conversely matching all the labels with one element gives equality of the fourth powers by joint injectivity in \eqref{eq:fourth-coordinates}.

Write $v=x\rho(g)$ for a surviving image. Since $v^{\otimes4}=y^{\otimes4}$, a linear functional $\lambda$ nonzero on $v$ gives, by contraction in the last three places,
\begin{equation}\label{eq:fourth-contraction}
                           \lambda(v)^3v=\lambda(y)^3y .
\end{equation}
It follows that $\lambda(y)\ne0$ and the vectors are proportional. The scalar lies in the original field by comparison of a nonzero coordinate there. The scalar has fourth power one. In characteristic two this forces it to be one, since $X^4-1=(X-1)^4$. In every characteristic Lemma~\ref{lem:line-vector} applied to the surviving coset in the original action imposes scalar one. This second scalar test costs polynomial time and involves no further request.
\end{proof}

% PP Pseudo-Proofs/7_vectors/5_entries.md#7_vectors/5_entries::thm::ordinary
\begin{theorem}\label{thm:ordinary-transfer}
Suppose one uniform deterministic algorithm constructs a family as in Definition~\ref{def:permitted-projections} and solves \eqref{eq:coordinate-entry} as in Proposition~\ref{prop:homogeneous-leaf} at every homogeneous leaf. Then ordinary transport meets \eqref{eq:ordinary-budget} with the same local exponent.
\end{theorem}
\begin{proof}
Pass to the endomorphism field by Proposition~\ref{prop:module-factors} and iterate Lemma~\ref{lem:chief-split}. At each split use the stabilizer of a summand and translate the target back from the desired summand. At a homogeneous leaf apply Proposition~\ref{prop:homogeneous-leaf}. Each step before the construction of the fourth power preserves the original source by Definition~\ref{def:permutation-source}. The spaces in the fourth power need no such hypothesis.

The dimension count after \eqref{eq:central-pieces} gives at most $2u^3$ nodes. A split gives one table on $z\Le u$ rows. Its $z^2$ comparisons are the child problems. A leaf gives at most one table with $(m+2)^{O(1)}$ rows and $m\Le u$. In particular no enumeration inside an entry multiplies the number of tables. Store generators on the starting cover and compute fresh matrices on each current basis. Before entering a leaf the field degree times the dimension is at most $u$. The common field and the fourth power are constructed only within the leaf. Thus the records are bounded by $(\mathfrak q_d N)^{O(1)}$ after each compression, and the sum of the local times gives \eqref{eq:ordinary-budget}.
\end{proof}

% PP Pseudo-Proofs/7_vectors/5_entries.md#7_vectors/5_entries::cor::requests
\begin{corollary}\label{cor:ordinary-requests}
Ordinary transport meeting \eqref{eq:ordinary-budget} needs at most $(d+u+2)^{O(1)}$ short wreath requests over $G$ with the same bounds on local work and length per request.
\end{corollary}
\begin{proof}
Substitute Proposition~\ref{prop:short-tables} once for each table. Both the number of tables and their row counts are polynomial in $u+2$. Thus \eqref{eq:short-table-cost} gives the stated count. Use \eqref{eq:wreath-quotient} for sections. By the substitution estimate following \eqref{eq:short-absorption}, preparing the records costs $(\mathfrak q_d N)^{O(1)}$ altogether.
\end{proof}

% PP Pseudo-Proofs/7_vectors/5_entries.md#7_vectors/5_entries::prop::entries
\begin{proposition}\label{prop:ordinary}
Either choice in \eqref{eq:local-choice} gives an implementation of ordinary transport with $\mathsf F(d)=L(d)$.
\end{proposition}
\begin{proof}
Use the projections of Lemma~\ref{lem:fourth-coordinates}. In the following estimate $u$ denotes the local cutoff of \eqref{eq:slot-cutoff}. At one coordinate we can apply Proposition~\ref{prop:mixed-time} with $u$ in place of $d$. Indeed the position image belongs to $\Gamma_d\subseteq\Gamma_u$, and \eqref{eq:mixed-coordinate} verifies both size hypotheses. Each input has size $(\mathfrak q_d N)^{O(1)}$. The additional degree required for the elementary lines is at most $m$. Lemma~\ref{lem:coordinate-weight} gives $\omega=O(r_d^2+\log N)$ by the source hypothesis. For both choices of $L$,
\begin{equation}\label{eq:local-inflation}
 L(u)=O\bigl(L(d)+\log(m+2)\bigr),\qquad
            \omega+L(u)=O\bigl(L(d)+\log N\bigr).
\end{equation}
Indeed if $u>d$, then $L(u)=O(u^2)=O(1+\log m)$. The $m^{198}$ branches of Proposition~\ref{prop:mixed-coordinate} are a polynomial factor. Apply \eqref{eq:mixed-time} and the line correction after \eqref{eq:cutoff-square}. Thus each entry is complete before any table is submitted. Theorem~\ref{thm:ordinary-transfer} applies.
\end{proof}

\fi

\section{Returning to the affine action}\label{sec:returning-to-the-affine-action}
\ifoutline\else
Suppose now that \eqref{eq:principal} has no solution and the linear kernel has been removed by Lemma~\ref{lem:translation-kernel}. There is no choice of origin that makes the equation linear. This failure gives information about the linear group itself. A nonzero cocycle class must be visible on every nontrivial normal subgroup of a faithful simple action. On the other hand, two commuting subgroups can prevent the class from being visible on either. We give the short argument in terms of fixed vectors.

% PP Pseudo-Proofs/3_algebra/4_affine.md#3_algebra/4_affine::lem::commuting_restriction
\begin{lemma}\label{lem:cocycle-tests}
Let $f$ be a cocycle of $L$ on $V$ and put $V^A=\{v:v\bar a=v\text{ for all }a\in A\}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item If $A\trianglelefteq L$, $V^A=0$ and $f|_A$ is principal, then $f$ is principal.
\item If $B$ centralizes $A$ and $V|_B$ is semisimple with $V^B=0$, then $f|_A$ is principal.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i) subtract a principal cocycle agreeing on $A$. For the difference $h$ the identity $ga=(gag^{-1})g$ gives $h(g)\bar a=h(g)$ for every $a\in A$, whence $h(g)=0$.

For (ii) let $B$ act on the values of maps $A\to V$. The cocycles on $A$ and their principal subspace are invariant since the actions commute. For $a\in A$ and $b\in B$ compare the cocycle on $ab$ and $ba$ to get
\begin{equation}\label{eq:commuting-cocycle}
                    f(a)\bar b-f(a)=f(b)\bar a-f(b).
\end{equation}
For fixed $b$ the right side is principal as a function of $a$. Thus the class of $f|_A$ is fixed by $B$. But the space of maps is a direct sum of copies of $V|_B$, one per element of $A$. By semisimplicity and $V^B=0$, no subquotient has a trivial constituent. The fixed class must be zero.
\end{proof}

% PP Pseudo-Proofs/3_algebra/4_affine.md#3_algebra/4_affine::lem::unique_minimal
\begin{lemma}\label{lem:nonprincipal-minimal}
If $L$ acts faithfully and simply on a nonzero $\F_p$-space $V$ and $f$ is nonprincipal, then $L$ has a unique minimal normal subgroup $M$. It is nonabelian and $f|_M$ is nonprincipal.
\end{lemma}
\begin{proof}
The group is nontrivial. For any nontrivial normal $A$ the space $V^A$ is invariant and cannot be all of $V$ by faithfulness. Thus it is zero. The restriction to $A$ is semisimple by the translate argument in Lemma~\ref{lem:chief-split}. Part (i) of Lemma~\ref{lem:cocycle-tests} forces $f|_A$ to be nonprincipal. Distinct minimal normal subgroups commute, so part (ii) excludes a second one.

An abelian minimal normal subgroup is elementary abelian. If it is a $p$-group, counting its orbits on the vectors shows that the number of fixed vectors is divisible by $p$. It already fixes zero, so it fixes a nonzero vector. If its order is prime to $p$, average the affine images of zero over the subgroup. The average $w_0$ is fixed, giving $f(a)=w_0-w_0\bar a$ on the subgroup. Both alternatives are impossible.
\end{proof}

% PP Pseudo-Proofs/3_algebra/4_affine.md#3_algebra/4_affine::lem::listed_image
One consequence of uniqueness will be useful for a group of matrices. A representation may have been given only on a subgroup of a product. Even in that case one coordinate will suffice for the following nonprincipal equation.

\begin{lemma}\label{lem:listed-affine-image}
Suppose $H\Le S\times\prod_{i=1}^k D_i$ with $S$ solvable. Suppose its affine action on a simple prime-field module descends to its linear image $L$ and the descended cocycle is nonprincipal. The affine action factors through one of the projections onto the image in a $D_i$. With the groups $D_i$ listed, its transporter can be computed in polynomial time in the explicit data.
\end{lemma}

\begin{proof}
Let $\pi:H\to L$ be the linear map of groups and let $K_i$ be the projection kernels, including $K_0$ for $S$. If each $\pi(K_i)$ were nontrivial, each would contain the unique nonabelian minimal normal subgroup $M$ of Lemma~\ref{lem:nonprincipal-minimal}. It is perfect, since its commutator subgroup is nontrivial and characteristic. For normal subgroups $A,B$ of $H$ whose images contain $M$ we have
\begin{equation*}
       \pi(A\cap B)\supseteq[\pi(A),\pi(B)]\supseteq[M,M]=M.
\end{equation*}
Induction contradicts $\bigcap_iK_i=1$. Hence some $K_i$ lies in $\ker\pi$. The index $i$ cannot be zero because $L$ contains $M$ and a quotient of a subgroup of $S$ is solvable. In particular this case cannot arise for $k=0$.

Compute these kernels on the given cover and test the images of their generators. For a successful $i$, enumerate the actual coordinate image with lifts and compare the affine images of the given point. They are independent of the lifts by descent. If one lift $z$ succeeds, use $gz^{-1}$ for each successful lift $g$ together with the kernel. These generate the source stabilizer by \eqref{eq:transporter}. Compress on the original presentation. The scan is polynomial in a single listed group order and the explicit data.
\end{proof}

For a permutation source, an alternating factor can have far too many elements for a scan. We first separate the contributions of the simple factors, so that a scan is made only where it is affordable.

The subgroup $M$ of Lemma~\ref{lem:nonprincipal-minimal} is a product of simple groups. A tensor product representation might have many of them acting together on a single constituent. Here the nonprincipal class rules out exactly that possibility. We use a restriction argument for the first cohomology of a direct product, related to \citet[Lemmas~3.10 and~5.2]{GKKL07}. We give the subspaces explicitly.

% PP Pseudo-Proofs/7_vectors/6_affine.md#7_vectors/6_affine::lem::local_affine
\begin{proposition}\label{prop:affine-components}
Under Lemma~\ref{lem:nonprincipal-minimal} write $M=T_1\times\cdots\times T_r$ with $T_j$ nonabelian simple. There is a computable direct sum $V=\bigoplus_j V_j$ permuted transitively by $L$. The stabilizer $L_j$ of $T_j$ acts simply on $V_j$. Its affine action with the $j$th component of $f$ factors through the conjugation image on $T_j$, and has order at most $2^{2\eta_d}$ when $L$ is a section of $G$.
\end{proposition}
\begin{proof}
Restrict to $M$. The module is semisimple. For a simple constituent call the set $J$ of indices acting nontrivially its support. Group the isotypic components by support into spaces $V_J$. The supports occurring form one $L$-orbit since an orbit sum is $L$-invariant, and the empty support is absent because $V^M=0$. For every $j\in J$ the fixed space of $T_j$ in $V_J$ is zero, by normality in $M$ and simplicity on each constituent.

Suppose some $J$ contains at least two indices. Take $A=T_j$ for $j\in J$ and let $B$ be the product of the other factors. Both have zero fixed space on $V_J$, and the restriction to $B$ is semisimple by the translate argument on each simple $M$-summand. Project $f|_M$ to $V_J$. Part (ii) of Lemma~\ref{lem:cocycle-tests} makes its restriction to $A$ principal. Part (i) then makes the projection principal on $M$. All supports have the same size, so adding the defining vectors over the direct sum would make $f|_M$ principal, contrary to Lemma~\ref{lem:nonprincipal-minimal}.

Only singletons occur, and all do by faithfulness. Put $V_j=V_{\{j\}}$. For a generating set $S_j$ of $T_j$ we have
\begin{equation}\label{eq:component-differences}
                        V_j=\sum_{t\in S_j}V(\bar t-1).
\end{equation}
Indeed differences for products and inverses lie in this sum, by $\overline{ab}-1=\bar a(\bar b-1)+(\bar a-1)$ and $\bar a^{-1}-1=-\bar a^{-1}(\bar a-1)$. They vanish on all other supports, and on a simple summand supported on $j$ their span is a nonzero $M$-submodule, hence the whole summand. Find $M$, its factors and generators by Proposition~\ref{prop:quotient-algorithms}, and compute the sums of images by row reduction. The stabilizer $L_j$ acts simply, since translating a proper nonzero submodule into all summands would give one for $L$.

Write $f_j$ for the component cocycle on $L_j$. Its restriction to $T_j$ is nonprincipal. Indeed, for $g$ sending $j$ to $k$ the cocycle law gives
\begin{equation}\label{eq:conjugate-cocycle}
              f(g^{-1}ag)=f(a)\bar g+f(g)-f(g)\overline{g^{-1}ag}.
\end{equation}
If $f_j|_{T_j}$ had defining vector $v$, projection to $V_k$ for $a\in T_j$ would give defining vector $v\bar g-f(g)_k$ on $T_k$. Every other factor acts trivially on $V_j$, so the restriction of $f_j$ to it is additive and vanishes by perfectness. Combining the defining vectors would make $f|_M$ principal.

Finally $C=C_{L_j}(T_j)$ is normal in $L_j$. If it acted nontrivially on $V_j$ its fixed space would be zero and the restriction semisimple by simplicity for $L_j$. Part (ii) of Lemma~\ref{lem:cocycle-tests} would contradict the preceding paragraph. Thus $C$ acts linearly as the identity. By \eqref{eq:commuting-cocycle} we also have $f_j(C)\subseteq V_j^{T_j}=0$. The affine action factors through $L_j/C\Le\Aut(T_j)$, giving the order bound by \eqref{eq:automorphism-order}.
\end{proof}

We can now work one component at a time. For a large alternating factor, however, even a single component can have too many possible conjugating permutations to list. How can we compare its affine points with the ordinary linear comparisons already available? One way to remember the translation term is to add the extra coordinate in \eqref{eq:affine-linear}. For instance, on $V_j\oplus\F_p$ we have
\begin{equation}\label{eq:point-as-line}
       (x,1)\begin{pmatrix}\bar g|_{V_j}&0\\ f_j(g)&1\end{pmatrix}
                       =(x\bar g+f_j(g),1)\qquad(g\in L_j).
\end{equation}
Matrix multiplication is precisely \eqref{eq:affine-target}. Each line meeting the slice with last coordinate one meets it in a unique point. Thus the comparison permits no change of scalar, even for the zero vector.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=Ink]
  \fill[Accent!9] (-5.65,1.88) rectangle (5.65,2.32);
  \draw[gi edge,thin,-{Stealth[length=4pt]}] (-5.8,0)--(5.9,0) node[right]{$V_j$};
  \draw[gi edge,thin,-{Stealth[length=4pt]}] (0,-.62)--(0,3.23) node[above]{$z$};
  \draw[gi edge] (-5.65,2.1)--(5.65,2.1) node[right]{$z=1$};
  \draw[gi edge] (1,-.7)--(-4.5,3.15);
  \draw[gi edge,dashed] (-1.12,-.7)--(5.04,3.15);
  \node[gi point,fill=Ink] at (0,0) {};
  \node at (.96,-.27) {$0$};
  \node[gi point] (x) at (-3,2.1) {};
  \node[gi root] (y) at (3.36,2.1) {};
  \node[below left=2pt] at (x) {$(x,1)$};
  \node[below right=2pt] at (y) {$(y,1)$};
  \draw[gi arrow] (x) to[out=18,in=165] node[pos=.58,above,fill=white,inner sep=2pt] {$g$} (y);
\end{tikzpicture}
\space
  \caption{The affine slice $z=1$ and the lines through $(x,1)$ and $(y,1)$ in the augmented space. The picture shows one coordinate direction of the original space.}
  \label{fig:affine-lines}
\end{figure}

Figure~\ref{fig:affine-lines} illustrates the geometry of \eqref{eq:point-as-line}. The price of this extra coordinate is visible in the invariant hyperplane $z=0$. The enlarged module is reducible, and the original permutation source need not supply this extension. We would like to keep the original simple module. A point has a particularly useful invariant for this purpose, the family of its displacements under conjugate elements.

\subsection*{A point from its displacements}

% PP Pseudo-Proofs/7_vectors/6_affine.md#7_vectors/6_affine::def::displacement
On one summand in Proposition~\ref{prop:affine-components} use superscripts for the component affine action of $L_i$. Write
\begin{equation}\label{eq:displacement}
       D_x(t)=x^t-x=x(\bar t-1)+f(t)_i,\qquad t^g=g^{-1}tg.
\end{equation}
We shall compare differences in the original linear module. There is a reason to do this after isolating the summand. An orbit of elements under the whole group could be long enough that one call per ordered pair would cost too much.

% PP Pseudo-Proofs/7_vectors/6_affine.md#7_vectors/6_affine::lem::conjugates
\begin{lemma}\label{lem:short-conjugacy}
Assume the source of Definition~\ref{def:ordinary-kernel} and suppose $T_i\simeq A_j$ for $j\Ge7$. Let $\cU$ be the set of three-cycles on its natural letters. For $x,y\in V_i$ and $g\in L_i$ we have
\begin{equation}\label{eq:displacement-test}
           x^g=y\quad\Longleftrightarrow\quad
           D_x(t)\bar g=D_y(t^g)\quad\text{for every }t\in\cU .
\end{equation}
The comparison in $L_i$ needs at most $|\cU|^2$ ordinary comparisons on $V_i$ and one further compatible table on $|\cU|=2\binom j3$ rows.
\end{lemma}

\begin{proof}
Construct the letter action of $T_i$ by Proposition~\ref{prop:effective-letters}. Express the three-cycles in its image generators by Lemma~\ref{lem:presentations-sift} and evaluate the programs back in $T_i$. This gives the specified elements since the letter action is faithful. By Lemma~\ref{lem:outer} conjugation by $L_i$ permutes them. They generate $T_i$ and $V_i^{T_i}=0$ by the support calculation preceding \eqref{eq:component-differences}.

There is a geometric way to read \eqref{eq:conjugate-cocycle}. The two points defining a displacement move by the same affine map, so their difference satisfies
\begin{equation*}
 D_x(t)\bar g=(x^t)^g-x^g=(x^g)^{t^g}-x^g=D_{x^g}(t^g).
\end{equation*}
A solution passes all the tests. Conversely $g$ permutes $\cU$, so passing them implies $(x^g-y)(\bar u-1)=0$ for every $u\in\cU$. Vanishing of the common fixed space proves \eqref{eq:displacement-test}.

For each $t,u\in\cU$ first find the ordinary transporter of $D_x(t)$ to $D_y(u)$ in the full $L_i$. On a nonempty answer $Ar$ impose $t^g=u$ by point transport under $A$ from $t$ to $u^{r^{-1}}$ and append $r$. Thus the ordinary comparison takes place while the module is simple. The entry transports a pair by conjugation and the genuine linear action, so \eqref{eq:table-law} holds. By \eqref{eq:displacement-test} matching the table with one group element is exactly the desired condition.
\end{proof}

% PP Pseudo-Proofs/7_vectors/6_affine.md#7_vectors/6_affine::prop::affine_table
\begin{lemma}\label{lem:displacement-table}
Under Proposition~\ref{prop:affine-components}, suppose the linear action on $V$ has the source of Definition~\ref{def:ordinary-kernel}. In prime-field dimension $u$, ordinary transport with exponent $\mathsf F(d)$ gives full affine transport in $L$ using $(d+u+2)^{O(1)}$ tables with $(d+u+2)^{O(1)}$ rows each. Their individual lengths are $(\mathfrak q_d N)^{O(1)}$ and the total local cost is $2^{O(\mathsf F(d))}N^{O(1)}$.
\end{lemma}

\begin{proof}
If $i^g=j$, use the arrow on summands
\begin{equation}\label{eq:affine-arrow}
      \phi_{i,g}:V_i\longrightarrow V_j,\qquad
                         v\longmapsto v\bar g+f(g)_j .
\end{equation}
For $j^h=k$ the cocycle law gives $f(gh)_k=f(g)_j\bar h+f(h)_k$. The arrows compose, and the arrow for $g^{-1}$ on the target gives the inverse. Put in entry $(i,j)$ the elements taking $i$ to $j$ and $x_i$ to $y_j$ by this arrow. This is a compatible table, and a common match is exactly a map from $x$ to $y$.

Choose a transporter from $i$ to $j$ and move $y_j$ back by its inverse arrow. Work in $L_i$ on $V_i$. For $T_i$ outside the natural alternating case enumerate the actual conjugation image $J_i\Le\Aut(T_i)$ with lifts, using Propositions~\ref{prop:quotient-algorithms} and~\ref{prop:effective-letters}. By \eqref{eq:automorphism-order} and \eqref{eq:simple-order},
\begin{equation*}
          |J_i|\Le |T_i|^2\Le\mathfrak q_d^{1024}.
\end{equation*}
Evaluate the affine comparison on those lifts. Proposition~\ref{prop:affine-components} makes the result independent of the lift. Combine the successes into one coset and take its preimage with all of $C_{L_i}(T_i)$. No external request is made during this scan. For a natural alternating factor use Lemma~\ref{lem:short-conjugacy} in $L_i$ itself. The same centralizer acts trivially on both the cycles and the summand, so this answer also retains the full kernel. Restore the chosen transporter on the right.

There are at most $u$ nonzero summands and at most $u^2$ comparisons. A natural comparison uses at most $(2\binom d3)^2$ ordinary calls and one cycle table. Each ordinary call acts on a simple module of dimension at most $u$ inheriting the given permutation source, and has the bounds \eqref{eq:ordinary-budget}. Add one table for \eqref{eq:affine-arrow}. This proves the polynomial bounds independently of the lengths of the lists of the $J_i$. Compress each answer on the original cover. The sum of the local costs has polynomially many terms in $N$, proving the remaining assertion.
\end{proof}

% PP Pseudo-Proofs/7_vectors/6_affine.md#7_vectors/6_affine::thm::vector
\begin{proposition}\label{prop:relative-affine}
Suppose ordinary transport is available with local exponent $\mathsf F(d)$. In Definition~\ref{def:relative-vector} let $u$ be the prime-field dimension of the space and suppose the linear part has a permutation source on at most $(\mathfrak q_d N)^{O(1)}$ points. Relative affine vector transport requires no simplicity assumption on the input module. Its local work, number of short requests over $G$ and bit length of each request are bounded respectively by
\begin{equation}\label{eq:relative-affine}
       \bigl(2^{O(\mathsf F(d))}N^{O(1)},\quad
             (d+u+2)^{O(1)},\quad(\mathfrak q_d N)^{O(1)}\bigr).
\end{equation}
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:affine-descent}. On each simple quotient compute the linear kernel by Proposition~\ref{prop:quotient-algorithms} and apply Lemma~\ref{lem:translation-kernel}. If the equation persists, pass to the faithful linear image $L$ on the same permutation cover. Test \eqref{eq:principal} by linear equations on generators. In the principal case use ordinary transport of $v$ to $v+w$. Otherwise use Lemma~\ref{lem:displacement-table} with source zero and target $w$. The ordinary calls take place on the simple module for $L$ or on a simple summand for its stabilizer. In the descended case pull the entire answer back with the linear kernel. In the translation case Lemma~\ref{lem:translation-kernel} has already imposed the equation inside that kernel.

Each simple quotient leaves just one continuation, in the subgroup part of the returned coset with target as in \eqref{eq:affine-descent}. The dimensions sum to at most the original prime-field dimension. Changing the origin leaves the linear part unchanged. Restricting the group, taking the next quotient and passing to the faithful image preserve the source by Definition~\ref{def:permutation-source}. Passing to the displacements in \eqref{eq:displacement} changes only the vectors. Retain the original size bound when the new input is smaller.

At most $u$ simple quotient steps have occurred. By Lemma~\ref{lem:displacement-table} and \eqref{eq:ordinary-budget} they require a total of $(d+u+2)^{O(1)}$ tables, each with $(d+u+2)^{O(1)}$ rows. In dimension zero there is no table. Substitute Proposition~\ref{prop:short-tables} once in each table, taking full preimages in sections by \eqref{eq:wreath-quotient}. In particular, for an alternating factor $A_v$ with $v\Ge7$ the auxiliary group $Z$ of a nonabelian merge has the short faithful domain of \eqref{eq:short-label-domain}, however many labels it acts on. The two polynomial counts multiply to give the middle entry in \eqref{eq:relative-affine}. Every subgroup answer is compressed on the original cover by \eqref{eq:reply-size}. The substitution estimate following \eqref{eq:short-absorption} gives the length and local time bounds.
\end{proof}

\subsection*{An affine action with no fixed point}

A concrete equation shows why the nonprincipal alternative cannot be omitted. Let $S_{10}$ permute the coordinates of $\F_2^{10}$. Write $\mathbf 1$ for the all-ones vector, use brackets for classes modulo its span and put
\begin{equation*}
        W=\biggl\{x:\sum_{i=1}^{10}x_i=0\biggr\},\qquad
        V=W/\langle\mathbf 1\rangle,\qquad f(g)=[e_{1^g}+e_1] .
\end{equation*}
The module $V$ has dimension eight. Every nonzero class has a representative with two unequal entries. Adding its image under the transposition of those entries gives the class of a pair $e_i+e_j$. The pairs form one orbit and span $W$, so $V$ is simple. The action is faithful since distinct pairs have distinct classes and fixing every pair fixes every letter. It also has a permutation source on twenty points. Take ten pairs of letters. The independent exchanges within the pairs form the normal elementary abelian base of $C_2\wr S_{10}$. Conjugation by the permutations of the pairs gives the ten-dimensional module above, from which we obtain $V$ by taking a subspace and a quotient.

The formula for $f$ resembles \eqref{eq:principal}. Yet $e_1$ has odd weight and cannot supply a vector of $V$. To see why no substitute works, identify $[x]\in V$ with the odd class $[e_1+x]$. In these coordinates the affine action is ordinary permutation of odd subsets, with a subset and its complement identified. This proves the cocycle law. A fixed point would be an odd subset carried by every permutation to itself or its complement. Interchanging a member and a nonmember changes exactly two letters, so achieves neither. The action has no fixed point.

Zero corresponds to the singleton $\{1\}$. Its orbit consists of the ten singleton classes. For instance the answer to $f(g)=[e_1+e_2]$ is the whole coset $\Stab_{S_{10}}(1)(1\,2)$, whereas $f(g)=[e_2+e_3]$ has no solution, since its target corresponds to a triple. Here $\cU$ can consist of the three-cycles. For $t=(1\,2\,3)$ the displacement at zero is $[e_1+e_2]$, while at the point represented by the odd set $\{1,2,3\}$ it is zero. In general it is the class of the symmetric difference of the odd set and its image. Thus every test in \eqref{eq:displacement-test} is a comparison in the original eight-dimensional space.

We can now solve an affine equation with a permutation source, provided we can afford the short intersections it produces. When an equation describes the choices at many blocks at once, a full solution can ask for intersections almost as large as the one we started with. A disagreement at just one part of the equation may be enough to restrict the choices everywhere. We turn to the question of finding such a restriction and using it without losing the relations between the blocks.
\fi
\chapter{One restriction at a time}\label{ch:block-comparisons}
\ifoutline\else
Two permutations can agree on the destination of every block and still disagree at every point. To make them agree inside a particular block we may have several choices of correction. If one correction works throughout the partition we have found a common permutation. What can we learn from one failed choice?

For instance, a disagreement between two blocks may exclude half the candidates, while the other blocks have yet to be examined. If the candidates left to us form a coset, we can keep them all and begin again. The number of fresh starts is then bounded by the logarithm of the group order. This is the restriction argument of \citet[Definition~5.2 and Lemma~5.3]{ADS26}. We adapt their comparison of lists to internal coset intersection, using the right actions of Chapter~\ref{ch:graph-reduction}. There are two points to settle. We need a form of local information that survives passage to a quotient, and a way to start again without having to solve the original intersection in the course of changing groups.
\fi

\section{Four tables of transporters}\label{sec:four-tables}
\ifoutline\else
Consider two lists $x,y$ indexed by a common set $I$. An element of a group $G$ can both move a row and change its contents. When a match carries the first list to the second, the difference between two choices of the match carries the first list to itself. Keeping both comparisons, as well as their reverses, lets us express this observation for individual rows.

% PP Pseudo-Proofs/references.md#references::ref::ADS
% PP Pseudo-Proofs/8_restriction/1_tables.md#8_restriction/1_tables::def::arrows
\begin{definition}\label{def:four-tables}
Let a permutation quotient $G$ act on a finite set $I$. For $u,v\in\{x,y\}$ and $i,j\in I$ give a set $A^{uv}_{ij}\subseteq G$, empty or a right coset. Its members are the \emph{arrows} from $u_i$ to $v_j$. The four \emph{transporter tables} $A$ satisfy, for all indicated rows and $u,v,w\in\{x,y\}$,
\begin{equation}\label{eq:arrow-laws}
 \begin{aligned}
     g\in A^{uv}_{ij}&\ \Longrightarrow\ i^g=j, &
     1&\in A^{uu}_{ii},\\
     (A^{uv}_{ij})^{-1}&=A^{vu}_{ji}, &
     A^{uv}_{ij}A^{vw}_{jk}&\subseteq A^{uw}_{ik}.
 \end{aligned}
\end{equation}
Write $\cT^{uv}(A)=\{g\in G:g\in A^{uv}_{i,i^g}\text{ for every }i\in I\}$. We seek the \emph{cross comparison} $\cT^{xy}(A)$. A \emph{restriction} either certifies that this set is empty or all of $G$, or gives a coset of a proper subgroup of $G$ containing it.
\end{definition}

The coset in the last alternative may contain elements that fail the comparison. It may even be returned when there are no matches. The possibility of returning with incomplete information will be especially useful when several comparisons have to be made in succession.

% PP Pseudo-Proofs/8_restriction/1_tables.md#8_restriction/1_tables::lem::symbols
\begin{lemma}\label{lem:arrow-symbols}
There is a right action in which the given entries are precisely the transporters of the symbols $u_i$. Each table is compatible. For any $a\in\cT^{xy}(A)$,
\begin{equation}\label{eq:cross-answer}
                  \cT^{xy}(A)=\cT^{xx}(A)a .
\end{equation}
The cross comparison is all of $G$ if and only if the identity and every generator pass it. In this case all four comparisons are all of $G$.
\end{lemma}

\begin{proof}
Allow formal symbols $(u,i,g)$ for $g\in G$ and identify two of them by
\begin{equation*}
            (u,i,g)\sim(v,j,h)\quad\Longleftrightarrow\quad gh^{-1}\in A^{uv}_{ij}.
\end{equation*}
The identity, inverse and product laws in \eqref{eq:arrow-laws} give an equivalence relation. Equivalent symbols have $i^g=j^h$, so each class has a well-defined row. Right multiplication of the last coordinate preserves equivalence. Taking $u_i$ to be the class of $(u,i,1)$ gives $u_i^g=v_j$ precisely for the specified arrows.

A path of three arrows, forward, backward and forward, gives the rectangle inclusion in \eqref{eq:table-law}. The same composition of matches works for whole lists since each intermediate permutation visits every row. In particular, multiplying a match by $a^{-1}$ on the right gives a source stabilizer, and every source stabilizer followed by $a$ is a match. If the identity passes, then $x_i=y_i$ for every $i$. All comparisons are now the same subgroup, which is $G$ as soon as it contains the generators.
\end{proof}

The symbols in this proof can be useful even when the action is too large to construct. Every test in the lemma is a row lookup and a membership test in a coset, available by Lemma~\ref{lem:presentations-sift}. Thus one can always exhibit an element that fails a nonfull comparison without finding a single match.
\fi

\section{A test in a quotient}\label{sec:projecting-comparisons}
\ifoutline\else
Suppose $S\trianglelefteq G$ fixes the rows pointwise. Forgetting the action of $S$ on the contents of the rows amounts to allowing a separate correction from $S$ at each row. The effect can be seen in a list of two bits. Let $S=G$ have order two, with its generator flipping both bits. Then $(0,0)$ cannot be carried to $(0,1)$, although each target bit can be attained separately. On taking images of the entries modulo $S$, even the identity passes. Only the implication from a match to a projected match is automatic.

% PP Pseudo-Proofs/8_restriction/1_tables.md#8_restriction/1_tables::lem::images
\begin{lemma}\label{lem:arrow-images}
Let $\bar A$ consist of the images of all entries in $G/S$, leaving empty entries empty. These are transporter tables on $I$.
\begin{enumerate}[(a)]
\item If some element of $G/S$ fails the projected cross comparison, any restriction for that comparison pulls back to a restriction for $A$.
\item If every element passes, fix $g\in G$, a row $i$ and a direction $uv$. One can find $s_i\in S$ with $s_i g\in A^{uv}_{i,i^g}$. The set of all such corrections is
\begin{equation}\label{eq:row-repairs}
       J_i^u s_i,\qquad J_i^u=S\cap A^{uu}_{ii}.
\end{equation}
\end{enumerate}
The tests, lifts and kernel computations outside the search for the projected restriction take polynomial time on the given presentations and tables.
\end{lemma}

\begin{proof}
The action on $I$ factors through $G/S$, and the remaining laws in \eqref{eq:arrow-laws} survive application of the quotient map. Every match projects to a match. In (a) a full answer is impossible. Rejection therefore proves emptiness upstairs, and a proper coset has a preimage of the same index. Lift a representative and generators, adjoining the whole kernel by Lemma~\ref{lem:presentations-maps}. This pullback works for any necessary comparison $B$ in $G/S$, even on different rows, provided the image of $\cT^{xy}(A)$ lies in $\cT^{xy}(B)$ and some element of $G/S$ fails $B$.

In (b) Lemma~\ref{lem:arrow-symbols} applies to all four directions. If $A^{uv}_{i,i^g}=Bz$, lift the image of $gz^{-1}$ inside $B$, obtaining $b$. Then $bz=s_i g$ for $s_i=bzg^{-1}\in S$. A second correction $s$ works exactly when $s s_i^{-1}\in J_i^u$, by composing the corresponding arrows. The group in \eqref{eq:row-repairs} is $\ker(A^{uu}_{ii}\to G/S)$, computed on the stabilizer of the symbol $u_i$. In particular its computation calls for no general coset intersection.
\end{proof}

Case (a) will lead to a single descent to a smaller group. In case (b) we must ask whether one $s$ works in every row. For a fixed $g$, this is the question whether the cosets in \eqref{eq:row-repairs} have a common element. We can recover the whole answer even if we find only one correction at a time.

% PP Pseudo-Proofs/8_restriction/1_tables.md#8_restriction/1_tables::lem::fibers
\begin{lemma}\label{lem:restore-fibers}
Suppose we can find a cross match above any prescribed element of $G/S$ and generate $S\cap\cT^{xx}(A)$. A match above the identity and one above each quotient generator suffice to recover the full cross comparison.
\end{lemma}

\begin{proof}
Take a match $a$ above the identity and a match $a_q$ above each generator $q$. By \eqref{eq:cross-answer}, $a_q a^{-1}$ fixes the source and has image $q$. From any source stabilizer remove a word in these lifts with the same image. The remainder belongs to the supplied kernel. Thus the lifts and kernel generators give all of $\cT^{xx}(A)$, and its translate by $a$ is the required answer.
\end{proof}
\fi

\section{Pairs of block bijections}\label{sec:block-bijections}
\ifoutline\else
We now construct the lists from the two cosets in $\CI(H)$. Let $H\in\widehat\Gamma_d$ act faithfully on $s$ points, and fix an $H$-invariant partition $\cB$. Write $P$ for the permutation group induced on $\cB$ and $L_\alpha$ for the action on a block $\alpha$ of its setwise stabilizer $H_\alpha$. The choice of the partition can wait. For now the question is which groups besides $P$ and the $L_\alpha$ we shall have to use.

% PP Pseudo-Proofs/8_restriction/1_tables.md#8_restriction/1_tables::def::cover
\begin{definition}\label{def:block-cover}
A \emph{paired cover} is a subgroup $\widetilde G\Le H^2$ whose coordinates induce the same permutation of $\cB$. Let $P_0\Le P$ be the common image and $K_0$ the kernel on blocks. For $\alpha\in\cB$ put
\begin{equation}\label{eq:block-kernels}
         F_\alpha=\ker(K_0\longrightarrow L_\alpha^2),\qquad
         \bigcap_{\alpha\in\cB}F_\alpha=1 .
\end{equation}
During one search the \emph{current group} $G$ and its block kernel $K$ have the form
\begin{equation}\label{eq:current-group}
 G=\widetilde G/R,\qquad K=K_0/R,\qquad
 R\trianglelefteq\widetilde G,\quad R\Le K_0,\qquad G/K\simeq P_0 .
\end{equation}
The rows of the current tables carry an action through $P_0$.
\end{definition}

Indeed, a member of every $F_\alpha$ fixes all points in both coordinates. Each $F_\alpha$ is normal in $K_0$ and $F_\alpha^g=F_{\alpha^g}$ for $g\in\widetilde G$, where $D^g=g^{-1}Dg$. The original blocks, their kernels and the two copies of the faithful domain stay available throughout the search. The row set $I$ can change. In particular, when passing to a quotient we shall use the trivial intersection in \eqref{eq:block-kernels} on the original cover. The images of the kernels in a quotient need not have trivial intersection.

% PP Pseudo-Proofs/8_restriction/1_tables.md#8_restriction/1_tables::lem::pair
\begin{lemma}\label{lem:block-pair}
One call to $\CI(P)$ and polynomial work either reject an instance of $\CI(H)$ or reduce it to
\begin{equation}\label{eq:block-pair}
           a^{-1}b=z,\qquad (a,b)\in\widetilde G,
           \qquad z\in H\ \text{fixing every block setwise}.
\end{equation}
For any paired cover and any such $z$, the equation is a cross comparison on $\cB$ with $R=1$. Each entry in the four tables costs at most one call to $\CI(L_\alpha^2)$ for its source block $\alpha$ and polynomial work on the original permutation data.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:presentations-agreement} to the two input cosets with the map to $P$. If agreement is possible, retain the entire coset $\widetilde G(u_0,v_0)$ of pairs in \eqref{eq:paired-coset}. Its two entries $au_0,bv_0$ are equal just when $a^{-1}b=u_0v_0^{-1}$. The representatives have identical block permutations, so $z=u_0v_0^{-1}$ fixes every block.

For an arbitrary paired cover take $x_\alpha=1_\alpha$ and $y_\alpha=z|_\alpha$, bijections of $\alpha$ to itself. The pair $(a,b)$ sends a bijection $c$ on $\alpha$ to $a^{-1}cb$ on the common image block, using the appropriate restrictions. The map first returns to $\alpha$ along $a^{-1}$ and leaves along $b$. Following it by the action of $(a',b')$ gives $(aa')^{-1}c(bb')$. Thus we have a right action, its transporters obey \eqref{eq:arrow-laws}, and comparing the two lists is exactly \eqref{eq:block-pair}.

To compute an entry from $\alpha$ to $\beta$, find a pair $t$ taking $\alpha$ to $\beta$ by orbit search. If none exists the entry is empty. Otherwise pull the target on $\beta$ back by $t^{-1}$. The source $c$ and the resulting target $c'$ belong to $L_\alpha$, since both are restrictions of elements of $H$ returning $\alpha$ to itself. Map $\widetilde G_\alpha$ to its joint image in $L_\alpha^2$. Write $\diag(L_\alpha)=\{(h,h):h\in L_\alpha\}$. On this image the test on the local coordinates is
\begin{equation}\label{eq:local-diagonal}
       a^{-1}cb=c'
       \quad\Longleftrightarrow\quad
       (a,b)\in(c,1)\diag(L_\alpha)(c'^{-1},1).
\end{equation}
Indeed the elements on the right are $(chc'^{-1},h)$ for $h\in L_\alpha$. This set is a right coset of the conjugate $(c,1)\diag(L_\alpha)(c^{-1},1)$ of the diagonal. Intersect with the joint image, take the full preimage in $\widetilde G_\alpha$ and restore $t$ on the right. Lemma~\ref{lem:presentations-maps} retains the entire kernel of the local action.
\end{proof}

The two copies of a block in \eqref{eq:local-diagonal} have a simple purpose. The diagonal uses a single $h$ to prescribe both coordinates. A common element of the two projected images, with unrelated lifts in the two coordinates, would lose this information.
\fi

\section{Returning to the original blocks}\label{sec:block-restarts}
\ifoutline\else
If we have just found a necessary condition on a pair, we might try to impose it separately in every old entry. Formula~\eqref{eq:restrict-table} would then ask us to solve intersections in the group of pairs on the full domain. There is a less expensive way to use the condition. The new subgroup still acts by pairs of block bijections, so we can build its tables afresh.

% PP Pseudo-Proofs/8_restriction/1_tables.md#8_restriction/1_tables::prop::restart
\begin{proposition}\label{prop:block-restart}
Fix $\cB$. Suppose one can find a restriction for the block comparison in Lemma~\ref{lem:block-pair} for every paired cover and every block-fixing $z\in H$. After agreement in $P$, at most $1+\lfloor 2\log|H|\rfloor$ searches for a restriction suffice to compute the full intersection in $H$.
\end{proposition}

\begin{proof}
Retain the candidate coset $\widetilde G(u_0,v_0)$ with $z=u_0v_0^{-1}$. Rejection ends the calculation. If all pairs pass, projection to either coordinate gives the intersection, since every pair now has equal entries and every common element is still represented. Project the representative and compress the projected generators on the original $s$ points.

Otherwise the restriction has the form $C(a_*,b_*)$ with $C<\widetilde G$. Replace the coset and target by
\begin{equation}\label{eq:restart}
           C(a_*u_0,b_*v_0),\qquad z'=a_*z b_*^{-1}.
\end{equation}
For $(a,b)\in C$ the equation $(aa_*)^{-1}bb_*=z$ is equivalent to $a^{-1}b=z'$. Thus no match is lost, and $z'$ fixes every block because $a_*$ and $b_*$ agree there. Even if $C$ relates the two coordinates within the kernel on blocks, Lemma~\ref{lem:block-pair} applies with the same $H,\cB$ and $L_\alpha$. Take $C$ as the new paired cover, set $R=1$ and recompute $P_0,K_0$ and the $F_\alpha$. Construct the tables in $C$ and search again.

Each update in \eqref{eq:restart} at least halves the subgroup order, initially at most $|H|^2$. At order one the comparison is empty or full. This gives the count. Compress by Lemma~\ref{lem:presentations-sift} after each update.
\end{proof}

\begin{figure}[htbp]
 \centering
 \begin{tikzpicture}[font=\small,text=Ink,x=1cm,y=1cm,
   data/.style={draw=Ink!65,rounded corners=2pt,align=center,minimum height=.93cm,inner xsep=7pt},
   coverbox/.style={data,draw=Accent!90,fill=Accent!6},
   note/.style={font=\footnotesize,text=Accent,fill=white,inner sep=2pt}]
 \node[coverbox] (cover) at (0,0) {Paired cover\\$\widetilde G$};
 \node[data] (first) at (4.25,0) {Current tables\\$G=\widetilde G/R$};
 \node[data] (next) at (8.6,0) {Necessary test\\in $G/S$};
 \node[coverbox] (new) at (0,-1.94) {Rebuild on $\cB$\\in $C<\widetilde G$};
 \node[data] (coset) at (8.6,-1.94) {A proper coset\\in a quotient};
 \draw[gi arrow] (cover) -- node[note,above] {$R=1$} (first);
 \draw[gi arrow] (first) -- node[note,above] {project} (next);
 \draw[gi arrow] (next) -- node[note,right] {one descent} (coset);
 \draw[gi arrow] (coset) -- node[note,above] {take the full preimage} (new);
 \draw[gi arrow] (new) -- node[note,right] {restart} (cover);
\end{tikzpicture}
\space
 \caption{A search can pass through several quotients. The first proper coset found in any of them returns to the paired cover. Only there do we start another search.}
 \label{fig:restriction}
\end{figure}

If a quotient comparison fails somewhere, we pull back just one restriction, as in Figure~\ref{fig:restriction}. When a projected comparison is full, we instead have to reconcile the corrections in \eqref{eq:row-repairs}. When the nontrivial block kernel $K$ has trivial solvable radical, we shall extend a conjugation map from one minimal normal subgroup of $K$ in each connected component. For a nontrivial radical we use an elementary abelian layer to test a vector of row corrections modulo common translations.
\fi
\chapter{Links between nonabelian factors}\label{ch:nonabelian-layers}
\ifoutline\else
Suppose that two choices of correction are tied to one another. For example, the freedom in a particular row might be to use the same element of a simple group in two places. Another row may tie the second place to a third, with an automorphism between them. A path now carries a choice from one end to the other. If the path closes, the choice we made at its starting point has to survive the trip.

There are two difficulties in applying this picture to the tables of Chapter~\ref{ch:block-comparisons}. We have to show that the dependencies really are given by links of this kind, and the candidate permutation can move the path itself. Following \citet[Section~5.5]{ADS26}, we first impose all the constraints visible at one factor. We shall see why the residual constraints can be checked by specifying a map at just one vertex of each connected component. The classical table algorithm of Proposition~\ref{prop:short-tables} will carry out the checks.
\fi

\section{The choice of a normal subgroup}\label{sec:conjugation-images}
\ifoutline\else
Use the cover and the current quotient in \eqref{eq:current-group}. In this chapter $K\ne1$ has trivial solvable radical. For a minimal normal subgroup $D$ of $K$, the permutations of its simple factors and the automorphisms between them together describe the action of $K$ on $D$. We select the subgroups on which this action has largest order.

% PP Pseudo-Proofs/9_structure/1_factors.md#9_structure/1_factors::def::layer
\begin{definition}\label{def:conjugation-layer}
For each minimal normal subgroup $D$ of $K$ put $C_D=C_K(D)$ and $Q_D=K/C_D$. Take $\cD$ to consist of \emph{all} the subgroups $D$ maximizing $|Q_D|$, and put
\begin{equation}\label{eq:chosen-layer}
                     S=\prod_{D\in\cD} D .
\end{equation}
Write $g_D:D\to D^g$ for conjugation by $g\in G$. We compose maps from left to right.
\end{definition}

By Lemma~\ref{lem:chief-shape} each $D$ is a direct product $T^r$ for some nonabelian simple group $T$. The group $K$ is transitive on these $r$ factors, since the product on an orbit is normal in $K$. Distinct minimal normal subgroups commute, and each meets the product of the others in its trivial center. Thus \eqref{eq:chosen-layer} is a direct product. Conjugation by $G$ preserves the orders of the corresponding images and permutes $\cD$, so $S\trianglelefteq G$. As $K$ fixes each $D$, the action on $\cD$ factors through the same $P_0$ as the action on the rows.

The following two facts of \citet[Lemma~5.14]{ADS26} explain the selection. The first controls the cost at one vertex. The second will force the row stabilizers to project onto every vertex.

% PP Pseudo-Proofs/9_structure/1_factors.md#9_structure/1_factors::lem::maximal
\begin{lemma}\label{lem:maximal-conjugation}
For every $D\in\cD$ the following assertions hold.
\begin{enumerate}[(a)]
\item Some original block $\alpha$ satisfies $F_\alpha\Le\ker(K_0\to K\to Q_D)$. In particular,
$|D|\Le |Q_D|\Le |L_\alpha|^2$.
\item There is no surjection $K/S\to Q_D$.
\end{enumerate}
\end{lemma}

\begin{proof}
Identify $Q_D$ with a subgroup of $\Aut(D)$ containing $\Inn(D)$. Every nontrivial normal subgroup of $Q_D$ contains $\Inn(D)$. Indeed a nontrivial intersection with $\Inn(D)$ is the whole of $\Inn(D)$ by minimality of $D$ in $K$. A subgroup normal in $Q_D$ and meeting $\Inn(D)$ trivially centralizes it. An automorphism centralizing all inner automorphisms sends every element to one inducing the same inner automorphism and is therefore the identity, since $Z(D)=1$.

Consequently, under any surjection onto $Q_D$, a nonempty finite family of normal subgroups with trivial intersection has a member with trivial image. Otherwise the images all contain the perfect group $\Inn(D)$. Taking successive commutators still gives an image containing $\Inn(D)$, as in Lemma~\ref{lem:perfect-image}, while the commutator subgroup so obtained lies in the trivial intersection. For a family of one member the assertion is immediate.

Apply this observation to the original kernels in \eqref{eq:block-kernels}. The map onto $Q_D$ factors through $K_0/F_\alpha$ for some $\alpha$. This quotient embeds in $L_\alpha^2$ and $Q_D$ contains a copy of $D$, proving (a).

For (b) use the centralizers $C_E$ of \emph{all} minimal normal subgroups $E$ of $K$. Their intersection is trivial, since otherwise it would contain and centralize some such $E$. A surjection from $K/S$ would give one from $K$ factoring through $Q_E$ for some $E$. Thus $|Q_E|\Ge|Q_D|$, so equality holds and $E\in\cD$. The induced map on $Q_E$ is an isomorphism. Yet $E$ has nontrivial image in $Q_E$ and trivial image in $K/S$.
\end{proof}

% PP Pseudo-Proofs/9_structure/1_factors.md#9_structure/1_factors::lem::joint
\begin{lemma}\label{lem:joint-conjugation}
For $D=T^r$ let $B_D$ be the conjugation image of its stabilizer $G_D$. For some original block $\alpha$,
\begin{equation}\label{eq:joint-conjugation}
     G_D/C_D\hookrightarrow P_0\times B_D,\qquad
     \deg B_D\Le 3rd\log d,\qquad r\Le 2\log |L_\alpha|.
\end{equation}
The groups lie in $\widehat\Gamma_d$. All actions, including that on $\cD$, take $(\mathfrak q_d N)^{O(1)}$ time on $N$ input bits.
\end{lemma}

\begin{proof}
The joint kernel in $G_D$ is $K\cap C_G(D)=C_D$. The two images belong to $\widehat\Gamma_d$ by Lemma~\ref{lem:presentations-section} applied to the paired cover. The bound on $r$ follows from $2^r\Le |D|$ and Lemma~\ref{lem:maximal-conjugation}(a). We have no need for $G_D$ to stabilize the particular block $\alpha$ giving this estimate.

Proposition~\ref{prop:quotient-algorithms} supplies the minimal normal subgroups, their simple factors and their centralizers. Compute orders and identify conjugates under each generator by Lemma~\ref{lem:presentations-sift}. There are at most $\log|K|$ vertices, so orbits, point stabilizers and transport between vertices take polynomial time. Identify isomorphic copies of each $T$ with one model by Proposition~\ref{prop:effective-letters}. Conjugation permutes the factors of $D$ and acts by isomorphisms between them. Use the disjoint union $Y_D$ of $r$ copies of the domain $Y(T)$ in \eqref{eq:compact-action}. A permutation fixing every letter preserves every factor and acts trivially on each. This gives the faithful action in \eqref{eq:joint-conjugation}. The same identifications represent maps between different vertices by bijections respecting composition and inversion.
\end{proof}

In particular, $B_D$ is the actual image. The ambient group $\Aut(T)\wr S_r$ may allow more factor permutations than the input, and we have made no assumption on its composition factors.
\fi

\section{The test at one factor}\label{sec:individual-test}
\ifoutline\else
Test the image of the tables $A$ modulo $S$ by Lemma~\ref{lem:arrow-symbols}. If some element fails, descend to that quotient and return the restriction by Lemma~\ref{lem:arrow-images}(a). Henceforth every element passes in the quotient. We would like to choose one correction in $S$ that works throughout the list. For a first test insist on keeping the action on a single $D$, allowing any further adjustment in $K$ that leaves this action unchanged.

% PP Pseudo-Proofs/9_structure/1_factors.md#9_structure/1_factors::def::individual
\begin{definition}\label{def:individual}
For $D,D'\in\cD$ the \emph{individual comparison} has entries
\begin{equation}\label{eq:individual}
 U^{uv}_{DD'}=\{g\in G:D^g=D',\quad
          g\in C_D A^{uv}_{i,i^g}\text{ for all }i\in I\}.
\end{equation}
The multiplier in $C_D$ can depend on the row.
\end{definition}

Any match of $A$ passes the individual comparison. Although the definition still mentions every row, we can compute each entry in the group at its source vertex.

% PP Pseudo-Proofs/9_structure/1_factors.md#9_structure/1_factors::lem::individual_tables
\begin{lemma}\label{lem:individual-tables}
The four tables $U$ on $\cD$ satisfy \eqref{eq:arrow-laws}. Besides Lemma~\ref{lem:joint-conjugation} and polynomial work, each entry needs at most one compatible table on $|I|$ rows in a subgroup of $P_0\times B_D$.
\end{lemma}

\begin{proof}
If $D^g=D'$, then $C_D^g=C_{D'}$. Given successive arrows $g,h$, choose adjustments $c\in C_D$ and $c'\in C_{D'}$ making $cg$ and $c'h$ pass the appropriate successive rows of $A$. The product is $c(gc'g^{-1})gh$ and the first two factors belong to $C_D$. Neither moves the initial row. This proves composition in \eqref{eq:individual}. Inversion uses the same conjugation identity and identities are present. Thus the laws in \eqref{eq:arrow-laws} hold, and each nonempty entry is a coset by the argument of \eqref{eq:ternary}.

Find $z$ carrying $D$ to $D'$ or return the empty entry. Write a candidate as $hz$ with $h\in G_D$. For $\pi:G_D\to G_D/C_D$ use the table
\begin{equation}\label{eq:individual-table}
          T_{ij}=\pi\bigl((A^{uv}_{i,j^z}\cap G_Dz)z^{-1}\bigr).
\end{equation}
Inside an entry $Bb$ the requirement of sending $D$ to $D'$ is just transport from $D$ to $(D')^{b^{-1}}$ in $B$. Thus an orbit and a point stabilizer suffice for the intersection in the formula. Before projection the entries satisfy the rectangle law by \eqref{eq:restrict-table}. Taking a lift in each of three entries and projecting their product proves the law after projection. The row action is defined on the quotient since $C_D\Le K$.

For $j=i^h$, membership of $\pi(h)$ in \eqref{eq:individual-table} means exactly that $hz\in C_D A^{uv}_{i,i^{hz}}$. Solve the table by Proposition~\ref{prop:short-tables} on the joint image in \eqref{eq:joint-conjugation}, take the preimage including $C_D$, and multiply by $z$ on the right.
\end{proof}

% PP Pseudo-Proofs/9_structure/1_factors.md#9_structure/1_factors::lem::individual_repair
\begin{lemma}\label{lem:individual-repair}
If an element of $G$ fails the cross comparison of $U$, a restriction for $A$ follows either from a single descent to $G/S$ or by recovering the full cross comparison of $U$ directly.
\end{lemma}

\begin{proof}
Project the entries of $U$ modulo $S$. A failure there allows one descent and a return by Lemma~\ref{lem:arrow-images}(a), since the projected comparison is necessary. Otherwise fix $g$ and for each $D$ lift its image in $U^{xy}_{D,D^g}$ to $s^{(D)}g$ with $s^{(D)}\in S$. Form $s$ by keeping just the $D$-coordinate of $s^{(D)}$ for each $D$. Then
\begin{equation*}
        s(s^{(D)})^{-1}\in\prod_{E\ne D}E\Le C_D ,
\end{equation*}
so $sg$ passes all individual tests at once.

For the source stabilizer let $p_D:S\to D$ be the coordinate projection. Again changing any other coordinate has no effect on the test at $D$. It follows that
\begin{equation*}
      S\cap\cT^{xx}(U)=\prod_{D\in\cD}p_D(U^{xx}_{DD}\cap S).
\end{equation*}
Each intersection on the right is a kernel. Projection in the given direct product is computed by sending generators of $D$ to themselves and those of every other factor to the identity. Lemma~\ref{lem:restore-fibers} now gives the cross answer for $U$. By hypothesis this coset is proper, and it contains every match of $A$.
\end{proof}
\fi

\section{The graph of a row stabilizer}\label{sec:row-links}
\ifoutline\else
We are left with two fullness assumptions. Every element passes the image of $A$ modulo $S$, and every element of $G$ passes $U$. Lemma~\ref{lem:arrow-symbols} gives both statements in all four directions. We now recover the information lost by allowing the multipliers in \eqref{eq:individual} to vary with the row.

% PP Pseudo-Proofs/9_structure/2_links.md#9_structure/2_links::def::links
\begin{definition}\label{def:row-links}
For a row $i$ of list $u$ put
\begin{equation}\label{eq:row-groups}
           K_i^u=K\cap A^{uu}_{ii},\qquad J_i^u=S\cap K_i^u .
\end{equation}
On the vertex set $\cD$ draw a \emph{link} $e=(i,D,E)$ from $D$ to $E$, $D\ne E$, when the projection of $J_i^u$ on $D\times E$ is the graph of an isomorphism $\theta_e^u:D\to E$. Take both directions with inverse labels, retaining the row index even for parallel edges. Write $e^g=(i^g,D^g,E^g)$.
\end{definition}

The notation $J_i^u$ agrees with \eqref{eq:row-repairs}. A vertex can itself be a product of many simple groups. It may therefore seem possible to have some of its simple factors tied to another vertex and the rest free. The two fullness assumptions rule out exactly this possibility.

% PP Pseudo-Proofs/9_structure/2_links.md#9_structure/2_links::lem::diagonal
\begin{lemma}\label{lem:row-diagonals}
Each $J_i^u$ projects onto every $D$. For $D\ne E$ the pair image is full or the graph of a link, and
\begin{equation}\label{eq:row-diagonals}
     J_i^u=\{s\in S:p_E(s)=p_D(s)^{\theta_e^u}\text{ for every link }e=(i,D,E)\}.
\end{equation}
In particular $N_S(J_i^u)=J_i^u$. The links and their labels can be computed from the given tables.
\end{lemma}

\begin{proof}
Fix $i,u,D$. Apply fullness modulo $S$ to the image of $k\in K$ and fullness in \eqref{eq:individual} to $k$ at $D$. As $k$ fixes the row and the vertex, we can adjust $k$ into $K_i^u$ both by an element of $S$ and by an element of $C_D$. Thus
\begin{equation}\label{eq:two-fullness}
                   K_i^u S=K,\qquad K_i^u C_D=K .
\end{equation}
The second identity maps $K_i^u$ onto $Q_D$. Its normal subgroup $J_i^u$ has image in $\Inn(D)$ because the other factors of $S$ centralize $D$. A trivial image would induce a surjection $K_i^u/J_i^u\simeq K/S\to Q_D$ by the first identity, contrary to Lemma~\ref{lem:maximal-conjugation}(b). The image therefore contains all of $\Inn(D)$ by the proof of that lemma. Since $D$ is centerless, this is full projection on $D$.

Apply Proposition~\ref{prop:diagonals} to the simple direct factors of $S$. No diagonal class contains two simple factors of the same $D$, by the surjectivity just proved. Common classes between the factors of $D$ and those of $E$ therefore give a partial matching. It is invariant under $K_i^u$, which preserves both vertices and normalizes $J_i^u$. By \eqref{eq:two-fullness} its action on the simple factors of $D$ is transitive, and the same holds for $E$. If the matching is nonempty, its two sets of endpoints must be the entire sets. The identifications then give an isomorphism $D\to E$. An empty matching gives the full product. All the links together impose exactly the equalities in the diagonal classes, proving \eqref{eq:row-diagonals}.

If $(a,b)$ normalizes the graph of $\theta:D\to E$, then for every $t\in D$,
\begin{equation*}
          (a^\theta)^{-1}t^\theta a^\theta=b^{-1}t^\theta b .
\end{equation*}
Thus $b=a^\theta$ since $Z(E)=1$. A normalizer in $S$ has to satisfy every link and hence belongs to $J_i^u$. This includes the case of vertices without links.

Compute the groups in \eqref{eq:row-groups} as kernels and project generators to each pair of vertices. The order distinguishes a graph from the full product. In the graph case lift generators of $D$ within the projected subgroup and read off their unique images in $E$. These maps between products of simple groups act on the domains of Lemma~\ref{lem:joint-conjugation} by the same identifications.
\end{proof}

For general group actions, carrying the stabilizer of a point to the stabilizer of another need not carry the first point to the second. In our situation we already have a separate correction for each row. The normalizer calculation shows when we can discard every one of them. The following is the right-action form of \citet[Lemma~5.15]{ADS26}.

% PP Pseudo-Proofs/9_structure/2_links.md#9_structure/2_links::lem::criterion
\begin{lemma}\label{lem:link-criterion}
Every $g\in G$ carries the underlying graph for $u$ to that for $v$ by $e\mapsto e^g$, disregarding the isomorphism labels. It belongs to $\cT^{uv}(A)$ precisely when
\begin{equation}\label{eq:link-criterion}
                \theta_e^u g_E=g_D\theta_{e^g}^v
                     \qquad\text{for every }e=(i,D,E).
\end{equation}
\end{lemma}

\begin{proof}
Choose $s^{(i)}\in S$ with $s^{(i)}g$ passing row $i$, using Lemma~\ref{lem:arrow-images}(b). By \eqref{eq:arrow-laws} and normality of $S$, conjugation by this arrow sends $J_i^u$ into $J_{i^g}^v$, and the inverse arrow gives the reverse inclusion after conjugation back. Thus the arrow carries each pair projection onto its counterpart. Since $S$ fixes the rows and the vertices, this proves the assertion about the underlying graphs. In particular, taking $g=1$ identifies the two edge sets.

Conjugation by $g$ sends a pair on the graph of $\theta_e^u$ to $(t^{g_D},(t^{\theta_e^u})^{g_E})$. By \eqref{eq:row-diagonals} the equations in \eqref{eq:link-criterion} are exactly the assertion that $(J_i^u)^g=J_{i^g}^v$ for every row. A match has this property. Conversely, comparing this equality with the one for $s^{(i)}g$ gives $s^{(i)}\in N_S(J_i^u)=J_i^u$. Removing this source stabilizer leaves $g$ itself passing the row.
\end{proof}
\fi

\section{Extending one map}\label{sec:root-tables}
\ifoutline\else
On the common graph choose a root $D_0$. Once we know which edges go where, specifying a map at $D_0$ forces a map at the next vertex by \eqref{eq:link-criterion}. The first real test occurs where two paths meet. A path returning to an old vertex is one such meeting, with the path of length zero at that vertex.

% PP Pseudo-Proofs/9_structure/2_links.md#9_structure/2_links::def::roots
\begin{definition}\label{def:root-tables}
Let $\cC$ be the component of $D_0$. Put $g\in V^{uv}_{D_0D_1}$ if $D_0^g=D_1$ and there exist isomorphisms $\phi_D:D\to D^g$ for $D\in\cC$ satisfying
\begin{equation}\label{eq:root-family}
    \phi_{D_0}=g_{D_0},\qquad
    \theta_e^u\phi_E=\phi_D\theta_{e^g}^v\qquad(e=(i,D,E)\text{ in }\cC).
\end{equation}
These are the \emph{root tables}. Only the map at $D_0$ is prescribed by conjugation.
\end{definition}

For example, suppose $g$ fixes the graph pointwise. Around a cycle based at the root let $\Theta^u,\Theta^v$ be the products of the respective labels in traversal order. The root map must satisfy $\Theta^u\phi_{D_0}=\phi_{D_0}\Theta^v$. Even a cycle of length two, using two distinct rows, can impose a nontrivial equation. Figure~\ref{fig:linked-cycle} illustrates the comparison at their common endpoint.

\begin{figure}[htbp]
 \centering
 \begin{tikzpicture}[font=\small,text=Ink,x=1cm,y=1cm,
  group/.style={draw=Ink,fill=white,circle,minimum size=9mm,inner sep=2pt},
  alt/.style={gi arrow,dashed,draw=Ink},
  tag/.style={font=\footnotesize,align=center,text=Ink,inner sep=2pt}]
  \node[group,fill=Accent!9] (d) at (0,2.15) {$D_0$};
  \node[group] (e) at (4.18,2.15) {$E$};
  \node[group,fill=Accent!9] (dg) at (0,0) {$D_1$};
  \node[group] (eg) at (4.18,0) {$E^g$};
  \draw[gi arrow] (d) to[bend left=17] node[above] {$\theta_e^u$} (e);
  \draw[alt] (d) to[bend right=17] node[below] {$\theta_f^u$} (e);
  \draw[gi arrow] (dg) to[bend left=17] node[above] {$\theta_{e^g}^v$} (eg);
  \draw[alt] (dg) to[bend right=17] node[below] {$\theta_{f^g}^v$} (eg);
  \draw[gi arrow] (d) -- node[left] {$g_{D_0}$} (dg);
  \draw[gi arrow] (e) -- node[right] {$\phi_E$} (eg);
  \node[tag] at (8.7,2.14) {Proposals at the common endpoint};
  \node[align=center,draw=Accent!65,fill=Accent!5,rounded corners=2pt,inner sep=8pt] at (8.7,.83)
     {$(\theta_e^u)^{-1}g_{D_0}\theta_{e^g}^v$\\[4pt]$\stackrel{?}{=}$\\[4pt]$(\theta_f^u)^{-1}g_{D_0}\theta_{f^g}^v$};
\end{tikzpicture}
\space
 \caption{Two rows link the same vertices. The first edge determines the map at $E$. The second must give the same map. Both comparisons take place on the domain at $E$.}
 \label{fig:linked-cycle}
\end{figure}

% PP Pseudo-Proofs/9_structure/2_links.md#9_structure/2_links::lem::root_tables
\begin{lemma}\label{lem:root-tables}
The sets $V^{uv}_{D_0D_1}$ are four transporter tables. Each entry uses at most $|\cD|+1$ applications of Proposition~\ref{prop:short-tables} on subgroups of the joint image of $G_{D_0}/C_{D_0}$ in $P_0\times B_{D_0}$. Their row counts are polynomial in $d,|I|,1+\log|K|$.
\end{lemma}

\begin{proof}
If $g,h$ admit extensions $\phi,\psi$ in successive directions, the extension for $gh$ has maps $\phi_D\psi_{D^g}$ by \eqref{eq:root-family}. The identity family works for the identity and the inverse family works for $g^{-1}$. This proves the arrow laws and hence the coset assertion. The extension, when it exists, is unique because a path from the root forces each map. It depends only on the block permutation of $g$ and the root map. In particular, multiplication on the left by $C_{D_0}$ changes neither input.

Find $t$ with $D_0^t=D_1$ or declare the entry empty. We begin with $G_{D_0}t$. Adjoin a loop at each vertex with identity label in both lists, carried to the corresponding loop at its image. Let $\cC_j$ be the ball of radius $j$ about $D_0$. At the beginning of round $j$ the maps on $\cC_j$ are prescribed and the equations for all edges starting at distance less than $j$ hold. For $j=0$ only the root map has been specified. Each edge $e:D\to E$ starting in $\cC_j$ proposes the map
\begin{equation}\label{eq:proposal}
                       (\theta_e^u)^{-1}\phi_D\theta_{e^g}^v
                       \quad\text{on } E .
\end{equation}
Require all proposals at the same vertex to agree. The loop at an old vertex proposes the old map itself. The common proposals therefore extend the assignments to $\cC_{j+1}$ and satisfy every equation starting in $\cC_j$. When $\cC_j$ first fills the component, run one last round to check edges within the last sphere.

To impose this condition for every surviving parameter at once, use the domains $Y_D$ in Lemma~\ref{lem:joint-conjugation}. We use the same letters for isomorphisms and the induced bijections. For each edge with tail $D\in\cC_j$ take all pairs $(e,a)$ with $a\in Y_D$. A position of a binary string is an ordered pair of these pairs with a common terminal vertex. Its color in the source is
\begin{equation}\label{eq:root-color}
       \mathbf 1\{a^{\theta_e^u}=b^{\theta_f^u}\}
       \qquad\text{at } \bigl((e,a),(f,b)\bigr).
\end{equation}
Use the corresponding ball about $D_1$ and the labels for $v$ in the target. The current maps send $(e,a)$ to $(e^g,a^{\phi_D})$ and hence give a bijection of position sets. For a point $c$ of the common terminal domain take $a,b$ to be its inverse images along $e,f$. Preservation of color one says exactly that the two proposals in \eqref{eq:proposal} agree at $c$. Conversely a common bijection preserves equality and inequality. Faithfulness of the domains now gives equality of the proposed isomorphisms.

It remains to justify the group action used to compare these strings. At each radius, the partial equations are closed under composition and inversion by the same calculation as for the whole component, since the corresponding distances from the roots are preserved. Thus the successful parameters, if any, form a coset $Jt$, now writing $t$ for a surviving representative and $J$ for the subgroup for the source comparison fixing the root. It contains $C_{D_0}$. By uniqueness the partial maps for $J$ act on the source positions, with the action factoring through $J/C_{D_0}$. The assignment for $ht$ is the assignment for $h$ followed by that for $t$.

Compute the maps along paths for the generators and for $t$. Pull the target colors back by the bijection for $t$ and compare with \eqref{eq:root-color} under $J/C_{D_0}$, represented as in \eqref{eq:joint-conjugation}. This is a string instance of Proposition~\ref{prop:short-tables}. On success pull back the subgroup including $C_{D_0}$, lift the representative and multiply it by $t$ on the right. These are precisely the parameters that survive the round, proving the assertion inductively.

There are at most $|I||\cD|^2+|\cD|$ edges including the loops, each contributing at most $3rd\log d$ pairs $(e,a)$, where $r\Le\log|K|$. Squaring their total number bounds the number of positions. There are at most $|\cD|+1$ rounds, and only the rows $\cD$ remain in the resulting root tables.
\end{proof}
\fi

\section{Realizing the maps by conjugation}\label{sec:component-repairs}
\ifoutline\else
The calculation so far has produced abstract isomorphisms. At the root we can prescribe an actual conjugation by a lift of a quotient element. We still owe a reason why every other map forced by this prescription can be realized by adjusting the same lift. Here the separate row corrections that came for free from the first quotient test have a second use.

% PP Pseudo-Proofs/9_structure/2_links.md#9_structure/2_links::lem::propagation
\begin{lemma}\label{lem:root-propagation}
Fix $g\in G$ and a direction $uv$. Suppose $sg\in V^{uv}_{D_0,D_0^g}$ with $s\in S$. On the component of $D_0$ there is a unique assignment of correction coordinates $p_D(n)$ starting at $p_{D_0}(n)=p_{D_0}(s)$ for which $ng$ satisfies all the link equations there. The assignments on different components are independent.
\end{lemma}

\begin{proof}
Use the single-row corrections $s^{(i)}g$ from the proof of Lemma~\ref{lem:link-criterion}. Along $e=(i,D,E)$ set
\begin{equation}\label{eq:propagate-correction}
           p_E(n)=\bigl(p_D(n)p_D(s^{(i)})^{-1}\bigr)^{\theta_e^u}p_E(s^{(i)}) .
\end{equation}
To check the order of multiplication, $s^{(i)}g$ already carries the graph of $\theta_e^u$ to the required graph. The map $ng$ does so exactly when $n(s^{(i)})^{-1}$ normalizes the source graph in these coordinates. By the calculation in Lemma~\ref{lem:row-diagonals} this says precisely that $p_E(n)p_E(s^{(i)})^{-1}$ is the image of $p_D(n)p_D(s^{(i)})^{-1}$ under $\theta_e^u$.

Take the family in \eqref{eq:root-family} for $sg$ and follow a spanning tree out from the root. At the root conjugation by $ng$ gives the prescribed map, since the other coordinates centralize $D_0$. Whenever it gives the prescribed map at $D$, formula~\eqref{eq:propagate-correction} realizes at $E$ the unique extension along this edge. The coordinate realizing that map is unique since $Z(E)=1$. Thus the conjugations along the tree realize the entire family. Its other edges already satisfy the equations, and neither the path nor the choice of the single-row corrections affects the result. At an isolated root there is nothing further to assign. Coordinates on other components centralize all the vertices just used and leave the block permutation unchanged.
\end{proof}

% PP Pseudo-Proofs/9_structure/2_links.md#9_structure/2_links::prop::nonabelian
\begin{proposition}\label{prop:nonabelian-step}
If $K\ne1$ has trivial solvable radical, a restriction for $A$ can be found with at most one descent to $G/S$, with row set $I$ or $\cD$. Every local application of Proposition~\ref{prop:short-tables} uses a subgroup of one of the joint images in \eqref{eq:joint-conjugation}.
\end{proposition}

\begin{proof}
Return immediately on a failure in the image of $A$ by Lemma~\ref{lem:arrow-images}(a). Otherwise construct $U$ by Lemma~\ref{lem:individual-tables}. If $U$ has a cross failure, return by Lemma~\ref{lem:individual-repair}. Only when both comparisons are full do we construct $V$ by Lemma~\ref{lem:root-tables}.

Every match of $A$ belongs to the required root entry at every vertex by Lemma~\ref{lem:link-criterion}, using its actual conjugations for the family. If the image of $V$ modulo $S$ has a cross failure, descend on that comparison and return the lifted restriction. Otherwise fix a coset $Sg$. Choose one root per component and lift the image of $g$ in its root entry by Lemma~\ref{lem:arrow-images}(b). The lift can vary from root to root. Keep only its correction coordinate at the chosen root and apply Lemma~\ref{lem:root-propagation}. Multiplying the corrections on the disjoint components gives a single $ng$ satisfying \eqref{eq:link-criterion} in every row.

For the source stabilizer take $g=1$ and direction $xx$. On each component project $V^{xx}_{D_0D_0}\cap S$ to $D_0$, again calculating the intersection as a kernel. Extend generators of this projection by \eqref{eq:propagate-correction} with identity row corrections and put the identity on other components. Indeed in this case $p_E(n)=p_D(n)^{\theta_e^x}$, so extension is a homomorphism on the allowed root subgroup. Each extended generator is a match. Conversely every homogeneous match projects into this subgroup and is determined on the component by its root. Thus the extensions generate $S\cap\cT^{xx}(A)$. Lemma~\ref{lem:restore-fibers} recovers the full cross comparison.

Each descent is made on a necessary comparison with a known failure, so it returns a restriction and ends this search. The computations of individual and root entries give the asserted groups and leave only the indicated row sets for a descent.
\end{proof}
\fi
\chapter{A common translation}\label{ch:abelian-layers}
\ifoutline\else
Return to the two bits in Section~\ref{sec:projecting-comparisons}. The four possible pairs of changes form the plane $\F_2^2$. Applying the same element to both bits allows precisely the two changes on the diagonal. The sum of the bits vanishes on this diagonal and distinguishes its two cosets. We need only test whether the prescribed change has sum zero.

In a longer list the rows can move and their stabilizers can differ. The diagonal becomes the image of a linear map, and the sum of the bits gives way to a quotient space. We use the affine construction in the proof of \citet[Theorem~A.20]{HJ26} and its application to lists by \citet[Section~5.4]{ADS26}. To use the classical algorithm of Chapter~\ref{ch:vector-transport}, we must realize the linear action by a permutation source. We must also bring the comparison back to the original blocks, since the whole quotient space may involve every row.
\fi

\section{Independent changes of the rows}\label{sec:row-changes}
\ifoutline\else
Suppose now that $K$ in \eqref{eq:current-group} has nontrivial solvable radical. This radical is characteristic in $K$ and hence normal in $G$. Choose inside it a minimal nontrivial normal subgroup $S$ of $G$. By Lemma~\ref{lem:chief-shape}, $S$ is elementary abelian, and its characteristic $p$ is at most $d$ since $G\in\widehat\Gamma_d$. Proposition~\ref{prop:quotient-algorithms} and Lemma~\ref{lem:presentations-maps} give $S$ and its prime-field coordinates. Write $\bar G=G/S$ and $\bar K=K/S$. If the projected cross comparison fails anywhere, return the restriction obtained by a single descent as in Lemma~\ref{lem:arrow-images}(a). In the rest of the construction every element of $\bar G$ passes.

% PP Pseudo-Proofs/10_abelian/1_projections.md#10_abelian/1_projections::def::translations
\begin{definition}\label{def:row-translations}
Put $J_i=S\cap A^{xx}_{ii}$. In the space $U$ of \emph{independent corrections} the \emph{common translations} are the image of $\delta$, where
\begin{equation}\label{eq:common-translations}
 U=\bigoplus_{i\in I}S/J_i,\qquad
 \delta:S\longrightarrow U,\quad \sigma\longmapsto(\sigma+J_i)_{i\in I},
 \qquad W=U/\delta(S).
\end{equation}
We use addition in $S$ in vector formulas.
\end{definition}

% PP Pseudo-Proofs/10_abelian/1_projections.md#10_abelian/1_projections::lem::common
\begin{lemma}\label{lem:common-translations}
There are a computable affine action of $\bar G$ on $W$ and a vector $w\in W$ for which
\begin{equation}\label{eq:common-affine}
      Sg\cap\cT^{xy}(A)\ne\varnothing
           \quad\Longleftrightarrow\quad 0^{\bar g}=w,
           \qquad \bar g=Sg .
\end{equation}
If every $\bar g$ satisfies this equation, linear algebra and group lifts recover the full cross answer.
\end{lemma}

\begin{proof}
In the action of Lemma~\ref{lem:arrow-symbols} identify $x_i^\sigma$ with $\sigma+J_i$. Given $g\in G$ and $j=i^g$, take $a\in A^{xx}_{ij}\cap Sg$ by Lemma~\ref{lem:arrow-images}(b). Conjugation by $a$ carries $J_i$ onto $J_j$ and agrees with conjugation by $g$ on the abelian group $S$. Since $\sigma g=a(a^{-1}g)(g^{-1}\sigma g)$, the coordinate at $i$ is sent to the coordinate at $j$ by
\begin{equation}\label{eq:row-affine}
            \sigma+J_i\longmapsto \sigma^g+(a^{-1}g)+J_j .
\end{equation}
A different $a$ changes the offset $a^{-1}g\in S$ by an element of $J_j$. The maps describe the action on the symbol orbits, so they compose and give an affine action on $U$.

An element $\sigma\in S$ acts by translation by $\delta(\sigma)$, and the linear part for $g$ takes $\delta(\sigma)$ to $\delta(\sigma^g)$. Hence the action on $W$ factors through $\bar G$. By the projected identity we can take one representative of $A^{xy}_{ii}\cap S$ for every $i$. Their classes in the respective coordinates give the target $y_*\in U$. Let $w$ be its image in $W$. We can correct $g$ on the right precisely when
\begin{equation}\label{eq:common-system}
                     \delta(\sigma)=y_*-0^g\qquad\text{in }U
\end{equation}
has a solution, since $0^{g\sigma}=0^g+\delta(\sigma)$. As $gS=Sg$, this proves \eqref{eq:common-affine}.

Use the row lifts in \eqref{eq:row-affine} on generators to compute the matrices and offsets. The identity and generator tests decide whether the comparison is full. In that case solve \eqref{eq:common-system} above the identity and the quotient generators. The kernel of the projection of the source stabilizer is $S\cap\cT^{xx}(A)=\ker\delta$. The conclusion follows from Lemma~\ref{lem:restore-fibers}.
\end{proof}
\fi

\section{A permutation source for the moving sum}\label{sec:moving-source}
\ifoutline\else
In the linear part of \eqref{eq:row-affine}, $g$ conjugates the value and moves its summand from $i$ to $i^g$. We realize both actions on $|I|$ copies of the paired domain, one per row.

% PP Pseudo-Proofs/10_abelian/1_projections.md#10_abelian/1_projections::lem::moving
\begin{lemma}\label{lem:moving-source}
For nonempty $I$ the linear part on $W$ has a permutation source on $2s|I|$ points, where $s$ is the degree of the original faithful action of $H$.
\end{lemma}

\begin{proof}
Let $E$ be the preimage of $S$ in $\widetilde G$, so $E/R=S$. Write $\Omega$ for the disjoint union of the two original domains. On $I\times\Omega$ let $E^I$ act by independent permutations on the copies of $\Omega$. In addition let $h\in\widetilde G$ act by
\begin{equation}\label{eq:moving-source}
                         (i,a)^h=(i^h,a^h).
\end{equation}
This gives a copy of $\widetilde G$ since $I$ is nonempty and the paired action is faithful. Let $Y$ be the group generated by this copy and $E^I$. Both $E^I$ and $R^I$ are normal in $Y$, by normality on each copy and the simultaneous permutation of the copies.

Restrict the conjugation action on $E^I/R^I$ to the copy in \eqref{eq:moving-source}. Conjugating an element supported at $i$ moves its support to $i^h$ and conjugates its value by $h$. Thus we have exactly the moving sum $S^I$. Quotient by $\bigoplus_i J_i$ and then by $\delta(S)$ as in \eqref{eq:common-translations}. Both subspaces are invariant at their respective stages by \eqref{eq:row-affine}, and the linear action obtained factors through $\bar G$. All these operations are allowed in Definition~\ref{def:permutation-source}. Only the linear part needs this source.
\end{proof}

If $I$ is empty, the original comparison is full. Otherwise every subquotient of the linear module just constructed inherits its source. We shall use this observation even when the group acting on the subquotient is presented on a different set of points.
\fi

\section{Keeping a failed comparison}\label{sec:one-failure}
\ifoutline\else
A failure of \eqref{eq:common-affine} gives us a choice that was unavailable in the full transporter calculation of Lemma~\ref{lem:affine-descent}. On finding a failure in a quotient space we may discard the rest of the space. If the quotient test never fails, all the information we need lies in the discarded subspace.

% PP Pseudo-Proofs/10_abelian/1_projections.md#10_abelian/1_projections::lem::failure
\begin{lemma}\label{lem:simple-failure}
Assume ordinary transport as in Definition~\ref{def:ordinary-kernel} and suppose that some element fails \eqref{eq:common-affine}. Either we obtain a restriction using at most one relative affine transport over $P_0$, or we obtain a nonzero simple $\F_p\bar G$-module $V$ with representation $\rho$, a cocycle $c$ and a necessary equation
\begin{equation}\label{eq:failed-cocycle}
          c(g)=w'\quad(g\in\bar G),\qquad
          M=\rho(\bar K)\ne1,\qquad
          c(k)=c_M(\rho(k))\quad(k\in\bar K)
\end{equation}
for a cocycle $c_M$ on $M$. A failure remains. All modules inherit the source of Lemma~\ref{lem:moving-source}.
\end{lemma}

\begin{proof}
Work over the prime field. While the module is reducible, use Proposition~\ref{prop:module-factors} to find a proper nonzero invariant subspace $X$. Test the image of the affine equation modulo $X$. If it fails somewhere, keep just this quotient equation. If it holds everywhere, the identity puts the target in $X$ and the generators put all offsets there, by the cocycle law. Restrict to $X$. Either way the dimension decreases, all solutions survive and at least one failure remains. We reach a simple module without a change of acting group.

Write the resulting action as $v\mapsto v\rho(g)+c(g)$ for $g\in\bar G$. Compute $Z=\bar K\cap\ker\rho$ as the kernel of the linear action on $\bar K$ by Proposition~\ref{prop:quotient-algorithms}. It is normal in $\bar G$. If $c(Z)\ne0$, Lemma~\ref{lem:translation-kernel} solves this comparison completely by additive corrections. Indeed $c(Z)=V$, so the answer is nonempty. It is proper because some element fails, and its preimage gives a restriction.

If $c(Z)=0$, the affine action descends through $Z$. In particular $c$ on $\bar K$ depends only on its linear image. When $M=1$, the entire action therefore factors through $\bar G/\bar K=P_0$. Apply Proposition~\ref{prop:relative-affine} there and pull the answer back. Otherwise we have \eqref{eq:failed-cocycle}. Passage to invariant subspaces, quotients and acting images with trivial kernel action preserves the stated source throughout.
\end{proof}
\fi

\section{Projections from the original blocks}\label{sec:block-projections}
\ifoutline\else
The simple module in Lemma~\ref{lem:simple-failure} may be large compared with one block. We shall recover each vector from its projections, one per block. The projections must respect both parts of the affine action, since a trivial linear action can still leave a translation.

% PP Pseudo-Proofs/10_abelian/1_projections.md#10_abelian/1_projections::def::projections
\begin{definition}\label{def:block-projections}
Let $M_\alpha$ be the image of $F_\alpha$ under $K_0\to\bar K\xrightarrow{\rho} M$. Put
\begin{equation}\label{eq:block-subspaces}
      V_\alpha=V^{M_\alpha},\qquad
      [V,M_\alpha]=\Span_{\F_p}\{vz-v:v\in V,\ z\in M_\alpha\}.
\end{equation}
We call the projection onto $V_\alpha$ along $[V,M_\alpha]$ the \emph{block projection} $\Pi_\alpha$.
\end{definition}

The groups $M_\alpha$ are normal in $M$. Conjugation by $\rho(g)$ takes $M_\alpha$ to $M_{\alpha^g}$ because the $F_\alpha$ are carried along by the blocks. The next argument, from \citet[Lemma~5.11]{ADS26}, explains why the projection exists even when the characteristic divides $|M_\alpha|$.

% PP Pseudo-Proofs/10_abelian/1_projections.md#10_abelian/1_projections::lem::separate
\begin{lemma}\label{lem:separate}
The projections are defined and computable by linear algebra. They satisfy
\begin{equation}\label{eq:separate}
  \bigcap_\alpha\ker\Pi_\alpha=0,\qquad
  \Pi_\alpha\rho(g)=\rho(g)\Pi_{\alpha^g},\qquad
  c_M(z)\Pi_\alpha=0\quad(z\in M_\alpha).
\end{equation}
\end{lemma}

\begin{proof}
Restriction of a simple module to a normal subgroup is semisimple. Indeed the translates of one simple submodule are simple and together span a nonzero invariant subspace for the whole group. This is the entire module, and a sum of simple submodules is a direct sum of some of them. Apply this observation to $M\trianglelefteq\rho(\bar G)$ and then, on each simple summand, to $M_\alpha\trianglelefteq M$. On a simple $M_\alpha$-summand either the action is trivial or its fixed space is zero and the differences span the summand. The latter assertion follows since their span is a nonzero submodule. Thus
\begin{equation*}
                         V=V_\alpha\oplus[V,M_\alpha].
\end{equation*}
Generator matrices suffice to compute the two spaces in \eqref{eq:block-subspaces}. For the differences this follows by expanding $v(zz'-1)=vz(z'-1)+v(z-1)$ and using inverses. Conjugation carries both summands to the corresponding ones at $\alpha^g$, giving the middle identity of \eqref{eq:separate}. In particular $\Pi_\alpha$ commutes with $M$.

To see that the projections separate, enumerate the original blocks $\alpha_1,\ldots,\alpha_b$. Start with the preimage $E_0=E$ of $S$ used in Lemma~\ref{lem:moving-source} and put
\begin{equation}\label{eq:kernel-chain}
   E_j=E_{j-1}\cap F_{\alpha_j},\qquad
   [E_{j-1},F_{\alpha_j}]\Le E_j,\qquad E_b=1 .
\end{equation}
The commutator inclusion follows from normality in $K_0$, and the last equality from \eqref{eq:block-kernels}. On taking images in $E/R=S$, each successive section of the chain is still centralized by its corresponding $F_{\alpha_j}$. The point of starting \eqref{eq:kernel-chain} on the cover is that no intersection assertion about the images of the $F_\alpha$ is required.

Since $K_0$ fixes the rows, put $U_j=(E_j R/R)^I$ in the moving sum $S^I$. Each simple $M$-summand of $V$ is a simple $K_0$-subquotient $B/C$ of this sum, as $K_0$ maps onto $M$. Consider the induced filtration
\begin{equation*}
              \bigl((B\cap U_j)+C\bigr)/C,\qquad 0\Le j\Le b .
\end{equation*}
It runs from $B/C$ to zero and has just one nonzero successive quotient by simplicity. If the drop is at $j$, the subgroup $F_{\alpha_j}$ acts trivially on that quotient, since it acts trivially on $U_{j-1}/U_j$. Thus some $M_\alpha$ acts trivially on the given summand. For any $\beta$, the fixed space of $M_\beta$ in this summand is invariant under $M$ and is either the entire summand or zero. Accordingly $\Pi_\beta$ acts there as the identity or zero. Since each summand has at least one identity projection, their direct sum gives the first identity of \eqref{eq:separate}.

Finally take $z\in M_\alpha$ and a minimal normal subgroup $D$ of $M$. If $D\Le M_\alpha$, it fixes $c_M(z)\Pi_\alpha$ by definition. Otherwise $D\cap M_\alpha=1$ and the two normal subgroups commute. For $h\in D$ compare the offsets of $zh$ and $hz$ using \eqref{eq:affine-action}. Commuting the projection with the linear action gives
\begin{equation*}
        c_M(z)\Pi_\alpha(h-1)=c_M(h)(z-1)\Pi_\alpha=0 .
\end{equation*}
The projection kills the differences, so the last expression vanishes. Thus every minimal normal subgroup fixes the projected offset. Their product $\soc(M)$ is nontrivial and characteristic in $M$, hence normal in $\rho(\bar G)$. By faithfulness its fixed space in the simple module $V$ is zero. This proves the last identity.
\end{proof}
\fi

\section{An affine test on one block}\label{sec:affine-block-test}
\ifoutline\else
We return to the original blocks as rows. Each carries two vectors in its fixed space. Which group can act on one such space while remembering the movement of all the blocks?

% PP Pseudo-Proofs/10_abelian/1_projections.md#10_abelian/1_projections::prop::abelian
\begin{proposition}\label{prop:abelian-step}
Assume ordinary transport as in Definition~\ref{def:ordinary-kernel}. When $K$ has nontrivial solvable radical, a restriction for $A$ can be found with at most one descent to $\bar G=G/S$, on the present rows or on the original blocks. Each relative affine transport uses a subgroup of $P_0$ or of $P_0\times L_\alpha^2$ in prime-field dimension at most $|I|\log|S|$. There are at most $1+4|\cB|^2$ such transports.
\end{proposition}

\begin{proof}
The initial comparison modulo $S$ and Lemmas~\ref{lem:common-translations} and~\ref{lem:simple-failure} give the early returns. In the remaining case, for $g\in\bar G$ carrying $\alpha$ to $\beta$ use the map
\begin{equation}\label{eq:projected-map}
        V_\alpha\longrightarrow V_\beta,\qquad
              v\longmapsto v\rho(g)+c(g)\Pi_\beta .
\end{equation}
By \eqref{eq:separate} this sends $v\Pi_\alpha$ to $(v\rho(g)+c(g))\Pi_\beta$ for every $v\in V$. The cocycle law gives a right action on the disjoint union of the fixed spaces. Form its four tables for the lists $0$ and $w'\Pi_\alpha$. The cross test asks for $c(g)\Pi_{\alpha^g}=w'\Pi_{\alpha^g}$ on every block. By separation this is equivalent to \eqref{eq:failed-cocycle}, so a failure remains.

For one entry take $t\in\widetilde G$ carrying $\alpha$ to $\beta$, returning the empty set if none exists. Pull the target back using \eqref{eq:projected-map} for the image of $t^{-1}$. On the original cover the map
\begin{equation}\label{eq:affine-joint}
    \widetilde G_\alpha\longrightarrow P_0\times L_\alpha^2
\end{equation}
has kernel exactly $F_\alpha$. This kernel acts trivially on $V_\alpha$ even for the affine action. Indeed its linear image lies in $M_\alpha$, and its offset projects to zero by \eqref{eq:failed-cocycle} and the last identity of \eqref{eq:separate}.

Read the matrices and offsets on lifts from the image in \eqref{eq:affine-joint}. We need the stabilizer on the original cover because the preimage $E$ of $S$ need not lie in $F_\alpha$, so the joint image need not be a quotient of $\bar G_\alpha$. Both the image and $P_0$ lie in $\widehat\Gamma_d$ by Lemma~\ref{lem:presentations-section}. Restrict the source of Lemma~\ref{lem:moving-source} to the lifted stabilizer and its invariant subspace $V_\alpha$, then pass to the image. The source degree is $2s|I|\Le2N^2$, counting the original degree, rows and matrices in $N$.

Apply Proposition~\ref{prop:relative-affine} on the image. A zero space needs only the block test. Pull back to $\widetilde G_\alpha$, multiply by $t$ on the right and project to $\bar G$. This gives the full entry by \eqref{eq:projected-map}, using at most one transport in dimension at most $\dim U\Le|I|\log|S|$ by \eqref{eq:common-translations}.

Descend once on these tables in $\bar G$. Every match passes and some element fails, so the preimage gives a restriction by Lemma~\ref{lem:arrow-images}.
\end{proof}
\fi
\fi

\ifpartthree\else
\ifoutline\else\addtocontents{toc}{\protect\NextContentsPage}\fi
\part{A uniform polynomial exponent}\label{part:complexity}
\chapter{Local comparisons and faithful actions}\label{ch:faithful-images}
\ifoutline\else
How large a permutation domain do we have to send to the next intersection? A block may be small and yet have an enormous group of permutations. Conversely, a group of small order can be given to us on a very long list of points. The two situations occur side by side. One part of a comparison remembers how the blocks move. The other remembers an action within a single block, or on a group controlled by that block.

We first count the comparisons without deciding where to cut the original action into blocks. We then prepare a way of using a bound on the order of a group. The main calculation is on an irreducible linear image of dimension $m$. A direct action on all its vectors could cost exponentially many points. A succession of faithful actions of degree quadratic in $m$, up to short factors, will suffice.
\fi

\section{One partition for the entire search}\label{sec:localization}
\ifoutline\else
Keep the scales of Definition~\ref{def:cost-scales}. Fix an implementation of ordinary transport in Definition~\ref{def:ordinary-kernel} and the pair $(\mathsf F(d),\nu)$ in \eqref{eq:three-exponents}. A first reading can take $\mathsf F(d)=d\log(d+2)$ by Propositions~\ref{prop:elementary-span} and~\ref{prop:ordinary}. In counting the calls we shall keep the choice open.

% PP Pseudo-Proofs/11_bounds/1_local.md#11_bounds/1_local::def::local
\begin{definition}\label{def:local-groups}
For $H\Le S_s$ in $\widehat\Gamma_d$ with invariant partition $\cB$, let $P$ be its image on blocks and $L_\alpha$ the full action of $H_\alpha$ on $\alpha$. A \emph{local group} $B$ is one of the groups in Table~\ref{tab:local-groups} with the indicated faithful action. The last row allows any paired cover and any quotient reached during a search.
\end{definition}

\begin{table}[htbp]
 \centering
 \renewcommand{\arraystretch}{1.2}
 \begin{tabular}{@{}lll@{}}
 \toprule
 Group $B$ & Degree at most & Choice of domain\\
 \midrule
 $1$ & $1$ & One fixed point\\
 $L_\alpha^2$ & $2|\alpha|$ & Two disjoint copies of $\alpha$\\
 $B_D$ on $D=T^r$ & $3rd\log d$ & $r$ copies of $Y(T)$, with $r\Le2\log|L_\alpha|$\\
 \bottomrule
 \end{tabular}
 \caption{Faithful domains in a local comparison. In the last row the block $\alpha$ supplies the bound on $r$. Its stabilizer need not induce $B_D$.}
 \label{tab:local-groups}
\end{table}

By Lemmas~\ref{lem:presentations-section} and~\ref{lem:joint-conjugation} each $P\times B$ belongs to $\widehat\Gamma_d$. We may regard a short wreath request over any subgroup $J\Le P\times B$ as one over $P\times B$. In fact $(J\times Z)\wr W$ is a subgroup of $(P\times B\times Z)\wr W$ with the same outer action. A direct intersection in either component is allowed by taking $q=1$ and $Z=W=1$ in \eqref{eq:short-wreath}.

% PP Pseudo-Proofs/11_bounds/1_local.md#11_bounds/1_local::prop::localization
\begin{proposition}\label{prop:localization}
For any such partition, $\CI(H)$ reduces to short wreath requests over $P\times B$ as in Definition~\ref{def:local-groups}. Local work, request count and maximum bit length per request are bounded by
\begin{equation}\label{eq:localization}
        \bigl(2^{O(\mathsf F(d))}N^{O(1)},\quad (d+s+2)^{O(1)},\quad
                                      (\mathfrak q_d N)^{O(1)}\bigr).
\end{equation}
The constants are uniform over the partitions and the restrictions made during the calculation.
\end{proposition}

\begin{proof}
For $s\Le1$ the group is trivial. Otherwise use one intersection in $P$ for agreement on blocks. At the start of each search Lemma~\ref{lem:block-pair} builds the four tables by at most $4s^2$ intersections in the local squares. Retain the whole paired coset and use Proposition~\ref{prop:block-restart} for at most $1+2\log|H|$ searches. Each starts with $R=1$ and its own $P_0,K_0,F_\alpha$, computed in the new paired subgroup on the same partition.

Within a search we prove the restriction assertion by induction on $|K|$ for the data of \eqref{eq:current-group}. Test the identity and generators by Lemma~\ref{lem:arrow-symbols} and return if the comparison is full. If $K=1$, solve the cross table in $G\simeq P_0\Le P$ by Proposition~\ref{prop:short-tables}. Otherwise compute the solvable radical of $K$. Use Proposition~\ref{prop:nonabelian-step} when it is trivial and Proposition~\ref{prop:abelian-step} when it is nontrivial.

Both propositions either finish the search or select one nontrivial $S\trianglelefteq G$ in $K$ and one comparison $A'$ in $G/S$ such that, for $\pi:G\to G/S$,
\begin{equation}\label{eq:necessary-comparison}
             \pi\bigl(\cT^{xy}(A)\bigr)\subseteq\cT^{xy}(A')\subsetneq G/S .
\end{equation}
The rows are the previous rows, a set $\cD$ of minimal normal subgroups of $K$, or the original blocks. Each action is through $P_0$. Replace $R$ by the preimage of $S$ in $\widetilde G$. The new block kernel is $K/S$, while $P_0,K_0$ and the original $F_\alpha$ stay fixed. By induction we obtain a restriction for $A'$. The strict inclusion in \eqref{eq:necessary-comparison} excludes a full reply. The first inclusion permits us to pull the reply back and return immediately. In particular a search visits at most $1+\log|K_0|$ groups, even when the first inclusion is strict.

\subsection*{Which rows survive a descent}

Put $c=2s\lceil\log(s+2)\rceil$. The log order of any section of the paired cover is at most $c$, since the cover lies in $H^2$. A set $\cD$ has at most $c$ members by the direct product in \eqref{eq:chosen-layer}. Thus every row set passed down has size at most $c$. In the nonabelian case there are at most $4c^2$ entries each for the individual and the root comparisons. A single individual entry uses one table on the old rows. A root entry uses at most $c+1$ tables. There are at most $c^3+c$ edges including loops, each with at most $3cd\log d$ letters. The number of positions of \eqref{eq:root-color} is therefore polynomial in $d+s+2$. Those positions disappear at the end of the round.

The elementary abelian calculation makes at most $1+4s^2$ affine comparisons in dimension at most $c^2$ with a source on at most $2sc$ points. Their groups are $P_0$ or the images in \eqref{eq:affine-joint}. Hence \eqref{eq:short-table-cost} and \eqref{eq:relative-affine} give only $(d+s+2)^{O(1)}$ short requests at each visited group. The number of groups visited over all searches is at most $(c+1)^2$.

\subsection*{What stays on the cover}

Store the persistent cosets by full preimages on the two original domains, with at most $(2s+1)^2$ generators for each subgroup, a representative for each nonempty entry and the permutations on the current rows. These records have polynomial length in $s+2$ by Lemma~\ref{lem:presentations-sift}. Replacing the tables at each descent, even while retaining all the maps needed for the return, keeps this bound polynomial.

Compute new actions on compressed generators by Lemma~\ref{lem:presentations-maps}. Identifying a simple group may cost $(\mathfrak q_d N)^{O(1)}$ operations, but only the compact domains enter the position counts. The paths in the root calculation, the lifts of quotient generators and the generators propagated from the roots all have polynomial counts in $d+s+2$. After a local calculation restore the answer to its original cover and compress it. Thus an increase of the length of a temporary record inside one calculation does not enter the initial length at the next descent. There are only a fixed number of nested substitutions in the local table and affine algorithms. Lemma~\ref{lem:substitution} and \eqref{eq:work-requests}, summed over the visits just counted, give \eqref{eq:localization}.
\end{proof}
\fi

\section{What a recursive call receives}\label{sec:faithful-records}
\ifoutline\else
The three entries of \eqref{eq:localization} allow a long record and a much smaller number of requests. In the recurrence we pass to a child only the permutations needed for its intersection.

% PP Pseudo-Proofs/11_bounds/2_linear.md#11_bounds/2_linear::def::faithful_request
\begin{definition}\label{def:faithful-request}
A \emph{faithful request of degree $v$} asks for internal intersection in $A\Le S_v$, $A\in\widehat\Gamma_d$. It consists of the compressed permutation lists of $A$ and the two subgroups, with the two representatives. Besides the common parameter $d$ this takes $O((v+2)^3\log(v+2))$ bits. The caller retains all previous maps, lifts and kernels.
\end{definition}

Indeed each list has length at most $(v+1)^2$. On return, for an image map $\pi$ on a coset $Dw$, translate the returned subcoset of $\pi(D)\pi(w)$ by $\pi(w)^{-1}$ on the right, take its full preimage in $D$ and restore $w$. This keeps the whole kernel on $D$. In this chapter write $\sigma=\mathfrak s(d,N)$ for the short scale at the input under consideration.

% PP Pseudo-Proofs/11_bounds/2_linear.md#11_bounds/2_linear::lem::actions
\begin{lemma}\label{lem:faithful-actions}
The following conversions take $(\mathfrak q_d N)^{O(1)}$ local work.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item Binary string transport in a given action of a group in $\widehat\Gamma_d$ on $t$ points takes $(d+t+2)^{O(1)}$ faithful requests of degree at most $(1+t)\sigma^{O(1)}$.
\item In a faithful action of $A\in\widehat\Gamma_d$ on $t$ points, testing a given coset of pairs in $A^2$ for equality of its two entries takes one faithful request of degree $2t$.
\end{enumerate}
Both conversions restore the full answer.
\end{lemma}
\begin{proof}
In (a) pass to the actual image $A$ on the given points. For equal colors take the whole transporter between the corresponding points, found by an orbit and a point stabilizer. Leave the other entries empty. For $t=0$ return the whole group. Otherwise apply Proposition~\ref{prop:short-tables} to this string table. For a request in a section of $(A\times Z)\wr W$ take full preimages of the two cosets in its defining subgroup. Intersect them in the ambient wreath product on the faithful domain of degree
\begin{equation}\label{eq:faithful-string}
             q(t+\deg Z+1)\Le (1+t)\sigma^{O(1)} .
\end{equation}
Use $q$ disjoint copies of the two domains and one marker per copy for the outer action. The estimate follows from \eqref{eq:short-wreath}, since record lengths polynomial in $\mathfrak q_d,N$ increase the short scale only to $\sigma^{O(1)}$. The count follows from \eqref{eq:short-table-cost}. Return to the section and finally to the original group, including its kernel on the points.

For (b) intersect the pair coset with $\diag(A)=\{(a,a):a\in A\}$ in $A^2$. Use two disjoint copies of the faithful domain. Lemma~\ref{lem:presentations-section} applies to all the images and products just used.
\end{proof}

Figure~\ref{fig:square-actions} compares two ways of testing the same equality. For a direct call of the string algorithm in Lemma~\ref{lem:small-domain}, replacing $t$ by $t^2$ costs a constant factor in the logarithm. For a faithful request it would square the size parameter of the next call.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=Ink]
  \node at (2.65,3.22) {$E\ \dot\cup\ E$};
  \node at (10.05,3.22) {$E\times E$};
  \foreach \y/\a in {2.04/g,.71/h}{
    \draw[draw=Accent,fill=Accent!6,line width=.6pt,rounded corners=8pt]
        (.16,\y-.32) rectangle (5.14,\y+.32);
    \node[anchor=east] at (-.05,\y) {$\a$};
    \foreach \i in {0,...,4}
      \node[gi point] at ({.65+\i},\y) {};
  }
  \draw[Ink!40,line width=.5pt] (6.62,-.25)--(6.62,3.38);
  \foreach \i in {0,...,4}{
    \draw[Ink!32,line width=.45pt] ({8.85+.6*\i},.18)--({8.85+.6*\i},2.58);
    \draw[Ink!32,line width=.45pt] (8.85,{.18+.6*\i})--(11.25,{.18+.6*\i});
  }
  \foreach \i in {0,...,4}
    \foreach \j in {0,...,4}{
      \ifnum\i=\j
        \node[gi point,fill=Accent,draw=Accent,minimum size=6.8pt] at ({8.85+.6*\i},{.18+.6*\j}) {};
      \else
        \node[gi point,minimum size=4.7pt] at ({8.85+.6*\i},{.18+.6*\j}) {};
      \fi
    }
  \node at (2.65,-.48) {$2t$ points};
  \node at (10.05,-.48) {$t^2$ points};
\end{tikzpicture}
\space
  \caption{Two actions of $A^2$ for $t=|E|=5$. On the left $g$ acts on the upper copy and $h$ on the lower copy. On the right the colored points support the diagonal string on $E\times E$.}
  \label{fig:square-actions}
\end{figure}
\fi

\section{Equality in a permuted product}\label{sec:kernel-fibers}
\ifoutline\else
To reduce the degree it helps to forget part of an action temporarily. When two elements agree in the smaller action, their difference lies in the kernel. In the application the kernel sits in a product of groups permuted among themselves. We can measure that difference without forming a list of tuples.

% PP Pseudo-Proofs/11_bounds/2_linear.md#11_bounds/2_linear::lem::layers
\begin{lemma}\label{lem:kernel-fibers}
Suppose a coset of pairs $(a,b)$ agrees modulo a normal product $J^h$ in a common overgroup. Assume that the coordinate maps are given, that conjugation permutes the factors by known isomorphisms and that the subgroup of pairs belongs to $\widehat\Gamma_d$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item For listed $J$, equality of the two entries takes one binary string test on $h|J|$ points.
\item For cyclic $J$ with prime divisors at most $d$, at most $\log|J|$ binary tests on at most $hd$ points each suffice.
\end{enumerate}
All other work is polynomial in the presentations and the lists used. Both procedures return the entire coset of equal pairs, possibly empty.
\end{lemma}

\begin{proof}
There is nothing to impose for a trivial product. The pairs agreeing in the quotient form a group containing both the representative and the subgroup of our coset. They act on the kernel by
\begin{equation}\label{eq:kernel-translation}
                z^{(a,b)}=a^{-1}zb=z^a e,\qquad e=a^{-1}b .
\end{equation}
Here $z^a$ denotes conjugation. Acting next by $(c,f)$ gives $(ac)^{-1}z(bf)$, as required for a right action. The identity of the kernel is fixed precisely when $a=b$.

If $a$ takes factor $i$ to factor $j$, write $\theta_{i,a}$ for its conjugation map. For (a) use the disjoint union of the $h$ copies of $J$, with action
\begin{equation*}
                       (i,x)\longmapsto (j,x^{\theta_{i,a}} e_j).
\end{equation*}
A tuple is a subset with one point in each fiber. The displayed permutations compose by \eqref{eq:kernel-translation}, since every point occurs in a tuple and the index action composes. Preserving the subset of identity points means $e=1$. Pull this target subset back by the representative and solve the binary string problem for the subgroup of pairs by Lemma~\ref{lem:faithful-actions}(a). Restore the representative on the right. The overgroup supplies the coordinate maps even if only a few of the tuples occur as differences.

For (b), take a prime $\ell$ dividing $|J|$ and replace each copy by its quotient by the subgroup $J_1=\langle x^\ell:x\in J\rangle$ of $\ell$-th powers. The power subgroup is characteristic and the quotient has order $\ell$. Apply (a) to the resulting layer. The surviving pairs now agree modulo $J_1^h$. Repeat there. The order of a single copy drops by a factor of at least two at each test. Trial division through $d$ finds the required prime. Taking powers of the generators generates the power subgroup by commutativity. It suffices to list its cosets in one factor by traversal and membership, which also supplies the maps on the successive fibers.
\end{proof}
\fi

\section{A small action on one summand}\label{sec:small-action}
\ifoutline\else
Consider a faithful irreducible matrix group. A normal abelian subgroup can contribute many scalars. If it acts with several types, the group permutes the corresponding isotypic components and we have smaller spaces to work on. If it has only one type, its elements lie in a field. We shall let the reduction of Lemma~\ref{lem:kernel-fibers} deal with these scalars and reserve the points of our permutation action for the remaining layers.

% PP Pseudo-Proofs/11_bounds/2_linear.md#11_bounds/2_linear::lem::central
\begin{lemma}\label{lem:cyclic-split}
Let a permutation quotient $J\in\widehat\Gamma_d$ act faithfully and irreducibly on $U$ over $\F_p$, with $\dim U=u\Ge1$ and $p\Le d$. In $(\mathfrak q_d N)^{O(1)}$ work without general intersection requests we find one of the following.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item A decomposition into at least two nonzero direct summands permuted transitively by $J$, each irreducible for its stabilizer.
\item Normal subgroups $A\Le C$ of $J$ with $A$ cyclic and $|C/A|\Le u^2$, and a permutation action of $J$ with kernel $C$ of degree at most
\begin{equation}\label{eq:direct-letters}
                     u+u^2+3d(\log d)u^2\log p+1 .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Start with $A=1$. Whenever we enlarge this abelian normal subgroup, use Proposition~\ref{prop:module-factors} to decompose the restriction to $A$. It is semisimple since the $J$-translates of one simple $A$-submodule span $U$. If there is more than one type, the isotypic components are permuted transitively by irreducibility. A nonzero proper submodule of one component under its stabilizer could be transported to every component independently of the choice of transporter. The direct sum would be a nonzero proper $J$-submodule. This proves (a) in this case.

Otherwise the algebra $\mathbb E=\F_p[A]$ in $\End(U)$ is a field. It is commutative and acts on copies of one simple module, so its image is a quotient by one maximal ideal. Thus $A\Le\mathbb E^\times$ is cyclic. Conjugation by $J$ preserves $\mathbb E$, with kernel $D=C_J(A)$ since $A$ generates the algebra. Consequently
\begin{equation}\label{eq:field-centralizer}
                   [J:D]\Le|\Aut(\mathbb E)|=[\mathbb E:\F_p]\Le u .
\end{equation}

\subsection*{Enlarging the abelian subgroup}

For fixed $A$ choose successively a minimal normal subgroup $B_i/A$ of $J/A$ inside
\begin{equation}\label{eq:available-centralizer}
                       C_D(B_1\cdots B_{i-1})/A
\end{equation}
while this group is nontrivial. The first choice is inside $D/A$. We take the centralizer before passing to the quotient. It is normal in $J$ and contains $A$, so Proposition~\ref{prop:quotient-algorithms} applies. The preimage $B_i$ thus centralizes $A$ and every earlier $B_j$. If $B_i$ is abelian, enlarge $A$ to $B_i$ and start again. Otherwise $Z(B_i)=A$, since the image of this center is a proper normal subgroup of $J/A$ inside $B_i/A$.

A noncentral element of $B_i$ belongs to the current centralizer but leaves the next one. Also $B_i$ meets the product of the preceding groups in a subgroup of $Z(B_i)$ since that product centralizes $B_i$. Hence at termination the $B_i/A$ form a direct product in $D/A$, with $C_D(B_1\cdots B_k)=A$. This includes $D=A$ with no layers. Each restart strictly increases $A$ and each further choice in \eqref{eq:available-centralizer} strictly decreases the available centralizer. There are $O((1+\log|J|)^2)$ selections and tests.

\subsection*{Counting the letters}

For an elementary abelian $B_i/A$, commutation in $B_i$ gives a pairing on $B_i/A$ with values in $A$. It is multiplicative in both variables because the commutators are central, and its radical is trivial since $Z(B_i)=A$. On the product of the elementary layers the pairing has no cross terms. Testing against elements of one layer at a time proves nondegeneracy on the product.

Choose one matrix representative from each class of this product modulo $A$. All lie in $\End_{\mathbb E}(U)$ because they centralize $A$. Conjugation by the lifts acts on each representative by its commutator character with values in $A\Le\mathbb E^\times$. Distinct classes have distinct characters. The matrices are therefore independent over $\mathbb E$. Indeed, in a shortest dependence conjugate by an element distinguishing two of the characters and subtract a scalar multiple of the dependence to cancel one term while retaining the other. It follows that
\begin{equation}\label{eq:elementary-square}
              \prod_{i:\,B_i/A\ {\rm elementary}}|B_i/A|
                       \Le(\dim_{\mathbb E}U)^2\Le u^2 .
\end{equation}
For a related use of commutator characters see \citet[proof of Lemma~5.12]{ADS26}. For $B_i/A=T_i^{a_i}$ nonabelian, count the simple factors. Their product lies in $D/A$, so faithfulness on $U$ gives
\begin{equation}\label{eq:nonabelian-log}
          \sum_{i:\,B_i/A\ {\rm nonabelian}} a_i
            \Le \log|J|\Le\log|\GL_u(p)|\Le u^2\log p .
\end{equation}

Let $J$ act on the cosets $Dh$ by right multiplication and by conjugation on the layers $B_i/A$. For an elementary layer use all its elements. For $T_i^{a_i}$ use $a_i$ copies of $Y(T_i)$ by Lemma~\ref{lem:compact-action}, so both the factor permutation and the individual maps are detected. The sum of the orders of the nontrivial elementary layers is bounded by their product when the list is nonempty. Combining \eqref{eq:field-centralizer}, \eqref{eq:elementary-square} and \eqref{eq:nonabelian-log} gives \eqref{eq:direct-letters}, allowing one spare point.

\subsection*{What the action forgets}

Let $C$ be the kernel on this union. Then $A\Le C\Le D$ since $A$ centralizes the $B_i$ and the kernel on cosets is $D$. For $g\in C$ and $y\in B_i$, the element $y^{-1}y^g$ lies in $A$. It is multiplicative in $y$ by centrality of $A$ in $B_i$ and trivial on $A$. It is multiplicative in $g$ since $C$ fixes $A$ pointwise. We obtain an injection
\begin{equation}\label{eq:forgotten-kernel}
          C/A\longrightarrow\prod_i\Hom(B_i/A,A),\qquad
          gA\longmapsto\bigl(yA\mapsto y^{-1}y^g\bigr)_i .
\end{equation}
Indeed the common kernel in $C$ is precisely the final centralizer $A$. A perfect layer contributes only the trivial map. On an elementary layer of order $\ell^a$ there are at most $\ell$ choices per basis vector because $A$ is cyclic. Equations~\eqref{eq:elementary-square} and~\eqref{eq:forgotten-kernel} therefore give $|C/A|\Le u^2$.

All choices use the supplied permutation presentation or its sections. Compute $C$ as a kernel and list $C/A$ by traversal. The elementary layers can be listed by the same method. The nonabelian ones use the identifications of Proposition~\ref{prop:effective-letters} and the compact domains. With $p$ charged by value these calculations fit the asserted bound.
\end{proof}
\fi

\section{Returning to the linear image}\label{sec:irreducible-requests}
\ifoutline\else
The small action in Lemma~\ref{lem:cyclic-split} can have a kernel, and a splitting can leave us with many summands. We now bring these two alternatives together. The quadratic cost will be paid separately on each summand, so the degree is still at most quadratic in the full dimension apart from short factors.

% PP Pseudo-Proofs/11_bounds/2_linear.md#11_bounds/2_linear::lem::irreducible
\begin{lemma}\label{lem:direct-linear}
Let a permutation quotient $\Lambda\in\widehat\Gamma_d$ act faithfully and irreducibly on $\F_p^m$, $m\Ge1$ and $p\Le d$. A short wreath request over $\Lambda$ reduces to $(d+m+2)^{O(1)}$ faithful requests of degree at most
\begin{equation}\label{eq:direct-dimension}
                             (1+m)^2\sigma^{O(1)} .
\end{equation}
The local work is $(\mathfrak q_d N)^{O(1)}$, with $N$ including the request and the representation.
\end{lemma}

\begin{proof}
Start with the whole representation as one summand. Apply Lemma~\ref{lem:cyclic-split} to the actual linear image of the stabilizer of a representative summand, dividing its permutation cover by the linear kernel using Proposition~\ref{prop:quotient-algorithms}. Transport any splitting to the other summands. The decomposition is independent of the transporter since the source stabilizer permutes the pieces. The stabilizer of a smaller summand preserves its parent, as distinct parents have trivial intersection. By Lemma~\ref{lem:cyclic-split}(a) it acts irreducibly on the smaller summand. Each refinement at least halves the summand dimension.

At termination take the $b$ transitively permuted summands of dimension $u$, so $bu=m$. Let $J$ be the final stabilizer image on the first summand. For $r_j$ carrying the first summand to the $j$-th, with $r_1=1$, the transition of $g$ out of $j$ is induced on the first summand by
\begin{equation*}
                                r_j g r_{j^g}^{-1}.
\end{equation*}
Intermediate transporters cancel under multiplication. Trivial transitions with trivial permutation give the identity on the direct sum, so we have an embedding $\Lambda\hookrightarrow J\wr S_b$. Only actual images of the given groups will enter the requests. In particular we do not require $S_b\in\widehat\Gamma_d$ when $b>d$.

Take full preimages of both operands of the request in \eqref{eq:short-wreath}, now with $H=\Lambda$. In each of the $q$ base coordinates use the $b$ summands and the action of $Z$. Write $A\Le C$ for the subgroups in Lemma~\ref{lem:cyclic-split}(b). Compare on the outer and summand labels, the given domains for $Z$, and $bq$ copies of the action with kernel $C$. The actual permutation image has degree at most
\begin{equation}\label{eq:linear-image-degree}
    q\bigl(1+\deg Z+b+b(u+u^2+3d(\log d)u^2\log p+1)\bigr)
                      \Le (1+m)^2\sigma^{O(1)} .
\end{equation}
This gives one faithful request. By Lemma~\ref{lem:presentations-agreement} it returns the entire coset of pairs agreeing in this image, including both kernels.

All remaining differences lie in $C^{bq}$ in the containing wreath product. First impose agreement modulo $A^{bq}$ by Lemma~\ref{lem:kernel-fibers}(a) on the listed copies of $C/A$. Then apply (b) of that lemma on the cyclic copies of $A$. Its prime divisors are at most $d$ by Lemma~\ref{lem:presentations-section}. Conjugation permutes these coordinates by the wreath action. The containing product supplies coordinates while the candidate pairs remain in the original correlated coset. Project the equal pairs to either entry and return to the requested section.

The string domains have sizes at most $bqu^2$ and $bqd$, respectively. As $bu^2\Le m^2$, applying \eqref{eq:faithful-string} to them gives the same bound \eqref{eq:direct-dimension} as for \eqref{eq:linear-image-degree}. The number of tests is polynomial in $d+m+2$ since $q\Le(d+2)^{O(1)}$ and $\log|A|\Le u^2\log p$. The number of faithful requests per test has the same form by Lemma~\ref{lem:faithful-actions}(a). Evaluate the transitions on generators and current representatives and compress on the original covers after each test. The resulting lengths are polynomial in $\mathfrak q_d,N$, so all changes of the short scale cost at most fixed powers of $\sigma$, by the substitution estimate following \eqref{eq:short-absorption}. This proves the work bound.
\end{proof}

We have used no vector transport to produce the faithful requests of Lemma~\ref{lem:direct-linear}. This will allow us to apply the lemma to the requests made \emph{by} a vector transport algorithm, without starting that algorithm again inside one of its calls.
\fi
\chapter{A square-root cut and the FPT theorem}\label{ch:intersection}
\ifoutline\else
A subdivision into small blocks can leave us with a large permutation group on the blocks themselves. In the extreme case every point becomes a block of its own. To decide what to do with these labels, look back one generation in the tree. The children of a single parent carry a primitive action, for which we can bound the logarithm of the group order. We first find out how small that logarithm has to be for us to complete a comparison locally.
\fi

\section{Agreement on one chief factor}\label{sec:small-logarithmic-order}
\ifoutline\else
A small group can be handled by listing its elements. It is much less clear what one gains from a bound on the \emph{logarithm} of its order. Even a bound of $\log^2 N$ permits a list of length $N^{\log N}$. What it does give us is a short list of simple factors, and small dimensions for the elementary abelian sections. We shall use the first fact to build permutation actions and the second to solve affine equations. Keep the choice of ordinary transport and string exponent made in Chapter~\ref{ch:faithful-images}.

% PP Pseudo-Proofs/11_bounds/3_small.md#11_bounds/3_small::def::pair_layer
\begin{definition}\label{def:chief-pair}
Let $\pi:Y\to H$ be a permutation cover on $a\Ge1$ points with $H\in\widehat\Gamma_d$, and fix two right cosets in $H$. At successive terms $D>D'$ of a descending chief series of $H$, the \emph{current paired coset} consists of all pairs $(b,c)$ in the two original cosets with $b^{-1}c\in D$. The next test requires $b^{-1}c\in D'$.
\end{definition}

The two entries may already be strongly correlated when we reach $D$. For instance, agreement on one nonabelian chief factor may have imposed equations on several of the remaining elementary factors at once. We let the current subgroup of pairs act with all those relations intact.

% PP Pseudo-Proofs/11_bounds/3_small.md#11_bounds/3_small::lem::paired_source
\begin{lemma}\label{lem:paired-source}
For an elementary abelian $D/D'$ the next test is affine transport on $D/D'$. Its linear part has a permutation source on $2a$ points, also for the simple quotients and their acting images in the successive affine comparisons.
\end{lemma}
\begin{proof}
On the layer use the right action of pairs agreeing modulo $D$,
\begin{equation}\label{eq:chief-action}
           zD'\longmapsto b^{-1}zcD'=(z^bD')(b^{-1}cD').
\end{equation}
It is well defined by normality of $D'$ and composes as in \eqref{eq:kernel-translation}. Both the representative and the homogeneous subgroup of the current coset agree modulo $D$. Preserving the identity class is exactly the next test. In additive coordinates the first factor is linear and the second is the offset. Move the target zero back by the inverse of the paired representative to obtain the problem on the subgroup.

On disjoint copies of the original domain, $Y\times Y$ has the elementary abelian normal section
\begin{equation}\label{eq:direct-source}
              \frac{\pi^{-1}(D)\times 1}{\pi^{-1}(D')\times 1}
                       \simeq D/D' .
\end{equation}
The first coordinate gives exactly the linear action in \eqref{eq:chief-action}. Restrict \eqref{eq:direct-source} to the full preimage of the actual subgroup of pairs. All later subgroup restrictions, invariant subspaces, simple quotients and acting images preserve this source by Definition~\ref{def:permutation-source}. The offsets are evaluated separately.
\end{proof}

% PP Pseudo-Proofs/11_bounds/3_small.md#11_bounds/3_small::lem::chief
\begin{lemma}\label{lem:chief-requests}
The test in Definition~\ref{def:chief-pair} uses $(d+k+2)^{O(1)}$ faithful requests of degree at most
\begin{equation}\label{eq:chief-degree}
                       (1+k)^2\mathfrak s(d,N)^{O(1)}
\end{equation}
and $2^{O(\mathsf F(d))}N^{O(1)}$ local work, where $k=\lceil\log|D/D'|\rceil$ and $N$ includes the cover.
\end{lemma}
\begin{proof}
Suppose first that $D/D'=T^r$ for a nonabelian simple group $T$. Compare the conjugation actions of the two entries on this layer. Their difference belongs to $D$, so equality of the actions means precisely that its class is in $Z(D/D')=1$. Use the actual image of $H$ on $r$ copies of $Y(T)$ with the factor permutations. Its faithful domain has at most $3rd\log d$ points by Lemma~\ref{lem:compact-action}, and $r\Le k$. Apply Lemma~\ref{lem:faithful-actions}(b) to the image of the \emph{paired} coset. Restore the whole answer within that coset, including the kernel on its subgroup.

Now suppose the factor is elementary abelian. Its characteristic is at most $d$ and its prime-field dimension at most $k$. Use Lemmas~\ref{lem:paired-source} and~\ref{lem:affine-descent}. At each simple comparison compute the linear kernel of the current subgroup of pairs. A nonzero image of this kernel under the cocycle solves the equation by Lemma~\ref{lem:translation-kernel}. Otherwise the affine action descends to the faithful irreducible linear image $\Lambda$. It is a permutation quotient in $\widehat\Gamma_d$, with the preimage of the linear kernel as denominator on the same two copies. Evaluate the matrices and offsets on lifts of its generators.

Apply Proposition~\ref{prop:relative-affine} with \emph{ambient group $\Lambda$}. This ensures that the short wreath requests in \eqref{eq:relative-affine} are over a group admitting a faithful irreducible representation of dimension $m$ equal to the current simple dimension. Lemma~\ref{lem:direct-linear} converts every such request directly to faithful requests, with no further use of the present chief series argument. By \eqref{eq:direct-dimension} and $m\Le k$, their degrees satisfy \eqref{eq:chief-degree}.

In the branch where the cocycle vanishes on the linear kernel, pull a successful answer back with that whole kernel. In the translation branch retain only the kernel of the restricted cocycle within it. To see why it is needed, let $f(h)=w$ be the equation before passing to a simple quotient and let $Jz$ be the lifted answer on that quotient. On $J$ the equation remaining in the submodule is
\begin{equation*}
                       f(j)=(w-f(z))\bar z^{-1},
\end{equation*}
by \eqref{eq:affine-descent}, with $\bar z$ the original linear part. An element in the kernel on the quotient may still move vectors in this submodule. Recompute the matrices on compressed generators, use the smaller equation, then restore $z$ on the right. At the end reattach the original paired representative. An empty result ends the test at once.

The simple dimensions sum to at most $k$. The number of short requests per simple comparison is polynomial in $d+m+2$, and the number of faithful requests per short request has the same form. Their input lengths can be polynomial in $\mathfrak q_d,N$. By the estimate following \eqref{eq:short-absorption} this changes only the fixed powers in the short scale and local work. Summing over the dimensions proves the bounds.
\end{proof}

% PP Pseudo-Proofs/11_bounds/3_small.md#11_bounds/3_small::thm::small
\begin{proposition}\label{prop:small-order}
Let $H\in\widehat\Gamma_d$ be a permutation quotient of input size $N$ and put $\ell=\lceil\log|H|\rceil$. Then $\CI(H)$ reduces to $(d+\ell+2)^{O(1)}$ faithful requests of degrees
\begin{equation}\label{eq:small-order}
                      v\Le(1+\ell)^2\mathfrak s(d,N)^{O(1)}
\end{equation}
with local work $2^{O(\mathsf F(d))}N^{O(1)}$. If $\ell\Le\mathfrak s(d,N)^{O(1)}$ the entire calculation fits this allowance.
\end{proposition}
\begin{proof}
Compute a chief series by Proposition~\ref{prop:quotient-algorithms}. At $H$ take the direct product of the given cosets. Apply Lemma~\ref{lem:chief-requests} to successive factors, keeping the whole coset that passed the last test. This maintains exactly the invariant of Definition~\ref{def:chief-pair}. At the identity term the coordinates agree, and projection to either entry gives the desired intersection. For $H=1$ no test is needed. An empty answer at any stage proves disjointness.

There are at most $\ell$ factors and each has $k\Le\ell$. Compress after each return on the original two domains, retaining a subgroup and one pair of representatives. Since $\ell\Le 1+a\log(a+2)$, the intermediate records between factors have size polynomial in $N$. Sum the work and request counts by Lemma~\ref{lem:substitution} and take the maximum of the degree bounds in \eqref{eq:chief-degree}. In the special case all degrees are short, so Lemma~\ref{lem:small-domain} and \eqref{eq:short-absorption} answer every request within the same bound.
\end{proof}
\fi

\section{Terminal blocks and their parents}\label{sec:cutting-orbits}
\ifoutline\else
A primitive action shows why we must distinguish the number of blocks from their sizes. Its first subdivision can give $s$ singletons. The whole action then appears on the block labels. Yet all those labels have the same parent, and the group acting on its children has small logarithmic order by \eqref{eq:primitive-bounds}. We shall use Proposition~\ref{prop:small-order} on groups of this kind.

In Figure~\ref{fig:orbit-cut} we stop at size $\sqrt{36}=6$. One orbit splits into two blocks of twelve and each of these into three blocks of four. The other orbit splits into two blocks of six. There are eight terminal blocks, already more than six, but they fall into three families of siblings. Their parents are the three blocks of size twelve, at two different depths.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=.35cm,y=1cm,font=\small,text=Ink,
  unit/.style={draw=Ink,line width=.65pt,fill=white},
  parent/.style={draw=Accent,line width=.85pt,dash pattern=on 3pt off 1.8pt,fill=white},
  leaf/.style={draw=Accent,line width=.8pt,fill=Accent!10}]
  \foreach \i in {0,1}{
    \draw[gi edge] (12,2.54)--({12*\i+6},1.52);
    \foreach \j in {2,6,10}
      \draw[gi edge] ({12*\i+6},1.52)--({12*\i+\j},.30);
    \draw[parent] ({12*\i+2.6},1.27) rectangle ({12*\i+9.4},1.77);
    \node at ({12*\i+6},1.52) {$12$};
  }
  \foreach \i in {0,...,5}{
    \draw[leaf] ({4*\i+.2},-.09) rectangle ({4*\i+3.8},.7);
    \node at ({4*\i+2},.46) {$4$};
    \foreach \j in {0,1,2,3}
      \fill[Ink] ({4*\i+.8+.8*\j},.10) circle[radius=1.45pt];
  }
  \foreach \i in {0,1}{
    \draw[gi edge] (31,2.54)--({28+6*\i},1.52);
    \draw[leaf] ({25.2+6*\i},1.12) rectangle ({30.8+6*\i},1.91);
    \node at ({28+6*\i},1.67) {$6$};
    \foreach \j in {0,...,5}
      \fill[Ink] ({26+6*\i+.8*\j},1.31) circle[radius=1.45pt];
  }
  \draw[unit] (6,2.29) rectangle (18,2.79);
  \draw[parent] (27,2.29) rectangle (35,2.79);
  \node at (12,2.54) {$24$};
  \node at (31,2.54) {$12$};
\end{tikzpicture}
\space
  \caption{Primitive subdivisions of orbits of sizes $24$ and $12$. Shading marks the terminal blocks and dashed outlines mark their parents. Each dot represents one point.}
  \label{fig:orbit-cut}
\end{figure}

% PP Pseudo-Proofs/11_bounds/4_intersection.md#11_bounds/4_intersection::lem::cut
\begin{lemma}\label{lem:faithful-cut}
Let $H\Le S_s$ belong to $\widehat\Gamma_d$, with $s\Ge2$, and put $x=\log(s+2)$. From the permutations we can construct in polynomial time an $H$-invariant forest of blocks rooted at the orbits. Write $\cB$ for the leaf partition, $\cP$ for the parents of nonroot leaves and $P,L_\alpha$ as in Definition~\ref{def:local-groups}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item For every $\alpha\in\cB$ we have $|\alpha|\Le\sqrt{s}$ and $\log|L_\alpha|\Le\sqrt{s}\,x$.
\item On deleting the labels of whole orbits, $P$ acts faithfully on the remaining labels and permutes the sets $C_\beta$ of children of $\beta\in\cP$. If $R_\beta$ is the group induced on $C_\beta$ by its setwise stabilizer in $P$, then
\begin{equation}\label{eq:cut-orders}
                  |\cP|\Le\sqrt{s},\qquad \log|R_\beta|\Le14\eta_d x .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
Keep a block $\alpha$ as soon as $|\alpha|^2\Le s$. On any larger block the setwise stabilizer is transitive, since an element carrying one of its points to another preserves the block. Compute this stabilizer as a point stabilizer on the at most $s$ distinct translates of the block. Use Lemma~\ref{lem:presentations-blocks} for a primitive subdivision and transport it to all translates. The choice of transporter makes no difference by invariance under the stabilizer. Each child has at most half the size of its parent. The forest has at most $s$ leaves and fewer than $s$ internal vertices, so the construction takes polynomial time. At a leaf use $|L_\alpha|\Le|\alpha|!$ to obtain (a).

All children of the same block have equal size. As soon as one is a leaf they all are. Thus no member of $\cP$ can be an ancestor of another. The members are disjoint, and each contains more than $\sqrt{s}$ points. This proves the first bound in \eqref{eq:cut-orders}.

Every deleted label is fixed by $H$, so the remaining labels still give a faithful action of $P$. They form the disjoint union of the $C_\beta$. Since the children of $\beta$ have union $\beta$, the preimage in $H$ of the stabilizer of $C_\beta$ is exactly $H_\beta$. Its image $R_\beta$ is primitive by construction. Apply Lemma~\ref{lem:presentations-section} and \eqref{eq:primitive-bounds} to this image to finish (b). If no orbit splits then $P=1$ and the remaining domain is empty.
\end{proof}
\fi

\section{A second localization}\label{sec:request-projections}
\ifoutline\else
The first use of Proposition~\ref{prop:localization} leaves us with two kinds of points. A terminal block contributes one label to the action of $P$, while a local action may use every point inside one such block. We keep the two actions together. In each copy we group the labels by parent and leave each of the other points in a singleton. This gives the partition for a second use of the same proposition.

% PP Pseudo-Proofs/11_bounds/4_intersection.md#11_bounds/4_intersection::lem::candidates
\begin{lemma}\label{lem:candidates}
Let $s>d$ and put $x=\log(s+2)$. A faithful request of degree $s$ reduces to at most $(s+2)^{O(1)}$ faithful requests of the same class, each of degree $v$ satisfying
\begin{equation}\label{eq:candidate-degree}
                       v\Le\sqrt{s}\,(d+2)^C(1+x)^C
\end{equation}
for an absolute constant $C$. The local work outside the proposals takes $2^{O(\mathsf F(d))}(s+2)^{O(1)}$ operations.
\end{lemma}
\begin{proof}
Apply Proposition~\ref{prop:localization} to the partition $\cB$ of Lemma~\ref{lem:faithful-cut}. The input of Definition~\ref{def:faithful-request} has size $N=(s+2)^{O(1)}$ since $d<s$. Put $\sigma=\mathfrak s(d,N)$. For each short request take full preimages of both cosets in the subgroup defining its section. We may intersect these cosets in
\begin{equation*}
                  G=(P\times B\times Z)\wr W,\qquad W\Le S_q ,
\end{equation*}
since both cosets lie in the defining subgroup. Here $B$ is one of the groups in Table~\ref{tab:local-groups}. By Definition~\ref{def:short-wreath} and Lemma~\ref{lem:presentations-section}, $G\in\widehat\Gamma_d$ and $q\Le(d+2)^{O(1)}$.

Using disjoint domains, put $m=\deg B+\deg Z$. For $L_\alpha^2$ take two copies of $\alpha$. For $B_D$ use $r\Le2\log|L_\alpha|$ and degree at most $3rd\log d$. Since $Z$ has a short domain, Lemma~\ref{lem:faithful-cut}(a) gives $m\Le\sqrt{s}\,\sigma^{O(1)}$. Use $q$ copies of the remaining block labels and the $m$ points, with one marker in each copy to detect $W$ even when no label remains. The resulting faithful degree $t$ of $G$ is at most $q(s+m+1)$, polynomial in $s+2$.

In each copy take the child sets $C_\beta$ of Lemma~\ref{lem:faithful-cut}(b) and $m+1$ singletons. The singletons may move. The partition $\cC$ is $G$-invariant since $P$ permutes the child sets and $W$ permutes the copies. Write $Q$ for the image on $\cC$ and $L'_\gamma$ for the action of $G_\gamma$ on $\gamma\in\cC$. By \eqref{eq:cut-orders},
\begin{equation}\label{eq:top-log}
       b=|\cC|=q\bigl(|\cP|+m+1\bigr)\Le\sqrt{s}\,\sigma^{O(1)},
             \qquad \log|L'_\gamma|\Le14\eta_d x .
\end{equation}
Indeed a singleton has trivial internal action. Stabilizing a copy of $C_\beta$ forces its position to be fixed and induces an element of $R_\beta$ there.

Apply Proposition~\ref{prop:localization} to the intersection in $G$ with the partition $\cC$. Each new request is in a section of
\begin{equation}\label{eq:split-wreath}
                  (Q\times B'\times Z')\wr W',\qquad W'\Le S_{q'} .
\end{equation}
By \eqref{eq:localization} and the substitution estimate following \eqref{eq:short-absorption}, we may take a common bound $N_*\Ge N$ on the input lengths of this second calculation and its projections, polynomial in $\mathfrak q_d,N$. Thus $\sigma\Le\mathfrak s(d,N_*)\Le\sigma^{O(1)}$.

The group $B'$ can still act on many points. If $B'=(L'_\gamma)^2$, however, its log order is at most $28\eta_d x$ by \eqref{eq:top-log}. In the last row of Table~\ref{tab:local-groups} we have $r\Le2\log|L'_\gamma|$, so $B'_D$ has a short faithful domain. The trivial group and $Z'$ have short domains as well. A permutation group of degree $u$ has log order at most $u\log(u+2)$. Hence for $J=(B'\times Z')\wr W'$ we obtain
\begin{equation*}
         \log |J|\Le q'\bigl(\log|B'|+\log|Z'|+\log(q'+1)\bigr)
                     \Le\sigma^{O(1)}
\end{equation*}
since $q'\Le(d+2)^{O(1)}$ and $\eta_d\Le(d+2)^2$.

Take full preimages in the subgroup defining the section of \eqref{eq:split-wreath}. Apply Lemma~\ref{lem:wreath-pair} with $B'\times Z'$ first. Proposition~\ref{prop:small-order} solves the intersection in $J$ locally. If it succeeds, retain the coset of all pairs agreeing in $J$ by Lemma~\ref{lem:presentations-agreement}. Project this coset to $(Q\wr W')^2$ and test the diagonal by Lemma~\ref{lem:faithful-actions}(b). On two disjoint copies, with one marker per position in each, this gives one faithful request of degree
\begin{equation}\label{eq:two-disjoint}
                         v=2q'(b+1)\Le\sqrt{s}\,\sigma^{O(1)} .
\end{equation}
The two projections share the outer permutation in $W'$ and together are injective. Pull the answer back inside the paired coset with the whole kernel on its subgroup. Exactly the equal pairs survive. Project to either entry and return to the section. Throughout we use the supplied $W$ and $W'$, including when their degrees exceed $d$.

The two applications of \eqref{eq:localization} give at most $(d+s+2)^{O(1)}$ requests and at most $(d+t+2)^{O(1)}$ per first request. Each second request gives at most one proposal satisfying \eqref{eq:two-disjoint}. The product of the counts is polynomial in $s+2$, even when the record lengths contain powers of $\mathfrak q_d$. Compress each proposal on its own domain. Lemma~\ref{lem:substitution} covers the two reductions and the returning lifts, proving the work bound.
\end{proof}

% PP Pseudo-Proofs/11_bounds/4_intersection.md#11_bounds/4_intersection::cor::linear_order
\subsection*{Linear dependence on logarithmic order}

Taking a square root now removes the square in \eqref{eq:small-order}. For a permutation quotient $G\in\widehat\Gamma_d$ with a cover of degree $a\Ge1$, put $\ell=\lceil\log|G|\rceil$. Internal intersection in $G$ takes $(d+a+2)^{O(1)}$ faithful requests of degrees
\begin{equation}\label{eq:linear-log-order}
                       v\Le(1+\ell)\mathfrak s(d,N)^{O(1)}
\end{equation}
and $2^{O(\mathsf F(d))}N^{O(1)}$ local work. Indeed, compress the lists for the cover, denominator and lifted subgroups, retaining the representatives and the return maps. The new length $N_0$ is polynomial in $d+a+2$. Apply Proposition~\ref{prop:small-order} at this length. Since $\ell\Le a^2$, the count and the degrees $v_0$ are polynomial in $d+a+2$. With $\sigma=\mathfrak s(d,N)$ we have $v_0\Le(1+\ell)^2\sigma^{O(1)}$.

Keep the requests of degree at most $d$. On each larger one use Lemma~\ref{lem:candidates} once. Both $\mathfrak s(d,N_0)$ and $1+\log(v_0+2)$ are polynomial in $\sigma$. Thus \eqref{eq:candidate-degree} gives
\begin{equation*}
                     v\Le\sqrt{v_0}\,\sigma^{O(1)}
                       \Le(1+\ell)\sigma^{O(1)} .
\end{equation*}
The counts multiply to a polynomial in $d+a+2$ and the local costs sum as before. This proves \eqref{eq:linear-log-order} without using the recurrence. The second localization used only the case of Proposition~\ref{prop:small-order} in which every request is answered locally.
\fi

\section{The recurrence}\label{sec:the-recurrence}
\ifoutline\else
There is a range of degrees in which the right side of \eqref{eq:candidate-degree} exceeds the degree we started with. We need not locate the end of that range or estimate the constants in the degree bounds. We have the proposed permutations in hand and can count their points.

% PP Pseudo-Proofs/11_bounds/4_intersection.md#11_bounds/4_intersection::thm::faithful
\Needspace{7\baselineskip}
\begin{proposition}\label{prop:faithful}
With ordinary transport of local exponent $\mathsf F(d)$, internal coset intersection in a group in $\widehat\Gamma_d$ given by compressed permutations on $s$ faithful points has charged cost
\begin{equation*}
                      2^{O(\mathsf F(d))}(s+2)^{O(1)}.
\end{equation*}
\end{proposition}
\begin{proof}
For $s\Le1$ the group is trivial. Up to $s\Le d$ use Lemma~\ref{lem:small-domain} directly. At every larger degree apply the reduction of Lemma~\ref{lem:candidates}. For each proposed intersection of degree $v$ use the rule
\begin{equation}\label{eq:recurse-test}
             \text{recurse if }v^4\Le s^3,\qquad
             \text{solve directly if }v^4>s^3 .
\end{equation}
Some requests at one vertex may be solved directly while others lead to further reductions. The tests require only integer comparisons. Every recursive degree decreases strictly. The two localizations and the pullback inside the coset of pairs therefore give correctness by induction on $s$.

To charge the second alternative of \eqref{eq:recurse-test}, put $x=\log(s+2)$ and $M=(d+2)^C(1+x)^C$ with $C$ from \eqref{eq:candidate-degree}. A rejected proposal satisfies $s^3<v^4\Le s^2M^4$, so $s<M^4$. Taking logarithms gives
\begin{equation*}
              \frac{x-1}{4}\Le\frac{\log s}{4}
                     \Le Cr_d+C\log(1+x).
\end{equation*}
By \eqref{eq:absorb} we have $C\log(1+x)\Le x/8+C'$ for an absolute $C'$. Hence $x=O(r_d)$. A second use of \eqref{eq:candidate-degree} gives $\log(v+2)=O(r_d)$. Even a binary test on the square of this domain costs $2^{O(r_d^\nu)}$ up to polynomial preparation by \eqref{eq:binary-cost}. This fits $2^{O(\mathsf F(d))}$. The initial stop at $s\Le d$ has the same property. Stopping as soon as $s\Le\mathfrak q_d$ would allow $r_d^{2\nu}$ in the exponent of a direct test.

Let $\mathsf R_{d,\mathsf F}(s)$ be the worst cost on at most $s$ points. A child receives just the new record of Definition~\ref{def:faithful-request}, with no history of the presentations that led to it. Including the directly solved proposals in the first term, we have for $s>d$
\begin{equation}\label{eq:faithful-recurrence}
\begin{aligned}
 \mathsf R_{d,\mathsf F}(s)
 &\Le 2^{O(\mathsf F(d))}(s+2)^{O(1)}\\
 &\quad+(s+2)^{O(1)}
             \mathsf R_{d,\mathsf F}(\lfloor s^{3/4}\rfloor).
\end{aligned}
\end{equation}
The multiplier counts only the proposals that actually pass \eqref{eq:recurse-test} for recursion. Projection, lifting and all later preparation at the parent are local work.

Apply Proposition~\ref{prop:degree-tree} to the actual recursive calls. The second line of \eqref{eq:faithful-recurrence} gives a polynomial number of children. They satisfy \eqref{eq:child-degree} by the integer test \eqref{eq:recurse-test}. The first line supplies the allowance $A=2^{O(\mathsf F(d))}$ of \eqref{eq:tree-local}, with the same constant covering terminal calls. A visit may use a temporary list of length $\mathfrak q_d$, but the number of visits stays polynomial in $s+2$. A child receives only the data of Definition~\ref{def:faithful-request}.
\end{proof}

The degree of a group presenting a quotient may have no useful relation to the least faithful degree of that quotient. This causes no problem at the entrance to the calculation. The log order of the quotient is bounded by the log order of the cover, and we can afford a polynomial dependence on the original input size there.

% PP Pseudo-Proofs/11_bounds/4_intersection.md#11_bounds/4_intersection::cor::quotient
\begin{proposition}\label{prop:all-quotients}
Given the same ordinary algorithm, internal coset intersection and compatible-table matching in an explicit action of a permutation quotient $G\in\widehat\Gamma_d$ have charged cost
\begin{equation}\label{eq:all-quotients}
                              2^{O(\mathsf F(d))}N^{O(1)}.
\end{equation}
The denominator is arbitrary. On a presentation $\pi:Y\to G$, report emptiness or, for an answer $Kz$, a lift of $z$ and compressed generators of $\pi^{-1}(K)$.
\end{proposition}
\begin{proof}
Let $Y$ act on $a$ points. Then $\ell=\lceil\log|G|\rceil\Le a^2\Le N^2$. By \eqref{eq:linear-log-order} intersection takes polynomially many faithful requests of degrees polynomial in $d+2,N$. Apply Proposition~\ref{prop:faithful} to each, keeping the maps back to $Y$. Since $\log\mathfrak q_d=r_d^2$, substitution and summation preserve the bound.

For a table apply Proposition~\ref{prop:short-tables} once. Lift each request to the full short wreath product. With $D=\ker\pi$, the componentwise quotient in \eqref{eq:wreath-quotient} gives
\begin{equation*}
        (G\times Z)\wr W\simeq
        \bigl((Y\times Z)\wr W\bigr)/(D\times 1)^q .
\end{equation*}
The cover uses $q(a+\deg Z+1)$ points. We need the class assumption only on the quotient. Its base and the supplied top $W$ belong to $\widehat\Gamma_d$ by Definition~\ref{def:short-wreath} and Lemma~\ref{lem:presentations-section}, even for $q>d$. A polynomial bound on $q$ alone would not justify replacing $W$ by $S_q$. Use the intersection algorithm just proved, substitute into \eqref{eq:short-table-cost} and pull back the answers with their kernels.
\end{proof}
\fi

\section{Returning to the graph}\label{sec:the-witness-algorithm}
\ifoutline\else
In Figure~\ref{fig:common-neighbor} the identity survives every test on the two copies. To recover both automorphism groups we must retain even the permutations of old vertices that fix every flag.

% PP Pseudo-Proofs/12_graph/1_main.md#12_graph/1_main::lem::service
\begin{lemma}\label{lem:flag-service}
Given ordinary transport with exponent $\mathsf F$ and $D$ as in \eqref{eq:working-degree}, each stabilization in Proposition~\ref{prop:flags} returns generators on the old vertices and flags in $2^{O(\mathsf F(D))}(n+2)^{O(1)}$ charged operations.
\end{lemma}
\begin{proof}
Apply Proposition~\ref{prop:all-quotients} to the table \eqref{eq:flag-table} in $W\in\widehat\Gamma_D$ with trivial denominator. Its size is polynomial in $n+2$ by \eqref{eq:graph-record}. Since the identity solves the table, the returned coset is the full stabilizer in $W$, with the kernel on the flag pairs intact.
\end{proof}

% PP Pseudo-Proofs/12_graph/1_main.md#12_graph/1_main::thm::transfer
\Needspace{15\baselineskip}
\begin{theorem}\label{thm:transfer}
Suppose a uniform deterministic implementation of ordinary transport meets Definition~\ref{def:ordinary-kernel} for each working bound $D\Ge5$. Then a single deterministic algorithm on the words \eqref{eq:input-word} returns \eqref{eq:graph-output}. This includes generators of both automorphism groups on either outcome and an isomorphism whenever one exists. If $\delta$ is the actual maximum degree of the pair and $D=\max(5,\delta)$, the number of bit operations is at most
\begin{equation}\label{eq:transfer-time}
                     2^{O(r_D^2+\mathsf F(D))}(n+2)^{O(1)} .
\end{equation}
The constants are independent of the input and of $D$.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:all-quotients} supplies the table algorithm required by Proposition~\ref{prop:graph-transfer}. In particular Lemma~\ref{lem:flag-service} gives the full subgroup at each radius. Thus the same calculation recovers both automorphism groups even when a component multiplicity differs.

For each choice in \eqref{eq:three-exponents} take a nondecreasing integer majorant $f(D)=2^{O(\mathsf F(D))}$ for the degree factor in \eqref{eq:all-quotients}. Apply \eqref{eq:graph-transfer} with the actual degree $\delta$. The fixed power of $f(D)$ there includes the simulation of the complete calculation and only multiplies the exponent by a constant. This gives \eqref{eq:transfer-time}.
\end{proof}

\Needspace{19\baselineskip}
\subsection*{The first degree bound}

% PP Pseudo-Proofs/12_graph/1_main.md#12_graph/1_main::thm::first
\begin{theorem}\label{thm:first-fpt}
There is a deterministic algorithm for the graph problem of Theorem~\ref{thm:main}, including both generating sets and a witness on success, with bit cost
\begin{equation*}
                      2^{O(d\log(d+2))}(n+2)^{O(1)} .
\end{equation*}
\end{theorem}
\phantomsection\label{proof:first-fpt}\begin{proof}
Proposition~\ref{prop:elementary-span} supplies the first rate in \eqref{eq:two-local-rates}. By Proposition~\ref{prop:ordinary} this gives $\mathsf F(D)=D\log(D+2)$. The choice $\nu=3$ in Proposition~\ref{prop:string-exponents} suffices, since $r_D^3=O(D\log(D+2))$ by \eqref{eq:absorb}. Now apply Theorem~\ref{thm:transfer}. The inequality $D\Le\max(5,d)$ gives $D\log(D+2)=O(1+d\log(d+2))$, and the polynomial factor absorbs the constant also for an empty or edgeless pair.
\end{proof}

In Figure~\ref{fig:common-neighbor}, the flags $(a,x),(b,x)$ now explain the first choice lost. The equality bit of \eqref{eq:flag-color} is one on this pair and zero on either of its pairs with $(c,y)$. This forces $c$ to stay in place in a single copy, while the exchange of $a,b$ survives. The root is the unique vertex of degree three. Consequently \eqref{eq:root-cosets} has just one term and the pointwise calculation supplies the group of order two. One match between drawings and this group give both possible matches by \eqref{eq:all-graph-maps}.

Where does the logarithm in the first degree bound enter? It appears in the search through permutations for \eqref{eq:single-subspace}. This happens after we have fixed a batch and removed its local arrays. The batch size is controlled by \eqref{eq:batch-width} with the local degree of \eqref{eq:slot-cutoff}. All the successful permutations are combined into one coset with a correcting unit for its representative. The list examined inside the search has therefore never entered the multiplier of \eqref{eq:faithful-recurrence}. It will suffice to find the same coset faster.

\fi
\fi

\ifpartfour\else
\ifoutline\else\addtocontents{toc}{\protect\NextContentsPage}\fi
\part{Single-exponential transport}\label{part:transport}
\chapter{Restricting a permutation group on a fixed set}\label{ch:restrictions}
\ifoutline\else
The factorial in the bound of Theorem~\ref{thm:first-fpt} comes from one kind of local search. We shall replace it by a sequence of restrictions on the permutations that can carry one subspace to another. The group may shrink many times while the number of letters stays the same. We first work out how much such a search can afford to spend before constructing the individual tests.
\fi

\section{The subspace problem again}\label{sec:the-subspace-problem-again}
\ifoutline\else
% PP Pseudo-Proofs/6_auxiliary/18_algorithm.md#6_auxiliary/18_algorithm::lem::span
Let $X$ and $Y$ be row bases for two subspaces of equal positive dimension $r$. The local question left at the end of Chapter~\ref{ch:intersection} is which permutations $h$ admit a solution of
\begin{equation}\label{eq:two-bases}
                     LX\rho(h)c=Y,\qquad L\in\GL_r(F),\quad c\in C^\times .
\end{equation}
The unknown on the left allows us to forget the choice of basis of the first subspace. The unknown on the right is essential even after we have forgotten the basis. It is the freedom of applying one common correction to the entire subspace, as in \eqref{eq:single-subspace}.

For example, over $\F_3$ take the rows $(1,1)$ and $(1,-1)$ and the identity permutation. Changing a basis of a line only rescales its row, so no choice of the left scalar alone gives equality. If $C$ is the diagonal algebra, the unit $\diag(1,-1)$ on the right does. When several rows are present, one unit must serve all of them. This is the constraint that \eqref{eq:two-bases} retains.

We can make these two unknowns look much alike. Regard the matrix $X$ as a single vector. Left multiplication by an arbitrary $r$ by $r$ matrix and right multiplication by an arbitrary member of $C$ give two algebras of linear maps on this vector space. Each commutes with the other and both commute with right multiplication by $\rho(h)$. There is one change of convention to remember. The map given by $L$ followed by the map given by $L'$ sends $X$ to $L'LX$. Thus with our convention for composition, the algebra acting on the left uses the opposite multiplication.

This change of space has a cost. If the original space has dimension $m$, we now have $rm$ coordinates. We can afford a polynomial in $rm$ once. We could not afford to replace the current dimension by its square each time a different subgroup of the permutation group came into view. In the same way, listing every permutation as in Proposition~\ref{prop:elementary-span} uses only a polynomial amount of work per label, yet the list may have length $t!$ on $t$ letters.

Consider a much simpler comparison on those letters. If a label has to send a marked subset to another, a successful test can restrict us to one coset of a set stabilizer. However large its index, we have just one further problem. If instead we decide for our own convenience to work with a set stabilizer, every translate may have to be tried. This distinction between a restriction forced by the data and a subgroup chosen by the algorithm is the reason for keeping the same letters through a long succession of group changes.
\fi

\ifoutline\else\Needspace{19\baselineskip}\fi
\section{Two commuting unit corrections}\label{sec:two-commuting-unit-corrections}
\ifoutline\else
% PP Pseudo-Proofs/6_auxiliary/2_tables.md#6_auxiliary/2_tables::def::pair
\begin{definition}\label{def:two-units}
Let $H\Le S_s$ act projectively on an $m$-dimensional space $V$ over a finite field $F$. We are given generators as permutations and one matrix lift of each generator, as in \eqref{eq:projective}. Let $A,B\Le\End_F(V)$ be unital algebras given by bases. Require that $A$ and $B$ commute elementwise with each other and with the lifts. For $x,y\in V$ the problem of \emph{transport with two unit corrections} asks for
\begin{equation}\label{eq:two-units}
             \cT(x,y)=\{h\in H:x\rho(h)ab=y
                           \text{ for some }a\in A^\times,\ b\in B^\times\}.
\end{equation}
A \emph{label} is an element of $H$. The exact answer is empty or a full right coset with one representative and compressed generators for the source subgroup. We require recovery of the units for any specified successful label and chosen lift.
\end{definition}

As before $N$ includes all explicit dimensions and degrees, the generator lists, the field data of Definition~\ref{def:field-data} and the characteristic by value. Even an empty list of generators comes with the size of the permutation domain and the dimension of the space. In dimension zero we accept all labels. The same holds for two zero vectors, and exactly one zero vector gives the empty answer. We can therefore assume $x,y\ne0$.

The unit groups of $A$ and $B$ generate their product since they commute. Every scalar discrepancy of the lifts can be absorbed in the first group. Thus $H$ acts on the orbits of $A^\times B^\times$ on $V$. Equivalently we can compose two transitions by multiplying their labels, the two $A$-units in order and the two $B$-units in order, absorbing the scalar of \eqref{eq:projective} in the first product. Inversion reverses a transition. For a successful $h_0$ and for a right translate $Kr$ of a subgroup of $H$ this gives
\begin{align}
     \cT(x,y)&=\cT(x,x)h_0,\label{eq:vector-coset}\\
     \cT(x,y)\cap Kr&=\cT_K\bigl(x,y\rho(r)^{-1}\bigr)r,\label{eq:vector-translate}
\end{align}
where the subscript means that the label must lie in $K$. These are assertions about the labels. A lift chosen by evaluating a word for $h_0$ need not be the lift used when the label was found.

% PP Pseudo-Proofs/6_auxiliary/2_tables.md#6_auxiliary/2_tables::lem::specified
\begin{lemma}\label{lem:specified-two}
A specified label with a given lift can be tested in polynomial time and both units can be recovered on success. One can also decide in polynomial time whether every label succeeds.
\end{lemma}
\begin{proof}
Put $z=x\rho(h)$. The equation for the specified label is equivalent to
\begin{equation}\label{eq:two-cyclic}
                       (zB)a=yB\qquad\text{for some }a\in A^\times .
\end{equation}
Indeed the left side is $(za)B$ and two generators of the same cyclic $B$-module differ by a unit by \eqref{eq:cyclic-units}. Use Proposition~\ref{prop:unit-test} with second tensor factor $F$ to find $a$. By \eqref{eq:two-cyclic} we have $(za)B=yB$, so Lemma~\ref{lem:unit-lift} applied to these two generators constructs $b\in B^\times$ with $zab=y$ for the chosen lift.

Test the identity from $x$ to $y$ and each generator from $x$ to $x$. By \eqref{eq:vector-coset} all labels succeed exactly when these tests pass. The linear and module computations take polynomial time.
\end{proof}

The second test is particularly useful when it fails. Its failure does not say that the transporter is empty. It says that finding any proper coset containing all possible answers would make progress. We record the operations available for doing this before undertaking the group changes.

% PP Pseudo-Proofs/6_auxiliary/2_tables.md#6_auxiliary/2_tables::lem::tables
\begin{lemma}\label{lem:same-letters}
For $H\Le S_s$ a compatible table on any additional explicit $H$-set can be solved in $2^{O(s)}N^{O(1)}$ operations. This also covers internal intersection and transport of marked subsets in any such action.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:position-intersection} on the original $s$ positions with trivial local groups. It gives intersection in the required time even for the full symmetric group. In Lemma~\ref{lem:induced-rows} take the group on the $s$ letters itself as the faithful group through which the row action factors. The cost of its intersections adds over the calls. All answers are compressed on the same letters. This calculation finishes inside a coordinate comparison in the sense of \eqref{eq:coordinate-entry}. None of the trials here is charged as a separate table in \eqref{eq:ordinary-budget}. For markings keep the whole row transporter if the two marks agree and an empty entry otherwise, as in \eqref{eq:flag-table}. The empty row set gives $H$, and for $s=0$ we can test the identity directly.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/2_tables.md#6_auxiliary/2_tables::lem::lift
% PP Pseudo-Proofs/6_auxiliary/2_tables.md#6_auxiliary/2_tables::lem::transport
\begin{lemma}\label{lem:tuple-units}
Units can be lifted in polynomial time through a surjective unital homomorphism of explicit algebras, also with an opposite multiplication. In particular units in any projected image of a tuple algebra lift to units in the tuple algebra.

If $C$ is a unital algebra acting on several spaces, one can test in polynomial time whether a single unit carries given subspaces to prescribed targets in their respective spaces. On success one obtains a witness and a subalgebra of $C$ whose units form the simultaneous source stabilizer.
\end{lemma}
\begin{proof}
For a given target unit solve first for a preimage $a$ under the algebra map, with kernel $I$ in the source $D$. Since $aD+I=D$, Lemma~\ref{lem:unit-lift} applies. To see how to find the unit, compute $D/\rad D$ in matrix coordinates by Proposition~\ref{prop:algebra-cost}. The image of $I$ is the product of some whole blocks. On all remaining blocks $a$ is invertible. Add an element of $I$ making its entries in the first blocks identities, by a single linear solve. The result is invertible modulo the radical and therefore invertible by nilpotence. This also works in the opposite algebra.

For the simultaneous test take the direct sum of the spaces, adjoining the right regular module of $C$ with zero subspace on both sides. Use the diagonal image of $C$ on this sum. The regular summand makes the action faithful and gives back the coefficient by evaluation at $1_C$. Apply Proposition~\ref{prop:unit-test} to the two sums of subspaces. Because the matrix is block diagonal, equality of the sums is equivalent to every prescribed equality. Requiring the image of each source subspace to lie in itself gives linear equations on $C$ defining a unital subalgebra. Each invertible solution preserves every source subspace onto itself and its inverse satisfies the same inclusions. Its unit group followed by the witness gives all solutions.
\end{proof}

There are two distinct uses of a projection in this lemma. We can lift one unit of a projected image algebra. If we have specified several coordinates, they must first be shown to belong to the \emph{joint} image. For instance, with the same scalar representation on two spaces the two projected units may each lift, yet prescribing different scalars gives no joint lift.

% PP Pseudo-Proofs/6_auxiliary/2_tables.md#6_auxiliary/2_tables::lem::refresh
\begin{lemma}\label{lem:fresh-field}
A field given over the preceding field by explicit scalar data may be stored in fresh prime-field coordinates and in a power basis. The conversion takes polynomial time in its absolute degree $e$, its characteristic $p$ and the current data. No earlier tower of fields need be passed on.
\end{lemma}
\begin{proof}
Multiply a relative basis by a prime-field basis of the preceding field and compute the products in this basis. For a power basis let $\sigma$ be the $p$-power Frobenius. Factor $e$ by trial division. For every maximal prime power $a=\ell^v$ dividing $e$, choose
\begin{equation*}
                z_\ell\in\ker(\sigma^a-1)
                             \setminus\ker(\sigma^{a/\ell}-1).
\end{equation*}
The fixed spaces have dimensions $a$ and $a/\ell$ respectively, so linear algebra suffices. The orbit length of $z_\ell$ is $a$. In the sum of the chosen elements $\sigma^{e/\ell}$ fixes all summands except $z_\ell$. Every proper divisor of $e$ divides some $e/\ell$, so the sum has orbit length $e$ and generates the field. Its powers give the required basis. In degree one use the prime field itself.
\end{proof}
\fi

\section{A persistent forest}\label{sec:a-persistent-forest}
\ifoutline\else
An intersection or a table on $s$ letters is now affordable. A sequence of changes of subgroup is another matter. Suppose $H$ is replaced by $U$, the elements of $H$ are distributed among all the right cosets of $U$, and we do the same within each coset at the next change. The product of the indices can be as large as $s!$. Some of our changes will come with a specified coset. For those changes the index need never enter the product. We shall prove a bound on the product for all the other changes together, even when the two kinds are interspersed.

% PP Pseudo-Proofs/6_auxiliary/1_forest.md#6_auxiliary/1_forest::def::series
\begin{definition}\label{def:alternating-series}
A \emph{large alternating series} is a subnormal series with all nontrivial factors alternating groups of degrees at least $1024$. The trivial group has such a series. On a rooted forest let the roots be fixed individually and the leaves form a faithful permutation domain. The \emph{local action} at a vertex is the image of its stabilizer on its children. The forest is \emph{reduced} for the group if each nontrivial local action on $a$ children is $A_a$ with $a\Ge1024$.
\end{definition}

A normal subgroup inherits a large alternating series by intersection and a quotient by projection. Indeed, the new factors are normal subgroups or quotients of the respective simple factors. Extensions inherit the property by concatenation. So does any subgroup of a product of such groups projecting onto each of them. To see this, project onto the first coordinate. The kernel embeds in the product of its remaining images, each normal in the corresponding group. Induction on the number of coordinates gives the assertion. Every group with such a series is perfect since an extension of perfect groups is perfect. It is also centerless, since its center is a normal abelian subgroup with the same property.

Take $a$ copies of a set of $b$ letters, with $b\Ge1024$ and $a>b^2$. Let $A_a$ permute the copies and let a single $A_b$ act in exactly the same way on each copy. Looking at just one copy we see the full $A_b$, yet we cannot move a letter there while fixing every other copy. Passing to the subgroup $A_a$ of index $|A_b|$ removes precisely this dependence. The following calculation identifies the common part of the action on the fibers in general.

% PP Pseudo-Proofs/6_auxiliary/1_forest.md#6_auxiliary/1_forest::lem::narrow
\begin{lemma}\label{lem:narrow-fibers}
Let $G$ act faithfully on $\Omega\dot\cup\Lambda$, preserving both sets. Suppose $\Omega$ consists of $a\Ge1024$ fibers of size $1\Le b\Le a-2$. Suppose the induced group on the fibers is $A_a$, even after fixing $\Lambda$ pointwise, and the image $D_i$ of the stabilizer of fiber $i$ on that fiber has a large alternating series.

There is a normal subgroup $G_0$ acting as the direct product of its projections on $\Omega$ and $\Lambda$. In suitable fiber coordinates its projection on $\Omega$ is $L^a\rtimes A_a$. Its stabilizer of fiber $i$ induces a copy $L_i\trianglelefteq D_i$ of $L$ there, with
\begin{equation}\label{eq:narrow-index}
                         [G:G_0]=[D_i:L_i]\Le b! .
\end{equation}
Compute generators, identifications and a right transversal in time polynomial in $b!$ and input size.
\end{lemma}
\begin{proof}
Project onto $\Omega$, writing $P$ for the image, $K$ for its kernel on the fiber indices and $\pi_i:P_i\to D_i$ for restriction from the stabilizer of $i$. Since $P_i/K\simeq A_{a-1}$, the quotient $D_i/\pi_i(K)$ is a homomorphic image of order at most $b!<(a-1)!/2$. Thus $\pi_i(K)=D_i$ and $\ker\pi_i$ still induces $A_{a-1}$ on the other indices.

For $j\ne i$ put $K_j=K\cap\ker\pi_j$. The image $\pi_i(K_j)$ is normal in $D_i$ and is independent of $j\ne i$. Indeed $\ker\pi_i$ permutes the other indices transitively without changing the action on fiber $i$. Denote the common image by $L_i$. This group is perfect. Form the left-nested commutator of all the $K_j$ for $j\ne i$. Its projection on $i$ remains $L_i$ at every stage by perfection, while it acts trivially on all fibers whose indices have already occurred. Here each $K_j$ is normal in $K$, so commutators lie in the intersection. Conversely, a member of $K$ supported on $i$ belongs to every one of these $K_j$. This identifies all actions supported on one fiber.

\subsection*{The dependence between fibers}

Let $B=\prod_i L_i$ be the product of the supported subgroups. It is normal in $P$. Restriction to each fiber induces an isomorphism
\begin{equation}\label{eq:fiber-residue}
                          E=K/B\longrightarrow D_i/L_i .
\end{equation}
We already have surjectivity. If the $i$-th value lies in $L_i$, cancel it by a supported element. The result lies in $K_i$ and hence has every other value in the corresponding $L_j$. This proves injectivity.

Each $P_i$ acts on $E$ by inner automorphisms, as one sees in its own coordinates in \eqref{eq:fiber-residue}. The $P_i$ generate $P$, since they contain $K$ and their images together contain every three-cycle. Thus the conjugation image of $P$ on $E$ is the inner group already induced by $K$. As $E$ is centerless, the kernel $P_0$ satisfies
\begin{equation*}
                 P=P_0K,\qquad P_0\cap K=B,\qquad [P:P_0]=|E|.
\end{equation*}
The stabilizer of fiber $i$ in $P_0$ induces $L_i$. Its image in $D_i/L_i$ is central, and all of $L_i$ acts on that fiber alone.

Choose $r_i\in P_0$ taking fiber one to fiber $i$. In these coordinates the transition of $g\in P_0$ from $i$ to $j$ is given by $r_i g r_j^{-1}$ on the first fiber and hence belongs to $L=L_1$. Given any permutation in $A_a$, lift it and cancel the local coordinates by $B$. This gives the pure fiber permutations and proves $P_0=L^a\rtimes A_a$.

\subsection*{Independence from the remaining letters}

Take $G_0$ to be the preimage of $P_0$ and let $N_0$ fix $\Lambda$ pointwise in $G$. Both induce $A_a$, so $[N_0,G_0]$ also induces $A_a$. It fixes $\Lambda$ pointwise and its image $M$ on $\Omega$ is normal in $P_0$. In $P_0/M$ all supported copies have the same image, since elements of $M$ permute them transitively. The copies commute with one another. Their common image is thus abelian and perfect, hence trivial. We get $B\Le M$, and the full action on the indices gives $M=P_0$. This realizes every first projection with trivial second projection. Cancelling it gives the second projection independently. The index formula \eqref{eq:narrow-index} follows from \eqref{eq:fiber-residue}.

Use stabilizers and image maps to compute $K,K_j,D_i,L_i$. Enumerate $D_1$ from the image of $K$, keeping a lift in $K$ of each value, and list $L_1$ to form $D_1/L_1$. Conjugate the lifts by the supplied generators and project back to compute the action on $E$. Its image has at most $b!$ elements. Traversal and Schreier generators give the transversal and the kernel, and transporters in the kernel supply the fiber coordinates.
\end{proof}

The hypothesis about fixing $\Lambda$ can be checked by a kernel calculation. To ensure that the check succeeds, we need to know where a possible common simple quotient could be acting in the rest of the forest.

% PP Pseudo-Proofs/6_auxiliary/1_forest.md#6_auxiliary/1_forest::lem::locate
\begin{lemma}\label{lem:locate-quotient}
A group $G$ acting on a reduced forest has a large alternating series. For each surjection $\alpha:G\to S$ onto a nonabelian simple group some vertex stabilizer maps onto $S$ under $\alpha$ through its local action. A proper normal subgroup makes at least one nontrivial local action trivial.
\end{lemma}
\begin{proof}
Pass to the faithful images on the trees. The whole group is a subgroup of their product projecting onto each. For one tree take the kernel $K$ on the root's children. Its image on each child subtree is normal in the image there of that child's stabilizer. The latter acts on a reduced tree, since a stabilizer of a descendant already fixes the child. Induction on height, starting with a leaf, gives the series for those images and hence for $K$. The root image is trivial or simple of the required kind.

On disjoint invariant domains at least one projection kernel lies in $\ker\alpha$. Otherwise each of these normal subgroups maps onto $S$, so their iterated commutator maps onto $S$ and lies in their trivial intersection. Thus we may start with one tree. If $\alpha(K)=1$, use its root. Otherwise $\alpha(K)=S$, and the same argument for $K$ gives a child subtree through which $\alpha|_K$ factors. In the entire child stabilizer let $U$ be the kernel on that subtree. The group $[U,K]$ lies in $K$ and acts trivially on the subtree, so $\alpha(U)$ centralizes $S$. Hence $\alpha(U)=1$. The child stabilizer contains $K$ and maps onto $S$. Repeat on its faithful image. The stabilizer found in the subtree lifts to the full stabilizer of the selected vertex.

Finally extend a proper normal subgroup to a maximal proper normal subgroup. The simple quotient is nonabelian by the series assertion. The nontrivial local action found for this quotient is simple and therefore maps isomorphically onto it. In particular every element of the original normal subgroup fixing that vertex fixes all its children.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/1_forest.md#6_auxiliary/1_forest::def::normal
\begin{definition}\label{def:normalized}
Fix a rational $0<\delta<1$. A group on $s$ letters is \emph{normalized} if it is given as an internal direct product of groups with large alternating series on disjoint domains of at most $\delta s$ letters each. Unused letters are fixed. We keep all $s$ letters and specify the domains and generators of the factors. The empty product is allowed.

A \emph{normalization step} from $G$ to $U$ supplies all right translates of $U$ in $G$ and costs $\log[G:U]$ in the count of indices. A \emph{cut} passes to a supplied subgroup without enumerating its translates. We charge the work of a cut but no index for it.
\end{definition}

For example, consider $A_{2a}$ on $2a$ letters with $a\Ge1024$. Suppose a test has already forced one particular $a$-subset to go to another. After translating the target we have the setwise stabilizer of the first subset. We can insert the subset and its complement in our tree as in Figure~\ref{fig:forest-change}. At the two new vertices the actions are symmetric, and their signs agree. Restricting both to even permutations now costs just one bit of index. Choosing which $a$-subset to use without the help of the test would have cost a further $\log\binom{2a}{a}$ bits.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=Ink]
 \foreach \u in {0,7.85}{
   \foreach \i in {0,1}{
     \filldraw[draw=Accent!70,fill=Accent!6,rounded corners=4pt]
       ({\u+2.91*\i-.28},-.27) rectangle ({\u+2.91*\i+2.52},.27);
     \node at ({\u+2.91*\i+1.12},-.62) {$a$ letters};
     \node at ({\u+2.91*\i+1.12},0) {$\cdots$};
   }
 }
 \foreach \i in {0,1}{
   \draw[gi edge] (10.425,2.03)--({8.97+2.91*\i},1.14);
   \foreach \j in {0,.54,1.7,2.24}{
     \draw[gi edge] (2.575,2.03)--({2.91*\i+\j},0) node[gi point] {};
     \draw[gi edge] ({8.97+2.91*\i},1.14)--({7.85+2.91*\i+\j},0) node[gi point] {};
   }
   \node[gi point,fill=Accent] at ({8.97+2.91*\i},1.14) {};
 }
 \node[gi root] at (2.575,2.03) {};
 \node[gi root] at (10.425,2.03) {};
 \node at (2.575,2.56) {$A_{2a}$};
 \node at (10.425,2.56) {$(S_a\times S_a)\cap A_{2a}$};
 \draw[gi arrow] (5.82,1.10)--(7.18,1.10);
 \node[font=\footnotesize] at (6.50,1.39) {cut};
\end{tikzpicture}
\space
  \caption{The same $2a$ leaves before a cut and after insertion of the two parts. On the right each child of the root is fixed, and the two local permutations have equal signs.}
  \label{fig:forest-change}
\end{figure}

% PP Pseudo-Proofs/6_auxiliary/2_tables.md#6_auxiliary/2_tables::lem::words
We will use words in the original generators throughout. On an additional explicit action use the disjoint union with the faithful domain, putting the additional points first in the stabilizer chain. Lemmas~\ref{lem:presentations-sift} and~\ref{lem:presentations-maps} give the image kernel and lifts in polynomial time. In an orbit of labelings or equivalence classes it is enough to keep canonical representatives of the visited objects, recording the transitions on those representatives. For each new element keep a straight-line program, with a gate for a product or inverse and shared gates for repeated expressions. Evaluating it on the matrices gives a lift. Only when the scalar discrepancy has been accounted for may we identify two evaluations of words for the same permutation.

% PP Pseudo-Proofs/6_auxiliary/1_forest.md#6_auxiliary/1_forest::thm::forest
\begin{proposition}\label{prop:normalization}
From any $H\Le S_s$ with $s\Ge1$ we can reach a normalized subgroup and repeat after arbitrary strict cuts of the latest subgroup on the same letters. On any one such path, over all repetitions,
\begin{equation}\label{eq:normal-index}
                \sum_{\text{normalization steps }G\to U}\log[G:U]
                             =O_\delta(s).
\end{equation}
The factor generators, right transversals and generator programs take $2^{O_\delta(s)}N^{O(1)}$ operations on the path, with $N$ bounding $s$ and the largest supplied generator data. Each nontrivial factor can be taken of the form $L^a\rtimes A_a$ on $a\Ge1024$ fibers of width $b<\sqrt a$. For $\delta=1/12$ a nontrivial output can be grouped into three independent parts of sizes in $[s/4,s/2]$, including fixed letters where necessary.
\end{proposition}
\begin{proof}
Start with a star on the $s$ letters, or one leaf for $s=1$. Only insert vertices. All internal vertices have at least two children. We retain the forest at a cut, even when the new group fixes all the vertices of a subtree individually. In particular, an action on the children of a vertex once made trivial remains trivial.

\subsection*{Reducing the local actions}

Treat all vertices in an orbit together. If a nontrivial local action is intransitive, partition the children into its orbits. In the transitive imprimitive case take a nontrivial block system by Lemma~\ref{lem:presentations-blocks}. In either case transport the partition from one vertex to its orbit and insert a vertex above each nonsingleton part. This decreases the number of children at the old vertex. We never refine a trivial action.

Suppose the local group $Q$ on $t$ children is primitive. If $t<1024$ or $Q$ does not contain $A_t$, order the children at a representative and transport the ordering to the other vertices in its orbit. Pass to the subgroup preserving these orderings as it moves the vertices. For $h$ vertices the index is at most $|Q|^h$, since in the chosen coordinates every transition belongs to $Q$. For bounded $t$ we have $\log|Q|=O(t)$, and otherwise $\log|Q|\Le2t$ by Lemma~\ref{lem:primitive-order}. The new local actions are trivial. For $Q=S_t$ with $t\Ge1024$, preserve only the parity classes of the transported orderings, at a cost of at most $h$ bits. A remaining full alternating action at such a degree is already allowed. Reinspect the local groups after every change.

There are at most $s-1$ internal vertices in the final forest. At a trivialization we count the final children of those vertices, so their total number over the path is at most $2s-2$. On a fixed set of children a parity restriction is permanent. A further parity charge at a vertex needs a new insertion there. The initial vertices, new vertices and insertions together number $O(s)$. Hence all operations in this paragraph and the preceding two cost $O(s)$ in log index over the whole path.

\subsection*{Aligning top actions}

In a reduced forest call the first vertices with nontrivial local action along the paths from the roots the top vertices. They are fixed individually, their subtrees are disjoint, and all other leaves outside these subtrees are fixed. At a top vertex of arity $c$ the child subtrees have equal leaf counts $w$. If any $w\Ge\sqrt c$, take the kernel on those $c$ children, at cost at most $c\log c$. Start the local operations again. We will sum the costs of these wide actions separately.

Now all $w<\sqrt c$. Choose a top vertex of largest arity $a$. Collect the top vertices whose child actions have exactly the same kernel as the chosen one. They have the same arity since the orders of the alternating groups increase strictly. A containment of these kernels already gives equality by simplicity of the quotients. The induced identifications of $A_a$ are given by permutations by Lemma~\ref{lem:outer}. To compute the alignment, take a point stabilizer on the first set of children and find its unique fixed point on each of the others. Transport this correspondence to the other points.

Let $w_j$ be the number of leaves under a child at vertex $j$ in this class, and put $b=\sum_j w_j$. The aligned subtrees give $a$ fibers of width $b$ on a set $\Omega$ of $ab$ leaves. If $b\Ge\sqrt a$, take the kernel on the chosen set of children. This kills the action at every vertex in the class for at most $a\log a$ bits. Return to the local operations.

\subsection*{Separating a narrow class}

Suppose now $b<\sqrt a$ and let $\Lambda$ be the other letters. The pointwise stabilizer of $\Lambda$ induces a normal subgroup of $A_a$. If it were trivial on the indices, the faithful image on $\Lambda$ would map onto $A_a$. Its reduced forest consists of the other top subtrees and the remaining fixed leaves. By Lemma~\ref{lem:locate-quotient}, this quotient occurs at a vertex there. A proper descendant of a top of arity $c$ has arity at most the child width, strictly less than $\sqrt c\Le\sqrt a$. Thus the vertex found has to be a top of arity $a$, fixed by the whole group. Factoring the surjection through its action identifies the kernel on the original group with that of our chosen vertex. We would have included this top in the class.

The pointwise stabilizer therefore induces $A_a$. The forest of one fiber for its stabilizer has the old local actions, since fixing a descendant also fixes the index and hence all the aligned children with that index. By Lemma~\ref{lem:locate-quotient} this gives the required series on the fiber. As $b\Le a-2$, Lemma~\ref{lem:narrow-fibers} applies.

If the resulting subgroup is proper, use it and restart. The cost in \eqref{eq:narrow-index} is at most $b\log b\Le b^2<a$. In each fiber the new stabilizer image $L_i$ is a proper normal subgroup of $D_i$. Hence some nontrivial local action becomes trivial in each of the $a$ disjoint fiber forests. These $a$ vertices pay for this step and cannot pay for another such step. Their total contribution is $O(s)$.

If the index is one, the action on $\Omega$ is already independent. When $ab\Le\delta s$, keep this factor unchanged and continue on the complement. Use restricted generators extended by the identity. These are genuine group elements by independence. Any subgroup change ends this scan, and we search again on the whole forest. During an unchanged scan each extracted projection is independent of all the others. The extraction can be repeated until only fixed leaves remain.

\subsection*{Limiting the number of letters in one factor}

When $ab>\delta s$, stabilize a subset of $\lfloor a/2\rfloor$ children in the chosen action. The index is at most $2^a$. In every aligned copy insert vertices above the two parts. The old top action is now trivial. To see how often we can pay for this, put $m_v$ equal to the number of leaves under a top vertex $v$ and consider
\begin{equation}\label{eq:top-squares}
                               \frac1s\sum_{v\ {\rm top}}m_v^2\Le s .
\end{equation}
Passing to a subgroup or refining the tree cannot increase the sum. New top domains are disjoint subsets of old ones, since a trivial action never revives. This assertion includes supplied cuts. We count all tops, also in any factor set aside during a scan.

After the split each new piece has at most two thirds of the former size. The sum of its pieces' sizes is at most $m_v$, so the sum of their squares is at most $2m_v^2/3$. Thus the decrease in \eqref{eq:top-squares} is at least
\begin{equation*}
        \frac{\sum_j(aw_j)^2}{3s}\Ge\frac{a\cdot ab}{3s}>
                              \frac{\delta a}{3},
\end{equation*}
using $w_j^2\Ge w_j$. This bounds the sum of these charges by $3s/\delta$.

For a wide action distribute $a\log a$ evenly among its $ab$ leaves, writing $a=c,b=w$ in the single-vertex case. Since $b\Ge\sqrt a$, a leaf in a child of width $w_j$ receives at most
\begin{equation*}
              \frac{\log a}{b}\Le\frac{2\log b}{b}
                     \Le\frac{C}{\sqrt b}\Le\frac{C}{\sqrt{w_j}},
\end{equation*}
for an absolute constant $C$. A charged vertex retains its children permanently. Along one leaf, order the charged vertices from bottom to top in the final forest. The sizes of the children containing the leaf at least double at each successive charged vertex. Indeed the next such child contains the whole lower vertex with at least two children of equal width. The geometric sum at any leaf is bounded by an absolute constant. Thus all wide actions together cost $O(s)$.

\subsection*{Construction and transversals}

The estimates prove \eqref{eq:normal-index}. All stabilizers and projections are available on the leaves. Test containment of $A_t$ by membership of the three-cycles. Use orbit traversal for systems of orderings, parity classes and subsets, keeping transporters and Schreier generators. For a kernel on a child set take the orbit of an ordering. Each orbit has size equal to the index being charged. In the narrow case $b!\Le2^{O(a)}$ even if the subgroup is unchanged. There are only $O(s)$ insertions and at most $\log(s!)$ strict changes, including cuts. One scan has at most $s$ extractions. The number of passes over the forest between successive changes is therefore polynomial. The extracted factors have the asserted form by Lemma~\ref{lem:narrow-fibers}, and the series by Lemma~\ref{lem:locate-quotient} or by the extension property.

For successive normalizing subgroups $H_0\Ge H_1\Ge\cdots\Ge H_k$, take a right transversal $T_i$ for $H_i$ in $H_{i-1}$. The representatives are $t_k\cdots t_1$ with $t_i\in T_i$, since $h=h_1t_1$ and then $h_1=h_2t_2$. Their number is the product of the indices, bounded by \eqref{eq:normal-index}. A supplied cut starts a new chain of transversals and keeps the forest used for the estimate. The same bound and the generator programs above give the claimed time.

Finally let $\delta=1/12$ and the output be nontrivial, so $s\Ge12$. Add whole domains and fixed singletons until their size first reaches $s/4$, and do this twice on disjoint sets. Each part has size at most $s/3$. The remainder has size between $s/3$ and $s/2$. The three groups act independently by the direct product property.
\end{proof}

The form of the factors also gives an estimate independent of the transport problem. Recall that the support of a permutation is the set of letters it moves.

% PP Pseudo-Proofs/6_auxiliary/1_forest.md#6_auxiliary/1_forest::cor::short
\begin{proposition}\label{prop:short-support}
In any $G\Le S_s$ the elements supported on at most $3\sqrt s$ letters generate a normal subgroup of index $2^{O(s)}$. Generators and a transversal can be computed in $2^{O(s)}N^{O(1)}$ operations.
\end{proposition}
\begin{proof}
The assertion is immediate for $s=0$. In Proposition~\ref{prop:normalization} take $\delta=1/2$ without cuts. Each factor of the result is generated by its single-fiber groups and the pure lifts of three-cycles on the fiber indices. Their supports have size at most $3b\Le3\sqrt s$. The indicated subgroup therefore contains the normalized group and has the index bound by \eqref{eq:normal-index}. It is normal because conjugation preserves the size of a support. List candidate permutations and sift, using
\begin{equation*}
          \sum_{j\Le\min(s,3\sqrt s)}\binom sj j!
                     \Le(s+1)s^{3\sqrt s}=2^{O(s)} .
\end{equation*}
Traversal of the right cosets using membership in the generated subgroup gives the transversal.
\end{proof}
\fi

\section{Necessary restrictions and exact answers}\label{sec:necessary-restrictions-and-exact-answers}
\ifoutline\else
Suppose that the two vectors of \eqref{eq:two-units} have been mapped into a quotient on which all the operations in the equation are still defined. Every successful label survives comparison in the quotient. If the quotient comparison returns just one proper coset, we know where to look even when we do not know a single successful label upstairs. In contrast, if all labels survive the comparison, there is no gain in repeating the original problem. We shall use the full test of Lemma~\ref{lem:specified-two} to distinguish these outcomes.

% PP Pseudo-Proofs/6_auxiliary/17_recursion.md#6_auxiliary/17_recursion::def::contract
\begin{definition}\label{def:restriction}
A \emph{restriction} for \eqref{eq:two-units} certifies success of every label, certifies emptiness or gives a coset of a proper subgroup of $H$ containing every successful label. The last two answers are \emph{non-full}. A proper containing coset need not contain any success. A \emph{probe} is a subsidiary request used to obtain the restriction. If the present field is $F$, a request of dimension $m'$ over an extension $F'$ has \emph{charged dimension} $m'[F':F]$.
\end{definition}

We state the precise allowances that will suffice. Fix $\delta=1/12$ and suppose a deterministic procedure on a nontrivial normalized group supplies a restriction. Apart from its requests it must use $2^{O(s)}N^{O(1)}$ operations. For some absolute $c\Ge1$, a single invocation may use at most one of the following alternatives. Here $m$ is its dimension over the current field.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item It requests one restriction on the same normalized group with charged dimension strictly less than $m$. It returns the resulting answer with any required translation. This ends the present restriction.
\item For a common integer $b\Ge2$ it requests at most $b^c$ exact answers on subgroups of the present group on the same letters, each of charged dimension at most $m/b^{1/16}$.
\item It requests at most $2^{cs}$ exact answers or restrictions on groups on at most $3s/4$ letters, each of charged dimension at most $2^{cs}m$.
\end{enumerate}
Count all actual requests, including unsuccessful and repeated ones. Solve zero-dimensional comparisons locally. An ordinary request carries vectors, algebra bases and lifts on compressed permutation generators, with explicit field data. The replies are compressed cosets or the corresponding restriction answers.

In (ii) each of the at most $b^c$ questions may also concern a translate of a subgroup of the present group, provided its answer is empty or a full coset and it admits the following conversion. On each translate of a normalized subgroup reached within it, produce an ordinary problem within the same dimension allowance whose answer restores the required labels there. Direct local answers are allowed. In particular if $m/b^{1/16}<1$, the entire question is local, since no positive dimension fits. Charge its normalization and all its conversions to the caller. The number of purely local submissions is bounded by the local work of Section~\ref{sec:adaptive-reductions}, and each has only $2^{O(s)}$ translates by \eqref{eq:normal-index}. The conversion can use the large alternating series of the normalized group and the same local work bound per translate. We do not assume that an arbitrary subgroup occurring before normalization has such a series.

% PP Pseudo-Proofs/6_auxiliary/17_recursion.md#6_auxiliary/17_recursion::lem::exact
\begin{lemma}\label{lem:restriction-exact}
Given the procedure just specified, the exact problem can be solved over any $H\Le S_s$, including the permitted questions on translates. Along any path until the degree changes the sum of log indices of all enumerated splits is $O(s)$.
\end{lemma}
\begin{proof}
Normalize by Proposition~\ref{prop:normalization}. Try all translates of the normalized subgroup. For an ordinary problem on $Kr$ move the target by $\rho(r)^{-1}$ as in \eqref{eq:vector-translate} and restore $r$ on the right. For a translated question requiring conversion, convert only at this point. At a trivial group use the specified-label test. We use the same procedure for all branches, including the branch with representative one.

On the resulting normalized instance obtain a restriction. A request for a restriction on fewer letters can always be answered exactly. Full success and emptiness each end the branch. Given instead a proper containing coset $Uz$, continue the \emph{original} problem with group $U$ and target $y\rho(z)^{-1}$. Retain its original space, field, algebras and lifts restricted to $U$. A sequence of calls of kind (i) can give just one such continuation, at the enclosing exact problem. The procedure does not continue any of the intermediate restrictions.

At a probe on the same letters and at a continuation, copy the forest of the parent and treat passage to a supplied subgroup as a cut. If the group is unchanged, retain its normalization. Enumerate all translates only for the additional changes in Proposition~\ref{prop:normalization}. Its estimate \eqref{eq:normal-index} applies on each path. A fresh forest is needed only when the degree drops.

Termination follows by lexicographic descent in the number of letters, the group order and the positive dimension charged over the initial field. Nonidentity normalizations and proper continuations lower the group order. Same-group probes lower the charged dimension. Conversion on a normalized translate is local, and we do not repeat an identity normalization. Induction now proves exactness. The continuation keeps every possible success and tests it in the original problem. The answers on all normalized translates have union empty or a coset by \eqref{eq:vector-coset} or by the assumption on the translated question. Combine by Lemma~\ref{lem:presentations-cosets} and compress on the original letters.
\end{proof}

The difference between probing and continuing has a consequence for the count. A probe may work in a much smaller space. A subsequent restriction of the original group brings us back to the original space. In Figure~\ref{fig:probes} the two computations are siblings. If the continuation were drawn below the probe, the dimension would appear to increase on an edge where no such increase is allowed.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=Ink,
  group/.style={draw=Ink,line width=.65pt,fill=white,inner sep=5pt,align=center},
  textnote/.style={text=Accent,font=\footnotesize}]
  \node[group,fill=Accent!10] (g) at (6.45,2.45) {$H,\ m$};
  \node[group] (l) at (1.12,.25) {$H_1,\ m_1$};
  \node[group] (r) at (5.67,.25) {$H_k,\ m_k$};
  \node at (3.39,.25) {$\cdots$};
  \node[group,fill=Accent!10] (u) at (11.1,.25) {$U,\ m$};
  \draw[gi arrow] (g.south)--(l.north);
  \draw[gi arrow] (g.south)--(r.north);
  \draw[gi arrow,dashed] (g.south)--(u.north);
  \node[textnote] at (2.2,1.87) {$k\Le b^c$ probes};
  \node[textnote] at (10.65,1.87) {one continuation};
  \draw[Accent,line width=.6pt] (.12,-.27)--(.12,-.43)--(6.72,-.43)--(6.72,-.27);
  \node at (3.42,-.82) {$m_i\Le m/b^{1/16}$};
  \node at (11.1,-.82) {$y\rho(z)^{-1}$};
\end{tikzpicture}
\space
  \caption{An exact calculation with a proper restriction $Uz$. The left branches are the actual probes of kind \textup{(ii)}. The single branch on the right resumes the original equation on $U$.}
  \label{fig:probes}
\end{figure}
\fi

\section{The cost of recursion}\label{sec:the-cost-of-recursion}
\ifoutline\else
Three things can decrease in Lemma~\ref{lem:restriction-exact}. A smaller permutation domain gives us room to increase the dimension, sometimes by an exponential factor. A smaller dimension on the same letters pays for several probes. A smaller subgroup on those letters may give very little saving in dimension or in degree, but there is just one continuation on it.

% PP Pseudo-Proofs/6_auxiliary/17_recursion.md#6_auxiliary/17_recursion::lem::count
\begin{lemma}\label{lem:restriction-count}
Under the three alternatives of Section~\ref{sec:necessary-restrictions-and-exact-answers}, an exact problem on $s_0\Ge1$ letters in dimension $m_0\Ge1$ takes at most $2^{O(s_0)}m_0^{O(1)}$ visits, counting the restriction calls as well. Along each path the dimension charged over the initial field $F_0$ is at most $m_0\,2^{4cs_0}$.
\end{lemma}
\begin{proof}
Make one split for each normalization, with one child per translate, omitting identity splits. Contract each chain of terminating calls of kind (i) into the enclosing calculation. At the end of a chain attach every nonlocal probe and the possible continuation as in Figure~\ref{fig:probes}. For a translated probe that admits positive dimension, count even the branches answered locally, using dimension one over the caller's field for these terminal leaves. The continuation retains the dimension at the start of the chain. Every probe has at most the permitted dimension relative to that start, since the intervening calls can only have decreased it.

Write $s_j$ for the successive numbers of letters where we start fresh forests on a path. Let $M=m[F:F_0]$ at a visit over $F$, and let $b_e$ be the parameter on an edge to a probe of kind (ii). Multiplicativity of field degrees makes the successive relative dimension bounds multiply. Since a new forest has at most three quarters of the preceding degree, we obtain
\begin{equation}\label{eq:charged-path}
 \sum_j s_j\Le4s_0,\qquad
 1\Le M\Le\frac{m_0\,2^{c\sum_j s_j}}{\prod_e b_e^{1/16}}
                       \Le M_*:=m_0\,2^{4cs_0}.
\end{equation}
The product is taken up to the current positive-dimensional visit. Thus $\sum_e\log b_e\Le16\log M_*$. A contracted chain has length at most $M_*$ by strict decrease of a positive integer.

Each fresh start gives integral mass $\tau_0\Le10s_j$ by \eqref{eq:mass} and \eqref{eq:mass-permutation}, even on one letter. Each strict subgroup change at fixed degree consumes at least one by Proposition~\ref{prop:mass}. Thus the path has at most $40s_0$ proper continuations and nonidentity normalizations in all. Add at most $16\log M_*$ probes on unchanged letters since $b_e\Ge2$, and at most $4s_0$ degree drops. The contracted depth is $O(s_0+\log M_*)$.

Divide the shares of Lemma~\ref{lem:tree} equally at each normalization. Split equally between continuation and probes when both occur, giving the entire share to the kind present otherwise. Divide the probe share equally among the probes. Choosing the kind costs at most one bit per level. The rest of \eqref{eq:path-charge} costs at most
\begin{equation*}
          O\biggl(\sum_j s_j\biggr)+c\sum_e\log b_e+c\sum_j s_j .
\end{equation*}
The first term sums \eqref{eq:normal-index} over fresh starts. The others cover both branching allowances, including failed probes. Even a visit with many probes costs just one bit on the edge to its continuation. We pay for the probes along their own paths.

By \eqref{eq:charged-path} there are at most $2^{O(s_0+\log M_*)}$ leaves. Multiply by one plus the contracted depth and then by $1+M_*$ to restore the chains. This gives the asserted count.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/17_recursion.md#6_auxiliary/17_recursion::thm::recursion
\begin{proposition}\label{prop:restriction-recursion}
A uniform deterministic restriction procedure satisfying Section~\ref{sec:necessary-restrictions-and-exact-answers} yields an exact algorithm for \eqref{eq:two-units} on every permutation subgroup on $s$ letters, of bit cost
\begin{equation}\label{eq:restriction-time}
                                   2^{O(s)}N^{O(1)} .
\end{equation}
\end{proposition}
\begin{proof}
At each field change use Lemma~\ref{lem:fresh-field}. By \eqref{eq:charged-path} the absolute degree grows to at most $M_*$ times its initial value. The characteristic stays fixed. An algebra in dimension $m$ needs at most $m^2$ basis matrices of size $m$ by $m$. Compress the permutations on the original letters to at most $(s+1)^2$ generators with one lift matrix each. Send them with the vectors and algebras in fresh coordinates. The forest has at most $2s$ vertices. A child needs no record of how its basis was obtained.

Every such input or reply has length polynomial in $s,M_*$ and the initial data with a fixed exponent. Keep temporary data and conversion maps at the caller. We pay once per normalized translate for local conversion, within the same polynomial times $2^{O(s)}$ per visit. The local work hypothesis covers other temporary spaces. Thus no path iterates a polynomial increase in length.

Now apply Lemmas~\ref{lem:restriction-exact} and~\ref{lem:restriction-count}. Work per visit, including normalization, combination of answers and recovery by Lemma~\ref{lem:specified-two}, is bounded by $2^{O(s)}$ times a fixed polynomial in the original data. The visit count gives \eqref{eq:restriction-time}. Dimension zero and the empty or singleton letter set require only direct tests.
\end{proof}

Given that some label fails, how do we find a proper containing coset without trying all labels? When simple matrix blocks play distinguishable roles, preserving those roles can constrain many more objects than there are letters. We seek a single action in which to record them.
\fi
\chapter{Projective actions and two commuting algebras}\label{ch:projective-actions}
\ifoutline\else
By Proposition~\ref{prop:restriction-recursion}, the desired saving over enumeration follows once we can find restrictions of the prescribed sizes. What can be read from a single matrix block at this cost? A permutation acts through a matrix determined only up to scalar, and two changes of coordinates are allowed to correct its effect. We encode the scalar freedom and study what each correction can achieve separately. The information common to the two tests will provide further restrictions.
\fi

\section{Detecting orbits}\label{sec:detecting-orbits}
\ifoutline\else
Suppose we give each object in an orbit a different basis vector and let the group permute the vectors. If a second vector space is to carry an equation for each object, tensoring with this permutation space now makes room for all the equations. There is one difficulty with this construction. On $s$ letters an orbit may contain $s!$ objects. Even when we can afford to read an explicit list of that length, we cannot in general afford to carry that factor in the dimension passed to a recursive call.

Often it suffices to distinguish the objects by lines, which need not be independent. We construct one permutation module of dimension $2^{O(s)}$ in which every transitive set of every subgroup of $S_s$ can be represented in this way. We first build a set on which subgroups are distinguished by their orbit partitions. On the letters themselves this can fail even for three letters. The cyclic group generated by $(1\,2\,3)$ and the full symmetric group are both transitive. On ordered pairs of distinct letters the cyclic group has two orbits, the two directions round the triangle, while $S_3$ has one. The problem is to find a single enlargement that works for every pair of subgroups without using the $s!$ possible orderings of the letters.

% PP Pseudo-Proofs/6_auxiliary/3_representations.md#6_auxiliary/3_representations::def::coloring
\begin{definition}\label{def:oriented-color}
An \emph{oriented ordered coloring} of $n$ letters is an ordered partition into nonempty classes, with a linear order up to even permutation on each class. For sizes $n_1,\ldots,n_t$ its \emph{cost} is
\begin{equation}\label{eq:color-cost}
                             \log\frac{n!}{\prod_i n_i!}.
\end{equation}
Its stabilizer preserves each class and acts evenly on it.
\end{definition}

Take the nonempty intersections of two partitions in lexicographic order and give them arbitrary orientations. This refines both tests because signs multiply on disjoint invariant subsets. The cost of the refinement is at most the sum of the costs. Indeed, with the intersection sizes fixed, each ordinary refined coloring gives a distinct pair of original ordinary colorings by grouping its classes. Count the assignments by \eqref{eq:color-cost}. Orientations will be counted separately.

% New argument: a binary prefix code and the primitive order bound suffice in place of a sharper base theorem.
\subsection*{Using the same colors in many blocks}

Let a group preserve several disjoint blocks individually. Within each block of size $b$ mark a list of $r$ distinct points by the colors $1,\ldots,r$, reusing the colors in every block. Give unmarked points color zero and omit empty classes. Preserving the colors fixes every listed point. We claim that we can afford, simultaneously on all blocks, to mark a base of any primitive group on a block missing $A_b$, and even one further point when available. On a block with $b\Le32$ we can mark every point. The combined cost is at most $400n$.

For the claim recall that a base is a list with trivial pointwise stabilizer. Repeatedly fixing a point moved by the current stabilizer gives a base of length at most the log order, since each strict decrease costs a factor of at least two. For $b\Ge33$ and a primitive $D$ missing $A_b$ we have
\begin{equation}\label{eq:color-base}
                       \log|D|\Le512\sqrt b\,\log^2 b .
\end{equation}
Indeed Lemma~\ref{lem:primitive-order} gives either \eqref{eq:small-primitive} or a group of order at most $(v!)^k k!$ with $v\Le2\sqrt b$ and $k\Le\log b$, renaming the number of factors in \eqref{eq:product-primitive}.

Encode zero by a zero bit. For a positive color of binary length $j$, use $j$ ones, a zero and then its $j$ binary digits. Reading in point order recovers the coloring, and all assignments with the same histogram have the same length. The number of bits from a block is at most
\begin{equation*}
                            b+2r(1+\log b).
\end{equation*}
For $\log b\Le100$ use $r\Le b$. Otherwise put $u=\log b$ and use $r\Le513\sqrt b\,u^2$ by \eqref{eq:color-base}. The ratio to $b$ is at most $1+1026u^2(1+u)2^{-u/2}<400$, since the second term decreases for $u\Ge100$ and is less than one at $100$. This proves the claim by counting the code words. We have allowed much more than the size of a minimal base in order to use just the primitive group estimates already proved.

% PP Pseudo-Proofs/6_auxiliary/3_representations.md#6_auxiliary/3_representations::lem::bottom
\begin{lemma}\label{lem:bottom-color}
Let $K<J\Le S_n$. In each nonsingleton $J$-orbit take the translates of a smallest block of size at least two, allowing the entire orbit. Let $J_0$ be the kernel on the resulting set of blocks and $K_0=K\cap J_0$. If $K_0<J_0$, some oriented ordered coloring of cost at most $810n$ has different orbits under $K_0$ and $J_0$.
\end{lemma}
\begin{proof}
The setwise stabilizer of each block acts primitively on it. A smaller nontrivial block for this action would be a block for $J$, since a translate meeting the original block must preserve it. Call a block large here if $b\Ge33$ and its induced group contains $A_b$. On all other blocks use the simultaneous lists just described. Leave the large blocks unmarked. Write $J_1$ for the pointwise stabilizer in $J_0$ of the union of the other blocks, and $K_1=K_0\cap J_1$. The stabilizer of the coloring in $J_0$ lies in $J_1$.

For $B\Le A$ and a point $x$ the orbit equality $x^B=x^A$ is equivalent to $A=BA_x$, by matching images and taking inverses. Thus the first coloring suffices unless $J_0=K_0J_1$. In this last case $K_1<J_1$. It suffices to refine by a coloring separating this pair. Indeed if $S\Le J_1$ is the refined stabilizer in $J_0$, the equality $J_0=K_0S$ would give $J_1=K_1S$.

The group $J_1$ is normal in $J$. Its image on each large block is normal in the group induced by the block stabilizer. The image is trivial or contains $A_b$, by simplicity and the trivial centralizer of $A_b$ in $S_b$. Omit the trivial images. Suppose first that the projection $D$ of $K_1$ on some retained block misses $A_b$. If $D$ is intransitive, mark a point there. If $D$ is transitive imprimitive, mark two points of one part of a proper nontrivial block system. The larger image can move the pair across parts. If $D$ is primitive, mark a base. Its ordinary coloring orbit under $D$ has size $|D|$. If the larger orbit is the same, the larger stabilizer in that block is nontrivial. Mark an additional point moved by it. The larger orbit grows while the smaller still has size $|D|$. Extend by zero outside this block. Including orientations cannot erase an inequality of ordinary orbits.

It remains to consider the case where both images on each retained block contain $A_b$. Compare the two images under the tuple of signs. If they differ, a linear functional over $\F_2$ vanishes on the smaller image and is nonzero on the larger. Color the union of the blocks in its support as one oriented class, with the complement as a second class when nonempty. Some element of $J_1$ reverses the first orientation while no member of $K_1$ does.

With equal sign images the sign kernel in $K_1$ is proper in the sign kernel in $J_1$. Each kernel projects onto every alternating factor, since the commutator subgroup already does. By Proposition~\ref{prop:diagonals} each is a product of diagonals. Every link of the larger kernel persists in the smaller. Since the orders differ, two coordinates independent in the larger kernel must be linked in the smaller. They have equal degree, and the linking isomorphism $\varphi$ is induced by a bijection of letters by Lemma~\ref{lem:outer}.

Mark the support of a three-cycle $w$ in the first block and that of $\varphi(w)$ in the second with the same binary color. Normality of the sign kernel in $K_1$ implies that conjugations on the two coordinates intertwine under $\varphi$. Preserving the first support carries $w$ to $w$ or $w^{-1}$, and so forces preservation of the second support. The larger sign kernel can fix the first block and move the second support. This separates the ordinary orbits. Each binary test costs at most $n$, and the single-block list test costs at most $400n$. Refinement with the initial coloring gives the asserted bound.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/3_representations.md#6_auxiliary/3_representations::thm::universal
\begin{proposition}\label{prop:detect-orbits}
For $s\Ge1$ there is an explicit $S_s$-set $\cU_s$ of size $2^{O(s)}$ on which distinct subgroups have distinct orbit partitions. Its points and the action of any given permutation can be listed deterministically in $2^{O(s)}$ bit operations.
\end{proposition}
\begin{proof}
First separate the orbits of $K<J\Le S_n$ by a coloring of cost at most $2000n$, by induction on $n$. There is no such pair for $n=1$. Use the blocks of Lemma~\ref{lem:bottom-color}, omitting the individually fixed points, and write $\pi$ for the action on the $k$ blocks. Since $J\ne1$ we have $1\Le k\Le n/2$. A coloring of the blocks lifts to the letters by choosing one representative per block, transporting the classes and their orientations to the representatives, and making all other letters a new oriented class. This adds $\log\binom nk\Le n$ to the cost. Every element of $J$ preserving the lift induces a permutation preserving the coloring of the blocks.

If $\pi(K)<\pi(J)$, lift the separating coloring given by induction. Otherwise $K_0<J_0$. Choose a coloring $x$ as in Lemma~\ref{lem:bottom-color}. It is possible that $x^K=x^J$ even though $x^{K_0}\ne x^{J_0}$. In this event orbit-stabilizer gives
\begin{equation*}
             [J_x:K_x]=[J:K]=[J_0:K_0]>
                                [(J_0)_x:(K_0)_x] .
\end{equation*}
The last inequality uses the strict inclusion of the two kernel orbits. Dividing the first index by the last gives $[\pi(J_x):\pi(K_x)]>1$. Use induction on this new pair of images and refine $x$ by the lifted coloring. For the refined stabilizer $S\Le J_x$, equality of the full orbits would give $J=KS$, hence $J_x=K_xS$. Projecting contradicts the separation on the blocks. The total cost is at most $810n+n+2000k\Le2000n$.

Take $\cU_s$ to consist of all oriented ordered colorings of cost at most $2000s$. If two subgroups have the same orbits on it, the subgroup generated by them has the same orbits too. The strict inclusion just treated is impossible. To construct the set, list the $2^{s-1}$ compositions of $s$, retaining those with multinomial coefficient at most $2^{2000s}$. This test uses integers of polynomial bit length. Choose the classes successively by subsets and then the orientations, using at most $s$ additional bits. Every partial coloring so enumerated has a completion. Compare transported orders with the sorted orders by parity to act on the points. This proves the size and time bounds, without having to search for a separating coloring.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/3_representations.md#6_auxiliary/3_representations::cor::labels
\begin{lemma}\label{lem:object-lines}
For $G\Le S_s$, $s\Ge1$, acting on a nonempty explicit set $\Lambda$ with $q$ orbits, there is a permutation module for $S_s$ over any given finite field, of dimension
\begin{equation*}
                            |\cU_s|^2+\lceil\log q\rceil .
\end{equation*}
In it we find nonzero binary vectors $t_\lambda$ on pairwise distinct lines with $t_\lambda^g=t_{\lambda^g}$ for $g\in G$ in time $2^{O(s)}N^{O(1)}$.
\end{lemma}
\begin{proof}
On the coordinates $\cU_s\times\cU_s$ move only the second index. For a representative $\lambda_0$ put $K=G_{\lambda_0}$ and set
\begin{equation}\label{eq:object-code}
                        t_{\lambda_0}(u,v)=[v\in u^K] .
\end{equation}
A permutation preserving this array preserves each $K$-orbit individually as the support of its row. Adjoining it to $K$ does not change the orbit partition. By Proposition~\ref{prop:detect-orbits} it belongs to $K$. Conversely $K$ fixes the array. Moving both indices would instead allow a permutation of the rows and their supports together.

The stabilizer equality allows us to transport \eqref{eq:object-code} to the whole orbit. Append $\lceil\log q\rceil$ fixed binary digits to distinguish the orbits. The ones on the diagonal make each representative nonzero, and permutation of the coordinates preserves this property. Proportional nonzero binary vectors over a field are equal. Compute the stabilizers and transporters on $\Lambda$ and the stabilizer orbits on $\cU_s$ by traversal. The resulting work is polynomial in the explicit data and $|\cU_s|$.
\end{proof}
\fi

\section{Prescribed scalars}\label{sec:prescribed-scalars}
\ifoutline\else
It is often convenient to replace a projective action by a genuine action on a tensor product. Tensoring with the dual cancels a scalar multiplier, but costs another factor equal to the original dimension. We need a second representation whose dimension depends only on the letters. The number of letters alone cannot bound the order of a scalar, since the field can be large. We shall keep the scalar itself in the field throughout.

Proposition~\ref{prop:normalization} already gives a subgroup of affordable index with a large alternating series. For the representation we need to know how one layer acts on the next. We can choose a complement that leaves only two possible changes of coordinates between simple factors.

% PP Pseudo-Proofs/6_auxiliary/4_characters.md#6_auxiliary/4_characters::lem::decomposition
\begin{lemma}\label{lem:alternating-layer}
Every nontrivial finite group $H$ with a large alternating series admits a decomposition
\begin{equation}\label{eq:alternating-layer}
           H=L\rtimes K,\qquad L=\prod_{i\in I}T_i,\qquad T_i\simeq A_t,\quad t\Ge1024,
\end{equation}
where $L$ is minimal normal and $K$ has a large alternating series. In suitable identifications of the factors, each transition induced by $K$ is the identity or conjugation by $(1\,2)$. For $H\Le S_s$ the generators, identifications, transitions and generator words can be computed in $2^{O(s)}N^{O(1)}$ bit operations.
\end{lemma}
\begin{proof}
Choose a minimal nontrivial normal subgroup $L$ of $H$. Lemma~\ref{lem:chief-shape} and the series give the indicated factors, permuted transitively by $H$. Identify one factor $T$ with $A_t$ by $\iota:A_t\to T$ and transport this identification to each $T_i$ by any $g_i\in H$ with $g_i^{-1}Tg_i=T_i$. Write $\iota_i(x)=g_i^{-1}\iota(x)g_i$ and $g^{-1}T_i g=T_{i^g}$. The automorphisms $\alpha_i(g)$ defined by
\begin{equation}\label{eq:factor-transition}
         \iota_{i^g}(\alpha_i(g)(x))=g^{-1}\iota_i(x)g
         \quad\text{satisfy}\quad
         \alpha_i(gh)=\alpha_{i^g}(h)\circ\alpha_i(g).
\end{equation}
By Lemma~\ref{lem:outer}, $\Aut(A_t)=S_t$. The subgroup $D$ generated by conjugation by $(1\,2)$ complements $\Inn(A_t)$. Take $K$ to consist of the elements with all transitions in $D$. This is a subgroup by \eqref{eq:factor-transition}.

As $n$ ranges over $L$, the tuple $(\alpha_i(n))_{i\in I}$ runs bijectively through the tuples of inner automorphisms, since the factors are centerless. Thus $K\cap L=1$. Given $g$, choose the coordinates of $n$ independently so that $\alpha_i(g)\circ\alpha_i(n)\in D$. Since $n$ fixes every index, $ng\in K$. This proves \eqref{eq:alternating-layer}, and $K\simeq H/L$ inherits the series.

For the construction take the first nontrivial term of a chief series of $H$ and then of $L$ to obtain $L$ and $T$. Find the conjugates and the $g_i$ by orbit search, testing equality by membership on generators. There are at most $\log|H|$ factors and $t\Le s$ since $t!/2\Le s!$. Propositions~\ref{prop:quotient-algorithms} and~\ref{prop:effective-letters} give the natural letters and the transitions within budget. For example, the image of each three-cycle determines the image of its support, and intersecting triples recovers each letter. The adjusted generators $ng$ generate $K$ because the adjustment is the projection along $L$. Keep the words by sifting throughout.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/4_characters.md#6_auxiliary/4_characters::def::character
\begin{definition}\label{def:scalar-query}
Suppose $\theta:E\to G\Le S_s$ is onto and $\chi:\ker\theta\to F^\times$ is a homomorphism invariant under conjugation by $E$. We are given generators of $G$ with chosen lifts in $E$. A \emph{scalar query} takes a product and inverse circuit in these lifts whose permutation is the identity, and returns its value under $\chi$.
\end{definition}

In $E/\ker\chi$ the kernel over $G$ is central, since $z$ and $z^g$ have the same value for $z\in\ker\theta$. Identify this kernel with $\im\chi$ and enlarge the scalar group to $F^\times$ by forming
\begin{equation}\label{eq:central-scalars}
        \widehat G=\bigl((E/\ker\chi)\times F^\times\bigr)
                         \big/\{(c,c^{-1}):c\in\im\chi\}.
\end{equation}
The two factors embed and the preimage of the identity of $G$ is now $F^\times$. Write hats for full preimages in this group. Two lifted words with the same permutation differ by one scalar, found by querying their quotient. If we have adjusted a lift by a scalar, keep that coefficient separately and multiply it in after the query. We need no enumeration of the field units.

% PP Pseudo-Proofs/6_auxiliary/4_characters.md#6_auxiliary/4_characters::lem::alternating
\begin{lemma}\label{lem:alternating-scalars}
Over a natural $A_n$ with $n\Ge1024$, the preimage $\widehat{A_n}$ has a nonzero $F$-representation of dimension at most $2^n$ on which each central scalar acts by itself. Given lifts of $(1\,2\,i)$, their matrices can be constructed with $2^{O(n)}$ field and circuit operations and scalar queries.
\end{lemma}
\begin{proof}
Put $x_i=(1\,2\,i)$ for $3\Le i\Le n$. A presentation of $A_n$ on these generators is
\begin{equation}\label{eq:three-presentation}
                     x_i^3=1,\qquad (x_i x_j)^2=1\quad(i\ne j).
\end{equation}
For the order bound start with $n=3$. At the next stage write $z=x_n$. The subgroup on the earlier generators has order at most $(n-1)!/2$. A list of representatives covering its right cosets is
\begin{equation*}
                      1,\quad z,\quad z^{-1},\quad z^{-1}x_i\quad(3\Le i<n).
\end{equation*}
Indeed $zx_i=x_i^{-1}z^{-1}$. For the last representatives multiplication on the right reduces by
\begin{align*}
       z^{-1}x_i^2&=x_i z,\\
       z^{-1}x_i x_j&=x_jz x_i^{-1}=x_j x_i^{-1}z^{-1}x_i
                            &&(i\ne j,\ i,j<n),\\
       z^{-1}x_i z&=z x_i^{-1}=x_i^{-1}z^{-1}x_i .
\end{align*}
For example, the middle line uses $x_ix_j=x_j^{-1}x_i^{-1}$ followed by $z^{-1}x_j^{-1}=x_jz$. This proves closure under the generators, hence under their inverses since the cubes are one. There are at most $n$ cosets. The displayed permutations satisfy the relations and act transitively with a point stabilizer containing $A_{n-1}$. Thus they attain the order bound $n!/2$.

\subsection*{One scalar for all pairs}

For a three-cycle $x$ take a lift $U$. The lifts of the centralizer of $x$ commute with $U$. Their commutator with $U$ is scalar and gives a character of the centralizer, trivial on $x$ and on the perfect alternating group on the remaining letters. Together these generate the centralizer. Choose a lift $R_0$ of an inverter, for instance a transposition on the triple times one on the unused letters. Write
\begin{equation*}
                   U^3=u,\qquad R_0^{-1}UR_0=vU^{-1},\qquad v^3=u^2 .
\end{equation*}
The last equality follows by cubing. The scalar $v$ is independent of the inverter by the centralizer assertion. As in \eqref{eq:normalized-cycle}, $X=(v/u)U$ has cube one and is inverted by each such lift. This normalization works even in characteristic three. The ratio of two choices has square and cube one. Uniqueness implies that conjugation transports the normalized lifts exactly.

Let $X_i$ be the resulting lifts. The square of $X_iX_j$ for $i\ne j$ is scalar by \eqref{eq:three-presentation}. The subgroup fixing $1,2$ pointwise is transitive on ordered pairs of distinct remaining letters, so the scalar is the same $\lambda$ for every pair. Swapping $1,2$ and two spare letters inverts both cycles, whence
\begin{equation*}
                 \lambda=(X_i^{-1}X_j^{-1})^2=(X_jX_i)^{-2}=\lambda^{-1}.
\end{equation*}
Present the preimage by the scalar group relations, centrality of the scalars and the rules
\begin{equation}\label{eq:three-scalars}
                      X_i^3=1,\qquad (X_iX_j)^2=\lambda\quad(i\ne j).
\end{equation}
The group they define surjects onto it, injectively on the scalars. Modulo the scalars the map is an isomorphism by \eqref{eq:three-presentation}, which proves the assertion.

\subsection*{Matrices over the given field}

If $\lambda=1$, take one dimension and let the $X_i$ act trivially. Otherwise the characteristic is odd and $\lambda=-1$. On a basis indexed by subsets of the $n$ letters let $e_i$ toggle membership of $i$ in $S$ with sign $(-1)^{|\{j\in S:j<i\}|}$. These are involutions. Distinct toggles anticommute because exactly one changes the other's sign. Set
\begin{equation*}
             U_0=e_1-e_2,\qquad V_i=e_2-e_i,\qquad Z_i=U_0V_i/2 .
\end{equation*}
Both differences square to $2I$ and $U_0V_i+V_iU_0=-2I$. Hence $U_0V_iU_0=-2(U_0+V_i)$, so $Z_i^2=-I-Z_i$ and $Z_i^3=I$. For $i\ne j$ the same product gives
\begin{equation*}
                         Z_i Z_j=-(e_1-e_i)(e_2-e_j)/2 .
\end{equation*}
The last two differences anticommute and square to $2I$, giving $(Z_iZ_j)^2=-I$. This verifies \eqref{eq:three-scalars} on sending $X_i$ to $Z_i$ and the scalars to scalar matrices. Find $u,v,\lambda$ by queries on identity permutations and undo the normalizations to recover the matrices of the original lifts.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/4_characters.md#6_auxiliary/4_characters::thm::small
\begin{proposition}\label{prop:prescribed-character}
For the data of Definition~\ref{def:scalar-query} with $s\Ge1$ there is a nonzero $F$-representation of $E$ of dimension $2^{O(s)}$ in which every $z\in\ker\theta$ acts by $\chi(z)I$. Matrices on the supplied lifts can be computed with $2^{O(s)}N^{O(1)}$ bit operations and scalar queries, excluding work inside the queries. The same bound holds for the sum of the circuit lengths queried.
\end{proposition}
\begin{proof}
In \eqref{eq:central-scalars} write $Z=F^\times$. Apply Proposition~\ref{prop:normalization} once to obtain $R\Le G$ with a large alternating series and $[G:R]=2^{O(s)}$. For any $H\Le R$ with such a series we construct a representation of $\widehat H$ of dimension at most $2^{\tau_0(H)}$ on which $Z$ acts by scalars as prescribed. For $H=1$ use one dimension. Otherwise take \eqref{eq:alternating-layer}. The preimages of distinct factors commute, since fixing a lift in one gives a central commutator character on the other, trivial on $Z$ and hence trivial by perfection of the projected factor.

Let $X_{i,j}$ be the normalized lift of $(1\,2\,j)$ in $\widehat T_i$, and $\lambda_i$ its factor's scalar in \eqref{eq:three-scalars}. A lift of $k\in K$ conjugates $X_{i,j}$ to $X_{i^k,j}$ or its inverse according to the transition. Indeed $(1\,2)$ inverts the cycle, and the inverse of a normalized lift is normalized for the inverse cycle. In both cases $\lambda_{i^k}=\lambda_i$, since $(X^{-1}Y^{-1})^2=(YX)^{-2}$ and each sign is its own inverse.

We can therefore implement the odd transition by interchanging two summands. Use $Z_{i,j}=I_{2^t}$ for $\lambda_i=1$ and otherwise take $Z_{i,j}=Z_j$ from Lemma~\ref{lem:alternating-scalars}. On a space of dimension $2^{t+1}$ take
\begin{equation*}
      X_{i,j}\longmapsto Z_{i,j}\oplus Z_{i,j}^{-1},\qquad
      z\longmapsto zI_{2^{t+1}}\quad(z\in Z).
\end{equation*}
The inverse matrices satisfy the same relations by the preceding calculation. Tensor the spaces over $i\in I$, with each factor acting in its own position. This gives a representation $A$ of $\widehat L$ since scalar tuples of product one act trivially. Let $P(k)$ move position $i$ to $i^k$ and exchange its two summands for an odd transition. By \eqref{eq:factor-transition} this is a right action. Conjugation by $P(k)$ implements the action of any lift of $k$ on the matrices of $A$.

Recursively construct $B$ on $\widehat K$. For $l\in L$ and $k\in K$ assign
\begin{equation*}
        \widehat l\widehat k\longmapsto
                    \bigl(A(\widehat l)P(k)\bigr)\otimes B(\widehat k).
\end{equation*}
The two preimages meet in $Z$, so moving a scalar from one lift to the other leaves the tensor unchanged. The conjugation rule proves multiplicativity. By \eqref{eq:mass-simple}, $t+1\Le\tau_0(A_t)$ for $t\Ge1024$, since $t!/2\Ge2^{t+1}$. Proposition~\ref{prop:mass} therefore bounds the logarithm of the dimension by
\begin{equation*}
                   |I|(t+1)+\tau_0(K)\Le\tau_0(H).
\end{equation*}
Only the complement requires a recursive construction, so there are at most $\tau_0(R)=O(s)$ layers by \eqref{eq:mass-permutation}, with the one-letter case trivial.

For each generator $g=lk$ compute its projection $k$. By sifting, express the coordinates of $l$ in the three-cycles and $k$ in the compressed generators of the complement. Choose generator words from the top down and evaluate their matrices from the bottom up. The given and reconstructed lifts have the same permutation, so one query on their quotient, with the recorded scalar adjustments, corrects the matrix. Compress the generator lists on the original letters and share the gates of the word circuits between layers. Their lengths then add over the layers.

Finally choose representatives $t_i$ of $Rt_i$ in $G$ with lifts $T_i$. Take a direct sum of copies of the space just constructed. A lift $u$ of $g$ takes copy $i$ to copy $j$ for $Rt_i g=Rt_j$, using the matrix of $T_i u T_j^{-1}$ in $\widehat R$. For the next lift $v$ carrying $j$ to $k$,
\begin{equation*}
             (T_i u T_j^{-1})(T_j v T_k^{-1})=T_i(uv)T_k^{-1}.
\end{equation*}
This gives a representation of $\widehat G$ on which a central scalar acts as itself in every copy. Pull it back to $E$. The index and original dimension are both $2^{O(s)}$. Orbit and coset searches, membership programs, relation tests and tensor products have polynomial cost in the data, the index and these dimensions. Using shared gates to evaluate products and inverses gives the same bound on the total lengths of all query circuits.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/4_characters.md#6_auxiliary/4_characters::cor::inverse
\begin{lemma}\label{lem:inverse-multiplier}
For a projective action of $G\Le S_s$ with chosen generator matrices over $F$, one can construct over $F$ a projective action of dimension $2^{O(s)}$ with inverse multiplier. The tensor product is a genuine $G$-action. The bit cost is $2^{O(s)}N^{O(1)}$.
\end{lemma}
\begin{proof}
For $s=0$ add one fixed point. If we allow the zero space as well, take multiplier one and use the trivial one-dimensional auxiliary action there. In positive dimension form $E$ from the pairs of generating permutations and lift matrices. An element in the kernel of projection has a scalar matrix. Take the reciprocal of that scalar for $\chi$. Evaluate each query of Proposition~\ref{prop:prescribed-character} on the original matrices. When the same words are used in both factors the scalar discrepancies cancel, and the tensor product descends to $G$.
\end{proof}
\fi

\section{Semilinear motion}\label{sec:semilinear-motion}
\ifoutline\else
A matrix block can carry two sorts of information. One tensor factor can be changed freely by the correction, while the motion of the other has already been specified up to a scalar. We want to impose this distinction by linear equations whose indices are permuted on a common set. In particular the set of indices should be small even when the tensor factors have large dimensions.

% PP Pseudo-Proofs/6_auxiliary/5_encoding.md#6_auxiliary/5_encoding::def::motion
\begin{definition}\label{def:block-motion}
Let $H\Le S_s$ act on an explicit nonempty finite set $I$ with $q$ orbits. In a \emph{prescribed block motion} we are given
\begin{equation}\label{eq:motion-space}
                          W=\bigoplus_{i\in I}P_i\otimes_{L_i}D_i,
\end{equation}
over $F$, where $L_i/F$ are finite extensions and the two spaces at $i$ are nonzero over $L_i$, of dimensions constant on orbits. A label $h$ gives field isomorphisms $\sigma_{i,h}:L_i\to L_{i^h}$ over $F$ and invertible $\sigma_{i,h}$-semilinear maps $d_{i,h}:D_i\to D_{i^h}$ up to scalars in the target field. Field maps compose exactly and the $d$ compose up to scalar. All data are given on generators. At $h$ the allowed maps are
\begin{equation}\label{eq:motion-maps}
                 \bigoplus_i p_i\otimes d_{i,h},\qquad
                  p_i:P_i\to P_{i^h}\quad\text{$\sigma_{i,h}$-semilinear}.
\end{equation}
The $p_i$ are arbitrary, possibly singular. The two occurrences of the field map make the tensor map well defined. Scalars on $d_{i,h}$ can be absorbed into $p_i$.
\end{definition}

\begin{definition}\label{def:motion-encoding}
An \emph{encoding} consists of an $F$-space $R$ with specified summand $W$, an $H$-permutation module $B$ and a linear map $\eps:B\to\End_F(R)$. At every $h\in H$ consider the solutions $S\in\End_F(R)$ of
\begin{equation}\label{eq:motion-equations}
                         \eps(v)S=S\eps(v^h)\qquad(v\in B).
\end{equation}
Restriction to $W$ must give a bijection from these solutions to \eqref{eq:motion-maps}, preserving invertibility in both directions. Fixed vectors of $B$ must specify the identity and the projection onto $W$.
\end{definition}

A small example explains one part of the construction. Suppose an unknown block must be $a\otimes 1$ for a completely free matrix $a$. It suffices to make it commute with $1\otimes E_{11}$ and $1\otimes C$, where $C$ cycles a basis of the second space. Multiplying $E_{11}$ on the two sides by powers of $C$ gives all matrix units. Commutation with the diagonal units first forces a block diagonal map in that basis, and the other units force the diagonal blocks to be identical. The difficulty in \eqref{eq:motion-maps} is that the prescribed map may depend on the entire permutation $h$. We connect the given block to a copy on which the prescribed map is the identity, and put the equations just described on that copy.

% PP Pseudo-Proofs/6_auxiliary/5_encoding.md#6_auxiliary/5_encoding::lem::prefix
\begin{lemma}\label{lem:prefix-order}
The letters of $K\Le S_s$ can be ordered so that for every prefix $A$ the group contains a direct product of groups supported respectively on $A$ and its complement, of index $2^{O(s)}$ in $K$. Such an order can be found in $2^{O(s)}N^{O(1)}$ operations.
\end{lemma}
\begin{proof}
For at most one letter take the given order. Otherwise use Proposition~\ref{prop:normalization} with $\delta=1/6$ and no cuts. Group the independent factors and fixed singletons into two parts of sizes at most $2s/3$. For $s\Ge3$ stop the first part when it first reaches $s/3$, since each increment is at most $s/3$. For $s=2$ use singletons. Recurse in the two groups and concatenate their orders.

For any prefix at least one part is entirely inside or entirely outside it. Keep its whole group. In the other part, if divided by the prefix, take the product given by induction. For this particular prefix we thus pay indices on only one path. The log index is bounded by a constant times $s+(2/3)s+(2/3)^2s+\cdots=3s$. The entire binary tree has $O(s)$ vertices, giving the time bound.
\end{proof}

\subsection*{Transferring an action to a second copy}

% PP Pseudo-Proofs/6_auxiliary/5_encoding.md#6_auxiliary/5_encoding::lem::paths
\begin{lemma}\label{lem:swap-paths}
Let $s\Ge1$, let $I$ be transitive, fix $i_0\in I$ and set $K=H_{i_0}$. Take $h_i$ carrying $i_0$ to $i$, with $h_{i_0}=1$. Given a genuine representation $m$ of $K$ on $M$, we can construct an $H$-set of pairs $(i,j)$ with at most $s+1$ orbits and $2^{O(s)}$ pairs over each $i$. The set has two disjoint equivariant sections over $I$ and carries one copy of $M$ at each pair. The transports of $h$ on these copies are
\begin{equation}\label{eq:swap-ends}
          m(h_i h h_{i^h}^{-1})\quad\text{on the first section},\qquad
                         1\quad\text{on the last}.
\end{equation}
Over each $i$ the copies are connected by edges labeled by transpositions on $2s$ letters. The edges carry invertible maps compatible with the transports, with labels conjugated by $h$. The construction costs $2^{O(s)}N^{O(1)}$ operations.
\end{lemma}
\begin{proof}
Take two copies of the letters. Put $J=K\times K$ on these copies and let $H$ act on the first alone. For a prefix $A$ of Lemma~\ref{lem:prefix-order}, let $g_A$ interchange each of its letters with its copy. Write $\omega$ for the full swap. Retain just the $H$-orbits of
\begin{equation*}
                                (i_0,Jg_A),
\end{equation*}
with right multiplication in the second coordinate. The square of the direct product given for $A$ lies in $J\cap g_A^{-1}Jg_A$. Indeed the swap interchanges the two copies of the group on $A$ and leaves the two complementary groups in place. Its index in $J$ is the square of an index $2^{O(s)}$. Restricting to the first copy of $K$ cannot increase this index. Thus the number of pairs over $i_0$, summed over the $s+1$ prefixes, is $2^{O(s)}$, and the same holds over each $i$.

The sections are $(i,Jh_i)$ and $(i,J\omega h_i)$. The first coordinates determine distinct cosets on either list. A full swap cannot preserve the two sets of letters, so the lists are disjoint. They are equivariant because $h_i h h_{i^h}^{-1}\in K$ and conjugation by $\omega$ moves this element to the second copy. Choose one representative $r_j$ for each coset $j$ occurring, using the indicated representatives on the two lists.

For any $u\in S_{2s}$ connecting two occurring cosets use the matrix
\begin{equation}\label{eq:swap-edge}
                    m_{j,u}=m\bigl(\operatorname{pr}_1(r_j u r_{ju}^{-1})\bigr).
\end{equation}
The element in parentheses before projection belongs to $J$. Intermediate representatives cancel, giving $m_{j,u}m_{ju,v}=m_{j,uv}$. For $u=h$ the first section gives the first map of \eqref{eq:swap-ends}. In the last the element in $J$ is $\omega(h_i h h_{i^h}^{-1})\omega^{-1}$, with trivial first projection.

Join $(i,j)$ to $(i,jt)$ by the map \eqref{eq:swap-edge} for each transposition $t$ whenever both pairs occur. Consecutive prefixes give a path to the last section over $i_0$. Translates connect every pair to that section, since
\begin{equation}\label{eq:swap-square}
                   m_{j,t}m_{jt,h}=m_{j,h}m_{jh,h^{-1}th}.
\end{equation}
Both sides evaluate $th$ with the same endpoints. Orbit traversal enumerates just the retained pairs, using membership in $J$ to compare cosets and programs in $K$ to evaluate $m$. Testing the $O(s^2)$ transpositions at each pair gives the cost bound.
\end{proof}

Figure~\ref{fig:swap-transport} illustrates the role of \eqref{eq:swap-square}. If the vertical map at the right is known, commutation along the two horizontal edges determines the vertical map at the left. Along the bottom path the transposition may have a different name.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=Ink]
  \foreach \y/\p/\t in {2/i/t,0/{i^h}/{h^{-1}th}}{
    \node[anchor=east] at (-.9,\y) {over $\p$};
    \foreach \xx in {0,3.65,6.8,10.65}
      \node[gi point] at (\xx,\y) {};
    \draw[gi arrow] (.13,\y)--(3.50,\y);
    \draw[gi edge,densely dotted] (3.88,\y)--(6.55,\y);
    \draw[gi arrow] (6.95,\y)--(10.50,\y);
  }
  \node at (1.82,2.32) {$t$};
  \node at (1.82,-.36) {$h^{-1}th$};
  \foreach \xx in {0,3.65,6.8,10.65}
    \draw[gi arrow] (\xx,1.86)--(\xx,.15);
  \node[anchor=east] at (-.05,1) {$m(k)$};
  \node[anchor=west] at (3.74,1) {$m_{jt,h}$};
  \node[anchor=west] at (10.74,1) {$1$};
  \node[text=Accent] at (0,2.62) {first};
  \node[text=Accent] at (10.65,2.62) {last};
  \node[font=\footnotesize] at (5.34,-.80) {$k=h_i h h_{i^h}^{-1}$};
\end{tikzpicture}
\space
  \caption{A pair of paths above $i$ and $i^h$. The vertical maps are the transports of $h$. The final column uses the second section of \eqref{eq:swap-ends}.}
  \label{fig:swap-transport}
\end{figure}\FloatBarrier

\subsection*{Linear maps over one field}

% PP Pseudo-Proofs/6_auxiliary/5_encoding.md#6_auxiliary/5_encoding::lem::linear
\begin{lemma}\label{lem:linear-motion}
When $I$ is transitive and $L_i=F$ for all $i$, an encoding exists with $\dim R\Le2^{O(s)}\dim W$. The permutation basis of $B$ can be taken on a set of size $2^{O(s)}$ common to all such inputs on $s$ letters. The construction takes $2^{O(s)}N^{O(1)}$ bit operations.
\end{lemma}
\begin{proof}
If $s=0$ add a fixed letter. Use the notation of Lemma~\ref{lem:swap-paths}. Identify the $P_i$ with one space $P$ by bases, and the $D_i$ with $D=D_{i_0}$ by the prescribed transports along the $h_i$. Up to a scalar, $d_{i,h}$ is now the matrix $d(k)$ of the projective stabilizer action at $k=h_i h h_{i^h}^{-1}$. By Lemma~\ref{lem:inverse-multiplier} there are matched lifts $\tau(k)$ on a space $T$ of dimension $2^{O(s)}$ giving a genuine action
\begin{equation}\label{eq:matched-lifts}
                M=D\otimes T,\qquad m(k)=d(k)\otimes\tau(k).
\end{equation}
Set $P'=P\otimes T^*$. Enlarge $W$ by one copy of $P'\otimes M$ for each pair $z=(i,j)$ of Lemma~\ref{lem:swap-paths}. Include fixed operators for the identity of $R$ and the projection onto $W$. The latter forces each solution to preserve the splitting into $W$ and the sum of the auxiliary copies, even when singular.

Give the pairs $z$ the vectors $t_z$ of Lemma~\ref{lem:object-lines}, padding the extra fixed coordinates to $\lceil\log(s+1)\rceil$. For $v$ in the dual permutation module prescribe the diagonal operator which multiplies copy $z$ by $v(t_z)$ and vanishes on $W$. A nonzero block of a solution from $z$ to $z'$ requires $v(t_z)=v^h(t_{z'})$ for every $v$, so $z'=z^h$. Conversely all such blocks respect these equations. This is the only place where we need to distinguish all the pairs.

Use one further permutation basis, indexed by the transpositions on the doubled letters under conjugation. For $t$ put the block $E_{z,t}=1\otimes m_{j,t}$ along each edge with label $t$, zero at a missing edge. Prescribe the two fixed operators $1\otimes E_{11}$ and $1\otimes C$ from the beginning of the section simultaneously on the last copies of $P'\otimes M$, zero elsewhere. At the last copy over $i$ the solution must have the form $a_i\otimes1_M$.

For arbitrary $a_i\in\End_F(P')$ the blocks $S_z=a_i\otimes m_{j,h}$ satisfy the auxiliary equations by \eqref{eq:swap-square}. They are the only possibilities. Indeed, writing $zt=(i,jt)$, each existing edge imposes
\begin{equation*}
                   E_{z,t} S_{zt}=S_z E_{z^h,h^{-1}th}.
\end{equation*}
Invertible edge matrices propagate the last block uniquely along any path. The displayed solution works along all paths, so a cycle imposes no further condition. We have used no inverse of $a_i$.

\subsection*{Recovering the original block}

Include a final fixed operator from $W$ into the first copies, zero on the rest of $R$, with components
\begin{equation}\label{eq:identity-insertion}
           \iota_i(p\otimes d)=
                  \sum_l p\otimes e_l^*\otimes d\otimes e_l,
\end{equation}
for dual bases of $T^*,T$. The tensor inserted is nonzero in every characteristic. This operator is injective on $W$. Its equation forces the map on $W$ to carry summand $i$ into summand $i^h$ and determines it there by the first auxiliary block $a_i\otimes d(k)\otimes\tau(k)$, by \eqref{eq:matched-lifts}.

In the coordinates of $P$, take one block $b$ of $a_i$ on $T^*$. Preservation of the image in \eqref{eq:identity-insertion} requires
\begin{equation*}
              \sum_l e_l^*b\otimes e_l\tau(k)
                    \ \in\ F\,\sum_l e_l^*\otimes e_l .
\end{equation*}
The left side depends injectively on $b$, since the $e_l\tau(k)$ are a basis. The inverse transpose $\tau(k)^{-T}$ gives the identity tensor itself. Thus every such $b$ is its scalar multiple, including zero. Collecting these scalars gives $a_i=p_i\otimes\tau(k)^{-T}$ with arbitrary $p_i$, inducing precisely $p_i\otimes d(k)$ on the original block. That map determines $p_i$ by evaluation on a nonzero second factor. Its extension is unique and the whole extension is invertible exactly when all $p_i$ are invertible.

There are $2^{O(s)}$ auxiliary copies per original summand, each larger by a factor $(\dim T)^2$. The dual permutation basis from the pair labels, the transpositions and a fixed number of fixed points form a common permutation domain. Orbit searches and matrix operations on these spaces give the stated cost.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/5_encoding.md#6_auxiliary/5_encoding::thm::encode
\begin{proposition}\label{prop:motion}
For the data in Definition~\ref{def:block-motion} there is an encoding with
\begin{equation}\label{eq:motion-size}
      \dim_F R\Le 2^{O(s)}\dim_F W,\qquad
      \dim_F B\Le 2^{O(s)}+\lceil\log q\rceil .
\end{equation}
When $S$ is already required to respect the enlarged orbit summands, one common permutation domain of size $2^{O(s)}$ suffices for all inputs at degree $s$. The construction takes $2^{O(s)}N^{O(1)}$ bit operations. Further operator equations on $W$ may be imposed by extending their operators by zero.
\end{proposition}
\begin{proof}
In one orbit put $L=L_{i_0}$. Take the orbit of $(i_0,1_L)$ on pairs $z=(i,\phi)$ where $\phi:L\to L_i$ is an $F$-isomorphism, using
\begin{equation*}
                          z^h=(i^h,\phi\sigma_{i,h}) .
\end{equation*}
The number of pairs over $i_0$ is the order of the stabilizer image in $\Aut_F(L)$. This image is cyclic. A generator lifts to a single permutation, whose order is bounded by the product of its cycle lengths, at most $2^s$. There are therefore at most $2^s$ pairs over each $i$, even if the full field degree is much larger.

Give the additive spaces $P_i,D_i$ their $L$-structures via $\phi$. The prescribed transports between the new copies are $L$-linear and compose projectively. As $\phi$ is onto, each tensor over $L$ identifies canonically over $F$ with the original block of \eqref{eq:motion-space}. Denote the sum on the pairs by $W_0$. Apply Lemma~\ref{lem:linear-motion} over $L$ to obtain $R_0$. Restrict scalars to $F$, keeping the same permutation basis for the operators, and prescribe a fixed operator of multiplication by a field generator of $L/F$. Commuting with this operator forces $L$-linearity. The equations on the basis then hold on its entire $L$-span.

Now adjoin the original orbit summand of $W$, extending the operators by zero. Include the identity, the projection onto this summand and the fixed map $\Delta$ that repeats each original block in all the copies over it in $W_0$, zero on $R_0$. Commutation with $\Delta$ forces one and the same underlying $F$-linear map on each copy over $i$, with target the block at $i^h$. The repetition is injective. There is no division by the number of copies.

For $\phi'=\phi\sigma_{i,h}$, linearity of $p_z$ between the new spaces says
\begin{equation*}
                     p_z(w\phi(b))=p_z(w)\phi'(b)\qquad(b\in L).
\end{equation*}
This is precisely $\sigma_{i,h}$-semilinearity in the original coordinates. Choose the same representative of $d_{i,h}$ for each copy. Injectivity of the map $p_z\mapsto p_z\otimes d_{i,h}$ shows that the $p_z$ give the same $p_i$ throughout. Conversely each such choice extends uniquely with the prescribed invertibility property.

Use direct sums of all operators, reusing the permutation basis on the separate orbits. If there is no prior restriction to the orbit summands, add $\lceil\log q\rceil$ fixed operators acting by distinct binary lists of scalars on them. These kill all blocks between different orbits in \eqref{eq:motion-equations}. The projection onto $W$ gives the assertion about further equations. The copy count and the linear construction give \eqref{eq:motion-size}, since restriction of scalars increases the original and the enlarged dimensions by the same factor. Compose the field maps on bases and use Lemma~\ref{lem:fresh-field} for coordinate changes.
\end{proof}
\fi

\section{Independent projections}\label{sec:independent-projections}
\ifoutline\else
We return to \eqref{eq:two-units}. If we allow a larger set of corrections, a successful test may tell us very little, but a failed test can restrict the permutation group. We shall enlarge first one side and then the other. An unexpected benefit of two successful tests is that the original vector acquires a multiplication. It becomes the identity element of an algebra contained in the vector space.

% PP Pseudo-Proofs/6_auxiliary/6_projections.md#6_auxiliary/6_projections::def::split
\begin{definition}\label{def:independent-sides}
Take $H=X\times Y$ on disjoint nonempty sets of letters and suppose the lifts on different sides commute as matrices. The \emph{two sides} consist of the pairs $(\sigma,P)$ and $(\tau,Q)$ given by
\begin{equation}\label{eq:side-pairs}
   P=\rho_X(\sigma)c,\qquad Q=\rho_Y(\tau)d,\qquad
               c\in A^\times,\quad d\in B^\times .
\end{equation}
For nonzero $x,y$ our equation is $xPQ=y$. Keep the labels with the matrices. Put
\begin{equation}\label{eq:side-algebras}
               D=\langle A,\rho_X(X)\rangle_F,\qquad
               E=\langle B,\rho_Y(Y)\rangle_F .
\end{equation}
\end{definition}

Each set of pairs is a group, since the respective unit groups absorb the projective scalars. The algebras in \eqref{eq:side-algebras} commute. Compute them by closing the identity span under multiplication by the algebra bases and generator matrices. Inverses of invertible elements belong to a finite unital matrix algebra by taking powers. Membership of a label in one side of a solution requires the corresponding condition in
\begin{equation}\label{eq:side-projections}
                      (xE)P=yE,\qquad (xD)Q=yD .
\end{equation}
For example, $yE=xPQE=xPE=(xE)P$. For a fixed $\sigma$ the first test allows the choice of $c$, and the second similarly allows $d$ for a fixed $\tau$.

% PP Pseudo-Proofs/6_auxiliary/6_projections.md#6_auxiliary/6_projections::lem::project
\begin{lemma}\label{lem:separate-sides}
If either test of \eqref{eq:side-projections} fails for some label, one non-full restriction on that side suffices to restrict the original problem. Otherwise the successful labels are preserved exactly in
\begin{equation}\label{eq:common-equation}
                     qp=u\quad\text{in }M_0=xD\cap xE .
\end{equation}
Here $M_0$ is a computable unital algebra with identity $x$. For the translated pairs the images $p=xP$ multiply in order and the images $q=xQ$ multiply in reverse order. Both sides project onto their whole permutation groups, and $p,q,u$ are units.
\end{lemma}
\begin{proof}
By \eqref{eq:cyclic-units} the first test is equivalent to $xP t=y$ for some $t\in E^\times$. This is a two-unit problem on $X$ with algebras $A,E$. For the second use $Y$ with $B,D$. Test fullness by Lemma~\ref{lem:specified-two}. At the first failure ask for a restriction on that side. It cannot return full success. Rejection suffices, and a proper containing coset lifts to a proper containing coset by adjoining the other factor.

On full success choose passes $P_0\in A^\times,Q_0\in B^\times$ for the respective identity labels. Write the old matrices as $PP_0,QQ_0$. The labels are unchanged and the translated problem has
\begin{equation}\label{eq:side-translation}
      (xE)P=xE,\qquad (xD)Q=xD,\qquad
                   xPQ=u=yQ_0^{-1}P_0^{-1}.
\end{equation}
Indeed $P_0,Q_0$ carry the two cyclic spaces to $yE,yD$ respectively, and $P_0$ commutes with $Q$. Also $uE=(yE)P_0^{-1}=xE$ since $Q_0$ is a unit of $E$, and $uD=(yD)Q_0^{-1}=xD$.

\subsection*{Multiplying vectors in the intersection}

Form the two subalgebras
\begin{equation}\label{eq:side-preimages}
             D_*=\{a\in D:xa\in xE\},\qquad E_*=\{b\in E:xb\in xD\}.
\end{equation}
By commutation they are precisely the elements of $D,E$ preserving $xE,xD$ respectively by inclusion. Each acts on $M_0$, and both evaluations at $x$ have image $M_0$. If $a\in D_*$ has $xa=0$ then $(xE)a=0$, so it kills all of $M_0$. Thus the evaluation kernel is a two-sided ideal of $D_*$. Define
\begin{equation}\label{eq:vector-product}
                             (xa_1)(xa_2)=xa_1a_2 .
\end{equation}
This is well defined, associative and has identity $x$. Linear equations for preimages and multiplication in $D$ compute its structure constants.

For $b\in E_*$ and $v=xa\in M_0$ we have $vb=(xb)a=(xb)v$, with the last product taken in $M_0$. Thus $E_*$ acts by left multiplication and evaluation maps it onto $M_0^{\rm op}$. In particular $xb_1b_2=(xb_2)(xb_1)$. The invertible matrices in \eqref{eq:side-translation} preserve the corresponding spaces onto themselves. Both they and their inverses lie in the respective algebras of \eqref{eq:side-preimages}, giving unit images. For the target write $u=xa$ with $a\in D_*$. Then $(xE)a=uE=xE$, so $a$ is injective there and hence bijective on the invariant finite-dimensional subspace $M_0$. By \eqref{eq:vector-product} right multiplication by $u$ is invertible. A one-sided inverse in a finite-dimensional unital algebra is two-sided, so $u$ is a unit. Finally $xPQ=(xQ)(xP)=qp$ as claimed.
\end{proof}

Notice the direction of the product even in the elementary example $V=\Mat_r(F)$, $x=I$, with $D$ acting by right multiplication and $E$ by left multiplication. Both cyclic spaces are the whole space. Successive left multiplications by $b_1$ and $b_2$ send $I$ to $b_2b_1$. The same reversal applies to every later subalgebra of $M_0$.

% PP Pseudo-Proofs/6_auxiliary/6_projections.md#6_auxiliary/6_projections::def::history
\begin{definition}\label{def:history}
A \emph{history} records a unital subalgebra $M\Le M_0$ containing the current target $u$ as a unit. We retain all pairs of \eqref{eq:side-pairs} whose respective images $p,q$ lie in $M^\times$. Both projections on the label groups must be full. Store one permitted lift per permutation generator and the two algebras
\begin{equation}\label{eq:history-kernels}
                           A_M=xA\cap M,\qquad B_M=xB\cap M .
\end{equation}
Write $p_\sigma,q_\tau$ for images of any permitted lifts. The history is \emph{spanning} if
\begin{equation}\label{eq:history-spans}
                M=\sum_{\sigma\in X}A_Mp_\sigma
                   =\sum_{\tau\in Y}q_\tau B_M .
\end{equation}
\end{definition}

% PP Pseudo-Proofs/6_auxiliary/6_projections.md#6_auxiliary/6_projections::lem::kernels
\begin{lemma}\label{lem:history-kernels}
The retained pairs on each side form a group. Their identity-label kernels have images $A_M^\times$ and $B_M^\times$ respectively, and all retained lifts normalize the corresponding kernel algebras in $M$.
\end{lemma}
\begin{proof}
On the first side restrict to $D_*^\times$ and take the preimage of $M^\times$. For the identity label the matrices on the original space come from the algebra
\begin{equation*}
                         A(M)=\{a\in A:xa\in M\}\Le A\cap D_* .
\end{equation*}
Its image is the first algebra of \eqref{eq:history-kernels}, with surjectivity on units by Lemma~\ref{lem:tuple-units}. A permitted $P$ normalizes $A$ by \eqref{eq:side-pairs}. It is a unit of $D_*$ with image in $M^\times$, so it normalizes $A(M)$ as well. Its image therefore normalizes $A_M$. Use $E_*$ and the opposite multiplication on the second side. Evaluation there reverses conjugation, which gives the same normalization assertion.
\end{proof}

\subsection*{Keeping the earlier conditions}

The next operation will be used even when we have no description of the solution witnesses. We need only know that each successful label pair admits some witnesses satisfying two further conditions. We can search for these with the original matrices.

% PP Pseudo-Proofs/6_auxiliary/6_projections.md#6_auxiliary/6_projections::lem::cut
\begin{lemma}\label{lem:history-cut}
Let $C_1,C_2$ be unital subalgebras of $M$ and $v,w\in M^\times$. Suppose each successful label pair has witnesses satisfying
\begin{equation}\label{eq:history-cut}
                        p\in C_1^\times v,\qquad q\in wC_2^\times .
\end{equation}
We can test both projections under these conditions. A failure gives a restriction as in Lemma~\ref{lem:separate-sides}. Full success gives the homogeneous conditions $p\in C_1^\times$, $q\in C_2^\times$ with a new target and exactly the same solution labels. If $C_1=C_2=C$, we obtain a history in $C$ or reject.
\end{lemma}
\begin{proof}
Pull $C_1^{\rm op}$ back to $\widetilde C_1\Le E_*$ and $C_2$ to $\widetilde C_2\Le D_*$ under the two evaluations. The tests are
\begin{align}
  x\rho_X(\sigma)c\,t&=v
     &&\bigl(c\in A^\times,\ t\in\widetilde C_1^\times\bigr),\label{eq:pull-first}\\
  x\rho_Y(\tau)d\,t&=w
     &&\bigl(d\in B^\times,\ t\in\widetilde C_2^\times\bigr).\label{eq:pull-second}
\end{align}
If \eqref{eq:pull-first} succeeds, then $xP=vt^{-1}=(xt)^{-1}v$, by the left action of $E_*$. Conversely, for $xP=av$ with $a\in C_1^\times$, lift $a^{-1}$ to a unit of $\widetilde C_1$ by Lemma~\ref{lem:tuple-units}. This unit sends $xP$ to $v$. In \eqref{eq:pull-second} the extra unit acts on the right, giving $xQ=w(xt)^{-1}$ with the converse by lifting. Both cosets in \eqref{eq:history-cut} lie in $M^\times$, so earlier conditions hold. Each extra algebra commutes with the lifts and coefficient algebra on its side.

Test fullness and stop at the first failure as before. On full success take actual identity-label passes with images $p_0,q_0$. As in \eqref{eq:side-translation} replace the old matrices by $PP_0,QQ_0$. Their images are $pp_0,q_0q$ respectively. Right translation of the first coset by $p_0^{-1}$ and left translation of the second by $q_0^{-1}$ remove the offsets, leaving
\begin{equation}\label{eq:history-translate}
                              qp=q_0^{-1}u p_0^{-1}.
\end{equation}
The substitutions are reversible over each label. For a common $C$ the new target must belong to $C^\times$, and if it does, the two full projections give the required history.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/6_projections.md#6_auxiliary/6_projections::thm::projection
\begin{proposition}\label{prop:spanning-history}
For independent sides we can obtain a restriction or a spanning history with exactly the original solution labels. After each necessary common cut of Lemma~\ref{lem:history-cut} we can restore this conclusion inside the specified algebra. Throughout a succession of strict decreases at most one recursive restriction is needed, on a known non-full problem on $X$ or $Y$, over the original field and in the original dimension. Apart from finding the cuts, the local work is polynomial in the input and the supplied cut data. We have
\begin{equation}\label{eq:history-size}
                         \dim M\Le\min\{m,\dim D,\dim E\}.
\end{equation}
\end{proposition}
\begin{proof}
Begin with $M_0$ from Lemma~\ref{lem:separate-sides} or with the history just obtained by cutting. Form the two subspaces
\begin{equation}\label{eq:history-repair}
                    D_1=\sum_{\sigma\in X} A_Mp_\sigma,\qquad
                    E_1=\sum_{\tau\in Y} q_\tau B_M .
\end{equation}
By Lemma~\ref{lem:history-kernels} each summand is independent of the chosen lift and the sums are unital algebras. Compute each by adjoining the images of lifts of the supplied generators to its kernel algebra. This suffices since inverses belong to the generated algebra and lifts over the same label differ by a unit of the kernel algebra. If needed recover generator lifts by the tests \eqref{eq:pull-first} and \eqref{eq:pull-second} with $v=w=x$ and $C_1=C_2=M$. It is important to include the full kernel algebras here. Their units need not span them.

If $D_1=E_1$, the target must be a unit of the common algebra. Reject if this fails and otherwise take the common algebra for $M$. It contains every permitted image and both kernel algebras, so neither sum in \eqref{eq:history-repair} changes. We now have \eqref{eq:history-spans}.

If the two sums differ, \eqref{eq:common-equation} forces
\begin{equation*}
                    p=q^{-1}u\in E_1^\times u,\qquad
                    q=up^{-1}\in uD_1^\times .
\end{equation*}
Apply Lemma~\ref{lem:history-cut}. On full success $up_0^{-1},q_0^{-1}$ both belong to $E_1^\times$ and $q_0^{-1}u,p_0^{-1}$ both belong to $D_1^\times$. Thus the target in \eqref{eq:history-translate} lies in both unit groups. A new first image lies in $E_1^\times$ by the cut and in $D_1^\times$ because the old image and $p_0$ already lay there. The second images satisfy the reversed calculation. Conversely, membership in the intersection implies the respective homogeneous conditions. We have a history in $D_1\cap E_1$, a proper subspace of $M$. Repeat there.

The first non-full test ends the calculation after a single request. Every strict decrease lowers the dimension, initially bounded as in \eqref{eq:history-size} by the two evaluations and the inclusion $M_0\Le V$. Compute closures, preimages and intersections in dimensions at most $m^2$ and test units by regular multiplication. A request carries $x$, a target in $V$, the original lifts on the chosen side and fresh coefficient bases of at most $m^2$ matrices each. None of the intermediate histories accompanies it. Repeated changes of side therefore keep a single polynomial bound on the size of the data.
\end{proof}

One further bound will allow us to keep track of scalar choices. Although a group on $s$ letters may have $s!$ elements, an abelian image can always be listed at the cost allowed for local work.

% PP Pseudo-Proofs/6_auxiliary/6_projections.md#6_auxiliary/6_projections::lem::abelian
\begin{lemma}\label{lem:abelian-image}
Every abelian image of a permutation group on $s\Ge1$ letters has order at most $2^{s-1}$. We can list it in $2^{O(s)}N^{O(1)}$ time if products given by circuits and equality in the image are computable in time polynomial in the explicit data and circuit lengths.
\end{lemma}
\begin{proof}
For $G\Le S_s$ choose $K$ minimal by inclusion with $KG'=G$. Every maximal subgroup of $K$ contains $K\cap G'$, for otherwise its product with this normal subgroup is $K$ and we could replace $K$ by the maximal subgroup. Since $K/(K\cap G')$ is abelian, all maximal subgroups of $K$ are normal.

If a Sylow subgroup $P$ of $K$ is not normal, its normalizer lies in a maximal subgroup $L$ of $K$. Now $P\Le L$ and $L$ is normal. Every conjugate of $P$ in $K$ is a Sylow subgroup of $L$, hence conjugate to $P$ in $L$. This gives $K=L N_K(P)=L$, a contradiction. Thus $K$ is the direct product of its Sylow subgroups, hence nilpotent.

A nilpotent group on $s$ letters has order at most $2^{s-1}$ by induction. The assertion holds for $s=1$. In the intransitive case multiply the bounds on the orbit images, which are nilpotent quotients. In the transitive case with $s>1$ a central element of prime order $\ell$ has no fixed point, so its $s/\ell$ cycles form an invariant partition. The kernel on the cycles acts by rotations on each cycle. The order is therefore at most
\begin{equation*}
                    \ell^{s/\ell}\,2^{s/\ell-1}\Le 2^{s-1},
\end{equation*}
by $\ell\Le2^{\ell-1}$. This bounds $|K|$ and hence $|G/G'|$. We need never find $K$. Search from the identity by the given generators in the actual image, storing a word for each new element.
\end{proof}
\fi

\section{Descent to a common algebra}\label{sec:descent-to-a-common-algebra}
\ifoutline\else
The two evaluations bound the dimension of the common algebra by the dimension of the space on which we started. To obtain a strict inequality one might try many partitions of the factors of a normalized group. Two partitions suffice. They differ by moving a single factor across the partition, and we can decide between them before making any recursive request.

% PP Pseudo-Proofs/6_auxiliary/7_descent.md#6_auxiliary/7_descent::thm::descent
\begin{proposition}\label{prop:strict-split}
For a group normalized with $\delta=1/12$ a problem of Definition~\ref{def:two-units} in dimension $m\Ge1$ admits a restriction or a spanning history with
\begin{equation}\label{eq:strict-split}
                              \dim_F M\Le\dim_F M_0<m .
\end{equation}
In the latter construction each side has between $s/3$ and $2s/3$ letters. The same bounds on the sides hold for any restriction request. The request and work bounds of Proposition~\ref{prop:spanning-history} apply throughout.
\end{proposition}
\begin{proof}
Handle zero vectors directly. Each factor in Definition~\ref{def:normalized} is perfect. A commutator of lifts from distinct factors is scalar, independent of the choices of scalar representatives and multiplicative in either argument. It is therefore one. Express generators supported on individual factors by words. If their lifts are all scalar, test the identity by Lemma~\ref{lem:specified-two}. Otherwise choose a factor $G_*$ with a nonscalar lift.

Count fixed letters as trivial singleton factors. Since $s\Ge12$, each factor takes at most $s/12$ letters. Outside $G_*$ accumulate factors until their product $X'$ first uses at least $s/3$ letters. It uses at most $5s/12$. Set $X=X'\times G_*$ and write $Y$ for the remaining product. The two candidate partitions are
\begin{equation*}
              (X'\times G_*)\mid Y,\qquad X'\mid (G_*\times Y).
\end{equation*}
Both have the asserted sizes since $X$ uses at most $s/2$ letters. Write $R(S)=\langle A,\rho(S)\rangle_F$ and $L(S)=\langle B,\rho(S)\rangle_F$. If $xR(X)\cap xL(Y)$ is proper in $V$, take the first partition.

Otherwise $xR(X)=xL(Y)=V$. Evaluation at $x$ is injective on $R(X)$, since $xz=0$ for $z\in R(X)$ gives $xL(Y)z=0$ by commutation. If $xR(X')$ were also $V$, this injectivity and $R(X')\Le R(X)$ would give $R(X')=R(X)$. But all lifts from $G_*$ centralize $R(X')$, so they would commute with one another. The projective image of the perfect group $G_*$ would be abelian and hence trivial. This contradicts our choice. Thus $xR(X')$ is proper and we take the second partition. Now apply Proposition~\ref{prop:spanning-history} once to the chosen partition. Its initial intersection is proper and all subsequent algebras lie in that intersection.
\end{proof}

\subsection*{Why signs suffice}

Eventually we will work in just one rectangular part of an algebra. Its two coefficient algebras may have different centers. A scalar for one of these centers need not act as a scalar over our base field, and adjoining both centers would change the dimension charged to the calculation. We first bring every discrepancy down to a sign. In characteristic two this removes it altogether.

% PP Pseudo-Proofs/6_auxiliary/7_descent.md#6_auxiliary/7_descent::lem::signs
\begin{lemma}\label{lem:sign-section}
Let $G$ have a large alternating series and consider a central extension
\begin{equation*}
               1\longrightarrow Z\longrightarrow\widehat G
                 \longrightarrow G\longrightarrow1,
\end{equation*}
with $Z$ the multiplicative group of a finite field. Put $\mu=\{1,-1\}\Le Z$. There is a unique section of $\widehat G/\mu\to G$. Given $G$ as a permutation group and matrix lifts of its generators, one can choose lifts with all word discrepancies in $\mu$ in polynomial time.
\end{lemma}
\begin{proof}
In any central extension of a perfect group two sections agree, since their pointwise quotient is a homomorphism to the abelian kernel. For a single alternating factor, \eqref{eq:three-scalars} gives lifts satisfying the presentation \eqref{eq:three-presentation} modulo $\mu$. This proves existence in that case.

Put $E=\widehat G/\mu$. Induct on $|G|$, starting with the trivial group. For $G\ne1$ write $G=L\rtimes K$ by Lemma~\ref{lem:alternating-layer}. The sections of the simple factors of $L$ in $E$ commute with one another. Indeed, fixing an element of one section, its commutator with a second section gives a homomorphism from a perfect group to $Z/\mu$. Multiplication gives a section $s_L:L\to E$.

Apply induction to the full preimage of $K$ in $\widehat G$. Its kernel is still $Z$, so the induction uses the original signs and gives a section $s_K:K\to E$. The two sections are automatically compatible. For $k\in K$ we have
\begin{equation*}
                  s_K(k)^{-1}s_L(l)s_K(k)=s_L(k^{-1}lk)\qquad(l\in L).
\end{equation*}
Both sides lift the same automorphism of $L$. Precomposing with its inverse gives two sections over $L$, which agree by uniqueness. Thus $lk\mapsto s_L(l)s_K(k)$ is a homomorphism.

We can compute the lifts without finding the complement. Modulo $\mu$ we have a direct product of the unique complement and the central kernel, so commutators of arbitrary lifts and their conjugates lie in the complement. Start with commutators of permutation generators and close the subgroup under conjugation by generators and their inverses. Adjoin a conjugate only when it is outside the subgroup. Sifting bounds the number of enlargements by $\log(s!)$ on $s$ letters. At closure the quotient is abelian, hence trivial. Express the original generators in this list and evaluate the resulting circuits on the matrix lifts. The resulting representatives have all word discrepancies in $\mu$.
\end{proof}

\subsection*{A rectangular part of an algebra}

We specify the comparison to which the sign calculation applies. The letter $r$ on the left will now denote a system with the same multiplication convention as $p$ on the right. The inverse in the following equation accounts for the reversal in \eqref{eq:common-equation}.

% PP Pseudo-Proofs/6_auxiliary/7_descent.md#6_auxiliary/7_descent::def::systems
\begin{definition}\label{def:two-systems}
Let $W$ be an explicit unital $F$-algebra and let $A,B\Le W$ be unital products of full matrix algebras over finite extensions of $F$, with coordinates given. Two \emph{normalizing systems} for $H\Le S_s$ consist of units $p_h,r_h$ of $W$ normalizing $A,B$ respectively, with identity lifts at the identity and
\begin{equation}\label{eq:normal-systems}
                    p_g p_h\in A^\times p_{gh},\qquad
                    r_g r_h\in B^\times r_{gh}.
\end{equation}
We give the data on generators. For $x,y\in W$ the \emph{comparison} asks for labels $h$ admitting
\begin{equation}\label{eq:system-comparison}
                   r_h^{-1} b\,x\,a p_h=y,\qquad
                         a\in A^\times,\quad b\in B^\times .
\end{equation}
A \emph{rectangle} is $fWe$ for primitive central idempotents $e$ of $A$ and $f$ of $B$. The pair moves to $(p_h^{-1}e p_h,r_h^{-1} f r_h)$.
\end{definition}

Equation~\eqref{eq:normal-systems} makes the action on the pairs independent of the words chosen on the generators. The same holds for solvability of \eqref{eq:system-comparison}, since different choices of lift change only the two unit corrections. The maps on $W$ for a label form a coset of the group of corrections, and composing them gives exactly the maps for the product label. Thus the successful labels again form a coset when nonempty.

% PP Pseudo-Proofs/6_auxiliary/7_descent.md#6_auxiliary/7_descent::lem::inner
\begin{lemma}\label{lem:inner-matrix}
An automorphism of $\Mat_n(K)$ fixing $K$ pointwise is conjugation by an invertible matrix, unique up to scalar and computable in polynomial time.
\end{lemma}
\begin{proof}
Let $U_{ij}$ be the images of the matrix units. The $U_{ii}$ are nonzero orthogonal idempotents summing to the identity, hence have rank one. Take a nonzero row $v=vU_{11}$. The rows $vU_{1j}$ form a basis since multiplication by $U_{k1}$ gives $\delta_{jk}v$. In this basis the $U_{ij}$ act as the original matrix units. Explicitly, if $P$ has the rows $vU_{1j}$ in order, then $P U_{ij}=E_{ij}P$, so the automorphism is $X\mapsto P^{-1}XP$. Any two implementing matrices differ by a matrix commuting with every matrix unit, hence by a scalar.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/7_descent.md#6_auxiliary/7_descent::thm::rectangle
\begin{proposition}\label{prop:fixed-rectangle}
Suppose $H$ has a large alternating series and fixes $e,f$. On $V=fWe\ne0$ the comparison of $fxe$ with $fye$ in Definition~\ref{def:two-systems} is a two-unit problem over $F$ of dimension exactly $\dim_F V$, obtained in polynomial time. For a pair in an orbit of length $t$ under a larger group,
\begin{equation}\label{eq:rectangle-size}
                              \dim_F V\Le(\dim_F W)/t .
\end{equation}
A prescribed movement of a pair reduces to a translated stabilizer problem, requiring the series hypothesis only at conversion.
\end{proposition}
\begin{proof}
The element $ep_h=p_he$ is a unit in $eWe$ normalizing $eA$. The induced action on the center of $eA$ is genuine, as the discrepancies in \eqref{eq:normal-systems} act by inner automorphisms. The center is a finite field, so its automorphisms over $F$ form a cyclic group. Perfection makes the action trivial. By Lemma~\ref{lem:inner-matrix} we can multiply each generator lift on the left by a unit of $eA$ to centralize $eA$.

Adjusted words above the same permutation differ by a unit of $eA$ centralizing $eA$, hence by a central field unit. Take the group of pairs of permutations and adjusted words, adjoining every such field unit over the identity. It is a central extension. Lemma~\ref{lem:sign-section} gives lifts $P_h$ commuting with $eA$ and multiplying up to signs. Use $fr_h$ and $fB$ in the same way to obtain $R_h$. The algorithm works just with generator circuits.

Set $v\rho(h)=R_h^{-1}vP_h$. When $P_gP_h=\epsilon P_{gh}$ and $R_gR_h=\epsilon' R_{gh}$ we have
\begin{equation*}
               (v\rho(g))\rho(h)=(R_gR_h)^{-1}v(P_gP_h)
                          =(\epsilon/\epsilon') R_{gh}^{-1}vP_{gh}.
\end{equation*}
Both signs belong to the prime field, so they act in exactly the same way from the two sides. This gives a projective action over $F$. Right multiplication by $eA$ and left multiplication by $fB$ commute with it and with each other. Each action is faithful since its kernel is an ideal of a simple algebra and its identity acts nontrivially. Use the opposite algebra for left multiplication. The changed lifts affect only the choices of units in \eqref{eq:system-comparison}, which proves the conversion.

The rectangles sum directly to $W$, by decomposing the identity on both sides and multiplying by the respective idempotents to recover each summand. The maps $v\mapsto r_h^{-1}v p_h$ give bijections along the orbit, proving \eqref{eq:rectangle-size}. If $h_0$ gives the prescribed movement, write every candidate as $g h_0$ with $g$ stabilizing the source pair. Use product lifts and target $r_{h_0} y p_{h_0}^{-1}$. The discrepancies are absorbed by the two source corrections. We can do this before normalizing a stabilizer, deferring the conversion until a normalized translate is reached. A zero rectangle is settled by direct comparison.
\end{proof}
\fi

\section{Prescribed maps}\label{sec:prescribed-maps}
\ifoutline\else
Two operator equations can help even before we can solve either of them completely. The first may distinguish an operator missing from our current algebra. The second may constrain one change of basis by all the operators already known. For the first purpose we need to bound the number of operators tested together. For the second we will sometimes accept a larger set of changes of basis, provided that the algebra describing the remaining freedom gets strictly smaller.

% PP Pseudo-Proofs/6_auxiliary/8_prescriptions.md#6_auxiliary/8_prescriptions::lem::escape
\begin{lemma}\label{lem:missing-operator}
Let $C,J$ be subalgebras with the same identity in an explicit finite-dimensional $F$-algebra. Suppose $C$ is semisimple, $C\nsubseteq J$, and $H\Le S_s$ acts by $F$-algebra automorphisms on $C$. For $a=\dim_F J$ one can find an invariant subspace $T\Le C$ and its action in time $2^{O(s)}N^{O(1)}$ with
\begin{equation}\label{eq:missing-operator}
             1\in T,\qquad T\nsubseteq J,\qquad \dim_F T\Le2^{O(s)}a^3 .
\end{equation}
No action on $J$ or on the ambient algebra is needed.
\end{lemma}
\begin{proof}
Use Proposition~\ref{prop:algebra-cost} to find the simple factors and primitive central idempotents of $C$. If $s=0$ take the span of the identity and any missing element. Suppose first that an idempotent $i_0$ on our list is missing from $J$. Give the members of its orbit $I$ the vectors $t_i$ on distinct lines in a module $U$ as in Lemma~\ref{lem:object-lines}. There is only one orbit here. Form the invariant subspace
\begin{equation}\label{eq:idempotent-probe}
                     \biggl\{\sum_{i\in I}\phi(t_i)i:\phi\in U^*\biggr\},
\end{equation}
using a basis of the dual. If this subspace were in $J$, we could recover $i_0$ in $J$ by multiplication. Start with a functional taking value one at $t_{i_0}$. For each $i\ne i_0$ choose another taking value one there and zero at $t_i$, possible since the two lines differ. Multiply their images in \eqref{eq:idempotent-probe}, including the starting element. Orthogonality gives precisely $i_0$. This contradiction proves the claim after adjoining the identity.

Otherwise all idempotents on the list lie in $J$, at most $a$ in number. Choose $e$ with $eC\nsubseteq J$ and write $eC=\Mat_n(K)$. Let $G_0$ be the kernel of $H_e$ on the center $Ke$. By cyclicity and Lemma~\ref{lem:abelian-image},
\begin{equation}\label{eq:missing-field}
                            [H:G_0]\Le a2^s .
\end{equation}
If $Ke\nsubseteq J$, the $H$-span of a missing field element and the identity suffices, as $G_0$ fixes both.

We may assume $Ke\subseteq J$, so $[K:F]\Le a$. Choose implementing matrices $u_g$ for $g\in G_0$ by Lemma~\ref{lem:inner-matrix}. Membership in $J$ is independent of the scalar choice. Let $R_0$ be generated inside $G_0$ by the permutations supported on at most $3\sqrt s$ letters. Use Proposition~\ref{prop:short-support} for the list and index bound. If some listed $u_g$ is missing from $J$, take its $H$-span and adjoin the identity. Its $G_0$-translates are $K$-proportional to implementers of conjugates of $g$. The same support estimate bounds the number of these conjugates by $2^{O(s)}$. Their span has $F$-dimension at most $2^{O(s)}a$ before passage to the cosets in \eqref{eq:missing-field}.

In the remaining case every implementer for $R_0$ lies in $J$. Indeed inverses in the corner group are positive powers and the scalar ambiguity lies in $Ke$. Choose any $z\in eC$ outside $J$. Its $R_0$-orbit lies in the span of $bzc$ for $b,c\in J$, of dimension at most $a^2$ by expanding two bases. Now $[H:R_0]\Le a2^{O(s)}$ gives \eqref{eq:missing-operator} after adjoining the identity. Compute spans by closing under generators and stabilizers by traversal on idempotents and field bases. All the required indices have been bounded, and the computation uses no list of field units.
\end{proof}

\subsection*{One matrix in both places}

Consider, for example, simultaneous conjugacy of two tuples of square matrices. If we let the rows and the columns change bases independently, we lose the requirement that the two transformations be inverses. There is a simple way of recovering this requirement. Add the identity matrix to each tuple, in the same position. We will use a linear functional with matrix values in place of this extra position.

% PP Pseudo-Proofs/6_auxiliary/8_prescriptions.md#6_auxiliary/8_prescriptions::def::anchor
\begin{definition}\label{def:identity-coordinate}
Let $C=\Mat_p(F)$ act unitally on both sides of $V$, with commuting actions $vL_b=bv$, $vR_a=va$. Let $\rho$ be a genuine right action of $H\Le S_s$ commuting with both. An \emph{identity coordinate} for $x,y$ is a linear map $\lambda:V\to C$ satisfying
\begin{equation}\label{eq:identity-coordinate}
       \lambda(bva)=b\lambda(v)a,\qquad
       \lambda(v\rho(h))=\lambda(v),\qquad \lambda(x)=\lambda(y)=1 .
\end{equation}
We seek $(h,S)\in H\times C^\times$ with
\begin{equation}\label{eq:one-basis}
                             S^{-1}(x\rho(h))S=y .
\end{equation}
The source equation has $x$ in place of $y$. A \emph{full relaxation} consists of a subgroup projecting onto $H$ and containing every source solution, and a right coset of that subgroup containing every target solution. Supply source lifts of generators and a target lift at the identity label. The kernel must be $\{1\}\times D^\times$ for a specified unital $D\Le C$ normalized by the source lifts and containing every $a$ with $xa=ax$, including singular matrices.
\end{definition}

The last clause is needed because we will compare the spaces of operators by linear algebra. Knowing just their invertible members could discard some of the equations used in a later comparison.

% PP Pseudo-Proofs/6_auxiliary/8_prescriptions.md#6_auxiliary/8_prescriptions::thm::anchor
\begin{proposition}\label{prop:proper-relaxation}
Suppose $H$ is normalized with $\delta=1/12$. For \eqref{eq:one-basis} one can reject, give a proper coset containing all successful labels, or give a full relaxation with $D<C$. Return all pairs if all solve both equations. There is at most one restriction request, on a known non-full two-unit problem on at most $2s/3$ letters with genuine linear lifts over $F$ and dimension at most $m=\dim_F V$. All other work is polynomial.
\end{proposition}
\begin{proof}
Applying \eqref{eq:identity-coordinate} to $b(x\rho(h))a=y$ gives $ba=1$, so $S=a=b^{-1}$. The map $S\mapsto L_{S^{-1}}$ is multiplicative under our convention. If every generator acts by a scalar, each acts trivially by evaluation at $x$. Test the identity by Lemma~\ref{lem:specified-two}. On success take trivial source lifts and $D=\{a:xa=ax\}$. This gives the exact answer. If $D=C$, the target pass implies $y=x$ and all pairs work.

Otherwise choose the strict partition $X,Y$ from the proof of Proposition~\ref{prop:strict-split} for both actions. Put
\begin{equation*}
       U=\langle R_C,\rho(X)\rangle_F,\qquad T=\langle L_C,\rho(Y)\rangle_F,
                      \qquad M=xU\cap xT .
\end{equation*}
Here $\dim M<m$ by \eqref{eq:strict-split}. For $(\sigma,\tau)\in X\times Y$ test independently
\begin{equation}\label{eq:two-subspace-tests}
        (xT)\rho(\sigma)R_S=yT,\qquad (xU)\rho(\tau)L_{S^{-1}}=yU .
\end{equation}
Both are necessary by commutation. Use the tests in Lemma~\ref{lem:separate-sides}, returning the first failed restriction. On full success retain actual source lifts and identity-label target passes in each test. At this stage the two values of $S$ may be different.

For the two source kernels in the variable $S$ take the unit groups of
\begin{equation}\label{eq:two-kernels}
                D_1=\{a:xR_a\in M\},\qquad D_2=\{b:xL_b\in M\}
                         \quad\text{inside }C .
\end{equation}
The first condition says $(xT)R_a\subseteq xT$, since $R_a$ commutes with $T$ and $xR_a\in xU$ automatically. Similarly the second says $(xU)L_b\subseteq xU$. Inclusion becomes equality for a unit, and its inverse then preserves the same space. Both algebras contain all $a$ with $xR_a=xL_a$. Source lifts normalize the algebras themselves, since conjugating a subspace-preserving map by a stabilizing bijection preserves the inclusion and $\rho$ commutes with the coefficients. In particular, if either algebra is proper, retain just its test, allowing the omitted labels freely. Subspace transport gives the required subgroup and coset. We need only the saved lifts and the linear equations for the kernel algebra, even if its units do not span it.

Suppose both algebras of \eqref{eq:two-kernels} equal $C$. The identity target passes in \eqref{eq:two-subspace-tests} give $xT=yT$ and $xU=yU$, since the correcting units preserve their source spaces. We can likewise remove these units in the source tests. Thus $xT$ is invariant under $\rho(X)$ and $xU$ under $\rho(Y)$. Together with the inclusions for the full algebras, $xT$ is stable under $U$ and $xU$ under $T$. Both contain $x$, so $M=xT=xU$ and $y\in M$.

Restrict both coefficient actions, $\rho$ and $\lambda$ to $M$. This keeps the equations on $x,y$ unchanged, including those for singular source intertwiners. Start again in a fresh basis of this strictly smaller space. There are at most $m$ such reductions, all over the same field. The first failure requests a restriction and stops.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/8_prescriptions.md#6_auxiliary/8_prescriptions::cor::operators
\begin{lemma}\label{lem:operator-relaxation}
Let $\eps,\eps':D_0\to C$ be linear maps on a genuine $H$-module of dimension $a$, sending a common fixed vector to the identity. For the equations
\begin{equation}\label{eq:prescribed-operators}
                           \eps(v)S=S\eps'(v^h)\qquad(v\in D_0),
\end{equation}
the conclusions of Proposition~\ref{prop:proper-relaxation} apply under its group hypothesis with $m=ap^2$.
\end{lemma}
\begin{proof}
Take $V=\Hom_F(D_0,C)$ with pointwise multiplications, $x=\eps$, $y=\eps'$ and $(z\rho(h))(v)=z(v^{h^{-1}})$. Evaluation at the fixed vector gives \eqref{eq:identity-coordinate}. Evaluate \eqref{eq:one-basis} at $v^h$ to obtain \eqref{eq:prescribed-operators}.
\end{proof}

We now have two kinds of decrease. In a fixed rectangle the size saving in \eqref{eq:rectangle-size} can pay for several probes of kind \textup{(ii)} in Chapter~\ref{ch:restrictions}. The tests in Propositions~\ref{prop:strict-split} and~\ref{prop:proper-relaxation} can end with a single request of kind \textup{(iii)}. If the latter tests give a proper algebra instead, we have made progress without any request. We must still determine when several such calculations admit a common correction. The issue already arises for two lines in a plane.
\fi
\chapter{Paths and simultaneous changes of coordinates}\label{ch:synchronization}
\ifoutline\else
In \eqref{eq:two-units} a single pair of units must work on every component. For one pair of matrix blocks we already know both corrections. When several comparisons use the same component, they must all use the same change of coordinates there. We show how to enforce this agreement along paths and then across whole families of paths. The result is a procedure for the semisimple case whose requests fit the bounds of Chapter~\ref{ch:restrictions}.
\fi

\section{Moving centers}\label{sec:moving-centers}
\ifoutline\else
Take two copies of the line $F(1,0)$ in a plane. Ask that the first go to $F(1,0)$ and the second to $F(0,1)$. Either request alone is possible. The identity answers one and an interchange of coordinates answers the other. Together they ask a function to take two different values on one input. We have already met this obstruction in Figure~\ref{fig:common-neighbor}. Two flags with a common endpoint had to reach two flags whose endpoints also agreed. Here the object shared by two conditions is itself an unknown linear map.

There is a less visible version of the same difficulty in a product of matrix algebras. We follow two paths of matrix components to a common endpoint $w$. Write $U_1,U_2$ for the invertible maps along the paths and $V_1,V_2$ for the required maps after a movement. In Figure~\ref{fig:shared-endpoint} the two requirements read
\begin{equation}\label{eq:shared-endpoint}
                    U_1 S_w=S_{v_1}V_1,\qquad
                    U_2 S_w=S_{v_2}V_2 .
\end{equation}
There is just one $S_w$. For instance, with $U_1=U_2=V_1=V_2=I$ a common $S_w$ exists exactly when $S_{v_1}=S_{v_2}$. It then equals their common value, regardless of the dimension of the matrices. If the two paths were tested separately we might have obtained two different values for it, both supported by perfectly good solutions of the individual tests.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=Ink]
  \fill[Accent!7,rounded corners=5pt] (-.66,-.59) rectangle (1.0,2.89);
  \foreach \xx/\src/\dst/\v in {-5.45/v_1/{v_1^g}/{S_{v_1}},0/w/{w^g}/{S_w},5.45/v_2/{v_2^g}/{S_{v_2}}}{
     \node[gi point] at (\xx,2.3) {};
     \node[gi point] at (\xx,0) {};
     \node at (\xx,2.65) {$\src$};
     \node at (\xx,-.34) {$\dst$};
     \draw[gi arrow] (\xx,2.13) -- (\xx,.17)
                 node[midway,right=2pt] {$\v$};
  }
  \foreach \side/\pathindex in {-1/1,1/2}{
    \foreach \yy in {0,2.3}{
      \draw[gi edge] (5.30*\side,\yy)--(3.69*\side,\yy);
      \draw[gi edge,densely dotted] (3.55*\side,\yy)--(2.03*\side,\yy);
      \draw[gi arrow] (1.89*\side,\yy)--(.17*\side,\yy);
    }
    \node[text=Accent] at (2.77*\side,2.69) {$U_{\pathindex}$};
    \node[text=Accent] at (2.77*\side,-.38) {$V_{\pathindex}$};
  }
\end{tikzpicture}
\space
  \caption{Two paths enter the same matrix component. After the maps at the outer vertices have been chosen, the two expressions $U_i^{-1}S_{v_i}V_i$ must agree on the entire space at $w$.}
  \label{fig:shared-endpoint}
\end{figure}

We call a vertex at which several requirements meet a center. First we treat one comparison at each of a transitive set of centers. The changes of basis there can be independent, but they must all use the same permutation. Later we will put several comparisons at the same center and require agreement as in \eqref{eq:shared-endpoint}.

% PP Pseudo-Proofs/6_auxiliary/9_centers.md#6_auxiliary/9_centers::def::centers
\begin{definition}\label{def:moving-centers}
Let $G=G_1\times G_2\times G_3$ on three disjoint parts of the $s$ letters, each of size between $s/4$ and $s/2$, counting assigned fixed letters. Let $I$ be a transitive $G$-set of $u$ \emph{centers}. Fix $i\in I$, put $H=\Stab_G(i)$ and choose $g_j$ with $i^{g_j}=j$, $g_i=1$. For $j^g=l$ use the local label
\begin{equation}\label{eq:center-coordinate}
                     h=g_j g g_l^{-1}\in H,\qquad g=g_j^{-1}h g_l .
\end{equation}
Let $\gamma$ be a field action of $H$ on a finite field $K$, and $D$ a genuine semilinear $H$-module of dimension $a$ over $K$ with this field action. We are given $K$-linear maps $\eps_j,\eps'_j:D\to C=\Mat_p(K)$ taking a common $H$-fixed vector to the identity. At least one source map has a nonscalar value.

For $g\in G$ seek an invertible $\gamma_h$-semilinear map $S_j$ at each $j$, independently, satisfying
\begin{equation}\label{eq:center-test}
                    \eps_j(v)S_j=S_j\eps'_l(v^h)\qquad(v\in D).
\end{equation}
A \emph{full relaxation at the centers} gives a subgroup of source lifts over all $G$ and a right coset of target lifts containing all respective solutions with their maps. The source equation uses $\eps_l$ in place of $\eps'_l$. The kernel is $\prod_j A_j^\times$ for proper unital $K$-subalgebras $A_j<C$ containing all local source intertwiners at the identity, including singular ones. Source lifts conjugate $A_j$ onto $A_{j^g}$. Supply lifts of source generators and a target lift at the identity label.
\end{definition}

The stabilizer $H$ can correlate the three factors of $G$. Equation~\eqref{eq:center-coordinate} identifies $H$ bijectively with the movements from $j$ to $l$ without splitting the stabilizer. The intermediate choices $g_l$ cancel under composition.

% PP Pseudo-Proofs/6_auxiliary/9_centers.md#6_auxiliary/9_centers::lem::local
\begin{lemma}\label{lem:center-table}
On $V=\Hom_K(D,C)$ put $x_j=\eps_j$, $y_j=\eps'_j$, with pointwise multiplication algebras $A=R_C$, $B=L_C$. Define the action by
\begin{equation}\label{eq:center-action}
                     (z\rho(h))(v)=\gamma_h\bigl(z(v^{h^{-1}})\bigr).
\end{equation}
The following rule applies also on any stable subspace containing the marked vectors. For the actual equations, or a necessary subspace test under one of the two actions below, full local success on every ordered pair gives simultaneous source and target lifts. On a failure the exact local answers give a terminating restriction by a compatible table.
\end{lemma}
\begin{proof}
The field maps cancel in the argument $v$ in \eqref{eq:center-action}, giving a $K$-linear operator function. The action on $z$ is genuinely semilinear and conjugates both multiplication algebras by the entrywise field map. Write $S_j$ on rows as $u_0\mapsto\gamma_h(u_0)S$. Equation~\eqref{eq:center-test} becomes
\begin{equation*}
                              S^{-1}(x_j\rho(h)) S=y_l .
\end{equation*}
Evaluation at the common fixed vector transforms by $\gamma_h$ and again forces two independent correcting units to be inverses. The local pairs obey
\begin{equation}\label{eq:center-law}
                         (h,S)(k,R)=(hk,\gamma_k(S)R).
\end{equation}
Indeed the second map sends $\gamma_h(u_0)S$ to $\gamma_{hk}(u_0)\gamma_k(S)R$. Both $\rho(h)R_S$ and $\rho(h)L_{S^{-1}}$ obey the same law, so we may also test transport of specified subspaces under either of them.

For each ordered pair of centers test the identity of $H$ from the first source to the second target and the generators of $H$ from the first source to itself. Retain witnessing matrices. These tests give fullness since local transports project to cosets by \eqref{eq:center-law}. Source transports between any two centers can be made by composing through a common target. For a fixed $g$ the centers can now choose their witnesses independently, giving simultaneous lifts and a product kernel.

On failure obtain the exact local answer at each ordered pair. A nonempty answer $Lr$ gives in $G$ the entry
\begin{equation*}
                 g_j^{-1}Lr g_l=(g_j^{-1}L g_j)(g_j^{-1}r g_l).
\end{equation*}
A comparison, an inverse comparison and a third comparison compose at matching endpoints. Thus the table is compatible and Lemma~\ref{lem:same-letters} applies. A failed local target label excludes an actual permutation by \eqref{eq:center-coordinate}. A failed source test also rules out fullness, since full target success would imply all source tests by composition through the target. A necessary test therefore returns a restriction, even when its surviving labels have yet to satisfy other conditions.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/9_centers.md#6_auxiliary/9_centers::thm::moving
\begin{proposition}\label{prop:moving-centers}
For Definition~\ref{def:moving-centers} we can reject, give a proper coset containing all solution labels, or give a full relaxation. Only the first two outcomes can use recursive requests. There are at most
\begin{equation}\label{eq:center-requests}
                 2^{O(s)}u^4\quad\text{exact two-unit requests on at most }
                               3s/4\text{ letters}.
\end{equation}
These use genuine linear actions over $K$ in dimension at most $p^2a$. Other work takes $2^{O(s)}N^{O(1)}$ bit operations.
\end{proposition}
\begin{proof}
Put $H_0=\ker\gamma$ in $H$, and for any subproduct $X$ of the three factors write $X_0=X\cap H_0$. The latter is normal in $H$ since $X$ is normal in $G$. By Lemma~\ref{lem:abelian-image} applied to the cyclic field image,
\begin{equation}\label{eq:center-index}
                   [X:X_0]\Le[G:H_0]\Le u2^s .
\end{equation}
For a partition into two nonempty sides $X,Y$ we have
\begin{equation*}
                 [H:X_0Y_0]\Le[G:X_0Y_0]=[X:X_0][Y:Y_0]\Le(u2^s)^2 .
\end{equation*}
For three separate parts the corresponding bound is $(u2^s)^3$. Use orbit search for $H$, the action on a field basis for $H_0$, and the pointwise stabilizer in $H_0$ of the letters outside $X$ for $X_0$. Keep words for representatives and kernel generators.

Begin on the space of Lemma~\ref{lem:center-table}. If every $\rho(H_0\cap G_j)$, $1\Le j\Le3$, is abelian, Lemma~\ref{lem:abelian-image} and the three-part bound give $|\rho(H)|\Le2^{O(s)}u^3$. Enumerate this semilinear image, keeping representatives and generators of the kernel. For each image apply Lemma~\ref{lem:specified-two} to $x_j\rho(h)$ and $y_l$ with trivial label group. Evaluation forces the units to be inverses. Combine passing fibers into their coset and apply Lemma~\ref{lem:center-table}. In the full case take the centralizers of the source values as the $A_j$. Source passes conjugate them onto one another and at least one is proper by the nonscalar value. Thus all are proper and the relaxation is exact.

\subsection*{Removing one part of the letters}

Otherwise choose a part $Z$ with $\rho(Z_0)$ nonabelian. Take one other part for the first side, and then enlarge that side by $Z$. For either partition $X,Y$ put
\begin{equation}\label{eq:center-split}
                  U=\langle A,\rho(X_0)\rangle_K,\qquad
                  T=\langle B,\rho(Y_0)\rangle_K .
\end{equation}
The algebras commute since $X_0,Y_0$ have trivial field motion. Both are normalized by $\rho(H)$ by semilinear conjugation. For at least one partition $x_iU\cap x_iT$ is proper. If both filled the current space, evaluation at $x_i$ would be injective on the larger first algebra by commutation with its $T$. The smaller first algebra has the same image, so the two algebras would be equal. But $\rho(Z_0)$ belongs to the larger one and centralizes the smaller, contrary to noncommutativity. Choose the strict partition.

Use Lemma~\ref{lem:center-table} to check fullness for the two tests in turn, given by
\begin{equation}\label{eq:center-projections}
        (x_jT)\rho(h)R_S=y_lT,\qquad (x_jU)\rho(h)L_{S^{-1}}=y_lU .
\end{equation}
Each is necessary since the omitted correction belongs to the omitted algebra and $\rho(h)$ normalizes both algebras. For a fixed $h$ the first is equivalent by \eqref{eq:cyclic-units} to $(x_j\rho(h))R_S t=y_l$ with $t\in T^\times$. The second uses $U^\times$. Thus the fullness tests with witnesses are polynomial.

At the first failure compute the exact table. For the first test write $h=\sigma\tau r$ with $\sigma\in X_0$, $\tau\in Y_0$ and $r$ a fixed right coset representative in $H$. Moving $\rho(r)$ to the right replaces $S$ by $S'=\gamma_r^{-1}(S)$ entrywise. Also $\rho(\tau)$ is a unit of $T$ commuting with $\rho(\sigma)$ and $A$, so we may move it next to $x_jT$ and absorb it there. The equation becomes
\begin{equation*}
                     (x_jT)\rho(\sigma)R_{S'}=(y_l\rho(r)^{-1})T,
\end{equation*}
for an arbitrary invertible $S'$. This is one exact two-unit request on $X_0$ with coefficients $A,T$ by \eqref{eq:center-split}. If its answer is $Lz$, the branch gives $(L\times Y_0)zr$. Restoring $r$ keeps the correlations imposed by the original stabilizer. Combine the passing branch cosets for each ordered pair by Lemma~\ref{lem:presentations-cosets}. The second test interchanges the sides. In either case we use at most $u^2(u2^s)^2$ requests by \eqref{eq:center-index}. The omitted side has at least $s/4$ letters, proving \eqref{eq:center-requests}. Return the table answer immediately.

For a fully passing test in \eqref{eq:center-projections} the respective local kernel algebras are
\begin{equation*}
           A_{j,1}=\{a:x_j R_a\in x_jT\},\qquad
           A_{j,2}=\{b:x_j L_b\in x_jU\}.
\end{equation*}
As in \eqref{eq:two-kernels} these express subspace preservation by inclusion and contain all singular source intertwiners. Both actions induce $a\mapsto S^{-1}\gamma_h(a)S$ on the coefficients. Thus source passes conjugate these algebras onto one another for each test. If any is proper, all for that test are proper and we return the relaxation.

If both tests pass and all these algebras equal $C$, the identity passes give $x_jT=y_lT$ and $x_jU=y_lU$ for every pair, since the correcting units preserve the respective source spaces. The source tests make both spaces invariant under $\rho(H)$. Hence $x_jT$ is invariant under $U$ and $x_jU$ under $T$. As both contain $x_j$ they coincide, and their common value is independent of $j$ and contains all marked vectors. It is proper by our choice at $i$. Restrict all the actions to this space and repeat. The original equations are unchanged. There are at most $p^2a$ strict decreases with fresh bases. No request has been made on the way to any such decrease.
\end{proof}
\fi

\section{Paths of matrix components}\label{sec:paths-of-matrix-components}
\ifoutline\else
We next show how a graph of the form suggested by Figure~\ref{fig:shared-endpoint} arises. Let $W,A,B,p_h,r_h$ be as in Definition~\ref{def:two-systems}. Renaming the left correcting unit by its inverse, write \eqref{eq:system-comparison} as
\begin{equation}\label{eq:edge-comparison}
                            x a p_h=b r_h y .
\end{equation}
Here we can work throughout in a subspace $V$ of $W$ containing $x,y$, stable under right $A$, left $B$ and $v\mapsto r_h^{-1}v p_h$. Write $m=\dim_F V$. In particular we may take $V=W$. We will need the sharper count with $V$ alone when lifting through an ideal.

% PP Pseudo-Proofs/6_auxiliary/10_paths.md#6_auxiliary/10_paths::def::edge
\begin{definition}\label{def:edge-data}
Use the primitive central idempotents $f_j$ of $B$ and $e_i$ of $A$ as two disjoint sets of vertices, with rectangles $f_j V e_i$. Put $x_{ji}=f_j x e_i$ and similarly for $y$. Suppose each comparison succeeds for every $h\in H\Le S_s$, to both source and target, with fresh corrections at both ends of each rectangle. Then the nonzero components give the same bipartite graph for $x,y$ and $H$ preserves it.

For each edge define its \emph{edge algebra} by
\begin{equation}\label{eq:edge-algebra}
                   \{(b_j,a_i)\in f_jB\times e_i A:b_jx_{ji}=x_{ji}a_i\}.
\end{equation}
Assume in this section that both projections of every edge algebra are onto. Write $P_v$ for the natural row space of the matrix algebra at $v$ over its center field $K_v$. We use both orientations of every edge.
\end{definition}

We must distinguish a word in generator lifts from its permutation label. Take the given lifts on positive steps, their actual inverses on inverse steps and products on words. A word $g$ acts on the source. Use a final symbol $*$ for transfer from the source to the target with identity label and identity ambient lifts. A comparison at $h$ to the target thus uses a word for $h$ followed by $*$. The convention for scalars will be equally important. If $U:P_v\to P_w$ is semilinear with field isomorphism $\theta$, then $Uc$ for $c\in K_w$ means multiplication by $c$ at the output. For $d\in K_v$ we have $dU=U\theta(d)$.

% PP Pseudo-Proofs/6_auxiliary/10_paths.md#6_auxiliary/10_paths::lem::edge
\begin{lemma}\label{lem:edge-maps}
On each component the rank $p=\dim_{K_v}P_v$ and degree $\ell=[K_v:F]$ are constant, and
\begin{equation}\label{eq:edge-budget}
                  \sum_{\text{undirected edges}}\ell p^2\Le m .
\end{equation}
Each oriented edge $e:v\to w$ carries invertible semilinear maps $U_e,U'_e:P_v\to P_w$ for the source and target, with inverse maps on the reverse edge. Its comparison for a word $g$, possibly ending in $*$, has the form
\begin{equation}\label{eq:edge-move}
                  U_e S_w=S_v U^{\rm dest}_{e^g}\lambda_{e,g}.
\end{equation}
Here $S_v$ is the unknown invertible map of prescribed field type $\sigma_{v,g}:K_v\to K_{v^g}$, the destination map is $U$ or $U'$ as appropriate, and $\lambda_{e,g}\in K_{w^g}^\times$ is known. For every source word $z$ representing the identity there are simultaneous scalar solutions $S_v=c_{v,z}$ at all vertices.
\end{lemma}
\begin{proof}
The kernel of either projection in \eqref{eq:edge-algebra} identifies with an ideal in the other simple algebra by surjectivity. The ideal cannot be the whole algebra since the component is nonzero. Thus the edge algebra is the graph of an isomorphism. In particular $b\mapsto bx_{ji}$ is injective, since an element of its kernel would give a pair $(b,0)$. This proves constancy of the ranks and degrees, and $\dim_F f_j V e_i\Ge\ell p^2$ on an edge. The rectangles sum directly, proving \eqref{eq:edge-budget}.

Take the induced field isomorphism on centers and apply Lemma~\ref{lem:inner-matrix} after this field change. For the orientation from $j$ to $i$ we get $U_e$ with $b_jU_e=U_e a_i$ precisely on the graph. The target graph is obtained by an individual identity-label pass, so we have $U'_e$ as well. Each implementer is unique up to an output scalar, since a commuting $F$-linear endomorphism first commutes with the center and then with all matrix units.

\subsection*{Recovering the scalar of an edge}

Implement conjugation by the generator lifts at each vertex by semilinear maps $s_{v,g}$. Use their products on words, inverses on reversed steps and identity maps for $*$. The field motions compose on labels because lift discrepancies are inner. At a vertex we can precede $s_{v,g}$ by any unit in its matrix algebra. These are the unknown maps $S_v$ and they range over all invertible maps of the prescribed field type.

Choose a passing pair $S_v^0,S_w^0$ for one edge by pulling the destination back and applying Lemma~\ref{lem:specified-two} with trivial label group. To see its effect on the graph, write $L,R$ for the corresponding left and right block maps in the original algebra. If $x_{ji}R=L y_{j^g i^g}$, then for $(b,a)$ in \eqref{eq:edge-algebra},
\begin{equation*}
               (L^{-1}bL)y_{j^g i^g}=L^{-1} b x_{ji}R
                                     =y_{j^g i^g}(R^{-1}aR).
\end{equation*}
Here the inverses go between the moved blocks in the reverse direction. The same calculation applies to a source comparison, and inverse transport gives equality of the transported graphs. The maps $S_v^0,S_w^0$ implement precisely the displayed conjugations. Consequently $(S_v^0)^{-1}U_e S_w^0$ implements the destination isomorphism and differs from its chosen implementer by a unique output scalar $\lambda_{e,g}$.

A second pair passes precisely when its quotients $S_v(S_v^0)^{-1},S_w(S_w^0)^{-1}$ form a unit of the source graph. Substitution gives exactly \eqref{eq:edge-move}, now with the same scalar for all passes. Invert the whole transported edge map to use the reverse orientation. Comparing field types and composing two passes give
\begin{align}
           \theta_e\sigma_{w,g}
              &=\sigma_{v,g}\theta^{\rm dest}_{e^g},\label{eq:edge-field}\\
           \lambda_{e,gh}
              &=\lambda_{e^g,h}\,\sigma_{w^g,h}(\lambda_{e,g}).\label{eq:edge-product}
\end{align}
Here $\theta_e$ is the field map of $U_e$, and field maps are applied in written order. For \eqref{eq:edge-product} substitute first the $g$-equation in $U_e S_{w,g}S_{w^g,h}$, pass the scalar through $S_{w^g,h}$ and substitute the $h$-equation. These operations use only one edge.

Finally for an identity word $z$ the actual lifts $p_z,r_z$ are units of $A,B$. Their inverses as corrections give the physical identity on all rectangles at once. All induced vertex conjugations are identities, so the resulting maps $c_{v,z}$ are scalar. The key point is that the same $c_{v,z}$ works at every incidence of $v$. The individual $\lambda_{e,z}$ need not be one.
\end{proof}

\subsection*{Remembering only the last edge}

There can be exponentially many shortest paths in a small graph. We would like to replace all paths to a vertex by a single one, recording the scalar lost in the replacement. We can do this only up to the first length at which a difference other than a scalar occurs. At that length it will suffice to distinguish the last edges.

% PP Pseudo-Proofs/6_auxiliary/10_paths.md#6_auxiliary/10_paths::def::options
\begin{definition}\label{def:path-options}
For a walk $Q$ from $v$ to $w$ put $U_Q=\prod_{e\in Q}U_e$ in order along the walk, counting repetitions. Let $V_{Q,g}$ be the ordered product of $U^{\rm dest}_{e^g}\lambda_{e,g}$. In a solution $U_Q S_w=S_v V_{Q,g}$. For two walks with the same ordered endpoints we need the \emph{scalar transfer rule}
\begin{equation}\label{eq:path-transfer}
           U_Q=U_R c\quad\Longleftrightarrow\quad
                    V_{Q,g}=V_{R,g}\sigma_{w,g}(c).
\end{equation}
Proportionality refers to the entire semilinear maps, including agreement of their field types.

Choose a shortest path $C_{vw}$ for each connected ordered pair, empty on the diagonal. At length $k\Ge1$ suppose all walks of length at most $k-1$ with common endpoints are proportional, separately in source and target, and \eqref{eq:path-transfer} holds for all source words and $*$. The \emph{options} for $(v,w)$ are the old $C_{vw}$ if its length is at most $k-1$, and
\begin{equation*}
                          C_{vz} e,\qquad e:z\to w,\quad
                                     \operatorname{dist}(v,z)\Le k-1 .
\end{equation*}
Index them by their endpoints and the old-path marker or last edge. Write $M_l,M'_l$ for the source and target maps of option $l$.
\end{definition}

Necessity of \eqref{eq:path-transfer} follows by cancelling invertible endpoint maps. It holds in particular on identity words by Lemma~\ref{lem:edge-maps}. The option indices form a genuine $H$-set. The chosen paths need not be equivariant. Two different shortest paths to $z$ followed by the same edge to $w$ use the same last-edge index, even if a permutation sends our chosen path to the other one.

% PP Pseudo-Proofs/6_auxiliary/10_paths.md#6_auxiliary/10_paths::lem::shorten
\begin{lemma}\label{lem:path-shortening}
Under the hypothesis at length $k$ there are unique scalars satisfying
\begin{equation}\label{eq:option-product}
            V_{l,g}=M_{l^g}^{\rm dest}\mu_{l,g},\qquad
            \mu_{l,gh}=\mu_{l^g,h}\sigma_{w^g,h}(\mu_{l,g}).
\end{equation}
Testing proportionality and scalar transfer on the options suffices for all walks of length at most $k$. For an identity word $z$ we have
\begin{equation}\label{eq:option-identity}
                 M_l c_{w,z}=c_{v,z}M_l\mu_{l,z}.
\end{equation}
\end{lemma}
\begin{proof}
For an old path use proportionality on the whole moved path. For a last-edge option use it on the moved prefix. In either case this gives the first scalar in \eqref{eq:option-product}, unique by invertibility. When a prefix is replaced by a proportional one with output scalar $c$, adjoining $e$ multiplies the product at the output by $\theta_e(c)$. On the destination side the factor is $\sigma_{w,g}(\theta_e(c))$ by scalar transfer on the prefix and \eqref{eq:edge-field}. Every nonempty walk of length at most $k$ can be shortened this way. This proves sufficiency of the tests.

After the first transport the underlying path may differ from the representative at $l^g$ on its old part. By the preceding substitution its next transport gives
\begin{equation*}
          V_{l^g,h}\,\sigma_{w^g,h}(\mu_{l,g})
             = M_{l^{gh}}^{\rm dest}\mu_{l^g,h}\,
                         \sigma_{w^g,h}(\mu_{l,g}).
\end{equation*}
By \eqref{eq:edge-product} the left side equals $V_{l,gh}$. Cancelling the destination map proves the second formula, also for a final $*$. For $z$ multiply \eqref{eq:edge-move} along the path with the simultaneous scalar solutions. The intermediate scalars cancel and give \eqref{eq:option-identity}.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/10_paths.md#6_auxiliary/10_paths::lem::scalar
\begin{lemma}\label{lem:path-proportional}
If the source options at length $k$ are proportional within each ordered pair, we can reject, return a necessary non-full marked-set transporter, or extend the hypothesis to length $k$. If the last outcome persists up to the number of vertices, all labels pass \eqref{eq:edge-comparison}.
\end{lemma}
\begin{proof}
A nonproportional target family rules out all solutions by bijectivity on families. Otherwise for each ordered pair of options $l,n$ with the same endpoints mark the triple $(l,n,c)$ given by $M_l=M_n c$. Use $M'_l,M'_n$ for the target marks. Substitution of \eqref{eq:option-product} in \eqref{eq:path-transfer} gives the rule
\begin{equation}\label{eq:scalar-triples}
       (l,n,c)\longmapsto
       \bigl(l^g,n^g,\mu_{n,g}\sigma_{w,g}(c)\mu_{l,g}^{-1}\bigr).
\end{equation}
It composes on words. For an identity word $z$, \eqref{eq:option-identity} gives $\mu_{l,z}=c_{w,z}/\theta_l(c_{v,z})$, where $\theta_l$ is the field map of $M_l$. Proportionality makes $\theta_l=\theta_n$ and the endpoint scalars are shared. Hence $\mu_{l,z}=\mu_{n,z}$. The rule on source triples factors through $H$ for every scalar $c$, even when an individual weight depends on the word.

Pull the target marks back by the rule for $*$ and require transport of the source marks to this subset. Test the identity to the target and each generator on the source. Full success gives \eqref{eq:path-transfer} on all source words and on $*$, hence the induction step by Lemma~\ref{lem:path-shortening}. Otherwise solve the marked-set problem by Lemma~\ref{lem:same-letters}. We need only the orbits of the marked and pulled-back triples. Indeed the stabilizer of $l,n$ acts on the scalar by a field automorphism and a multiplier. Its field image has order at most $2^s$ by Lemma~\ref{lem:abelian-image}, and the kernel acts by an abelian multiplier group of order at most $2^s$ by the same lemma. Each orbit in \eqref{eq:scalar-triples} has size at most $2^{2s}$ times the number of ordered pairs of options. For the trivial group test only the identity.

For length zero the hypothesis is automatic. Suppose it persists up to the number of vertices. For $g$ followed by $*$ choose a root in each component and any invertible root map of the required type. Along a chosen shortest path $C$ from the root to $w$ put
\begin{equation}\label{eq:propagate-vertex}
                           S_w=U_C^{-1}S_{\rm root}V_{C,g*}.
\end{equation}
This has the right type by \eqref{eq:edge-field}. If $U_Q=U_C c$, \eqref{eq:path-transfer} gives $V_{Q,g*}=V_{C,g*}\sigma_{w,g*}(c)$ for walks within our length bound. Hence $U_Q S_w=S_{\rm root}V_{Q,g*}$. In particular take the chosen path to a neighbor followed by its edge to $w$. Its length is at most the number of vertices. Cancelling the prefix using \eqref{eq:propagate-vertex} at the neighbor proves the edge equation. This handles every edge, and isolated vertices impose no condition.
\end{proof}

\subsection*{Where proportionality first fails}

A failure of proportionality in the source has a different consequence. The two paths can still be matched if the target has the same feature. But a map at their first endpoint must now respect a nonscalar transformation obtained by going out along one path and coming back along the other.

% PP Pseudo-Proofs/6_auxiliary/10_paths.md#6_auxiliary/10_paths::lem::pair
\begin{lemma}\label{lem:path-pair}
At the first length with nonproportional source options we can return a necessary non-full marked-set transporter or a compatible comparison table on one orbit of $t$ ordered pairs. In the table case every pair has a proper first-endpoint kernel algebra, allowing singular endomorphisms. For each pair the total dimension of its options over $F$ and the dimension $\ell p^2$ of its first endpoint algebra are each at most $m/\sqrt t$.
\end{lemma}
\begin{proof}
At a pair $v,w$ with a failure the distance is exactly $k$. Indeed all shorter options are proportional to the chosen shortest path. For a length $k$ option $C_{vz}e$ the distance to $z$ is $k-1$. A shorter distance to $w$ would be at most $k-2$ by bipartite parity. Then both $C_{vz}$ and $C_{vw}e^{-1}$ have length at most $k-1$. Multiplying their proportional products by $U_e$ makes the option proportional to $C_{vw}$, a contradiction. Reversing two nonproportional walks preserves nonproportionality, also after shortening the new prefixes. Orient the pair with $|w^H|\Ge|v^H|$.

On the orbit of $(v,w)$ impose for a movement with label $h$ and chosen word $g$ the simultaneous equations
\begin{equation}\label{eq:option-table}
                         M_l S_w=S_v M'_{l^h}\mu_{l,g*}
                                   \qquad\text{for every option }l .
\end{equation}
Use fresh endpoint maps at each ordered pair. For source comparisons omit $*$ and use source destination maps. This test is necessary, since a global comparison uses the same maps at all occurrences of a vertex. The equations compose and invert on words by \eqref{eq:option-product}. Changing the word over a fixed label changes the passes by the simultaneous endpoint scalars in \eqref{eq:option-identity}. Thus projected entries are independent of the word. A final transfer is invertible as a rule on the data. A comparison followed by an inverse comparison with matching destination cancels the final transfers, giving a source comparison. Following by a third comparison proves the rectangle law, and with equal starting pair it gives the coset rule.

At the empty word the homogeneous equations form the unital $F$-algebra
\begin{equation}\label{eq:path-kernel}
     \{(a,b)\in\End_{K_v}(P_v)\times\End_{K_w}(P_w):
                                      M_l b=a M_l\text{ for all }l\}.
\end{equation}
At the chosen pair its first projection is proper. Otherwise elimination of $b$ shows that every $a$ commutes with every $M_l M_n^{-1}$. Commutation with the center makes the relative maps $K_v$-linear. Commutation with all matrix units makes them scalar, contrary to the choice of the pair.

A passing pair conjugates the homogeneous algebra onto its destination counterpart by substitution in \eqref{eq:option-table}, since the linear endomorphisms commute with the output scalars. For a fixed word every pass is a source unit followed by one fixed pass. Lemma~\ref{lem:tuple-units} lifts every unit of the first projection of \eqref{eq:path-kernel}, so the allowed first maps form exactly a unit coset. If the dimensions of the first projections vary on the orbit, use those dimensions and the target dimensions as colors. The necessary color comparison cannot be full by transitivity. Use Lemma~\ref{lem:same-letters} on the corresponding marked graph of the coloring. Otherwise all first projections are proper.

The ranks and degrees are constant on our orbit. At distance $k$ no old option remains, leaving at most $\deg(w)$ options. Vertices in $w^H$ lie on one side, so their incident edge sets are disjoint. By \eqref{eq:edge-budget},
\begin{equation}\label{eq:path-size}
              \deg(w)\ell p^2\Le\frac{m}{|w^H|}\Le\frac{m}{\sqrt t},
                    \qquad t\Le|v^H|\,|w^H|\Le |w^H|^2 .
\end{equation}
Each option takes $\ell p^2$ coordinates over $F$ for a map of its prescribed field type. This proves both bounds.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/10_paths.md#6_auxiliary/10_paths::thm::paths
\begin{proposition}\label{prop:path-comparison}
Under Definition~\ref{def:edge-data} we can certify full success, reject, return a non-full restriction by marked sets, or produce the necessary table of Lemma~\ref{lem:path-pair}. Its fullness tests and specified movements with witnesses take polynomial time per test. On a right translate of any subgroup fixing the pair and having a large alternating series, an entry reduces to one two-unit problem over $F$ in dimension at most $m/\sqrt t$. Outside exact entry requests the cost is $2^{O(s)}N^{O(1)}$.
\end{proposition}
\begin{proof}
Use Lemmas~\ref{lem:path-proportional} and~\ref{lem:path-pair}. Consider a table entry on $G h_0$, with $G$ fixing both vertices. Fix a word for $h_0$ and choose arbitrary invertible maps $T_v,T_w$ of its required endpoint types. Pull the target back to
\begin{equation}\label{eq:path-pullback}
                   N_l=T_v M'_{l^{h_0}}\mu_{l,h_0*}T_w^{-1}.
\end{equation}
The types are those of $M_l$. For $G$ with a large alternating series, perfection makes both endpoint field motions trivial. For a word $g$ in $G$ put $S_v=aT_v$, $S_w=bT_w$. By \eqref{eq:option-product} the last factor in $\mu_{l,gh_0*}$ is $\sigma_{w,h_0*}(\mu_{l,g})$. Passing it back through $T_w$ in \eqref{eq:option-table} gives $M_l b=a N_{l^g}\mu_{l,g}$ by \eqref{eq:path-pullback}. Since $b$ is linear we obtain
\begin{equation}\label{eq:path-vector}
                       a^{-1}M_l\mu_{l,g}^{-1}b=N_{l^g}.
\end{equation}
The trivial subgroup already gives specified movements by Lemma~\ref{lem:specified-two}. For fullness test the identity to the target and the generators to the source at every pair.

Take the direct sum of the $F$-spaces of maps of the indicated field types, allowing singular maps. The types are constant on $G$-orbits of options. Simultaneous left and right multiplications give commuting coefficient algebras. Move coordinate $l$ to $l^g$ and multiply its output by $\mu_{l,g}^{-1}$. This commutes with the coefficients and composes on words. We must still show that the discrepancies can be taken scalar on the whole sum over $F$.

Choose fresh lifts of the generators of $G$ from words. At each of the two fixed vertices correct the physical lift on the left in its own simple block as in Proposition~\ref{prop:fixed-rectangle}, then apply Lemma~\ref{lem:sign-section}. We can do this independently even for two vertices on the same side. The adjusted lifts centralize their blocks and have only sign discrepancies there. Use identity implementing maps at the two fixed vertices.

To justify the change, correcting a physical lift and preceding its implementing map by the same block unit changes the free correction by the inverse. A further scalar change of implementer premultiplies the transported edge by the inverse starting scalar and postmultiplies it by the ending scalar. The internal scalars cancel along paths. Proportionality and scalar transfer are preserved, with a bijective change of endpoint variables. Recompute the weights in these choices. On an identity word $z$ the endpoint scalars from cancellation of the physical lifts are now signs. Thus \eqref{eq:option-identity} gives
\begin{equation*}
                 \mu_{l,z}=c_{w,z}/\theta_l(c_{v,z})=c_{w,z}/c_{v,z},
\end{equation*}
for every option. This is a common $F$-scalar even if the different $\theta_l$ disagree. Hence \eqref{eq:path-vector} has the projective action required in Definition~\ref{def:two-units}, with dimension bounded by \eqref{eq:path-size}.

There are at most as many lengths as vertices. Shortest paths, options and pairs of options at any length have polynomial total description length. Use circuits with \eqref{eq:edge-product} and \eqref{eq:option-product} for words and explicit field bases for the semilinear products. Together with the marked-set bounds these give the asserted cost.
\end{proof}
\fi

\section{Batches of constraints}\label{sec:batches-of-constraints}
\ifoutline\else
The table of \eqref{eq:option-table} allows a fresh map for each ordered pair. To recover the condition at the first endpoint we must intersect all its sets of possible maps. A direct sum of the corresponding matrix problems could be very large. Instead we organize the conditions into batches, allowing a separate copy of the unknown for each batch. Passing a batch will give another condition of the same kind on the original space.

% PP Pseudo-Proofs/6_auxiliary/11_batches.md#6_auxiliary/11_batches::def::cosets
\begin{definition}\label{def:leaf-cosets}
Let $H\Le S_s$, $s\Ge1$, act transitively on $u$ centers and on a set of \emph{leaves} projecting equivariantly to the centers, $w$ per center. At $i$ let $P(i)=K_i^p$, $[K_i:F]=\ell$. The prescribed field isomorphisms $\gamma_{i,h}:K_i\to K_{i^h}$ over $F$ compose exactly. At each leaf $z$ above $i$ take a proper unital $F$-subalgebra $C_z<\End_{K_i}P(i)$. The \emph{leaf cosets} of invertible $\gamma_{i,h}$-semilinear maps are
\begin{equation}\label{eq:leaf-cosets}
          \cS_{z,h}=C_z^\times U_{z,h},\qquad
          \cT_{z,h}=C_z^\times U_{z,h}V_{z^h}.
\end{equation}
Here $V_z$ is invertible and $K_i$-linear, $U_{z,1}=1$, and
\begin{equation}\label{eq:leaf-composition}
          U_{z,h}^{-1}C_z U_{z,h}=C_{z^h},\qquad
          U_{z,g}U_{z^g,h}\in C_z^\times U_{z,gh}.
\end{equation}
Give the data on generators and all $V_z$. The source problem asks for one $S_i$ in all the sets $\cS_{z,h}$ above $i$, independently at each center. The target problem uses $\cT_{z,h}$.

In the \emph{word version} these laws hold on words with free cancellation, with genuine label and field motions. The identity is the empty word. Inverse steps use inverse maps at the moved leaves up to the given unit cosets. For each word $d$ representing the identity permutation require
\begin{equation}\label{eq:leaf-identity}
                c_{i,d}\in\bigcap_{z\text{ above }i}\cS_{z,d}
                              \quad\text{for some }c_{i,d}\in K_i^\times .
\end{equation}
A \emph{full relaxation} gives a subgroup of source lifts over all labels or words and a right coset of target lifts containing the respective true solutions with their maps. Its kernel at the identity or empty word is a product over centers of unit groups of explicit proper unital $F$-subalgebras. Comparisons conjugate the algebras onto the corresponding source or target algebras. Supply generator witnesses and one identity target witness, retaining the simultaneous scalars in the word version.
\end{definition}

For example, take as leaves the pairs of Lemma~\ref{lem:path-pair} and as centers their first endpoints. When all comparisons in the path table pass, the projection of \eqref{eq:path-kernel} gives $C_z$, and the scalar at the first endpoint in \eqref{eq:option-identity} works simultaneously. More generally, two words for a label differ by inserting an identity word and cancelling inverses. By \eqref{eq:leaf-identity} we can transfer solutions between these words, even for a subset of the leaves. We keep actual maps for the words we use.

% PP Pseudo-Proofs/6_auxiliary/11_batches.md#6_auxiliary/11_batches::def::arrows
\begin{definition}\label{def:arrow-batch}
An \emph{arrow} at an index $z$ above $i$ is a $K_i$-linear map
\begin{equation}\label{eq:leaf-arrow}
                  N_z:P(i)\longrightarrow Q_z\otimes_{E_z}D_z,
\end{equation}
for a finite extension $E_z/K_i$. Take a target arrow $N'_z$ of the same type. The indices form a transitive set. Both tensor factors are nonzero, and their respective dimensions over $E_z$ are constant on this set. Field motions on the $E_z$ extend $\gamma_{i,h}$ and compose exactly. Prescribed invertible semilinear maps $d_{z,h}$ on the $D_z$ have those motions and compose up to scalar. The comparison requires
\begin{equation}\label{eq:arrow-comparison}
                  N_z(T_z\otimes d_{z,h})=S_i N'_{z^h},
\end{equation}
with independent invertible maps $T_z$ on the $Q_z$ of the same field types, using $N$ for $N'$ in a source comparison. A \emph{batch} uses one center map for its whole list and independent leaf variables. Its \emph{projected algebra} consists of the center coordinates of solutions of the source equations at the identity, allowing singular maps and taking $d_{z,1}=1$.
\end{definition}

How should we choose the batches? A transitive action may have no invariant partition of the desired size. With overlaps we can choose the number of batches up to a factor $s^2$.

\Needspace{7\baselineskip}
% PP Pseudo-Proofs/6_auxiliary/11_batches.md#6_auxiliary/11_batches::lem::cover
\begin{lemma}\label{lem:indexed-cover}
Let $G\Le S_s$, $s\Ge1$, act transitively on $n$ given objects. For $1\Le R\Le n$ there is an equivariant cover indexed by a transitive $G$-set of size $k$, with
\begin{equation}\label{eq:indexed-cover}
             R\Le k\Le s^2R,\qquad
                       \text{size of each subset}\Le 2^s n/k .
\end{equation}
The stabilizer of each index is transitive on its subset. Different indices may specify the same subset. The construction takes $2^{O(s)}N^{O(1)}$ time and extends equivariantly over a transitive set of parent indices.
\end{lemma}
\begin{proof}
Take $K=G_z$ at one object. For prefixes $A$ of any letter ordering use setwise stabilizers and put
\begin{equation*}
                    J_A=\{g\in G_A:g|_A\in K_A|_A\}.
\end{equation*}
The indices $[G:J_A]$ begin at one and end at $n$. Appending a letter $a$ multiplies the index by at most $s^2$. Indeed first fix $a$ in $J_A$, then require the restriction to $A$ to lie in the image there of $K_A\cap G_a$. These two costs are at most $s$ and $[K_A:K_A\cap G_a]\Le s$. A witness in $K_A\cap G_a$ agrees on the old letters and fixes $a$, so the result lies in $J_{A\cup\{a\}}$. At the first index at least $R$ use $J=J_A$ and $k=[G:J]$. No monotonicity is needed.

Give the index $Jg$ the subset $(z^J)^g$. Its size is
\begin{equation*}
                  [J:J\cap K]=\frac{n[K:K_A]}{k}\Le 2^s n/k .
\end{equation*}
Indeed $J\cap K=K_A$ and $[K:K_A]$ counts translates of $A$. Every $z^g$ belongs to its indicated subset and $g^{-1}Jg$ is transitive on it. For parents given by cosets of $G$ in an overgroup take cosets of $J$ there with the natural projection. To compute the cover use orbits of at most $2^s$ subsets for setwise stabilizers, membership in the restriction image for $J_A$, and coset search with generator words up to the first crossing in \eqref{eq:indexed-cover}.
\end{proof}

\subsection*{Making a proper condition visible}

For now suppose the leaf algebras contain the center fields. We can then turn a proper algebra into an arrow which detects at least one of its restrictions. We allow the arrow to forget some of the others. What matters is that every actual center map still passes, and the projection at the identity is still proper.

% PP Pseudo-Proofs/6_auxiliary/11_batches.md#6_auxiliary/11_batches::lem::convert
\begin{lemma}\label{lem:leaf-arrows}
Suppose the $C_z$ are proper $K_i$-algebras and \eqref{eq:leaf-cosets} is defined on permutations. Regard the leaves as children of parent indices over the original centers, with equivariant maps between levels. One can impose necessary arrows retaining every actual center map in both comparisons. Their indices form one transitive set, the sum of the output dimensions over each child is at most $p$ over its center field, and each selected arrow has proper projected algebra.
\end{lemma}
\begin{proof}
By \eqref{eq:leaf-composition} and transitivity the alternatives below are uniform. If $\rad C_z\ne0$, put $L_z=P(i)\rad C_z$. It is nonzero by faithfulness and proper by nilpotence. Take the quotient $\pi_z$ by $L_z$ as arrow, with target $V_z^{-1}\pi_z$. Use a one-dimensional prescribed factor over $K_i$ with its entrywise field motion. A target pass $S_i=c U_{z,h}V_{z^h}$ with $c\in C_z^\times$ satisfies
\begin{equation}\label{eq:leaf-cancel}
                    S_i(V_{z^h}^{-1}\pi_{z^h})=c U_{z,h}\pi_{z^h}.
\end{equation}
The right side has kernel $L_z$ by transport of the radical and induces an isomorphism of the quotients. The source calculation omits $V$. Even a singular homogeneous center map must preserve $L_z$, a proper condition.

Otherwise use Proposition~\ref{prop:algebra-cost} to write
\begin{align}
        P(i)&=\bigoplus_a Q_{z,a}\otimes_{E_{z,a}}D_{z,a},\label{eq:leaf-decomposition}\\
        C_z&=\prod_a\bigl(\End_{E_{z,a}}Q_{z,a}\otimes 1_{D_{z,a}}\bigr).
                   \notag
\end{align}
Split by the central idempotents and identify the diagonal images by matrix units. A basis of the first diagonal image over the center field gives the multiplicity space $D_{z,a}$. Each summand is nonzero by faithfulness.

The $U_{z,h}$ transport summands and center fields. Remove the field change and implement the matrix algebra isomorphism on $Q$ by Lemma~\ref{lem:inner-matrix}. The remaining map commutes with all matrix units. It preserves each diagonal copy, and the off-diagonal units identify its restrictions. Restoring the field change gives a tensor of semilinear maps on $Q,D$. A scalar change on $Q$ changes the map on $D$ by the reciprocal scalar. Also multiplying $U_{z,h}$ on the left by a kernel unit changes just the free first factor. Thus summand and field motions compose genuinely, while the prescribed second maps compose projectively.

Choose one orbit of pairs $(z,a)$. It projects onto all children. Use the summand projections $\pi_{z,a}$ in \eqref{eq:leaf-decomposition}, with target arrows $V_z^{-1}\pi_{z,a}$. The cancellation in \eqref{eq:leaf-cancel} again retains every target map. With several summands, preservation of the nonzero proper projection kernel is necessary at the identity. With one summand the projected algebra is precisely $C_z$. Sum over the selected summands for the bound.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/11_batches.md#6_auxiliary/11_batches::lem::batch
\begin{lemma}\label{lem:compare-batches}
Let $b$ parent indices be transitive under $H$, each with a batch of total output dimension at most $L$ over its center field. Suppose all arrow indices together are transitive and some parent has proper projected algebra. With independent center maps for distinct parents one can obtain full comparison cosets with proper projected algebras everywhere or a non-full compatible table on the parents.

Only the table can require exact requests. Their number and dimension over a center field satisfy
\begin{equation}\label{eq:batch-requests}
              \#\text{ requests}\Le 2^s b^2,\qquad
              \dim\Le2^{O(s)}(p+L)^2 .
\end{equation}
They use subgroups of $H$ and genuine actions. The remaining work takes $2^{O(s)}N^{O(1)}$ bit operations.
\end{lemma}
\begin{proof}
Passes compose and invert since the scalar discrepancies of $d$ in \eqref{eq:arrow-comparison} can be absorbed by $T$. At the identity the homogeneous tuple equations form a unital algebra. Its projection on the center is the intersection of the individual projections since the other variables are independent. Its units are exactly the tuples of invertible maps by inverse closure. Lemma~\ref{lem:tuple-units} makes their images the full unit group of the projected algebra. A pass conjugates the homogeneous algebra onto the destination algebra. Substitute the conjugates by $S_i,T_z$ in the equations and use inverse transport for equality.

First test the identity to the target at every parent. If these tests pass, test every generator on the source. These tests are equivalent to full target projection by composition and inversion. With full success all projected algebras are proper by transitivity. The possible center maps over a label form the projected unit group times any passing map, with the additional final identity witness for target comparisons. Keep one projected map per generator movement, the identity target maps and bases of the projected algebras from the linear solution spaces.

At the first failure form the table of exact comparisons between parent indices, including the required index movement even for repeated subsets. The rectangle law follows by composing a comparison, the inverse of a second with matching target, and a third with the new source. The failed test precludes a full answer. Use Lemma~\ref{lem:same-letters}.

\subsection*{The size of one comparison}

For a movement of parents split the transporter according to the action of the source stabilizer on $K_i$. By Lemma~\ref{lem:abelian-image} there are at most $2^s$ branches. Write one as $G\tau$ where $G$ fixes the parent and its field pointwise. Choose a semilinear identification $S^0$ for the center and identifications $T_z^0$ of the free leaf factors for $\tau$, of the given types. Pull the destination arrows back to
\begin{equation}\label{eq:arrow-pull}
                 S^0 N'_{z^\tau}(T_z^0\otimes d_{z,\tau})^{-1}.
\end{equation}
They are $K_i$-linear. For $g\in G$ the remaining center variable is linear and the leaf field motions fix $K_i$. Composing the remaining variables with the identifications recovers the original comparison exactly since the free factors absorb the scalar ambiguity in \eqref{eq:arrow-pull}.

Apply Proposition~\ref{prop:motion} over $K_i$ to the sum of the leaf outputs. Its enlargement $U$ has dimension at most $2^{O(s)}L$. The operator domain in \eqref{eq:motion-size} has dimension $2^{O(s)}$, since even the entire transitive family has size at most $s!$, absorbing the extra logarithm. On $P(i)\oplus U$ include the identity, the projection onto $P(i)$, the leaf prescriptions extended by zero, and a fixed operator from $P(i)$ to the designated sum of outputs with components the source or pulled-back arrows.

Use the vector space of linear maps from this enlarged operator domain to $\End_{K_i}(P(i)\oplus U)$ as in Lemma~\ref{lem:operator-relaxation}. The action by substitution of the inverse on the argument is genuine. If the two corrections act by $Z\mapsto BZA$, the identity coordinate forces $BA=1$. The projection forces the change of basis to be block diagonal. The leaf equations give the unique extension on $U$, and the remaining operator imposes \eqref{eq:arrow-comparison} simultaneously for all leaves in the batch. This proves the dimension bound in \eqref{eq:batch-requests} and the count follows from at most $b^2$ parent movements.

For specified tests use Lemma~\ref{lem:specified-two} and read off the center map. For exact answers restore the translates and combine their cosets by Lemma~\ref{lem:presentations-cosets}. Their union, when nonempty, is a coset by the comparison law.
\end{proof}
\fi

\section{Subfields and scalars}\label{sec:subfields-and-scalars}
\ifoutline\else
There is a reason for allowing $F$-algebras in Definition~\ref{def:leaf-cosets}. The relative map of two paths may be semilinear over a center field $K$. Its linear commutant need be closed only under the scalars fixed by the field motion. For instance on $K^p$ take the coordinatewise square map with $K=\F_4$. The commuting matrices have entries in $\F_2$. They form a proper algebra, yet multiplying them by scalars and taking sums gives all matrices over $\F_4$. Passing to that span loses the entire condition. We show that this example describes the only obstruction, after a change of basis and a choice of subfield.

% PP Pseudo-Proofs/6_auxiliary/12_subfields.md#6_auxiliary/12_subfields::lem::form
\begin{lemma}\label{lem:subfield-form}
For the data of Definition~\ref{def:leaf-cosets} one can enlarge all $C_z$ to proper $K_i$-algebras with permutation cosets retaining every solution, or write
\begin{equation}\label{eq:subfield-algebra}
                         C_z=\Mat_p(K_{0,i}),
\end{equation}
in a $K_i$-basis depending on $z$. Here $F\Le K_{0,i}<K_i$, the subfield is common to the leaves at $i$, and the field motions transport these subfields.
\end{lemma}
\begin{proof}
The spans $\widetilde C_z=K_i C_z$ are algebras transported by the source witnesses. If one is proper they all are. Enlarge the kernels and keep the witnesses. Every old defect unit in \eqref{eq:leaf-composition} is an enlarged kernel unit. For an identity word $d$ the enlarged coset is $\widetilde C_z^\times c_{i,d}=\widetilde C_z^\times$ by \eqref{eq:leaf-identity}. Thus any two words for one permutation give the same enlarged coset. This gives the first alternative and retains every solution for each chosen word.

Otherwise write $C,K$ for $C_z,K_i$ and $J=\rad C$. Since scalars commute with $C$, the ideal $KJ$ of $KC$ satisfies $(KJ)^a\subseteq KJ^a$. It is nilpotent in a full matrix algebra and hence zero. The center of $C$ commutes with $KC$, so consists of scalars in $K$. It has no nontrivial idempotents. By Proposition~\ref{prop:algebra-cost} the semisimple algebra $C$ therefore has just one factor, say of size $h$ over the subfield $K_0$ of central scalars.

Its $h^2$ matrix units span $KC$ over $K$, giving $p^2\Le h^2$. The $h$ diagonal units have nonzero independent images, giving $h\Le p$. Thus $h=p$ and the diagonal images are lines. Taking their bases compatibly by matrix units gives \eqref{eq:subfield-algebra}, with $K_0<K$ by properness. The orders of all these subfields agree by conjugation and transitivity. A subfield of order $q_0$ is exactly the set of roots of $t^{q_0}=t$ in the center field. This proves both assertions about the subfields.
\end{proof}

\subsection*{One map for two leaves}

If two algebras in \eqref{eq:subfield-algebra} differ, their intersection has smaller dimension over $K_{0,i}$. Its span over $K_i$ will then be proper. To use this observation we must first find a representative common to the two cosets. Requiring one map for every pair separately gives a necessary condition that we can test on the original letters.

% PP Pseudo-Proofs/6_auxiliary/12_subfields.md#6_auxiliary/12_subfields::lem::pair_closure
\begin{lemma}\label{lem:pair-closure}
In the full-span case of Lemma~\ref{lem:subfield-form}, take one orbit of ordered pairs $(z,y)$ of leaves over the same center, allowing $z=y$. The labels admitting a common target map for the two leaves of each pair, independently from pair to pair, form an empty set or a coset. We can compute this answer in $2^{O(s)}N^{O(1)}$ bit operations without recursive comparisons.
\end{lemma}
\begin{proof}
For a prescribed movement, let $U,V$ represent the two source cosets or the two target cosets in \eqref{eq:leaf-cosets}. The field motions agree, so $UV^{-1}$ is $K_i$-linear. We need
\begin{equation*}
      aU=bV\quad\Longleftrightarrow\quad a(UV^{-1})b^{-1}=1,
      \qquad a\in C_z^\times,\quad b\in C_y^\times.
\end{equation*}
Left multiplication by $C_z$ and right multiplication by $C_y$ commute on the underlying $F$-space of matrices. Lemma~\ref{lem:specified-two} with trivial permutation group tests the equation and gives a common map on success. By \eqref{eq:leaf-identity} a change of word multiplies both sets by the same center scalar and preserves feasibility.

These tests give a compatible table on the orbit. Indeed, compose two target passes with the same destination, inverting the second. The target identifications cancel at both leaves, giving a source pass by \eqref{eq:leaf-composition}. Composing with a third target pass proves the rectangle law. In particular every nonempty entry is a right coset of the source success subgroup at its starting pair.

Let $J$ stabilize $(z,y)$. The field automorphism group is abelian, so $J'$ fixes $K_i$ pointwise. Above a word representing an element of $J'$, the first leaf representative normalizes $C_z$ and is linear. Its conjugation fixes the subfield scalars in \eqref{eq:subfield-algebra}. By Lemma~\ref{lem:inner-matrix} we can remove this conjugation by an element of $C_z^\times$. The remaining map centralizes the full span and so is scalar. The same argument at $y$ may give a different scalar.

In a commutator of two such words, use these scalar representatives and their inverses at each leaf. Both products are the identity. Products of commutators therefore admit a common witness. Thus every element of $J''$ passes the source test, and two applications of Lemma~\ref{lem:abelian-image} give
\begin{equation*}
                     [J:J'']=[J:J'][J':J'']\Le 2^{2s}.
\end{equation*}
For a reachable destination take one transporter $\tau$. Enumerate the sets $J''r$ in $J\tau$ and test one $r$ in each. Compute each derived subgroup by closing generator commutators under conjugation as in Lemma~\ref{lem:sign-section}. If $r_0$ passes, the entry is $Br_0$ with $B$ generated by $J''$ and all $rr_0^{-1}$ for passing representatives $r$. Each generator passes the source test, and $Br_0$ contains every passing set. An unreachable destination or the absence of a passing representative gives an empty entry.

There are at most $uw^2$ pairs. At each gate of a word circuit keep a representative per leaf and use the moved leaf for the next factor. The coset laws absorb changes of representative. Lemma~\ref{lem:same-letters} solves the table within the stated bound.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/12_subfields.md#6_auxiliary/12_subfields::thm::subfields
\begin{proposition}\label{prop:subfield-reduction}
In $2^{O(s)}N^{O(1)}$ bit operations without recursion, the leaf cosets give rejection, a proper containing coset of labels, a full relaxation or a transitive family of permutation-indexed cosets with proper $K_i$-algebras. The last alternative retains every original solution with its actual center maps. It keeps the centers and their dimensions and uses at most $w^2$ leaves per center.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:subfield-form}. Proper spans already give the last alternative. Otherwise test every ordered pair over a common center at the identity to the target and at each source generator. On failure solve the table of Lemma~\ref{lem:pair-closure} on the orbit of that pair. A failed target test excludes the identity. If a source generator fails, its target pass followed by the inverse identity target pass at the destination would give the missing source pass. Thus the table rejects or gives a proper containing coset, since every genuine solution passes throughout the orbit.

If all tests pass, composition gives pair witnesses on every word. Suppose first that the algebras above each center agree. For a fixed word we have pairwise intersecting cosets of the same unit group, hence identical cosets. One witness per center for each generator and for the identity to the target gives the full relaxation with the original kernels and simultaneous scalars.

Otherwise retain the orbit of a pair with $C_z\ne C_y$. Intersect the cosets at each pair using the common witnesses just computed. At the destination pair $(z^h,y^h)$ a common target witness $W$ for the identity can replace both $V_{z^h}$ and $V_{y^h}$ in \eqref{eq:leaf-cosets}. Thus the target intersection is the source intersection multiplied on the right by $W$. The kernel is $(C_z\cap C_y)^\times$ by inverse closure. Conjugation transports the intersections, and the defects in \eqref{eq:leaf-composition} belong to these unit groups. Both algebras have dimension $p^2$ over the same scalar subfield $K_{0,i}$, even in different bases. Hence
\begin{equation*}
        \dim_{K_i} K_i(C_z\cap C_y)
        \Le \dim_{K_{0,i}}(C_z\cap C_y)<p^2.
\end{equation*}
Enlarge each intersection to its proper span as in Lemma~\ref{lem:subfield-form}. The new kernels absorb the simultaneous scalars, so the cosets descend to permutations. The orbit projects onto every center. Although the new tests allow independent choices, an original solution uses its actual map at all pairs over a given center.
\end{proof}
\fi

\section{Synchronization}\label{sec:synchronization}
\ifoutline\else
A successful batch gives us a condition on the original center space. We can therefore combine the answers to several batches just as we combined the individual conditions. There are two limits to this process. When many batches remain, each must be small enough to pay for a table of comparisons between them. When few remain, that argument gives too little saving. We will arrange that in the second situation we are already comparing the original centers, where we can remove part of the permutation domain.

% PP Pseudo-Proofs/6_auxiliary/13_synchronization.md#6_auxiliary/13_synchronization::def::budget
\begin{definition}\label{def:sync-budget}
For \emph{synchronization} use Definition~\ref{def:leaf-cosets}, including its word version, and take $H$ to be a direct product on three disjoint parts of $s$ letters of sizes in $[s/4,s/2]$. Charge dimensions over $F$. Write $v=uw$ for the number of leaves before pairing. The \emph{dimension budget} is the incoming dimension $m$ with an absolute constant $D_0\Ge0$ such that
\begin{equation}\label{eq:sync-budget}
                 \ell p^2\Le m,\qquad \ell p^2\sqrt v\Le 2^{D_0s}m.
\end{equation}
Fix $D_0$ before choosing the integer $C\Ge8$. Put $R_0=2^{Cs}$ and $R_1=2^{8s}$. We keep the constants in the construction at levels of size at least $R_0$ independent of $C$.
\end{definition}

An occurrence of a condition must remember how it was reached. Figure~\ref{fig:occurrences} shows the three two-element subsets of a three-element set. The point $2$ occurs twice. If we kept only the occurrence on the left, the permutation interchanging $1$ and $3$ would no longer act on the retained occurrences. We keep both and allow them separate witnesses for the moment.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=Ink]
  \node[gi root] (root) at (0,2.65) {};
  \node[anchor=west] at (.24,2.65) {$\{1,2,3\}$};
  \foreach \xx/\a/\b in {-4/1/2,0/2/3,4/3/1}{
     \node[draw=Accent!65,fill=Accent!6,rounded corners=3pt,
           minimum width=1.5cm,minimum height=.65cm] (b\a) at (\xx,1.42) {$\{\a,\b\}$};
     \draw[gi edge] (root)--(b\a);
     \foreach \side/\t in {-1/\a,1/\b}{
       \node[circle,inner sep=0pt,minimum size=.58cm,draw=Ink,
          fill=white] (l\a\t) at ({\xx+.88*\side},0) {$\t$};
       \draw[gi edge] (b\a)--(l\a\t);
     }
  }
  \draw[gi edge,densely dotted] (l12) to[bend right=22] (l22);
  \draw[gi edge,densely dotted] (l23) to[bend right=22] (l33);
  \draw[gi edge,densely dotted] (l11) to[out=-65,in=-115] (l31);
\end{tikzpicture}
\space
  \caption{A transitive cover illustrated on three objects. Solid lines give the parent of an occurrence. Dotted arcs join occurrences of the same object. A single solution on the original objects supplies witnesses on both copies.}
  \label{fig:occurrences}
\end{figure}

% PP Pseudo-Proofs/6_auxiliary/13_synchronization.md#6_auxiliary/13_synchronization::lem::tree
\begin{lemma}\label{lem:sync-forest}
Suppose Proposition~\ref{prop:subfield-reduction} leaves $n$ conditions per center, $1\Le n\Le w^2$. There is an equivariant rooted forest of indexed subsets with center roots and singleton occurrences as leaves. Each level is transitive, each node stabilizer is transitive on its subset and the children cover their parent. For a level of size $b$,
\begin{equation}\label{eq:sync-level}
                              b\Le(uw)^{16/7}.
\end{equation}
Every internal level other than the roots has size at least $R_0$. A parent has at most $s^2R_1$ children, except at roots with $u<R_0$, where $s^2R_0$ suffices.
\end{lemma}
\begin{proof}
Use threshold $R=R_0$ at roots with $u<R_0$ and $R=R_1$ elsewhere. For a subset of size $n_0\Le R$ create the individual leaves, even for $n_0=1$, and stop. Otherwise apply Lemma~\ref{lem:indexed-cover} with the parent stabilizer. For the number $k$ of children and their common subset size $n_1$ we have
\begin{equation}\label{eq:sync-shrink}
                   R\Le k\Le s^2 R,\qquad n_1\Le 2^s n_0/k .
\end{equation}
Extend equivariantly over all parents by the coset construction. Each index has its own parent, and the map to the underlying subsets is equivariant. Transitivity on levels and on the indicated subsets follows by induction. A small root either produces the final singletons or creates at least $R_0$ children. Subsequent levels have at least as many nodes.

By \eqref{eq:sync-shrink} each covering step shrinks the subset size by at least $2^{7s}$ while increasing the product of level size and subset size by at most $2^s$. The final subdivision leaves this product unchanged. There are at most $t\Le(\log n)/(7s)$ covering steps, so the size of every level is at most
\begin{equation*}
                       u n\,2^{st}\Le u n^{8/7}\Le(uw)^{16/7},
\end{equation*}
by $n\Le w^2$. The cost of duplicating occurrences is included in this estimate.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/13_synchronization.md#6_auxiliary/13_synchronization::lem::large
\begin{lemma}\label{lem:sync-large}
For sufficiently large absolute $C$, process all internal levels of size at least $R_0$ from the bottom up. A failure gives rejection or a proper containing coset, with at most $b^3$ exact two-unit requests of charged dimension at most $m/b^{1/16}$ for the size $b$ of that level. Successful levels make no requests. They give proper $K_i$-algebras with comparison cosets retaining the original maps on their subsets.
\end{lemma}
\begin{proof}
Give each node a copy of its center space. Allow independent maps at different nodes over the same center. Each child carries a proper $K_i$-algebra with permutation cosets from Proposition~\ref{prop:subfield-reduction} or from the preceding successful level. For a parent with $k$ children use Lemma~\ref{lem:leaf-arrows}. The outputs of \eqref{eq:leaf-arrow} now have total dimension at most $kp$ at the parent.

For a given original solution put its center map at every occurrence over that center. These maps satisfy the requirements on singletons. When children are combined they already have one and the same center map, so the batch passes with that map. Lemma~\ref{lem:compare-batches} preserves it on projection. Thus a failed test excludes its label in the comparison tested. In particular a failed source test precludes full target projection, since two target passes with the same destination compose, after inversion of the second, to a source pass. At a successful root level these cosets are already the desired relaxation.

At the first failure solve the table and stop. By \eqref{eq:batch-requests} there are at most $2^s b^2\Le b^3$ requests. Since $k\Le s^2 2^{8s}$, the charged dimension $m'$ of any one satisfies
\begin{equation*}
                  m'\Le 2^{O(s)}\ell(p+kp)^2\Le 2^{D_1s}\ell p^2
\end{equation*}
for an absolute $D_1$ independent of $C$. The cost of pairing leaves is already in \eqref{eq:sync-level}, which gives $b^7\Le v^{16}$ with the original $v$. Thus \eqref{eq:sync-budget} gives
\begin{equation*}
       b^7(m')^{32}\Le 2^{32D_1s}(\ell p^2\sqrt v)^{32}
       \Le 2^{32(D_0+D_1)s}m^{32}\Le b^5m^{32},
\end{equation*}
where we choose $5C\Ge32(D_0+D_1)$ for the last inequality. Cancelling $b^5$ and taking square roots yields
\begin{equation}\label{eq:final-probe}
                         b(m')^{16}\Le m^{16}.
\end{equation}
Only one level counts, as earlier successes used only specified tests and linear projections.
\end{proof}

\subsection*{Few centers and semisimple child algebras}

If $u<R_0$, stop at the roots before converting their children to arrows. Write $n$ now for the number of children per root. By Lemma~\ref{lem:sync-forest} we have $n\Le s^2R_0$. We still have the child cosets with their proper $K_i$-algebras. We shall use this information to pass to fewer letters.

% PP Pseudo-Proofs/6_auxiliary/13_synchronization.md#6_auxiliary/13_synchronization::lem::pencils
\begin{lemma}\label{lem:sync-small}
Suppose $u<R_0$ and the children at the roots carry semisimple proper $K_i$-algebras. We can give a full relaxation or a non-full restriction. Only the latter can use requests, at most $2^{O(s)}$ exact two-unit tests on at most $3s/4$ letters, of charged dimension at most $2^{O(s)}\ell p^2$.
\end{lemma}
\begin{proof}
We construct spaces $D_i$ over $K_i$ of dimension $a\Le2^{O(s)}$, with genuine semilinear transports over the prescribed field motions. On each we give two linear evaluations into $\End_{K_i}P(i)$ taking a distinguished transported vector to the identity. Some source value will be nonscalar. The resulting operator comparisons will be necessary for all original maps.

To use Proposition~\ref{prop:moving-centers} choose a base center and one movement to each center. Identify the fields by their motions, the domains by their transports and the row spaces by entrywise field transport. In the common coordinates the evaluations are linear over the base center field because the changes on the argument and output cancel. Each movement now uses the stabilizer element of \eqref{eq:center-coordinate}. By \eqref{eq:center-requests} the number of requests is at most $2^{O(s)}u^4$, their charged dimension at most $\ell p^2a$. Transport the answer back to the original coordinates. This suffices since $u<2^{Cs}$.

For a semisimple child $z$ form the commutant $E_z$ of $C_z$ inside the center matrices. By \eqref{eq:leaf-decomposition} it is a product of full matrix algebras acting on the multiplicity spaces over the respective block fields. Indeed a commuting map respects the central idempotents and the field in each summand, and the matrix units identify its diagonal restrictions. If the commutant consisted only of $K_i$-scalars there would be a single block over $K_i$ with multiplicity one, contradicting properness of $C_z$.

On the commutants the maps $t\mapsto U_{z,h}^{-1}tU_{z,h}$ compose genuinely because the defect on the left in \eqref{eq:leaf-composition} belongs to $C_z^\times$. In a base child stabilizer take the kernel on $K_i$, of index at most $2^s$ by Lemma~\ref{lem:abelian-image}. Apply Lemma~\ref{lem:missing-operator} to its linear action on $E_z$, taking $J$ to be the one-dimensional scalar algebra. Span the translates of the resulting space by stabilizer coset representatives over $K_i$. This gives a stabilizer-invariant space $T_z$ of dimension $2^{O(s)}$ containing a nonscalar by \eqref{eq:missing-operator}. Semilinear maps transport linear spans, so we can carry the space unambiguously to every child.

Use the domains and evaluations
\begin{equation}\label{eq:small-evaluations}
       D_i=K_i\oplus\bigoplus_{z\text{ over }i}T_z,\qquad
       \eps_i(t)=t,\qquad \eps'_i(t)=V_z^{-1}tV_z\quad(t\in T_z).
\end{equation}
Send a scalar in the first summand to that scalar times the identity in both evaluations and extend by addition. The first unit vector is distinguished. The action uses field motion there and conjugation on the other summands. For $S_i=c U_{z,h}V_{z^h}$ and $t\in T_z$ we have
\begin{equation*}
             S_i^{-1}tS_i=V_{z^h}^{-1}(U_{z,h}^{-1}t U_{z,h})V_{z^h},
\end{equation*}
since $c\in C_z^\times$ commutes with $t$. This is the required operator equation from \eqref{eq:small-evaluations}. Omitting $V$ gives the source equation. Finally $a\Le1+n2^{O(s)}=2^{O(s)}$ as required.
\end{proof}

\subsection*{Few centers and nonzero radicals}

A nonzero radical gives us a subspace to be carried, in place of the commutant used above. We shall group the subspaces into lists twice. At the first comparison we allow one matrix per block of a list. At the second we ask for one matrix for the whole list of blocks. The two comparisons remove different parts of the letters.

% PP Pseudo-Proofs/6_auxiliary/13_synchronization.md#6_auxiliary/13_synchronization::lem::radical
\begin{lemma}\label{lem:sync-radical}
The conclusions of Lemma~\ref{lem:sync-small} hold also for child algebras with nonzero radical.
\end{lemma}
\begin{proof}
At $i$ attach to each child $z$ the two spaces
\begin{equation}\label{eq:radical-lists}
                   L_z=P(i)\rad C_z,\qquad L'_z=L_z V_z .
\end{equation}
They are nonzero and proper by faithfulness and nilpotence. Radical invariance shows that every prescribed map transports them as required.

First consider a list of at most $n$ subspaces at one center under an action with trivial field motion. Take the direct sum in separate copies of $P(i)$. Reject unequal total dimensions and accept two zero sums. For common positive dimension $r$ use row bases $D,D'$ of the sums. With $P_h$ the block permutation the test is
\begin{equation}\label{eq:list-small}
                      B D P_h\diag(S,\ldots,S)=D',\qquad B\in\GL_r(K_i).
\end{equation}
Equal row spaces give each match by projection to the destination block. The direct sum gives the converse. The genuine permutation action commutes with both coefficient algebras. Since the ambient row length and $r$ are at most $np$, the charged dimension is at most $\ell n^2p^2$. For a specified movement first pull back the target indices and entrywise field motion, then use Lemma~\ref{lem:specified-two} to recover a witness.

Write $H=X\times Y$ with the first part and the other two. Put
\begin{equation}\label{eq:small-factors}
       X_i=\{x\in X:i^x=i,\ \gamma_{i,x}=1\},\qquad
       Y_i=\{y\in Y:i^y=i,\ \gamma_{i,y}=1\}.
\end{equation}
These groups commute and conjugate to their counterparts at the moved center. Their product has index at most $(u2^s)^2$ in $H$ by the argument of \eqref{eq:center-index}. The $X_i$-orbits $B$ of children over $i$ form a transitive system of blocks under $H$, and every $x\in X_i$ fixes each such block setwise.

Require simultaneous matches in \eqref{eq:radical-lists} on each $B$ with a fresh semilinear map per block. Test the source generators and the identity to the target. Composition and inversion give fullness exactly on success. On failure form the table on blocks with the required block movement in each entry. A match, an inverse match to the same block and a third match give the rectangle law.

To compute an entry, take a branch $xyt$ with $x\in X_i$, $y\in Y_i$ and $t$ a fixed representative for the product of \eqref{eq:small-factors}. Discard incorrect center movements and pull the destination list and indices back by $t$. The movement of $B$ by $y$ is determined pointwise by the image of just one $z_0\in B$. Indeed every $z\in B$ has the form $z_0^{x'}$ for $x'\in X_i$, giving
\begin{equation*}
                              z^y=(z_0^y)^{x'} .
\end{equation*}
Enumerate the at most $n$ possible images in the required block by $Y_i$-orbit search. Keep the stabilizer coset for each image and use one representative to align the target. There is no field change left from $y$. The remaining problem \eqref{eq:list-small} uses only $X_i$. Each passing $x$ works with every $y$ in the chosen coset, so the answer is a product coset followed by $t$. Combine these answers, solve the table and stop.

On full block success keep the algebras
\begin{equation}\label{eq:small-block}
             C_B=\{a\in\End_{K_i}P(i):L_z a\subseteq L_z\text{ for }z\in B\}.
\end{equation}
They are proper since each $L_z$ is nonzero and proper. The units are exactly the list stabilizers, and all passes are these units followed by one witness conjugating the entire algebra to its destination counterpart. This gives a transitive family of proper algebras with comparison cosets retaining the original center maps.

If the algebras in \eqref{eq:small-block} are semisimple apply Lemma~\ref{lem:sync-small}. Otherwise take the nonzero proper subspaces $P(i)\rad C_B$ and their translates by the identity target witnesses. This time impose a single map for the list of blocks at each center. On failure form the table on centers. After pulling back by $t$, the action of $X_i$ on the blocks and its field action are trivial. The remaining linear list problem uses only $Y_i$, with $x$ unrestricted. Combine the answers as before. On full success we have independent comparisons at the centers with proper list-preserving algebras and conjugating witnesses.

Each table has at most $(un)^2$ entries with at most $(u2^s)^2 n$ list requests per entry. Both retained degrees are at most $3s/4$. Only one failed stage can make requests. Since $u,n\Le s^2 2^{Cs}$, the counts and charged dimensions satisfy the asserted bounds.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/13_synchronization.md#6_auxiliary/13_synchronization::thm::sync
\begin{proposition}\label{prop:synchronization}
For any prescribed absolute lower bound on $C$ we can choose $C$ sufficiently large in Definition~\ref{def:sync-budget} to obtain rejection, a proper containing coset of labels, or a full relaxation retaining the simultaneous scalars. Only a non-full answer can use recursive requests. They are exact two-unit requests with genuine actions, in at most one of the following families.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item For one $2^{Cs}\Le b\Le(uw)^{16/7}$, up to $b^3$ requests on subgroups of $H$ in charged dimension at most $m/b^{1/16}$.
\item At most $2^{O(s)}$ requests on groups on at most $3s/4$ letters, of charged dimension at most $2^{O(s)}\ell p^2$.
\end{enumerate}
All other work takes $2^{O(s)}N^{O(1)}$ deterministic bit operations.
\end{proposition}
\begin{proof}
Use Proposition~\ref{prop:subfield-reduction}. Unless it gives an immediate answer, build the forest of Lemma~\ref{lem:sync-forest} and apply Lemma~\ref{lem:sync-large} until a failure, successful completion, or a root level of size below $R_0$. Only in the last case use Lemmas~\ref{lem:sync-small} and~\ref{lem:sync-radical}. These start with intact child cosets, so we have required no small-root procedure for arbitrary arrows.

At every stage the actual center maps for source and target solutions survive. On a branch continuing to synchronization after subfield reduction, the kernel algebras are $K_i$-algebras and contain every center scalar. Pulling the permutation systems back to words therefore retains all simultaneous scalars. The immediate equal-algebra answer in Proposition~\ref{prop:subfield-reduction} retains them directly. A full relaxation can still include spurious solutions. It gives a proper algebra at each center which can be used to decrease a coefficient algebra.

Level sizes and the number of levels are polynomial in the explicit data. Each successful level stores actual matrices in fresh bases over the same center fields. The extensions in Lemma~\ref{lem:leaf-arrows} have relative degree at most $p$ by \eqref{eq:leaf-decomposition}. Discard the enlarged spaces after extracting witnesses. Thus one polynomial bounds the data passed between levels. The bounds include the work of solving the terminating table.
\end{proof}
\fi

\section{Semisimple comparison}\label{sec:semisimple-comparison}
\ifoutline\else
We can now put the two kinds of endpoint tests together. A single rectangle may already impose a proper algebra at one end. If it does not, the first nonproportional path family imposes one. In either case we shall use just one orbit of endpoints. Finding a restriction there is enough, provided it retains the actual matrices which could have occurred in a solution.

% PP Pseudo-Proofs/6_auxiliary/14_components.md#6_auxiliary/14_components::def::component
\begin{definition}\label{def:charged-comparison}
In Definition~\ref{def:two-systems} let $s\Ge1$ and take $H$ to be a direct product on three disjoint parts of $s$ letters, each with between $s/4$ and $s/2$ letters and a large alternating series, allowing trivial factors. A \emph{charged subspace} $V\Le W$ is stable under right $A$ and left $B$ and satisfies
\begin{equation}\label{eq:component-charge}
           r_h^{-1} V p_h=V,\qquad
              m=\dim_F V\Ge\max\{\dim_F A,\dim_F B\}.
\end{equation}
Compare $x,y\in V$ by \eqref{eq:edge-comparison}. Put
\begin{equation*}
    \Pi_A=\{(h,a p_h):h\in H,\ a\in A^\times\},\qquad
    \Pi_B=\{(h,b r_h):h\in H,\ b\in B^\times\}.
\end{equation*}
A \emph{side restriction} on $A$ gives a subgroup of $\Pi_A$ projecting onto $H$ and a right coset with representative over the identity. These contain the right pairs of every source and target solution respectively. The kernel is $A_1^\times$ for an explicit proper unital subalgebra $A_1<A$ normalized by the subgroup matrices. Give lifts on the generators and the identity target representative. Use the same convention for $B$.
\end{definition}

A side restriction can leave every permutation available. Its strict decrease is in the dimension of a coefficient algebra. This will allow us to go back to an earlier equation on a smaller algebra without having to solve the entire present comparison.

% PP Pseudo-Proofs/6_auxiliary/14_components.md#6_auxiliary/14_components::def::requests
\begin{definition}\label{def:component-requests}
For a comparison on $V$ use at most one of these \emph{families of requests}. All dimensions include the extension degree over $F$. An exact reply is the full projected coset or emptiness.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item One restriction on a known non-full two-unit problem on $H$ over $F$ in dimension at most $m$.
\item For one $t\Ge2$, at most $t^2$ exact comparisons on right translates of stabilizers of index $t$ in $H$. On each further translate of a subgroup of the stabilizer with a large alternating series the entry must reduce to one two-unit problem over $F$ in dimension at most $m/\sqrt t$.
\item For one $b\Ge2^{Cs}$, at most $b^3$ exact two-unit requests on subgroups of $H$ in charged dimension at most $m/b^{1/16}$. We can take the absolute constant $C$ above any prescribed absolute bound.
\item At most $2^{O(s)}$ exact requests on groups on at most $3s/4$ letters in charged dimension at most $2^{O(s)}m$.
\end{enumerate}
\end{definition}

Family \textup{(a)} can use the entire present dimension. We will apply it only after a strict decrease has already taken place. Families \textup{(b)} and \textup{(c)} give probes of kind \textup{(ii)} in Section~\ref{sec:necessary-restrictions-and-exact-answers}, and \textup{(d)} uses fewer letters.

% PP Pseudo-Proofs/6_auxiliary/14_components.md#6_auxiliary/14_components::lem::individual
\begin{lemma}\label{lem:individual-tests}
We can obtain a non-full restriction by family \textup{(a)} or \textup{(b)}, or establish full individual success on all rectangles with witnesses for the source generators and for identity to target.
\end{lemma}
\begin{proof}
Use $V_{ji}=f_j V e_i$ and $x_{ji},y_{ji}$ as in Definition~\ref{def:edge-data}. On each orbit of pairs impose
\begin{equation}\label{eq:individual-tests}
                   x_{ji}a_i p_h=b_j r_h y_{j^h,i^h},
\end{equation}
with fresh units at each pair, and similarly for the source. These units extend by identities in the remaining factors. Composing the actual matrices and inverting them on reversed comparisons proves the rectangle law for the orbit table with its required movements of indices.

Test the identity to the target and the source generators to the source at each pair. Pull back the destination and use Lemma~\ref{lem:specified-two}, treating zero spaces directly. Composition and inversion make these tests equivalent to fullness. On an orbit of size $t$ the dimension is at most $m/t$, since the subspaces sum directly to $V$ and the lifts identify the moved subspaces by \eqref{eq:component-charge}. The proof of Proposition~\ref{prop:fixed-rectangle} applies on $V_{ji}$ itself. All corrections and adjusted lifts preserve the indicated subspaces.

At failure on a singleton orbit use \textup{(a)}, since $H$ has the required series by concatenation. Otherwise request the $t^2$ exact entries by \textup{(b)} and solve the table by Lemma~\ref{lem:same-letters}. Either failure ends the comparison. On full success the nonzero support is invariant and agrees for $x,y$.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/14_components.md#6_auxiliary/14_components::lem::endpoints
\begin{lemma}\label{lem:physical-endpoints}
After full individual success a proper projection of \eqref{eq:edge-algebra} on either endpoint gives the leaf cosets of Definition~\ref{def:leaf-cosets} on the whole rectangle orbit, with that endpoint as center. The word convention applies even when the two projections are treated separately.
\end{lemma}
\begin{proof}
Take products $p_g,r_g$ of the given lifts for a word $g$. At each vertex implement the induced conjugations by semilinear maps $s_{i,g}$ as in the proof of Lemma~\ref{lem:edge-maps}, taking products along words and inverses for reversed steps. This part of the construction is available independently of the projections. The maps of a right pair with matrix $a p_g$ and a left pair with matrix $b r_g$ are $a_i s_{i,g}$ and $b_j s_{j,g}$. For a fixed word the maps on each side are independently arbitrary invertible maps of the required types before imposing \eqref{eq:individual-tests}.

The correspondence respects products. For instance
\begin{equation}\label{eq:physical-product}
      (a_i s_{i,g})(a'_{i^g}s_{i^g,h})
                  =a_i(s_{i,g}a'_{i^g}s_{i,g}^{-1})s_{i,gh}.
\end{equation}
The parenthesis gives the component of $p_g a' p_g^{-1}$ used to collect $a p_g a' p_h$ into a left unit and $p_{gh}$, where $gh$ is concatenation. For an identity word $d$ use $a=p_d^{-1}$ and $b=r_d^{-1}$. The physical identities give vertex maps commuting with all local matrices and hence scalar, the same at every occurrence of each vertex.

The units of the edge algebra are the homogeneous invertible passes at the empty word. They project onto the units of each projected algebra by Lemma~\ref{lem:tuple-units}. An actual comparison conjugates the whole algebra onto its counterpart, including singular elements, by substitution and inverse transport. For a fixed word all passes are left unit multiples of one witness. Thus projected source cosets compose with equality, by composing passes and then using the inverse of a witness. The final identity witness at the destination gives the target coset. Properness is transported throughout the orbit and the scalars just constructed satisfy \eqref{eq:leaf-identity}.
\end{proof}

\subsection*{When there are many incidences at a large block}

A proper projection at a matrix block of rank $p$ costs up to $\ell p^2$ coordinates to describe an unknown map. The individual component from which we obtained that projection can have dimension only $\ell p$. We cannot charge a whole matrix to each such component. In the latter case we shall use the components as small subspaces and first combine several of them.

% PP Pseudo-Proofs/6_auxiliary/14_components.md#6_auxiliary/14_components::lem::proper
\begin{lemma}\label{lem:proper-endpoint}
If one endpoint projection in Lemma~\ref{lem:physical-endpoints} is proper, we can obtain a terminating non-full restriction without recursion or a transitive family of simultaneous leaf cosets retaining every true center map. For $v$ total leaves, rank $p$ and field degree $\ell$, the family satisfies
\begin{equation}\label{eq:endpoint-bounds}
                       \ell p^2\Le m,\qquad \ell p^2\sqrt v\Le 2^{Ds}m,
\end{equation}
for an absolute $D$.
\end{lemma}
\begin{proof}
Use the selected endpoints of the rectangle orbit as $u$ centers with $w$ incidences each. Each corresponding nonzero $V_{ji}$ is a sum of $r\Ge1$ copies of the natural row module on the right or column module on the left. The diagonal matrix units split that module and the other units identify their images over the center field. The multiplicity is constant on the orbit. By directness and \eqref{eq:component-charge},
\begin{equation}\label{eq:endpoint-multiplicity}
                          u w\ell p r\Le m,\qquad u\ell p^2\Le m .
\end{equation}
If $r\Ge p$, use the projected cosets directly, with their common scalars on words. Then $v=uw$ and $\ell p^2 v\Le m$.

Suppose $r<p$. For a right center take $Y_z$ to be the row span of the component $x_{ji}$ in the $r$ natural copies. Its dimension is between one and $r$. This is intrinsically the set of rows killed by every matrix in the right annihilator of $x_{ji}$. Indeed all matrices killing the span are in this annihilator, and a row outside can be separated by such a matrix. For a left center take the common kernel on rows of the $r$ columns. Its codimension lies between one and $r$. It is the sum of the row images of all matrices in the left annihilator, since every matrix with image in the kernel belongs to the annihilator.

Construct the target spaces from $y$. If the actual block maps satisfy $x_{ji}P=R y_{j^h,i^h}$, then $a$ kills $x_{ji}$ on the right exactly when $P^{-1}aP$ kills $y_{j^h,i^h}$ on the right. Thus rows killed by the entire annihilator move by the prescribed semilinear map. On the left, conjugation by $R$ transports the row images of the left annihilator. These intrinsic descriptions avoid any need to align the multiplicity coordinates.

Put $L=wr/p$ and $R_*= \lceil2^{s+1}\max\{1,L\}\rceil$. When $R_*\Le w$ use Lemma~\ref{lem:indexed-cover} at one center stabilizer with $k\Le s^2R_*$ indices per center and at most $2^s w/R_*$ incidences per subset. Otherwise take singletons, $k=w$. At each index take the sum of the $Y_z$ on the right or their intersection on the left. The dimension on the right or codimension on the left is positive and at most
\begin{equation*}
                            2^s w r/R_*\Le p/2,
\end{equation*}
for the cover, and at most $r<p$ for singletons. Every resulting subspace is therefore nonzero and proper.

Compare the aggregate dimensions as colors by Lemma~\ref{lem:same-letters} and return on a non-full answer. Otherwise all dimensions agree by transitivity. Subspace comparison with prescribed field motion gives cosets for the proper $K_i$-algebras of preserving maps. Obtain witnesses by completing bases. They conjugate the full preserving algebras, and the cosets contain every required map and the simultaneous scalars. Now $v=uk$, with $k\Le s^2R_*$ also for singletons. Hence
\begin{equation*}
          \ell p^2 v\Le s^2 2^{s+2}u\ell p^2\max\{1,L\}
                          \Le s^2 2^{s+2}m .
\end{equation*}
The last inequality is the maximum of the two bounds in \eqref{eq:endpoint-multiplicity}. Since $\sqrt v\Le v$, this proves \eqref{eq:endpoint-bounds}.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/14_components.md#6_auxiliary/14_components::lem::full
\begin{lemma}\label{lem:full-endpoints}
If individual comparisons are full and both projections on each nonzero rectangle are onto, we can resolve the comparison, return a non-full restriction using at most family \textup{(a)} or \textup{(b)}, or supply leaf cosets with $\ell p^2\sqrt v\Le m$ as in Lemma~\ref{lem:proper-endpoint}.
\end{lemma}
\begin{proof}
Apply Proposition~\ref{prop:path-comparison}. The injection used for \eqref{eq:edge-budget} lands in $V_{ji}$ by coefficient stability, so the charge $m$ applies in \eqref{eq:path-size}. Handle certification, rejection and a non-full marked-set comparison directly. For a path table test fullness. On failure request a single non-full restriction if $t=1$, using the series of $H$, or the exact orbit entries if $t\Ge2$. Return the resulting restriction.

On full success take the first endpoints as centers and the $v=t$ ordered pairs as leaves. Their projected homogeneous algebras are proper by Lemma~\ref{lem:path-pair}. Keep maps for actual words, including the fixed final transfer. The coset and conjugation laws hold on words, and the simultaneous scalars in Lemma~\ref{lem:physical-endpoints} satisfy \eqref{eq:option-identity}. Thus Definition~\ref{def:leaf-cosets} applies. Each genuine comparison supplies the same first map at every occurrence of a vertex, even when paths have repeated intermediate vertices or the two endpoints belong to the same coefficient algebra.
\end{proof}

\subsection*{Returning to the original matrices}

% PP Pseudo-Proofs/6_auxiliary/14_components.md#6_auxiliary/14_components::lem::return
\begin{lemma}\label{lem:return-matrices}
A full relaxation on the selected vertex orbit retaining the simultaneous scalars for identity words gives a side restriction containing all corresponding physical pairs.
\end{lemma}
\begin{proof}
On the right, allow all maps of the required field types off the selected orbit. At the empty word the kernel is $A_1^\times$, where $A_1$ has the returned blocks on the orbit and is unchanged elsewhere. Admit $(h,a p_g)$, for $g$ a word of permutation $h$, when $a_i s_{i,g}$ belongs to the retained source system at every vertex.

Replace $g$ by $dg$ for an identity word $d$. The same physical matrix now has coefficient $a p_d^{-1}$, since
\begin{equation*}
                 (1,p_d^{-1}p_d)(h,a p_g)
                       =(h,(a p_d^{-1})p_{dg})=(h,a p_g).
\end{equation*}
By \eqref{eq:physical-product} this precedes the vertex maps by exactly the retained simultaneous scalars over $d$. The inverse word gives the converse. This proves independence of the word up to free cancellation, also for the target by the right coset property.

Products and inverses thus give a subgroup of physical pairs. It maps onto $H$ since all allowed types are independently realizable over a fixed word. Its matrices normalize $A_1$ by conjugation of the retained algebras. Reading the kernel at the empty word gives exactly $A_1^\times$. A strict dimension decrease at even one block gives $A_1<A$, whether or not the units span the algebra. Recover generator lifts by removing $s_{i,g}$ on the right and using the linear block coordinates. Recover the target representative over the identity likewise. True pairs survive because their vertex maps do. On the left use $b r_g$ with the same product law.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/14_components.md#6_auxiliary/14_components::thm::component
\begin{proposition}\label{prop:semisimple-comparison}
A comparison of Definition~\ref{def:charged-comparison} gives a restriction on the permutation labels or a side restriction. The recursive work belongs to at most one family in Definition~\ref{def:component-requests} and occurs only on returning a non-full permutation restriction. The remaining deterministic cost is $2^{O(s)}N^{O(1)}$ bit operations.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:individual-tests}. Empty support gives full success once the individual tests pass. Otherwise use Lemma~\ref{lem:proper-endpoint} or~\ref{lem:full-endpoints}. Unless the calculation terminates there, we have a single transitive family with $v$ leaves satisfying \eqref{eq:endpoint-bounds} and no request has occurred.

Take $v=uw$ before pairing and $D_0=D$ in \eqref{eq:sync-budget}. The endpoint estimate was obtained before choosing the threshold. Proposition~\ref{prop:synchronization} and \eqref{eq:final-probe} therefore give family \textup{(c)} directly at a failed large level. In the remaining alternative we have at most $3s/4$ letters and charged dimension at most $2^{O(s)}\ell p^2\Le2^{O(s)}m$, as in \textup{(d)}. A full relaxation gives Lemma~\ref{lem:return-matrices} without requests. The local estimates include all specified tests, decompositions, table operations and recovery of the matrices.
\end{proof}

What we have gained is the ability to keep the same unknowns through a change of space. A relaxation at a shared endpoint has come back as a condition on an actual matrix in the starting algebra. In the next chapter we use this property when a comparison has already succeeded modulo an ideal and the same matrices must satisfy one more congruence.
\fi
\chapter{Radical lifting and the single-exponential bound}\label{ch:radical-lifting}
\ifoutline\else
Agreement on the simple matrix blocks can leave part of a change of coordinates undetermined. We recover that part one radical layer at a time. This completes the restriction procedure and gives an exact subspace algorithm with single-exponential cost in the number of letters. We then return to the span of a batch. Substituting the new cost at this one point removes the logarithm multiplying the degree in Theorem~\ref{thm:first-fpt}.
\fi

\section{One radical layer}\label{sec:one-radical-layer}
\ifoutline\else
Consider again the algebra of upper triangular matrices in \eqref{eq:triangular}, and write $E=E_{12}$. The two links of \eqref{eq:triangular-series} see the diagonal entries. They cannot distinguish $1$ and $1+cE$, although these units give different images of $(1,0)$ when $c\ne0$. Figure~\ref{fig:triangular} left a dashed arrow between the two images. We have now reached the point of deciding which such arrows are available.

There is another feature of this example worth noticing. For any $t\in F$ we can embed the diagonal algebra by the assignment
\begin{equation}\label{eq:diagonal-copies}
   (a,b)\longmapsto
    (1-tE)\begin{pmatrix}a&0\\0&b\end{pmatrix}(1+tE)
           =\begin{pmatrix}a&t(a-b)\\0&b\end{pmatrix}.
\end{equation}
All these embeddings agree modulo $F E$, yet the choices $t=0$ and $t=1$ can differ on the very entry we want to compare. We will keep two embeddings of a common residue algebra throughout a lifting calculation. Only the residue of the final equation will identify the two unknown units.

% PP Pseudo-Proofs/6_auxiliary/15_layers.md#6_auxiliary/15_layers::def::layer
\begin{definition}\label{def:radical-layer}
In a spanning history of Definition~\ref{def:history} denote the identity of $M$ by $1$ and the two kernel image algebras by $A,B$. Record a lift above $H=X\times Y$ by its label and images $(p,q)$. The product and action are
\begin{equation}\label{eq:layer-action}
               (p,q)(p',q')=(pp',q'q),\qquad z\longmapsto q z p .
\end{equation}
The identity-label images are $A^\times\times B^\times$ by Lemma~\ref{lem:history-kernels}. We seek $qp=u$ for a given $u\in M^\times$.

Let $J=\rad M$, $W=M/J$, and use bars for residues in $W$. At the \emph{layer} $J^i/J^{i+1}$, $i\Ge1$, suppose every label passes modulo $J^i$. Align the target to $u\equiv1\bmod J^i$. Let $\Gamma$ be the subgroup of lifts satisfying $qp\equiv1\bmod J^i$ and put
\begin{equation}\label{eq:layer-residue}
    \cR=\{(a,b)\in A\times B:a-b\in J^i\},\qquad
                  C=\{\bar a:(a,b)\in\cR\}\Le W .
\end{equation}
\end{definition}

The reversed product in \eqref{eq:layer-action} gives $q'(q z p)p'=(q'q)z(pp')$. We will write a kernel lift as $(a,b^{-1})$. This makes its action on the identity agree with the congruence in \eqref{eq:layer-residue} and lets us use the ordinary product in the tuple algebra $\cR$.

% PP Pseudo-Proofs/6_auxiliary/15_layers.md#6_auxiliary/15_layers::lem::align
\begin{lemma}\label{lem:layer-alignment}
A specified label can be tested modulo $J^k$ for any $k\Ge1$ with witnesses in polynomial time. We can align the target, find generator lifts in $\Gamma$ and realize every first kernel residue in $C^\times$. Conjugation by the first residue of each lift in $\Gamma$ normalizes $C$.
\end{lemma}
\begin{proof}
Use words to choose independent lifts with images $p_*,q_*$. Preceding them by $(a,b^{-1})$ gives the condition
\begin{equation}\label{eq:layer-specified}
          b^{-1}a\equiv q_*^{-1}u p_*^{-1}\pmod{J^k},
                         \qquad a\in A^\times,\quad b\in B^\times .
\end{equation}
Use the regular space of $M/J^k$ with commuting right and left multiplication by the images of $A,B$. Apply Lemma~\ref{lem:specified-two} at the identity label to the vector $1$. Lift the resulting units to $A,B$ and then to the original matrices by Lemmas~\ref{lem:tuple-units} and~\ref{lem:history-kernels}.

Take a successful identity-label lift modulo $J^i$, with images $p_*,q_*$. Factor each old lift as a new lift followed by this one. The new target $q_*^{-1}u p_*^{-1}$ is one modulo $J^i$. Compose with the inverse pass to get full source success from full target success. Apply \eqref{eq:layer-specified} to the generators with target one to get lifts in $\Gamma$.

The kernel images in $\Gamma$ are precisely $(a,b^{-1})$ for $(a,b)\in\cR^\times$ by inverse closure of the finite tuple algebra. The first residue map onto $C$ is surjective on units by Lemma~\ref{lem:tuple-units}. Conjugating by a lift with images $p,q$ acts on the tuple algebra by
\begin{equation*}
                        (a,b)\longmapsto (p^{-1}a p,q b q^{-1}).
\end{equation*}
Each entry stays in its own algebra and the congruence is preserved since $q\equiv p^{-1}\bmod J^i$. This proves the normalization assertion.
\end{proof}

\subsection*{A quotient retaining two copies of the residues}

The layer $J^i/J^{i+1}$ alone does not contain the identity, the vector we want to transport. We keep just enough of the algebra above it to remember the common residue. We will also divide out those differences which are already attainable by corrections of residue one.

% PP Pseudo-Proofs/6_auxiliary/15_layers.md#6_auxiliary/15_layers::lem::quotient
\begin{lemma}\label{lem:two-embeddings}
There is a computable algebra $U_i$ with two unital embeddings of $C$ and a homomorphism $\pi:U_i\to C$ left inverse to both. It satisfies
\begin{equation}\label{eq:layer-size}
       \dim_F C\Le\dim_F U_i\Le\dim_F C+\dim_F(J^i/J^{i+1})\Le\dim_F M .
\end{equation}
It carries a linear action $T_g$ of $\Gamma$. A kernel lift of first residue $c$ acts by $z\mapsto c^{-1} z c$ using the left and right embeddings respectively. For $x=[1]$, $y=[u]$ we have $\pi(x)=\pi(y)=1$. The equation $xT_g=y$ is equivalent to the congruence $qp\equiv u\bmod J^{i+1}$ after a computable kernel correction of first residue one.
\end{lemma}
\begin{proof}
In $R=M/J^{i+1}$ put $I=J^i/J^{i+1}$ and $J_*=J/J^{i+1}$. Then $I J_*=J_* I=0$. Write $A_*,B_*$ for the coefficient images in $R$. Take $N_i$ to be the preimage in $R$ of the intersection of their images in $R/I$. Put $A_N=A_*\cap N_i$, $B_N=B_*\cap N_i$. Thus
\begin{align}
            N_i&=A_N+I=B_N+I,\label{eq:layer-preimage}\\
            K_i&=(A_N\cap J_*)+(B_N\cap J_*),\qquad U_i=N_i/K_i .
                        \label{eq:layer-quotient}
\end{align}
Indeed every element of $N_i$ agrees modulo $I$ with elements of both coefficient images, necessarily in $N_i$. Each summand of $K_i$ is an ideal of $N_i$. For $a\in A_N\cap J_*$ and $n=a'+v\in A_N+I$, the products $an,na$ are $aa',a'a$ since $v\in I$. For the other summand use the second expression in \eqref{eq:layer-preimage}.

The image of $N_i$ in $W$ equals $C$ by \eqref{eq:layer-residue}. Its reduction induces $\pi$ with kernel the image of $I$, since every zero-residue element of $A_N$ disappears in \eqref{eq:layer-quotient}. The images of $A_N,B_N$ both map isomorphically onto $C$. Use $B_N$ on the left and $A_N$ on the right. These copies may differ, as the embeddings in \eqref{eq:diagonal-copies} illustrate. The actions commute by associativity. Since $\dim C\Le\dim W$ and $I$ is a layer of $J$, this proves \eqref{eq:layer-size}.

For $g$ with images $p,q$ set
\begin{equation}\label{eq:layer-map}
                [z]T_g=[q z p],\qquad
                \pi([z]T_g)=\bar p^{-1}\pi([z])\bar p .
\end{equation}
Modulo $I$ the first map is conjugation by $p$, which preserves the intersection since $p\equiv q^{-1}$ there. On $A_N\cap J_*$ we can replace $q$ by $p^{-1}$ using annihilation by $I$, and on $B_N\cap J_*$ replace $p$ by $q^{-1}$. Thus both summands of $K_i$ are preserved. Inverse lifts give equality. The pair law gives a right action. We also have
\begin{equation*}
                   q b z a p=(q b q^{-1})(q z p)(p^{-1}a p).
\end{equation*}
This shows that the same conjugation by $\bar p$ acts on both coefficients. For a kernel lift this gives the asserted action by its common residue in the two embeddings.

\subsection*{Recovering the correction}

The elements $1,u$ lie in $N_i$ since $u\equiv1\bmod J^i$. Suppose $xT_g=y$. In $R$ this means $u-qp\in I\cap K_i$. Use linear equations to write $u-qp=a_0-b_0$ with $a_0\in A_N\cap J_*$ and $b_0\in B_N\cap J_*$. Lift these elements to $A,B$. Their residues vanish and they agree modulo $J^i$, so $(1+a_0,1+b_0)$ lifts to a unit of $\cR$ of first residue one. Append the corresponding kernel pair on the right. We claim that in $R$ the new product is
\begin{equation}\label{eq:layer-correct}
                         (1+b_0)^{-1}qp(1+a_0)=u .
\end{equation}
Indeed put $\delta=qp-1$ and $\eta=a_0-b_0$, both in $I$. Then
\begin{equation*}
                 qp(1+a_0)=1+\delta+a_0=(1+b_0)(1+\delta+\eta),
\end{equation*}
by $I J_*=J_* I=0$. This proves \eqref{eq:layer-correct} without assuming that either $a_0$ or $b_0$ separately lies in $I$. Conversely a kernel lift of first residue one acts trivially on $U_i$. Thus a solution after such a correction satisfies $xT_g=y$ already. The same argument holds for source comparisons.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/15_layers.md#6_auxiliary/15_layers::def::current
\begin{definition}\label{def:current-subgroup}
A \emph{current subgroup} $\Gamma_0\Le\Gamma$ projects onto $H$, with stored generator lifts. It contains all source solutions at the new layer and all solutions there to the current target. Its kernel consists of exactly the kernel lifts of $\Gamma$ whose first residue belongs to $C_0^\times$, for a unital $C_0\Le C$ normalized by the first residues of $\Gamma_0$. Start with $\Gamma_0=\Gamma$, $C_0=C$.
\end{definition}

This definition deliberately retains all kernel lifts of first residue one. Consequently the equivalence in Lemma~\ref{lem:two-embeddings} remains valid inside each current subgroup. If the current coefficient algebra has a radical of its own, we can already obtain a strict condition on the original two sides.

% PP Pseudo-Proofs/6_auxiliary/15_layers.md#6_auxiliary/15_layers::lem::ideal
\begin{lemma}\label{lem:ideal-cut}
If $N_0=\rad C_0\ne0$, then the left ideal $D=W N_0$ of $W$ is not two-sided. Consider the algebra
\begin{equation}\label{eq:ideal-cut}
                     L=\{z\in M:D\bar z\subseteq D\}.
\end{equation}
It is proper and unital. Every unit of $M$ whose residue normalizes $C_0$ belongs to $L^\times$.
\end{lemma}
\begin{proof}
If $D$ were two-sided it would be a sum of full factors in the semisimple algebra $W$. Let $e$ be its central identity. Then $eN_0=N_0$ since $N_0\subseteq D$. The left ideal $D N_0$ would contain $N_0$, hence $W N_0=D$. Conversely $D N_0\subseteq D$ by $N_0\subseteq D$ and the left ideal property. Iterating $D N_0=D$ contradicts nilpotence since $D\ne0$. Thus some right multiplication fails to preserve $D$. This proves properness in \eqref{eq:ideal-cut}. Every normalizing residue $t$ satisfies $D t=W t(t^{-1}N_0 t)=W N_0$ by invariance of the radical, and the same holds for its inverse.
\end{proof}

\subsection*{Representing the layer without charging the ambient matrix algebra}

It remains to place both embeddings in a single matrix comparison. The action $z\mapsto c^{-1}zc$ on $U_i$ loses information about $c$. For example, every nonzero base-field scalar acts trivially. We keep a separate copy of $W$ on which that coefficient can be read by evaluation at $1$. A tensor product then connects the two actions.

% PP Pseudo-Proofs/6_auxiliary/15_layers.md#6_auxiliary/15_layers::lem::realize
\begin{lemma}\label{lem:layer-matrices}
Suppose $C,C_0$ are semisimple. In an explicit matrix algebra of polynomial dimension there are a faithful representation $c\mapsto R_c$ of $C$, a linear injection $\lambda$ of $U_i$ and a representation $\cS$ of $\Gamma$ satisfying
\begin{equation}\label{eq:layer-matrices}
        R_b\lambda(z)R_a=\lambda(b z a),\qquad
        \cS_g^{-1}\lambda(z)\cS_g=\lambda(zT_g).
\end{equation}
For a chosen $g\in\Gamma_0$ above $h$ put $S_h=\cS_g$, taking $S_1=1$. The next congruence for label $h$ is equivalent to
\begin{equation}\label{eq:layer-system}
                  \lambda(x)R_a S_h=R_b S_h\lambda(y),
                                      \qquad a,b\in C_0^\times .
\end{equation}
This equation forces $a=b$. Under the group hypothesis of Definition~\ref{def:charged-comparison} we can apply Proposition~\ref{prop:semisimple-comparison} with charged dimension exactly $\dim_F U_i$.
\end{lemma}
\begin{proof}
Take $P=W$ as a right $C$-module and $Q=W\otimes_C U_i$, balanced using the left embedding of Lemma~\ref{lem:two-embeddings}. Use the other embedding on the right of $U_i$. On $P\oplus Q$ let $R_c$ act on both summands by right multiplication. It is faithful on $P$. Define $\lambda(z)$ by
\begin{equation*}
                      l\longmapsto l\otimes z\quad(P\to Q),
                        \qquad \lambda(z)|_Q=0 .
\end{equation*}
The inclusion $C\subseteq W$ has a right $C$-linear retraction by semisimplicity. Split by primitive central idempotents and identify diagonal copies by matrix units. A submodule uses the same subspace in every copy, so one basis completion gives a complement throughout the block. Tensor the retraction with the identity. It takes $1\otimes z$ to $z$ under $C\otimes_C U_i\simeq U_i$. This proves injectivity. The first identity in \eqref{eq:layer-matrices} on $l$ reads
\begin{equation*}
                   l b\otimes z a=l\otimes b z a .
\end{equation*}
The balancing uses the left copy of $C$ and the last multiplication the right copy.

For $g$ with images $p,q$ define $\cS_g$ on the two summands by
\begin{equation}\label{eq:layer-representation}
             l\longmapsto l\bar p,\qquad
             l\otimes z\longmapsto l\bar p\otimes(zT_g).
\end{equation}
Since $(lc)\bar p=(l\bar p)(\bar p^{-1}c\bar p)$, the conjugation agrees with that on the left coefficients of $U_i$ in \eqref{eq:layer-map}. Thus the map respects balancing. The pair law gives a representation. Applying the inverse on $P$, then $\lambda(z)$, then the action on $Q$ proves the second identity of \eqref{eq:layer-matrices}. On both summands we get
\begin{equation}\label{eq:layer-normalize}
                    \cS_g^{-1} R_c \cS_g=R_{\bar p^{-1}c\bar p}.
\end{equation}
For a kernel lift of first residue $c$, the second formula of \eqref{eq:layer-representation} gives $lc\otimes(c^{-1}z c)=l\otimes z c$. Thus it acts by $R_c$ on both summands. The whole system above $h$ in $\Gamma_0$ is precisely $R_{C_0^\times}S_h$. It normalizes $R_{C_0}$ and has its discrepancies in the unit group of that algebra.

By injectivity and \eqref{eq:layer-matrices} the matrix comparison \eqref{eq:layer-system} says $(b^{-1}x a)T_g=y$. Applying $\pi$ gives
\begin{equation*}
                          \bar p^{-1}b^{-1}a\bar p=1,
\end{equation*}
since $\pi(x)=\pi(y)=1$. Thus $a=b$. By Lemma~\ref{lem:layer-alignment} a common $a$ is realized by a kernel lift through $\cR$, which belongs to $\Gamma_0$ by Definition~\ref{def:current-subgroup}. The correction of first residue one in Lemma~\ref{lem:two-embeddings} completes the congruence inside that subgroup. Conversely an actual solution there is a kernel lift followed by the chosen lift over $h$, so it gives the same matrix on both sides of \eqref{eq:layer-system}. This works also with target $x$.

The space $\lambda(U_i)$ is stable under the two coefficients and the system conjugations by \eqref{eq:layer-matrices}. Its dimension is at least $\dim C\Ge\dim C_0$ by \eqref{eq:layer-size}. Hence it satisfies \eqref{eq:component-charge}. The ambient space and operators are polynomial local data, obtained by quotienting the ordinary tensor product over $F$ by the span of the balancing relations. Only $\lambda(U_i)$ enters the dimension of the requests.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/15_layers.md#6_auxiliary/15_layers::thm::layer
\begin{proposition}\label{prop:lift-layer}
Assume the group hypothesis of Definition~\ref{def:charged-comparison}. From full success modulo $J^i$ we can establish full success modulo $J^{i+1}$, give a necessary common cut to a strictly smaller algebra, or return a non-full permutation restriction. Only the last outcome can use requests, in one family of Definition~\ref{def:component-requests} with budget $\dim_F U_i\Le\dim_F M$. Outside the component comparisons and the handling of a returned cut the work is polynomial.
\end{proposition}
\begin{proof}
Align by Lemma~\ref{lem:layer-alignment} and start with $\Gamma_0=\Gamma$, $C_0=C$. If $\rad C_0\ne0$, take $L$ of Lemma~\ref{lem:ideal-cut}. For every current lift both $p,q$ belong to $L^\times$ since their residues are inverses and normalize $C_0$. This gives the common cut, with translations specified below. Otherwise use Lemma~\ref{lem:layer-matrices}. Here the initial $C$ is semisimple by the first radical test. Apply Proposition~\ref{prop:semisimple-comparison}. A non-full permutation restriction applies to the new congruence by Lemma~\ref{lem:two-embeddings}, and full success proves that congruence for every label.

Suppose we obtain a side restriction with subgroup $G_1$, kernel $R_{C_1^\times}$ for $C_1<C_0$ and target coset $G_1(1,R_{c_*})$. Here we identify every subalgebra of the represented coefficient algebra with its preimage by the faithful representation. The same matrix occurs on both sides of every solution of \eqref{eq:layer-system}. Thus a restriction on either side applies to this one matrix. Take
\begin{equation}\label{eq:layer-refine}
             \Gamma_1=\{g\in\Gamma_0:(h,\cS_g)\in G_1
                                       \text{ for the label }h\text{ of }g\}.
\end{equation}
The description of the entire system above each label shows that $\Gamma_1$ projects onto $H$. Its kernel consists exactly of the old kernel lifts with first residue in $C_1^\times$ by faithfulness, and \eqref{eq:layer-normalize} gives normalization of $C_1$.

For the supplied generator lifts and target representative remove the stored lift of the same label on the right. Read the residual coefficient by evaluating on $1\in W$ and lift it through $\cR$. In particular choose $g_*$ over the identity representing $R_{c_*}$, with images $p_*,q_*$. Replace $u$ by
\begin{equation}\label{eq:layer-update}
                         q_*^{-1}u p_*^{-1}\equiv1\pmod{J^i}.
\end{equation}
Its class is $yT_{g_*^{-1}}$. Each preceding source solution belongs to \eqref{eq:layer-refine} and every target solution belongs to $\Gamma_1 g_*$. Multiplying the latter on the right by $g_*^{-1}$ gives image product $q_*^{-1}qp p_*^{-1}$ and thus the new target in \eqref{eq:layer-update}. Appending $g_*$ recovers the old solution. We have restored Definition~\ref{def:current-subgroup} with $C_1$ in place of $C_0$, retaining all first-residue-one corrections. Iterate. The strict algebra decrease works even if the unit groups coincide.

Store the product of the identity-label changes, in the order taking current solutions back to the original coordinates. If its images are $v,w$, then the original images are $pv,wq$ by \eqref{eq:layer-action}. The cut obtained from \eqref{eq:ideal-cut} consequently has the form required by Lemma~\ref{lem:history-cut}, namely
\begin{equation}\label{eq:layer-cut}
                    p_{\rm old}\in L^\times v,\qquad
                    q_{\rm old}\in w L^\times.
\end{equation}
If all tests pass, we can realign for the next layer in the original history. There are at most $\dim C$ strict decreases of the coefficient algebra in a layer, with actual matrices and freshly computed bases.
\end{proof}
\fi

\section{A normalized restriction}\label{sec:a-normalized-restriction}
\ifoutline\else
We have described how to pass from one congruence to the next. We still need to start the process. In the residue algebra the two corrections can initially be chosen independently over a fixed label. As we restrict them, each may come to depend on both factors of the label. This is why the two systems of Definition~\ref{def:two-systems} were allowed to depend on the same permutation.

% PP Pseudo-Proofs/6_auxiliary/16_restriction.md#6_auxiliary/16_restriction::lem::residue
\begin{lemma}\label{lem:first-congruence}
For a spanning history on $H=X\times Y$ with the three-part presentation of Definition~\ref{def:charged-comparison}, we can certify full success for $qp=u$ modulo $J=\rad M$, impose a necessary strict common cut, or give a non-full permutation restriction. Only the last case can request one family with budget $\dim_F W$ for $W=M/J$.
\end{lemma}
\begin{proof}
Begin with $D_A=\bar A$, $D_B=\bar B$ for the kernel image algebras of Definition~\ref{def:radical-layer}. Use $P=\bar p$ and $R=\bar q^{-1}$, so that both systems multiply in ordinary order by \eqref{eq:layer-action}. For a fixed label the matrices vary independently in their left coefficient unit cosets by Lemmas~\ref{lem:history-kernels} and~\ref{lem:tuple-units}. On each side evaluate the generators of $H$ initially by ignoring the unused factor. The equation is $P=R\bar u$.

Maintain possibly smaller coefficient algebras $D_A,D_B$ normalized by the respective systems, with two translating units $v_A,v_B$ of $W$, initially one. The current matrices represent
\begin{equation}\label{eq:residue-translation}
         \bar p=P v_A,\qquad \bar q^{-1}=R v_B,\qquad
               P=R z,\qquad z=v_B\bar u v_A^{-1}.
\end{equation}
Each current matrix must translate to an allowed one. Keep all original congruence solutions.

If both algebras are semisimple, apply Proposition~\ref{prop:semisimple-comparison} with space $W$, source $1$ and target $z$. Both algebra dimensions are at most $\dim_F W$. A non-full permutation result terminates. Full success establishes the original congruence by \eqref{eq:residue-translation}. In these two cases we are done. If instead we get a side restriction on the right with target representative $d$ over the identity, use its source subgroup and replace $v_A$ by $d v_A$. Indeed the preceding matrix was the new one times $d$. On the left use $d v_B$ in the same order, since $R$ records the inverse residue. This retains all solutions by the definition of a side restriction. Repeat with strictly smaller $\dim D_A+\dim D_B$.

If a current algebra has nonzero radical $N_0$, the proof of Lemma~\ref{lem:ideal-cut} makes the right stabilizer algebra $E$ of $W N_0$ in $W$ proper. The current matrix on that side is a unit of $E$ by normalization. For solutions, \eqref{eq:residue-translation} gives respectively
\begin{align}
       P\in E^\times&\ \Longrightarrow\
               \bar p\in E^\times v_A,\qquad
               \bar q\in v_B^{-1}z E^\times,\label{eq:cut-right}\\
       R\in E^\times&\ \Longrightarrow\
               \bar p\in E^\times z v_A,\qquad
               \bar q\in v_B^{-1} E^\times .\label{eq:cut-left}
\end{align}
For \eqref{eq:cut-right} use $R^{-1}=zP^{-1}$, and for \eqref{eq:cut-left} use $P=Rz$. In both cases take the preimage of $E$ in $M$ and lift the two translating units by Lemma~\ref{lem:tuple-units}. For units the resulting coset conditions are equivalent to the displayed ones by inverse closure. They give \eqref{eq:history-cut} in a common proper algebra.
\end{proof}

\subsection*{Two partitions of the same letters}

% PP Pseudo-Proofs/6_auxiliary/16_restriction.md#6_auxiliary/16_restriction::thm::restrict
\begin{proposition}\label{prop:normalized-restriction}
For a group normalized with $\delta=1/12$, a two-unit problem in dimension $m$ admits a restriction using at most one family of Definition~\ref{def:component-requests}, only on a non-full answer. In family \textup{(a)} the dimension is strictly less than $m$. Family \textup{(d)} also allows one terminating restriction for a known non-full problem on at most $2s/3$ letters in dimension $m$. Other work takes $2^{O(s)}N^{O(1)}$ deterministic bit operations.
\end{proposition}
\begin{proof}
Settle dimension zero or a trivial group directly. In the remaining case group the normalized factors and fixed letters into three parts as in the proof of Proposition~\ref{prop:normalization}. Each part has a large alternating series by concatenation. Use this partition for every component comparison. Independently use Proposition~\ref{prop:strict-split} to choose two sides for the spanning history. A failed projection ends with at most one restriction on fewer letters. Otherwise $\dim M\Le\dim M_0<m$ by \eqref{eq:strict-split}. Generator lifts and required lifts of kernel units are available without generators of the unit groups. The two partitions need not refine each other. For a generator of a three-part factor express it in the generators of $H$ and evaluate both current systems on that same word.

Start with Lemma~\ref{lem:first-congruence}. On full success modulo $J$ use Proposition~\ref{prop:lift-layer} from $J^i$ to $J^{i+1}$ whenever $J^i\ne0$. At each stage use the full preceding congruence in the current history and align by Lemma~\ref{lem:layer-alignment}. The charge in a layer satisfies
\begin{equation}\label{eq:strict-layer}
           \dim_F C_0\Le\dim_F C\Le\dim_F U_i\Le\dim_F M<m .
\end{equation}
The residue charge is at most $\dim_F M$ as well. A non-full permutation restriction is necessary for every exact solution. Return it immediately.

For a common cut use Lemma~\ref{lem:history-cut} in the coordinates of the current history. The procedures have already accounted for the translations. In the notation of \eqref{eq:layer-cut}, conditions $p\in E^\times a$ and $q\in b E^\times$ give translating units $a v,w b$ in the old coordinates. Restore the spans by Proposition~\ref{prop:spanning-history} and on success restart with the residue of the strictly smaller history.

In the absence of a cut, nilpotence gives $J^i=0$ after at most $\dim_F M+1$ steps, since equality of consecutive powers would persist. Full success then means exact success for every label. In advancing from one power to the next, full success means existence of lifts for each permutation. It need not give a description of all those lifts. Discard the temporary systems and recover the whole source kernel and generator lifts of the successful congruence in the original history. Only a common cut changes the history itself.

There are at most $m$ strict history decreases. Between them there are at most $2m$ residue coefficient decreases and at most $m$ decreases of the current kernel algebra in each layer. Every component comparison has the strict dimension saving of \eqref{eq:strict-layer}. Projections and comparisons request recursion only upon terminating failure. Hence one family suffices, including the stated strict decrease in \textup{(a)}.

Keep the original vector space for the histories. Use fresh bases in every subalgebra and actual matrices for accumulated products. Construct quotient and tensor spaces anew at each layer from data of dimension at most $m$, using Proposition~\ref{prop:algebra-cost} and Lemma~\ref{lem:fresh-field}. Compress permutation generators and evaluate their lifts by words. Projective discrepancies are absorbed by the units. Each ordinary request carries two vectors, lift matrices and at most the square of its dimension in basis matrices per algebra. For orbit requests the conversions of Propositions~\ref{prop:fixed-rectangle} and~\ref{prop:path-comparison} give the same format upon normalization. Resolve zero-dimensional entries locally. In positive dimension the extension degree is bounded by the charged dimension. The local cost follows, with compressed cosets for all replies.
\end{proof}
\fi

\section{The exact transporter}\label{sec:the-exact-transporter}
\ifoutline\else
The preceding construction began with a restriction and could end with another restriction. To obtain an exact answer we now use the recursion proved in Chapter~\ref{ch:restrictions}. In particular, all individual comparisons on a failed orbit must be solved exactly. A proper containing coset for each entry would give no assurance that the table of these cosets was compatible.

% PP Pseudo-Proofs/6_auxiliary/18_algorithm.md#6_auxiliary/18_algorithm::thm::vectors
\begin{theorem}\label{thm:two-units}
Let $H\Le S_s$ act projectively on an explicit finite-dimensional space over a finite field $F$, with generator lifts commuting with two elementwise commuting unital algebras $A,B$. For $x,y$ consider
\begin{equation*}
               \{h\in H:x\rho(h)ab=y
                       \text{ for some }a\in A^\times,\ b\in B^\times\}.
\end{equation*}
We can compute this entire set as the empty set or a right coset in deterministic bit time $2^{O(s)}N^{O(1)}$, with the characteristic included by value. For a specified successful label with a chosen lift the correcting units are recoverable in polynomial time.
\end{theorem}
\begin{proof}
Check the alternatives of Section~\ref{sec:necessary-restrictions-and-exact-answers} for Proposition~\ref{prop:normalized-restriction}. Family \textup{(a)} uses the same normalized group in strictly smaller dimension and ends the present restriction. A failed orbit of size $t\Ge2$ in \textup{(b)} gives at most $t^2$ translated comparisons. Each has answer empty or a coset by the comparison laws. On every normalized translate the conversion of Proposition~\ref{prop:fixed-rectangle} or~\ref{prop:path-comparison} gives dimension at most $m/\sqrt t$ over $F$. Put $b=t$. Then
\begin{equation*}
                         t^2\Le b^3,\qquad
                         m/\sqrt t\Le m/b^{1/16} .
\end{equation*}
The conversion needs the alternating series only after normalization. Indeed an arbitrary pair stabilizer need not have such a series. The cost of enumerating normalized translates was included in \eqref{eq:normal-index}. Family \textup{(c)} already has the required probe bound by \eqref{eq:final-probe}.

In \textup{(d)} the degree is at most $3s/4$, including the terminating side request with at most $2s/3$ letters. The count and dimension growth are at most $2^{cs}$ for a sufficiently large absolute $c$. The local cost and representation bounds were proved in Proposition~\ref{prop:normalized-restriction}. Thus Proposition~\ref{prop:restriction-recursion} applies and gives \eqref{eq:restriction-time}. Use a word for a returned label to evaluate a lift and apply Lemma~\ref{lem:specified-two}. If that lift is multiplied by a scalar, divide the first unit by the same scalar.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/18_algorithm.md#6_auxiliary/18_algorithm::lem::span
\begin{proposition}\label{prop:sharp-span}
One deterministic algorithm solves the single-subspace problem of Definition~\ref{def:subspace-task} on $t$ letters with no external requests at a bit cost of
\begin{equation}\label{eq:sharp-span}
                              2^{O(t)}N^{O(1)}.
\end{equation}
It returns the entire coset when nonempty and a correcting unit for its representative.
\end{proposition}
\begin{proof}
Reject unequal ranks. At rank zero return the whole group with identity correction, including the case of ambient dimension zero. At common rank $r>0$ return to the two row bases $X,Y$ of \eqref{eq:two-bases}. Equality of the transported row spaces is equivalent to
\begin{equation*}
                     LX\rho(h)c=Y,\qquad L\in\GL_r(F),\quad c\in C^\times .
\end{equation*}
On the space of $r$ by $m$ matrices use the projective right action $X\mapsto X\rho(h)$. Left multiplication by all $r$ by $r$ matrices and right multiplication by $C$ give commuting algebras which also commute with the lifts. The first uses the opposite product since applying $L$ and then $L'$ gives $L'LX$. Matrices with a single nonzero entry show faithfulness of both actions. The units give precisely the desired basis changes and corrections.

Apply Theorem~\ref{thm:two-units}. For the successful representative read the right unit from its action on basis rows. A scalar change of lift has no effect on the subspace equality. The new dimension $rm\Le m^2$ occurs just once at the entrance to the algorithm. Constructing the two algebras and recovering the answer therefore cost only a fixed polynomial in the original size. This proves \eqref{eq:sharp-span}.
\end{proof}
\fi

\section{A common unit for a list}\label{sec:a-common-unit-for-a-list}
\ifoutline\else
The graph algorithm will need one subspace on each side. A stronger conclusion costs little more. Return to the example at the beginning of Chapter~\ref{ch:synchronization}. To distinguish the two occurrences of the same line, put them in different summands of a direct sum. To insist that they have the same image when the summands are identified again, use just one algebra acting diagonally on the sum.

% PP Pseudo-Proofs/6_auxiliary/18_algorithm.md#6_auxiliary/18_algorithm::thm::auxiliary
\begin{theorem}\label{thm:common-unit}
Let $H$ be a section of a permutation group on $s$ letters, acting projectively on an explicit finite-dimensional $F$-space $V$. Let $C\Le\End_F(V)$ be a unital algebra commuting with the lifts. For ordered lists of subspaces $U_i,U'_i$ consider the set
\begin{equation}\label{eq:list-unit}
               \{h\in H:\text{some }c\in C^\times
                       \text{ satisfies }U_i\rho(h)c=U'_i\text{ for every }i\}.
\end{equation}
We can compute this set as the empty set or a right coset in deterministic bit time $2^{O(s)}N^{O(1)}$. A positive answer gives a common correcting unit for the representative. The polynomial exponent is independent of $s$, the ranks, the field degrees and the algebra. The characteristic is included by value.
\end{theorem}
\begin{proof}
Work on the permutation cover. Reject mismatched lengths or unequal corresponding dimensions. Empty lists impose no condition and admit the identity correction. For $k>0$ entries take $k$ copies of $V$ and use the diagonal images of the lifts and of $C$. For a fixed label and correction,
\begin{equation*}
      \biggl(\bigoplus_i U_i\biggr)\diag(\rho(h)c,\ldots,\rho(h)c)
                    =\bigoplus_i U'_i
        \quad\Longleftrightarrow\quad
                U_i\rho(h)c=U'_i\ \text{ for all }i .
\end{equation*}
Projection to each summand gives the forward implication and direct sum the reverse. The diagonal algebra forces one and the same $c$ in the $k$ positions. Apply Proposition~\ref{prop:sharp-span} once. The dimension $k\dim_F V$ is polynomial in the explicit size since the lists themselves are given.

Every element of the denominator acts by a scalar. The answer on the cover therefore contains each successful fiber in full. Project the representative and subgroup generators by Lemma~\ref{lem:presentations-maps}. The first block of the diagonal unit is the required correction in \eqref{eq:list-unit}.
\end{proof}

% PP Pseudo-Proofs/6_auxiliary/18_algorithm.md#6_auxiliary/18_algorithm::cor::ordinary
\begin{corollary}\label{cor:ordinary-list}
Ordinary transport of an ordered list of subspaces under a projective action of a permutation section on $s$ letters has deterministic bit cost $2^{O(s)}N^{O(1)}$.
\end{corollary}
\begin{proof}
Take the scalar algebra in Theorem~\ref{thm:common-unit}. Its units fix every subspace, so they leave the set of successful labels unchanged.
\end{proof}
\fi

\section{The second degree bound}\label{sec:linear-proof}
\ifoutline\else
A permutation that carries one span onto another may move every vector in a chosen basis. The freedom to change that basis was the reason for introducing a second algebra in \eqref{eq:two-bases}. We can now forget the change of basis again. At the place where the graph calculation paused, the only information required is which permutations work and how to correct one of them.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[font=\small,text=Ink,x=1cm,y=1cm,
  item/.style={align=center,inner sep=3pt},
  tag/.style={font=\footnotesize,text=Accent,align=center}]
  \node[item] (u) at (0,3.1) {The two spans of a batch on $t=|B|$ letters};
  \node[item,draw=Accent!65,rounded corners=3pt,fill=Accent!6] (query) at (0,2.0)
      {$U\rho(h)c=U'$};
  \node[item] (a) at (-3.55,.87) {Enumeration\\$t!\,N^{O(1)}$};
  \node[item] (b) at (3.55,.87) {Restriction\\$2^{O(t)}N^{O(1)}$};
  \node[item,draw=Accent!65,rounded corners=3pt,fill=Accent!6] (reply) at (0,-.28)
      {Empty or $K h_0$ with a unit $c_0$};
  \draw[gi arrow] (u.south)--(query.north);
  \draw[gi arrow] (query.south west)--(a.north);
  \draw[gi arrow] (query.south east)--(b.north);
  \draw[gi arrow] (a.south)--(reply.west);
  \draw[gi arrow] (b.south)--(reply.east);
  \node[item] (outer) at (0,-1.55) {On success, build one inner table};
  \draw[gi arrow] (reply.south)--(outer.north);
\end{tikzpicture}
\space
  \caption{Two ways to compare the same spans. For a nonempty answer $K$ is given by generators and $c_0$ works for $h_0$. The number of permutations considered on the way to this answer does not enter the next request.}
  \label{fig:one-reply}
\end{figure}

% PP Pseudo-Proofs/7_vectors/5_entries.md#7_vectors/5_entries::prop::entries
% PP Pseudo-Proofs/12_graph/1_main.md#12_graph/1_main::thm::linear
\begin{theorem}\label{thm:linear}
There is a deterministic algorithm deciding isomorphism of two graphs on $n$ vertices with maximum degree at most $d$, giving generators of both automorphism groups in all cases and an isomorphism on success. Its bit cost is
\begin{equation*}
                    2^{O(d)}(n+2)^{O(1)}.
\end{equation*}
\end{theorem}
\phantomsection\label{proof:linear}\begin{proof}
Return to the two spans in \eqref{eq:batch-spans}. For each right coset of $M^\circ$ in $M_B$ translate the target back by its representative. The remaining group $M^\circ$ acts faithfully on $B$. The correcting algebra can still be nonscalar. Proposition~\ref{prop:sharp-span} applies with $t=|B|$ and gives the second rate in \eqref{eq:two-local-rates}. As shown in Figure~\ref{fig:one-reply}, the reply is exactly the one supplied by enumeration, with a possibly different representative.

Let $D$ be the working degree in Theorem~\ref{thm:transfer}. A coordinate calculation in dimension $m$ can use a larger local degree $u$ from \eqref{eq:slot-cutoff}, with $D$ in place of $d$. The batch has $O(u)$ letters by \eqref{eq:batch-width}. With $L(t)=t$ the entire cost in \eqref{eq:batch-span-cost} is $2^{O(u)}N^{O(1)}$, including the coset search. By \eqref{eq:local-inflation} the excess over $D$ costs at most a polynomial in $m+2$. Thus Proposition~\ref{prop:ordinary} gives $\mathsf F(D)=D$, with no requests to the graph algorithm.

As in Theorem~\ref{thm:first-fpt} the string exponent $\nu=3$ suffices, since $r_D^3=O(D)$ for $D\Ge5$. Only the local calculation in \eqref{eq:coordinate-entry} changed. The table and row counts in \eqref{eq:ordinary-budget} are unchanged, so \eqref{eq:transfer-time} gives
\begin{equation*}
                2^{O(r_D^2+D)}(n+2)^{O(1)}
                      =2^{O(d)}(n+2)^{O(1)} .
\end{equation*}
Here $D\Le\max(5,d)$ and the polynomial factor absorbs the bounded initial range. All the cosets are still returned in full. Thus the computation of \eqref{eq:root-cosets} and the assembly of both generating sets in Proposition~\ref{prop:flags} go through without change.
\end{proof}

\subsection*{What the span forgets}

Suppose a position records an invertible matrix on a space of dimension $h$ over $\F_q$. A full matrix takes about $h^2\log q$ bits. The image of one given vector takes only $h\log q$ bits. The span calculation has eliminated the factorial search over positions, but \eqref{eq:batch-span-cost} still pays for local choices as if they were to be specified in full. Even the choice of one permutation on a large set of letters could be too expensive at the next scale.

There is more information available when this subspace question first arises. The two spans come from two vectors. Their coordinates arose from representations of simple groups, and those groups arose together in one permutation action. We shall return to the vectors while these facts are still available. We shall retain the passage from a subspace to the two actions on a matrix in \eqref{eq:two-bases}, the test at a prescribed label in Lemma~\ref{lem:specified-two}, and the recovery of an inner matrix up to scalar in Lemma~\ref{lem:inner-matrix}. The difficulty is now to choose how to describe the group of labels. Our first task will be to measure the cost of prescribing the images of a few vectors at many positions simultaneously.
\fi
\fi

\ifpartfive\else
\ifoutline\else\addtocontents{toc}{\protect\NextContentsPage}\fi
\part{Quasipolynomial dependence on the degree}\label{part:degree}
\chapter{The cost of simultaneous simple quotients}\label{ch:simple-factors}
\ifoutline\else
Take $r$ copies of $\GL_r(2)$, each acting on its own row of $r$ bits. Even when the rows have names and cannot be interchanged, the order of the group is at least
\begin{equation*}
                   \bigl(2^{r(r-1)/2}\bigr)^r=2^{r^2(r-1)/2}.
\end{equation*}
We counted only the upper triangular matrices with diagonal entries one. A list of the $r$ rows takes $r^2$ bits. If $r$ is of order $\log(d+2)$, we can afford to try all possible images of this list at the scale of Theorem~\ref{thm:main}. An enumeration of the matrices would introduce an extra logarithm in the exponent.

We shall meet groups of this kind when we return to the coordinate calculation in \eqref{eq:coordinate-entry}. The example already poses the question we need to answer. How much of a group of matrices can we see by following the images of a few vectors? We begin with an irreducible action. On such an action the presence of one large simple quotient can severely limit the number of other simple quotients visible at the same time.
\fi

\section{The two sizes of a matrix action}\label{sec:matrix-sizes}
\ifoutline\else
% PP Pseudo-Proofs/5_positions/5_frames.md#5_positions/5_frames::def::linear_positions
Recall the group in \eqref{eq:mixed-group}. A wreath factor permutes positions and assigns a local map to each position. An alternating factor permutes letters. We use matrices for the local maps and regular domains for group calculations. The given generators may tie all these choices together.

\begin{definition}\label{def:linear-positions}
A \emph{linear position} $i$ consists of a row space $V_i=E_i^{n_i}$, with $n_i\Ge1$ and $|E_i|=q_i$, and a listed subgroup $G_i\Le\GL(V_i)$. Positions of one type use the same field, ordered basis and group. Give a letter weight one and a linear position weight $w_i=n_i\lceil\log q_i\rceil$. For the set $\cI$ of all $k$ positions, including individual letters, put
\begin{equation}\label{eq:linear-weight}
 W(I)=\sum_{i\in I}w_i,\qquad W=W(\cI),\qquad
 \lambda_k=\lceil\log(k+2)\rceil,\qquad
 \mathfrak r\Ge\max\bigl(\{3,\lambda_k\}\cup\{w_i:i\in\cI\}\bigr).
\end{equation}
The integer $\mathfrak r$ stays fixed when positions are removed. Positions are \emph{named} if they are fixed individually by the action on positions. Their local groups can still act. For named linear positions we are given a subgroup $S\Le\prod_i G_i$ by generators on the regular domains, with the local matrix evaluations. In structural statements the actions alone suffice.
\end{definition}

With field elements numbered from zero, $w_i$ bits describe one vector. One can also convert to the polynomial basis of Chapter~\ref{ch:algebras}. At a linear position, counting the possible rows of a matrix gives
\begin{equation}\label{eq:linear-order}
             \ell_i=\log|G_i|\Le n_i^2\log q_i\Le n_iw_i
                    \Le w_i^2\Le\mathfrak r w_i .
\end{equation}
This last estimate holds also at a letter, where $\ell_i=0$. Throughout these calculations $N$ includes the sizes of the lists and regular domains, all dimensions and the characteristics by value. The fields $E_i$ serve to describe the local groups. The space $V$ of \eqref{eq:mixed-transport} has a separate coefficient field $F$.

The group in the opening example has $W=r^2$ and we may set $\mathfrak r=r$ for $r\Ge3$. A subgroup acting diagonally, with the same matrix at every position, has exactly the same weights. Its simple quotients behave quite differently. For instance the projection to two coordinates has diagonal image, with just one independent simple coordinate. The following count detects this difference.
\fi

\ifoutline\else\Needspace{7\baselineskip}\fi
\section{Simultaneous simple quotients}\label{sec:simple-quotient-rank}
\ifoutline\else
% PP Pseudo-Proofs/5_positions/6_components.md#5_positions/6_components::def::rank
A composition series can show the same simple group on several layers, even when we cannot project onto two of the copies at once. On one irreducible constituent we must count the copies visible at once.

\begin{definition}\label{def:ss-rank}
Let $\rk_{\mathrm{ss}}(J)$ be the largest $u$ such that $J$ has a quotient which is the direct product of $u$ nonabelian simple groups. Isomorphic factors are counted with their multiplicities. The empty product gives $u=0$ when there is no such nontrivial quotient.
\end{definition}

% PP Pseudo-Proofs/5_positions/6_components.md#5_positions/6_components::lem::rank_rules
If $D\trianglelefteq J$, then
\begin{equation}\label{eq:rank-rules}
             \rk_{\mathrm{ss}}(J)\Le\rk_{\mathrm{ss}}(D)+\rk_{\mathrm{ss}}(J/D).
\end{equation}
Indeed the image of $D$ in a direct product quotient is a subproduct, by taking commutators in each coordinate. The remaining product is a quotient of $J/D$. Also, if several images of $J$ have solvable common kernel, the sum of their ranks bounds the rank of $J$. For any simple coordinate of a product quotient, at least one of the individual kernels maps trivially to that coordinate by Lemma~\ref{lem:perfect-image}. Assign the coordinate to this image. All coordinates assigned to the same image give one product quotient of it. Finally a transitive permutation group of degree $a$ has rank at most $2\log a$ by Lemma~\ref{lem:transitive-product}, since every proper subgroup index is at least two.

We first consider an irreducible group over an algebraic closure. Call it \emph{primitive} in its linear action if it preserves no direct sum decomposition into two or more nonzero spaces up to permutation of those spaces.

% PP Pseudo-Proofs/5_positions/6_components.md#5_positions/6_components::lem::geometric
\begin{lemma}\label{lem:primitive-linear}
Let $J$ be a finite primitive linear group acting irreducibly in dimension $m$ over an algebraically closed field. Write $Z$ for its scalar subgroup. There is a normal subgroup $A$ containing $Z$ such that
\begin{equation}\label{eq:primitive-layer}
 A/Z=\prod_{\nu=1}^h T_\nu,\qquad h\Le\log m,\qquad
 \log\beta(J/A)=O\bigl(\log^2(m+2)\bigr),
\end{equation}
where all $T_\nu$ are nonabelian simple. Moreover $\rk_{\mathrm{ss}}(J)\Le7\log m$.
\end{lemma}
\begin{proof}
A normal subgroup acts semisimply. The translates of any one simple submodule span the space by irreducibility, and a sum of simple submodules is semisimple. The isotypic components are permuted by $J$. There is just one by primitivity. In particular every abelian normal subgroup acts by scalars.

Start with $C=J$. While $C>Z$, take a minimal nontrivial normal subgroup of $J/Z$ lying in $C/Z$, denote its inverse image by $U_j$, and replace $C$ by $C\cap C_J(U_j)$. The group $C$ stays normal and contains $Z$. Each new $U_j$ commutes with all its predecessors. Its center, abelian and normal in $J$, equals $Z$. Thus $U_j$ is nonabelian, the centralizer decreases strictly and the procedure ends at $C=Z$.

By Lemma~\ref{lem:chief-shape} each $U_j/Z$ is either elementary abelian of order $p_j^{e_j}$ or a product of $h_j$ isomorphic nonabelian simple factors permuted transitively by $J$. Write $\cE$ and $\cN$ for the two sets of indices. Take $A$ to be the product of $Z$ with the groups $U_j$ for $j\in\cN$. The latter quotients commute and are centerless, so their product modulo $Z$ is direct. Elements of $A$ realize inner automorphisms independently in each coordinate.

For each simple coordinate take the terminal derived group of its preimage in $U_j$. This subgroup is perfect and maps onto the simple factor with central kernel. Two such subgroups commute. Their commutators are central, and for fixed second argument the commutator map on the first is then a homomorphism to an abelian group. The product of these perfect groups with the $U_j$ for $j\in\cE$ is normal in $J$, since conjugation permutes the indicated factors.

Take one simple constituent for this normal product. Inflated to the external product of the commuting groups, it is a tensor product. To see this, choose a simple submodule for one factor. Its translates under the others are isomorphic to it and span. Schur's lemma over the algebraically closed field identifies the space with the tensor product of this submodule and its multiplicity space. The remaining groups act irreducibly on the latter. Iterating gives the assertion. A perfect factor contributes dimension at least two. Otherwise it would act trivially on this constituent, hence on all its copies and on the original faithful space.

For $j\in\cE$, commutation in $U_j$ gives a nondegenerate pairing on $U_j/Z$ with values in $Z$, since $Z(U_j)=Z$. On the corresponding tensor factor the matrices of representatives of $U_j/Z$ are simultaneous eigenvectors for conjugation, with distinct characters. Indeed a nonidentity scalar in $Z$ acts by its actual scalar on the constituent. Applying a conjugation separating two characters to a shortest dependence and subtracting a multiple of that dependence proves linear independence. The endomorphism space of this tensor factor therefore has dimension at least $p_j^{e_j}$. Multiplying dimensions and putting $h=\sum_{j\in\cN}h_j$ gives
\begin{equation}\label{eq:primitive-dimensions}
                       h+\tfrac12\sum_{j\in\cE}e_j\log p_j\Le\log m .
\end{equation}

Let $L$ be the kernel of the combined action on the elementary quotients and on the sets of simple factors in the other quotients. It contains $A$. On the latter quotients the action of $L$ is coordinatewise, with all inner actions realized by $A$. The image modulo inner actions is solvable by Lemma~\ref{lem:outer}. An element $g$ acting trivially on all $U_j/Z$ defines the homomorphisms
\begin{equation*}
                    U_j/Z\longrightarrow Z,\qquad uZ\longmapsto u^{-1}u^g.
\end{equation*}
They are multiplicative in $g$ as well, since $Z$ is central. The common kernel is $Z$ by the construction of $C$. Thus this last group is solvable, and so is $L/A$. It follows that
\begin{equation*}
 \log\beta(J/A)\Le\log|J/L|
       \Le\sum_{j\in\cE} e_j^2\log p_j+\log(h!)=O\bigl(\log^2(m+2)\bigr),
\end{equation*}
by \eqref{eq:primitive-dimensions}. This proves \eqref{eq:primitive-layer}.

Each elementary action is irreducible by minimal normality. The image acts faithfully on any nonzero vector orbit, since the orbit spans. Its transitive degree is at most $p_j^{e_j}$. The other actions are transitive of degrees $h_j$. Apply the rank bounds preceding the lemma to $J/L$, and \eqref{eq:rank-rules} to $L\trianglelefteq J$. Since the contribution of $L$ is at most $h$, we get
\begin{equation*}
  \rk_{\mathrm{ss}}(J)
   \Le h+2\sum_{j\in\cE}e_j\log p_j+2\sum_{j\in\cN}\log h_j
   \Le7\log m .
\end{equation*}
\end{proof}

% PP Pseudo-Proofs/5_positions/6_components.md#5_positions/6_components::thm::linear_rank
\begin{proposition}\label{prop:irreducible-rank}
For a faithful irreducible action of a finite group $J$ in dimension $n$ over a finite field or its algebraic closure,
\begin{equation}\label{eq:irreducible-rank}
                         \rk_{\mathrm{ss}}(J)\Le7\log n .
\end{equation}
\end{proposition}
\begin{proof}
Over a finite field choose a simple submodule after extending scalars to the algebraic closure. The sum of its conjugates under the $q$-power Frobenius of the initial field $\F_q$ is defined over the initial field. Indeed its reduced row echelon basis is unique, hence Frobenius invariant. The sum therefore spans the original module after scalar extension. All the conjugates have the same group kernel. Thus the chosen simple submodule is faithful, of dimension at most $n$, and we can work over the algebraic closure.

Choose a direct sum decomposition into as many nonzero summands permuted by the group as possible. The action on the $a$ summands is transitive. A summand stabilizer acts irreducibly on its summand, since translates of any proper nonzero invariant subspace would give a proper nonzero submodule. Its image there is primitive, since any further decomposition could be transported to all the summands. Denote their common dimension by $m$.

Consider a surjection from $J$ onto a direct product of nonabelian simple groups. Let $D$ be the kernel on the summand indices. Its image is a subproduct. The remaining factors number at most $2\log a$ by the transitive bound. For a coordinate in the subproduct, the kernels of $D$ on the individual summands are normal in $D$ and conjugate in $J$. Their images in this coordinate are therefore all trivial or all full. The latter is impossible by Lemma~\ref{lem:perfect-image}, since their intersection is trivial.

Choose just one summand. If $g$ in its stabilizer acts trivially there, $[g,D]$ is contained in the kernel of $D$ on that summand. Thus $g$ centralizes the image of $D$ in the product quotient and projects trivially onto the subproduct. The primitive image on this one summand consequently maps onto the whole subproduct, since already $D$ does. Lemma~\ref{lem:primitive-linear} bounds its rank by $7\log m$. Adding gives $2\log a+7\log m\Le7\log n$.
\end{proof}

The argument with a single summand is essential. Adding a separate estimate for every summand would replace $\log m$ by $a\log m$.
\fi

\section{The field of definition}\label{sec:field-rank}
\ifoutline\else
Consider the natural module for $\SL_2(q)$. Its dimension stays two as $q$ increases, yet the simple quotient can have arbitrarily large minimum index. Passing to the algebraic closure served us well for counting the simple quotients. We now need to keep track of the field over which we can write their matrices.

% PP Pseudo-Proofs/5_positions/6_components.md#5_positions/6_components::lem::degree
% PP Pseudo-Proofs/5_positions/6_components.md#5_positions/6_components::thm::field_rank
\begin{proposition}\label{prop:field-rank}
Let $J\Le\GL_n(q)$ act irreducibly over $\F_q$, and let
$\theta:J\longrightarrow\prod_{j=1}^k T_j$ be a surjection onto a product of $k\Ge1$ nonabelian simple groups. With an absolute constant $C$ we have
\begin{equation}\label{eq:field-rank}
             2^{k/14}\max_{1\Le j\Le k}\log\mu(T_j)
                              \Le Cn\log q .
\end{equation}
There is no restriction on the kernel.
\end{proposition}
\begin{proof}
We use induction on $n$ over all finite fields at once. In dimension one there is no such quotient. Fix a coordinate $j$, and write $\theta_j$ for its map. By \eqref{eq:irreducible-rank} the multiplier $2^{k/14}$ is at most $\sqrt n$. Thus an index at most $\max(n^2,7\log n)$ suffices, with the same absolute $C$ for every $n$ and $q$. In particular we may set aside any coordinate obtained as a section of a permutation group of at most this degree, by \eqref{eq:simple-section-index}.

Suppose first that $J$ permutes $z\Ge2$ direct summands over $\F_q$, each of dimension $s=n/z$. Let $B$ be the kernel on the indices. Its image under $\theta$ is a subproduct with, say, $k_1$ coordinates. The other $k_2=k-k_1$ coordinates are quotients of a transitive permutation group of degree $z$, so $k_2\Le2\log z$ and each has minimum index at most $z$.

For the first subproduct we can use just one summand, exactly as in the proof of Proposition~\ref{prop:irreducible-rank}. In fact the kernels of $B$ on the summands are conjugate. In any coordinate of this subproduct their images cannot all be full since their intersection is trivial. They are therefore all trivial there. An element of the summand stabilizer acting trivially on that summand centralizes the image of $B$ in the subproduct and so has trivial projection to it. Hence the irreducible stabilizer image on this summand maps onto all $k_1$ factors. For $k_1>0$ and any of its coordinates induction gives
\begin{equation*}
         2^{k/14}\log\mu(T_j)\Le 2^{k_2/14}Cs\log q
                               \Le zCs\log q=Cn\log q .
\end{equation*}

We may now assume primitivity over $\F_q$. On restriction to any normal subgroup the module $V=\F_q^n$ is a direct sum of copies of one simple module, by the argument at the start of Lemma~\ref{lem:primitive-linear}. Each copy is faithful for that subgroup. If some abelian normal subgroup $D$ acts by more than scalars, then $E=\F_q[D]$ in $\End_{\F_q}(V)$ is a proper extension field of $\F_q$. Indeed the commutative algebra acts through a field on one simple constituent and the kernels on all copies are the same. The group $J$ normalizes $E$, so $J_0=C_J(E)$ has cyclic quotient in $J$. It follows that $\theta(J_0)$ is the whole perfect target.

Choose a simple $\F_q J_0$-submodule $X$. It is faithful on $J_0$ and stable under $E$ since $D\Le J_0$. It remains irreducible for the $E$-linear action. Induction in the smaller dimension $\dim_E X$ applies to the same $k$ coordinates. It gives \eqref{eq:field-rank}, since
\begin{equation*}
                  (\dim_E X)\log|E|=(\dim_{\F_q}X)\log q\Le n\log q .
\end{equation*}
This is the point at which the factor $\log q$ allows us to change fields without increasing the estimate.

There remains the case in which every abelian normal subgroup is scalar. Write $Z$ for the scalar subgroup of $J$. The centralizer construction of Lemma~\ref{lem:primitive-linear} used only this scalar property to select the commuting normal subgroups $U_i$ with common centralizer $Z$ and $U_i/Z$ minimal normal in $J/Z$. Put $U=\prod_i U_i$. For each elementary layer $U_i/Z$ the commutator pairing is nondegenerate and the representatives have distinct characters under conjugation on $\End_{\F_q}(V)$. Thus $|U_i/Z|\Le n^2$, already over the original field. If $U_i/Z=S_i^{h_i}$ is nonabelian, apply \eqref{eq:irreducible-rank} on a faithful simple $U_i$-constituent to obtain $h_i\Le7\log n$.

If $\theta_j(U)=1$, take the joint kernel $D_0$ of the actions on the elements of the elementary layers and on the factor indices of the nonabelian layers. The quotient $D_0/U$ is solvable. First take the kernel of the solvable outer images, then cancel the inner actions by elements of $U$. The remaining action is measured by the homomorphisms $U_i/Z\to Z$ in the proof of Lemma~\ref{lem:primitive-linear}. Therefore $\theta_j(D_0)=1$. By Lemma~\ref{lem:perfect-image}, $\theta_j$ kills one individual permutation kernel. The action has degree at most $\max(n^2,7\log n)$.

Otherwise some $U_i$ maps onto $T_j$. Scalars are killed. The layer is nonabelian and all its simple factors have conjugate images, so each maps onto $T_j$. Since distinct factors commute, $h_i=1$. The terminal derived group $Q$ of $U_i$ is perfect, and the kernel of $\theta_j$ on $Q$ is $Z(Q)$. Its joint image is the pure $j$-th factor, since it is a normal subproduct and $Q$ has just one nonabelian composition factor.

For $g\in J$ choose $v\in Q$ with $\theta_j(v)=\theta_j(g)$. Conjugation by $gv^{-1}$ on $Q$ is the identity modulo $Z(Q)$, and the discrepancy defines a homomorphism $Q\to Z(Q)$. Perfection makes it trivial. Hence
\begin{equation*}
                 J=Q C_J(Q),\qquad
                 \theta\bigl(C_J(Q)\bigr)=\prod_{\ell\ne j}T_\ell .
\end{equation*}
Write $V|_Q\simeq X^m$ with $X$ simple and faithful. The action of $Q$ on the vectors of $X$ and \eqref{eq:simple-section-index} give $\log\mu(T_j)\Le(\dim_{\F_q}X)\log q$. On the other hand $C_J(Q)$ acts faithfully and irreducibly on the multiplicity space $\Hom_Q(X,V)$ of dimension $m$ over the finite field $\End_Q(X)$. Indeed evaluation identifies $V$ with the tensor product of $X$ and this space over the endomorphism field. A nonzero proper invariant multiplicity space would give such a submodule for $J$.

Now \eqref{eq:irreducible-rank} gives $k-1\Le7\log m$. Consequently
\begin{equation*}
  2^{k/14}\log\mu(T_j)
      \Le 2^{1/14}\sqrt m\,(\dim_{\F_q}X)\log q
      \Le 2^{1/14}n\log q .
\end{equation*}
One absolute choice of $C$ covers this case and the small indices at the start of the proof. The two induction steps preserve that choice.
\end{proof}

The two estimates \eqref{eq:irreducible-rank} and \eqref{eq:field-rank} have different uses. The first controls the number of simple factors that can act simultaneously, even after scalar extension. The second controls their size over the field in which we compare vectors. To use it we need to relate the order of a simple group to a minimum index. It is useful to be free to take that index in a smaller group.
\fi
\section{Commuting subgroups in a simple group}\label{sec:symmetric-blocks}
\ifoutline\else
The paired spaces of Lemma~\ref{lem:classical-row} serve a second purpose here. In a large classical group we can move disjoint triples of basis vectors into one another. The three-dimensional actions on these triples give commuting subgroups. Their symmetry will let us estimate how often a given subgroup can act on a composition factor.

% PP Pseudo-Proofs/3_algebra/3_models.md#3_algebra/3_models::def::blocks
\begin{definition}\label{def:perfect-blocks}
A finite group is \emph{quasisimple} if it is perfect and its quotient by the center is nonabelian simple. We call subgroups $E_1,\ldots,E_b$ of $T$ a \emph{family of blocks} in this section if they are distinct, quasisimple, commute in pairs and have the same simple central quotient $U$ up to isomorphism. We require that the normalizer of the family in $T$ induce the full symmetric group on the $b$ indices.
\end{definition}

Here blocks are subgroups. The only permutation action in the definition is on the list of these subgroups. Trivial intersections of their centers are unnecessary.

% PP Pseudo-Proofs/3_algebra/3_models.md#3_algebra/3_models::lem::small_blocks
\begin{lemma}\label{lem:perfect-blocks}
Every nonabelian finite simple group $T$ admits a family of $b\Ge1$ blocks such that
\begin{equation}\label{eq:block-index}
                          \log|T|\Le C b^2\log\mu(U),
\end{equation}
for an absolute $C$.
\end{lemma}
\begin{proof}
In $A_j$ take $b=\lfloor j/5\rfloor$ alternating groups on disjoint sets of five letters. An odd permutation inducing a prescribed permutation of the sets can be corrected by a transposition inside one set. Since $j\Le9b$, the estimate follows from $\log|A_j|\Le j\log j$ with $U=A_5$. In case~\textup{(i)} of Proposition~\ref{prop:linear-model} we simply take $T$ itself.

In the remaining case use the copy of $\SL_j(q)$ constructed in Lemma~\ref{lem:classical-row}. Divide its basis into $b=\lfloor j/3\rfloor$ disjoint triples and at most two unused vectors. Each triple gives a copy of $\SL_3(q)$ which embeds even after taking scalar classes, because it fixes a vector outside the triple. These subgroups commute. A permutation of the triples has its determinant corrected by a diagonal matrix on one triple, normalizing every subgroup on the list. The simple quotient is $U=\PSL_3(q)$. The subgroup of additions in position $(1,3)$ has order $q$ also in $U$. By \eqref{eq:rank-index} at rank two,
\begin{equation*}
                  \log q\Le\log|U|\Le32\log\mu(U).
\end{equation*}
Since $b$ is at least a positive absolute multiple of $h$ and $\log|T|\Le h^2\log Q\Le2h^2\log q$, we obtain \eqref{eq:block-index}.
\end{proof}

The family in \eqref{eq:block-index} will only be used to bound the size of a search. We do not need to locate it in a group given by generators. Consider what happens if we follow just the first of $b$ blocks. On constituents where only one block acts, symmetry allows us to divide the total dimension by $b$. Where many blocks act, we have a simultaneous quotient and can use \eqref{eq:field-rank}. To combine these two estimates we need a measure of the effect of a subgroup on vectors that works even when the whole action is reducible.
\fi
\chapter{What a short list of vectors detects}\label{ch:movement}
\ifoutline\else
A shear can move nearly every vector in a space. Yet all its differences lie on a single line, and a single linear equation describes all its fixed vectors. If we record both pieces of information, we can recognize other transformations that commute with the shear. This observation gives us the rows of a new table.

The harder question concerns the transformations left over when these rows have been tested. We begin with named linear positions and a subgroup $S\Le\prod_{i\in\cI}G_i$ with arbitrary relations between positions. Later we allow the lighter positions to move. We shall bound a residual index by $2^{O(W)}$, with $W$ as in \eqref{eq:linear-weight}, even if the product of the group orders is much larger.
\fi

\section{Vectors and linear forms}\label{sec:frames}
\ifoutline\else
For example, let $g$ act on $V=F^3$ by $(a,b,c)g=(a,b+a,c)$. The line of differences is $Fe_2$. The plane of fixed vectors has equation $a=0$. In Figure~\ref{fig:shear-frame}, the vector $e_2$ and the linear form $e_1^*$ record two different features of the same action. A group can require more than one mark of either kind.

\begin{figure}[htbp]
 \centering
 \begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=Ink,
    vec/.style={-{Stealth[length=5pt]},line width=1pt,draw=Accent},
    axis/.style={-{Stealth[length=4pt]},line width=.55pt,draw=Ink!70}]
  \begin{scope}[shift={(-3.5,0)}]
    \coordinate (o) at (0,0);
    \filldraw[fill=Accent!8,draw=Accent!50]
          (-2.48,-.66)--(1.35,-.66)--(2.48,.66)--(-1.35,.66)--cycle;
    \draw[axis] (o)--(0,2.22) node[above] {$Fe_1$};
    \draw[axis] (o)--(.94,1.12) node[above left] {$Fe_3$};
    \draw[vec] (-2.02,0)--(2.08,0) node[right] {$Fe_2$};
    \draw[Ink!70,densely dashed] (o)--(1.65,1.58);
    \draw[vec] (0,1.58)--node[above] {$xg-x$}(1.65,1.58);
    \fill (0,1.58) circle (1.5pt) node[left] {$x=e_1$};
    \fill (1.65,1.58) circle (1.5pt) node[right] {$xg$};
    \node at (0,-1.15) {$V^g=\ker e_1^*$};
  \end{scope}
  \begin{scope}[shift={(3.5,0)}]
    \draw[axis] (-1.93,0)--(2,0) node[right] {$Fe_2^*$};
    \draw[axis] (-.55,-.64)--(.95,1.12) node[right] {$Fe_3^*$};
    \draw[vec] (0,-.59)--(0,2.22) node[above] {$Fe_1^*$};
    \node[align=left,anchor=east] at (-.25,1.5) {annihilator\\of $V^g$};
    \fill (0,0) circle (1.5pt);
    \node at (0,-1.15) {$(V^g)^\perp=F e_1^*$};
  \end{scope}
\end{tikzpicture}
\space
 \caption{A shear on row vectors and the corresponding linear form. On the left $x=e_1$, with its image and the fixed plane. On the right the marked direction is in the dual space.}
 \label{fig:shear-frame}
\end{figure}

% PP Pseudo-Proofs/5_positions/5_frames.md#5_positions/5_frames::def::linear_positions
\begin{definition}\label{def:movement}
For a finite group $Y$ acting linearly on a finite-dimensional space $X$, write $[X,Y]$ for the span of the differences $xy-x$ and $X^Y$ for the common fixed space. Define its \emph{movement} by
\begin{equation}\label{eq:movement}
 \operatorname{mov}_X(Y)=\dim[X,Y]+\operatorname{codim}_X X^Y,\qquad
 \operatorname{mov}_{\cI}(Y)=\sum_{i\in\cI}\operatorname{mov}_{V_i}(Y).
\end{equation}
The second definition uses $Y\Le S$ and takes dimensions separately over the fields $E_i$. Put
\begin{equation}\label{eq:linear-join}
 K^{\mathrm{lin}}_{\mathfrak r}(S)=
   \bigl\langle Y\Le S:Y=[Y,Y],\ \operatorname{mov}_{\cI}(Y)\Le4\mathfrak r\bigr\rangle .
\end{equation}
\end{definition}

Conjugation preserves both terms in the movement, so the group in \eqref{eq:linear-join} is normal. Each active position contributes at least one. We can therefore still cover the support of a group of small movement by a small set of positions. Within a position we now have more information.

% PP Pseudo-Proofs/5_positions/5_frames.md#5_positions/5_frames::def::frames
\begin{definition}\label{def:frames}
A \emph{frame} $\xi$ is a list of at most $4\mathfrak r$ vectors or linear forms, each marked with its position. The list may be empty. Write $U_i\Le V_i$ and $F_i\Le V_i^*$ for the two spans at position $i$, and $A_i$ for the annihilator of $F_i$ in $V_i$. For $h=(h_i)_i$ put
\begin{align}
 S[\xi]&=\{h\in S: V_i(h_i-1)\subseteq U_i,\ A_i(h_i-1)=0\text{ for every }i\},\label{eq:frame-action}\\
 L_\xi(S)&=\{h\in S:h\text{ fixes each mark of }\xi\}.\label{eq:frame-rows}
\end{align}
A \emph{row} is a frame followed by the empty test or by an ordered tuple of at most fourteen vectors in a single position. Its stabilizer is the subgroup of $L_\xi(S)$ fixing the additional vectors pointwise. A linear form transforms by $\lambda^h(v)=\lambda(vh_i^{-1})$.
\end{definition}

The first condition in \eqref{eq:frame-action} fixes $U_i^\perp$ pointwise in the dual, and the second fixes $A_i$ pointwise in the original space. Thus $S[\xi]$ is a subgroup. The group $L_\xi(S)$ of \eqref{eq:frame-rows} fixes $U_i$ and $F_i$ pointwise. At an unmarked position $S[\xi]$ acts trivially, while the basic row imposes no condition at that position. We take every possible extra test, including the empty one. The image of a row under an element of $S$ is again a row.

% PP Pseudo-Proofs/5_positions/5_frames.md#5_positions/5_frames::lem::frame_join
\begin{lemma}\label{lem:frame-generation}
The terminal derived subgroups of all $S[\xi]$ generate $K^{\mathrm{lin}}_{\mathfrak r}(S)$. The number of pairs consisting of a row and a coset of its stabilizer in $S$ is $2^{O(\mathfrak r^2)}$, counting repeated rows. We can find the group in \eqref{eq:linear-join}, all rows and their transversals in $2^{O(\mathfrak r^2)}N^{O(1)}$ bit operations.
\end{lemma}
\begin{proof}
In each $S[\xi]$ the differences lie in $U_i$ and the fixed space contains $A_i$. The sum of $\dim U_i+\dim F_i$ over $i$ is at most the frame length. One inclusion follows since the terminal derived subgroup is perfect. Conversely, for $Y$ in \eqref{eq:linear-join}, mark bases of $[V_i,Y]$ and $(V_i^Y)^\perp$ at every position. The length is precisely \eqref{eq:movement} summed over the positions. Now $Y\Le S[\xi]$, and perfection puts it in every term of the derived series.

Each mark has at most $2k\,2^{\mathfrak r}$ choices. Hence there are at most $2^{O(\mathfrak r^2)}$ frames, which also bounds the number of images of any one frame. The extra tuple has at most $1+14k\,2^{14\mathfrak r}$ choices, including the position. With no positions only the empty frame occurs. Adjoin the vector and dual domains to the given permutation action, evaluating the generators on these points. Pointwise stabilizers of bases give the groups in \eqref{eq:frame-action}. Use Lemmas~\ref{lem:presentations-sift} and~\ref{lem:presentations-maps} to compute the terminal derived subgroups, compressing generators after each join. Orbit search on the tuple of marks, with the additional tuple when required, gives the rows and transversals. All permutation degrees and list lengths satisfy the asserted bound.
\end{proof}

\fi

\section{A test in one position}\label{sec:short-test}
\ifoutline\else
The last tuple in a row has a different purpose from the frame. Suppose a subgroup of the frame stabilizer maps onto a nonabelian simple group. We want one more test to cut down the image in that quotient. Fixing a point in a regular fiber would specify an entire matrix. Fourteen vectors suffice, even over the two-element field. The distinction matters when we have to compare many such rows in succession.

% PP Pseudo-Proofs/5_positions/5_frames.md#5_positions/5_frames::lem::colors
\begin{lemma}\label{lem:two-subsets}
Suppose $\psi:J\to T$ is a surjection from a permutation group on $\Omega$ onto a nonabelian simple group. There are two subsets of $\Omega$ whose common setwise stabilizer in $J$ has proper image in $T$.
\end{lemma}
\begin{proof}
Induct on the degree. If there are several orbits, $\psi$ factors through one of the orbit images by Lemma~\ref{lem:perfect-image}, and subsets of this orbit suffice. In a transitive imprimitive group let $B$ be the kernel on a nontrivial system of blocks. If $\psi(B)=1$, apply induction on the block set and take the unions of the blocks in the two subsets.

Otherwise $\psi(B)=T$. The kernels of $B$ on individual blocks have trivial intersection, so $\psi$ kills one of them, say the kernel on $\Delta$. Let $D$ be the pointwise stabilizer of $\Delta$ in $J$. Since $[D,B]\Le D\cap B$, the image of $D$ centralizes $T$ and is trivial. Thus the induced action of $J_\Delta$ on $\Delta$ still maps onto $T$, since $B\Le J_\Delta$. Apply induction there. One chosen subset is nonempty, so preserving it preserves the block.

In the primitive case, outside the natural alternating and symmetric groups, four distinguished colors suffice to give a coloring with trivial stabilizer \citep[Theorem~2.5]{BS13}. Write the colors in two bits and take the two sets where the respective bits are one. In degree at most four the group is solvable. In higher degree a singleton suffices in the natural alternating group by simplicity. A symmetric group of such degree has no nonabelian simple quotient. Its alternating subgroup would have to map isomorphically onto that quotient, leaving a nontrivial kernel centralizing the alternating group. The supports of three-cycles rule this out.
\end{proof}

% PP Pseudo-Proofs/5_positions/5_frames.md#5_positions/5_frames::lem::fourteen
\begin{lemma}\label{lem:fourteen}
Let $J\Le\GL(V)$ over a finite field admit a surjection $\psi:J\to T$ onto a nonabelian simple group. Some tuple of at most fourteen vectors of $V$ has pointwise stabilizer with proper image in $T$.
\end{lemma}
\begin{proof}
View $V$ over the prime field. On a composition flag the common kernel on the layers is unitriangular and hence solvable. Its image in $T$ is trivial. By Lemma~\ref{lem:perfect-image} the map factors through the action on one simple layer. Lift a tuple from this layer to the corresponding term of the flag. Fixing the lifts fixes the original tuple on the layer. We may therefore assume that $J$ acts faithfully and irreducibly.

If the action is imprimitive, take permuted direct summands of smallest dimension. As in Proposition~\ref{prop:irreducible-rank}, the stabilizer image on a summand is primitive and irreducible. If the kernel on the summand indices is killed by $\psi$, use Lemma~\ref{lem:two-subsets} on these indices. For each subset take a vector having nonzero component precisely on its members. An element fixing these two vectors must preserve both supports. If the kernel maps onto $T$, the same restriction argument as for the block $\Delta$ in Lemma~\ref{lem:two-subsets} gives a summand whose stabilizer image on it maps onto $T$. A separating tuple there contains a nonzero vector, so its pointwise stabilizer in $J$ preserves the summand. It remains to prove the primitive case.

Choose a field structure $E$ of maximum extension degree for which $J$ acts semilinearly. By the field reduction in the proof of \citet[Theorem~5.4]{HLM18}, the linear subgroup $J^\circ=J\cap\GL_E(V)$ is absolutely irreducible. An $E$-linear decomposition permuted by $J$ would also be one over the prime field. The quotient $J/J^\circ$ is cyclic, so $J^\circ$ maps onto $T$. Moreover if a tuple stabilizer $D\Le J$ maps onto $T$, then $D\cap J^\circ$ does as well, since $D/(D\cap J^\circ)$ is cyclic. Thus it suffices to cut down the image in $J^\circ$.

A strong base is a list of lines whose common stabilizer acts by scalars. If $J^\circ$ has one of length at most fourteen, take nonzero representatives of its lines. The remaining scalars are central in $J^\circ$ and are killed. Otherwise \citet[Proposition~5.9]{HLM18} places $J^\circ$ in a tensor product of linear groups over $E$. One factor has a strong base of length at most fourteen. The others are symmetric groups on fully deleted permutation modules or classical groups on their natural modules over subfields. The alternating subgroups and the terminal derived subgroups of the classical groups occur in the respective projections, by the assertion there about the generalized Fitting subgroup. We use the natural module conventions of \citet[Section~3.3 and the discussion before Theorem~3.17]{DHM16}.

Each projective projection is well defined. Two expressions for the same nonzero pure tensor have proportional factors. Their common projective kernel consists of scalars, so $\psi|_{J^\circ}$ factors through a single projective image $R$ by Lemma~\ref{lem:perfect-image}. In the first factor use the strong base. In any other factor of dimension $e\Le13$, only scalars preserve each of the $e$ basis lines and the line of the sum of the basis vectors.

In the remaining cases $R$ has a nonabelian simple normal subgroup $S$ with solvable quotient. We exhibit a line $\lambda$ such that
\begin{equation}\label{eq:line-stabilizer}
                              1<S_\lambda<S .
\end{equation}
On a fully deleted permutation module there are at least fifteen letters. Use the projective alternating image and the line of the difference of the first two coordinate vectors. A three-cycle on other letters fixes the line, and a three-cycle changing just the first of the two letters moves it. The difference and its translate are nonproportional even modulo constant vectors, by inspecting an unchanged outside coordinate. The alternating image is faithful by simplicity and has index at most two in $R$.

For a natural classical module take the projective image of the terminal derived group over the specified subfield. This group is simple in these dimensions, and the quotient is solvable by the derived series. We need only three ordinary coordinates in the linear case or three hyperbolic pairs in the cases with a form. These exist in dimension at least fourteen, including the nonsplit case. The copy of $\SL_3$ acting on the three coordinates, with inverse transpose on the partners when present, lies in the terminal derived group by perfection, as in Lemma~\ref{lem:classical-row}. One elementary addition fixes the first coordinate line and another moves it. Both properties persist on extending the field.

Write $D=\ker(R\to T)$. The solvable quotient $R/S$ forces $S\nleq D$, so $[D,S]\Le D\cap S=1$. If $R_\lambda$ mapped onto $T$, we would have $R=R_\lambda D$. Every line in $\lambda^R$ would then be a $D$-translate, with the same stabilizer in $S$ by commutation. Thus $S_\lambda$ would be normal in $S$, contrary to \eqref{eq:line-stabilizer}. One line therefore suffices.

Finally tensor a representative of each selected line with fixed nonzero vectors in the other factors. Fixing each resulting tensor preserves the chosen line in the selected factor. This produces the promised tuple of ordinary vectors.
\end{proof}

The nonabelian hypothesis in these two lemmas is useful. The proof of Lemma~\ref{lem:perfect-orbit} needs only a simple quotient of a nontrivial perfect image. Such a quotient is necessarily nonabelian. We can now apply that lemma to the rows of a frame.

% PP Pseudo-Proofs/5_positions/5_frames.md#5_positions/5_frames::thm::frame_separation
\begin{lemma}\label{lem:frame-separation}
Let $s(g)$ be lifts of $S$ modulo $A^\times$ as in Definition~\ref{def:lift-algebra}. If $Y\Le S$ is perfect of movement at most $4\mathfrak r$ on $\cI$ and $s(Y)\subseteq D_L$ for every row stabilizer $L$, then $s(Y)\subseteq A^\times$.
\end{lemma}
\begin{proof}
Use the frame of bases in Lemma~\ref{lem:frame-generation}. Put $L=L_\xi(S)$. For $y\in Y$ and $l\in L$, the image of $y_i-1$ is fixed by $l_i$. The dual marks give $V_i(l_i-1)\subseteq V_i^Y$. Thus
\begin{equation*}
              (y_i-1)(l_i-1)=(l_i-1)(y_i-1)=0.
\end{equation*}
It follows that $Y$ and $L$ commute. For any $J\Le L$ mapping onto a nonabelian simple group, one of its coordinate kernels maps trivially by Lemma~\ref{lem:perfect-image}. The surjection therefore factors through that matrix projection. Apply Lemma~\ref{lem:fourteen} there. Intersecting $J$ with the stabilizer of the corresponding additional tuple gives a proper image. Thus the row stabilizers for this one frame, including $L$, satisfy the hypotheses of Proposition~\ref{prop:algebra-separation}. This gives the assertion, including the case where $Y\cap L$ is nontrivial.
\end{proof}
\fi

\section{Movement through a filtration}\label{sec:movement-extensions}
\ifoutline\else
The shear in Figure~\ref{fig:shear-frame} acts trivially on both the fixed plane and its quotient. Thus movement need not be the sum of the movements on the factors of a series. For a perfect group two facts help. Its images in additive groups are trivial, and we can often lift a simple group using only two generators.

% PP Pseudo-Proofs/5_positions/7_movement.md#5_positions/7_movement::lem::two_generators
\begin{lemma}\label{lem:two-generator-lifts}
A finite quasisimple group is generated by two elements. Given a surjection of finite groups onto a two-generated perfect group, every subgroup of least order still mapping onto it is perfect and generated by two elements.
\end{lemma}
\begin{proof}
For the first assertion lift a generating pair of the simple quotient from Lemma~\ref{lem:outer}. Together with the center they generate the group, so their subgroup contains the derived group, which is the whole group. For the second assertion both the derived group of the chosen subgroup and the subgroup generated by two lifts in it still map onto the target. Minimality gives both equalities.
\end{proof}

% PP Pseudo-Proofs/5_positions/7_movement.md#5_positions/7_movement::def::contribution
Write $\delta_X(Y)$ for the sum of the dimensions of the nontrivial $Y$-composition factors of $X$, with multiplicity and over the indicated coefficient field. Jordan--H\"older makes this independent of the series. It is additive along invariant filtrations and unchanged on inflating through a surjection.

% PP Pseudo-Proofs/5_positions/7_movement.md#5_positions/7_movement::lem::movement
\begin{lemma}\label{lem:movement-series}
For a perfect group $Y$ generated by $u,v$ and any finite-dimensional $Y$-module $X$,
\begin{equation}\label{eq:movement-series}
                         \operatorname{mov}_X(Y)\Le4\delta_X(Y).
\end{equation}
\end{lemma}
\begin{proof}
The identities $ab-1=a(b-1)+(a-1)$ and $a^{-1}-1=-a^{-1}(a-1)$ give
\begin{equation*}
                  [X,Y]=X(u-1)+X(v-1).
\end{equation*}
For one step $X'\Le X''$ of a composition series with nontrivial quotient of dimension $e$, lifts of a basis of the quotient contribute at most $2e$ new dimensions to the difference space. For a trivial quotient, consider $X''/[X',Y]$. The action fixes both the subspace $X'/[X',Y]$ and the quotient pointwise. Its image lies in the additive group of off-diagonal maps. Perfection kills the image, so no new differences occur. Summing gives $\dim[X,Y]\Le2\delta_X(Y)$. The dual series has the same dimensions and trivial factors in reverse order. The annihilator of $[X^*,Y]$ in $X$ is $X^Y$. The dual bound therefore supplies the other half of \eqref{eq:movement-series}.
\end{proof}

To apply \eqref{eq:movement-series} to many simple quotients at once we shall choose small subgroups over their coordinates. The original kernel can be arbitrary. We can first reduce it, using a subgroup in the original action that still sees the full quotient.

% PP Pseudo-Proofs/5_positions/8_supplement.md#5_positions/8_supplement::lem::supplement
\begin{lemma}\label{lem:nilpotent-supplement}
For $H$ finite and $N\trianglelefteq H$ there exists $F\Le H$ with $H=NF$ and $F\cap N$ nilpotent. Then $\beta(F)=\beta(H/N)$ and every nonabelian simple section of $F$ is a section of $H/N$.
\end{lemma}
\begin{proof}
Choose $F$ minimal under inclusion with $NF=H$, and put $D=F\cap N$. For every Sylow subgroup $P$ of $D$, conjugacy in $D$ and normality of $D$ in $F$ give $F=D N_F(P)$. Thus $N N_F(P)=H$. Minimality makes $P$ normal in $F$, so $D$ is nilpotent. The kernel of $F\to H/N$ is therefore solvable. This gives the assertion about $\beta$. For any subgroup of $F$ mapping onto a nonabelian simple group, its intersection with $D$ has solvable normal image, hence trivial image. The map factors through a subgroup of $H/N$.
\end{proof}

% PP Pseudo-Proofs/5_positions/7_movement.md#5_positions/7_movement::thm::simultaneous
\begin{proposition}\label{prop:joint-movement}
Let $\theta:H\to\prod_{v=1}^m T_v$ be a surjection of finite groups with each $T_v$ nonabelian simple. For each $T_v$ take a family of $b_v$ blocks with simple central quotient $U_v$ as in Lemma~\ref{lem:perfect-blocks}. There are two-generated perfect subgroups $Y_v\Le H$, with nontrivial image supported on the pure $v$-th coordinate, such that on every $H$-module $V$ of dimension $n\Ge1$ over $\F_q$,
\begin{align}
        \sum_v b_v\operatorname{mov}_V(Y_v)&\Le28n\log n,\label{eq:plain-movement}\\
        \sum_v(\log|T_v|)\operatorname{mov}_V(Y_v)
                            &\Le C n^2\log q.\label{eq:joint-movement}
\end{align}
The subgroups are chosen independently of $V$ and $q$. The image of $Y_v$ in $T_v$ can be proper. Every nontrivial homomorphic image of $Y_v$ has $U_v$ as a quotient.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:nilpotent-supplement} to choose $J\Le H$ still mapping onto the product, with nilpotent kernel $N=J\cap\ker\theta$. In each $T_v$ use the $b_v$ commuting blocks $E_{vj}$ with simple central quotient $U_v$ from Lemma~\ref{lem:perfect-blocks}. Let $B$ be the preimage in $J$ of the subgroup generated by all the blocks. In the preimage of each pure block choose a subgroup $Y_{vj}$ of least order mapping onto the block. Lemma~\ref{lem:two-generator-lifts} applies. Set $Y_v=Y_{v1}$. These choices precede the choice of module.

If $D$ is a proper normal subgroup of $Y_v$, its image in $E_{v1}$ is proper by minimality. A proper normal subgroup of a quasisimple group is central, since surjectivity modulo the center would put all commutators in that subgroup. Thus $Y_v/D$ still maps onto $U_v$.

Now take a simple $B$-factor $X$ of $V$ and write $G_X,N_X$ for the images of $B,N$ on $X$. Call a block active on $X$ if its image in $G_X/N_X$ is nontrivial. This is equivalent to $Y_{vj}$ acting nontrivially on $X$. Indeed if the block disappears, the perfect image of $Y_{vj}$ lies in the solvable group $N_X$ and is trivial.

The active images commute in pairs and generate $G_X/N_X$. Each has the same simple central quotient as its block. Indeed a surviving image is a quotient by a central subgroup. An element central modulo that subgroup has central commutators with the whole group, which vanish by perfection. Finally, in the multiplication map from the external product of the active images, any relation is central in each coordinate. Its entry in one factor is the inverse of a product of commuting partners. Thus $G_X$ surjects onto the product of all active simple central quotients, with a separate coordinate for every active block.

Write $k_v$ for the number of active blocks of family $v$ on $X$, and $k=\sum_v k_v$. Formula~\eqref{eq:irreducible-rank} gives $k\Le7\log\dim X$. Group the factors $X$ according to their list $(k_v)_v$. In one such class let
\begin{equation}\label{eq:active-choices}
               x=\sum_{X\text{ in the class}}\dim X,\qquad
               P=\prod_v\binom{b_v}{k_v}.
\end{equation}
Independent permutations within the families lift to elements of $J$ normalizing $B$. Transporting the composition series by a lift permutes the sets of active blocks accordingly. The multiset of simple factors is unchanged by Jordan--H\"older. Thus all $P$ possible sets occur with the same total dimension $x/P$. In particular, the first block of family $v$ is active on factors of total dimension $xk_v/b_v$.

Restrict the $B$-series to $Y_v$ and refine. An inactive factor contributes zero to $\delta_V(Y_v)$, and an active one contributes at most its dimension. Thus the contribution from this class is at most $xk_v/b_v$. The multiplicity $b_v$ cancels the denominator, giving
\begin{equation*}
          \sum_v b_v\delta_V(Y_v)\Le\sum_{\text{classes}}xk
                  \Le\sum_X 7(\dim X)\log\dim X\Le7n\log n .
\end{equation*}
This proves \eqref{eq:plain-movement} by \eqref{eq:movement-series}.

For the order estimate omit classes with $k=0$. For the remaining ones put $L=\max_{v:k_v>0}\log\mu(U_v)$. Apply \eqref{eq:field-rank} on any one of the factors in the class. It gives
\begin{equation*}
                        2^{k/14}L\Le C_1(x/P)\log q ,
\end{equation*}
since $\dim X\Le x/P$. For $0<k_v<b_v$ we have $b_v\Le\binom{b_v}{k_v}\Le P$. For $k_v=b_v>0$ we have $b_v\Le k$. It follows that $\sum_v b_vk_v\Le k\max(P,k)\Le Pk^2$. Combining these estimates with \eqref{eq:block-index} yields
\begin{align*}
         \sum_v(\log|T_v|)\frac{xk_v}{b_v}
          &\Le C_2 x\sum_v b_vk_v\log\mu(U_v)\\
          &\Le C_2 xPk^2 L
           \Le C_3 k^2 2^{-k/14}x^2\log q .
\end{align*}
Since $k^2 2^{-k/14}$ is bounded and $\sum x^2\Le n^2$ over the classes of \eqref{eq:active-choices}, summation and \eqref{eq:movement-series} give \eqref{eq:joint-movement}.
\end{proof}

For alternating factors we will also use the following consequence of the same rank bound. Here it is enough to count the blocks once.

% PP Pseudo-Proofs/5_positions/7_movement.md#5_positions/7_movement::lem::alternating
\begin{lemma}\label{lem:alternating-lift}
If $A_a$ with $a\Ge5$ is a section of a finite linear group of dimension $h$ over a finite field or its algebraic closure, then $a\Le63h$.
\end{lemma}
\begin{proof}
Put $b=\lfloor a/5\rfloor$. Choose a subgroup mapping onto $A_a$ and restrict to the preimage of $A_5^b$. On a composition series of the $h$-space the joint kernel is unitriangular and solvable. By the rank bound for several images following \eqref{eq:rank-rules}, and by \eqref{eq:irreducible-rank}, we have $b\Le7\sum_e\log e\Le7h$, with factor dimensions counted with multiplicity. Now $a\Le9b$. This argument imposed no condition on the kernel of the map to $A_a$.
\end{proof}
\fi

\section{The index at fixed names}\label{sec:fixed-index}
\ifoutline\else
Consider first an action in which every position is named. In a group with trivial solvable radical the socle accounts for a large part of the order. Its simple factors can still be permuted. We bound each orbit length by finding a position where all its factors are visible together.
% PP Pseudo-Proofs/5_positions/8_supplement.md#5_positions/8_supplement::lem::upper_action
\begin{lemma}\label{lem:upper-action}
Let $F\Le\prod_i\GL(V_i)$, put $D=\rad(F)$ for its largest solvable normal subgroup, and write $Q=F/D$. Then $\soc(Q)=\prod_{v=1}^m S_v$ with nonabelian simple factors. For every orbit $\mathcal O$ of $Q$ on these factors,
\begin{equation}\label{eq:upper-action}
    \sum_{v\in\mathcal O}\log|S_v|\Le\mathfrak r^2,\qquad
    \log\beta(F)\Le\sum_{v=1}^m\log|S_v|+2m\log\mathfrak r .
\end{equation}
\end{lemma}
\begin{proof}
The quotient $Q$ has trivial solvable radical. Its minimal normal subgroups have the stated form by Lemma~\ref{lem:chief-shape}. Distinct ones commute and are centerless, so the product is direct. Its centralizer in $Q$ is trivial. Otherwise it would contain a minimal normal subgroup lying in the socle and hence in its center.

Let $L$ be the inverse image of the socle in $F$. For each $i$ the kernel $N_i$ of $L$ on $V_i$ is normal in $F$, since $L$ is normal and every position is fixed. Their intersection is trivial. If each $N_i$ mapped onto one given $S_v$, their intersection would do so by Lemma~\ref{lem:perfect-image} applied in $L$. Thus some $N_i$ projects trivially there. Its image in the socle is a $Q$-invariant normal subproduct, so $N_i$ projects trivially on the orbit $\mathcal O$ of $v$. Thus $L/N_i$ maps onto the product for that orbit. The bound $|L/N_i|\Le q_i^{n_i^2}$ and \eqref{eq:linear-order} give the first estimate.

Conjugation embeds $Q$ in the automorphism group of its socle. Modulo the socle, the kernel on factors embeds in $\prod_v\Out(S_v)$, which is solvable by Lemma~\ref{lem:outer}. The action on factors has log order at most
\begin{equation*}
        \sum_{\mathcal O}\log(|\mathcal O|!)\Le\sum_{\mathcal O}|\mathcal O|\log(\mathfrak r^2)=2m\log\mathfrak r ,
\end{equation*}
since the first estimate bounds each orbit size by $\mathfrak r^2$. Multiplicativity of $\beta$ gives the second. For $Q=1$ use the empty product.
\end{proof}

The estimate counts the simple factors and the permutations of those factors separately. Fixing the names makes each kernel $N_i$ normal in $F$, so one coordinate can see an entire orbit. We shall apply \eqref{eq:upper-action} only to coordinates whose names we can afford to fix in advance.
\fi

\section{When the positions move}\label{sec:induced-movement}
\ifoutline\else
Fixing a name among $u$ possibilities costs at most $\lceil\log(u+2)\rceil$ bits. This is a reasonable price for a position whose weight already exceeds that number. For a lighter position we would rather keep the permutation of the names and spend the weight of the position on its local action. This divides the positions into two sets, with a different test on each.

% PP Pseudo-Proofs/5_positions/5_frames.md#5_positions/5_frames::def::induced
\begin{definition}\label{def:induced-movement}
Let the positions in Definition~\ref{def:linear-positions} move within types as in \eqref{eq:positions}. Represent a letter by the trivial local group on a one-dimensional binary space. For an integer $u\Ge\max(5,k)$ put
\begin{equation}\label{eq:weight-split}
 \lambda_u=\lceil\log(u+2)\rceil,\qquad
 \cH=\{i:w_i\Ge\lambda_u\},\qquad
 \cL=\cI\setminus\cH .
\end{equation}
Require $\mathfrak r\Ge\lambda_u$ in addition to \eqref{eq:linear-weight}. The group $S$ fixes each \emph{heavy} position in $\cH$ as a name. It may permute the \emph{light} positions in $\cL$. Write $W_H=W(\cH)$ and $W_L=W(\cL)$.

For each light type $\tau$ use the space $V_\tau=\bigoplus_{i\in\tau}V_i$ with local maps followed by permutation of the summands. For $Y\Le S$ set
\begin{equation*}
 g_H(Y)=\sum_{i\in\cH}\operatorname{mov}_{V_i}(Y),\quad
 g_L(Y)=\sum_\tau\operatorname{mov}_{V_\tau}(Y),\quad
 a_L(Y)=|\cL\cap\operatorname{supp}(Y)|.
\end{equation*}
Thus $a_L$ counts both moved names and fixed names with a nontrivial local action. A perfect subgroup $Y\Le S$ is \emph{eligible} if
\begin{equation}\label{eq:two-movements}
             g_H(Y)\Le4\mathfrak r,\qquad
             a_L(Y)\Le t,\qquad t=12\mathfrak r\lambda_u^2 .
\end{equation}
Write $K$ for the subgroup generated by all eligible subgroups.
\end{definition}

The light test in \eqref{eq:two-movements} counts positions. To prove it suffices, we shall relate this count to the dimensions on which the group acts. The direct sum over a light type connects the two.

% PP Pseudo-Proofs/5_positions/5_frames.md#5_positions/5_frames::lem::mobile
\begin{lemma}\label{lem:moving-join}
For every $Y\Le S$ we have $a_L(Y)\Le2g_L(Y)$. The subgroup $K$ is normal in $S$, and generators can be found in $2^{O(\mathfrak r^2+u)}N^{O(1)}$ bit operations.
\end{lemma}
\begin{proof}
Movement adds on invariant direct sums. Split each light type into orbits of $Y$. On an orbit of length $h\Ge2$ and local dimension $n$, an invariant vector is determined by one component. The fixed space has codimension at least $(h-1)n\Ge h/2$. A fixed name with a nontrivial arrow contributes at least one. Summing proves the inequality, and conjugation in $S$ preserves both tests in \eqref{eq:two-movements}.

Choose a set $I\subseteq\cL$ of size at most $t$ and a frame $\xi$ on the heavy positions. In $S$ impose \eqref{eq:frame-action} at the heavy positions and require trivial action, including the local arrows, at all positions of $\cL\setminus I$. Take the terminal derived subgroup of this intersection. By the dimension count in Lemma~\ref{lem:frame-generation} its heavy movement is at most the frame length, so it is eligible. Conversely, for an eligible $Y$ take its light support for $I$ and the basis frame of its heavy action for $\xi$. Perfection puts $Y$ inside the corresponding terminal derived subgroup. Intersecting before taking commutators preserves all relations between the actions.

There are at most $2^k$ sets and $2^{O(\mathfrak r^2)}$ frames. Fix the regular identity point $(i,1)$ at every light position outside $I$ and bases of $A_i$ and $U_i^\perp$ on the heavy vector and dual domains. Compute the derived subgroups and compress the generators after each join as in Lemma~\ref{lem:frame-generation}. Since $k\Le u$, the cost is as claimed, including when one of the two sets of positions is empty.
\end{proof}

A single light type can have dimension as large as $u(\lambda_u-1)$. Applying the quadratic bound \eqref{eq:joint-movement} directly to its sum would lose a factor of order $u$. Instead consider a simple group that is visible on the sum. We can also see it by permuting the vectors of the summands separately. The latter set is small enough to give a useful bound on its minimum index.

% PP Pseudo-Proofs/5_positions/8_supplement.md#5_positions/8_supplement::lem::light_charge
\begin{lemma}\label{lem:light-charge}
Let $J\Le S$ map onto $\prod_{v=1}^m T_v$ with each $T_v$ nonabelian simple and $h_v=\log|T_v|\Le\mathfrak r^2$. For the subgroups $Y_v\Le J$ of Proposition~\ref{prop:joint-movement},
\begin{equation}\label{eq:light-charge}
        \sum_v g_L(Y_v)\Le C\lambda_u W_L,\qquad
        \sum_v h_v g_L(Y_v)\Le C\mathfrak r\lambda_u^2 W_L .
\end{equation}
\end{lemma}
\begin{proof}
Fix a light type $\tau$. Suppose $Y_v$ acts nontrivially on $V_\tau$. Its image has $U_v$ as a quotient, where $U_v$ is the simple central quotient of a block in the family of size $b_v$ for $T_v$. The action on the disjoint union of the vector sets $V_i$ for $i\in\tau$, with their names, has exactly the same kernel as the direct sum action. Indeed the summands have positive dimension, so any element fixing the sum pointwise preserves every name and fixes every vector there. The disjoint union has size at most $u2^{\lambda_u}$ by \eqref{eq:weight-split}. Thus \eqref{eq:simple-section-index} gives $\log\mu(U_v)\Le2\lambda_u$.

By \eqref{eq:block-index} we have $h_v\Le 2C_1b_v^2\lambda_u$. Take the geometric mean with $h_v\Le\mathfrak r^2$ to obtain
\begin{equation*}
            h_v\Le\sqrt{2C_1}\,\mathfrak r b_v\sqrt{\lambda_u}
                 \Le C_2\mathfrak r\lambda_u b_v .
\end{equation*}
We need this only for the indices acting nontrivially. Since $n_\tau=\dim V_\tau\Le u\lambda_u$ and $\log n_\tau\Le2\lambda_u$, the multiplicities in \eqref{eq:plain-movement} give
\begin{align*}
   \sum_v h_v\operatorname{mov}_{V_\tau}(Y_v)
      &\Le C_2\mathfrak r\lambda_u\sum_v b_v\operatorname{mov}_{V_\tau}(Y_v)\\
      &\Le56C_2\mathfrak r\lambda_u^2 n_\tau .
\end{align*}
Without the weights $h_v$, \eqref{eq:plain-movement} gives $56\lambda_u n_\tau$ directly since $b_v\Ge1$. Sum over the types, using $\sum_\tau n_\tau\Le W_L$.
\end{proof}
\fi

\section{The index after the short tests}\label{sec:linear-index}
\ifoutline\else
A simple factor in the heavy image may have no lift that acts trivially on the light positions. We shall make the very same choice of lifts for both estimates. A lift of small heavy movement that fails the two tests together must use many light positions.

% PP Pseudo-Proofs/5_positions/8_supplement.md#5_positions/8_supplement::thm::supplement_index
\begin{proposition}\label{prop:linear-index}
For $S$ as in Definition~\ref{def:induced-movement} and $K\trianglelefteq S$ containing all eligible subgroups,
\begin{equation}\label{eq:linear-index}
                           \log\beta(S/K)\Le C W .
\end{equation}
For the join $K$ in that definition we can find generators of $K$ and of a solvable subgroup $J_0\Le S$ with
\begin{equation}\label{eq:linear-solvable}
                           [S:KJ_0]\Le2^{O(W)}
\end{equation}
in $2^{O(\mathfrak r^2+u)}N^{O(1)}$ bit operations.
\end{proposition}
\begin{proof}
Write $S=KF$ by Lemma~\ref{lem:nilpotent-supplement}. An eligible subgroup of $F$ lies in the nilpotent group $K\cap F$ and is therefore trivial. Let $F_H$ be the image of $F$ on all heavy positions and let $D$ be the kernel. The group $D$ acts faithfully on the light regular fibers. Every perfect subgroup of $D$ supported on at most $\lambda_u^2$ positions is eligible, so $K_{\lambda_u^2}(D)=1$. Each light local group has log order at most $w_i^2\Le\lambda_u^2$ by \eqref{eq:linear-order}, and $|\cL|\Le u$. Hence \eqref{eq:residual} gives $\log\beta(D)\Le245|\cL|\Le245W_L$. If there are no light positions, $D=1$.

Apply Lemma~\ref{lem:upper-action} to $F_H$ and write the socle of $F_H/\rad(F_H)$ as $\prod_{v=1}^m T_v$. Put $h_v=\log|T_v|$. By \eqref{eq:upper-action},
\begin{equation*}
             h_v\Le\mathfrak r^2,\qquad
             \log\beta(F_H)\Le\sum_v h_v+2m\log\mathfrak r .
\end{equation*}
Take the preimage $J$ of this socle in $F$. The kernel of its map onto the product includes $D$ and can be nonsolvable. Proposition~\ref{prop:joint-movement} applies with precisely this kernel. Its nontrivial perfect subgroups $Y_v$ inside $J$ each fail at least one test in \eqref{eq:two-movements}. By Lemma~\ref{lem:moving-join},
\begin{equation}\label{eq:failed-test}
        1\Le\frac{g_H(Y_v)}{4\mathfrak r}+\frac{a_L(Y_v)}{t}
         \Le\frac{g_H(Y_v)}{4\mathfrak r}+\frac{2g_L(Y_v)}{t}.
\end{equation}

For the heavy spaces, summing \eqref{eq:joint-movement} and \eqref{eq:plain-movement} gives
\begin{align*}
          \sum_v h_vg_H(Y_v)&\Le C_1\sum_{i\in\cH} n_i^2\log q_i
                                  \Le C_1\mathfrak r W_H,\\
          \sum_v g_H(Y_v)&\Le28\sum_{i\in\cH}n_i\log n_i
                                  \Le28W_H\log\mathfrak r .
\end{align*}
Multiply \eqref{eq:failed-test} by $h_v$ and sum. The first inequality above pays for the heavy term, and \eqref{eq:light-charge} pays for the light one since $t=12\mathfrak r\lambda_u^2$. This gives $\sum_v h_v=O(W)$. Adding \eqref{eq:failed-test} without weights gives
\begin{equation*}
      m\Le C_2\biggl(\frac{W_H\log\mathfrak r}{\mathfrak r}
                   +\frac{W_L}{\mathfrak r\lambda_u}\biggr).
\end{equation*}
Thus $m\log\mathfrak r=O(W)$, with empty sums for solvable $F_H$. Now $\beta(S/K)=\beta(F)=\beta(D)\beta(F_H)$ gives \eqref{eq:linear-index}.

Find the join by Lemma~\ref{lem:moving-join}. Choose $J_0$ on the original regular fibers of $S$ by Lemma~\ref{lem:common-solvable}. Then \eqref{eq:common-solvable} gives $[S:KJ_0]\Le\beta(S/K)$, proving \eqref{eq:linear-solvable}. Neither the supplement nor the perfect lifts used to bound the index have to be computed.
\end{proof}

When the join already preserves the object under comparison, \eqref{eq:linear-solvable} leaves a short list of comparisons under a solvable group. To exploit this reduction we must be able to carry a linear action through a change of group. Even an element with central projective class can move the line that we want to compare. The next chapter begins with a small example.
\fi
\chapter{Cyclic spaces under a change of group}\label{ch:cyclic-spaces}
\ifoutline\else
Two commuting involutions can have lifts that anticommute. Over a field of odd characteristic take
\begin{equation}\label{eq:two-involutions}
           X=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
           Z=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\end{equation}
Their projective classes generate a group of order four. The class of $X$ is central, yet $X$ exchanges the lines of $(1,1)$ and $(1,-1)$. If we forget this class when projecting the group onto the other factor, we lose an actual motion of the lines. Over the same field $Z$ interchanges the two eigenspaces of $X$.

We will make several changes to the group of labels. At each change we must explain why the action required for the next comparison is defined on the new group. We will also need to know how many comparisons the change produces. Splitting the space into smaller pieces can control this number, provided we keep track of their dimensions over the prime field.
\fi

\section{Labels and correcting units}\label{sec:named-comparison}
\ifoutline\else
% PP Pseudo-Proofs/5_positions/9_named.md#5_positions/9_named::def::named
\begin{definition}\label{def:named-comparison}
Let $P$ be a solvable permutation group and $G_1,\ldots,G_s$ individually listed groups on their regular domains. Give by joint generators a group
\begin{equation}\label{eq:named-product}
                          H\Le P\times\prod_{i=1}^sG_i .
\end{equation}
An element of $H$ is a \emph{label}. Give $H$ a projective right action on a vector space $V$ over a finite field $F$ of characteristic $p$, with lifts $\rho$ as in \eqref{eq:projective}. Let a unital $F$-algebra $C\Le\End_F(V)$ commute with the lifts. For $x,y\in V$ the \emph{cyclic comparison} asks for the entire set
\begin{equation}\label{eq:named-task}
                \{g\in H:(xC)\rho(g)=yC\}.
\end{equation}
Return emptiness or a full coset on the joint domains. For a successful representative $g$ also give a \emph{correcting unit} $c\in C^\times$ with $x\rho(g)c=y$.
\end{definition}

The action is given on $H$ alone. For instance, two equal coordinates might together record the only copy of a simple group in $H$. There need be no prescribed action for changing just one of them. Scalar discrepancies in the lifts can always be absorbed in $C^\times$. If $x=y=0$ every label works and if exactly one vector is zero none works. This includes the zero space by the first rule.

Let $N\Ge16$ bound the explicit lengths, permutation degrees, dimensions, field degrees and $p$ by value. We keep track of three kinds of comparison. For a space of dimension $n$ over a field $K$ of characteristic $p$, put $m=n[K:\F_p]$. Assign a \emph{charge} to each comparison by
\begin{equation}\label{eq:prime-charges}
\begin{array}{c|c|c}
   \text{cyclic comparison}&\text{ordinary subspaces of rank }k&
                           \text{genuine affine vector comparison}\\ \hline
                m & km & m .
\end{array}
\end{equation}
A zero charge requires no further request. In an ordinary comparison we ask only that the projective action take one specified subspace to the other. We will use the word charge for this dimension count. The time to process a comparison will depend also on its group.

% PP Pseudo-Proofs/5_positions/9_named.md#5_positions/9_named::lem::operations
\begin{lemma}\label{lem:named-operations}
In \eqref{eq:named-product} one can intersect cosets of subgroups, impose a coset condition on any product projection, test a prescribed label in \eqref{eq:named-task} and recover a correcting unit on success in deterministic polynomial time. The last two operations also apply on invariant subquotients with the indicated actions.
\end{lemma}
\begin{proof}
Use independent labels in the two cosets. At each listed coordinate project the current paired coset to $G_i^2$ and keep the pairs with equal entries. The image has at most $|G_i|^2$ elements. Its intersection with the diagonal is a coset or empty. Take the full preimage in the current paired coset, including its projection kernel. After the last listed coordinate, project to $P^2$. Equality of the permutations means that the pair preserves the diagonal on the Cartesian square of the permutation domain. Use Proposition~\ref{prop:solvable-transport} on its binary characteristic vector under the actual solvable image. Pull back and project onto either label. Lemmas~\ref{lem:presentations-sift} and~\ref{lem:presentations-maps} implement the group operations. The same procedure on the projection, followed by full preimage, imposes a condition there.

For a given $g$ evaluate a lift by a membership program and put $v=x\rho(g)$. Compare $vC$ and $yC$ by ranks. By \eqref{eq:cyclic-units} equality is equivalent to having a unit. Indeed, the solutions of $va=y$ are $a+I$ with $I=\{b\in C:vb=0\}$. Equality of the cyclic spaces gives $aC+I=C$. The column operations of Lemma~\ref{lem:unit-lift} produce a unit modulo the radical in the image of this coset. Lift the adjustment in $I$ by linear equations. Invertibility follows by nilpotence. On a quotient module use the same algebra $C$.

Throughout a sequence of restrictions we translate the target back by a successful representative and work in the source stabilizer. To combine pieces known to form the entire solution coset use Lemma~\ref{lem:presentations-cosets}. We can recover the final unit afresh. We do not need a simultaneous choice of compatible lifts for all the labels.
\end{proof}

% PP Pseudo-Proofs/5_positions/9_named.md#5_positions/9_named::lem::stack
\begin{lemma}\label{lem:named-stack}
An ordinary comparison of subspaces of rank $k$ reduces to a single cyclic comparison of the same charge and with the same label group.
\end{lemma}
\begin{proof}
Check ranks and handle zero directly. Stack a basis of each subspace on $k$ copies of $V$. Use the same lift on all copies and the full matrix algebra on the copies for $C$. The cyclic space of a stacked basis of $U$ is $U^{\oplus k}$, since each output row can be any linear combination of the basis rows. Thus equality of the two cyclic spaces after acting is exactly the desired comparison. A unit changes only the basis, as on the left of \eqref{eq:two-bases}. The new prime dimension is $km$.
\end{proof}
\fi

\section{Sections of a subspace}\label{sec:ordinary-sections}
\ifoutline\else
To pass through a kernel it is helpful to work on irreducible spaces. We begin with a genuine affine equation. The advantage of keeping the full labels in \eqref{eq:named-product} is that the same calculation will apply after every restriction.

% PP Pseudo-Proofs/5_positions/9_named.md#5_positions/9_named::lem::affine
\begin{lemma}\label{lem:named-affine}
A genuine affine comparison of charge $m$ reduces to ordinary line comparisons for genuine simple linear actions of total charge at most $m$, with polynomial other work.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:affine-descent} to pass through simple prime-field quotients. At a current quotient compute the kernel of the linear part by Proposition~\ref{prop:quotient-algorithms} and apply Lemma~\ref{lem:translation-kernel} there. This either solves the equation or leaves a cocycle on the faithful linear image. Test by linear equations on generators whether it is principal. In the nonprincipal case Lemma~\ref{lem:listed-affine-image} solves the problem by a calculation within a single listed coordinate. The current group is still a subgroup of \eqref{eq:named-product}.

For a principal cocycle $f(g)=v\bar g-v$ the equation $f(g)=w$ asks that the linear action take $v$ to $v+w$. Check zeros separately, compare the lines, then impose the scalar by Lemma~\ref{lem:line-vector}. Pull back with every kernel and use \eqref{eq:affine-descent} for the next space. The charge used at this quotient is at most its prime dimension. These dimensions telescope even if restriction splits the remaining module.
\end{proof}

% PP Pseudo-Proofs/5_positions/9_named.md#5_positions/9_named::lem::projection
\begin{lemma}\label{lem:named-sections}
An ordinary comparison of charge $km$ reduces to ordinary comparisons on irreducible projective modules of total charge at most $km$, with polynomial other work. Each request is on a subquotient over the current field or comes from Lemma~\ref{lem:named-affine}.
\end{lemma}
\begin{proof}
Work over $K$ in dimension $n$. Test ranks first. In the irreducible case submit the given comparison. Otherwise take a proper nonzero invariant subspace $B$ of dimension $\ell$ by applying Proposition~\ref{prop:module-factors} to the algebra generated by the lifts. For the source subspace $X$ let $k_2=\dim(X\cap B)$ and $k_1=k-k_2$. Check the same ranks for the target. First compare the images in $V/B$, then the intersections with $B$, translating the target back after each success.

Let $A$ be the common image and $T$ the common intersection. In the preimage of $A$ modulo $T$ the two subspaces are sections of the projection onto $A$, with kernel space $B/T$. Choose one splitting. The sections then form an affine space over $\Hom_K(A,B/T)$. To transport a section, first apply the inverse of the lift on $A$, then the section, then the lift on the middle space. On differences this is inverse on the input and direct on the output. The translation is the change of the chosen splitting. The two scalar factors cancel, so composition gives a genuine affine action on the sections. Matching these two points is equivalent to the remaining comparison.

In units of $[K:\F_p]$ the three charges add to
\begin{equation}\label{eq:section-charge}
  k_1(n-\ell)+k_2\ell+k_1(\ell-k_2)
      = k_1n+k_2(\ell-k_1)\Le(k_1+k_2)n .
\end{equation}
Use Lemma~\ref{lem:named-affine} for the last term. In the first two comparisons the ambient dimensions split additively. There are at most $n$ direct leaves, and each affine calculation sends only simple line comparisons. This also bounds the number of intermediate calculations, including tests of rank zero.
\end{proof}
\fi

\section{A layer of the correcting algebra}\label{sec:named-fiber}
\ifoutline\else
The passage to irreducible comparisons for a cyclic space requires more care. Applying Lemma~\ref{lem:named-sections} directly to $xC$ would introduce the rank of that space as an extra multiplier in \eqref{eq:prime-charges}. We want to pay for just one generating vector. The freedom to choose a unit will give exactly the missing dimensions.

% PP Pseudo-Proofs/5_positions/9_named.md#5_positions/9_named::def::fiber
\begin{definition}\label{def:named-fiber}
Put $J=\rad C$ and $V_i=VJ^i$, starting with $V_0=V$. Suppose we have solved \eqref{eq:named-task} modulo $V_i$. Keep the group $H_0$ of labels preserving $x$ up to a unit modulo $V_i$ and translate the target back by the preceding representative and its correcting unit. In $V/V_{i+1}$ the source and target now lie in the \emph{aligned fiber}
\begin{equation}\label{eq:named-fiber}
                x+B,\qquad B=V_i/V_{i+1},\qquad BJ=0 .
\end{equation}
A \emph{corrected action} over $g\in H_0$ is a matrix $\rho(g)c_g$ with $c_g\in C^\times$ and $x\rho(g)c_g\equiv x\bmod V_i$. Retain its label $g$. The corrected actions over the identity are the \emph{pure corrections}.
\end{definition}

The pairs of labels and corrected matrices form a group, since the units absorb the projective scalars and commute with the lifts. The pure corrections are precisely the units in $1+I$ for the right ideal
\begin{equation}\label{eq:fiber-ideal}
                            I=\{a\in C:xa\in V_i\}.
\end{equation}
Over a given label all corrections result from one by postcomposing with a pure correction. Lemma~\ref{lem:named-operations} produces a choice over each generator when needed.

% PP Pseudo-Proofs/5_positions/9_named.md#5_positions/9_named::lem::offset
\begin{lemma}\label{lem:named-offset}
Let $W_0$ be the image of $x(I\cap J)$ in $B$ and put
$\bar B=B/W_0$, $\bar C=C/J$ and $\bar I=(I+J)/J$. It suffices to match in the quotient by $W_0$. There are affine coordinates on this quotient in which pure corrections act by the units of $\bar C$ in $1+\bar I$, and the offset of every corrected action is fixed by all pure corrections.
\end{lemma}
\begin{proof}
For $a\in I$ we have $x\rho(g)c_ga\in V_i$ by \eqref{eq:fiber-ideal}. The lift commutes with $C$ and preserves each $V_i$. Thus $xc_ga\in V_i$, giving $c_g I=I$ by dimension. The space $W_0$ is a right submodule. For $a\in I\cap J$ the unit $1+a$ acts on \eqref{eq:named-fiber} by translation by $xa$, since $BJ=0$. This supplies all translations by $W_0$. Moreover,
\begin{equation*}
               xa\rho(g)=(x\rho(g)c_g)c_g^{-1}a
                           \equiv xc_g^{-1}a\pmod {V_{i+1}} .
\end{equation*}
Here $c_g^{-1}a\in I\cap J$, so even the uncorrected lift preserves $W_0$. Any discrepancy in $W_0$ after lifting a solution can be removed by a pure translation.

The rule sending $\bar a\in\bar I$ to the image of $xa$ in $\bar B$, for $a\in I$, is a well-defined right $\bar C$-module map. A change of representative in $I\cap J$ gives exactly a change in $W_0$. Since $\bar C$ is semisimple the map extends to the regular module $\bar C$. Find such an extension by linear equations and let $u$ be its value at $1$. Represent $x+b$ by
\begin{equation*}
                             z=(b+W_0)+u .
\end{equation*}
The pure correction $1+a$ now acts by $z\mapsto z(1+\bar a)$ because the old offset was $u\bar a$. Every such residue unit lifts, since invertibility modulo $J$ implies invertibility. The linear part over $g$ is induced by $\rho(g)$ followed by $\bar c_g$. The pure group is the kernel on labels and hence normal. As it fixes the new zero, it fixes every image of zero. These images are the offsets.
\end{proof}

% PP Pseudo-Proofs/5_positions/9_named.md#5_positions/9_named::lem::columns
\begin{lemma}\label{lem:named-columns}
In a block $\Mat_e(K)$ of $\bar C$, write the corresponding part of $\bar B$ as $z$ by $e$ arrays over $K$. The comparison there reduces to an ordinary subspace comparison and a genuine affine comparison with combined charge at most $ze[K:\F_p]$. Either one may be absent.
\end{lemma}
\begin{proof}
By matrix units, the corresponding right ideal of $\bar I$ consists of the matrices with columns in a fixed subspace, as in Lemma~\ref{lem:unit-lift}. Take this to be the first $k$ coordinates. Matrix units also transport a basis in the first column of the module to give the asserted array coordinates. The pure units on the block are
\begin{equation}\label{eq:pure-columns}
        \begin{pmatrix}A&D\\0&1\end{pmatrix},
        \qquad A\in\GL_k(K),\qquad D\in\Mat_{k,e-k}(K).
\end{equation}
The condition $c_g I=I$ makes $\bar c_g$ upper block triangular with invertible lower-right block $E_g$. The commuting lift acts by left multiplication by a $K$-linear matrix $L_g$, since it commutes with the center and all matrix units. The matrices on the left multiply in reverse order for a right action, up to scalars.

Write an array as $[U,V']$ with $k$ columns in $U$. Except when $k=e=1$ and $|K|=2$, the common pure fixed space consists of $[0,V']$. For $0<k<e$ vary $D$ in \eqref{eq:pure-columns}. For $k=e\Ge2$ use elementary column additions, and for a single column over a larger field use a nonidentity scalar. At $k=0$ the description gives the whole space. In the binary exception the pure image is trivial. The corrected action therefore gives a genuine affine comparison on one column at charge $z$.

Otherwise the offset is $[0,f_g]$ by Lemma~\ref{lem:named-offset}. Pure units give all outputs over $g$
\begin{equation}\label{eq:named-column-image}
               [\,L_g U A',\quad L_g V'E_g+L_g U D'+f_g\,],
\end{equation}
with $A',D'$ varying freely as in \eqref{eq:pure-columns}. In fact the original top-left block of $\bar c_g$ is invertible, so varying the pure top-right block supplies every $D'$ independently of $A'$.

First compare the spans of the columns in $U$ by the projective action on $K^z$. Two matrices with the same column span and number of columns differ by invertible column operations, as is seen by matching bases of the kernels and complements of the maps they define. After alignment let $S$ be the common span and $j=\dim S$. The remaining labels preserve $S$. The free $D'$ adds exactly the arrays with all columns in $S$. It remains to compare in $(K^z/S)^{e-k}$ by
\begin{equation*}
                         [V']\longmapsto [L_g V'E_g+f_g].
\end{equation*}
This rule is independent of the correction over $g$ and composes exactly. Indeed these classes parametrize the pure orbits with first span $S$ by \eqref{eq:named-column-image}. The action is affine. In units of $[K:\F_p]$ the combined charge is
\begin{equation}\label{eq:named-column-charge}
                         zj+(z-j)(e-k)\Le ze ,
\end{equation}
since $j\Le k$. This includes the empty parts and rank zero.
\end{proof}

% PP Pseudo-Proofs/5_positions/9_named.md#5_positions/9_named::thm::dimension
\begin{proposition}\label{prop:prime-dimension}
A cyclic comparison of prime dimension $m$ reduces to ordinary comparisons on irreducible projective modules under subgroups of the same label group. Their charges sum to at most $m$. All other work and each intermediate representation have polynomial size and cost in the explicit data.
\end{proposition}
\begin{proof}
Compute the radical, blocks and flags by Proposition~\ref{prop:algebra-cost}. Begin modulo $V_0$ with every label. In \eqref{eq:named-fiber} apply Lemma~\ref{lem:named-offset} and process the blocks of Lemma~\ref{lem:named-columns} successively. After each success translate the target by a corrected inverse and keep the source stabilizer on labels. Central idempotents separate pure choices across blocks. Thus a solution in the quotient by $W_0$ lifts through the whole layer. Recompute units modulo $V_{i+1}$ for the source generators and the representative by Lemma~\ref{lem:named-operations}. This also handles $\bar B=0$.

Apply Lemmas~\ref{lem:named-sections} and~\ref{lem:named-affine} to the two tests in each block. By \eqref{eq:section-charge} and \eqref{eq:named-column-charge} the sum of the charges in a layer is at most $\dim_{\F_p}\bar B\Le\dim_{\F_p} B$. The layers total $m$. The flags and lists of blocks have polynomial length, and zero charges require no requests. Compress the group on the original domains and evaluate the next actions on the new generators. At the end compute the unit on the original module.
\end{proof}
\fi

\section{Passing through a central kernel}\label{sec:central-kernel}
\ifoutline\else
% PP Pseudo-Proofs/5_positions/10_kernels.md#5_positions/10_kernels::def::image
Suppose we are given a surjection $\pi:H\to H'$ with kernel $N_1$ and a normal $p$-subgroup $D$ of $H$ such that
\begin{equation}\label{eq:central-kernel}
              D\Le N_1,\qquad N_1/D\Le Z(H/D),\qquad |N_1/D|\Le M .
\end{equation}
The maps, kernels and lifts are available on the permutation presentations. A request on a subgroup of $H'$ may equally be made on its full preimage under a supplied surjection from a new group. Inflate the action and project the answer. In this direction there is no further comparison to make. It is the passage from $H$ to $H'$ that requires work.

% PP Pseudo-Proofs/5_positions/10_kernels.md#5_positions/10_kernels::lem::commutators
\begin{lemma}\label{lem:central-commutators}
In an irreducible projective comparison over $K$ under $L\Le H$, the group $D\cap L$ acts projectively trivially. One can compute $L_0\trianglelefteq L$ of index at most $M$ such that the lifts of $N_1\cap L_0$ commute with all lifts of $L_0$. The cost including a transversal is polynomial in $M$ and the data.
\end{lemma}
\begin{proof}
For the proof take the finite group of pairs of labels and all their lifts over $K$. The preimage of $D\cap L$ is an extension of a $p$-group by central scalars of order prime to $p$. A Sylow $p$-subgroup maps isomorphically onto $D\cap L$ and generates the preimage together with the scalars. Thus it is the unique such Sylow subgroup. It is normalized by the whole lift group. Its fixed vectors include a nonzero one by counting orbits modulo $p$. The fixed space is invariant under all lifts, so it is the whole module.

Put $A=(N_1\cap L)/(D\cap L)$. For $g\in L$ and $a\in A$, commute a lift of $g$ with a lift of a representative of $a$. This gives a scalar by \eqref{eq:central-kernel} and the first assertion. It is independent of choices and multiplicative in both arguments because the commutators are central. We obtain a homomorphism
\begin{equation}\label{eq:central-pairing}
                       L\longrightarrow\Hom(A,K^\times).
\end{equation}
There are at most $|A|$ such characters. Distinct characters are linearly independent as functions on $A$, by translating a shortest dependence by an element separating two characters and subtracting a multiple. Evaluate \eqref{eq:central-pairing} on generators of $A$ and traverse the image, lifting its generators from $L$. Its kernel $L_0$ has the required properties. This construction never lists the scalar group.
\end{proof}

% PP Pseudo-Proofs/5_positions/10_kernels.md#5_positions/10_kernels::lem::eigenvalues
\begin{lemma}\label{lem:central-splitting}
One extension of $K$ of degree at most $M^2$ splits the eigenvalues of all the lifts of $N_1\cap L_0$. It can be constructed in time polynomial in $M$ and the data.
\end{lemma}
\begin{proof}
Put $\ell=|(N_1\cap L_0)/(D\cap L_0)|$ and write $\ell_0$ for its prime-to-$p$ part. The $\ell$-th power of each kernel lift is scalar. Its eigenvalues therefore satisfy $X^{\ell_0}=c$ for a nonzero $c\in K$, using inverse Frobenius in $K$. For $q=|K|$ choose $1\Le u\Le\ell_0$ with $q^u\equiv1\bmod\ell_0$, taking $u=1$ if $\ell_0=1$. In the degree $u$ extension all $\ell_0$-th roots of unity are present. On the roots of each such equation the $q^u$-power map multiplies by a fixed $\ell_0$-th root of unity. Its $\ell_0$-th iterate fixes every root. Thus one extension of degree $u\ell_0\Le M^2$ works for all the scalars $c$. Construct it by Lemma~\ref{lem:field-extension}. There is no need for diagonalizability.
\end{proof}

% PP Pseudo-Proofs/5_positions/10_kernels.md#5_positions/10_kernels::thm::kernel
\begin{proposition}\label{prop:kernel-dimension}
Under \eqref{eq:central-kernel}, a cyclic comparison of prime dimension $m$ reduces to cyclic comparisons on subgroups of $H'$ whose prime dimensions $m_j$ satisfy
\begin{equation}\label{eq:kernel-charge}
                              \sum_j m_j\Le M^3m .
\end{equation}
This includes all translates. The remaining work is polynomial in $M$ and the data. The answer in $H$ consists of the full coset and a unit on success.
\end{proposition}
\begin{proof}
Apply Proposition~\ref{prop:prime-dimension} once. In each irreducible comparison under $L$ take the at most $M$ right cosets of $L_0$ in Lemma~\ref{lem:central-commutators}. Translate the target back by the representative of each coset. Extend the two subspaces by Lemma~\ref{lem:central-splitting}. Equality before extension is equivalent to equality afterwards by ranks. The subspace rank over the extended field stays the same. Only the prime dimension increases, by a factor at most $M^2$.

Apply Lemma~\ref{lem:named-sections} on each extended problem. Along the direct subspace and quotient branches the surviving kernel lifts still commute with the current lifts and have split eigenvalues. Both properties pass to invariant subspaces and quotients. At an irreducible endpoint each such kernel lift has a nonzero eigenspace invariant under the whole group. It therefore acts by a scalar. The projective action descends to the image under $\pi$. Compute it by lifting generators, use Lemma~\ref{lem:named-stack} there and take the full preimage of the answer.

The affine branches need a separate argument because Lemma~\ref{lem:named-affine} can bring us back to the prime field. The translation and nonprincipal cases are solved on the original labels. A remaining problem is genuine linear transport of vectors in a simple module under some $L_1\Le L_0$. The normal $p$-subgroup $D\cap L_1$ acts trivially by the fixed-vector argument. The rest of $N_1\cap L_1$ acts by elements of the endomorphism field, by centrality modulo $D\cap L_1$. Use this field as scalars by Proposition~\ref{prop:module-factors}. Its degree times the new dimension is the old prime dimension. No extension of the vector set has taken place here.

After the zero tests compare the two lines over this field in the image using Lemma~\ref{lem:named-stack}. Lift the answer to $L_1$, including its kernel. The original action in the new coordinates is genuine, so we can impose the scalar by Lemma~\ref{lem:line-vector}. Testing the scalar on the image alone could lose valid adjustments.

The two uses of the dimension estimates preserve total charge. The only increases were the index $M$ and the extension degree $M^2$, giving \eqref{eq:kernel-charge}. Combine the successful cosets, restore every preceding representative and compute the final correcting unit by Lemma~\ref{lem:named-operations}.
\end{proof}

In \eqref{eq:two-involutions} take $L=\langle[X],[Z]\rangle$, $D=1$ and $N_1=\langle[X]\rangle$. The pairing \eqref{eq:central-pairing} sends $[Z]$ to the character taking $[X]$ to $-1$, so $L_0=N_1$. Restricting to the kernel of the pairing separates the two eigenspaces of $X$ as invariant lines. The proof above allows the same restriction and splitting even when there are many central elements. It leaves open how to make a useful change of group without incurring a large $M$. We first address the related problem of comparing several named positions at once.
\fi
\chapter{Comparing a batch of named positions}\label{ch:named-batches}
\ifoutline\else
Return to the $r$ matrices of Chapter~\ref{ch:simple-factors}. Suppose we decide to examine some of the positions together. Even a short list of vectors on these positions can have many different images. But if two choices induce the same maps on the parts of a comparison that remain to be solved, we can use the same answer for both. Which parts do we need to remember?

Two counts matter here. The order of the group on a batch bounds the length of a local enumeration. The largest order of one element will bound the number of field identifications for which we need a new comparison. Consider a large matrix group. A cyclic subgroup generated by a matrix on $\F_2^r$ lies in the algebra generated by that matrix, of dimension at most $r$ by Cayley--Hamilton. It therefore has at most $2^r$ elements, even in the example where a single position admits at least $2^{r(r-1)/2}$ matrices.
\fi

\section{Two kernels and a common span}\label{sec:named-kernels}
\ifoutline\else
% PP Pseudo-Proofs/5_positions/11_rows.md#5_positions/11_rows::def::batch
\begin{definition}\label{def:named-batch}
In \eqref{eq:named-product} declare some listed positions \emph{active}. The remaining ones and $P$ are \emph{passive}. Give each active position a matrix action $\eta_i:G_i\to\GL_{n_i}(Q_i)$ with central kernel. For a nonempty batch $B$ of active positions put
\begin{equation}\label{eq:batch-log-sizes}
\begin{aligned}
  u_i&=1+\lceil\log|G_i|\rceil,&
  b_i&=\log\max_{g\in G_i}|g|,\\
  u(B)&=\sum_{i\in B}u_i,& b(B)&=\sum_{i\in B}b_i .
\end{aligned}
\end{equation}
Let $K_B$ be the kernel on the whole complement, including the passive part, and $D_B$ the kernel on $B$. Both projections are to the original labels. Define
\begin{equation}\label{eq:literal-kernel}
       D_B^0=\{g\in D_B:\rho(g)\rho(k)=\rho(k)\rho(g)
                                       \text{ for all }k\in K_B\}.
\end{equation}
Use the rows of Definition~\ref{def:frames} on the matrix images in $B$ with frame length at most $4t$ for an integer $t\Ge1$. Include every additional test of at most fourteen vectors in one position and the empty test. The action on the rows uses the actual matrices $\eta_i(g_i)$ and their duals.
\end{definition}

An element of $K_B$ can change only the labels in $B$. An element of $D_B$ can change only the others. If two labels on opposite sides must agree, neither kernel can change them. Even disjoint changes of labels need not commute on vectors, as we saw in \eqref{eq:two-involutions}. This accounts for the restriction in \eqref{eq:literal-kernel}.

% PP Pseudo-Proofs/5_positions/11_rows.md#5_positions/11_rows::lem::bounds
\begin{lemma}\label{lem:batch-orders}
The group $D_B^0$ is normal in $H$, is computable in polynomial time and satisfies
\begin{equation}\label{eq:batch-orders}
              |H/D_B^0|\Le 2^{2u(B)},\qquad
              \max_{z\in H/D_B^0}|z|\Le 2^{2b(B)} .
\end{equation}
\end{lemma}
\begin{proof}
The two kernels commute on labels and are normal. The commutators of their lifts are scalars independent of all lift choices. Conjugation preserves their being one, so $D_B^0$ is normal. As in \eqref{eq:central-pairing} multiplicativity gives an injection
\begin{equation}\label{eq:batch-characters}
                        D_B/D_B^0\lhook\joinrel\longrightarrow
                                      \Hom(K_B,F^\times).
\end{equation}
For the computation, take the span of the lifts of $K_B$ by starting with the identity and closing linearly under multiplication by generator lifts. The scalars in \eqref{eq:projective} do not affect closure. Conjugation by lifts of $D_B$ on this span is a genuine linear action with kernel $D_B^0$. Use Proposition~\ref{prop:quotient-algorithms}.

There are at most $|K_B|$ characters by the independence argument of Lemma~\ref{lem:central-commutators}. Each has order at most the greatest element order in $K_B$, since its cyclic image has a generator with a preimage. Both $K_B$ and $H/D_B$ embed in the product on $B$. Its order is at most $2^{u(B)}$ and each element order at most $2^{b(B)}$. This proves the two bounds by \eqref{eq:batch-characters}. For the second, raise an element to the order of its image in $H/D_B$, then use the order bound in the kernel.
\end{proof}

% PP Pseudo-Proofs/5_positions/11_rows.md#5_positions/11_rows::def::comparison
For $x,y$ in \eqref{eq:named-task} form the spaces
\begin{equation}\label{eq:named-spans}
       U_x=\Span_F\{x\rho(d):d\in D_B^0\},\qquad
       U_y=\Span_F\{y\rho(d):d\in D_B^0\}.
\end{equation}
Call $g$ a preliminary match if $U_x\rho(g)c=U_y$ for some $c\in C^\times$. In a nonempty answer choose one representative $a$ with such a unit $c_a$. Put $z=y(\rho(a)c_a)^{-1}$ and $U=U_x=U_z$. Write $H_1$ for the group preserving $U$ up to a $C$-unit. After alignment we work with $x,z$ and $H_1$, restoring $a$ on the right.

% PP Pseudo-Proofs/5_positions/11_rows.md#5_positions/11_rows::lem::corrected
\begin{lemma}\label{lem:named-corrected}
Every solution is a preliminary match. We can find the entire preliminary coset or certify emptiness in $2^{O(u(B))}N^{O(1)}$ bit operations. Within the same bound we can give corrected lifts $s(g)$ on $U$ for generators of $H_1$, modulo the units of
\begin{equation}\label{eq:span-corrections}
                        A_0=\{c|_U:c\in C,\ Uc\subseteq U\}.
\end{equation}
Every $A_0$-unit lifts to a preserving $C$-unit. For $D_B^0\Le H_1$ we may take the original lifts on $U$. They commute with the corrected lifts of $K_B\cap H_1$.
\end{lemma}
\begin{proof}
Normality of $D_B^0$ and commutation with $C$ show that $x\rho(g)c=y$ carries $U_x$ to $U_y$. This also proves the assertion $U_z=U_x$ after a preliminary match. Compute the two spans by linear closure. The projective action on subspaces modulo $C^\times$ is genuine. As the two spaces are $D_B^0$-invariant, we can enumerate $H/D_B^0$ by \eqref{eq:batch-orders}. For each choice use Proposition~\ref{prop:unit-test} with one-dimensional auxiliary space. Merge the successful cosets and keep the full preimage.

Restrict the subalgebra of $C$ preserving $U$ to $U$. Its units map onto $A_0^\times$ by Lemma~\ref{lem:unit-lift}. A preserving element invertible in $C$ has preserving inverse by dimension. For $g\in H_1$ choose $c_g$ and set $s(g)=(\rho(g)c_g)|_U$. The full matrix preserves $U$ and normalizes $C$, so $s(g)$ normalizes $A_0$. Two choices over the same label differ by an $A_0$-unit. Products have the same property including any scalar discrepancy. This proves \eqref{eq:lift-law} with algebra $A_0$. For $D_B^0$ we can take $c_g=1$. The last commutation now follows from \eqref{eq:literal-kernel}.
\end{proof}
\fi

\section{The comparison on the complement}\label{sec:named-rows}
\ifoutline\else
On $U$ the values of any operator commuting with all $\rho(d)$, $d\in D_B^0$, are determined by its value on $x$. Indeed \eqref{eq:named-spans} gives a spanning family on which all values are then known. We will use this observation after imposing the following equations.

% PP Pseudo-Proofs/5_positions/11_rows.md#5_positions/11_rows::def::rows
\begin{definition}\label{def:named-rows}
With $A_0$ as in \eqref{eq:span-corrections}, put for each row $\xi$
\begin{equation}\label{eq:named-algebras}
                L_\xi=(H_1)_\xi\cap K_B,\qquad
                A_\xi=\sum_{l\in L_\xi}s(l)A_0 .
\end{equation}
The \emph{batch condition} is the preliminary comparison followed in the aligned group by all the equations
\begin{equation}\label{eq:named-relaxation}
                  (xA_\xi)s(g)=zA_{\xi^g},\qquad g\in H_1 .
\end{equation}
The source condition uses $z=x$.
\end{definition}

Here $L_\xi$ stabilizes the whole row, including its extra test. In \eqref{eq:named-algebras} we have a lift algebra as in \eqref{eq:lift-algebra}. It is obtained by closure under $A_0$ and the generator lifts of $L_\xi$. Conjugation transports $A_\xi$ to $A_{\xi^g}$. Each discrepancy in $A_0^\times$ fixes all the submodules of every row algebra setwise. Thus the action on the family of submodules with its row indices is genuine, and its transporter is empty or a coset.

% PP Pseudo-Proofs/5_positions/11_rows.md#5_positions/11_rows::lem::row_image
\begin{lemma}\label{lem:named-image}
Every actual solution satisfies the batch condition. For a reachable ordered pair of rows $(\xi,\gamma)$ the remaining comparison after a row transporter is between cyclic $A_\xi$-submodules with label group
\begin{equation}\label{eq:complement-image}
                     E=(H_1)_\xi/L_\xi,
\end{equation}
on the complement. Its lifts normalize $A_\xi$ and multiply modulo $A_\xi^\times$. The image $R$ of $D_B^0$ is normal in $E$ and fixes all block indices and centers of $A_\xi/\rad A_\xi$ pointwise. The quotient $E/R$ is a section of $H/D_B^0$.
\end{lemma}
\begin{proof}
A solution carrying $x$ to $z$ on the aligned space restricts to the chosen lift times an $A_0$-unit. This proves \eqref{eq:named-relaxation}. If $h\in H_1$ carries $\xi$ to $\gamma$, move the target back to
\begin{equation*}
                      (zA_\gamma)s(h)^{-1}=(zs(h)^{-1})A_\xi .
\end{equation*}
We work in $(H_1)_\xi$ and append $h$ afterwards.

The kernel on the complementary labels in this stabilizer is exactly $L_\xi$. Its lifts are units of $A_\xi$, so fix every $A_\xi$-submodule. This proves descent to \eqref{eq:complement-image} with the stated unit ambiguity. The group $D_B^0$ lies in $H_1$ and fixes all rows. Its original lifts commute with $A_0$ and with the generators used in \eqref{eq:named-algebras} by Lemma~\ref{lem:named-corrected}. Another choice changes the induced automorphism only by an inner one. Thus $R$ fixes the block indices and centers. Finally $E/R$ is a quotient of $(H_1)_\xi/D_B^0$. On restricting to a subgroup of $E$ we use its intersection with $R$, and the assertions persist.
\end{proof}

The ambiguity here is larger than a scalar. A cyclic submodule is well defined under this action. An individual column used to describe it need not be. We now remove the inner changes block by block to obtain ordinary projective actions to which Chapter~\ref{ch:cyclic-spaces} applies.
\fi

\section{One comparison for each field identification}\label{sec:center-arrows}
\ifoutline\else
% PP Pseudo-Proofs/5_positions/11_rows.md#5_positions/11_rows::lem::blocks
\begin{lemma}\label{lem:named-blocks}
Put $A=A_\xi$ and $I=\rad A$. On an invariant subquotient of prime dimension $m_0$ killed by $I$, compare two submodules each of which embeds as a module in a cyclic semisimple $A/I$-module. Use any current subgroup of \eqref{eq:complement-image}. This reduces to cyclic comparisons on complementary subgroups of prime dimensions $m_j\Le m_0$ with
\begin{equation}\label{eq:block-squares}
                     \sum_j m_j^2\Le2^{2b(B)}m_0^2 .
\end{equation}
The remaining work is polynomial in the data and $2^{u(B)}$.
\end{lemma}
\begin{proof}
Compute the blocks of $A/I$ by Proposition~\ref{prop:algebra-cost}. Consider a block $\Mat_e(K)$ occurring with multiplicity $c$ on the subquotient. Its part consists of $c$ by $e$ arrays and has prime dimension $u=ce[K:\F_p]$. The matrix units show that a submodule consists of the arrays with all columns in a prescribed subspace of $K^c$. For each of the submodules in the comparison the rank $j$ of this column space is at most $e$. Indeed a cyclic module in this block is generated by one array with $e$ columns. The rank counts the multiplicity of the simple row module, so the bound holds also for an embedded submodule.

A normalizing lift gives an isomorphism from one block to another, including an identification of their centers fixing $F$. After this field identification the matrix algebra isomorphism is inner by Lemma~\ref{lem:inner-matrix}. Correct the map on arrays by a right unit so that it intertwines the standard matrix units. The resulting map is then the same linear map on every column. The freedom in the inner correction is a scalar. A change in the original lift by an algebra unit is absorbed by the right correction. Thus for the group stabilizing the block and fixing its center pointwise the column action is projective over $K$. In particular its products have only scalar discrepancies. This is the input required in Definition~\ref{def:named-comparison}.

Consider each ordered pair of occurring blocks. Reject pairs with unequal sizes, multiplicities or subspace ranks. For each remaining pair list the attainable center identifications. By Lemma~\ref{lem:named-image} we can compute them from the quotient by $R$, taking the intersection with the current subgroup. If nonempty they form a coset of the image of the source block stabilizer on its center. This is a cyclic group of field automorphisms over $F$. A generator lifts to an element of a subgroup of $E/R$. Its order therefore divides the order of an element of $H/D_B^0$. By the second bound in \eqref{eq:batch-orders}, at most $2^{2b(B)}$ identifications occur for this pair.

For each identification take a representative, move the target back and use the projective action of the block and center stabilizer. Compare the two column spaces by Lemma~\ref{lem:named-stack}. The new prime dimension is
\begin{equation}\label{eq:column-stack}
                         cj[K:\F_p]\Le ce[K:\F_p]=u .
\end{equation}
Rank zero is a direct test. Restore the representative and keep the full answer for this pair and identification, including an empty answer when appropriate.

Only now enumerate the elements of the current quotient by $R$. Each value specifies a target block and a center identification for every source block. Intersect its coset with the stored answers for these choices by Lemma~\ref{lem:named-operations}. The union of the surviving pieces gives the full comparison, since equality on all blocks is equality of the submodules. The action on the submodules is genuine, so we can merge these pieces into one coset whenever nonempty. The enumeration has at most $2^{2u(B)}$ choices by the first bound in \eqref{eq:batch-orders}. It uses no new cyclic comparisons.

For the count let $u_\alpha$ be the prime dimensions of the block parts of the subquotient. In a matched pair $(\alpha,\beta)$ they are equal. Thus by \eqref{eq:column-stack} the square of each new dimension is at most $u_\alpha u_\beta$. Summing over ordered pairs and then allowing all the field identifications gives
\begin{equation*}
            \sum_j m_j^2\Le 2^{2b(B)}
                      \sum_{\alpha,\beta}u_\alpha u_\beta
                        =2^{2b(B)}m_0^2 .
\end{equation*}
The same calculation bounds each individual dimension by $m_0$.
\end{proof}

For example, let $F=\F_2$ and take a block $\Mat_2(\F_4)$ of multiplicity three. Its contribution to the prime dimension is twelve. A column space of rank one in $\F_4^3$ needs a cyclic comparison of prime dimension six. For a given target block the center identification can be the identity or the square map. If both occur, there are two comparisons of dimension six. Every later quotient element taking this block to that target by the square map uses the second answer. It may also have to meet many other conditions. This is why we store the whole answer coset for the square map. A single representative might fail one of the other conditions even when a simultaneous solution exists.
\fi

\section{Lifting one ordered pair of rows}\label{sec:row-lifting}
\ifoutline\else
Lemma~\ref{lem:named-blocks} requires an embedding into a cyclic semisimple module. The intersection of a cyclic module with a radical layer can require many generators. We will remove a submodule common to the two intersections before applying the lemma. The two sizes in \eqref{eq:batch-log-sizes} now play different roles. The orders of the groups bound the local work, while the orders of their elements control the dimensions passed on.

% PP Pseudo-Proofs/5_positions/11_rows.md#5_positions/11_rows::thm::row
\begin{proposition}\label{prop:row-squares}
At a cyclic comparison of prime dimension $m$, the batch condition reduces to cyclic comparisons on subgroups of the complementary product. For one ordered pair of rows each new dimension $m_j$ is at most $m$ and
\begin{equation}\label{eq:row-squares}
                         \sum_j m_j^2\Le 5\cdot2^{2b(B)}m^2 .
\end{equation}
With $R_0$ rows the other work costs $2^{O(u(B))}(R_0N)^{O(1)}$ bit operations. The answer on the original group is empty or one full coset.
\end{proposition}
\begin{proof}
Use Lemmas~\ref{lem:named-corrected} and~\ref{lem:named-image} to align the span and the ordered pair. With $A=A_\xi$, $I=\rad A$, compare the cyclic submodules successively in $U/UI^l$, beginning with the zero quotient. In $U/UI^{l+1}$ put $B_0=UI^l/UI^{l+1}$. The radical kills $B_0$. After alignment modulo $B_0$ let $X,Y$ be the two current cyclic submodules. Then
\begin{equation}\label{eq:row-common}
           Z=X+B_0=Y+B_0,\qquad
           T=ZI\cap B_0=XI\cap B_0=YI\cap B_0 .
\end{equation}
The group preserving the preceding image preserves $Z$ and $T$, since its lifts normalize the algebra and the radical. Moreover $T\Le X\cap Y$. Compare $(X\cap B_0)/T$ and $(Y\cap B_0)/T$ in $B_0/T$. The first embeds in $X/XI$, since the kernel of the quotient map on $X\cap B_0$ is exactly $T$. The other embeds in $Y/YI$. These are the two cyclic semisimple modules we needed. Apply Lemma~\ref{lem:named-blocks}.

After this second alignment let $B_1=X\cap B_0=Y\cap B_0$. Consider the sequence
\begin{equation}\label{eq:row-sections}
       0\longrightarrow B_0/B_1\longrightarrow Z/B_1
                 \longrightarrow Z/B_0\longrightarrow0 .
\end{equation}
Inverting the projections on $X/B_1$ and $Y/B_1$ gives two $A$-linear sections. Transport a section by the inverse lift on its input and the lift on its output, as in Lemma~\ref{lem:named-sections}. Both actions twist the algebra by the same automorphism, so the new section is still $A$-linear. A unit of $A$ acts trivially on every such section by $A$-linearity. Hence the action on sections is genuinely affine on the current label group. Their equality is exactly the remaining condition because both submodules contain $B_1$.

Take one section as origin. Compute by linear equations the space of differences
\begin{equation}\label{eq:row-maps}
                              \Hom_A(Z/B_0,B_0/B_1).
\end{equation}
The module $Z/B_0$ is cyclic by \eqref{eq:row-common}. Evaluation on a generator therefore embeds \eqref{eq:row-maps} into $B_0/B_1$. If the prime dimension of the difference space is $h$ and that of $B_0$ is $m_l'$, we have $h\Le m_l'$. For $h=0$ the sections already coincide. Otherwise use prime coordinates and the linearized affine action \eqref{eq:affine-linear}. Compare the two lines of the section vectors with last coordinate one, using the scalar algebra. The last coordinate forces the scalar to be one. This is one cyclic comparison of dimension $h+1\Le2m_l'$. It is also at most $m$, since $h>0$ requires a nonzero $Z/B_0$ in the same quotient of $U$.

Combining the comparison in $B_0/T$ and the one in \eqref{eq:row-sections} costs at most $(2^{2b(B)}+4)(m_l')^2$ in squared dimensions by \eqref{eq:block-squares}. The $m_l'$ sum to the prime dimension of $U$, at most $m$. This proves \eqref{eq:row-squares} including all restrictions made along the way.

Take full preimages of the answers in the row stabilizers and append the row transporters. For each element of $H_1/D_B^0$ the image of every row is prescribed, since $D_B^0$ fixes all the marks. Intersect its coset with the answers for the prescribed pairs of rows by Lemma~\ref{lem:named-operations}. As for the individual blocks, the union gives a coset or emptiness, now by the genuine family action in \eqref{eq:named-relaxation}. Restore $a$ on the right. There are at most $R_0^2$ ordered pairs and each quotient enumeration has at most $2^{2u(B)}$ choices. The closures, quotients and section coordinates use polynomial linear algebra by Proposition~\ref{prop:algebra-cost}.
\end{proof}
\fi

\section{What remains after the batches}\label{sec:frame-residual}
\ifoutline\else
We have charged the new comparisons for one ordered pair. The next task is to choose batches so that each new comparison omits a substantial part of the group and the tests together remove all small perfect subgroups on the active positions. These two requirements lead to a common set of positions in every batch at a node, with room to add a few more positions.

% PP Pseudo-Proofs/5_positions/12_tree.md#5_positions/12_tree::def::tree
\begin{definition}\label{def:frame-tree}
In Definition~\ref{def:named-batch} suppose that the active actions satisfy
\begin{equation}\label{eq:active-width}
      n_i\lceil\log Q_i\rceil\Le\mathfrak r_0,\qquad
                  \log|G_i|\Le C n_i^2\log Q_i .
\end{equation}
Take integers $\mathfrak r_0\Ge\max(3,\lceil\log(s+2)\rceil)$ and $1\Le t\Le\mathfrak r_0$. For one \emph{frame tree} set
\begin{equation}\label{eq:frame-cutoff}
\begin{aligned}
        A&=\sum_{i\text{ active}}u_i,&
        e&=\max\bigl(\{0\}\cup\{u_i:i\text{ active}\}\bigr),\\
        v&=\mathfrak r_0(t+1),&
        M_0&=\max(1,2e,\lceil\sqrt{Av}\rceil).
\end{aligned}
\end{equation}
Keep these parameters fixed in the tree. At a node with remaining active set $I$ its \emph{remaining mass} is $\sum_{i\in I}u_i$. Every node retains all the passive positions.
\end{definition}

At remaining mass at most $M_0$, enumerate the actual image on the remaining active positions. For each coset of its kernel move the target back to the kernel, which embeds in the passive product. This requires at most $2^{M_0}$ passive comparisons, with the same module and algebra. If there are no active positions there is just one comparison. Restore and merge the answers by Lemma~\ref{lem:named-operations}.

Otherwise add active positions until their accumulated mass first reaches $M_0/2$. This gives a seed of mass between $M_0/2$ and $M_0$ since $e\Le M_0/2$. Take every batch consisting of this seed and at most $4t$ other active positions. Use all the rows in Definition~\ref{def:named-batch}. The complementary comparisons of Proposition~\ref{prop:row-squares} are the children of the node.

% PP Pseudo-Proofs/5_positions/12_tree.md#5_positions/12_tree::def::gap
\begin{definition}\label{def:movement-gap}
For a subgroup $Y$ with projections $Y_i$ put
\begin{equation}\label{eq:active-movement}
        g_{\mathrm{act}}(Y)=\sum_{i\in I}
        \operatorname{mov}_{\F_{Q_i}^{\,n_i}}\bigl(\eta_i(Y_i)\bigr).
\end{equation}
A label group satisfies the \emph{movement gap} if $g_{\mathrm{act}}(Y)>4t$ for every nontrivial perfect subgroup $Y$ trivial on all passive positions, including $P$. A \emph{residual comparison} keeps the module and algebra with this restriction on the group.
\end{definition}

% PP Pseudo-Proofs/5_positions/12_tree.md#5_positions/12_tree::lem::separation
\begin{lemma}\label{lem:batch-separation}
At a node of mass greater than $M_0$, intersect the answers to all batch conditions in the current label group. The intersection contains every solution. If it is $Sa$, every perfect subgroup $Y\Le S$ trivial on the passive part with $g_{\mathrm{act}}(Y)\Le4t$ preserves $xC$.
\end{lemma}
\begin{proof}
Necessity follows from Lemma~\ref{lem:named-image}. The group $S$ satisfies the source conditions for every batch. To see this take the difference of two matches in each batch. The preliminary representatives cancel up to preserving units and \eqref{eq:named-relaxation} is a genuine family transporter. In an active position where $\eta_i(Y_i)$ is trivial the perfect image $Y_i$ lies in the central kernel and is trivial. Every other position contributes at least one to \eqref{eq:active-movement}. Thus some batch $B$ contains the whole support, by adjoining to its seed all the remaining positions of that support. For this batch $Y\Le H_1\cap K_B$.

For $y_0\in Y$ and any row $\xi$ the source equation gives
\begin{equation*}
                             xs(y_0)\in xA_{\xi^{y_0}} .
\end{equation*}
Take an operator in this last algebra agreeing with $s(y_0)$ on $x$. Both commute literally with the $D_B^0$ lifts on $U$, by Lemma~\ref{lem:named-corrected} and \eqref{eq:named-algebras}. Agreement on $x$ is therefore agreement on all of \eqref{eq:named-spans}. Since the rows are permuted we obtain the operator inclusions
\begin{equation}\label{eq:all-row-operators}
                            s(Y)\subseteq\bigcap_\xi A_\xi .
\end{equation}

Work inside $H_1\cap K_B$. For the active matrix images of $Y$ mark bases of the difference spaces and of the annihilators of the fixed spaces. This needs at most $4t$ marks. Let $L$ be the stabilizer of this frame in $H_1\cap K_B$. The matrix images of $Y$ and $L$ commute as in Lemma~\ref{lem:frame-separation}. The common matrix kernel there is central, since the complement is fixed trivially and each $\eta_i$ has central kernel. Commutation with a fixed element of $L$ thus gives a homomorphism from $Y$ to that central kernel. Perfection makes it trivial. We have actual commutation of the labels.

A map of a subgroup of $L$ onto a nonabelian simple group kills its intersection with the common matrix kernel. It factors through one matrix projection by Lemma~\ref{lem:perfect-image}. Lemma~\ref{lem:fourteen} supplies an additional tuple giving a proper image. In $H_1\cap K_B$ these row stabilizers are exactly the $L_\xi$ of \eqref{eq:named-algebras}. Therefore Proposition~\ref{prop:algebra-separation} with algebra $A_0$ applies to \eqref{eq:all-row-operators} and gives $s(Y)\subseteq A_0^\times$. Lift these units by Lemma~\ref{lem:named-corrected} and undo the corrections. Each label of $Y$ carries $x$ to itself up to a $C$-unit, as claimed.
\end{proof}

% PP Pseudo-Proofs/5_positions/12_tree.md#5_positions/12_tree::lem::residual
\begin{lemma}\label{lem:one-residual}
In Lemma~\ref{lem:batch-separation} let $K$ be generated by the indicated perfect subgroups. We can find $K$ and a supplement $J\Le S$ satisfying the movement gap in $2^{O(v)}N^{O(1)}$ bit operations. The remaining work on $Sa$ requires only one residual comparison, under $J$.
\end{lemma}
\begin{proof}
Take the kernel $S_0$ on the passive coordinates and its image in the active matrix representations. The map from $S_0$ has central kernel. On the image form the join of the perfect subgroups with movement at most $4t$ using Lemma~\ref{lem:frame-generation} with length $4t$. Take the terminal derived group of the preimage of the join.

Indeed each perfect subgroup downstairs lifts by the terminal derived group of its own preimage, still mapping onto it and with the same movement. Thus $K$ maps onto the whole join downstairs. It is perfect, since it is generated by perfect groups. It is normal in $S$ by invariance of the passive kernel and the movement dimensions. The full preimage modulo $K$ is solvable since the remaining kernel is central. Hence the terminal derived group just constructed is exactly $K$. The active matrix images can be represented on their vector domains, of sizes at most $2^{\mathfrak r_0}$. Each mark including its position takes $O(\mathfrak r_0)$ bits. The frame count and the enlarged permutation work therefore fit the asserted bound.

By Proposition~\ref{prop:quotient-algorithms} find $J$ with $S=KJ$ and $K\cap J$ nilpotent. Any perfect subgroup of $J$ violating the gap lies in this intersection and is trivial. By Lemma~\ref{lem:batch-separation} the success of $kja$ for $k\in K$, $j\in J$ depends just on $ja$. Translate the target back by $a^{-1}$ and compare once on $J$. Adjoin $K$ to the successful source subgroup in $J$ and restore $a$ on the right. This recovers all solutions.
\end{proof}
\fi

\section{The total weight of a tree}\label{sec:frame-tree}
\ifoutline\else
The visits to the complement and the residual comparison follow different rules. A complementary visit has fewer positions. The residual comparison can have all the positions, but its group now satisfies Definition~\ref{def:movement-gap}. We count the former within the tree and leave the latter for a change of group.

% PP Pseudo-Proofs/5_positions/12_tree.md#5_positions/12_tree::thm::frame_tree
\begin{proposition}\label{prop:frame-tree}
Let the root have prime dimension $m>0$. Give each node with active set $I$ the weight
\begin{equation}\label{eq:frame-weight}
                   \Psi=(m')^2\,2^{c_0+\sum_{i\in I}c_i},
               \qquad c_i\Ge2b_i,\quad c_0\Ge0 ,
\end{equation}
where $m'>0$ is its prime dimension. Fix the position weights and the passive weight $c_0$ for the tree. Then
\begin{equation}\label{eq:frame-sum}
                    \sum_{\text{nodes}}\Psi
                      \Le\Psi_{\mathrm{root}}\,2^{O(v+Av/M_0)} .
\end{equation}
At each node there is at most one residual comparison of the same weight outside the tree, or at a terminal node at most $2^{M_0}$ passive comparisons instead. Apart from these and the children the bit cost at one node is
\begin{equation}\label{eq:frame-work}
                        2^{O(M_0+te+v)}N^{O(1)}.
\end{equation}
No individual child has larger prime dimension than its parent.
\end{proposition}
\begin{proof}
At a terminal node use the enumeration following \eqref{eq:frame-cutoff}. Otherwise there are at most $(s+1)^{4t}$ ways to complete the seed, padding a list as needed. A frame and its extra test use $O(v)$ bits, including positions and the distinction between a vector and a linear form. Thus there are $2^{O(v)}$ batches and ordered row pairs in total. The mass of each batch is at most $M_0+4te$. Proposition~\ref{prop:row-squares} and the coset operations of Lemma~\ref{lem:named-operations} give \eqref{eq:frame-work}. Lemma~\ref{lem:one-residual} gives the final comparison when the intersection is nonempty.

Every child omits the entire batch $B$. For one ordered pair its children's squared dimensions total at most $5\cdot2^{2b(B)}(m')^2$ by \eqref{eq:row-squares}. The exponent removed from \eqref{eq:frame-weight} is at least $2b(B)$. Thus these child weights sum to at most $5\Psi$. All children together cost a factor $2^{O(v)}$ in weight, and each dimension is at most $m'$.

A complementary edge removes at least $M_0/2$ in mass, so the depth is at most $2A/M_0$. Summing the weight bound over levels gives \eqref{eq:frame-sum}, including the root. Zero-dimensional cases are settled at the parent. The terminal enumerations occur only at leaves, and taking a residual comparison ends the current direction of the tree. These operations make no further children in this count. Each returned answer is a compressed coset or emptiness, with a correcting unit recovered by Lemma~\ref{lem:named-operations} on success.
\end{proof}

The factor $te$ in \eqref{eq:frame-work} comes from the possible extra positions alongside the seed. It is a local expense. The quantity we must pay again on passing from one tree to another is the exponent in \eqref{eq:frame-sum}. To control that repetition we need a description of the groups left by Lemma~\ref{lem:one-residual}. We begin with groups whose nonabelian simple sections all have small order.
\fi
\ifoutline
  \clearpage
  \OutlineHeading{Part VI (continued)}{Quasipolynomial dependence on the degree}
\else
  \addtocontents{toc}{\protect\NextContentsPage}
\fi
\chapter{Small simple sections}\label{ch:small-sections}
\ifoutline\else
At the end of a frame tree we can be left with the original list of positions. The new information is a restriction on the perfect subgroups still allowed to act. If the group on the passive positions is solvable, this restriction applies to every nontrivial perfect subgroup. The movement estimates of Chapter~\ref{ch:movement} then bound the total order of the simple groups we need to keep. Our first task is to turn that estimate into a new list of matrices.

A direct sum of several copies of one natural module illustrates what a change of list can accomplish. All the copies may carry the same matrix, and then a single position suffices. In a general action there may be no visible copies of this kind. We shall look for simultaneous simple quotients and replace their preimages by groups that still remember the maps to the old comparison. We will first do this a bounded number of times.
\fi

\section{Which simple coordinates to retain}\label{sec:retained-coordinates}
\ifoutline\else
% PP Pseudo-Proofs/5_positions/13_products.md#5_positions/13_products::def::change
Let $J$ be a residual label group as in Definition~\ref{def:movement-gap}, with $\mathfrak r_0,t$ as in Definition~\ref{def:frame-tree}. Take every listed position active, leaving just the solvable permutation group $P$ passive. The matrix actions in \eqref{eq:active-width} have central kernels and $Q_i$ is a power of the characteristic $p$ of the cyclic comparison. For this change of group put
\begin{equation}\label{eq:residual-sizes}
\begin{aligned}
   w_i&=n_i\lceil\log Q_i\rceil,&
   W&=\sum_i w_i,\\
   U&=\sum_i n_i^2\log Q_i,&
   \lambda&=\log(\mathfrak r_0+2).
\end{aligned}
\end{equation}
Here $U\Le\mathfrak r_0 W$. Every perfect subgroup projects trivially to $P$. The common matrix kernel in $J$ is solvable, since it embeds in $P$ times a product of centers.

% PP Pseudo-Proofs/5_positions/13_products.md#5_positions/13_products::lem::socle
\begin{lemma}\label{lem:retained-socle}
Write $R=\rad(J)$ for the solvable radical, let $\soc(J/R)=\prod_{j=1}^k T_j$ be decomposed into simple coordinates, and let $L$ be its preimage. Then
\begin{align}
      k&\Le C W\lambda/t,& \sum_j\log|T_j|&\Le C U/t,\label{eq:retained-orders}\\
      \sum_j\log\mu(T_j)&\Le C W,&
             \log\mu(T_j)&\Le\mathfrak r_0,\label{eq:retained-index}\\
      \log[J:L]&\Le C W\lambda^2/t .&&\label{eq:retained-top}
\end{align}
One can retain nonalternating coordinates with $\mu(T_j)>(\mathfrak r_0+2)^{16}$ and a large classical model for each, with total log order $O(W(1+\lambda^3/t))$ for the discarded coordinates.
\end{lemma}
\begin{proof}
Apply Proposition~\ref{prop:joint-movement} to $L\to\prod_j T_j$. Use the families of Lemma~\ref{lem:perfect-blocks}, taking $b_j=\lfloor a_j/5\rfloor$ disjoint five-letter blocks whenever $T_j=A_{a_j}$. The same perfect subgroups work in all the matrix actions. Each has nontrivial image in the socle, so its movement exceeds $4t$. Since $b_j\Ge1$, summing \eqref{eq:plain-movement} and \eqref{eq:joint-movement} gives
\begin{equation}\label{eq:retained-blocks}
        4tk\Le4t\sum_j b_j\Le28\sum_i n_i\log n_i,\qquad
        4t\sum_j\log|T_j|\Le C_1 U .
\end{equation}
This proves \eqref{eq:retained-orders}.

Take an $L$-composition series at each position over its given field. For a factor $X$ let $J_X$ be the set of coordinates on which the action kernel in $L$ projects trivially. The kernel image in the socle is a normal subproduct. Each $j$ belongs to some $J_X$. Otherwise every kernel would map onto $T_j$, and so would their intersection by Lemma~\ref{lem:perfect-image}. Yet the common kernel acts by unitriangular matrices along the series and has solvable kernel on all the matrices.

The image on $X$ maps onto $\prod_{j\in J_X} T_j$ simultaneously. Thus, for $k_X=|J_X|>0$ and $X$ at position $i$, \eqref{eq:field-rank} gives
\begin{equation*}
        \sum_{j\in J_X}\log\mu(T_j)
            \Le C_2 k_X2^{-k_X/14}(\dim X)\log Q_i .
\end{equation*}
The factor preceding the dimension is bounded. Add over the composition series. For an individual $j$ take a detecting $X$ and use the action on its vectors in \eqref{eq:simple-section-index}. This gives $\log\mu(T_j)\Le n_i\log Q_i$ and completes \eqref{eq:retained-index}.

For the top group use the proof of Lemma~\ref{lem:upper-action} with a solvable common matrix kernel. On each whole position the kernel in $L$ is normal in $J$. At least one such kernel projects trivially on any given $T_j$ and therefore on its entire $J$-orbit. Thus the sum of the log orders in one orbit is at most $\mathfrak r_0^2$. Permuting the factors costs at most $2k\log\mathfrak r_0$ in log order. The kernel on their indices modulo the socle embeds in the product of the outer automorphism groups. By \eqref{eq:compact-action} each has order at most $3\log\mu(T_j)\Le3\mathfrak r_0$. This bounds the full index in \eqref{eq:retained-top}, including the solvable part.

The multiplicities in \eqref{eq:retained-blocks} now allow us to discard all alternating coordinates. For $T_j=A_{a_j}$ a detecting position and Lemma~\ref{lem:alternating-lift} give $a_j\Le63\mathfrak r_0$. Since $a_j\Le9b_j$, we have $\log|A_{a_j}|\Le a_j\log a_j=O(b_j\lambda)$. The total log order of these coordinates is therefore $O(W\lambda^2/t)$.

For every other simple group \eqref{eq:simple-order} gives $\log|T|=O(\log^2\mu(T))$. The coordinates at or below the index cutoff cost $O(k\lambda^2)$. Apply Proposition~\ref{prop:linear-model} to the others. If it certifies $\log|T|=O(\log\mu(T))$, discard this coordinate as well. Those discarded in the last step cost $O(W)$ by \eqref{eq:retained-index}. For all these tests the individual groups have order at most $2^{\mathfrak r_0^2}$ by the orbit argument. On a table one tests alternating types by identifying generating pairs, and finds a subgroup of least index by the four-generator search in Lemma~\ref{lem:compact-action}. This gives the stated selection.
\end{proof}
\fi

\section{The solvable kernel of a perfect group}\label{sec:residual-kernel}
\ifoutline\else
The retained coordinates are quotients. The labels of the comparison live in their preimages, which may have large solvable kernels. To use the new matrices we need to know how much of such a kernel can fail to commute with a perfect lift.

% PP Pseudo-Proofs/5_positions/13_products.md#5_positions/13_products::lem::central
\begin{lemma}\label{lem:large-index-central}
Suppose $F$ is perfect, $N\trianglelefteq F$ is solvable and $F/N=T$ is nonabelian simple. On an absolutely simple module of dimension $a$ with $\mu(T)>a^2$, the subgroup $N$ acts by scalars.
\end{lemma}
\begin{proof}
Every nontrivial image of $F$ has $T$ as a quotient. Indeed a proper normal kernel mapping onto $T$ would leave a solvable perfect quotient. Thus every permutation action of $F$ on at most $a^2$ points is trivial by \eqref{eq:simple-section-index}. Extend scalars to an algebraic closure and write $B$ for the matrix image, $R_1$ for the image of $N$. Unless $B=1$ we have $B/R_1\simeq T$. An abelian normal subgroup of $B$ acts semisimply by the translate argument of Lemma~\ref{lem:primitive-linear}. Its isotypic summands number at most $a$ and cannot be permuted nontrivially. By irreducibility there is just one and the subgroup acts by scalars.

The scalar subgroup $Z$ of $B$ lies in $R_1$ by centerlessness of $T$. If $R_1>Z$, choose a minimal nontrivial normal subgroup $U_1/Z$ of $B/Z$ in $R_1/Z$. It is elementary abelian and $Z(U_1)=Z$, since the center is an abelian normal subgroup of $B$. The commutator pairing and the independent representatives in the proof of \eqref{eq:primitive-dimensions} give $|U_1/Z|\Le a^2$. Hence $B$ acts trivially on $U_1/Z$. Commutation with each $u\in U_1$ is now a homomorphism $B\to Z$, trivial by perfection. This makes $U_1$ central, contradicting $Z(U_1)=Z$.
\end{proof}

% PP Pseudo-Proofs/5_positions/13_products.md#5_positions/13_products::lem::cross
\begin{lemma}\label{lem:cross-model}
Let $T$ have a large classical model of natural dimension $h$ over a field of size $Q$. If $T$ has a faithful linear representation in dimension $a$ in a different characteristic, then $h\log Q=O(\log(a+2))$.
\end{lemma}
\begin{proof}
Use the first-row subgroup of Lemma~\ref{lem:classical-row}. In the new characteristic its order is invertible, so its matrices are simultaneously diagonalizable over an algebraic closure. A nontrivial additive character of $\F_q$ is obtained from a nonzero prime-field functional and a root of unity of order $\operatorname{char}\F_q$. The normalizer acts transitively on all nonzero characters of the row subgroup exactly as in \eqref{eq:row-index}. Faithfulness forces one, hence all, to occur. Thus $q^{j-1}-1\Le a$ with $j-1\Ge h/4$ and $Q\Le q^2$.
\end{proof}

% PP Pseudo-Proofs/5_positions/13_products.md#5_positions/13_products::lem::commuting
\begin{lemma}\label{lem:residual-components}
For each retained coordinate let $F_j$ be the terminal derived group of its pure preimage in $L$. It is perfect, maps onto $T_j$ and satisfies
\begin{equation}\label{eq:commuting-radical}
                            [F_j,R]\trianglelefteq L,\qquad
                            [F_j,R]\text{ is a }p\text{-group}.
\end{equation}
The group $T_j$ has a faithful ordinary linear representation in characteristic $p$ of dimension at most $\mathfrak r_0^2$.
\end{lemma}
\begin{proof}
The pure preimage is normal in $L$ and maps onto a perfect group. Hence $F_j$ is normal in $L$ and still maps onto $T_j$. On each simple layer of an active matrix space for $L$ extend to an algebraic closure. This gives a semisimple module by the Frobenius argument of Proposition~\ref{prop:irreducible-rank}. Restricting to the normal subgroup $F_j$ again gives a semisimple module. On each of its simple constituents $F_j\cap R$ acts by scalars by Lemma~\ref{lem:large-index-central}, since $\mu(T_j)>\mathfrak r_0^2$.

For $r\in R$ the commutators with $F_j$ belong to $F_j\cap R$. In this restriction their images centralize the image of $F_j$. Commutation with $r$ therefore gives a homomorphism on $F_j$ with abelian image in the block scalars and is trivial. This uses that $r$ normalizes $F_j$ and requires no individual summand to be preserved by $r$.

Put $D_j=[F_j,R]$. It projects trivially to $P$. Its matrix images are unitriangular along the original $L$-series, hence $p$-groups. The common matrix kernel in $D_j$ lies in $Z(J)$ by centrality of the slot kernels. It and a Sylow $p$-subgroup $D'_j$ fill $D_j$, so $D'_j$ is unique and normal in $L$. Modulo $D'_j$ the commutators with each $r\in R$ are central and vanish by perfection of $F_j$. Thus $D_j=D'_j$, proving \eqref{eq:commuting-radical}.

Some simple constituent used above has nontrivial $F_j$-image. Otherwise every matrix image of $F_j$ would be solvable, forcing the perfect group $F_j$ to be trivial since the common kernel is solvable. The nontrivial image is perfect with scalar kernel over $T_j$. Its center is exactly that kernel. Conjugation on the linear span of its matrices gives the faithful representation of $T_j$, of dimension at most $\mathfrak r_0^2$. Only the existence of this representation is needed.
\end{proof}
\fi

\section{A product mapping onto the quotient}\label{sec:small-product}
\ifoutline\else
The perfect central covers in the old group and in the matrix model may differ. We keep both. A pair of elements, one in each cover, is allowed precisely when their images in the simple group agree.

% PP Pseudo-Proofs/5_positions/13_products.md#5_positions/13_products::thm::product_change
\begin{proposition}\label{prop:small-change}
Under the assumptions of \eqref{eq:residual-sizes}, one can construct $B\Le J$, a normal $p$-subgroup $D$ of $B$ and a surjection
\begin{equation}\label{eq:small-change}
        \alpha:R\times\prod_j G'_j\longrightarrow B/D,\qquad
           \log[J:B]=O\bigl(W(1+\lambda^3/t)\bigr).
\end{equation}
Here $R$ is solvable on the current domains. Each listed $G'_j$ maps onto a nonalternating simple section $T_j$ of $J$ with central kernel, and acts with central kernel by matrices of dimension $h_j$ over a field of size $Q'_j$ in characteristic $p$. With $w'_j=h_j\lceil\log Q'_j\rceil$ we have
\begin{align}
  \log|T_j|\Le h_j^2\log Q'_j&\Le64\log|T_j|,&
              w'_j&=O(\log\mu(T_j)),\label{eq:small-matrix}\\
                 \log|G'_j|&=O(\log|T_j|),&
       \log\max_{g\in G'_j}|g|&=O(w'_j),\label{eq:small-orders}\\
        W'=\sum_j w'_j&=O(W),&
        U'=\sum_j h_j^2\log Q'_j&=O(U/t).\label{eq:small-contraction}
\end{align}
A common width and log position bound $\mathfrak r'_0=O(\mathfrak r_0)$ suffices. Construction before enumerating cosets costs $2^{O(\mathfrak r_0^2)}N^{O(1)}$ bit operations. In each right coset of $B$ a cyclic comparison of prime dimension $m$ reduces to cyclic comparisons on subgroups of the new product of total prime dimension at most $m$.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:retained-socle}. For a retained model in characteristic different from $p$, Lemmas~\ref{lem:residual-components} and~\ref{lem:cross-model} give $h\log Q=O(\lambda)$. Thus $\log|T|\Le h^2\log Q=O(\lambda^2)$. Discard all such coordinates at a further cost in log order of $O(k\lambda^2)=O(W\lambda^3/t)$ by \eqref{eq:retained-orders}. Let $B$ be the preimage in $L$ of the remaining subproduct. The discarded orders and \eqref{eq:retained-top} prove the index estimate in \eqref{eq:small-change}.

For the remaining coordinates take
\begin{equation*}
                   D=\prod_j[F_j,R],\qquad Q_j^*=F_jD/D .
\end{equation*}
The subgroup $D\Le R$ is a normal $p$-subgroup of $L$ by \eqref{eq:commuting-radical}. In $B/D$ the group $Q_j^*$ commutes with $R/D$. Its kernel over $T_j$ is therefore central, and by centerlessness of $T_j$ it equals $Z(Q_j^*)$. Distinct $Q_j^*$ commute. Indeed they are normal and their commutators belong to their intersection, contained in $R/D$ and central in each. Commuting with a fixed element of one of the groups now gives an abelian-valued homomorphism on the other, trivial by perfection. Together with $R/D$ these groups generate $B/D$ since they cover $B/R$.

Let $\widetilde T_j\Le\GL_{h_j}(Q'_j)$ be the model from Proposition~\ref{prop:linear-model}. Form the fiber product
\begin{equation}\label{eq:paired-model}
               G'_j=Q_j^*\times_{T_j}\widetilde T_j
              =\{(a,b):a\text{ and }b\text{ have equal image in }T_j\}.
\end{equation}
Both projections are onto with central kernels. The second gives the matrix action at position $j$. For $\alpha$ multiply the first projections in $B/D$ with the image of $R$. These images commute across factors even if they share central elements. They generate $B/D$, so this homomorphism is onto.

The center of a perfect central cover of $T_j$ has order at most that of its Schur multiplier. By \citet[end of Section~2]{NS06} this is bounded by $48$ outside the linear and unitary series, and by the rank plus one in those series apart from finitely many exceptions. Thus $|Z(Q_j^*)|=O(h_j+1)$. In particular
\begin{equation}\label{eq:paired-order}
         |G'_j|=|Z(Q_j^*)|\,|\widetilde T_j|,\qquad
         |g|\Le |Z(Q_j^*)|(Q'_j)^{h_j}\quad(g\in G'_j).
\end{equation}
For the element bound project to the second coordinate. The powers of one matrix lie in the unital algebra it generates, of dimension at most $h_j$ by Cayley--Hamilton. A power in the kernel then has order at most its size. We obtain \eqref{eq:small-matrix} and \eqref{eq:small-orders} by \eqref{eq:classical-efficiency}. Sum using \eqref{eq:retained-orders} and \eqref{eq:retained-index} to get \eqref{eq:small-contraction}. Each new width is $O(\mathfrak r_0)$, and the number of positions is at most $k=O(W\lambda/t)$ with $W\Le s\mathfrak r_0$. Thus the logarithm of the new count plus two is also $O(\mathfrak r_0)$. An empty list is allowed.

It remains to specify the module action in the new product. In a right coset $Bb$ move the target back by $b^{-1}$. The given action restricts to $B$. To see the relation between the two groups, consider
\begin{equation}\label{eq:change-graph}
       \{(a,g)\in B\times(R\times\prod_jG'_j):aD=\alpha(g)\}.
\end{equation}
Both projections are onto. The action pulls back through the first projection and the kernel of the second is $D\times1$. Equivalently, apply Proposition~\ref{prop:kernel-dimension} directly to $B\to B/D$ with $M=1$. For each resulting comparison in the image use the full preimage of its group under $\alpha$, inflating its action. By \eqref{eq:kernel-charge} the total prime dimension is at most $m$. Project the answers, restore the old kernels, append $b$ and merge over the successful cosets. This construction used only the action on the subgroup supplied in \eqref{eq:named-product}.

For effectiveness, compute the radical, the socle coordinates and their projections by Proposition~\ref{prop:quotient-algorithms}. Each simple group can be listed within the order bound in Lemma~\ref{lem:retained-socle}. Use its table for the model search. Derived series and normal closures of generator commutators give $F_j$ and $D$. Each $Q_j^*$ can itself be listed since its order is $|Z(Q_j^*)|\,|T_j|$. Use pairs of individual lists for \eqref{eq:paired-model}. Compute preimages by lifting generators and including the kernels by Lemma~\ref{lem:presentations-maps}. The passive group $R$ retains the old faithful domain. All these operations cost a fixed polynomial in the explicit data and $2^{\mathfrak r_0^2}$. Traverse the right cosets of $B$ by generator steps. For a key, minimize the successive point images in the coset, using an orbit and restricting to a point stabilizer at each step. This gives the lexicographically least representative by Lemma~\ref{lem:presentations-sift}. A dictionary on these keys keeps the work per coset polynomial in the same quantities.
\end{proof}
\fi

\section{Eight changes for small sections}\label{sec:small-terminal}
\ifoutline\else
One application of \eqref{eq:small-contraction} reduces the sum of squared dimensions weighted by the field logarithms by a factor of order $t$. Yet the batch enumeration in \eqref{eq:frame-work} contains $te$. How large a value of $t$ can we afford? If the individual groups are small in the following sense, we can choose a positive power of $\mathfrak r$.

% PP Pseudo-Proofs/5_positions/14_passive.md#5_positions/14_passive::def::small
\begin{definition}\label{def:small-sections}
Fix an integer $\mathfrak r\Ge3$ and set
\begin{equation}\label{eq:small-threshold}
                            B_\star=\lceil\mathfrak r^{7/4}\rceil .
\end{equation}
Call a group \emph{small} here if every nonabelian simple section has log order at most $B_\star$. A \emph{small-section comparison} has one solvable permutation group and a list of named faithful matrix groups $G_i\Le\GL_{n_i}(Q_i)$ in characteristic $p$, each small. Allow an arbitrary subgroup as in Definition~\ref{def:named-comparison}. Assume
\begin{equation}\label{eq:small-input}
    w_i\Le\mathfrak r,\quad \sum_i w_i\Le W,\quad
    \lceil\log(s+2)\rceil\Le\mathfrak r,\quad
    \log|G_i|\Le C\mathfrak r^{7/8}w_i ,
\end{equation}
with $w_i$ as in \eqref{eq:residual-sizes} and $C$ fixed.
\end{definition}

% PP Pseudo-Proofs/5_positions/14_passive.md#5_positions/14_passive::lem::sections
\begin{lemma}\label{lem:small-closure}
Fix the threshold $B_\star$ in \eqref{eq:small-threshold}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item Smallness is equivalent to the same order bound on the nonabelian composition factors. It passes to subgroups, sections, products and extensions.
\item For a solvable permutation group one can solve a cyclic comparison in polynomial time, even when the given action is projective.
\end{enumerate}
\end{lemma}
\begin{proof}
Suppose $N\trianglelefteq G$ and a subgroup $H\Le G$ maps onto a nonabelian simple group $T$. The image of $H\cap N$ is normal in $T$. If it is all of $T$, then $T$ is a section of $N$. Otherwise the map factors through $HN/N$, so $T$ is a section of $G/N$. Iterate down a composition series and use that taking sections cannot increase order. Conversely every composition factor is itself a section. This proves the closure assertions.

For the algorithm encode a subspace $X\Le V$ by
\begin{equation*}
                     \{f\in\End_F(V):Vf\subseteq X\}.
\end{equation*}
The sum of the images recovers $X$. Conjugation $f\mapsto\rho(g)^{-1}f\rho(g)$ is a genuine action, since scalars cancel, and transports this encoding to that of $X\rho(g)$. Compare the encodings of $xC$ and $yC$ by Proposition~\ref{prop:solvable-transport} on the faithful permutation domain. Recover a unit by Lemma~\ref{lem:named-operations}.
\end{proof}

% PP Pseudo-Proofs/5_positions/14_passive.md#5_positions/14_passive::lem::parameters
\begin{lemma}\label{lem:small-parameters}
In a small-section comparison make all listed positions active and put $t=\lceil\mathfrak r^{1/8}\rceil$. Apply Proposition~\ref{prop:small-change} at most eight times.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item The groups remain small and the total width stays $O(W)$. In each tree we may take $\mathfrak r_0=O(\mathfrak r)$, and the parameters of \eqref{eq:frame-cutoff} satisfy
\begin{equation}\label{eq:small-tree}
       A=O(\mathfrak r^{7/8}W),\qquad e=O(\mathfrak r^{15/8}),\qquad v=O(\mathfrak r^{9/8}).
\end{equation}
\item The log index at each change is $O(W)$. The terms governing enumeration and the size of the tree satisfy
\begin{equation}\label{eq:small-work}
       te=O(\mathfrak r^2),\qquad \sqrt{Av}=O(\mathfrak r\sqrt W),\qquad
       v+Av/M_0=O(\mathfrak r^2+W).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
At entry \eqref{eq:small-input} gives the claimed $A,e$ since $w_i\Ge1$. The log order of any single element is at most $w_i$ by the matrix-power argument of \eqref{eq:paired-order}. Retaining a subset of the positions only decreases the sums.

At each change the bounds on total and individual widths and on the logarithm of the count increase at most by absolute factors, which we may iterate eight times. We can keep $\mathfrak r_0\Ge\mathfrak r$. The new matrix kernels are central, as allowed by Definition~\ref{def:named-batch}. By \eqref{eq:small-matrix} and \eqref{eq:small-orders} the hypotheses of \eqref{eq:active-width} hold. Each new group is central over a nonalternating simple section $T$ of the preceding group. By Lemma~\ref{lem:small-closure}(a) it remains small. For its model of dimension $h$ over a field of size $Q$,
\begin{equation*}
         \log|T|\Le\sqrt{B_\star}\sqrt{\log|T|}
                  \Le\sqrt{B_\star}\,h\sqrt{\log Q}
                  \Le\sqrt{B_\star}\,h\lceil\log Q\rceil .
\end{equation*}
Thus the log order of the position is again bounded by a constant times $\mathfrak r^{7/8}$ times its width. In fact after a change we even have $e=O(\mathfrak r^{7/4})$. The maximum element order still has logarithm bounded by a constant times the width.

This proves \eqref{eq:small-tree}. Using $\sqrt{Av}\Le M_0\Le1+2e+\sqrt{Av}$ gives \eqref{eq:small-work} and
\begin{equation}\label{eq:small-all}
            M_0+4te+v+Av/M_0=O(\mathfrak r^2+\mathfrak r\sqrt W)
                             =O(\mathfrak r^2+W).
\end{equation}
In particular the initial exponent $15/8$ for $e$ leaves exactly $1/8$ for $t$. The index bound follows from \eqref{eq:small-change}, since $\log^3(\mathfrak r+2)/\mathfrak r^{1/8}$ is bounded.
\end{proof}

% PP Pseudo-Proofs/5_positions/14_passive.md#5_positions/14_passive::thm::passive
\begin{proposition}\label{prop:small-terminal}
A small-section comparison can be solved, with its full coset and correcting unit on success, in $2^{O(W+\mathfrak r^2)}N^{O(1)}$ deterministic bit operations.
\end{proposition}
\begin{proof}
In a tree with incoming prime dimension $m>0$ take $c_i=2b_i$ and $c_0=0$ in \eqref{eq:frame-weight}. Here $b_i$ is the logarithm of the maximum element order in \eqref{eq:batch-log-sizes}. Its sum is $O(W)$ by Lemma~\ref{lem:small-parameters}(a) and the bound $b_i=O(w_i)$. Every positive node has weight at least one. Thus \eqref{eq:frame-sum} bounds their number by
\begin{equation*}
                     m^2\,2^{O(W+v+Av/M_0)}
                         \Le m^2\,2^{O(W+\mathfrak r^2)} .
\end{equation*}
The batch enumeration with mass as large as $M_0+4te$ fits \eqref{eq:small-all}. At a terminal node try the at most $2^{M_0}$ active values, solve on the solvable kernel by Lemma~\ref{lem:small-closure}(b) and restore all representatives. This covers also an empty active list.

At a residual node only the solvable permutation group is passive. The movement gap therefore applies to every nontrivial perfect subgroup. Use Proposition~\ref{prop:small-change} to start the next tree. The first change takes the supplied action solely on its actual subgroup. At each of the next seven changes the whole new product of \eqref{eq:small-change} is available as an ambient group. The new label groups are the full preimages under $\alpha$ of the subgroups produced by the kernel reduction. Only these preimages need to carry the action. This distinction lets us make the very same construction throughout.

Let $U_j$ be the sum in \eqref{eq:residual-sizes} on entering after $j$ changes. Passing to a complement cannot increase it. Along any sequence continued this far, \eqref{eq:small-contraction} gives
\begin{equation}\label{eq:eight-changes}
            U_8\Le(C_1/t)^8 U_0
                 \Le C_1^8\mathfrak r W/t^8=O(W).
\end{equation}
After the eighth change enumerate the entire remaining active image. Its log order is $O(U_8)$ by \eqref{eq:small-orders} and \eqref{eq:small-matrix}. Finish on the solvable kernel as before.

There is at most one residual invocation per node. A change uses at most $2^{O(W)}$ translates with at most $m$ positive comparisons per translate by the sum bound in Proposition~\ref{prop:small-change}. Within a tree each child has prime dimension at most its parent's. Rebuild each comparison on its own complementary domains with current matrices in a prime-field basis and compressed generators. Thus the lengths are bounded by a fixed polynomial in the incoming dimensions, fields and permutation data independently of the depth. A change uses at most $2^{O(\mathfrak r^2)}$ times a fixed polynomial in the current data, including the domain for the new solvable group. There are at most eight changes, so composing these fixed powers leaves an absolute polynomial exponent. Combining the local and tree bounds proves the assertion. We return through \eqref{eq:change-graph} at each change and recover the unit on the original module.
\end{proof}

For a general position of width $\mathfrak r$ the log order can be of order $\mathfrak r^2$. Then the product $te$ in \eqref{eq:small-all} may already be too large. We shall keep $t$ fixed on these larger positions. The estimate after eight changes in \eqref{eq:eight-changes} then loses its force. We need more changes of group, and we can no longer allow the total width to grow by a constant factor at every change.
\fi
\chapter{Two representations of the same group}\label{ch:named-transport}
\ifoutline\else
Suppose we halve the sum $U$ in \eqref{eq:residual-sizes} at each change of group. Starting at $U\Le\mathfrak r W$, we could stop after $\lceil\log\mathfrak r\rceil$ changes. But even a factor of two in the total width at each change would by then allow a width of order $\mathfrak r W$. We would lose what we had gained.

The space on which a simple group first occurs has a property its natural matrix model need not have. It uses dimensions in a space we have already counted. If we can assign disjoint summands to the different simple groups, we can continue to count their widths on those summands. We are still free to measure movement on the natural models. This chapter makes both measurements on the same labels.
\fi

\section{Widths and dimensions of simple actions}\label{sec:paired-widths}
\ifoutline\else
% PP Pseudo-Proofs/5_positions/15_actions.md#5_positions/15_actions::def::pair
\begin{definition}\label{def:two-representations}
Fix the original integer $\mathfrak r$ and the threshold $B_\star$ in \eqref{eq:small-threshold}. A nonabelian simple group $T$ is \emph{large} here if $\log|T|>B_\star$. Let $H$ be a subgroup of a product of a small passive group $P_0$ and active named groups $G_i$. Keep $P_0$ on its actual factors, including the original solvable permutation domain. Give each active position two representations with central kernels in characteristic $p$,
\begin{equation}\label{eq:two-representations}
        \psi_i:G_i\longrightarrow\GL_{a_i}(q_i),\qquad
        \eta_i:G_i\longrightarrow\GL_{n_i}(Q_i).
\end{equation}
Use $\psi_i$ for the \emph{inherited width} and $\eta_i$ for the \emph{quadratic weight}, putting
\begin{equation}\label{eq:inherited-width}
       w_i=a_i\lceil\log q_i\rceil\Le\mathfrak r,\quad
       W_a=\sum_i w_i,\quad
       U=\sum_i n_i^2\log Q_i,\quad
       z=\sum_i\log|\ker\psi_i|.
\end{equation}
All four quantities refer here to active positions. At a residual comparison the movement gap of Definition~\ref{def:movement-gap} uses $\eta_i$ and tests only perfect subgroups trivial on $P_0$.
\end{definition}

We first study the inherited representation at one position. The estimates for large groups below hold for all sufficiently large $\mathfrak r$ with an absolute threshold. We handle the bounded range directly. Dimensions over the given finite field must be distinguished from those of the tensor factors over its algebraic closure.

% PP Pseudo-Proofs/5_positions/15_actions.md#5_positions/15_actions::lem::tensor
\begin{lemma}\label{lem:component-dimension}
Suppose a central product $E$ of quasisimple groups with simple quotients $T_1,\ldots,T_l$ acts faithfully and completely reducibly in dimension $b$ over $\F_q$. Then
\begin{equation}\label{eq:component-sum}
                  \sum_{j=1}^l\sqrt{\log|T_j|}\Le b\sqrt{\log q}.
\end{equation}
On an absolutely simple constituent over the algebraic closure, each nontrivial tensor factor of dimension $h$ belonging to $T_j$ satisfies $\log|T_j|\Le hb\log q$.
\end{lemma}
\begin{proof}
Restrict first to one component. The restriction is semisimple by normality. For a simple constituent $X$ over $\F_q$ let its commuting field have degree $f$ and put $h=\dim_{\F_{q^f}}X$. The image algebra is $\Mat_h(\F_{q^f})$, so \eqref{eq:split-center} gives $f$ conjugate absolutely simple summands of dimension $h$ after scalar extension. Their types are distinct because the central field acts through distinct embeddings. If the component acts nontrivially its image still covers $T_j$, since a proper normal subgroup of a quasisimple group is central. Hence
\begin{equation}\label{eq:absolute-component}
                 \log|T_j|\Le h^2 f\log q\Le hb\log q .
\end{equation}
This accounts for every absolute type of the component.

Now take one simple $\F_q E$-summand of dimension $b'$. Over its commuting field of degree $f'$ it is absolutely simple of dimension $b'/f'$. On extension to the closure, one of the conjugates is a tensor product for the individual components by the evaluation argument of Lemma~\ref{lem:primitive-linear} on their external product. Write $h_j\Ge2$ for the dimensions of its nontrivial factors. The same components act nontrivially on all the conjugates, since triviality is preserved by Frobenius.

The $q^{f'}$-power Frobenius preserves the full absolute type. Its restriction to a component is a sum of copies of just one type for that component. This type is therefore also preserved by the same power of Frobenius. Its orbit has size $f$ in the notation of \eqref{eq:absolute-component}, so $f$ divides $f'$. We may consequently use the same $f'$ as an upper bound for every component in this tensor. It follows that
\begin{equation*}
     \sum_{j\text{ nontrivial}}\sqrt{\log|T_j|}
        \Le \sqrt{f'\log q}\sum_{j\text{ nontrivial}}h_j
        \Le \sqrt{f'\log q}\,\frac{b'}{f'}
        \Le b'\sqrt{\log q}.
\end{equation*}
For the middle inequality a nonempty list of integers at least two has sum at most its product. An empty list contributes zero. Every component acts nontrivially somewhere by faithfulness, so summing over the original summands proves \eqref{eq:component-sum}.
\end{proof}

% PP Pseudo-Proofs/5_positions/15_actions.md#5_positions/15_actions::lem::order
\begin{lemma}\label{lem:small-image-order}
Let $L\Le\GL_d(q)$ be small and completely reducible with $d\lceil\log q\rceil\Le\mathfrak r$. Then
\begin{equation}\label{eq:small-image-order}
                   \log|L|=O(\mathfrak r^{7/8}d\lceil\log q\rceil).
\end{equation}
\end{lemma}
\begin{proof}
The zero space contributes zero. For $0<d<71$ use $\log|L|\Le d^2\log q$. In all dimensions the normal $p$-core is trivial. Indeed it has a nonzero fixed vector on each simple constituent and the fixed space is invariant by normality. For $d\Ge71$ view $L$ over the algebraic closure and apply \citet[Theorem~A]{Collins07}. With the normal $p$-core already trivial, there are an abelian normal subgroup $N$ and the normal central product $E$ of the components of Lie type in characteristic $p$ with
\begin{equation*}
                              [L:NE]\Le(d+2)! .
\end{equation*}
We used the larger of the two factorial bounds.

An abelian normal subgroup has trivial $p$-part and is simultaneously diagonalizable over the closure. Its matrix span has dimension at most $d$ already over $\F_q$, since scalar extension preserves rank. Thus both $N$ and $Z(E)$ have order at most $q^d$. Restriction to $E$ is completely reducible. Write $E/Z(E)=\prod_jT_j$. All $\log|T_j|\Le B_\star$ by Lemma~\ref{lem:small-closure}(a), so \eqref{eq:component-sum} gives
\begin{align*}
             \log|L|&\Le\log((d+2)!)+2d\log q+
                                     \sqrt{B_\star}\sum_j\sqrt{\log|T_j|}\\
                     &\Le O(d\log(d+2))+2d\log q+d\sqrt{B_\star\log q}.
\end{align*}
Now $d\Le\mathfrak r$ and $\sqrt{B_\star}=O(\mathfrak r^{7/8})$, proving \eqref{eq:small-image-order}. We need the existence of $N,E$ here only for the order estimate. The construction below uses the radical and the socle of an explicit group.
\end{proof}
\fi

\section{Disjoint summands at one position}\label{sec:inherited-summands}
\ifoutline\else
Fix one position and suppress its subscript. Take the actual projection of $H$ to $G_i$ and its image under $\psi_i$. We write $a,q,w$ for the inherited parameters. On a composition series for this matrix image the common kernel on the factors is a normal $p$-subgroup by triangularity. Conversely the normal $p$-core acts trivially on all factors by the fixed-vector argument. Thus dividing by this core gives a group $G$ acting faithfully on the direct sum $M$ of the factors, of dimension $a$ over $\F_q$.

% PP Pseudo-Proofs/5_positions/15_actions.md#5_positions/15_actions::lem::high
\begin{lemma}\label{lem:large-components}
There is a computable normal central product $E\Le G$ of quasisimple groups over large simple factors, with $G/E$ small. Every such simple factor $T$ has a constructible large classical model of dimension $h$ over a field of size $Q$ in characteristic $p$, with
\begin{equation}\label{eq:high-model}
\begin{aligned}
  B_\star<\log|T|&\Le h^2\log Q\Le64\log|T|,\\
           h\log Q&=O(\log\mu(T))=O(\mathfrak r),\qquad
           h=\Omega(\mathfrak r^{3/4}).
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Put $R=\rad(G)$ and let $\soc(G/R)$ have $l$ simple coordinates. Its centralizer is trivial as in Lemma~\ref{lem:upper-action}. On a composition series for the socle preimage on $M$ the common kernel on the layers is solvable. Thus \eqref{eq:rank-rules}, the rule for several images following it and \eqref{eq:irreducible-rank} give $l\Le7a$. Each simple coordinate $T$ satisfies $\log\mu(T)\Le a\log q$ by \eqref{eq:simple-section-index} on the vectors. Counting permutations and then outer actions using \eqref{eq:compact-action} gives
\begin{equation*}
     \log[G/R:\soc(G/R)]\Le\log(l!)+l\log(3\mathfrak r)
                                      =O(a\log(\mathfrak r+2))<B_\star .
\end{equation*}
For sufficiently large $\mathfrak r$ this is uniform. Thus every large composition factor occurs in the socle.

By Lemma~\ref{lem:alternating-lift} any alternating section has degree at most $63a$ and log order $O(\mathfrak r\log(\mathfrak r+2))$. A nonalternating section of minimum index at most $(\mathfrak r+2)^{16}$ has log order $O(\log^2(\mathfrak r+2))$ by \eqref{eq:simple-order}. Neither kind can be large. Take the preimage in $G$ of the subproduct of all large socle factors. It is normal. For each such factor take the terminal derived group $F_j$ of its pure preimage. The groups $F_j$ are permuted by $G$ and are normal in the subproduct preimage.

Restrict $M$ to that preimage and then to each $F_j$. At both steps the restriction is semisimple by normality and remains so over the closure. Since $\mu(T_j)>a^2$, Lemma~\ref{lem:large-index-central} makes $F_j\cap R$ scalar on each absolutely simple constituent. For each $r\in R$ the commutator map on $F_j$ therefore vanishes on these constituents by perfection, as in Lemma~\ref{lem:residual-components}. Here $M$ itself is semisimple and faithful, so $[F_j,R]=1$ in $G$. Each $F_j$ is quasisimple and distinct ones commute by the central commutator argument in the proof of Proposition~\ref{prop:small-change}. Their product $E$ is normal and covers the large subproduct with central kernel. All composition factors of $G/E$ are now abelian or small, so Lemma~\ref{lem:small-closure}(a) applies.

For large $T$, the first alternative of Proposition~\ref{prop:linear-model} is excluded by $\log\mu(T)\Le\mathfrak r$. Take the returned model. Conjugation on the span of the matrices of $F_j$ gives a faithful representation of $T$ in dimension at most $a^2$. A different model characteristic would give $h\log Q=O(\log(\mathfrak r+2))$ by Lemma~\ref{lem:cross-model}, too small for $\log|T|>B_\star$. We now have \eqref{eq:classical-efficiency}. Dividing $B_\star<h^2\log Q$ by the upper bound on $h\log Q$ gives the last assertion of \eqref{eq:high-model}. All the groups used here are subgroups or sections of a listed group. The construction uses the operations of Proposition~\ref{prop:quotient-algorithms} and the individual model searches.
\end{proof}

The dimension bound just obtained concerns a newly constructed model. We also need a lower bound for any summand in the old space on which the group acts. That is where keeping the field in \eqref{eq:absolute-component} matters.

% PP Pseudo-Proofs/5_positions/15_actions.md#5_positions/15_actions::lem::split
\begin{lemma}\label{lem:inherited-split}
With $E$ as in Lemma~\ref{lem:large-components}, put
\begin{equation}\label{eq:inherited-split}
      M_{\mathrm{fix}}=M^E,\quad M_{\mathrm{mov}}=[M,E],\quad d=\dim M_{\mathrm{fix}},\quad b=\dim M_{\mathrm{mov}} .
\end{equation}
Then $M=M_{\mathrm{fix}}\oplus M_{\mathrm{mov}}$ as $G$-modules. Every nontrivial simple $E$-constituent has exactly one component acting nontrivially and has dimension at least $\mathfrak r^{3/4}$. Let $L$ be the image on $M_{\mathrm{fix}}$ and $G_0$ the subgroup of elements acting on $M_{\mathrm{mov}}$ by elements of $E$. Then $L$ is small, $G_0$ is normal and contains $E$, and
\begin{align}
                \log|L|&=O(\mathfrak r^{7/8}d\lceil\log q\rceil),\label{eq:split-passive}\\
      \log[G:G_0]+\log|Z(E)|&=O(w/\sqrt{\mathfrak r}).\label{eq:split-overhead}
\end{align}
\end{lemma}
\begin{proof}
Restriction to $E$ is completely reducible. On a nontrivial simple constituent the differences span the whole constituent and the fixed space vanishes. This gives the direct sum, invariant under $G$ by normality of $E$. The image on $M_{\mathrm{fix}}$ is completely reducible and factors through $G/E$, so \eqref{eq:small-image-order} proves \eqref{eq:split-passive}.

The group $E$ acts faithfully on $M_{\mathrm{mov}}$. For a nontrivial absolute tensor factor there of dimension $h'$ belonging to $T$, use \eqref{eq:absolute-component} to obtain
\begin{equation}\label{eq:inherited-lower}
      \mathfrak r^{7/4}\Le B_\star<\log|T|
                  \Le h'b\log q\Le h'\mathfrak r .
\end{equation}
Thus $h'>\mathfrak r^{3/4}$. Two active factors in the same absolute tensor would force dimension greater than $\mathfrak r^{3/2}>a$. The conjugates of a simple constituent over $\F_q$ have the same active components. Thus this constituent too sees just one component. If $l_1$ components occur, faithfulness gives $l_1\Le b/\mathfrak r^{3/4}$.

The equations for the matrix centralizer of $E$ on $M_{\mathrm{mov}}$ have the same rank after extending scalars. By Schur's lemma the dimension of the centralizing algebra over the closure is the sum of the squared multiplicities of the absolutely simple constituents. Their multiplicities sum to at most $b/\mathfrak r^{3/4}$, so
\begin{equation}\label{eq:inherited-centralizer}
       \log|C_{\GL(M_{\mathrm{mov}})}(E)|\Le
          b^2(\log q)/\mathfrak r^{3/2}\Le w/\sqrt{\mathfrak r}.
\end{equation}
In particular this bounds the center of $E$.

Fix each component setwise and remove outer actions on the simple quotients. By \eqref{eq:compact-action} this costs at most the following log index.
\begin{equation*}
              \log(l_1!)+l_1\log(3\mathfrak r)
                   =O\biggl(\frac{b\log(\mathfrak r+2)}{\mathfrak r^{3/4}}\biggr)
                   =O(w/\sqrt{\mathfrak r}).
\end{equation*}
Cancel the inner actions by one element of $E$. An automorphism of the perfect group $E$ trivial modulo $Z(E)$ is trivial since its discrepancy is a homomorphism to the center. The corrected element thus centralizes $E$, leaving at most the number of choices in \eqref{eq:inherited-centralizer} on $M_{\mathrm{mov}}$. The preimage $G_0$ of the $E$-image there is normal since $E$ is normal. This proves \eqref{eq:split-overhead}. If $b=0$ then $E=1$ and there is no restriction.
\end{proof}
\fi

\section{One change on all positions}\label{sec:two-change}
\ifoutline\else
We return to $H$ in Definition~\ref{def:two-representations}. The local calculations have been made on its separate projections. Equal simple factors in different projections may still be linked. The next construction keeps only one copy of each diagonal and puts the old passive positions and the newly fixed spaces together on their actual image.

% PP Pseudo-Proofs/5_positions/15_actions.md#5_positions/15_actions::thm::two
\begin{proposition}\label{prop:two-change}
Suppose $H$ satisfies the movement gap. There is $H_0\trianglelefteq H$ with a surjection
\begin{equation}\label{eq:two-change}
                   H_0\longrightarrow P'_0\times\prod_j T_j,
\end{equation}
of kernel $N_1$. Here $P'_0\Le P_0\times\prod_i L_i$ is small, with the images $L_i$ of Lemma~\ref{lem:inherited-split}, omitting zero-dimensional terms. Each $T_j$ is large. There is a normal $p$-subgroup $D$ of $H_0$ in $N_1$ such that
\begin{align}
      \log[H:H_0]&=O(W_a/\sqrt{\mathfrak r}),\label{eq:two-index}\\
       N_1/D&\Le Z(H_0/D),\qquad
           \log|N_1/D|\Le z+O(W_a/\sqrt{\mathfrak r}).\label{eq:two-central}
\end{align}
For each $T_j$ there is a listed group $G'_j$ over it with representations $\psi'_j,\eta'_j$ as in \eqref{eq:two-representations}. With $d_i=\dim M_{\mathrm{fix},i}$ and primed parameters for the new groups,
\begin{align}
       \sum_i d_i\lceil\log q_i\rceil+\sum_j w'_j&\Le W_a,\qquad
                                     w'_j\Le\mathfrak r,\label{eq:width-disjoint}\\
               n'_j\lceil\log Q'_j\rceil&\Le C w'_j,\qquad
                     \sum_j(n'_j)^2\log Q'_j\Le C U/t,\label{eq:two-contraction}\\
           \sum_j\log|\ker\psi'_j|&\Le C W_a/\sqrt{\mathfrak r},\label{eq:width-center}\\
                 \log|G'_j|&\Le C(n'_j)^2\log Q'_j,\qquad
                  \log\max_{g\in G'_j}|g|\Le Cw'_j .\label{eq:width-orders}
\end{align}
The constants are absolute. Before enumerating cosets the data can be computed in $2^{O(\mathfrak r^2)}N^{O(1)}$ bit operations.
\end{proposition}
\begin{proof}
Let $X_i$ be the projection of $H$ to $G_i$. Apply Lemmas~\ref{lem:large-components} and~\ref{lem:inherited-split} to $\psi_i(X_i)$ at every active position. Write $\bar G_i$ for the group on its semisimplification, $E_i$ for the large central product and $M_{\mathrm{fix},i},M_{\mathrm{mov},i}$ for the two summands in \eqref{eq:inherited-split}. Impose simultaneously the restrictions to $G_0$ in that lemma, obtaining $H_0$. Summing \eqref{eq:split-overhead} gives \eqref{eq:two-index}. Moreover $H/H_0$ embeds in a product of groups of individual log order $O(w_i/\sqrt{\mathfrak r})=O(\sqrt{\mathfrak r})$. Hence it is small by Lemma~\ref{lem:small-closure}(a), even if its own log order exceeds $B_\star$.

The projection of $H_0$ in each $\bar G_i$ contains $E_i$. Indeed the quotient by that projection is an image of $H/H_0$, whereas every nontrivial image of a quasisimple component of $E_i$ still has its large simple quotient. On $M_{\mathrm{mov},i}$ the image of $H_0$ is therefore exactly the image of $E_i$. Faithfulness of $E_i$ there gives a homomorphism to $E_i$ and hence to $E_i/Z(E_i)$.

All these simple projections together have image a product of diagonal copies $\prod_j T_j$ by Proposition~\ref{prop:diagonals}. Count each diagonal once. Let $P'_0$ be the actual image on the old passive coordinates and the new spaces $M_{\mathrm{fix},i}$. It is small by \eqref{eq:split-passive} and Lemmas~\ref{lem:inherited-split} and~\ref{lem:small-closure}(a). The kernel of this passive projection maps onto the entire simple product. In fact its image is a normal subproduct, and the quotient by this subproduct is a quotient of $P'_0$. Any missing coordinate would give a large quotient of a small group. This proves the joint surjectivity in \eqref{eq:two-change}.

\subsection*{The kernel on the original labels}

In $X_i$ the kernel of the map to $\bar G_i$ is an extension of a $p$-group by the central subgroup $X_i\cap\ker\psi_i$. A Sylow $p$-subgroup $D_i$ of that kernel together with the central subgroup fills it. Therefore $D_i$ is unique and normal in $X_i$. We obtain a surjection
\begin{equation*}
                              X_i/D_i\longrightarrow\bar G_i.
\end{equation*}
Its kernel is central of size at most $|\ker\psi_i|$. Take $D$ in $H_0$ to be the joint kernel on $P_0$ and every $X_i/D_i$. It lies in $N_1$ and embeds in the product of the $D_i$, hence is a normal $p$-subgroup.

The image of $N_1$ in $\bar G_i$ acts trivially on $M_{\mathrm{fix},i}$ and on $M_{\mathrm{mov},i}$ by a member of $Z(E_i)$. Since $E_i$ acts trivially on $M_{\mathrm{fix},i}$, faithfulness on the direct sum places this image in $Z(E_i)$. Consequently
\begin{equation*}
         \log|N_1/D|\Le\sum_i\bigl(\log|\ker\psi_i|+\log|Z(E_i)|\bigr),
\end{equation*}
which gives the size estimate in \eqref{eq:two-central} by \eqref{eq:split-overhead}.

Centrality has to hold before taking the matrix images. In $X_i/D_i$ take the terminal derived group $F_i$ of the full preimage of $E_i$. It is perfect, maps onto $E_i$ and, together with the central kernel, fills the preimage. An element above $Z(E_i)$ centralizes $F_i$, since its commutator on $F_i$ is a homomorphism to the central kernel. Each projected element of $H_0$ acts on $E_i$ by an inner automorphism, by its action on $M_{\mathrm{mov},i}$ and the trivial action of $E_i$ on $M_{\mathrm{fix},i}$. Correct it by an element of $F_i$. The corrected element centralizes $F_i$ by the same commutator argument. Thus it centralizes the entire preimage of $E_i$. The correction itself commutes with every element above $Z(E_i)$. We conclude that the original projected element commutes with the image of $N_1$ in $X_i/D_i$. Since $N_1$ acts trivially on $P_0$, this proves the centrality assertion of \eqref{eq:two-central}.

\subsection*{The two representations}

For each diagonal $T_j$ choose one occurrence in one $E_i$. Take a simple $\F_{q_i}E_i$-summand of $M_{\mathrm{mov},i}$ detecting that occurrence, from a fixed decomposition over the given field. Its dimension and field give $a'_j,q'_j$. By \eqref{eq:inherited-lower} and Lemma~\ref{lem:inherited-split}, different chosen occurrences use disjoint summands. Keeping the original field at each choice gives \eqref{eq:width-disjoint}, including the rounding in the width. In particular each dimension assigned to $M_{\mathrm{fix},i}$ has already been set aside when we choose the new active summands.

Let $J_j$ be the image of the corresponding quasisimple component on this summand. It still covers $T_j$. Use the model $\widetilde T_j$ from Lemma~\ref{lem:large-components} with parameters $n'_j,Q'_j$. With the identifications through the diagonal form
\begin{equation}\label{eq:two-covers}
                           G'_j=J_j\times_{T_j}\widetilde T_j .
\end{equation}
The first and second projections give the two representations in Figure~\ref{fig:two-representations}. Both have central kernel.

\begin{figure}[htbp]
 \centering
 \begin{tikzpicture}[font=\small,text=Ink,x=1cm,y=1cm,
    item/.style={align=center,inner sep=4pt},
    box/.style={item,draw=Accent!70,rounded corners=2pt,fill=Accent!6},
    tag/.style={font=\footnotesize,text=Accent,align=center,fill=white,inner sep=2pt}]
  \node[item] (source) at (0,3.32) {A component with simple quotient $T_j$};
  \node[box,minimum width=4cm] (pair) at (0,2.24)
       {$G'_j=J_j\times_{T_j}\widetilde T_j$};
  \node[box,minimum width=5.2cm] (old) at (-3.72,.42)
       {One inherited summand\\[2pt]$J_j\Le\GL_{a'_j}(q'_j)$};
  \node[box,minimum width=5.2cm] (natural) at (3.72,.42)
       {Natural classical module\\[2pt]$\widetilde T_j\Le\GL_{n'_j}(Q'_j)$};
  \draw[gi arrow] (source.south)--(pair.north);
  \draw[gi arrow] (pair.west)-|node[tag,pos=.3,above] {$\psi'_j$}(old.north);
  \draw[gi arrow] (pair.east)-|node[tag,pos=.3,above] {$\eta'_j$}(natural.north);
  \node[item] (width) at (-3.72,-1.04)
       {$a'_j\lceil\log q'_j\rceil$\\[1pt]\footnotesize Count disjoint dimensions};
  \node[item] (weight) at (3.72,-1.04)
       {$(n'_j)^2\log Q'_j$\\[1pt]\footnotesize Apply the movement bound};
  \draw[gi arrow] (old.south)--(width.north);
  \draw[gi arrow] (natural.south)--(weight.north);
\end{tikzpicture}
\space
 \caption{The two projections of one group of pairs. The left action retains the field of the selected summand. The right action uses the field of the natural module.}
 \label{fig:two-representations}
\end{figure}

Since $T_j$ is a section on the first summand, \eqref{eq:simple-section-index} on its vectors gives $\log\mu(T_j)\Le w'_j$. By \eqref{eq:high-model},
\begin{equation*}
     n'_j\lceil\log Q'_j\rceil\Le C_1w'_j,\qquad
     \log|\ker\psi'_j|\Le\log Q'_j\Le C_2w'_j/\mathfrak r^{3/4}.
\end{equation*}
Here the first kernel uses only scalars of the natural model. This proves the first part of \eqref{eq:two-contraction} and, by summation, \eqref{eq:width-center}. The order of an element of \eqref{eq:two-covers} is at most the product of the orders of its two matrix images. Its logarithm is $O(w'_j)$ by the matrix-power argument of \eqref{eq:paired-order}. The center of $J_j$ lies in the endomorphism field of the simple summand and has log order at most $w'_j$. Thus
\begin{equation*}
      \log|G'_j|\Le\log|T_j|+w'_j+\log Q'_j=O((n'_j)^2\log Q'_j),
\end{equation*}
since $w'_j\Le\mathfrak r<B_\star<\log|T_j|$. This gives \eqref{eq:width-orders}.

\subsection*{The decrease in quadratic weight}

We used only the first of the old representations to choose the new summands. Now work in the kernel of $H_0\to P'_0$. Its surjection onto the full product in \eqref{eq:two-change} lets us use Proposition~\ref{prop:joint-movement}. Each perfect subgroup $Y_j$ so obtained has nontrivial image and acts trivially on the old passive coordinates. The gap applies to it. Apply \eqref{eq:joint-movement} on each old $\eta_i$-module, with these same groups $Y_j$. This gives
\begin{equation}\label{eq:large-contraction}
      4t\sum_j\log|T_j|
         \Le\sum_i\sum_j(\log|T_j|)
              \operatorname{mov}_{\F_{Q_i}^{n_i}}\bigl(\eta_i((Y_j)_i)\bigr)
         \Le C_3 U .
\end{equation}
Now $(n'_j)^2\log Q'_j\Le64\log|T_j|$ by \eqref{eq:high-model}. This proves the second part of \eqref{eq:two-contraction} with a constant independent of the preceding representations.

\subsection*{Constructing the maps}

Work at each position with the list of $X_i$ and the matrices in its first image, which has order at most $q_i^{a_i^2}\Le2^{\mathfrak r^2}$. Compute a composition series and the semisimple representation by Proposition~\ref{prop:module-factors}. Use Proposition~\ref{prop:quotient-algorithms} for the socle coordinates, testing the large threshold by integer orders. Take derived groups of the pure preimages. Compute the fixed spaces and differences of \eqref{eq:inherited-split}. To impose the local normal restriction, compare the action on $M_{\mathrm{mov},i}$ with the listed image of $E_i$. Take simultaneous kernels on the disjoint union of the quotient domains. The $D_i$ are computed by the Sylow algorithm in the indicated kernels.

Two simple projections belong to one diagonal exactly when their pair image is the graph of an isomorphism by Proposition~\ref{prop:diagonals}. List these pair images and read off the identifications from the graphs. Decompose the semisimple restrictions and test the component generators to find the detecting summands. Construct the models by Proposition~\ref{prop:linear-model}. The lists used here are for individual groups and pairs. The map \eqref{eq:two-change} and its lifts use generator maps by Lemma~\ref{lem:presentations-maps}, so the full product is never listed. These operations have the stated cost and include the case of an empty large product.
\end{proof}
\fi

\section{Iteration on the inherited widths}\label{sec:width-iteration}
\ifoutline\else
% PP Pseudo-Proofs/5_positions/16_iteration.md#5_positions/16_iteration::def::iteration
Start with the input of Definition~\ref{def:named-comparison} in which the listed groups are faithful matrix groups $G_i\Le\GL_{a_i}(q_i)$ in characteristic $p$. First discard any zero-dimensional positions. Their faithful groups are trivial, so this leaves the transporter unchanged. Initially use this same inclusion for both representations in \eqref{eq:two-representations}. Only the original solvable permutation group is passive. Fix
\begin{equation}\label{eq:iteration-input}
       w_i=a_i\lceil\log q_i\rceil,\qquad
       W=\sum_{i=1}^s w_i,\qquad
       \mathfrak r=\max\bigl(\{3,\lceil\log(s+2)\rceil\}
                                 \cup\{w_i:1\Le i\Le s\}\bigr).
\end{equation}
The constant deduced from \eqref{eq:large-contraction} is absolute. Choose a fixed integer $t$ at least twice this constant in \eqref{eq:two-contraction}. Include $t$ and all exceptions to the large-$\mathfrak r$ estimates in a bounded initial range. There $\sum_i\log|G_i|\Le\mathfrak r W=O(W)$, so we can enumerate the active image and use Lemma~\ref{lem:small-closure}(b) on its solvable kernel in each coset.

For larger $\mathfrak r$ put $k=\lceil\log\mathfrak r\rceil$. At level $j<k$ start one frame tree for each incoming comparison. Its complementary children stay in that tree. At an enumeration terminal use the small-section calculation on the remaining passive domains. At a residual comparison use one change of group by Proposition~\ref{prop:two-change}. Each resulting comparison starts a new invocation at level $j+1$. At level $k$ enumerate the active image and use the small-section calculation.

In this iteration let $W_c$ count the widths of all surviving active positions in the first representations and of \emph{all} passive listed positions accumulated so far. The original solvable domain contributes no width. Write $U_c=\sum_{i\text{ active}}n_i^2\log Q_i$ on the second representations. The distinction is useful even if an entire active position becomes passive. Its width is still included in $W_c$ but disappears from $U_c$.

% PP Pseudo-Proofs/5_positions/16_iteration.md#5_positions/16_iteration::lem::level
\begin{lemma}\label{lem:iteration-level}
The following estimates hold at every node of level $j$ with absolute constants independent of $j$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item The current widths, weights and active groups satisfy
\begin{align}
       W_c&\Le W,\qquad U_c\Le2^{-j}\mathfrak r W,\qquad
          \sum_{i\text{ active}}\log|\ker\psi_i|
                   =O(W/\sqrt{\mathfrak r}),\label{eq:level-weights}\\
       n_i\lceil\log Q_i\rceil&\Le C_1 w_i,\qquad
       \log|G_i|\Le C_1 n_i^2\log Q_i,\qquad b_i\Le C_1 w_i
                  \quad(i\text{ active}).\label{eq:level-orders}
\end{align}
The passive positions satisfy the individual smallness and order bounds of Definition~\ref{def:small-sections}.
\item At prime dimension $m$ a residual step sends to level $j+1$ a total prime dimension of at most
\begin{equation}\label{eq:level-dimensions}
                               2^{O(W/\sqrt{\mathfrak r})}m ,
\end{equation}
including all translates. The inherited total $W_c$ does not increase in any such comparison.
\end{enumerate}
\end{lemma}
\begin{proof}
At entry the two representations coincide. The estimates follow from \eqref{eq:inherited-width}, \eqref{eq:iteration-input}, faithfulness and the bound on powers of a matrix used in \eqref{eq:paired-order}. A complementary child deletes the batch with its full inherited width and keeps the passive list. Restrictions of the label group preserve the bounds. As each width is positive and $W\Le s\mathfrak r$, the current log position count is $O(\mathfrak r)$. Thus one fixed $\mathfrak r_0=C_0\mathfrak r$ with a sufficiently large absolute integer $C_0$ suffices in \eqref{eq:active-width} throughout.

At a residual comparison take the actual passive projection as $P_0$. It is small by Lemma~\ref{lem:small-closure}(a). The gap holds on its kernel by Lemma~\ref{lem:one-residual}. Apply Proposition~\ref{prop:two-change}. Each new passive position on $M_{\mathrm{fix},i}$ satisfies \eqref{eq:split-passive} and has width at most $\mathfrak r$. Keep every old passive position. The sum in \eqref{eq:width-disjoint} proves that $W_c$ does not increase. Formula~\eqref{eq:two-contraction} gives a factor at most $1/2$ for $U_c$, since the residual node still satisfies the bound for level $j$. Formulas~\eqref{eq:width-center} and~\eqref{eq:width-orders} give the remaining bounds for the new positions. The same $C_1$ works at every level because these are estimates on the new representations themselves.

To carry out the change, traverse the cosets of $H_0$ in the residual group and translate the target in each. By \eqref{eq:two-index} there are at most $2^{O(W/\sqrt{\mathfrak r})}$ translates. Apply Proposition~\ref{prop:kernel-dimension} to \eqref{eq:two-change}. By \eqref{eq:two-central} and the incoming bound in \eqref{eq:level-weights} we may take
\begin{equation*}
          M=|N_1/D|\Le 2^{z+O(W_a/\sqrt{\mathfrak r})}
                         \Le2^{O(W/\sqrt{\mathfrak r})}.
\end{equation*}
Inflate each image request to its full preimage under
\begin{equation}\label{eq:level-inflation}
               P'_0\times\prod_j G'_j\longrightarrow P'_0\times\prod_j T_j .
\end{equation}
Here $P'_0$ retains its correlations on the accumulated domains. The inflated group is a subgroup of the required product and receives the projective action by pullback. Its answer projects to the image and the kernel reduction recovers the earlier labels. Summing \eqref{eq:kernel-charge} over the translates gives \eqref{eq:level-dimensions}.

For a separate terminal calculation on the passive list use
\begin{equation*}
             \mathfrak r_{\mathrm{pass}}
                       =\max(\mathfrak r,\lceil\log(W+2)\rceil)=O(\mathfrak r).
\end{equation*}
There are at most $W$ such positions. Increasing this parameter preserves \eqref{eq:small-input} and the small-section hypothesis. The threshold $B_\star$ in the active changes is always the original one.
\end{proof}

% PP Pseudo-Proofs/5_positions/16_iteration.md#5_positions/16_iteration::lem::count
\begin{lemma}\label{lem:iteration-count}
From an initial comparison of prime dimension $m_0>0$, both the number of positive nodes through level $k$ and the square of the prime dimension at any one of them are at most
\begin{equation}\label{eq:iteration-count}
                            m_0^2\,2^{O(W+\mathfrak r^2)} .
\end{equation}
\end{lemma}
\begin{proof}
At prime dimension $m$ use $\Psi=m^2 2^{c W_c}$ with $c\Ge2C_1$. The passive exponent is constant in each tree. Since $2b_i\Le cw_i$ by \eqref{eq:level-orders}, these weights satisfy \eqref{eq:frame-weight}. At level $j<k$ the parameters in \eqref{eq:frame-cutoff} obey
\begin{equation}\label{eq:level-parameters}
      A=O(2^{-j}\mathfrak r W),\qquad e=O(\mathfrak r^2),\qquad
                            v=O(\mathfrak r).
\end{equation}
Indeed $u_i\Le2+\log|G_i|$ and $1\Le n_i^2\log Q_i$, also for a trivial listed group. Use \eqref{eq:level-weights} for the sum. By $M_0\Ge\sqrt{Av}$ the ratio of total node weight in a tree to its entry weight is at most
\begin{equation*}
           2^{O(v+Av/M_0)}
                  \Le 2^{O(\mathfrak r+2^{-j/2}\mathfrak r\sqrt W)},
\end{equation*}
by \eqref{eq:frame-sum}. This includes the root.

At each node there is at most one residual comparison. By \eqref{eq:level-dimensions} the sum of entry weights it sends to the next level is at most $2^{O(W/\sqrt{\mathfrak r})}\Psi$. We used that the sum of the squared dimensions is at most the square of their sum and that each new $W_c$ is at most the incoming one. In particular the ratio is independent of $m$. Sum first over the current trees and then apply this multiplier.

Through $k$ levels the logarithm of the product of all these multipliers is
\begin{equation}\label{eq:iteration-growth}
          O\biggl(k\mathfrak r+
             \mathfrak r\sqrt W\sum_{j<k}2^{-j/2}
                       +\frac{kW}{\sqrt{\mathfrak r}}\biggr)
                     =O(W+\mathfrak r^2).
\end{equation}
Indeed the series is geometric, $k=O(\sqrt{\mathfrak r})$ and $2\mathfrak r\sqrt W\Le\mathfrak r^2+W$. Adding the level totals costs at most a factor $k+1$. The initial weight was $m_0^2 2^{cW}$. Every positive node has weight at least one and at least its squared dimension, proving both assertions.
\end{proof}
\fi

\section{Transport at named positions}\label{sec:named-result}
\ifoutline\else
% PP Pseudo-Proofs/5_positions/16_iteration.md#5_positions/16_iteration::thm::named_transport
\begin{theorem}\label{thm:named}
Let $P$ be a solvable permutation group and $G_i\Le\GL_{a_i}(q_i)$ individually listed matrix groups at fixed positions. Let $H\Le P\times\prod_iG_i$ be given by joint generators. Suppose all $q_i$ and the coefficient field have the same characteristic $p$. Given the projective action of $H$ and the commuting algebra in Definition~\ref{def:named-comparison}, we can compute the entire transporter \eqref{eq:named-task} at a deterministic bit cost of
\begin{equation}\label{eq:named-time}
                            2^{O(W+\mathfrak r^2)}N^{O(1)}.
\end{equation}
Here the parameters are those of \eqref{eq:iteration-input}. On success we give a representative, generators of the source stabilizer and a correcting unit.
\end{theorem}
\begin{proof}
The zero cases and the bounded range of $\mathfrak r$ were settled directly. A complementary edge decreases active mass and each change increases the bounded level. At small remaining mass enumerate the active image and apply Proposition~\ref{prop:small-terminal} to its kernel on the passive domains, using Lemma~\ref{lem:iteration-level}(a). At level $k$ we have $U_c\Le W$ by \eqref{eq:level-weights}. The entire active image now has order at most $2^{O(W)}$ by \eqref{eq:level-orders}. Enumerate it and use the same passive calculation. Induction through Proposition~\ref{prop:frame-tree} and \eqref{eq:level-inflation} proves correctness, keeping full preimages and merging the resulting cosets.

In the original parameters we have at most $W$ listed domains, each of size at most $2^{O(\mathfrak r^2)}$ by \eqref{eq:level-orders} and \eqref{eq:small-input}, along with the original solvable domain. Use regular actions for the lists and compress the generators on their disjoint union by Lemma~\ref{lem:presentations-sift}. Each generator receives its own matrix, evaluated by a membership program in the preceding presentation. Keep the previous lifts, restriction maps and representatives at the parent. No child inherits a chain of generator programs.

At prime dimension $m>0$ write the field in a prime basis with its multiplication table. Both its degree and the matrix dimension are at most $m$. The action matrices, algebra bases and changes of coordinates have size polynomial in these quantities and the permutation data. At a central split Lemma~\ref{lem:central-splitting} adds degree at most $M^2$ locally, with $M$ bounded in the proof of Lemma~\ref{lem:iteration-level}(b). By \eqref{eq:iteration-count} all node data and these local extensions have size at most \eqref{eq:named-time}, since the initial $W,m_0,p$ are polynomially bounded by $N$. This bounds each new description directly, without iterating a polynomial in the length of the preceding one.

Finally \eqref{eq:level-parameters} gives $M_0=O(\mathfrak r^2+\mathfrak r\sqrt W)$ and $te=O(\mathfrak r^2)$ in a frame tree. Thus \eqref{eq:frame-work}, the enumerations, the group changes and the complete passive calculations all fit \eqref{eq:named-time} per node. By \eqref{eq:iteration-growth} the count in \eqref{eq:iteration-count} adds only $O(W+\mathfrak r^2+\log(m_0+2))$ to the logarithm of this cost. Only the fixed eight changes of Proposition~\ref{prop:small-terminal} used composition of a bounded number of polynomial estimates. Recover the representative's unit on the original module by Lemma~\ref{lem:named-operations}.
\end{proof}

% PP Pseudo-Proofs/5_positions/16_iteration.md#5_positions/16_iteration::cor::subspace
\begin{corollary}\label{cor:named-subspace}
Under the matrix and characteristic hypotheses of Theorem~\ref{thm:named}, the full transporter of two explicit subspaces for the projective action is computable within \eqref{eq:named-time}.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:named-stack}, stacking the bases preserves the positions and the group. The rank and initial prime dimension are polynomially bounded in $N$. The returned labels give the full transporter.
\end{proof}

We have reached the scale suggested by the example of $r$ copies of $\GL_r(2)$. There $W=r^2$ and $\mathfrak r=r$, so even the full coset costs $2^{O(r^2)}N^{O(1)}$. There is still a field condition in Theorem~\ref{thm:named}. The original coordinate calculation can involve a classical group defined in one characteristic acting on vectors over another. We next return to the representations from which those coordinates arose.
\fi
\chapter{Rational coordinates in different characteristics}\label{ch:rational-coordinates}
\ifoutline\else
A coordinate of a vector is the value of a linear functional. If the functional is known only up to a scalar, its kernel is still a well-defined label. We may therefore ask for a small set of hyperplanes which the group permutes and whose intersection is zero. Each hyperplane then supplies a one-dimensional output. The group that moves the hyperplanes disappears from the projective comparison at a fixed label.

This observation will let us apply Theorem~\ref{thm:named} when some groups are given over fields of the wrong characteristic. We will choose these hyperplanes over the field of the vectors being compared. For some classical groups we can do so on the original module. For the others we will use a second or fourth tensor power. Both fit into the fourth power already used in \eqref{eq:fourth-coordinates}.
\fi

\section{Lines over the coefficient field}\label{sec:rational-lines}
\ifoutline\else
% PP Pseudo-Proofs/3_algebra/5_linear.md#3_algebra/5_linear::def::dual
\begin{definition}\label{def:rational-lines}
Take a large classical model (Definition~\ref{def:large-classical}) with natural space $A$ of dimension $s\Ge20$, parameter $q$ in characteristic $\ell$, matrix field size $Q\in\{q,q^2\}$ and simple scalar quotient $T$ of $G=\widetilde T$. Let
\begin{equation*}
                       T=\Inn(T)\Le J\Le\Aut(T).
\end{equation*}
Give these groups by lists and identifications. Suppose $J$ acts projectively on an $h$-dimensional space $X$ over an explicit finite field $E$ of characteristic $p\ne\ell$, with $h\Ge2$. We can evaluate a matrix lift for each listed element of $J$ in time polynomial in the explicit data. Assume projective faithfulness and absolute irreducibility on $T$. Write $K=\overline E$ and $X_K=K\otimes_E X$.

A \emph{rational family of degree $a$} is a $J$-invariant set of $E$-lines spanning $(X^*)^{\otimes a}$. We require representatives over $E$, at most $(h+2)^{O(1)}$ lines and a deterministic construction polynomial in the explicit group lists and matrix data, with the field conventions of Proposition~\ref{prop:algebra-cost}.
\end{definition}

The right dual action takes $\varphi$ to the functional $x\mapsto\varphi(xg^{-1})$ for a chosen lift of $g$. Its line is independent of the lift. Our choices of degree are given in Table~\ref{tab:dual-powers}. The lower limit twenty leaves room to remove two hyperbolic pairs while staying in the range of the covering results. Models of dimension sixteen through nineteen already satisfy $\log|T|=O(\log\mu(T))$ by \eqref{eq:rank-index}.

\begin{table}[htbp]
  \centering
  \small
  \renewcommand{\arraystretch}{1.12}
  \begin{tabular}{@{}lcc@{}}
    \toprule
    Natural action & Degree $a$ & Products for degree four\\
    \midrule
    Special linear & $1$ & four lines\\
    Special unitary & $2$ & two lines\\
    Symplectic, $q$ even & $2$ & two lines\\
    Symplectic, $q$ odd & $4$ & one line\\
    Orthogonal & $1$ & four lines\\
    \bottomrule
  \end{tabular}
  \caption{Tensor powers of the dual module over $E$. In the symplectic rows $q$ is the defining field size.}
  \label{tab:dual-powers}
\end{table}

% PP Pseudo-Proofs/3_algebra/5_linear.md#3_algebra/5_linear::lem::linearize
\begin{lemma}\label{lem:rational-lifts}
For the special linear, special unitary and symplectic groups in natural dimension at least sixteen the inner projective action pulls back to a constructible linear action of $G$ over $E$. A projective action of such a $G$ over $K$ also lifts uniquely. In all four series $[J:T]\Le3\log|T|$.
\end{lemma}
\begin{proof}
The Schur cover of the simple group is isomorphic to the indicated simply connected group in this range \citep[proofs of Lemmas~2.4, 3.2, 4.1 and~5.1]{Nguyen11}. In particular $G$ is perfect. The universal central extension maps onto our specified cover $G\to T$. Indeed its image together with the central kernel fills $G$, and taking commutators leaves the image. The orders agree, so the map is an isomorphism. Thus the universal property applies to the particular projection we are using.

Pull back $\GL(X)\to\PGL(X)$ to $T$. This is a central extension over $E$ itself, so the universal property supplies the lift on $G$. To evaluate it, use arbitrary representative matrices for every pair of elements of $G$ and form their commutators. All scalar choices cancel. We obtain the genuine values on the commutators, which generate $G$. Traversal of the table gives the linear action without a search through $E^\times$.

For a projective action of $G$ itself, take the corresponding central extension $D\to G$. Its derived group $D'$ maps onto $G$. A lift of a central element of $G$ has central commutators in $D$, so its commutator map is a homomorphism to the central kernel and kills $D'$. Thus $D'\to T$ is central. The universal map $G\to D'$ projects to the identity on $G$ by uniqueness over $T$. This is a lift, unique because two lifts differ by a character of the perfect group $G$. For the argument over $K$ the finitely many representatives may first be placed in a finite extension of $E$. Finally the index bound follows from \eqref{eq:compact-action}. The orthogonal case will require a lift only on an additive subgroup.
\end{proof}

In the next lemma the direction of the module map is important. We allow $p$ to divide the order of $G$. Occurrence as a composition factor in a permutation module would give no right to project the permutation module onto that factor.

% PP Pseudo-Proofs/3_algebra/5_linear.md#3_algebra/5_linear::lem::rational
\begin{lemma}\label{lem:dual-descent}
Assume the linear lift of Lemma~\ref{lem:rational-lifts}. For fixed $a\Ge1$, if there is a $G$-equivariant embedding
\begin{equation}\label{eq:rational-embedding}
             X_K^{\otimes a}\lhook\joinrel\longrightarrow K[A^u],
                 \qquad |A|^u\Le(h+2)^C,
\end{equation}
with absolute $C$, one can construct a rational family of degree $a$.
\end{lemma}
\begin{proof}
Put $Z=(X^*)^{\otimes a}$. The point basis identifies a permutation module with its dual. Dualizing \eqref{eq:rational-embedding} gives the surjection
\begin{equation}\label{eq:dual-surjection}
                     K[A^u]\longrightarrow K\otimes_E Z .
\end{equation}
The image of a point is fixed by its stabilizer. Thus the fixed spaces of all the point stabilizers span the target. A fixed space is the kernel of stacked differences from the identity. Extending scalars preserves the ranks of these equations and of the sum of the resulting spaces, so already over $E$ we have
\begin{equation}\label{eq:rational-span}
                           Z=\sum_{\alpha\in A^u} Z^{G_\alpha}.
\end{equation}

Try tuple lengths starting at zero until \eqref{eq:rational-span} holds. Compute stabilizers from the list and the fixed spaces by linear equations. At one point per orbit take a basis of the fixed space, then take the $G$-orbits of the basis lines. These span all the indicated spaces by transport. Each basis vector is fixed by the entire point stabilizer, so at most $h^a |A|^u$ lines are needed before closing under $J$. The same rule at length zero applies if the entire space is fixed.

To bound the extra factor for $J$, the first-row subgroup inside the copy of $\SL_j(q)$ of Lemma~\ref{lem:classical-row} acts nontrivially on $X_K$ by projective faithfulness. Its order is prime to $p$. The character argument of Lemma~\ref{lem:cross-model} on this subgroup gives $h\Ge q^{j-1}-1$ with $j-1\Ge s/4$. Thus even if the search stops at zero,
\begin{equation}\label{eq:dual-size}
               |A|=Q^s\Le(h+1)^8,\qquad
               \log|T|\Le s^2\log Q=O(\log^2(h+2)).
\end{equation}
Apply Lemma~\ref{lem:rational-lifts}. Normalize each line by its first nonzero coordinate and remove repetitions. The search through all shorter lengths costs at most a geometric sum in $|A|$, and all the final calculations are over $E$.
\end{proof}
\fi

\section{Special linear groups}\label{sec:rational-linear}
\ifoutline\else
The special linear case allows a direct construction. One nonzero vector of $X^*$ suffices if its orbit is small. We follow a sequence of stabilizers and at each costly step pass to a smaller rational subspace.

% PP Pseudo-Proofs/3_algebra/5_linear.md#3_algebra/5_linear::thm::special_linear
\begin{proposition}\label{prop:rational-linear}
For $G=\SL_s(q)$ a single orbit gives a rational family of degree one.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:rational-lifts} on $X^*$. At dimension $j$ keep a nonzero $E$-space $W$ on which the current subgroup acts through either $G_j=\SL_j(q)$ or a stabilizer $P_j$ of a nonzero natural vector or covector. Keep the kernels of previous quotient maps, acting trivially on $W$. Begin with $G_s$ and $W=X^*$. If $j\Le2$, take the kernel of this last action at index less than $q^3$ and choose any nonzero vector of $W$.

For $j\Ge3$ the stabilizer $P_j$ is $U\rtimes G_{j-1}$ with $U$ the additive row or column group of dimension $j-1$, by writing matrices in an adapted basis. If a full $G_j$ acts trivially, stop. Otherwise enter $P_j$ at index $q^j-1$ by transitivity on the nonzero vectors. In such an entry $U$ acts nontrivially, since its conjugates contain the elementary additions generating $G_j$. If we already have $P_j$ and $U$ acts trivially, retain $U$ in the kernel and continue with $G_{j-1}$ at no index cost.

When $U$ acts nontrivially take a nonzero $\F_\ell$-linear functional on $\F_q$ and apply it to the first entry in $U$, obtaining $\lambda$. Put $U_0=\ker\lambda$. Over $K$ the $t=q^{j-1}-1$ nontrivial characters of $U$ have common positive multiplicity $b$. Indeed the dot product followed by our functional parametrizes the characters after choosing a primitive $\ell$-th root, and $G_{j-1}$ acts transitively on nonzero parameters. On the given space over $E$ form
\begin{equation}\label{eq:rational-weight}
              W'=W^{U_0}\cap\ker\biggl(|U|^{-1}\sum_{u\in U}\rho(u)\biggr),
\end{equation}
using the current genuine action. The average removes the trivial character. The nontrivial characters trivial on $U_0$ are the $\ell-1$ nonzero multiples of $\lambda$. By invariance of rank under scalar extension,
\begin{equation*}
                 0<\dim W'=(\ell-1)b,\qquad
                       t\Le(\ell-1)\dim W/\dim W'.
\end{equation*}
The stabilizer of $\lambda$ in the complement is a $P_{j-1}$ and preserves $W'$. Retain $U_0\rtimes P_{j-1}$ at index $\ell t$ and continue on $W'$ with quotient $P_{j-1}$.

Including a possible entry from $G_j$, this step has index at most
\begin{equation*}
                  \ell t^3\Le\ell^4(\dim W/\dim W')^3,
\end{equation*}
since $q^j-1\Le(q^{j-1}-1)^2$ for $j\Ge3$. The dimension ratios telescope. A final nonzero vector is fixed by a subgroup of index at most $\ell^{4s}q^3h^3$. The initial first-row argument gives $h\Ge q^{s-1}-1$, so this index is polynomial in $h$. Its line has at most this many inner images. Close under $J$ using Lemma~\ref{lem:rational-lifts}. The orbit spans by irreducibility of the dual, since the annihilator of a proper nonzero invariant dual space would be a proper nonzero invariant subspace of $X$. The subgroups and averages use the listed model, and \eqref{eq:rational-weight} requires no extension-field vector.
\end{proof}
\fi

\section{Unitary and symplectic restrictions}\label{sec:classical-restriction}
\ifoutline\else
% PP Pseudo-Proofs/3_algebra/6_unitary.md#3_algebra/6_unitary::def::parabolic
For the unitary and symplectic groups we will construct the embedding \eqref{eq:rational-embedding}. We use the idea of the parabolic arguments in \citet[proofs of Theorems~3.5 and~3.6]{GLT19}. We give the maps on modules explicitly, since restriction to a smaller classical group need not be semisimple over $K$.

For the matrix formulas and module maps in these calculations we use left actions on columns. A right action on rows gives the left action $g\cdot x=x\rho(g^{-1})$, with matrix $\rho(g^{-1})^{\mathsf T}$ after transposing the rows. This preserves equivariance and fixed spaces. On the natural space the invariant form identifies this dual action with the usual column action as a permutation action. In the unitary case the identification is semilinear. Write $G_j$ for the same classical series in natural dimension $j$. At $j\Ge20$ remove $a/2$ hyperbolic pairs, retaining their perpendicular complement $B$ of dimension $j-a$. The group $G_{j-a}$ acts there and fixes the removed pairs pointwise. The local integer $a$ now counts the dimensions removed. For the parameter $z\in B^b$ use the following choices.
\begin{equation}\label{eq:parabolic-parameters}
 \begin{array}{lccc}
           &a&b& |B|^{b/2}\\ \hline
   \text{Special unitary}&2&1&q^{j-2}\\
   \text{Symplectic, }q\text{ even}&4&2&q^{j-4}\\
   \text{Symplectic, }q\text{ odd}&2&1&q^{(j-2)/2}
 \end{array}.
\end{equation}
Write $[e_i,f_k]=\delta_{ik}$ for the alternating pairings. Take the Hermitian form $(x,y)$ linear in $y$ and write $\bar z=z^q$ for field conjugation. In the unitary case choose $\kappa+\bar\kappa=1$. The trace onto $\F_q$ is surjective because the linear map given by $z+z^q$ is nonzero, as its degree is less than $q^2$. The norm onto $\F_q^\times$ is surjective by cyclicity.

% PP Pseudo-Proofs/3_algebra/6_unitary.md#3_algebra/6_unitary::lem::parameters
\begin{lemma}\label{lem:parabolic-parameters}
In each row of \eqref{eq:parabolic-parameters} there is a subgroup of $G_j$ with central parameters $Z(t)$ and representatives $U(z)$ for its quotient by this central subgroup, $z\in B^b$. The group $G_{j-a}$ centralizes $Z$ and sends $U(z)$ to $U(gz)$ by conjugation. The product has the form
\begin{equation}\label{eq:parabolic-product}
                   U(z)U(w)=Z(c(z,w))U(z+w),
\end{equation}
with $c$ biadditive and additive over orthogonal direct sums of $B$. There is a nonzero subgroup $Z_0$ of the central parameters whose nonzero elements give nonscalar matrices. For every $z\ne0$, the values $c(z,w)-c(w,z)$ as $w$ varies cover $Z_0$.
\end{lemma}
\begin{proof}
In the special unitary group fix $e$ of a removed pair $e,f$ with $(e,f)=1$. Use the maps
\begin{equation*}
   x\longmapsto x-(z,x)e\quad(x\in B),\qquad
   f\longmapsto f+z+te,\qquad t+\bar t=-(z,z).
\end{equation*}
The mixed pairings with the image of $f$ vanish and the trace condition gives its zero norm. These matrices are unitriangular. Composition adds the two $z$'s and adds the $t$'s with correction $-(z,w)$. At $z=0$ we obtain the trace-zero line $Z=Z_0$. Use $t=-\kappa(z,z)$ for $U(z)$. Subtracting the parameter for $z+w$ gives
\begin{equation*}
    c(z,w)=\kappa(w,z)-\bar\kappa(z,w),\qquad
    c(z,w)-c(w,z)=(w,z)-(z,w).
\end{equation*}
For $z\ne0$ the value $(z,w)$ ranges over $\F_{q^2}$ and $\bar y-y$ ranges over the trace-zero line.

In the symplectic group with $q$ even, fix $e_1,e_2$ and for a two by two matrix $R$ take
\begin{align*}
       x&\longmapsto x+\sum_i[z_i,x]e_i\quad(x\in B),\\
       f_k&\longmapsto f_k+z_k+\sum_i R_{ik}e_i,\qquad
                           R+R^{\mathsf T}=([z_i,z_k])_{ik}.
\end{align*}
The matrix condition gives zero pairings between the images of the $f_k$, and the other pairings follow by cancellation. Products add the parameters with an extra matrix $([z_i,w_k])_{ik}$. At $z=0$ we have the space $Z$ of symmetric matrices. In $U(z)$ set all entries but $R_{12}=[z_1,z_2]$ to zero. Subtracting the section at $z+w$ gives
\begin{equation*}
      c(z,w)=\begin{pmatrix}
           [z_1,w_1]&[z_2,w_1]\\ [z_2,w_1]&[z_2,w_2]
            \end{pmatrix}.
\end{equation*}
The commutator parameter has zero diagonal and off-diagonal entry $[z_2,w_1]+[w_2,z_1]$. For $z\ne0$ it covers the symmetric off-diagonal line $Z_0$.

For the symplectic group with $q$ odd use one pair. Fix $e$, take $x\mapsto x+[z,x]e$ on $B$ and $f\mapsto f+z+te$ for $t\in\F_q$. The mixed pairing is preserved since $[x,z]+[z,x]=0$. At $z=0$ use $Z=Z_0=\F_q$ and take $t=0$ in $U(z)$. The correction is $c(z,w)=[z,w]$, so the commutator parameter $2[z,w]$ ranges over the field. This is the calculation that requires two pairs in even characteristic.

In each case a nonzero central parameter changes some $f_i$ and fixes the $e_i$, so it is nonscalar. The asserted conjugations, biadditivity and additivity over orthogonal sums follow from the displayed form expressions.
\end{proof}

% PP Pseudo-Proofs/3_algebra/6_unitary.md#3_algebra/6_unitary::def::twisted
\begin{definition}\label{def:twisted-operators}
Fix a character $\chi:Z\to K^\times$ nontrivial on $Z_0$. For any nondegenerate space $C$ in the same series use the corresponding formula for $c$, keeping $\kappa$ fixed when needed. The \emph{twisted group algebra} $\cD(C,\chi)$ has a basis indexed by $C^b$ with product
\begin{equation}\label{eq:twisted-operators}
                         D_zD_w=\chi(c(z,w))D_{z+w}.
\end{equation}
\end{definition}

Biadditivity gives associativity, $D_0$ is the identity and each $D_z$ is a unit. The point of the twist is that a whole space of operators becomes visible in a single character space.

% PP Pseudo-Proofs/3_algebra/6_unitary.md#3_algebra/6_unitary::lem::matrix
\begin{lemma}\label{lem:twisted-module}
The algebra $\cD(C,\chi)$ is the full endomorphism algebra of a space $W(C,\chi)$ of dimension $|C|^{b/2}$. For $\dim C\Ge16$ the group of the given series on $C$ has a genuine action on $W(C,\chi)$ implementing $D_z\mapsto D_{gz}$. On restriction to the group of a nondegenerate summand $C'$ of dimension at least sixteen, fixing its perpendicular complement, the module contains a copy of $W(C',\chi)$.
\end{lemma}
\begin{proof}
Conjugation by $D_w$ multiplies $D_z$ by $\chi(c(w,z)-c(z,w))$. These characters of $w$ are distinct by Lemma~\ref{lem:parabolic-parameters} applied to each nonzero difference of indices. Averaging those conjugations against the inverse of one character projects onto its basis line. Indeed $|C|^b$ is invertible in $K$ and the sum of a nontrivial character vanishes by translation. A nonzero two-sided ideal therefore contains a basis unit. The algebra is simple and, over the algebraically closed field $K$, a full matrix algebra. Comparing dimensions gives the asserted dimension of $W(C,\chi)$.

The isometries in the specified group act by algebra automorphisms. Each is implemented by an invertible matrix unique up to scalar by the matrix-unit proof of Lemma~\ref{lem:inner-matrix}. The projective action lifts uniquely by Lemma~\ref{lem:rational-lifts}. On $C=C'\perp C''$ additivity of $c$ identifies the algebra by its product basis with $\cD(C',\chi)\otimes\cD(C'',\chi)$. Its simple module is the tensor product of the two simple modules. On the smaller group the first genuine action tensored with the identity implements the same conjugation as the restricted action. Their scalar discrepancy is a character of a perfect group and vanishes. Tensoring with any nonzero vector in the second factor gives the inclusion. We needed no lift on the possibly small space $C''$.
\end{proof}

% PP Pseudo-Proofs/3_algebra/6_unitary.md#3_algebra/6_unitary::lem::descent
\begin{lemma}\label{lem:complement-quotient}
For a nontrivial simple $K G_j$-module $Y$ with $j\Ge20$, there are a character as in Definition~\ref{def:twisted-operators} and a simple $K G_{j-a}$-module $Y'$ with an equivariant surjection
\begin{equation}\label{eq:complement-quotient}
           Y\!\downarrow_{G_{j-a}}\longrightarrow
                    W(B,\chi)\otimes Y',\qquad
                   \dim Y\Ge |B|^{b/2}\dim Y'.
\end{equation}
\end{lemma}
\begin{proof}
If $Z_0$ acts trivially, the kernel has nontrivial image in the simple scalar quotient by Lemma~\ref{lem:parabolic-parameters}. This image is the whole quotient. The remaining action would be abelian, hence trivial by perfection. Thus some character $\chi$ nontrivial on $Z_0$ occurs. Since $Z$ is an $\ell$-group and $p\ne\ell$, projection onto its $\chi$-space $Y_\chi$ exists and commutes with $G_{j-a}$.

On $Y_\chi$ the operators $U(z)$ satisfy \eqref{eq:twisted-operators} by \eqref{eq:parabolic-product}. By Lemma~\ref{lem:twisted-module} and the matrix units we have $Y_\chi=W(B,\chi)\otimes L$ for a nonzero multiplicity space $L$. Divide the action matrix of each element of $G_{j-a}$ by the implementing matrix on the first factor. The result lies in the commutant $1\otimes\End(L)$. This gives a genuine action on $L$, since both original actions are genuine and the two tensor factors commute. Choose a simple quotient $Y'$ of $L$. Compose projection onto $Y_\chi$ with the quotient on the second factor. This gives the surjection even when the original restriction to $G_{j-a}$ is not semisimple.
\end{proof}
\fi

\section{Embeddings into permutation modules}\label{sec:permutation-embedding}
\ifoutline\else
The arrow in \eqref{eq:complement-quotient} goes out of a restriction. Our aim is an injection for the whole group as in \eqref{eq:rational-embedding}. We first determine which tensor power turns the implementing modules into permutation modules. We then translate a map on a subgroup to obtain the required injection.

% PP Pseudo-Proofs/3_algebra/7_symplectic.md#3_algebra/7_symplectic::lem::powers
\begin{lemma}\label{lem:permutation-power}
For $W=W(C,\chi)$ as in Lemma~\ref{lem:twisted-module} with $\dim C\Ge16$ we have a genuine module isomorphism
\begin{equation}\label{eq:permutation-power}
     W^{\otimes e}\simeq K[C^{be/2}],\qquad
       e=\begin{cases}
         2&\text{in unitary type or symplectic type with }q\text{ even},\\
         4&\text{in symplectic type with }q\text{ odd}.
       \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
The operators $D_z^{-\mathsf T}$ on $W^*$ have the same product \eqref{eq:twisted-operators} with character $\chi^{-1}$, since inverse transpose preserves the order of multiplication. They are a basis, each proportional to $D_{-z}^{\mathsf T}$. Both bases are permuted under the respective conjugation actions. In particular
\begin{equation}\label{eq:dual-permutation}
                  W\otimes W^*\simeq\End(W)\simeq K[C^b].
\end{equation}
An equivariant algebra isomorphism between the full endomorphism algebras of two genuine modules for this group gives a module isomorphism. Indeed transport of matrix units gives a linear isomorphism of the spaces, and the remaining scalar discrepancy of the actions is a character, trivial by perfection.

For symplectic type with $q$ even we have $\chi=\chi^{-1}$. In unitary type take $\delta$ of norm $-1$, so $c(\delta z,\delta w)=-c(z,w)$ and scaling commutes with the group. In both cases, with $\delta=1$ in the first case, $D_z\mapsto D_{\delta z}^{-\mathsf T}$ is an equivariant algebra isomorphism. Therefore $W\simeq W^*$ and \eqref{eq:dual-permutation} proves the assertion.

Suppose $q$ is odd in symplectic type. Choose $v,w\in\F_q$ with $v^2+w^2=-1$. The squares and $-1$ minus the squares intersect since each set has size $(q+1)/2$. On entries two and four of $C^4$ apply the matrix
\begin{equation*}
                  \begin{pmatrix}v&-w\\w&v\end{pmatrix},
\end{equation*}
leaving entries one and three fixed. The resulting transformation $R$ is invertible, commutes with the diagonal group and satisfies
\begin{equation*}
          \sum_{i=1}^4[(Rz)_i,(Rz')_i]
                       =\sum_{i=1}^4(-1)^{i+1}[z_i,z'_i] .
\end{equation*}
Thus the basis tensors $\bigotimes_i D_{(Rz)_i}$ have the same multiplication rule as the corresponding tensors
\begin{equation*}
              D_{z_1}\otimes D_{z_2}^{-\mathsf T}\otimes
              D_{z_3}\otimes D_{z_4}^{-\mathsf T}.
\end{equation*}
Matching the bases gives an equivariant algebra isomorphism. The preceding character argument now gives $W^{\otimes4}\simeq(W\otimes W^*)^{\otimes2}$, which is $K[C^2]$ by \eqref{eq:dual-permutation}. The change of indices took place over the defining field and works also when $p=2$.
\end{proof}

% PP Pseudo-Proofs/3_algebra/7_symplectic.md#3_algebra/7_symplectic::lem::embed
\begin{lemma}\label{lem:induced-embedding}
There are $t\Ge1$ characters $\chi_1,\ldots,\chi_t$ as in Definition~\ref{def:twisted-operators} and a pointwise stabilizer $H$ of $f\Le23t$ ordered natural vectors such that
\begin{equation}\label{eq:induced-embedding}
         X_K\lhook\joinrel\longrightarrow K[G/H]\otimes
                       \bigotimes_{i=1}^t W(A,\chi_i),\qquad
                       \log_q h\Ge st/4 .
\end{equation}
\end{lemma}
\begin{proof}
Start with the simple $K G_s$-module $X_K$ from Lemma~\ref{lem:rational-lifts}. Apply Lemma~\ref{lem:complement-quotient} while the simple module is nontrivial and the natural dimension at least twenty. Projective faithfulness ensures a first step. After $t$ steps the remaining dimension $r=s-at$ is at least sixteen. At each step tensor the new surjection with the restrictions of the preceding implementing modules. The composite is a $G_r$-surjection from $X_K$ onto their restricted product tensored with the final simple module. By \eqref{eq:parabolic-parameters} and \eqref{eq:complement-quotient},
\begin{equation*}
              \log_q h\Ge\tfrac12\sum_{i=1}^t(s-ai)
                     =\frac{t(s+r-a)}4\Ge\frac{st}4 .
\end{equation*}

Put $D=\bigotimes_i W(A,\chi_i)$. If the terminal simple module is trivial, set $H=G_r$ and take the $f=at$ vectors of the removed hyperbolic pairs. Their span is nondegenerate, so their pointwise stabilizer is exactly $G_r$, with the determinant-one condition on the remaining block in unitary type. By Lemma~\ref{lem:twisted-module} each earlier implementing module embeds on restriction into the corresponding full-dimensional one. Compose these inclusions with the surjection just obtained. We now have a nonzero $H$-map $\varphi:X_K\to D$.

If the terminal simple module is nontrivial, then $r\Le19$. Take $H=1$ and use a basis of $f=s=at+r\Le23t$ vectors. In this case any nonzero linear map $\varphi:X_K\to D$ suffices. In either case define
\begin{equation}\label{eq:induced-map}
                 x\longmapsto\sum_{gH\in G/H}
                              e_{gH}\otimes g\varphi(g^{-1}x).
\end{equation}
Replacing $g$ by $gu$ for $u\in H$ leaves the term unchanged by equivariance of $\varphi$. Translating the summands gives equivariance for $G$. The identity coset shows that the map is nonzero, and its kernel is zero by simplicity of $X_K$. This proves \eqref{eq:induced-embedding} without splitting any of the surjections in \eqref{eq:complement-quotient}.
\end{proof}

% PP Pseudo-Proofs/3_algebra/7_symplectic.md#3_algebra/7_symplectic::thm::families
\begin{proposition}\label{prop:rational-symplectic}
There is a rational family of degree two in special unitary type for every $q$ and in symplectic type for even $q$. In symplectic type for odd $q$ there is one of degree four.
\end{proposition}
\begin{proof}
Raise \eqref{eq:induced-embedding} to the power $e$ of \eqref{eq:permutation-power} and regroup. The target is the permutation module on
\begin{equation*}
                          (G/H)^e\times A^{bet/2}.
\end{equation*}
The coset $gH$ is the ordered translate of the $f$ vectors. Thus this set embeds equivariantly into $A^u$ with $u=ef+bet/2\Le96t$, and its permutation module embeds by the point basis. By $Q\Le q^2$ and \eqref{eq:induced-embedding},
\begin{equation*}
                             |A|^u\Le q^{192st}\Le h^{768}.
\end{equation*}
Lemma~\ref{lem:dual-descent} gives the rational lines, with \eqref{eq:dual-size} controlling the final enlargement to $J$. The exponent here only certifies that the search in \eqref{eq:rational-span} is polynomial. The auxiliary characters, the map in \eqref{eq:induced-map} and the algebraic closure enter the proof of termination. The search itself uses the original field.
\end{proof}
\fi

\section{An additive lift for orthogonal groups}\label{sec:orthogonal-lift}
\ifoutline\else
In the orthogonal case we need only lift the additive subgroup on which we take character spaces. This will give a small orbit of a rational line directly, including for both even-dimensional signs. We continue with left actions in the matrix calculations.

% PP Pseudo-Proofs/3_algebra/8_orthogonal.md#3_algebra/8_orthogonal::def::orthogonal
Write $\cQ$ for the quadratic form on the current natural space $V$ of dimension $m$ over $\F_q$, and put $B(v,w)=\cQ(v+w)-\cQ(v)-\cQ(w)$. We use nondegenerate $B$, which allows odd dimension when $q$ is odd. In even characteristic the odd-dimensional simple series was placed in symplectic type in Proposition~\ref{prop:linear-model}. Let $O(V)$ be the isometry group and $\Omega(V)=O(V)'$. For a nonzero singular $e$ and $w\in e^\perp$ put
\begin{equation}\label{eq:orthogonal-map}
       U_e(w)z=z+B(z,e)w-B(z,w)e-\cQ(w)B(z,e)e .
\end{equation}
Set $U_0(w)=1$. Let $H(V)$ be generated by all these maps. Use hyperbolic pairs $e,f$ with $B(e,f)=1$ and $\cQ(e)=\cQ(f)=0$.

% PP Pseudo-Proofs/3_algebra/8_orthogonal.md#3_algebra/8_orthogonal::lem::elementary
\begin{lemma}\label{lem:elementary-isometries}
For $m\Ge8$ we have $H(V)\Le\Omega(V)$. The group $H(V)$ is transitive on ordered hyperbolic pairs and $[O(V):H(V)]\Le q^{49}$.
\end{lemma}
\begin{proof}
In dimension at least three, the sum of $1-\cQ^{q-1}$ over all vectors vanishes in $\F_q$. Each monomial has a variable of degree less than $q-1$ and its sum in that variable vanishes by scaling, or by $q=0$ in the field for degree zero. Thus the number of zeros of $\cQ$ is divisible by $\ell$. Besides the origin there is a nonzero singular $e$. Choose $f$ pairing to one and replace it by $f-\cQ(f)e$. In a space with such a pair the singular vectors span additively. Indeed for $w$ in the plane complement the vector $e+w-\cQ(w)f$ is singular, and all scalar multiples of singular vectors are singular.

Write $a=B(z,e)$ and $b=B(z,w)$. The change of norm in \eqref{eq:orthogonal-map} is $a^2\cQ(w)+ab-a(b+a\cQ(w))=0$. The polar identity gives $U_e(w)U_e(v)=U_e(w+v)$, and adding a multiple of $e$ to $w$ has no effect. Thus we may take $w$ in the complement $C$ of the pair. Conjugation by an isometry transports both indices.

Differences $gv-v$ for $g\in O(C)$ span $C$ additively. Indeed, given a nonzero singular $a_0$ choose a partner and a second perpendicular hyperbolic pair with first vector $b_0$. A shear taking $b_0$ to $b_0+a_0$, with inverse transpose on the partners, realizes $a_0$ as a difference. The dimension of $C$ is at least six, and singular vectors span. Extending $g$ trivially on the first pair gives
\begin{equation*}
             [g,U_e(v)]=U_e(gv-v),\qquad [g,h]=ghg^{-1}h^{-1}.
\end{equation*}
Hence all generators lie in $\Omega(V)$.

To send $e$ to $bf$ for $b\ne0$, choose $w\in C$ with $\cQ(w)=-b$ using another pair. First $U_f(w)$ gives $e+w+bf$. Then $U_e(-w/b)$ removes the component in $C$, and singularity forces the result to be $bf$. By choice of partner this reaches any singular target pairing nontrivially with $e$. For independent orthogonal singular $e,e'$ choose $z$ pairing to one with both. Use the singular intermediate $z-\cQ(z)e$, which still pairs to one with both. For proportional vectors use a partner.

With $e$ fixed, \eqref{eq:orthogonal-map} on $f$ shows that $U_e(C)$ acts transitively on singular partners pairing to one. Thus $[O(V):H(V)]$ reduces to an index in the pair stabilizer $O(C)$, whose intersection with $H(V)$ contains $H(C)$. Repeat until the remaining dimension is at most seven. Even all matrices there number at most $q^{49}$.
\end{proof}

% PP Pseudo-Proofs/3_algebra/8_orthogonal.md#3_algebra/8_orthogonal::def::heads
When $m\Ge20$ choose three perpendicular hyperbolic pairs with first vectors spanning $D=\langle e_1,e_2,e_3\rangle$. Write $W$ for the perpendicular complement of the six-dimensional space, $x=e_1$, $y=e_2$. For vectors $x,y$ in $D$ use the notation
\begin{equation}\label{eq:orthogonal-center}
           Z(x,y;t)z=z+t\bigl(B(z,x)y-B(z,y)x\bigr).
\end{equation}
These maps are $U_x(ty)$ and commute with each other and all $U_{x'}(v)$ for $x'\in D$, $v\in W$. They add in each parameter separately under multiplication. The group $\SL(D)$ with inverse transpose on the partners lies in $\Omega(V)$ by perfection. Extend $\Omega(W)$ trivially on the pairs.

% PP Pseudo-Proofs/3_algebra/8_orthogonal.md#3_algebra/8_orthogonal::lem::lift
\begin{lemma}\label{lem:orthogonal-lift}
In any projective action of $\Omega(V)$ on an $E$-space $M$ there is an additive lift $L:W\to\GL(M)$ of $v\mapsto U_y(v)$. Conjugation by any lift of $g\in\Omega(W)$ sends $L(v)$ exactly to $L(gv)$.
\end{lemma}
\begin{proof}
In the notation of \eqref{eq:orthogonal-center}, direct substitution in \eqref{eq:orthogonal-map} gives
\begin{align}
           [U_x(v),U_y(w)]&=Z(x,y;B(v,w)),\label{eq:orthogonal-pairing}\\
                  U_x(v)U_y(v)&=Z(x,y;\cQ(v))\,U_{x+y}(v).\label{eq:orthogonal-sum}
\end{align}
For the first identity the two orders introduce the cross terms $-B(z,y)B(v,w)x$ and $-B(z,x)B(v,w)y$. For the second use $B(v,v)=2\cQ(v)$.

For commuting group elements the scalar commutator of arbitrary lifts is independent of choices, multiplicative in either argument against the fixed other one and invariant under simultaneous conjugation. The shear sending $e_3$ to $e_3+y$ and fixing $x,y$ centralizes each $U_x(v),U_y(w),Z(x,y;b)$ and each element of $\Omega(W)$. All these commute downstairs with $Z(x,e_3;t)$. The shear takes this last element to $Z(x,e_3;t)Z(x,y;t)$. Comparing its scalar commutator with each of the indicated elements before and after this shear proves that the lifts of $Z(x,y;t)$ commute literally with lifts of each of them.

Write tildes for arbitrary lifts and put
\begin{equation*}
                   C(v,w)=[\widetilde U_x(v),\widetilde U_y(w)] .
\end{equation*}
By \eqref{eq:orthogonal-pairing} and the commutation just proved, these values commute with both lifted groups and each other. The commutator identities give biadditivity into this abelian group since scalar discrepancies cancel. Since the values also commute with the lifts of $\Omega(W)$ we have $C(gv,gw)=C(v,w)$ for that group.

Fix a nonzero singular $v\in W$. If $g$ fixes $v$ then $C(v,gw-w)=1$. Such differences generate $v^\perp$ additively in $W$. Indeed take a partner $f$ and the plane complement $C'$ there. The maps $U_v(c)$ with $c\in C'$ belong to $\Omega(W)$ by Lemma~\ref{lem:elementary-isometries}. Differences on $z\in C'$ give $-B(z,c)v$ and differences on $f$ give $c-\cQ(c)v$. Thus $C(v,w)$ depends additively only on $B(v,w)$. Transitivity on nonzero singular vectors makes this function the same for every such $v$. Since they span additively,
\begin{equation}\label{eq:orthogonal-canonical}
                           C(v,w)=C_0(B(v,w)),
\end{equation}
for one additive map $C_0$ whose value at $t$ lifts $Z(x,y;t)$.

Take the shear $g$ sending $x$ to $x+y$ and fixing $y,e_3$. Set
\begin{equation}\label{eq:quadratic-correction}
      F(v)=[\widetilde g,\widetilde U_x(v)],\qquad
                        L(v)=F(v)C_0(-\cQ(v)).
\end{equation}
By \eqref{eq:orthogonal-sum} and \eqref{eq:orthogonal-pairing},
\begin{equation*}
       [g,U_x(v)]=U_{x+y}(v)U_x(v)^{-1}=Z(x,y;\cQ(v))U_y(v).
\end{equation*}
Thus $L(v)$ is a lift of $U_y(v)$. In a commutator replace the lift of $U_x(v+w)$ by the product of lifts. This gives
\begin{align*}
 F(v+w)&=F(v)\widetilde U_x(v) F(w)\widetilde U_x(v)^{-1}\\
       &=F(v)F(w)C_0(B(v,w)).
\end{align*}
For the second equality use \eqref{eq:orthogonal-canonical}, since $F(w)$ differs from a lift of $U_y(w)$ by a commuting central value and a scalar. The polar identity now gives $L(v+w)=L(v)L(w)$ in \eqref{eq:quadratic-correction}. Every element of $\Omega(W)$ commutes with $g$ downstairs. Conjugating the commutator defining $F$ cancels the possible scalar on $\widetilde g$ and preserves $C_0$. This proves equivariance, without division by two.
\end{proof}
\fi

\section{An orthogonal orbit and the fourth power}\label{sec:orthogonal-orbit}
\ifoutline\else
% PP Pseudo-Proofs/3_algebra/8_orthogonal.md#3_algebra/8_orthogonal::thm::orthogonal
\begin{proposition}\label{prop:rational-orthogonal}
In the orthogonal series a single orbit gives a rational family of degree one.
\end{proposition}
\begin{proof}
Start with $V=A$ and the projective action on $M=X^*$ pulled back from $T$. At a later stage we will have a nonzero subspace $M$ invariant under the current $\Omega(V)$, with $m=\dim_{\F_q}V$. We need the orbit of a line, so invariance and restriction are well defined for the projective action. If $m<20$, stop with any line in $M$. Its orbit under the current group has size at most $q^{361}$.

For $m\Ge20$ take $y,W$ as in Lemma~\ref{lem:orthogonal-lift}. If $U_y(W)$ acts projectively trivially, the kernel contains $U_y(c)$ for a nonzero singular $c$ in $W$. In the full complement of the pair of $y$ we can move $c$ to any nonzero singular vector by Lemma~\ref{lem:elementary-isometries}, keeping $y$ fixed. Such parameters span additively. By \eqref{eq:orthogonal-map} and transitivity on the possible first vectors, the kernel therefore contains $H(V)$. We can stop with any line in $M$ at a cost of at most $q^{49}$ images.

Otherwise use the additive lift $L$ of Lemma~\ref{lem:orthogonal-lift}. For a nonzero additive functional $\lambda:W\to\F_\ell$ put
\begin{equation}\label{eq:orthogonal-weight}
             M_\lambda=M^{L(\ker\lambda)}
                  \cap\ker\biggl(\frac{1}{|W|}\sum_{v\in W}L(v)\biggr).
\end{equation}
As in \eqref{eq:rational-weight}, extension to $K$ selects exactly the character spaces indexed by the nonzero $\F_\ell$-multiples of $\lambda$. Some $M_\lambda$ is nonzero since the projective action on the subgroup is nontrivial. Write $\lambda(w)=\operatorname{Tr}_{q/\ell}B(u,w)$. The trace polynomial is nonzero of degree less than $q$. For each $u\ne0$ we can prescribe $B(u,w)$ arbitrarily, so this parametrization is injective and hence exhaustive.

Every such $u$ has at least $q^{m-8}$ images in $W$ under $\Omega(W)$. Indeed, take a singular $b$ with $B(u,b)\ne0$ by singular spanning and choose a partner. As $c$ runs over the pair complement in $W$, the components of $U_b(c)u$ there differ by the corresponding multiples of $B(u,b)$, by \eqref{eq:orthogonal-map}. All these maps belong to $\Omega(W)$. Equivariance of $L$ makes the multiplicities of characters constant on each orbit. Each of the $\ell-1$ possible summands of \eqref{eq:orthogonal-weight} thus has dimension at most $\dim M/q^{m-8}$. Choose a nonzero $M_\lambda$, obtaining
\begin{equation}\label{eq:orthogonal-drop}
               0<\dim M_\lambda\Le
              \frac{(\ell-1)\dim M}{q^{m-8}}\Le\frac{\dim M}{q^{m-9}}.
\end{equation}
The initial step is of this kind. For $w\ne0$ in $W$ the map $U_y(w)$ moves a partner of $y$ by a vector with component $w$, so its image in $T$ is nontrivial. Projective faithfulness and \eqref{eq:orthogonal-drop} give $h\Ge q^{s-9}$.

Inside $W\cap u^\perp$ take a nondegenerate subspace $W_0$ of codimension at most two in $W$. If $B(u,u)\ne0$ use the whole perpendicular space in $W$. Otherwise remove the plane spanned by $u$ and any vector pairing to one with it. The determinant of the polar form there is $-1$. By extending isometries by the identity we get a subgroup $\Omega(W_0)$ fixing $u$ and preserving $M_\lambda$. A basis of $W_0^\perp$ in $V$ has at most $q^{8m}$ images under $O(V)$, and its pointwise stabilizer is $O(W_0)$. Hence Lemma~\ref{lem:elementary-isometries} on $W_0$ and \eqref{eq:orthogonal-drop} give
\begin{equation*}
 [\Omega(V):\Omega(W_0)]\Le q^{8m+49}
     \Le\biggl(\frac{\dim M}{\dim M_\lambda}\biggr)^{22},
\end{equation*}
since $8m+49\Le22(m-9)$ for $m\Ge20$. Continue with $W_0,M_\lambda$. The new action need not be irreducible.

The product of the indices along this one sequence is at most $h^{22}$. The stopping cost is polynomial in $h$ by the initial lower bound. So is $[J:T]$ by Lemma~\ref{lem:rational-lifts} and $|T|\Le q^{s^2}$. For the construction scan the smaller isometry groups, vectors and functionals within the bound \eqref{eq:classical-efficiency} for the original model. To compute $C_0(t)$ in \eqref{eq:orthogonal-canonical} use any pair with pairing $t$. All restrictions and the calculation of \eqref{eq:orthogonal-weight} are linear algebra over $E$. Close the final line under $J$. As in Proposition~\ref{prop:rational-linear}, its orbit spans by irreducibility of $X^*$.
\end{proof}

% PP Pseudo-Proofs/3_algebra/8_orthogonal.md#3_algebra/8_orthogonal::cor::fourth
\begin{corollary}\label{cor:rational-fourth}
Every model in Definition~\ref{def:rational-lines} admits a constructible rational family of degree four.
\end{corollary}
\begin{proof}
Use Propositions~\ref{prop:rational-linear}, \ref{prop:rational-symplectic} and~\ref{prop:rational-orthogonal} as in Table~\ref{tab:dual-powers}. From a family of degree $a$ take the tensor products of all ordered $4/a$ choices, allowing repetitions. They span since the original family spans. The simultaneous action preserves the family. Normalizing representatives and deleting repeated lines preserve both properties, and the size is at most the fourth power of the original bound.
\end{proof}
\fi

\section{Coordinates for a whole type}\label{sec:rational-refinement}
\ifoutline\else
Return to the right action on a homogeneous leaf of dimension $m$ and its common coefficient field $E$ of characteristic $p$. In particular $m$ now denotes the dimension of the module being compared. The table of the group on a single slot may be considerably larger than this dimension. We can afford to consult the table, but we must bound the number of coordinates we keep in terms of $m$ alone.

% PP Pseudo-Proofs/7_vectors/3_coordinates.md#7_vectors/3_coordinates::lem::refined
\begin{lemma}\label{lem:rational-refinement}
In $(\mathfrak q_d N)^{O(1)}$ bit operations we can choose a family as in Definition~\ref{def:permitted-projections} such that each uncompressed slot left with its entire fourth tensor space satisfies one of the following conditions.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Its simple group $T$ has $\log|T|=O(\log\mu(T))$.
\item It has a large classical model in characteristic $p$.
\end{enumerate}
\end{lemma}
\begin{proof}
Work one type at a time outside the compressed alternating slots. As in Definition~\ref{def:formal-group} we keep different chief layers separate, even when the simple groups are isomorphic. At a representative $v$ use Proposition~\ref{prop:simple-slots} to obtain $T$, the stabilizer image $J$ and projective matrices on the slot $X_v$ of dimension $h_v$. We can list $J$ and its matrices by following generators, since $J\Le\Aut(T)$ and a generating pair of $T$ has at most $|T|^2$ images. Apply Proposition~\ref{prop:linear-model}. Count natural dimensions below twenty with the first case by \eqref{eq:rank-index}. In either case of the statement retain the identity projection.

Otherwise we have a model of dimension at least twenty in characteristic different from $p$. The action of the inner group is projectively faithful and remains absolutely irreducible over the common field by the matrix algebra calculation in \eqref{eq:simple-slots}. Use Corollary~\ref{cor:rational-fourth} on $X_v$. Each chosen line supplies a nonzero functional on $X_v^{\otimes4}$ and hence a surjection onto $E$. Label it by its kernel. Two such maps have the same kernel precisely when they are proportional, and their common kernel over the whole family is zero by spanning.

Carry the family to the other slots of this type by the fixed transporters. A slot transition reduced using the identifications at both ends comes from $J$. Its contragredient fourth tensor carries the selected lines to selected lines, also when the transition uses an outer automorphism. Changing a lift has no effect on this permutation of kernels. For an absolute $C$ the extra number of choices is at most
\begin{equation*}
           \prod_{v\ \mathrm{refined}}(h_v+2)^C
              \Le\prod_{v\ \mathrm{refined}}h_v^{2C}\Le m^{2C},
\end{equation*}
by $h_v\Ge2$ and \eqref{eq:chief-tensor}. Keep every choice, including a functional vanishing on the particular input and lines outside any one orbit. By Lemma~\ref{lem:small-letters} and Proposition~\ref{prop:effective-letters} the tables can be constructed within $(\mathfrak q_d N)^{O(1)}$ bit operations. The field constructions of Chapter~\ref{ch:algebras} apply. The number of labels, its square and the total target dimension are polynomial in $m+2$.

Tensor these surjections with the others of Lemma~\ref{lem:fourth-coordinates}. As in Definition~\ref{def:permitted-projections} we have joint injectivity and the kernel condition for every arrow. Compute each transition by a section in \eqref{eq:genuine-transitions}. This restores the scalar from normalizing the functional and gives exact composition.
\end{proof}

\fi
\chapter{From local coordinates to graph isomorphism}\label{ch:degree}
\ifoutline\else
At one coordinate we must move a line under a group that can permute tensor factors. Two obstacles remain. Theorem~\ref{thm:named} asks us to name the positions on which we use it, and the matrices there must be given in the characteristic of the vector space. We now have enough freedom to meet both conditions. A large position can pay for its own name. A small position can be left free to move, even over a different field.

We first make this distinction for an arbitrary action on positions. We then use Chapter~\ref{ch:rational-coordinates} to put our vector problem into that form. At a fixed label the new factors are lines. We can omit them when comparing projective images, provided we restore their scalars when comparing vectors. The last calculation returns to the graphs and to the freedom left after one isomorphism has been found.
\fi

\section{Which positions need names?}\label{sec:heavy-positions}
\ifoutline\else
% PP Pseudo-Proofs/6_auxiliary/20_scalar.md#6_auxiliary/20_scalar::def::linear_mixed
\begin{definition}\label{def:scalar-input}
A \emph{scalar comparison} is a mixed problem as in Definition~\ref{def:mixed-transport} with $C=F\,1_V$, where $p=\operatorname{char}F$. Take the $k$ positions of Definition~\ref{def:linear-positions}. For movement and weight treat an individual letter as a trivial local group on a one-dimensional binary space. Fix integers
\begin{equation}\label{eq:scalar-parameters}
 \begin{aligned}
       u&\Ge\max(5,k),\qquad \lambda_u=\lceil\log(u+2)\rceil,\\
       \mathfrak r&\Ge\max\bigl(\{3,\lambda_u\}\cup\{w_i:i\in\cI\}\bigr).
 \end{aligned}
\end{equation}
\phantomsection\label{def:heavy}Use the heavy set $\cH=\{i:w_i\Ge\lambda_u\}$ and the light set $\cL=\cI\setminus\cH$ of \eqref{eq:weight-split}. Require $\operatorname{char}E_i=p$ at heavy positions. The light fields are arbitrary. We ask for the full transporter from $Fx$ to $Fy$ in the actual group $H$.
\end{definition}

We keep the explicit data of \eqref{eq:mixed-group}, including the ambient projective action and the commutation on disjoint local supports. In particular $N$ counts all the local group lists and regular domains and the data for the named comparisons in Theorem~\ref{thm:named}. The integer $u$ lets us decide whether a position will be heavy even before we know the exact number of positions. We use the same $u$ on all complements.

% PP Pseudo-Proofs/6_auxiliary/19_light.md#6_auxiliary/19_light::def::light
% PP Pseudo-Proofs/6_auxiliary/19_light.md#6_auxiliary/19_light::thm::light_transport
\begin{lemma}\label{lem:light-only}
For a mixed problem with $D_0\Le u$ positions and $a_i\Le\lambda_u^2$ in \eqref{eq:position-weight}, we can compute the full transporter in $2^{O(\omega+u)}N^{O(1)}$ bit operations. In particular, on any remaining light positions the cost is $2^{O(W+u)}N^{O(1)}$, also for a nonscalar commuting algebra. There are no external requests.
\end{lemma}
\begin{proof}
The position image embeds in $S_u$, hence lies in $\Gamma_u$. Definition~\ref{def:position-weight} applies with $d=u$ since $r_u=\lambda_u$. Use Proposition~\ref{prop:sharp-span} for $L(t)=t$ in \eqref{eq:local-choice} and apply \eqref{eq:mixed-time}. On light positions \eqref{eq:linear-order} gives
\begin{equation*}
       a_i\Le w_i^2\Le\lambda_u^2,\qquad
       h(a_i)\Le 1+2\log w_i=O(w_i).
\end{equation*}
These inequalities include the individual letters. Summing gives the second bound.
\end{proof}

Once we have named the heavy positions, we will use both tests of \eqref{eq:two-movements}. Put all heavy positions in one batch, together with up to $t=12\mathfrak r\lambda_u^2$ light positions. We then compare the spans of the translates under the complementary group. The relations among the heavy positions can wait until we have this span. At first we seek every map between the two spans in the full batch group $M_B$ of Definition~\ref{def:batches}.

% PP Pseudo-Proofs/6_auxiliary/20_scalar.md#6_auxiliary/20_scalar::lem::heavy_span
\begin{lemma}\label{lem:heavy-spans}
Suppose the heavy positions are fixed individually and have been given separate types. For a nonempty batch $B$ containing $\cH$ and at most $t$ light positions, the full span coset in \eqref{eq:align-span} can be computed in $2^{O(W+u+\mathfrak r^2)}N^{O(1)}$ bit operations.
\end{lemma}
\begin{proof}
Scalars preserve all subspaces. The heavy groups form an independent product in $M_B$. Enumerate the light part, including the permitted permutations on the cut letter sets. By \eqref{eq:linear-order} its log order is at most
\begin{equation}\label{eq:light-padding}
    \sum_{i\in B\cap\cL}\ell_i+t\log\max(2,k)
       \Le t(\lambda_u^2+\lambda_u)
       =O(\mathfrak r\lambda_u^4)=O(\mathfrak r^2+u).
\end{equation}
The last estimate uses $2\mathfrak r\lambda_u^4\Le\mathfrak r^2+\lambda_u^8$ and $\lambda_u^8=O(u)$. This is where we use the freedom to spend a term linear in $u$ as well as one quadratic in $\mathfrak r$.

Move the target span back by each of these permutations with its local arrows. Apply Corollary~\ref{cor:named-subspace} to the two spans under the full heavy product, using a trivial solvable factor. All these local fields have characteristic $p$. The parameters in \eqref{eq:iteration-input} are at most $W,\mathfrak r$, respectively. Thus \eqref{eq:named-time} and \eqref{eq:light-padding} give the claimed bound. Append the light representative in each successful branch and merge by Lemma~\ref{lem:presentations-cosets}. This is the full span coset before imposing any of the relations in $H$.
\end{proof}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=Ink,
    line/.style={draw=Ink!75,line width=.55pt},
    box/.style={draw=Accent!75,fill=Accent!5,rounded corners=2pt,minimum height=1cm,align=center,inner sep=6pt}]
  \foreach \j in {0,...,9} {
    \draw[line] (1.13*\j,0) rectangle ++(.93,.7);
    \node at (.465+1.13*\j,.35) {\scriptsize $1$};}
  \foreach \j/\wt in {0/6,1/5,3/5,6/4} {
    \filldraw[fill=Accent!78,draw=Accent] (1.13*\j,0) rectangle ++(.93,.7);
    \node[text=white] at (.465+1.13*\j,.35) {$\wt$};}
  \foreach \j in {0,1,2,3,5,6} {
    \draw[draw=Accent, line width=1pt] (1.13*\j,-.15)--++(.93,0);}
  \node[at={(5.55,1.1)}] {$k=u=10,\quad \lambda_u=4,\quad \mathfrak r=6$};
  \node[box] (batch) at (2.2,-1.35) {Four names for the frame\\Two light actions fixed};
  \node[box] (comp) at (8.95,-1.35) {Four light positions\\with the test algebra};
  \draw[gi arrow] (2.2,-.31)--(batch.north);
  \draw[gi arrow] (8.95,-.31)--(comp.north);
  \draw[gi arrow] (batch.east)--node[above] {$D_{L_\eta}$}node[below,font=\footnotesize] {one test}(comp.west);
  \node at (2.2,-2.4) {Test subgroup in $P_B$};
  \node at (8.95,-2.4) {Complementary calls};
\end{tikzpicture}
\space
  \caption{The numbers give the weights. Underlining selects a batch. Only the four shaded positions carry the frame. Every test subgroup fixes the two underlined light positions with their local arrows. The remaining four positions form the complement.}
  \label{fig:heavy-batch}
\end{figure}
\fi

\section{Frames on the named positions}\label{sec:moving-rows}
\ifoutline\else
The estimate \eqref{eq:light-padding} buys us more than a way to align two spans. It lets us prescribe every light arrow in the batch at once. We can therefore put all the marks of a row on the named positions. To see the distinction, consider the empty row. Every group element fixes it, yet our test for this row will still require the identity on the light part of the batch.

% PP Pseudo-Proofs/6_auxiliary/20_scalar.md#6_auxiliary/20_scalar::def::marks
\begin{definition}\label{def:moving-marks}
For a batch $B$ in Lemma~\ref{lem:heavy-spans} take $U_B$ from \eqref{eq:batch-spans} and $P_B,s,A_B$ from \eqref{eq:batch-algebra}. Here $A_B=F\,1_{U_B}$. A \emph{marked row} $\xi$ is a frame of length at most $4\mathfrak r$ on heavy positions. Record position names in order and choose space or dual at each mark. Allow zeros, repetitions and the empty frame.

The \emph{test subgroup} $L_\xi\Le P_B$ fixes all marks of $\xi$ and acts trivially on $B\cap\cL$, including every local arrow. Use the algebras
\begin{equation*}
        D_{L_\xi}=\sum_{l\in L_\xi}s(l)A_B,\qquad
        D_{*,B}=\bigcap_\xi D_{L_\xi}
\end{equation*}
in the relaxed entry \eqref{eq:relaxed-entry}.
\end{definition}

A label $h$ inducing an allowed map of spans fixes the heavy names, acts on the marks by local matrices and their duals, and carries the light part of the source batch onto the light part of the target batch. Thus it identifies the test subgroups by conjugation. It identifies their algebras as well, by the lift law \eqref{eq:lift-law}. The composition and inverse argument of Lemma~\ref{lem:relaxation} proves compatibility, and every exact line transport passes the relaxed tests. This argument requires equivariance of the test subgroups. It works even when $L_\xi$ is strictly smaller than the stabilizer of $\xi$.

% PP Pseudo-Proofs/6_auxiliary/20_scalar.md#6_auxiliary/20_scalar::lem::rows
\begin{lemma}\label{lem:marked-rows}
Given the span coset for one branch of a batch pair, its relaxed entry can be computed with $2^{O(u+\mathfrak r^2)}$ complementary mixed comparisons and $2^{O(u+\mathfrak r^2)}N^{O(1)}$ other bit operations.
\end{lemma}
\begin{proof}
In a branch $H_B^\circ h_0$ of \eqref{eq:batch-sign} reject an empty span coset. Otherwise write it as $P_Bg_0$ and put $U=U_B$, $z=y\rho(h_0)^{-1}\rho(g_0)^{-1}$. We can take $c_0=1$ in \eqref{eq:align-span}. Work first in the independent product $P_B\times Y_B$.

By Lemma~\ref{lem:frame-generation} there are $2^{O(\mathfrak r^2)}$ frames including all prefixes. To compute $L_\xi$ fix the marks and, in each light position of $B$, the identity point of its regular fiber or the letter itself. The index $[P_B:L_\xi]$ is at most the number of images of the frame times the order of the light part in \eqref{eq:light-padding}. Thus the number of rows together with a choice of coset of their test subgroup is at most $2^{O(u+\mathfrak r^2)}$.

As in \eqref{eq:inner-row}, the entry for a row pair $\xi,\eta$ requires
\begin{equation}\label{eq:marked-entry}
         \xi^g=\eta,\qquad (xD_{L_\xi})s(g)\rho(v)=zD_{L_\eta},
                    \qquad (g,v)\in P_B\times Y_B .
\end{equation}
Conjugation transports the algebras and complementary lifts commute with them. Transport of a row and its cyclic subspace thus satisfies the rectangle law as in Lemma~\ref{lem:inner-batch}.

Fix the target row $\eta$ and enumerate the left cosets $g_1L_\eta$ in $P_B$. Each determines a source $\xi=\eta^{g_1^{-1}}$ because $L_\eta$ fixes $\eta$. On this coset the second condition of \eqref{eq:marked-entry} becomes
\begin{equation}\label{eq:marked-call}
               xs(g_1)\rho(v)f=z,\qquad v\in Y_B,\quad
                                    f\in D_{L_\eta}^\times .
\end{equation}
Indeed \eqref{eq:cyclic-units} converts the subspace equality to a unit condition, and \eqref{eq:one-test-coset} makes it independent of the representative. Construct the algebra by closing $A_B$ and the lifts of test subgroup generators and their inverses under linear combinations and products. Make one mixed call on $U$ with ambient complement $\widehat Y_B$. A nonempty answer $A v_0$ supplies the piece
\begin{equation*}
        (g_1L_\eta)\times(A v_0)=(L_\xi\times A)(g_1,v_0).
\end{equation*}
Different choices of light arrows can give the same ordered row pair. Merge \emph{all} its pieces by Lemma~\ref{lem:presentations-cosets}, using the rectangle law just proved. This finishes the complementary calls.

It remains to impose all the entries together. Fix the ordered names and the choice of space or dual at every mark. These data are invariant. For each pair of prefixes of the same length store the set of pairs $(g,v)$ carrying the first prefix to the second and satisfying \eqref{eq:marked-entry} for every complete row extending the first. At full length these are the entries already computed. At a shorter pair impose the prefix images by point constraints. The next position $i$ is already known. Try each of its local matrices by prescribing the image of the identity point of its regular fiber. The matrix supplies a bijection of the next values, using the dual action for a linear form. For each possible value intersect with the stored answer for that extension and its prescribed image.

Merge the successes over the matrices. Indeed, for a product of a match, an inverse match and a match at the prefix pair, any complete extension follows these same three prefix images. The rectangle law at full length proves closure under this product. Thus each nonempty prefix answer is a coset. Intersect the empty-prefix answers over all choices of names and spaces. There are $2^{O(\mathfrak r^2)}$ prefix pairs in total, at most $2^{\mathfrak r^2}$ matrices per next name and at most $2^{\mathfrak r}$ values per matrix. Compute each prefix pair only once and use Lemma~\ref{lem:position-intersection} on the original $k\Le u$ positions for the intersections.

For a surviving $(g,v)$ the complementary translates of $xs(g)\rho(v)$ span $U$. The units supplied by \eqref{eq:marked-entry} all commute with the complementary matrices and give the same value $z$ on this vector, so they agree on $U$ by \eqref{eq:common-coefficient}. Every target row occurs. Thus both the common matrix and its inverse lie in every target row algebra. Conversely a unit of their intersection solving the aligned equation serves for all rows. If $Q$ is the independent answer, return
\begin{equation*}
                      \bigl((Qg_0)\cap H_B^\circ\bigr)h_0
\end{equation*}
by \eqref{eq:restore-inner}. The intersection restores exactly the original relations between the batch and its complement.
\end{proof}
\fi

\section{Recovering the line transporter}\label{sec:scalar-transport}
\ifoutline\else
The correction on each span is still an arbitrary unit of an intersection of algebras. At this outer comparison the original algebra consists of scalars. This gives us a short way to remove the correction. We will find one test algebra that both contains the lifts of a given perfect subgroup and commutes with them.

% PP Pseudo-Proofs/6_auxiliary/20_scalar.md#6_auxiliary/20_scalar::lem::detect
\begin{lemma}\label{lem:covering-batch}
Let $Sz$ be a nonempty simultaneous answer for the relaxed entries using the marked rows. If an eligible $Y\Le S$ in Definition~\ref{def:induced-movement} is supported in a batch $B$ of this table, then $Y$ stabilizes $Fx$.
\end{lemma}
\begin{proof}
Every $a\in S$ satisfies the relaxed source-to-source conditions, since $a=(az)z^{-1}$. Each element of $Y$ acts trivially off $B$ and preserves each cut letter set. Its sign on each batch piece is trivial since the sign gives a character of the perfect group $Y$. Thus $Y\Le M_B$, even for a cut with a discarded short complement. The span condition gives $Y\Le P_B$. By the argument of \eqref{eq:cyclic-fix}, for each $a\in Y$ there is $f\in D_{*,B}^\times$ with $x s(a)f=x$. Indeed $s(a)$ normalizes the intersection, and a scalar can be included in $f$. Both factors commute with the ambient complement, whose translates of $x$ span $U_B$. Hence $s(a)=f^{-1}$ on $U_B$. In particular all $s(Y)$ belong to every row algebra.

On the heavy positions mark bases of $[V_i,Y]$ and of the annihilator of $V_i^Y$. The first bound of \eqref{eq:two-movements} permits this frame. Let $L$ be its test subgroup. For $a\in Y$ and $l\in L$ the primal and dual marks give
\begin{equation*}
      V_i(a_i-1)\subseteq V_i^{\langle l_i\rangle},\qquad
      V_i(l_i-1)\subseteq V_i^Y .
\end{equation*}
Thus both products of the differences vanish as in Lemma~\ref{lem:frame-separation}. On the light part of $B$ the entire action of $L$ is trivial. Consequently $[Y,L]=1$.

For fixed $l\in L$, the defect in \eqref{eq:lift-law} is scalar, so
\begin{equation*}
                 s(l)^{-1}s(a)s(l)=\chi_l(a)s(a),\qquad
                 \chi_l(a)\in F^\times .
\end{equation*}
Substitute $s(a_1)s(a_2)$ in this identity. The scalar relating the product to $s(a_1a_2)$ cancels on the two sides, so $\chi_l$ is a homomorphism. Perfection of $Y$ makes it trivial. Thus $s(Y)$ centralizes the span $D_L$ of the $s(l)$, and we have already proved $s(Y)\subseteq D_L$. Its matrices commute with one another. The image of $Y$ in $\PGL(U_B)$ is both abelian and perfect, hence trivial. Since $x\in U_B$, the group $Y$ fixes $Fx$.
\end{proof}

This use of scalar defects is confined to the outer comparison. The commuting algebras in \eqref{eq:marked-call} can be nonscalar, which is why we retained the full mixed problem on the complement.

% PP Pseudo-Proofs/6_auxiliary/20_scalar.md#6_auxiliary/20_scalar::thm::scalar
\begin{theorem}\label{thm:scalar}
The full line transporter of Definition~\ref{def:scalar-input} can be computed deterministically without external requests at a bit cost of
\begin{equation}\label{eq:scalar-time}
                         2^{O(W+u+\mathfrak r^2)}N^{O(1)}.
\end{equation}
\end{theorem}
\begin{proof}
Handle zero vectors or an empty position set directly. Find the orbit under $H$ of an ordered list of the heavy names. Its log size is at most $|\cH|\lambda_u\Le W$. In each right coset of the pointwise stabilizer move the target line back by the representative. Restrict the ambient group by giving each heavy position its own type. Its local group is unchanged. For the rest of this branch use the pointwise stabilizer as the actual group. If there is no heavy position use Lemma~\ref{lem:light-only} directly.

Otherwise use the invariant family of batches
\begin{equation}\label{eq:heavy-batches}
           B=\cH\cup I,\qquad I\subseteq\cL,\qquad
                 |I|\Le t=12\mathfrak r\lambda_u^2 .
\end{equation}
Include $I=\varnothing$. Figure~\ref{fig:heavy-batch} illustrates a choice with $|I|=2$. For every ordered pair in the same orbit take all the branches of Lemma~\ref{lem:batch-products}, retaining the signs and freezing the short complements as there. By \eqref{eq:batch-sign} at most $2^{2k}48^k$ branches occur over all pairs. Apply Lemmas~\ref{lem:heavy-spans} and~\ref{lem:marked-rows}. Every complementary call in \eqref{eq:marked-call} has only light positions. It uses the restricted matrices on a subspace of the original module and a basis of a commuting algebra on this subspace. Lemma~\ref{lem:light-only} applies with the original $u$, and on the empty complement only a unit test is required. Compress the generators on the original domains. The input lengths of these calls are bounded by a fixed polynomial in $N$.

The outer entries satisfy the rectangle law and include all exact answers. Solve the resulting subset table by Lemma~\ref{lem:subset-rows}, with Lemma~\ref{lem:position-intersection} for the intersections. Write any nonempty result as $Sz$. By \eqref{eq:two-movements} an eligible perfect subgroup of $S$ uses at most $t$ light positions. Every batch contains all heavy positions. Thus one of the batches in \eqref{eq:heavy-batches} contains its entire support, so Lemma~\ref{lem:covering-batch} makes the normal join $K$ of all these subgroups stabilize $Fx$.

By Proposition~\ref{prop:linear-index} construct $K$ and the solvable subgroup $J_0$ of \eqref{eq:linear-solvable}. Enumerate the right cosets $KJ_0r$ in $S$ by generator search. In each branch $KJ_0rz$ compare under $J_0$ the two lines
\begin{equation*}
                     Fx\quad\text{and}\quad(Fy)\rho(rz)^{-1}.
\end{equation*}
Use \eqref{eq:subspace-encoding} and \eqref{eq:linear-encoding} to obtain a genuine linear action for Proposition~\ref{prop:solvable-transport}. For an answer $Dw$ in $J_0$ return $KDwrz$ in the branch. This is exact since $K$ fixes the source line and is normal in $S$. Merge the successes, append the heavy-name representatives on the right and merge again. The union is the full line transporter.

Only one layer of \eqref{eq:heavy-batches} occurs. The index in \eqref{eq:linear-solvable} is at most $2^{O(W)}$, and $k\Le W$. Multiplying the counts of names, branches and row calls by their respective costs gives \eqref{eq:scalar-time}.
\end{proof}
\fi

\section{A cover of the coordinate action}\label{sec:coordinate-cover}
\ifoutline\else
The scalar comparison has two measures of size. Its exponent in \eqref{eq:scalar-time} is linear in the sum of the weights and quadratic in the largest width we need. Accordingly we will use two facts about an original simple slot. The value $\log\mu(T_v)$ of any one slot is at most $\log d$. On summing these values we have the stronger estimate \eqref{eq:active-weight} from the permutation source.

% PP Pseudo-Proofs/7_vectors/3_coordinates.md#7_vectors/3_coordinates::def::profile
At a homogeneous leaf of dimension $m$ use the refined coordinates of Lemma~\ref{lem:rational-refinement}. For a label $\alpha$, let $P_\alpha$ be the formal group of Definition~\ref{def:formal-group} with the slots projected onto lines omitted as described after Proposition~\ref{prop:mixed-coordinate}. Let $A_\alpha$ be the actual image of $H_\alpha$ in $P_\alpha$. Recall the sum
\begin{equation}\label{eq:original-price}
                \Sigma=\sum_{v\in\cV}\log\mu(T_v).
\end{equation}
It counts every simple slot in the original set $\cV$ of \eqref{eq:simple-slots}, with multiplicity, even when we have since projected its fourth power onto lines. Take
\begin{equation}\label{eq:scalar-cutoff}
 u_\star=\max\bigl(64,129\lceil\log(m+2)\rceil\bigr),\qquad
                   \lambda_\star=\lceil\log(u_\star+2)\rceil .
\end{equation}
The value $129$ allows for both the letters in \eqref{eq:retained-letters} and the slots that we represent by one position each.

% PP Pseudo-Proofs/7_vectors/3_coordinates.md#7_vectors/3_coordinates::prop::reduce
\begin{proposition}\label{prop:coordinate-cover}
At $\alpha$ one can construct $P_\alpha^1\Le P_\alpha$ and a surjection $\theta:\widehat G\to P_\alpha^1$ giving a scalar comparison with ambient group $\widehat G$ and actual group $\widetilde A_\alpha$, where
\begin{equation}\label{eq:actual-cover}
       A_\alpha^1=A_\alpha\cap P_\alpha^1,\qquad
                     \widetilde A_\alpha=\theta^{-1}(A_\alpha^1).
\end{equation}
For $u=u_\star$ and the least admissible $\mathfrak r$ in \eqref{eq:scalar-parameters} we have
\begin{align}
 k&\Le129\log m\Le u_\star,\qquad
       \mathfrak r=O\bigl(r_d+\log(2+\log(m+2))\bigr),\label{eq:cover-width}\\
 \log[A_\alpha:A_\alpha^1]+W&=O(\log m+\Sigma).\label{eq:cover-total}
\end{align}
Each local list, generator map, compressed subgroup and individual coset representative has size $(\mathfrak q_d N)^{O(1)}$. The construction, including the right cosets of $A_\alpha^1$ in $A_\alpha$, takes $2^{O(\log m+\Sigma)}(\mathfrak q_d N)^{O(1)}$ bit operations without external requests.
\end{proposition}
\begin{proof}
We describe the restriction on the independent formal group first. In a compressed alternating slot recall $s_v=|R_v|$ from Definition~\ref{def:formal-group}. Fix individually those compressed slots for which $s_v+2\Ge\lambda_\star$. This condition is constant on a type. If there are $l>0$ such slots then $l\Le|\cV|\Le\log m$ by \eqref{eq:chief-tensor}, and $l(\lambda_\star-2)\Le128\log m$ by \eqref{eq:retained-letters}. The cost of fixing their names therefore satisfies
\begin{equation*}
        \log(l!)\Le l\log l\Le l\lambda_\star
                         \Le128\log m+2l=O(\log m).
\end{equation*}
For $l=0$ this costs nothing. At each fixed slot retain the independent alternating groups on atoms of size at least five and fix all remaining letters and sign points. By Lemma~\ref{lem:formal-extension} the index per slot is at most $2(4!)^{15}$, accounting for the complementary sign and all small atoms as well as the parities. Use the retained letters as positions of weight one.

At the other compressed slots keep the entire formal group and the permutations within each type. Use permutation matrices over $\F_2$ on $s_v+2$ points, including a pair for the sign, fixed if the sign is absent. This is faithful also for $s_v=0$. Each position has weight $s_v+2<\lambda_\star$ and is light, even when the coefficient field has odd characteristic. The weights here sum to $O(\log m)$ by \eqref{eq:retained-letters}. Each group has log order at most $1+\log(s_v!)=O(\lambda_\star^2)=O(\log(m+2))$, so we can list it.

We are left with whole uncompressed slots. Retain all permutations within each type. In the first case of Lemma~\ref{lem:rational-refinement} restrict its local $J$ to the identity, at log index
\begin{equation*}
                    \log |J|\Le2\log|T_v|=O(\log\mu(T_v)),
\end{equation*}
by \eqref{eq:automorphism-order}. Use a trivial group on a binary line of weight one. Its position still records the permutation of an entire tensor factor. In the other case restrict $J$ to the inner group, at index at most $3\log\mu(T_v)$ by \eqref{eq:compact-action}. Use the classical cover $\widetilde T_v\Le\GL_s(Q)$ in the coefficient characteristic $p$, with the same identification at each copy. By \eqref{eq:classical-efficiency} the list has length at most $|T_v|^{64}$ and
\begin{equation}\label{eq:one-classical-weight}
           w_v=s\lceil\log Q\rceil=O(\log\mu(T_v))=O(r_d).
\end{equation}
Only positions of this last kind can be heavy. The matrices in $\GL_s(Q)$ describe the local group. The space $W_\alpha$ on which we compare the two vectors retains its original coefficient field.

This defines $P_\alpha^1$. Where the type permutations are retained, replacing the local group $J$ by $J_0$ costs exactly $[J:J_0]$ per slot in the ambient index, by cancellation of the common permutation factor. Consequently
\begin{equation*}
             [A_\alpha:A_\alpha^1]\Le[P_\alpha:P_\alpha^1]
                                \Le2^{O(\log m+\Sigma)}.
\end{equation*}
We can test membership in $P_\alpha^1$ by the slot permutations, atom actions, signs and local subgroups. Search the right cosets in $A_\alpha$ itself. Two representatives $g,g'$ give the same coset just when $g(g')^{-1}\in P_\alpha^1$. For a dictionary key use the lexicographically least permutation in $P_\alpha^1g$, computed by minimizing successive point images as in the proof of Proposition~\ref{prop:small-change}. Two such keys agree exactly for the equal cosets just described. Schreier generators give the subgroup in \eqref{eq:actual-cover} inside the actual image. In particular we have paid for at most the ambient index while retaining all the relations imposed by the input.

Form $\widehat G$ from the alternating groups and the local wreath products just specified. The local covers agree on copies of a type, so together with the same permutations they give a surjection $\theta$. Lift generators of $A_\alpha^1$ and include generators of the whole kernel, independently at every position. This generates the full inverse image since two lifts of a word differ by a kernel element. Pull the formal projective action back along $\theta$. Disjoint local moves have commuting lifts on disjoint tensor factors. For different retained atoms within one slot the scalar commutators vanish by perfection as in Lemma~\ref{lem:batch-products}.

There are at most $\log m$ local positions and at most $128\log m$ letters. The bounds on weights, in particular \eqref{eq:one-classical-weight}, give \eqref{eq:cover-width} and \eqref{eq:cover-total}. At $m=1$ the list is empty. By \eqref{eq:simple-order} and Proposition~\ref{prop:linear-model} every individual construction and every coset step uses polynomial work in $\mathfrak q_d N$. We can pass to regular domains for all listed groups within this bound. This proves the time and size assertions.
\end{proof}

% PP Pseudo-Proofs/7_vectors/4_sources.md#7_vectors/4_sources::def::linear_weight
% PP Pseudo-Proofs/7_vectors/4_sources.md#7_vectors/4_sources::lem::weights
\begin{corollary}\label{cor:source-price}
Suppose the original leaf has a permutation source on $a$ points. With the choices in Proposition~\ref{prop:coordinate-cover},
\begin{align}
   \log[A_\alpha:A_\alpha^1]+W+u_\star
                &=O(\log(a+2)+\log(m+2)),\label{eq:source-total}\\
   \log[A_\alpha:A_\alpha^1]+W+u_\star+\mathfrak r^2
                &=O(r_d^2+\log N),\label{eq:source-price}
\end{align}
where the second line assumes $m,a\Le(\mathfrak q_d N)^{O(1)}$.
\end{corollary}
\begin{proof}
By \eqref{eq:original-price} the quantity $\Sigma$ is the first sum in \eqref{eq:active-weight}. Thus $\Sigma=O(\log(a+2))$. Apply \eqref{eq:cover-total} and \eqref{eq:scalar-cutoff} to get \eqref{eq:source-total}. On squaring \eqref{eq:cover-width} use $\log^2(2+\log(m+2))=O(\log(m+2))$ by Lemma~\ref{lem:presentations-absorb}. Now $\log\mathfrak q_d=r_d^2$ gives \eqref{eq:source-price}. The argument used the source before taking the fourth power. No new permutation source is required for a coordinate.
\end{proof}
\fi

\section{From lines to exact coordinates}\label{sec:exact-coordinates}
\ifoutline\else
Fix a homogeneous leaf of dimension $m$ reached in ordinary transport. For a moment keep just one of the refined coordinates in \eqref{eq:fourth-coordinates}. Its label is $\alpha$, and the stabilizer $H_\alpha$ acts linearly on $W_\alpha$. The action on the lines of this space factors through the formal image $A_\alpha$ by Lemma~\ref{lem:formal-extension} and the omission of line factors in Section~\ref{sec:coordinate-cover}. Even an element in the kernel of the map to $A_\alpha$ can affect a nonzero vector.

For example, work on a line over $\F_5$ and let a generator act by the scalar $2$. Every power of this generator fixes the line, but just one residue class of powers takes $1$ to $2$. Passing to the projective image and selecting an arbitrary lift of the identity would have thrown away the very freedom needed to realize this map. We will take full preimages until we are back in a linear action.

% PP Pseudo-Proofs/7_vectors/3_coordinates.md#7_vectors/3_coordinates::lem::coordinate
% PP Pseudo-Proofs/7_vectors/5_entries.md#7_vectors/5_entries::prop::mixed
\begin{proposition}\label{prop:exact-coordinate}
For a homogeneous leaf in Definition~\ref{def:ordinary-kernel} with the projections of Lemma~\ref{lem:rational-refinement}, every entry \eqref{eq:coordinate-entry} can be computed as the empty set or one right coset in $H$. No external requests are needed. The deterministic bit cost per entry is
\begin{equation}\label{eq:exact-coordinate}
                         2^{O(r_d^2)}N^{O(1)}.
\end{equation}
\end{proposition}
\begin{proof}
By orbit search choose $h$ with $\alpha^h=\gamma$ or return the empty set. In $W_\alpha$ set
\begin{equation*}
          z=x^{\otimes4}\pi_\alpha,\qquad
          z'=(y^{\otimes4}\pi_\gamma)D_{\alpha,h}^{-1}.
\end{equation*}
By \eqref{eq:genuine-transitions} we seek the elements of $H_\alpha$ taking $z$ to $z'$, followed on the right by $h$. If both vectors vanish return $H_\alpha h$, and if just one vanishes reject. Henceforth they are nonzero.

Write $\varphi:H_\alpha\to A_\alpha$ for the surjection. Use Proposition~\ref{prop:coordinate-cover} and the groups in \eqref{eq:actual-cover}. For each right coset $A_\alpha^1 t$ in $A_\alpha$ ask which elements of $\widetilde A_\alpha$ take the line through $z$ to the line through $z'$ moved back by $t^{-1}$. Any lift of the projective matrix of $t^{-1}$ gives the same target line. Theorem~\ref{thm:scalar} applies on the whole covering group with actual subgroup $\widetilde A_\alpha$. It allows all the relations between positions inherited from $H_\alpha$.

The answer on the cover contains the full fiber of each successful element of $A_\alpha^1$, since the kernel of $\theta$ acts by scalars. Project a nonempty answer by $\theta$ and restore $t$ on the right. The union over $t$ is precisely the line transporter in $A_\alpha$. If nonempty, it is one coset. Generate its subgroup from the subgroups of the pieces and the differences of their representatives from a fixed successful representative, as in Lemma~\ref{lem:presentations-cosets}.

Pull the result back under $\varphi$, including $\ker\varphi$. For a nonempty $Lu$ in $H_\alpha$, use the actual matrices to write
\begin{equation}\label{eq:first-scalar}
          z'D_{\alpha,u}^{-1}=\lambda z,\qquad
          zD_{\alpha,l}=\chi(l)z\quad(l\in L).
\end{equation}
Since $L$ fixes $\alpha$, the second identity of \eqref{eq:genuine-transitions} makes $\chi$ a character. The condition on $lu$ is exactly $\chi(l)=\lambda$. Apply Lemma~\ref{lem:line-vector} and restore $h$. This first scalar calculation gives equality in one coordinate, including the specified vector on its line.

It remains to bound the cost of the return through these two groups. The permutation source survives the descent to the leaf by Definition~\ref{def:permutation-source} and the inheritance argument there. It has $a\Le(\mathfrak q_d N)^{O(1)}$ points by Definition~\ref{def:ordinary-kernel}. The dimension $m$ is bounded by the original prime-field dimension, and the coefficient field data are polynomial in $N$. The input of a scalar comparison, including all lists and the pulled-back action, has length $(\mathfrak q_d N)^{O(1)}$. By \eqref{eq:scalar-time} the comparisons cost at most
\begin{equation*}
       [A_\alpha:A_\alpha^1]\,
             2^{O(W+u_\star+\mathfrak r^2)}(\mathfrak q_d N)^{O(1)}.
\end{equation*}
For the construction of the cosets we also pay $2^{O(\log m+\Sigma)}$ times a polynomial in $\mathfrak q_d N$. Equations \eqref{eq:active-weight} and \eqref{eq:source-price} give \eqref{eq:exact-coordinate} for all this work. Projection, merging, pullback and the scalar test cost polynomial time in the lists constructed. Only a compressed answer on the original cover leaves the entry.
\end{proof}

\subsection*{One element for all the coordinates}

Suppose two coordinates require different correcting scalars. If we kept only line transporters and tried to adjust one common scalar at the end, we could not tell whether some element made both corrections. In \eqref{eq:first-scalar} each entry has already imposed its own equation on the group element. It remains to require that all the entries chosen by a matching use that same element.

% PP Pseudo-Proofs/7_vectors/5_entries.md#7_vectors/5_entries::thm::ordinary
\begin{theorem}\label{thm:sharp-ordinary}
Ordinary transport in Definition~\ref{def:ordinary-kernel} satisfies \eqref{eq:ordinary-budget} for $(\mathsf F(d),\nu)=(r_d^2,2)$.
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:rational-refinement} to construct the projection family at a homogeneous leaf. It has $(m+2)^{O(1)}$ labels, so the same bound applies to the number of ordered pairs. Proposition~\ref{prop:exact-coordinate} solves each pair within \eqref{eq:exact-coordinate} without making further requests. Hence Proposition~\ref{prop:homogeneous-leaf} gives one compatible table on the actual group. Matching the whole table gives equality of the fourth powers. The contraction \eqref{eq:fourth-contraction} brings us back to the original line and the second scalar test imposes equality on the original vectors. For instance, the scalar $2$ in the example over $\F_5$ would disappear on taking fourth powers. The second test sees it. In characteristic two the only fourth root of one is one.

Now apply Theorem~\ref{thm:ordinary-transfer}. In terms of the original prime dimension $u$, both the number of tables and the number of rows per table are polynomial in $u+2$. The longer lists in \eqref{eq:actual-cover} enter only the work at one leaf. The record length of a table stays polynomial in $\mathfrak q_d N$, as required.
\end{proof}

% PP Pseudo-Proofs/11_bounds/4_intersection.md#11_bounds/4_intersection::cor::explicit
\begin{corollary}\label{cor:explicit-transport}
Let $L\Le S_v$ and $D\trianglelefteq L$ be given by generators, with quotient map $\pi:L\to G=L/D$. Suppose $t\Ge5$ and $G\in\widehat\Gamma_t$, so every composition factor of $G$ embeds in $S_t$. For internal coset intersection in $G$, or for compatible-table matching and string transport in any explicit action of $G$ on a finite set $\Lambda$, the deterministic bit cost is
\begin{equation*}
             2^{O(\log^2(t+2))}N^{O(1)},\qquad N=\max\{16,t,v,|\Lambda|,B\}.
\end{equation*}
Here $B$ is the total input length in bits, including the generators, their images on $\Lambda$ and the given cosets, table or strings. Take $\Lambda=\varnothing$ for intersection. A nonempty answer $Kz$ is given by a lift of $z$ and at most $(v+1)^2$ generators of $\pi^{-1}(K)$. For strings $K$ is the full source stabilizer.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:all-quotients} with Theorem~\ref{thm:sharp-ordinary} and $\nu=2$ from Proposition~\ref{prop:string-exponents}. Lemmas~\ref{lem:moving-source} and~\ref{lem:paired-source} supply the permutation sources for the moving rows and the elementary abelian chief factors, respectively. For strings $a,b$, use Lemma~\ref{lem:presentations-sift} to form $T_{ij}=\{g\in G:i^g=j\}$ in polynomial time when $a(i)=b(j)$, leaving all other entries empty. Equality of colors gives the rectangle law. If $a^z=b$, then $hz$ solves the table exactly when $a^h=a$. Apply Lemma~\ref{lem:realization} once to the whole calculation.
\end{proof}
\fi

\ifoutline\else\Needspace{31\baselineskip}\fi
\section{The main theorem}\label{sec:main-proof}
\ifoutline\else
A permutation of the old vertices can fix every new flag. Corollary~\ref{cor:explicit-transport} gives us the stabilizer on the old vertices and the flags together, so we can still read off every extension to the next layer.

% PP Pseudo-Proofs/11_bounds/4_intersection.md#11_bounds/4_intersection::cor::quotient
% PP Pseudo-Proofs/12_graph/1_main.md#12_graph/1_main::thm::main
\phantomsection\label{proof:main}\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $D$ from \eqref{eq:working-degree}. With $\mathsf F(D)=r_D^2$ from Theorem~\ref{thm:sharp-ordinary} and $\nu=2$ from Proposition~\ref{prop:string-exponents}, Theorem~\ref{thm:transfer} gives the full output \eqref{eq:graph-output} from the graph words alone. This includes both generating sets even on a negative instance. The cost in \eqref{eq:transfer-time} becomes
\begin{equation*}
            2^{O(r_D^2+\mathsf F(D))}(n+2)^{O(1)}
               =2^{O(r_D^2)}(n+2)^{O(1)} .
\end{equation*}
For $d\Ge\delta$, \eqref{eq:padding-square} gives \eqref{eq:main-bound} after increasing the absolute constant. For $d\Ge2$ we have $\lceil\log(d+2)\rceil=O(\log d)$ and $2^{\log d}=d$. For $n\Ge2$ the power of $n$ absorbs all constants and the shift in $n+2$, even at $d=1$ where the degree factor is one. Proposition~\ref{prop:flags} covers isolated vertices and the empty pair.
\end{proof}
\fi

\section{All the matches between two drawings}\label{sec:all-petersen}
\ifoutline\else
\phantomsection\label{ex:petersen-output}In Figure~\ref{fig:common-neighbor}, one exchange described the remaining choice after the first match. How much freedom was there in the two drawings of Figure~\ref{fig:petersen}? We can read the whole group from the drawing on the left if we give each vertex two names at once.

Use the five letters of $\Z/5\Z$ and identify the ten vertices with the ten unordered pairs by
\begin{equation}\label{eq:petersen-pairs}
               u_i=\{2i,2i+1\},\qquad v_i=\{2i+2,2i+4\}.
\end{equation}
The $u_i$ give the consecutive pairs and the $v_i$ the others. Adjacency is disjointness. Indeed the pairs disjoint from $u_0=\{0,1\}$ are $u_1,u_4,v_0$ and the pairs disjoint from $v_0=\{2,4\}$ are $u_0,v_2,v_3$. Adding two to both letters increments the vertex subscript by one in \eqref{eq:petersen-pairs}, proving the assertion everywhere.

For each letter take the star of all four pairs containing it. These stars are exactly the independent sets of size four. To see this, two distinct members of a pairwise intersecting family can be written $\{a,b\},\{a,c\}$. If another member omits $a$ it must be $\{b,c\}$. A pair meeting all three must itself be one of the three, so a family of size four must have a common letter. Any automorphism therefore permutes the five stars. The intersection of two distinct stars is the single vertex consisting of their two letters. This recovers the action on vertices, and every permutation of the letters preserves disjointness.

It follows that the first group is $S_5$ acting on pairs. The root $u_0$ has ten images and its stabilizer has order $2!\,3!=12$, accounting for all $120$ automorphisms in \eqref{eq:root-cosets}. The two letter permutations $(0\,1)$ and $(0\,1\,2\,3\,4)$ induce generators $a,b$ on the vertices, since conjugating the transposition by powers of the cycle supplies the adjacent transpositions. One isomorphism followed back by the inverse of any other gives one of the $120$ permutations just described. Thus \eqref{eq:all-graph-maps} gives exactly $120$ matches of the two drawings.

\Needspace{23\baselineskip}
\subsection*{Reading a complete reply}

Order the source vertices as in \eqref{eq:petersen}. The first trial pairs $u_0$ with vertex $1$ in the other drawing and succeeds. Indeed, follow $\sigma$ in \eqref{eq:petersen} by rotating the nine-cycle back three places and fixing $10$. The rotation permutes the three chords and preserves the neighbors of $10$. Write $\tau$ for this composite. For the output word use labels $0$ through $9$ in the source order and subtract one from the numbers on the target drawing. In image notation a possible choice of the map and the two lists is
\begin{equation}\label{eq:petersen-output}
 \begin{aligned}
        \tau&=(0,8,7,2,1,9,4,6,3,5),\\
           a&=(0,1,6,9,4,5,2,8,7,3),&
           b&=(3,4,0,1,2,8,9,5,6,7),\\
  \tau^{-1}a\tau&=(0,1,5,6,7,2,3,4,8,9),&
  \tau^{-1}b\tau&=(2,7,8,4,5,6,9,0,1,3).
 \end{aligned}
\end{equation}
The lists are the second and third rows, respectively. In particular the source label $5$ goes to $9$, the center of the second drawing. Every permutation in \eqref{eq:petersen-output} uses $11+\sum_{i=0}^9(i+2)=76$ bits by \eqref{eq:unary}. With two lists of length two the bit length of the word \eqref{eq:graph-output} is
\begin{equation*}
                        1+76+2(3+2\cdot76)=387.
\end{equation*}
The rooted trials can supply a different map or more generators. What is fixed is the set of matches described by the reply. For the two graphs in Figure~\ref{fig:copies}, the corresponding word starts with zero. It omits the map and still describes the groups of orders $288$ and $384$.
\fi

\section{How far is graph isomorphism from polynomial time?}\label{sec:further-questions}
\ifoutline\else
% PP Pseudo-Proofs/12_graph/1_main.md#12_graph/1_main::cor::window
Put $X=\log(n+2)$. To get polynomial time from Table~\ref{tab:stages} we can spend $O(X)$ in the exponent. In Theorems~\ref{thm:first-fpt} and~\ref{thm:linear} this permits $d=O(X/\log(X+2))$ and $d=O(X)$, respectively. With Theorem~\ref{thm:main}, Corollary~\ref{cor:window} permits
\begin{equation*}
                            d+2\Le 2^{c\sqrt X},
\end{equation*}
for any fixed $c>0$. This range eventually contains every fixed power of $X$. It still falls short of $n^\eps$ for each fixed $\eps>0$. For $d=n-1$ and $n\Ge2$ the time bound becomes $2^{O(X^2)}$.

Compare the upper bounds in \eqref{eq:comparison-scales} for the measured degree $\delta$, with $L=\log(\delta+2)$. The gain over \citet[Theorem~1.1]{HJ26} is clearest when $L$ tends to infinity and $L=o(X)$. Then $(L^2+X)/(LX)=L/X+1/L$ tends to zero. For bounded degree both estimates are polynomial, and for $L$ of order $X$ both exponents are quadratic in $X$.

\subsection*{From decisions to all maps}

A polynomial in $d+2$ and $n+2$ suffices for general graphs since $\delta\Le n-1$ for $n\Ge1$. Conversely, even a decision algorithm suffices to recover the full output. Prescribing vertex images costs only three extra neighbors per vertex.

% PP Pseudo-Proofs/12_graph/1_main.md#12_graph/1_main::lem::recovery
\begin{lemma}\label{lem:degree-recovery}
The output \eqref{eq:graph-output} can be computed with polynomial work and $O((n+2)^4)$ uncolored isomorphism decisions on graphs of order $O((n+2)^2)$ and maximum degree at most $d+3$.
\end{lemma}
\begin{proof}
Color each prescribed pair separately and all unpaired vertices alike. Number the at most $n+1$ colors from zero. At each vertex of color $i$ attach two leaves and start a private path of $i+2$ edges. The old vertices are exactly those of degree at least three. Deleting them leaves two singletons and a path on $i+2$ vertices at each attachment. Thus every isomorphism restricts to a color-preserving isomorphism, and each such isomorphism extends.

After a positive decision, try unused images of each successive vertex, keeping the first that admits an extension. At most $n^2$ further decisions complete any feasible partial match. On two copies of either graph, fix the first $i-1$ vertices and test each possible image of vertex $i$. Complete one automorphism $g_y$ for each successful image $y$. As in \eqref{eq:root-cosets}, any other such automorphism $g$ has $gg_y^{-1}$ fixing the first $i$ vertices. The last stabilizer is trivial, so these representatives generate the full group. On either outcome each graph requires at most $n^2$ trials of at most $1+n^2$ decisions each. The empty pair needs no queries.
\end{proof}

\Needspace{22\baselineskip}
\subsection*{Where the square remains}

In the example opening Chapter~\ref{ch:simple-factors}, the group on $r$ named rows has log order at least $r^2(r-1)/2$. We learned to compare its subspaces within \eqref{eq:named-time}, at a price exponential in $r^2$. Even one local group can require a list of that length. Since $\GL_r(2)$ contains $2^{r(r-1)/2}$ upper unitriangular matrices, listing it as in Proposition~\ref{prop:coordinate-cover} can cost the full square. Marking $r$ vectors of $r$ bits each in Definition~\ref{def:moving-marks} likewise allows $2^{r^2}$ choices.

There is a separate use of the square in \eqref{eq:binary-cost}. For a short action on a number of points polynomial in $d+2$, the string estimate gives $2^{O(\log^2(d+2))}$. A saving in a matrix calculation alone would leave this allowance unchanged. To obtain a polynomial by this route one would have to control both the size of the local descriptions and the cost of the comparisons made with them, including the short permutation actions. These observations impose no lower bound on other algorithms.

In the first drawing the pair $\{a,b\}$ had to stay together because its two edges met again at a vertex we could not yet see. The records in the proof serve the same purpose on a larger scale. They preserve the choices that a later comparison might still distinguish. How little information about those choices will suffice for a polynomial algorithm remains open.
\fi
\fi

\ifpartialcopy\else
\clearpage
\appendix
\ifoutline\else\addtocontents{toc}{\protect\NextContentsPage}\fi
\phantomsection
\addcontentsline{toc}{part}{Appendices and end matter}
\ifoutline\OutlineHeading{Supplement}{Appendices and end matter}\fi
\chapter{A second proof for alternating groups}\label{app:alternating}
\ifoutline\else
How many letters does one linear measurement of a vector need to see? In Section~\ref{sec:alternating-representations} we chose a functional by looking at the eigenvalues of permutations on disjoint blocks. Here we obtain the retained-set estimate by looking at the shape of a partition. Either argument gives the small sets of letters that enter the fourth power in \eqref{eq:fourth-coordinates}. A long first row will give a functional involving few letters. To make this useful, we must bound both the number of letters below that row and the number of ways of choosing them.

There is a preliminary difficulty. The partitions we use describe simple linear representations of the symmetric group. Proposition~\ref{prop:alternating-line} starts with a projective action of the alternating group. We shall see that if the scalar ambiguity cannot be removed, the dimension already pays for keeping every letter.
\fi

\section{Partitions and the tabloid form}\label{sec:partitions-and-the-tabloid-form}
\ifoutline\else
Work over an algebraic closure $K$ of a finite field of characteristic $p$. Imagine writing a list of letters in several rows, then forgetting their order within each row. There are two operations we can still perform. We can permute all the letters, and we can form an alternating sum over the possible orders in the columns of our original list. The distinction between rows and columns will allow us to change the first row while keeping a large part of a matrix of inner products intact.

% PP Pseudo-Proofs/7_vectors/2_alternating.md#7_vectors/2_alternating::def::specht
\begin{definition}\label{def:tabloid}
A \emph{partition} $\lambda$ of $j$ is a weakly decreasing sequence of positive integers with sum $j$. It is \emph{$p$-regular} if every part occurs fewer than $p$ times. A \emph{tableau} $t$ fills the left-justified rows of lengths $\lambda_i$ with the $j$ letters, once each. Its \emph{tabloid} $\{t\}$ remembers the set of entries in each row, retaining the order of the rows. Let $M^\lambda$ be the permutation module on these tabloids, with the symmetric bilinear form for which the tabloids are orthonormal.

Write $C_t$ for the group permuting the letters in each column independently. The \emph{polytabloid} $e_t$ and the \emph{Specht module} $S^\lambda$ are given by
\begin{equation}\label{eq:polytabloid}
 \kappa_t=\sum_{\pi\in C_t}\sgn(\pi)\pi,\qquad
 e_t=\{t\}\kappa_t,\qquad S^\lambda=\Span_K\{e_t:t\text{ of shape }\lambda\}.
\end{equation}
The quotient by the radical of the restricted form is
\begin{equation}\label{eq:tabloid-quotient}
                    D^\lambda=S^\lambda/\bigl(S^\lambda\cap(S^\lambda)^\perp\bigr).
\end{equation}
\end{definition}

We adapt the tabloid convention of \citet[Sections 2.1--2.2]{Law22} to right actions. A change of letters takes $e_t$ to the polytabloid of the new tableau by conjugacy of the column groups. The form is invariant, so both the span and the quotient carry actions of $S_j$.

The need to take some care with the form shows up on five letters. Consider the two tableaux
\begin{equation}\label{eq:reversed-tableaux}
 t=\begin{array}{ccc}1&2&3\\4&5&\end{array}
 \qquad\text{and}\qquad
 t'=\begin{array}{ccc}3&2&1\\5&4&\end{array}.
\end{equation}
Each sum in \eqref{eq:polytabloid} has four distinct terms. In characteristic two both self-pairings are zero. Yet the two sums have precisely one tabloid in common. The second row of a common term must meet each of $\{1,4\},\{2,5\}$ and each of $\{3,5\},\{2,4\}$ in one letter. This forces the row $\{4,5\}$, so the mutual pairing is one. Reversing the rows in this way will give a nonzero pairing for every $p$-regular shape.

% PP Pseudo-Proofs/7_vectors/2_alternating.md#7_vectors/2_alternating::lem::classification
\begin{lemma}\label{lem:tabloid-simples}
For the $p$-regular partitions of $j$, the modules $D^\lambda$ are nonzero and simple. They give all the simple $K S_j$-modules, once each.
\end{lemma}
\begin{proof}
Fix a tableau $t$ of shape $\lambda$. If two letters from one of its columns lie in the same row of a tabloid $R$ of shape $\mu$, their transposition fixes $R$. Pairing terms by this transposition gives $R\kappa_t=0$, also in characteristic two. In the absence of such a pair, the first $a$ rows of $R$ use at most $\min(a,b)$ letters from a column of height $b$. Summing over the columns gives
\begin{equation}\label{eq:tabloid-dominance}
                       \sum_{i\Le a}\mu_i\Le\sum_{i\Le a}\lambda_i
                       \qquad(a\Ge1),
\end{equation}
where missing parts are zero. For $\mu=\lambda$ each column attains its bound at every $a$. Thus row $i$ contains one letter from each column of height at least $i$. These choices give a unique $\pi\in C_t$ with $R=\{t\}\pi$. In this case $R\kappa_t=\sgn(\pi)e_t$ and $\sgn(\pi)$ is the coefficient of $R$ in $e_t$. In the vanishing case that coefficient is zero. Hence
\begin{equation}\label{eq:tabloid-rank-one}
                      v\kappa_t=\langle v,e_t\rangle e_t
                              \qquad(v\in M^\lambda).
\end{equation}
A submodule of $S^\lambda$ containing any vector outside the radical contains some $e_t$ and then all its translates. This proves simplicity whenever the quotient is nonzero.

We now compute the pairing suggested by \eqref{eq:reversed-tableaux}. Let $m_b$ count rows of length $b$ and obtain $t'$ by reversing the entries in every row of $t$. We claim that
\begin{equation}\label{eq:tabloid-reversal}
                          \langle e_t,e_{t'}\rangle=\prod_{b\Ge1}(m_b!)^b .
\end{equation}
Each letter has two column numbers $c,c'$, one in each tableau. Their sum is one more than its original row length. Let $b$ be the greatest row length. In a common tabloid a row of length $b$ receives a letter from every column of $t$ and from every column of $t'$. Summing $c+c'$ over its $b$ letters gives $b(b+1)$. Since each summand is at most $b+1$, each of these letters comes from an original row of length $b$. Removing all these rows exhausts the letters of that length. The same argument now applies to the next length.

For each $b$ we may therefore permute its $m_b$ rows independently in each of the first $b$ columns. These permutations determine the common tabloid uniquely. They are read in reverse column order for $t'$, so the signs of the two terms agree. This proves \eqref{eq:tabloid-reversal}. For a $p$-regular partition each factorial is nonzero in $K$. In particular $e_t$ survives in the quotient, and applying \eqref{eq:tabloid-rank-one} to $e_{t'}$ shows that $\kappa_t$ acts nontrivially there.

If $D^\mu\simeq D^\lambda$ for two such partitions, $\kappa_t$ must also act nontrivially on $M^\mu$, since $D^\mu$ is a subquotient of that module. We obtain \eqref{eq:tabloid-dominance} and, on interchanging the shapes, its reverse. Thus the labels are distinct.

It remains to count how many simple modules there can be. Their traces are linearly independent as functions on the group. Indeed the quotient of the group algebra by its Jacobson radical is a product of full matrix algebras over $K$ by the Artin--Wedderburn theorem. A lift of one diagonal matrix unit in one factor has trace one on its simple module and zero on all the others. Any relation on group elements extends by linearity to these lifts.

Write a permutation as the product of its commuting $p$-part and prime-to-$p$ part, taking powers in the cyclic group it generates. The latter acts diagonally in a suitable basis. On each eigenspace the former acts unipotently, so deleting the $p$-part preserves every trace. Thus these functions are determined by their values on classes of permutations of order prime to $p$. Their cycle partitions have all parts prime to $p$.

To count these partitions, write the multiplicity of each part $b$ in base $p$. A digit $d$ in position $e$ contributes $d$ parts of size $bp^e$. This gives a $p$-regular partition of the same integer. Conversely, split each part into its prime-to-$p$ part and a power of $p$ to recover the digits. The number of available classes equals the number of simple modules already obtained.
\end{proof}

Suppose now that only $r$ boxes lie below the first row. Choosing which $r$ letters occupy these boxes costs about $r\log(j/r)$ bits. We would like to pay for that choice out of the dimension. Counting tableaux would overestimate the dimension twice, since the polytabloids can be dependent and the restricted form can have a radical. We count independent pairings instead.

% PP Pseudo-Proofs/7_vectors/2_alternating.md#7_vectors/2_alternating::lem::gram
\begin{lemma}
Let\label{lem:row-pairings} $\lambda=(j-r,\nu)$ be $p$-regular, with $r\Ge1$ and $j\Ge3r$. Then
\begin{equation}\label{eq:row-pairings}
                          \dim D^\lambda\Ge
                       \binom{j-2\nu_1}{r}\dim D^\nu .
\end{equation}
\end{lemma}
\begin{proof}
Reserve two disjoint sets $A,B$ of $\nu_1$ letters each. For every $r$-subset $S$ of the other letters take all tableaux of shape $\nu$ on $S$. Add a top row in two ways. In the first list put $A$ in its first $\nu_1$ places, in the second put $B$ there. In each list put the remaining unused letters at the end of this row. All columns beyond the first $\nu_1$ have height one.

Pair the polytabloids from the first list with those from the second. In a common term for $S,S'$ the letters below the new row belong to
\begin{equation*}
                            (S\cup A)\cap(S'\cup B)=S\cap S'.
\end{equation*}
There must be $r$ such letters, forcing $S=S'$. In that case the letters below the row are exactly $S$, so every column permutation occurring in a common term fixes its top entry. Deleting the top row leaves the column permutations for $\nu$ with the same signs. Conversely, a common term below the row extends uniquely since the top tabloid row is the complement of $S$.

The pairing matrix is block diagonal, with one Gram matrix for $\nu$ on each diagonal block. A spanning list gives the rank of the form even with dependent entries. Indeed the associated linear map factors through a surjection onto the space and, on the other side, the injection dual to that surjection. By \eqref{eq:tabloid-quotient} the rank of each block is $\dim D^\nu$, which is positive by Lemma~\ref{lem:tabloid-simples} since deleting a row preserves $p$-regularity. The entire pairing factors through $D^\lambda$ and its dual. Counting the possible $S$ proves \eqref{eq:row-pairings}.
\end{proof}
\fi

\section{Projective lifts}\label{sec:projective-lifts}
\ifoutline\else
Return to the dual of the module in Proposition~\ref{prop:alternating-line}. Extend scalars to $K$. A \emph{linearization} is a choice of one matrix for each projective operator, indexed by the group elements, such that the chosen matrices form a linear representation. An obstruction can be detected on a bounded set of letters.

% PP Pseudo-Proofs/7_vectors/2_alternating.md#7_vectors/2_alternating::lem::seven
\begin{lemma}\label{lem:seven-lifts}
Let a projective action of $A_j$, $j\Ge7$, be given by lifts over a finite field. If it has no linearization over the algebraic closure, its dimension $h$ satisfies
\begin{equation}\label{eq:seven-lifts}
                              h\Ge 2^{\lfloor j/7\rfloor}.
\end{equation}
\end{lemma}
\begin{proof}
Suppose first that the action on each natural seven-set can be linearized. Here we restrict the group to the alternating group supported on that set and keep the whole vector space. The linearization is unique, since the ratios of two choices form a scalar character of a perfect group. On two seven-sets differing by one letter the choices agree on the common $A_6$ for the same reason. All seven-sets containing a given triple are connected by exchanges of one letter at a time. Each three-cycle thus receives an unambiguous lift.

Use the presentation \eqref{eq:three-presentation}. Its order argument starts at three letters and applies for every $j$ here. Each of its relations involves at most four letters. We can check the relation inside one seven-set, where all the matrices involved belong to a single linearization. Thus the chosen lifts of the generators give a linearization of the whole action. In the absence of such a lift at least one seven-set fails, and conjugation by a lift of an even permutation carries that failure to every seven-set.

Choose $\lfloor j/7\rfloor$ disjoint seven-sets. For each set take the group of matrices generated over the original finite field by lifts of its permutations. These matrix groups commute with one another. For any fixed lift from one set its commutators with the lifts from another are scalar, independent of rescaling, and give a character of the other $A_7$. Perfectness again makes this character trivial.

The space over $K$ is thus a module for the direct product of the finite matrix groups. Take a simple subquotient. It is an external tensor product of simple modules of the individual factors. To see this, the tensor product of the group algebras is the group algebra of the product. The ideal obtained by inserting the radical in any one position is nilpotent, so annihilates the simple subquotient. Factoring out their sum leaves a tensor product of split semisimple algebras. Tensoring matrix units identifies $\Mat_a(K)\otimes_K\Mat_b(K)$ with $\Mat_{ab}(K)$. Applying \eqref{eq:matrix-tensor} to the resulting blocks gives precisely the indicated simple modules.

Each scalar in one matrix group acts on the subquotient by that very scalar. A one-dimensional tensor factor would give a character $\eta$ of this matrix group agreeing with the scalars on its scalar subgroup. For a chosen lift $U_g$ the matrix $\eta(U_g)^{-1}U_g$ would be independent of the lift in that group. The scalar errors of multiplication cancel, giving a linearization on that seven-set. Thus each tensor factor has dimension at least two. The dimension of the subquotient is at most $h$, giving \eqref{eq:seven-lifts}.
\end{proof}
\fi

\section{The retained-set estimate}\label{sec:the-retained-set-estimate}
\ifoutline\else
A linear action brings the partitions back into play. There are two changes of group to make. We have to pass from $A_j$ to $S_j$ to read the first row. We then have to bring a vector fixed by a group of unused letters back to the particular alternating constituent we started with. The second change needs care in characteristic two, when averaging over the two cosets is unavailable.

% PP Pseudo-Proofs/7_vectors/2_alternating.md#7_vectors/2_alternating::lem::second_bound
\begin{proposition}\label{prop:second-line}
Under the hypotheses of Proposition~\ref{prop:alternating-line} one can find an integer $u$ and a dual line invariant under the alternating group off a prescribed $u$-set, with
\begin{equation*}
                      u+\log\binom ju\Le24\log h,\qquad
                      u=j\ \text{or}\ j-u\Ge5 .
\end{equation*}
\end{proposition}
\begin{proof}
If the dual action does not linearize over $K$, keep every letter. By \eqref{eq:seven-lifts} we have $j<7(1+\log h)\Le14\log h$. Otherwise write $W$ for a linearization over $K$. This $A_j$-module is simple, since any invariant subspace would also be invariant for the absolutely simple projective action.

Induce $W$ to $S_j$ and take a simple quotient $Y$. The induced space is the direct sum of two translates of $W$. The first has nonzero image since its translates generate, so maps injectively. By normality the two images are simple $A_j$-modules. They span $Y$, and their intersection is zero or both images coincide. Hence
\begin{equation}\label{eq:two-translates}
             h\Le h'=\dim Y\Le2h,\qquad
             Y\big|_{A_j}\text{ admits an }A_j\text{-linear surjection onto }W .
\end{equation}
In particular the projection exists even when the characteristic divides the index.

By Lemma~\ref{lem:tabloid-simples}, both $Y$ and $Y\otimes\sgn$ have $p$-regular labels. Choose the one with longer first row, either in a tie, and write its label as $\lambda=(j-r,\nu)$. The sign is trivial on $A_j$, so \eqref{eq:two-translates} still holds for the selected module. Since the shape $(j)$ gives dimension one, $r\Ge1$.

Apply Theorems B and C of \citet{KMT20} to this simple $S_j$-module. In odd characteristic the parameter in Theorem B is the maximum of $r$ and the least $a$ for which restriction to $S_{j-a}$ has a one-dimensional submodule. In characteristic two the sign twist has no effect. Thus
\begin{equation}\label{eq:partition-dimension}
                         h'\Ge
             \begin{cases}
                    2\cdot3^{(r-2)/3},&p\ne2,\\
                    2^r,&p=2 .
             \end{cases}
\end{equation}
For $r\Ge2$, the logarithm of the first bound in \eqref{eq:partition-dimension} is at least $1+(r-2)/2$. For $r=1$ use $h'\Ge h\Ge2$. Together with \eqref{eq:two-translates} this gives
\begin{equation}\label{eq:boxes-below}
                          r\Le2\log h'\Le4\log h .
\end{equation}

\Needspace{21\baselineskip}
When $j\Le4r$ we can keep all the letters by \eqref{eq:boxes-below}. We can do the same if $j-2r<5$, since then $j\Le2r+4$. In the remaining case put $u=2r$. We still have to pay for the choice of the retained set. Since $\nu_1\Le r$ and $j>4r$, Lemma~\ref{lem:row-pairings} gives
\begin{equation*}
                   h'\Ge\binom{j-2\nu_1}{r}\Ge\biggl(\frac{j}{2r}\biggr)^r .
\end{equation*}
Use the binomial estimates from the proof of Proposition~\ref{prop:alternating-line}. Together with \eqref{eq:boxes-below} this yields
\begin{equation*}
  2r+\log\binom j{2r}
       \Le 2r(1+\log\mathrm e)+2\log h'\Le24\log h .
\end{equation*}

Finally follow the polytabloids through \eqref{eq:tabloid-quotient} and the surjection in \eqref{eq:two-translates}. At least one has nonzero image in $W$. Only $r+\nu_1$ letters of its tableau belong to columns of height at least two. A permutation supported on the other letters fixes the tabloid and commutes with every column permutation. It therefore fixes the polytabloid. Enlarge those $r+\nu_1$ letters to $2r$ and carry that set to the prescribed one by an even permutation. The corresponding translate in $W$ spans the required line over $K$.

For descent take the commutators in \eqref{eq:cycle-commutator} on the complementary letters. They fix the line pointwise. Their joint fixed space has the same dimension over the given field as after scalar extension. The search in the proof of Proposition~\ref{prop:alternating-line} for a minimum of $2^u\binom ju$ therefore finds a line within the bound. Only this linear search is needed in the algorithm. The partitions and the two translates prove that it succeeds.
\end{proof}
\fi
\chapter{External theorems}\label{app:external}
\ifoutline\else
Suppose we are given a group of permutations by generators and a list of matrices describing an action of the group. Finding the kernel of the action and finding the stabilizer of a vector can sound like much the same request. The polynomial algorithms we use for them have different hypotheses. In the second request the exponent of a polynomial can depend on a bound on the nonabelian composition factors. Which group is supplied to that algorithm matters as much as which matrices are supplied.

We collect the external results used in the proof, with the restrictions at the places where they enter. Throughout this appendix a permutation presentation includes the degree, the generators of the cover and generators for the denominator, as in Definition~\ref{def:presentations-presentation}. The cost of preparing a different presentation is charged to the procedure making the change.
\fi

\section{Permutation group algorithms}\label{sec:permutation-group-algorithms}
\ifoutline\else
\subsection*{The action on the input points}

% PP Pseudo-Proofs/references.md#references::ref::Luks
% PP Pseudo-Proofs/references.md#references::ref::FHL
The method of growing neighborhoods comes from \citet[Sections 2.1 and 3.1]{Luks82}. Lemma~\ref{lem:flag-extension} proves the extension criterion for our incidence flags. Proposition~\ref{prop:flags} gives the number of string problems and accounts for the permutations invisible on the current layer. The restriction on composition factors applies to the groups used in the rooted layers. The final automorphism group can permute arbitrarily many equal components. The reduction uses no running-time estimate for a bounded-degree isomorphism test.

The stabilizer-chain algorithms of \citet{FHL80} give polynomial-time membership and order calculations on a permutation domain. Theorem~1 of their technical report \citep{FHLreport} constructs coset representatives along a point stabilizer chain. Theorem~2 uses this construction to obtain short straight-line programs. In Lemma~\ref{lem:presentations-sift} the construction records the generator operations and gives relations. We can act on a second domain or choose a lift without expanding the program into a word.

\subsection*{Changing the presentation}

% PP Pseudo-Proofs/references.md#references::ref::KL
For $K\trianglelefteq L\Le S_v$, the following entries in the problem list of \citet[pp.~526--527]{KL90} are deterministic polynomial-time results for $L/K$. The denominator may be arbitrary subject to normality. All subgroups in the table are given in the quotient, with generators represented on the cover. To represent a returned subgroup by its full preimage, we adjoin the denominator generators to lifts of its generators and compress the resulting list on the cover.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}l p{.30\linewidth} X@{}}
\toprule
\textbf{Problem} & \textbf{Input or hypothesis} & \textbf{Output}\\
\midrule
P4(i), P6(i) & $A$ normalizes $B$ & $A\cap B$ and $C_A(B)$, respectively\\
P10(iii) & A permutation quotient & A composition series and faithful actions of the factors on at most $v$ points each\\
P11(iii) & A permutation quotient & A chief series\\
P12 & The quotient is simple & Its isomorphism type\\
P13(i) & A prime $\ell$ & A Sylow $\ell$-subgroup, taking the prescribed subgroup to be trivial\\
P13(iii) & $P$ is Sylow in a normal subgroup & The normalizer of $P$ in the whole quotient\\
\bottomrule
\end{tabularx}
\caption{Quotient calculations and the hypotheses on the input subgroups.}
\label{tab:quotient-inputs}
\end{table}

For example, in \eqref{eq:section-centralizer} we first put the lower term of the section in the denominator. The upper term then becomes the subgroup $B$ of Table~\ref{tab:quotient-inputs}. In constructing a nilpotent intersection in Proposition~\ref{prop:quotient-algorithms}, it is the intersection with the current normal subgroup whose Sylow subgroup we normalize. We make no direct call to P4(iii) or P7 on the input groups. The proof of P6(i) in \citet[Section~6]{KL90} uses a core calculation involving the $p$-group case of P4(iii). These $p$-groups are solvable, so they lie in $\Gamma_2$ for every prime $p$. General intersections remain to be solved in Chapter~\ref{ch:intersection}.

% PP Pseudo-Proofs/references.md#references::ref::Kantor
Knowing that a section is isomorphic to $A_j$ still leaves the problem of putting names on its $j$ letters. For a faithful simple permutation group of degree $b$ and order greater than $b^8$, the replacement theorem of \citet[Theorem~9.1(ii)]{Kantor85} constructs the natural action in the alternating case. The construction is given in \citet{KantorPrime85}. Proposition~\ref{prop:effective-letters} applies it after P10(iii), and only for $j\Ge7$. When the order is at most $b^8$, the search through multiplication tables has an absolute polynomial bound, including equality at the threshold.

\subsection*{Kernels and transporters}

% PP Pseudo-Proofs/references.md#references::ref::LM
For $L\Le S_v$ and a homomorphism from $L$ to a finite general linear group specified on the generators, Lemma~3.16 of \citet{LM11} solves Problem~16, the kernel problem. Over $\F_{p^e}$, after reading the input and compressing the generators, the time is polynomial in $v$, the dimension, $\log p$ and $e$. There is no restriction on the group class. To use it on a representation of $L/K$, compose with the quotient map. The kernel returned on $L$ contains $K$.

Problems 20 and 22 ask for the full transporter of a vector or subspace. Proposition~3.17 gives a polynomial algorithm on permutation groups in a \emph{fixed} class $\Gamma_c$. Over the prime field the polynomial can involve the prime by value. In Proposition~\ref{prop:solvable-transport} we take $c=2$ since the supplied group is solvable. This restricts the group acting on the permutation domain, even when the matrices have a kernel. For a field of size $p^e$ the restriction of scalars multiplies the dimension by $e$, and $p$ is included by value in Definition~\ref{def:field-data}.

In Proposition~\ref{prop:exact-batches} we apply the result to $R_0$ of Lemma~\ref{lem:common-solvable}. In Theorem~\ref{thm:scalar} the corresponding group is $J_0$ of Proposition~\ref{prop:linear-index}. Both act by genuine conjugation on \eqref{eq:subspace-encoding}. Lemma~\ref{lem:small-closure}(b) uses the same construction after reaching a solvable group. In Lemma~\ref{lem:named-operations} the vector is the characteristic vector of a diagonal and the group is a subgroup of the square of the solvable permutation factor. In each case we take the preimage of the answer only after the solvable calculation.

\subsection*{The size of a string problem}\label{sec:external-strings}

% PP Pseudo-Proofs/references.md#references::ref::Babai
% PP Pseudo-Proofs/references.md#references::ref::Helfgott
For strings on $m$ positions and any subgroup of $S_m$ given by generators, Theorem~1.1.1 of \citet{BabaiMS} gives a deterministic quasipolynomial decision algorithm. We use the statement in revision 2.5. The conference account is \citet{Babai16}. To apply the result we first compute the image on the positions, compress its generators and replace all colors by their indices in one list. Only this compressed problem enters the quasipolynomial bound. Lemma~\ref{lem:string-recovery} gives a witness and generators by further decisions and restores the full preimage, including the kernel. Reading the cover and lifting the answer are covered by the polynomial term in \eqref{eq:binary-cost}.

For the first two rows of Table~\ref{tab:stages} we use the recurrence analysis of \citet[Appendix~A.2]{HBD17}. This supplies the cubic logarithm in \eqref{eq:string-exponents}. It applies to strings for an arbitrary given permutation group. A bound for unrestricted graph isomorphism alone would not give the diagonal tests of Lemma~\ref{lem:small-domain}.

% PP Pseudo-Proofs/references.md#references::ref::HJ
For the last row we use \citet[version~2, Proposition~7.2]{HJ26}. Given generators on $m$ positions, the algorithm solves string isomorphism in time $2^{O(\log^2(m+2))}$ times a polynomial in the input length. On success it gives an isomorphism and generators of the color stabilizer. This is the $\nu=2$ case of Proposition~\ref{prop:string-exponents}. The bounded-degree graph algorithm in Theorem~1.1 of the same preprint enters only the comparison in \eqref{eq:comparison-scales}.

Both applications first compress on the positions. A diagonal string test squares a short domain in the sense of Definition~\ref{def:cost-scales}, so \eqref{eq:short-absorption} gives logarithmic cost $O(r_d^\nu+\log N)$. We count requests separately in \eqref{eq:work-requests}. Any fixed string exponent suffices for the first two degree bounds, since each fixed power of $r_d$ is $O(d)$ for $d\Ge5$. The third uses the square. In each case of \eqref{eq:three-exponents} we have $r_d^2+r_d^\nu=O(\mathsf F(d))$, so $2^{O(\mathsf F(d))}N^{O(1)}$ covers the string test even after multiplication by any fixed power of $\mathfrak q_d$.

% PP Pseudo-Proofs/references.md#references::ref::SW
The use of sets of labelings in Chapter~\ref{ch:tables} draws on \citet{SW19}. Lemma~\ref{lem:label-transport} and Proposition~\ref{prop:sparse-labels} compare the labelings used here without canonization.

% PP Pseudo-Proofs/references.md#references::ref::ADS
\subsection*{Finding one restriction}

Project the tables modulo a normal subgroup fixing every row. A rejection or a proper coset containing all matches pulls back immediately by the restriction principle of \citet[Definition~5.2, Lemma~5.3 and Sections~5.2--5.3]{ADS26}. Proposition~\ref{prop:block-restart} applies it to a coset of pairs and rebuilds the tables on the original blocks. The nonabelian factors and propagation from one root per component follow their Section~5.5, particularly Lemmas~5.14 and~5.15. The common translation in \eqref{eq:common-translations} uses the affine construction in the proof of \citet[Theorem~A.20]{HJ26}, as in \citet[Section~5.4]{ADS26}. The projections of Definition~\ref{def:block-projections} follow their Lemma~5.11.

The classical cost requires separate arguments. Propositions~\ref{prop:nonabelian-step} and~\ref{prop:abelian-step} use the tables and affine computations of Chapters~\ref{ch:tables} and~\ref{ch:vector-transport}. Lemma~\ref{lem:faithful-cut} groups the terminal blocks by parent. Lemma~\ref{lem:candidates} applies Proposition~\ref{prop:localization} twice, counting the requests on the blocks and then on the families of children. No quantum operation or bound on the number of quantum queries enters these estimates.
\fi

\ifoutline\else\Needspace{12\baselineskip}\fi
\section{Finite simple groups and primitive actions}\label{sec:finite-simple-groups-and-primitive-actions}
\ifoutline\else
\subsection*{Simple groups}

Proposition~\ref{prop:cfsg} uses the classification in the form of Table~\ref{tab:cfsg}, with the small parameters and coincidences discussed there \citep[Chapters~1--4]{Wilson09}. Quantitative estimates for individual families enter separately.

% PP Pseudo-Proofs/references.md#references::ref::GK
The corollary on p.~745 of \citet{GK00} gives, for a finite almost simple group, a pair containing a prescribed nonidentity element and generating at least the socle. Thus every nonabelian simple group $T$ has a generating pair. In the small-order case of Proposition~\ref{prop:effective-letters} we find it by enumeration. Lemma~\ref{lem:outer} bounds the number of automorphisms by counting its possible images.

% PP Pseudo-Proofs/references.md#references::ref::BLS
% PP Pseudo-Proofs/references.md#references::ref::BEJ
\subsection*{A small domain for all automorphisms}

To construct $Y(T)$ in Lemma~\ref{lem:compact-action}, observe that a subgroup of index $\mu(T)$ in a nonabelian simple group $T$ is maximal. By Theorem~1 of \citet{BLS13} it has at most four generators. We search ordered quadruples only when given the multiplication table, in time polynomial in its size.

Theorem~A(4) of \citet{BEJ22} gives $|\Out(T)|\Le3\log\mu(T)$, with binary logarithms and no exceptions. We use only this estimate. Automorphisms may take a subgroup of least index outside its conjugacy class. Formula~\eqref{eq:compact-action} pays for the entire orbit. For $A_j$ with $j\Ge7$ we already have the natural action. The case $A_6$ is included in the table search.

% PP Pseudo-Proofs/references.md#references::ref::Harrigan
% PP Pseudo-Proofs/references.md#references::ref::GPS
\subsection*{A small vector for a simple factor}

In Lemma~\ref{lem:classical-row} the classical groups are taken in their defining characteristics, with the indicated forms and scalar quotients \citep[Chapters~2 and~3]{Wilson09}. For the form conventions see also \citet[Lemma~0.1.13 and Definitions~0.2.7--0.2.8]{Harrigan21}. The dimension cutoff $h\Ge16$ is internal to the construction. The lower bound \eqref{eq:row-index} on the index follows from the characters of the row subgroup. In the unitary case the field used for the vector has order $q^2$. In the orthogonal case in characteristic two we test the quadratic form itself. Preserving its polar form alone would give a different list of matrices.

If the search of Proposition~\ref{prop:linear-model} has not supplied the covering group, the remaining groups of Lie type have bounded rank. For a finite simple group of Lie type of rank $s$ and least nontrivial irreducible complex representation degree $e$, Proposition~2.3 of \citet{GPS20} gives $|T|<e^{8s^2}$. The coset action gives $e\Le\mu(T)$, as used in \eqref{eq:rank-index}. We apply the same bound at rank two to $\PSL_3(q)$ in the proof of \eqref{eq:block-index}. The complex degree bounds the cost of listing the group without restricting the characteristic of the module in the vector comparison. The finite exceptions and the sporadic groups in Proposition~\ref{prop:linear-model} contribute an absolute constant.

% PP Pseudo-Proofs/references.md#references::ref::AB
\subsection*{Large irreducible subgroups}

In Lemma~\ref{lem:chain-large} an irreducible subgroup with proper projective image is enlarged to the inverse image of a maximal subgroup of the simple quotient. For such a maximal subgroup $M<T$, the lists of \citet{AB14} are needed only for $|M|^3\Ge|T|$ and natural dimension at least $32$. Lemma~4.2 and Corollary~4.3 there give the estimates underlying \eqref{eq:classical-orders}. Section~4.2 and Propositions~4.7, 4.17, 4.22 and~4.23 describe the geometric possibilities, and Corollary~4.31 rules out the other almost simple cases in the dimensions we use. We retain the change from a symplectic to an orthogonal group in even characteristic in \eqref{eq:change-form}. We use the lists to bound an index. Lemma~\ref{lem:chain-space} and Theorem~\ref{thm:coset-chain} construct the chain in the supplied action.

% PP Pseudo-Proofs/references.md#references::ref::GMP
% PP Pseudo-Proofs/references.md#references::ref::GPVR

\subsection*{Primitive groups and their sections}

For a primitive permutation group of degree $b\Ge2$, Theorem~1.3 of \citet{GPRV18} bounds the composition length by $(8\log b-4)/3$. Corollary~6.7 of \citet{GMP17}, with any prime dividing $b$, bounds the product of the orders of the abelian composition factors by $b^4$, as calculated in the proof of Lemma~\ref{lem:primitive-bounds}. For general permutation groups the induction in \eqref{eq:block-account} gives a separate bound on the group order.

% PP Pseudo-Proofs/references.md#references::ref::Pyber
% PP Pseudo-Proofs/references.md#references::ref::Maroti
The primitive alternatives in Lemma~\ref{lem:primitive-order} use Theorem~1.1 of \citet{Maroti02}. There are product actions, the Mathieu actions of degrees $11,12,23,24$, and an order bound. We include the four exceptional actions in \eqref{eq:small-primitive}. In \eqref{eq:product-primitive} we separate the case of one coordinate on singletons before bounding the size of the underlying letter set by $2\sqrt b$ when $A_b$ is absent. Corollary~1.2 of the same paper gives $|D|<3^b$ for a primitive $D$ missing $A_b$. The alternative point test in Proposition~\ref{prop:cubic-point} only needs $4^b$.

The argument for a doubly transitive group in Lemma~\ref{lem:double-base} uses the method of stabilizers and splitting \citep{Babai82,Pyber93,HS14}. We derive the numerical estimate in the lemma. Proposition~\ref{prop:short-points} gives the point test used in the main proof by a separate argument.

% PP Pseudo-Proofs/references.md#references::ref::BT
% PP Pseudo-Proofs/references.md#references::ref::Atlas
\subsection*{Outer automorphisms and bases}

For alternating groups of degree at least five and finite simple groups of Lie type, \citet[Theorem~A.5]{BT26} record that the outer automorphism group has derived length at most three. For the sporadic groups and the Tits group its order is at most two \citep{Atlas85,AtlasWeb}. Lemma~\ref{lem:outer} uses the common bound four on derived length. The natural letter description of automorphisms of $A_j$ is used for $j\Ge7$. The action on group elements covers the exception at six.

% PP Pseudo-Proofs/references.md#references::ref::HLM
For a primitive permutation group of degree $b$ missing $A_b$, \citet[Corollary~1.3]{HLM18} give a base of size at most $\max\{\sqrt b,25\}$. In Chapter~\ref{ch:projective-actions} we fix moved points successively. The weaker bound \eqref{eq:color-base} and a binary code for the colors suffice.

% PP Pseudo-Proofs/references.md#references::ref::BS
% PP Pseudo-Proofs/references.md#references::ref::DHM
The bounds needed for Lemma~\ref{lem:fourteen} concern a simple quotient. First, \citet[Theorem~2.5]{BS13} give four distinguished colors for a primitive permutation group other than the full alternating or symmetric group in its natural action. The color stabilizer is trivial. This yields the two subsets in Lemma~\ref{lem:two-subsets} by writing each color with two bits. The natural alternating and symmetric groups are handled directly.

For the primitive linear case the field reduction in the proof of Theorem~5.4 of \citet{HLM18} gives an absolutely irreducible linear part over a maximal field of semilinearity. We apply their Proposition~5.9 when the linear part $J^\circ$ has no strong base of size at most fourteen. Its tensor factors and its assertion on the generalized Fitting subgroup give the simple actions used in the proof of \eqref{eq:line-stabilizer}. For the natural module conventions see \citet[Section~3.3 and the discussion before Theorem~3.17]{DHM16}. The resulting tuple in Lemma~\ref{lem:fourteen} is required only to make the image in one simple quotient proper.
\fi

\ifoutline\else\Needspace{17\baselineskip}\fi
\section{Representations and finite algebras}\label{sec:representations-and-finite-algebras}
\ifoutline\else
Section~\ref{sec:explicit-fields} uses the structure of finite fields \citep[Chapter~2]{LN97}. For modules we use Schur's lemma and the description of a finite-dimensional semisimple algebra by its simple modules \citep[Chapters~1--2]{Lam01}. Lemma~\ref{lem:semisimple} gives the decomposition over a finite field. Over the algebraic closure in Appendix~\ref{app:alternating}, each endomorphism of a simple module is scalar since it has an eigenvalue and the corresponding eigenspace is a submodule.

Chapter~\ref{ch:algebras} charges for the field basis, multiplication data and characteristic. Lemmas~\ref{lem:field-factors} and~\ref{lem:field-extension} make the field operations effective, and Proposition~\ref{prop:algebra-cost} gives the algebra and module costs. A budget for traversing the prime field need not cover a field of size $p^e$.

In \eqref{eq:chief-tensor} and \eqref{eq:simple-slots}, Corollary~\ref{cor:matrix-list} finds simple submodules from the action algebra of the given matrices. These may be singular, and no permutation presentation is needed.

% PP Pseudo-Proofs/references.md#references::ref::GNW
% PP Pseudo-Proofs/references.md#references::ref::GKKL
Two arguments in Chapter~\ref{ch:vector-transport} have useful precedents. The isotropic space in a tensor power recalls the complex Clifford group calculation of \citet[Section~4.1]{GNW21}. Lemma~\ref{lem:isotropic-lines} proves the needed statement over finite fields. For restrictions of a nonprincipal cocycle, compare the direct-product formula and the faithful irreducible case of \citet[Lemmas~3.10 and~5.2]{GKKL07}. Lemma~\ref{lem:nonprincipal-minimal} and Proposition~\ref{prop:affine-components} work in cohomological degree one, with the module and its restrictions given explicitly.

% PP Pseudo-Proofs/references.md#references::ref::NS
% PP Pseudo-Proofs/references.md#references::ref::Collins
\subsection*{The groups in a change of representation}

In \eqref{eq:paired-model}, $Q_j^*$ is a perfect central cover of the classical simple group $T_j$, hence a quotient of its universal cover. The fiber product $G'_j$ need not be perfect. By \citet[end of Section~2]{NS06} the Schur multiplier has order at most $48$ outside the linear and unitary series, and at most the rank plus one in those series apart from finitely many exceptions. In \eqref{eq:paired-order} this bounds the center by a constant times the natural dimension plus one. The construction uses the given cover and the listed classical model.

In Lemma~\ref{lem:small-image-order} we use \citet[Theorem~A]{Collins07} over the algebraic closure in characteristic $p$ in dimension $b\Ge71$. The normal $p$-core is trivial by complete reducibility. The product of an abelian normal subgroup and the components of Lie type in characteristic $p$ has index at most $(b+2)!$. Below dimension $71$ the estimate for the full matrix group suffices. The order bound requires no computation of the components over the algebraic closure.

% PP Pseudo-Proofs/references.md#references::ref::Nguyen
% PP Pseudo-Proofs/references.md#references::ref::GLT
\subsection*{Covers and tensor powers}

The proofs of Lemmas~2.4, 3.2, 4.1 and~5.1 of \citet{Nguyen11} identify the Schur covers used in Lemma~\ref{lem:rational-lifts}. We use the special linear, special unitary and symplectic identifications only in natural dimension at least sixteen. The projective actions of the orthogonal groups are treated directly by Lemma~\ref{lem:orthogonal-lift}.

For the parabolic restrictions in Section~\ref{sec:classical-restriction} compare the arguments of \citet[proofs of Theorems~3.5 and~3.6]{GLT19}. We need the embedding in \eqref{eq:rational-embedding} in a specified direction, even when the module characteristic divides the group order. Lemmas~\ref{lem:permutation-power} and~\ref{lem:induced-embedding} give the module maps. Duality gives the surjection \eqref{eq:dual-surjection}, and the rational fixed spaces are found over the input field.

\subsection*{An alternative estimate for alternating groups}

% PP Pseudo-Proofs/references.md#references::ref::KMT
% PP Pseudo-Proofs/references.md#references::ref::Law
The only external dimension estimate in Appendix~\ref{app:alternating} is \eqref{eq:partition-dimension}, from Theorems B and C of \citet{KMT20}. It applies to a simple linear representation of the symmetric group with a $p$-regular label. The tabloid notation follows \citet{Law22}. Lemma~\ref{lem:tabloid-simples} proves nonvanishing, including for the partition left after deleting the first row. The passages through a projective action and an alternating constituent are justified separately by Lemma~\ref{lem:seven-lifts} and \eqref{eq:two-translates}. The first proof of \eqref{eq:alternating-letters} uses none of these estimates.
\fi

\ifoutline
  \addtocontents{toc}{\protect\addvspace{6pt}}
  \OutlineEndMatter{Formal verification}
  \OutlineEndMatter{Timeline of results and revisions}
  \OutlineEndMatter{Data and code availability}
  \OutlineEndMatter{Declaration of AI use}
  \OutlineEndMatter{References}
  \OutlineEndMatter{Index of notation}
  \OutlineEndMatter{Index of algorithms}
  \OutlineEndMatter{Subject index}
\fi
\fi

\ifoutline\else
  \ifpartfour\else% Lean/Integration/LogSquared/Main.lean, GI.log_squared_full_joint_of_cfsg.
% Lean/Verification/GlobalAudit.lean, GI.Verification.GlobalAudit.checked.
\ifpartialcopy\else\clearpage\fi
\phantomsection
\addcontentsline{toc}{part}{Formal verification}
\ifpartialcopy\section*{Formal verification}\else
  \markboth{Formal verification}{}
  \chapter*{Formal verification}\label{note:verification}
\fi
Under the classification hypothesis below, the \href{https://github.com/xuda-ye-math/Graph-Isomorphism/tree/main/Lean}{Lean~4 formalization} verifies Theorem~\ref{thm:main} in full. The \href{https://github.com/xuda-ye-math/Graph-Isomorphism/blob/main/Lean/Integration/LogSquared/Main.lean\#L30}{joint theorem} gives one deterministic bit RAM program and absolute integers $a,b\Ge0$ such that for all $n,d\Ge0$,
\begin{equation*}
              T(n,d)\Le 2^{a\lceil\log(d+2)\rceil^2}(n+2)^b.
\end{equation*}
This is \eqref{eq:main-bound} with the leading constant absorbed into the exponents. The program and both exponents are fixed before the order, the degree bound, the graphs and the ordering of the adjacency lists are chosen. The input word \eqref{eq:input-word} contains no degree bound. The same run satisfies the estimate for every admissible $d$, in particular for the largest row length $\delta$ in \eqref{eq:working-degree}.

The sole mathematical hypothesis, \href{https://github.com/xuda-ye-math/Graph-Isomorphism/blob/main/Lean/GITheory/FPT/Classification.lean\#L24}{\texttt{GI.CFSG}}, is the covering direction of the classification. Every finite simple group must be isomorphic to a cyclic group of prime order, an alternating group of degree at least five, one of the specified classical or exceptional groups of Lie type, or a group given by one of the twenty-six sporadic presentations. The list may have overlaps. The hypothesis makes no separate assertion that every presentation defines a finite simple group.

The \href{https://github.com/xuda-ye-math/Graph-Isomorphism/blob/main/Lean/Verification/GlobalAudit.lean\#L33}{expanded statement} specifies the entire output word \eqref{eq:graph-output}. Its first bit records whether the graphs are isomorphic. A positive answer supplies an isomorphism. In either case the two lists generate $\Aut(G)$ and $\Aut(H)$, respectively, and each has at most $(n+1)^2$ entries. In particular, the program must still account for every symmetry of each graph when the comparison fails.

To check the cost, a \href{https://github.com/xuda-ye-math/Graph-Isomorphism/blob/main/Lean/Isomorphism/LogSquared/Recount.lean}{second interpreter} counts transitions, data bits read or written and address bits separately. Lean proves that the two interpreters agree on the final state and the total charge. The \href{https://github.com/xuda-ye-math/Graph-Isomorphism/blob/main/Lean/Verification/GlobalAudit.lean\#L92}{audit} adds the lengths of the input and the complete output to this charge and proves the displayed bound for the same program and exponents.

\ifpartfive\else
One might expect the string algorithm in Proposition~\ref{prop:string-exponents} to enter the formal statement as a second hypothesis. For the short strings used in the proof, the \href{https://github.com/xuda-ye-math/Graph-Isomorphism/blob/main/Lean/Integration/LogSquared/StringInterface.lean}{interface} agrees by definition with that of the \href{https://github.com/mahdi-jfri/GraphIsomorphismLog2/tree/e8619b6f6d1ec3be87b79aa1de09359e856e51aa}{Lean development} of \citet{HJ26}. Its \href{https://github.com/xuda-ye-math/Graph-Isomorphism/blob/main/Lean/Integration/LogSquared/StringProvider.lean}{string theorem} supplies a program with the required specification and time bound. The cost of simulating this program enters the same account as the cost of preparing its input and reading its answer.

Chapter~\ref{ch:intersection} and the \href{https://github.com/xuda-ye-math/Graph-Isomorphism/blob/main/Lean/GITheory/Bound/LogSquared/TwoPass.lean\#L45-L64}{formal reduction} both cut at $\sqrt{s}$ and use \eqref{eq:recurse-test} to decide which calls to pursue. They obtain the linear dependence on $1+\ell$ in \eqref{eq:linear-log-order} in different ways. Here we group the terminal blocks by parent and apply the resulting degree bound once to the requests of Proposition~\ref{prop:small-order}. The \href{https://github.com/xuda-ye-math/Graph-Isomorphism/blob/main/Lean/GIReduce/Bound/LogSquared/Wide/Passes.lean\#L56-L58}{formal second pass} presents the intermediate quotient on one coordinate with trivial action on the coordinate set. Its \href{https://github.com/xuda-ye-math/Graph-Isomorphism/blob/main/Lean/GIReduce/Bound/LogSquared/Wide/Domains.lean\#L46-L59}{degree estimate} is linear in $1+\ell$ directly.

The two proofs recover the generating sets by different routes. Proposition~\ref{prop:flags} groups connected components by isomorphism type and explicitly supplies the exchanges of equal copies. The \href{https://github.com/xuda-ye-math/Graph-Isomorphism/blob/main/Lean/GITheory/Graph/Recovery/Chain.lean}{formal proof} works on each graph as a whole. For each vertex $i$ and each attainable image of $i$ under the pointwise stabilizer of the preceding vertices, it retains one representative. Given any automorphism, we can cancel its action at the first vertex with such a representative and continue in the next stabilizer. After the last vertex only the identity remains. This also recovers the exchanges of isomorphic components.

\clearpage
\phantomsection
\addcontentsline{toc}{part}{Timeline of results and revisions}
\markboth{Timeline of results and revisions}{}
\chapter*{Timeline of results and revisions}\label{note:timeline}
The dates record preprint submissions and repository updates in 2026. We first submitted our manuscript to GitHub. The dates alone do not establish when the proofs were found.

\medskip
\begingroup
\small
\renewcommand{\arraystretch}{1.13}
\noindent\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Date & Result or revision\\
\midrule
1 November &
\citet{HJ26} give deterministic bounds $n^{O(\log d)}$ at maximum degree $d\Ge2$ and $n^{O(\log n)}$ in general. We use their string algorithm in Proposition~7.2 of the \href{https://arxiv.org/pdf/2611.01399v2\#page=24}{10 November revision}.\\
\addlinespace[4pt]
14 December &
Our \href{https://github.com/xuda-ye-math/Graph-Isomorphism/blob/4bf034d7817c1aea6537b0b2294e05ed9259ddf9/Paper/main.pdf}{first manuscript} gives a deterministic classical algorithm with a witness in $2^{O(d)}n^{O(1)}$ bit operations.\\
\addlinespace[4pt]
16 December &
Our \href{https://github.com/xuda-ye-math/Graph-Isomorphism/blob/50040dcc0284fb032d7931f0fc757a7df9966eab/Paper/main.pdf}{revision} gives $d^{O(\log d)}n^{O(1)}$ and a generating set for each automorphism group in all cases.\\
\addlinespace[4pt]
22 December &
Anthropic releases Note~178 \citep{Claude178} on the two November bounds. The initial version \href{https://github.com/anthropics/crypto-notes/blob/a9d52cd52f439085d5bcb306a8c318cd258878e9/notes/000178-graph-isomorphism-n-log-n/tex/refs.tex\#L23}{cites the November preprint}, \href{https://github.com/anthropics/crypto-notes/blob/a9d52cd52f439085d5bcb306a8c318cd258878e9/notes/000178-graph-isomorphism-n-log-n/tex/context.tex\#L21}{discusses two shared ideas} and reports an independent derivation with a different recursion.\\
\addlinespace[3pt]
& \citet{ADS26} submit a bounded-error quantum decision algorithm with the same degree dependence as our 16 December bound. They report a preliminary draft dated 11 December \citep[p.~9]{ADS26}.\\
\addlinespace[4pt]
23 December &
\citet[Theorem~1.1]{HJSub26} give deterministic $n^{o(\log n)}$ time for general graphs. Their Appendix~Z uses this and our Theorem~\ref{thm:main} for the degree-sensitive decision bound in Section~\ref{sec:previous-approaches}.\\
\addlinespace[4pt]
24 December &
We complete the \href{https://xuda-ye-math.github.io/Graph-Isomorphism/verification.html}{Lean formalization} of Theorem~\ref{thm:main} under \texttt{GI.CFSG}, including the time bound, a witness on positive instances and both generating sets in either case.\\
\bottomrule
\end{tabularx}
\par\endgroup
\medskip

For decision, a deterministic classical algorithm gives a stronger guarantee than a bounded-error quantum algorithm at the same asymptotic cost. The two accounts differ considerably in scope and length. The first version of \citet{ADS26} has 46 pages, compared with 359 in our \href{https://github.com/xuda-ye-math/Graph-Isomorphism/blob/e7fc1aa5eb2e1f59f4165cc1ca47feee7c6e3ccc/Paper/main.pdf}{19 December version}. Their Section~5 suggested the simplifications in this revision, especially the search for one restriction, the projections in the affine comparison and the propagation of maps from roots.

\phantomsection
\addcontentsline{toc}{part}{Data and code availability}
\section*{Data and code availability}\label{note:availability}
The \href{https://github.com/xuda-ye-math/Graph-Isomorphism}{project repository} contains the \href{https://github.com/xuda-ye-math/Graph-Isomorphism/tree/main/Paper}{manuscript sources}, \href{https://github.com/xuda-ye-math/Graph-Isomorphism/tree/main/Pseudo-Proofs}{proof modules} and \href{https://xuda-ye-math.github.io/Graph-Isomorphism/Pseudo-Proofs/dependencies.html}{interactive reader}. The \href{https://github.com/xuda-ye-math/Graph-Isomorphism/tree/e7fc1aa5eb2e1f59f4165cc1ca47feee7c6e3ccc/Pseudo-Proofs}{19 December modules} accompany the dated manuscript above. The \href{https://xuda-ye-math.github.io/Graph-Isomorphism/verification.html}{verification page} presents the bit RAM and the theorem interfaces. The \href{https://github.com/xuda-ye-math/Graph-Isomorphism/tree/main/Lean}{Lean sources} include \href{https://github.com/xuda-ye-math/Graph-Isomorphism/blob/main/Lean/README.md\#verification}{verification instructions}, a \href{https://github.com/xuda-ye-math/Graph-Isomorphism/blob/main/Lean/External/README.md}{guide to the external libraries} and the \href{https://github.com/xuda-ye-math/Graph-Isomorphism/blob/main/Lean/GI.log}{build log}. The results require no graph dataset.
\fi

\ifpartialcopy\else
  \phantomsection
  \addcontentsline{toc}{part}{Declaration of AI use}
\fi
\section*{Declaration of AI use}
The authors used GPT-6.3~Astra to develop the algorithm and its proof, prepare this manuscript and write Lean~4 code. The authors take full responsibility for the paper.\fi
  \clearpage
  \phantomsection
  \addcontentsline{toc}{part}{References}
  \renewcommand{\bibname}{References}
  \bibliographystyle{plainnat}
  \bibliography{references}
  \ifpartialcopy\else
    % The entries are keyed to the statements and constructions, never to page numbers.
\newcommand{\IndexHeading}[2]{%
  \clearpage
  \phantomsection
  \addcontentsline{toc}{part}{#1}%
  \chapter*{#1}\label{#2}%
  \markboth{#1}{}}
\newcommand{\IndexBlock}[1]{%
  \multicolumn{3}{@{}l@{}}{\rule{0pt}{1.8em}\large\bfseries\color{Ink}#1}\tabularnewline*}
\newcommand{\Notation}[3]{\(#1\) & #2 & \pageref{#3}\tabularnewline}
\newenvironment{NotationList}{%
  \small
  \setlength{\tabcolsep}{6pt}%
  \renewcommand{\arraystretch}{1.34}%
  \begin{longtable}{@{}>{\raggedright\arraybackslash}p{112pt}>{\raggedright\arraybackslash}p{305pt}r@{}}
    \toprule
    \textbf{Notation}&\textbf{Meaning in this setting}&\textbf{Page}\\
    \midrule
    \endhead
    \bottomrule
    \endfoot
}{\end{longtable}}
\newcommand{\AlgorithmBlock}[1]{%
  \multicolumn{4}{@{}l@{}}{\rule{0pt}{1.8em}\large\bfseries\color{Ink}#1}\tabularnewline*}
\newcommand{\Procedure}[4]{%
  \hyperref[#4]{#1} & #2 & #3 & \pageref{#4}\tabularnewline}
\newenvironment{ProcedureList}{%
  \small
  \setlength{\tabcolsep}{6pt}%
  \renewcommand{\arraystretch}{1.3}%
  \begin{longtable}{@{}>{\raggedright\arraybackslash}p{103pt}>{\raggedright\arraybackslash}p{133pt}>{\raggedright\arraybackslash}p{172pt}r@{}}
    \toprule
    \textbf{Calculation}&\textbf{Input}&\textbf{Output}&\textbf{Page}\\
    \midrule
    \endhead
    \bottomrule
    \endfoot
}{\end{longtable}}
\newcommand{\SubjectLetter}[1]{%
  \par\addvspace{.65\baselineskip}%
  \noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\SubjectEntry}[2]{%
  \par\noindent\hangindent=1.3em\hangafter=1\relax
  #1\nobreak\hspace{.45em}\dotfill\hspace{.45em}\mbox{#2}\par}
\newcommand{\Topic}[2]{\SubjectEntry{#1}{\pageref{#2}}}
% Adjacent anchors can move onto the same page when a proof is shortened.
\newcommand{\NextSubjectPage}[2]{%
  \ifnum\getpagerefnumber{#1}=\getpagerefnumber{#2}\relax\else, \pageref{#2}\fi}
\newcommand{\TopicPair}[3]{\SubjectEntry{#1}{\pageref{#2}\NextSubjectPage{#2}{#3}}}
\newcommand{\TopicTriple}[4]{\SubjectEntry{#1}{\pageref{#2}\NextSubjectPage{#2}{#3}\NextSubjectPage{#3}{#4}}}
    \IndexHeading{Index of notation}{idx:notation}
Symbols are grouped by the argument in which they are used. A page number takes the reader to the definition or to a formula fixing the convention. In particular, a letter used for a dimension in a local calculation need have no relation to the order or the degree of the input graphs.

\begin{NotationList}
\IndexBlock{Graphs and bit operations}
\Notation{G,H,\sigma}{The two input graphs and a proposed vertex bijection}{eq:adjacency}
\Notation{n,d,T(n,d)}{Graph order, degree bound and worst-case bit cost}{thm:main}
\Notation{[n],r_i,s_i}{Labels starting at zero and the two neighbor lists at $i$}{sec:problems-and-witnesses}
\Notation{u(j),\lambda(i),L}{Unary word, code for a label and length-prefixed list code}{eq:unary}
\Notation{P(\sigma),S_G,S_H}{Permutation word and the two lists of generators}{eq:graph-output}
\Notation{m,q}{Lengths of the input word and the answer in the graph problem}{eq:lengths}
\Notation{\delta,D}{Measured maximum degree and working bound $\max(5,\delta)$}{eq:working-degree}
\Notation{(w,c,b)}{Local work, number of requests and maximum request length}{def:dialogue}
\Notation{q_e,\pi}{Share on an edge and path in a tree of calls}{eq:path-charge}
\IndexBlock{Actions, quotients and flags}
\Notation{x^g,H_x,H_xz}{Right action, point stabilizer and a coset of transporters}{eq:transporter}
\Notation{L/K,\pi}{Permutation presentation and its quotient map}{def:presentations-presentation}
\Notation{\CI(H)}{Internal intersection of two right cosets in $H$}{def:presentations-intersection}
\Notation{\Lambda,T_{ij}}{Index set and entry of a compatible table}{def:presentations-table}
\Notation{\widehat\Gamma_d,\Gamma_d}{All simple factors, or only nonabelian ones, embed in $S_d$}{def:presentations-composition}
\Notation{\cT(H),\eta(H),\beta(H)}{Nonabelian factors with multiplicity, log order bound and product of orders}{def:presentations-parameters}
\Notation{\eta_d}{The bound $\max(2,\lceil\log(d!)\rceil)$ on $\eta(H)$ for $H\in\Gamma_d$}{def:presentations-parameters}
\Notation{R,X_i,Y_i}{Roots, vertices seen by radius $i$ and the next layer}{eq:layer-sets}
\Notation{F_i(a),F_i}{Incidences from $a$ to the next layer and all such flags}{eq:flag-sets}
\Notation{c_i,\cS_i}{Color of a pair of flags and the full color stabilizer}{eq:flag-color}
\IndexBlock{Finite groups and the cost of a request}
\Notation{\mu(T)}{Least index of a proper subgroup of a simple group}{eq:min-index}
\Notation{\Inn(T),\Out(T)}{Inner automorphisms and the quotient by them}{sec:automorphisms-and-faithful-actions}
\Notation{\Delta(T)}{Faithful automorphism domain, using natural letters when available for $A_j$ with $j\Ge7$}{def:letters}
\Notation{c(D),a(D)}{Composition length and product of abelian factor orders}{eq:primitive-bounds}
\Notation{r_d,\mathfrak q_d}{Rounded logarithm of $d+2$ and the scale $2^{r_d^2}$ for records}{eq:cost-scales}
\Notation{\mathsf F(d),\nu}{Local exponent and power of the logarithm in the string bound}{eq:three-exponents}
\Notation{N,\mathfrak s(d,N)}{Explicit size bound and the scale for short domains}{def:cost-scales}
\Notation{(H\times Z)\wr W}{Short wreath product with specified top $W\Le S_q$}{eq:short-wreath}
\Notation{\tau(T),\tau(G),\tau_0(G)}{Simple mass, additive mass and its termwise integral version}{def:mass}
\end{NotationList}

\clearpage
\begin{NotationList}
\IndexBlock{Fields, modules and transport}
\Notation{F,p,e,U}{Explicit field, characteristic, prime-field degree and size bound including $p$ by value}{def:field-data}
\Notation{\Tr_{L/D},N_{L/D}}{Relative trace and norm for finite fields}{eq:field-trace-norm}
\Notation{\Hom_A(V,W)}{Linear maps intertwining the two module actions}{eq:intertwiners}
\Notation{J(A),A/J(A)}{Jacobson radical and semisimple quotient}{def:radical}
\Notation{G_i,\ell_i,R}{Local groups, logarithms of their orders and permutation group on positions}{eq:positions}
\Notation{K_t(S)}{Group generated by perfect subgroups of $S$ supported on at most $t$ positions}{def:positions}
\Notation{s(g),D_L}{Lifts modulo algebra units and the algebra spanned over a subgroup}{def:lift-algebra}
\Notation{\rho(g),\alpha(g,h)}{Matrix lift and scalar in the projective product law}{eq:projective}
\Notation{H_B^\circ,Y_B}{Subgroup used in a batch and its complementary image}{eq:batch-groups}
\Notation{\cE(Z)}{Endomorphisms with image contained in $Z$}{eq:subspace-encoding}
\Notation{C^\times,U,U'}{Correcting unit group and the two subspaces to compare}{def:subspace-task}
\Notation{L(t)}{Exponent used for the local cost on $t$ letters}{eq:local-choice}
\Notation{\bar g,f(g)}{Linear part and translation in an affine action}{eq:affine-target}
\Notation{M_i,A_i}{Chief factor and algebra spanned at that stage of the series}{eq:chief-algebras}
\Notation{j,h,u}{Alternating degree, module dimension and retained set size}{eq:alternating-letters}
\Notation{a_v,\omega(S)}{Rounded log order of a local group and sum of position weights}{eq:position-weight}
\IndexBlock{One restriction and the return to a faithful action}
\Notation{A^{uv}_{ij},\cT^{uv}(A)}{Arrows between two rows and simultaneous matches of the two lists}{def:four-tables}
\Notation{\cB,P,L_\alpha}{Block partition, action on blocks and local action at $\alpha$}{sec:block-bijections}
\Notation{\widetilde G,K_0,F_\alpha}{Paired cover, kernel on blocks and kernel of the two actions at $\alpha$ within $K_0$}{eq:block-kernels}
\Notation{G,K,R,P_0}{Current quotient, block kernel, denominator and common block image}{eq:current-group}
\Notation{C_D,Q_D,\cD}{Centralizer of $D$ in $K$, conjugation image and family maximizing the image order}{def:conjugation-layer}
\Notation{B_D,Y_D}{Conjugation image of $G_D$ and its faithful domain}{eq:joint-conjugation}
\Notation{U^{uv}_{DD'}}{Comparison at one minimal normal subgroup}{eq:individual}
\Notation{J_i^u,\theta_e^u}{Stabilizer of $u_i$ in $S$ and isomorphism labeling a link}{def:row-links}
\Notation{V^{uv}_{D_0D_1},\phi_D}{Root entry and map at a vertex in the component}{def:root-tables}
\Notation{U,\delta(S),W}{Independent corrections, common translations and the quotient by them}{eq:common-translations}
\Notation{M_\alpha,V_\alpha,\Pi_\alpha}{Image of $F_\alpha$, fixed space and projection onto it}{def:block-projections}
\Notation{A,C}{Cyclic subgroup and kernel of the small permutation action on one summand}{lem:cyclic-split}
\Notation{\ell,v}{Rounded log order and degree of a faithful request}{eq:small-order}
\Notation{\cP,C_\beta,R_\beta}{Parents of nonroot leaves, the children of $\beta$ and the induced group on them}{lem:faithful-cut}
\Notation{s,\mathsf{R}_{d,\mathsf F}(s)}{Faithful degree and recursive cost for a fixed $d$ and local exponent $\mathsf F$}{eq:faithful-recurrence}
\end{NotationList}

\clearpage
\begin{NotationList}
\IndexBlock{Restrictions and matrix actions}
\Notation{H,s,m}{Group of labels, number of letters and vector dimension}{def:two-units}
\Notation{A,B,\cT(x,y)}{Commuting correction algebras and the full set of successful labels}{eq:two-units}
\Notation{\delta}{Upper fraction of the letters in one normalized factor}{def:normalized}
\Notation{M,M_*,b_e}{Dimension over the initial field, its path bound and the parameter of a probe}{eq:charged-path}
\Notation{X_i,\lambda}{Normalized three-cycle lifts and the scalar in a pair relation}{eq:three-scalars}
\Notation{P_i,D_i,L_i}{Free factor, prescribed factor and field of a moving block}{eq:motion-space}
\Notation{P,Q}{Corrected maps on the two independent sides}{eq:side-pairs}
\Notation{D,E}{Algebras generated on the two sides}{eq:side-algebras}
\Notation{M_0,u}{First common algebra and the target in it}{eq:common-equation}
\Notation{M,A_M,B_M}{Algebra of a history and the images giving its kernels}{eq:history-kernels}
\Notation{p_g,r_g}{Two systems of lifts modulo the respective unit groups}{eq:normal-systems}
\IndexBlock{Common coordinates and radical layers}
\Notation{g_j,h}{Transporter to a center and label in a fixed stabilizer}{eq:center-coordinate}
\Notation{U_Q,V_{Q,g}}{Maps along a path and along its prescribed image}{eq:path-transfer}
\Notation{\cS_{z,h},\cT_{z,h}}{Source and target cosets of maps at a leaf}{eq:leaf-cosets}
\Notation{P(i),N_z,Q_z,D_z}{Center space, arrow and the two factors of its output}{def:arrow-batch}
\Notation{m,R_0,R_1}{Incoming dimension and thresholds for synchronization}{eq:sync-budget}
\Notation{J,W,I}{Radical of $M$, quotient $M/J$ and the current layer $J^i/J^{i+1}$}{def:radical-layer}
\Notation{\Gamma,\cR,C}{Lifts passing the old congruence, pairs agreeing there and their common residue algebra}{eq:layer-residue}
\Notation{U_i,\pi}{Layer algebra with two embeddings and the common retraction}{lem:two-embeddings}
\Notation{T_g}{Linear action on the layer algebra}{eq:layer-map}
\Notation{\Gamma_0,C_0}{Current subgroup of lifts and its coefficient algebra}{def:current-subgroup}
\Notation{U_i,U'_i,c}{Two ordered lists of subspaces and one unit for the entire comparison}{eq:list-unit}
\end{NotationList}

\clearpage
\begin{NotationList}
\IndexBlock{The degree bound and the two coordinate calculations}
\Notation{Y(T)}{Compact domain for the full automorphism group of $T$}{lem:compact-action}
\Notation{a,u}{Permutation source degree and original dimension over the prime field}{def:ordinary-kernel}
\Notation{m}{Dimension of a homogeneous leaf}{lem:fourth-coordinates}
\Notation{\pi_\alpha,D_{\alpha,g}}{Coordinate of a fourth power and its genuine transition map}{eq:genuine-transitions}
\Notation{P_\alpha}{Formal group at a coordinate}{def:formal-group}
\Notation{A_\alpha}{Image of the stabilizer of $\alpha$ in the formal group}{prop:mixed-coordinate}
\Notation{\rho_*,u}{Cutoff for retained letters and local degree bound}{eq:slot-cutoff}
\Notation{P_\alpha^0,A_\alpha^0}{First restriction of the formal group and corresponding actual subgroup}{prop:mixed-coordinate}
\Notation{\Sigma}{Sum of log minimum indices of the original simple slots}{eq:original-price}
\Notation{P_\alpha^1,A_\alpha^1}{Restriction for a refined coordinate and its actual subgroup}{eq:actual-cover}
\Notation{\theta,\widetilde A_\alpha}{Covering map and full inverse image of the actual subgroup}{eq:actual-cover}
\IndexBlock{Movement and comparisons on linear positions}
\Notation{W,\lambda_k,\mathfrak r}{Total weight, rounded logarithm of $k+2$ and an upper bound for each width and $\lambda_k$}{eq:linear-weight}
\Notation{\rk_{\mathrm{ss}}(J)}{Maximum number of nonabelian simple factors in a direct product quotient}{def:ss-rank}
\Notation{\operatorname{mov}_X(Y)}{Dimension of the difference space plus codimension of the fixed space}{eq:movement}
\Notation{K^{\mathrm{lin}}_{\mathfrak r}(S)}{Join of perfect subgroups of small movement}{eq:linear-join}
\Notation{\xi,S[\xi],L_\xi(S)}{A frame, the group supported on its two spans and its pointwise stabilizer}{eq:frame-action}
\Notation{g_H(Y),g_L(Y),a_L(Y)}{Heavy movement, induced light movement and size of the light support}{def:induced-movement}
\Notation{P,G_i,H}{Solvable factor, listed groups and actual label group at named positions}{eq:named-product}
\Notation{xC}{Cyclic space generated by $x$ under the correcting algebra}{eq:named-task}
\Notation{u(B),b(B)}{Sums on a batch from group orders and maximum element orders}{eq:batch-log-sizes}
\Notation{K_B,D_B,D_B^0}{Kernels on the complement and the batch, and the subgroup commuting with the lifts of $K_B$}{eq:literal-kernel}
\Notation{g_{\mathrm{act}}(Y)}{Movement on the active factors}{def:movement-gap}
\Notation{\Psi}{Weight of a node in the frame tree}{eq:frame-weight}
\Notation{B_\star}{Log order threshold for small simple sections}{eq:small-threshold}
\Notation{\psi_i,\eta_i}{Representations for inherited width and quadratic weight}{eq:two-representations}
\Notation{W_a,U,z}{Total inherited width, quadratic weight and log kernel sum}{eq:inherited-width}
\end{NotationList}

\clearpage
\begin{NotationList}
\IndexBlock{Rational coordinates and moving positions}
\Notation{A,G,T,J}{Natural space, covering group, simple quotient and group of induced automorphisms}{def:rational-lines}
\Notation{X,E,K}{Slot space, coefficient field and its algebraic closure}{def:rational-lines}
\Notation{\ell,p,q,Q}{Defining and coefficient characteristics, field parameter and matrix field size}{def:rational-lines}
\Notation{Z,G_\alpha}{Dual tensor power and stabilizer of a tuple of natural vectors}{eq:rational-span}
\Notation{\cQ,B}{Quadratic form and its polar form on the natural space}{eq:orthogonal-map}
\Notation{U_e(w),H(V)}{Elementary isometry and group generated by these isometries}{eq:orthogonal-map}
\Notation{F(v),L(v)}{Commutator of lifts and additive lift after the quadratic correction}{eq:quadratic-correction}
\Notation{\cH,\cL,u,\lambda_u}{Heavy and light positions, fixed size bound and weight cutoff}{eq:weight-split}
\Notation{t,K}{Light support cutoff and join of the eligible subgroups}{eq:two-movements}
\Notation{L_\xi}{Subgroup fixing the heavy frame and acting trivially on every light position of the batch}{def:moving-marks}
\Notation{u_\star,\lambda_\star}{Size bound and cutoff for a refined coordinate}{eq:scalar-cutoff}
\Notation{\chi,\lambda}{Character and required multiplier at a fixed label}{eq:first-scalar}

\IndexBlock{Tableaux and the retained set}
\Notation{\lambda,\{t\},C_t}{Partition, tabloid and column group of a tableau}{def:tabloid}
\Notation{\kappa_t,e_t,S^\lambda}{Column alternation, polytabloid and Specht module}{eq:polytabloid}
\Notation{D^\lambda}{Specht module modulo the radical of the restricted form}{eq:tabloid-quotient}
\Notation{r,\nu}{Number of boxes below the first row and their partition}{lem:row-pairings}
\end{NotationList}
    \IndexHeading{Index of algorithms}{idx:algorithms}
A transporter or intersection can be empty. In a nonempty answer the group in a coset is given by generators. A restriction keeps every solution, but some of the labels it keeps may still fail. Each link leads to the construction or to the statement specifying its hypotheses.

\begin{ProcedureList}
\AlgorithmBlock{Graph isomorphism}
\Procedure{Graph isomorphism}{Two graphs on $n$ vertices}{Both automorphism groups and a map if one exists}{proof:main}
\Procedure{Component matching}{The components of both graphs}{Types, multiplicities and maps from representatives}{prop:flags}
\Procedure{Rooted trial}{Two components with roots}{A rooted map or failure, and a root stabilizer on equal copies}{lem:root-trial}
\Procedure{Equal components}{Maps from one representative and generators on it}{Generators on the whole union of copies of this type}{lem:equal-copies}

\Procedure{One more radius}{Current rooted group and next layer}{The full group on the enlarged neighborhood}{lem:flag-extension}
\Procedure{Flag colors}{Action on flags and pair colors}{A table for the color stabilizer}{lem:flag-table}
\AlgorithmBlock{Permutation presentations}
\Procedure{Sifting}{Generators on a finite domain}{Order, membership programs and compressed generators}{lem:presentations-sift}
\Procedure{Lifting}{Images of generators and a subgroup of the image}{Kernel, lifts and the full preimage of the subgroup}{lem:presentations-maps}
\Procedure{String recovery}{Two strings, a group and a decision procedure}{All matches on the original presentation}{lem:string-recovery}
\Procedure{Agreement}{Two cosets with maps into one group}{Pairs agreeing in the image, by intersection}{lem:presentations-agreement}
\Procedure{Quotient calculations}{A permutation cover and a denominator}{Normal series, radical and specified local subgroups}{prop:quotient-algorithms}
\Procedure{Simple letters}{A nonabelian simple section and automorphisms}{A faithful domain and the induced permutations}{prop:effective-letters}
\Procedure{One wreath product}{A table on $q$ positions and an optional listed row image}{One intersection with the chosen top group}{prop:one-wreath}
\AlgorithmBlock{Finite fields and modules}
\Procedure{Factorization}{A polynomial over a finite field}{Irreducible factors with multiplicities}{lem:field-factors}
\Procedure{Field extension}{A field and a positive degree}{Multiplication data for an extension of that degree}{lem:field-extension}
\Procedure{Norm inversion}{A field extension and a nonzero base element}{An element with the given norm}{lem:norm-preimage}
\Procedure{Radical}{A finite algebra in a basis}{A basis of its Jacobson radical}{lem:radical}
\Procedure{Decomposition}{An algebra and a module}{Matrix blocks, module factors and indecomposable summands}{prop:module-factors}
\Procedure{Intertwining}{Two modules over one algebra}{An isomorphism and its inverse, or failure}{prop:module-isomorphism}
\end{ProcedureList}

\clearpage
\begin{ProcedureList}
\AlgorithmBlock{Tables and positions}
\Procedure{Label transport}{Two labels on one domain}{All maps carrying the first label to the second}{lem:label-transport}
\Procedure{Cluster splitting}{Listed local maps or natural letters}{Smaller label problems and their coset assembly}{prop:sparse-labels}
\Procedure{Refining cosets}{A listed simple group and a subgroup outside the natural alternating case}{A chain with bounded branching and controlled length}{thm:coset-chain}
\Procedure{Listed factors}{A nonabelian merge on listed simple groups}{A solution by merging along the coset chain}{lem:listed-merge}
\Procedure{Table reduction}{A compatible table in an explicit action}{Its solutions via short wreath requests}{prop:short-tables}
\Procedure{Solvable transport}{A solvable permutation group and action data}{A subspace or affine vector transporter}{prop:solvable-transport}
\Procedure{One correcting unit}{An algebra and two subspaces in a tensor product}{A unit mapping one subspace to the other, or failure}{prop:unit-test}
\Procedure{Batch recovery}{Relaxed entries for the batches}{The exact mixed transporter}{prop:exact-batches}
\Procedure{Local positions}{A mixed problem with only local positions}{The transporter without external requests}{prop:local-transport}
\Procedure{Elementary search}{A subspace problem on $t$ letters}{The label coset and a unit on success, by at most $t!$ trials}{prop:elementary-span}
\AlgorithmBlock{Vector transport}
\Procedure{Translation kernel}{A simple module and a kernel of linear action}{Translations available at fixed linear part}{lem:translation-kernel}
\Procedure{Chief coordinates}{A homogeneous step with a nonabelian factor}{Tensor positions for the simple copies}{prop:simple-slots}
\Procedure{Retained letters}{An absolutely simple projective alternating action}{A set size and a dual line invariant off the set}{prop:alternating-line}
\Procedure{Second construction}{An absolutely simple projective alternating action}{A dual line with the partition bound on the retained set}{prop:second-line}
\Procedure{Mixed coordinates}{A fourth-power coordinate at a homogeneous leaf}{A subgroup and a mixed action for its comparison}{prop:mixed-coordinate}
\Procedure{Inner batches}{A weighted mixed problem}{All matches by recursion on positions}{prop:mixed-time}
\Procedure{Homogeneous leaf}{Two vectors in a linear leaf}{The transporter with at most one compatible table}{prop:homogeneous-leaf}
\Procedure{Cocycle test}{A cocycle on generators}{A fixed point or failure}{lem:cocycle-tests}
\Procedure{Component actions}{A nonprincipal action in the minimal normal case}{Summands and the induced affine problems}{prop:affine-components}
\Procedure{Relative transport}{An affine action with a permutation source and two vectors}{The coset of matches via short requests}{prop:relative-affine}
\end{ProcedureList}

\clearpage
\begin{ProcedureList}
\AlgorithmBlock{A restriction for the comparison of two lists}
\Procedure{Row corrections}{Four tables and a normal subgroup fixing the rows}{Projected tables and, on success, cosets of individual corrections}{lem:arrow-images}
\Procedure{Block bijections}{Two cosets and a partition into blocks}{A paired cover and a comparison on the blocks, or failure}{lem:block-pair}
\Procedure{Restart}{A procedure that finds a restriction for each cover}{The full coset intersection on the original points}{prop:block-restart}
\Procedure{Individual test}{One pair of minimal normal subgroups}{A table entry for the conjugation action}{lem:individual-tables}
\Procedure{Root comparison}{Two roots in the graph of links}{All labels allowing an extension of the root map}{lem:root-tables}
\Procedure{Propagation}{A candidate label and an admissible root correction}{Unique corrections on the component}{lem:root-propagation}
\Procedure{Nonabelian layer}{A nontrivial block kernel with trivial solvable radical}{A restriction by at most one descent in the quotient}{prop:nonabelian-step}
\Procedure{Common translation}{Independent row corrections in an elementary abelian layer}{One affine comparison modulo common translations}{lem:common-translations}
\Procedure{Block projections}{A simple module with a residual cocycle}{Separating projections with vanishing local translations}{lem:separate}
\Procedure{Abelian layer}{A block kernel with nontrivial solvable radical}{A restriction using relative affine transport and at most one descent}{prop:abelian-step}
\AlgorithmBlock{Local images and the faithful recursion}
\Procedure{Localization}{An intersection and any invariant partition}{A reduction to short requests over the block and local groups}{prop:localization}
\Procedure{Product kernel}{A pair coset agreeing modulo a listed or cyclic product}{All equal pairs by binary string tests}{lem:kernel-fibers}
\Procedure{Irreducible image}{A short wreath request over a faithful irreducible group}{Faithful requests of degree quadratic in the dimension up to short factors}{lem:direct-linear}
\Procedure{Small log order}{An intersection in a permutation quotient}{Faithful requests satisfying \eqref{eq:small-order}}{prop:small-order}
\Procedure{Orbit cut}{A faithful action on $s$ points}{Terminal blocks grouped by parent}{lem:faithful-cut}
\Procedure{Second localization}{A faithful request of degree $s>d$}{Faithful requests satisfying \eqref{eq:candidate-degree}}{lem:candidates}
\Procedure{Linear degree bound}{An intersection in a quotient of log order at most $\ell$}{Requests of degree linear in $1+\ell$ up to short factors}{eq:linear-log-order}
\Procedure{Faithful recursion}{Two cosets on a compressed faithful domain}{Their intersection}{prop:faithful}
\Procedure{Quotient recursion}{Cosets or a table on a permutation quotient}{The answer lifted to the given presentation}{prop:all-quotients}
\Procedure{Graph transfer}{Ordinary transport with local exponent $\mathsf F$}{A graph algorithm with both groups and the degree bound}{thm:transfer}
\end{ProcedureList}

\clearpage
\begin{ProcedureList}
\AlgorithmBlock{Restrictions on the permutation labels}
\Procedure{Specified label}{Two vectors, two algebras and a lifted label}{Two correcting units or failure}{lem:specified-two}
\Procedure{Normalization}{A subgroup on $s$ letters, initially or after a cut}{A normalized subgroup and coset representatives}{prop:normalization}
\Procedure{Orbit detection}{A permutation domain}{An action whose orbit partitions distinguish all subgroups}{prop:detect-orbits}
\Procedure{Prescribed scalars}{Lifts and scalar queries on the kernel}{A representation realizing the scalar character}{prop:prescribed-character}
\Procedure{Block motion}{Semilinear maps on moving blocks}{A linear encoding with a correcting algebra}{prop:motion}
\Procedure{First split}{A normalized two-unit problem}{A restriction or a history in smaller dimension}{prop:strict-split}
\Procedure{Fixed rectangle}{Two lift systems on a fixed pair of blocks}{A two-unit problem on the rectangle}{prop:fixed-rectangle}
\Procedure{Prescribed map}{The comparison on one basis of a space}{A restriction, full success or a smaller algebra of corrections}{prop:proper-relaxation}
\AlgorithmBlock{Common coordinates and lifting}
\Procedure{Moving centers}{Pairs of maps at moving centers}{A restriction or a full relaxation}{prop:moving-centers}
\Procedure{Path comparison}{Maps on edges of matrix components}{A direct answer, a restriction or a necessary table}{prop:path-comparison}
\Procedure{Subfield reduction}{Map cosets at the leaves}{A restriction, a relaxation or simultaneous constraints}{prop:subfield-reduction}
\Procedure{Synchronization}{Constraints with shared scalar choices}{A restriction or a full relaxation retaining the scalars}{prop:synchronization}
\Procedure{Semisimple comparison}{Two systems on matrix components}{A restriction on labels or on a side}{prop:semisimple-comparison}
\Procedure{Radical step}{Full success modulo $J^i$}{Success modulo $J^{i+1}$, an algebra cut or a label restriction}{prop:lift-layer}
\Procedure{Exact recovery}{A procedure for necessary restrictions}{An exact transporter from the surviving translates}{lem:restriction-exact}
\AlgorithmBlock{Single-exponential algorithms}
\Procedure{Two units}{Two vectors and commuting correction algebras}{The label coset and two units for a representative on success}{thm:two-units}
\Procedure{One subspace}{Two subspaces and a correcting algebra}{The same output as elementary search in single-exponential time}{prop:sharp-span}
\Procedure{Common unit}{Two ordered lists of subspaces}{Labels admitting one common unit and a unit on success}{thm:common-unit}
\end{ProcedureList}

\clearpage
\begin{ProcedureList}
\AlgorithmBlock{Passage to smaller representations}
\Procedure{Compact action}{A presented nonabelian simple section}{A small faithful action of its automorphism group}{lem:compact-action}
\Procedure{Invariant subspace}{Endomorphisms given by matrices}{A minimal nonzero common invariant subspace}{cor:matrix-list}
\Procedure{Conjugate displacements}{A nonprincipal cocycle in the minimal normal case}{A table on displacements of three-cycles}{lem:displacement-table}
\Procedure{Linear model}{A listed simple group outside the natural alternating family}{A classical cover or a bound in terms of the minimum index}{prop:linear-model}
\Procedure{Frames}{A subgroup on named linear positions}{The join generated by perfect groups of small movement}{lem:frame-generation}
\Procedure{Moving positions}{An action fixing heavy names and permuting light positions}{Generators of the join of all eligible groups}{lem:moving-join}
\Procedure{Solvable subgroup}{A subgroup on linear positions}{The join and a solvable subgroup with bounded joint index}{prop:linear-index}
\AlgorithmBlock{Cyclic spaces on named positions}
\Procedure{Prescribed label}{A cyclic comparison and a fixed group element}{A correcting unit or failure}{lem:named-operations}
\Procedure{Stacking a basis}{Two subspaces of the same rank}{One cyclic comparison on a direct sum}{lem:named-stack}
\Procedure{Irreducible sections}{A cyclic comparison}{Subspace comparisons of bounded total charge}{prop:prime-dimension}
\Procedure{Central kernel}{A change of group through a central section}{New cyclic comparisons with a dimension bound}{prop:kernel-dimension}
\Procedure{Batch rows}{An aligned comparison and a set of marked positions}{Comparisons for row algebras and the sum of squared dimensions}{prop:row-squares}
\Procedure{Frame tree}{A cyclic comparison on active and passive factors}{Residual comparisons and their total weight bound}{prop:frame-tree}
\Procedure{Small sections}{A comparison with bounded simple sections}{The full transporter after a bounded number of changes}{prop:small-terminal}
\Procedure{Two representations}{A residual comparison with the movement gap}{A new product with smaller quadratic weight}{prop:two-change}
\Procedure{Named positions}{A projective action of the actual label group}{The transporter and a correcting unit on success}{thm:named}
\Procedure{Named subspaces}{Two subspaces under the same field hypotheses}{The full subspace transporter}{cor:named-subspace}
\end{ProcedureList}

\clearpage
\begin{ProcedureList}
\AlgorithmBlock{Rational families in different characteristics}
\Procedure{Descent}{A power admitting a permutation embedding}{A family of rational dual lines from fixed spaces}{lem:dual-descent}
\Procedure{Special linear}{A large model and a projective action}{A spanning orbit in the dual}{prop:rational-linear}
\Procedure{Unitary and symplectic}{A large model and a projective action}{Rational lines spanning the dual square or fourth power}{prop:rational-symplectic}
\Procedure{Orthogonal lift}{A projective action and an additive subgroup}{An equivariant additive lift}{lem:orthogonal-lift}
\Procedure{Orthogonal orbit}{A large orthogonal model}{A spanning orbit of rational dual lines}{prop:rational-orthogonal}
\Procedure{Refined coordinates}{The slots of a homogeneous leaf}{Surjections, labels and genuine transitions}{lem:rational-refinement}
\AlgorithmBlock{Comparisons on moving positions}
\Procedure{Light positions}{A comparison with light positions only}{All solutions with the given coefficient algebra}{lem:light-only}
\Procedure{Heavy positions}{A batch containing the named heavy positions and a light subset}{The span coset in the full batch group}{lem:heavy-spans}
\Procedure{Marked rows}{A branch and its span coset}{The relaxed entry with subgroup relations restored}{lem:marked-rows}
\Procedure{Scalar comparison}{Two lines and a group on the positions}{The full line transporter}{thm:scalar}
\Procedure{Coordinate cover}{A refined coordinate at a fixed label}{A covering group and the full preimage of the restricted action}{prop:coordinate-cover}
\Procedure{Coordinate entry}{An ordered pair of labels and two coordinate vectors}{Exact transports with the first scalar restored}{prop:exact-coordinate}
\Procedure{Ordinary transport}{A simple module with a permutation source}{All vector matches after the second scalar test}{thm:sharp-ordinary}
\Procedure{Explicit actions}{Cosets in a quotient, a compatible table or two strings}{All solutions on the given cover}{cor:explicit-transport}
\AlgorithmBlock{Three algorithms for the output in \eqref{eq:graph-output}}
\Procedure{First bound}{The graph words}{Both groups and a possible map by local enumeration}{proof:first-fpt}
\Procedure{Second bound}{The graph words}{The same output by subspace restriction}{proof:linear}
\Procedure{Final bound}{The graph words}{The same output by refined coordinate comparisons}{proof:main}
\end{ProcedureList}
    \IndexHeading{Subject index}{idx:subject}
\begingroup
\small
\setlength{\columnsep}{24pt}
\begin{multicols}{2}
\raggedcolumns
\SubjectLetter{A}
\TopicPair{Abelian factors, product of orders}{lem:primitive-bounds}{sec:finite-simple-groups-and-primitive-actions}
\TopicPair{Abelian layer}{def:row-translations}{prop:abelian-step}
\TopicPair{Absolute polynomial exponent}{sec:xp-and-fpt}{thm:transfer}
\Topic{Active chief factor}{def:active-chief}
\Topic{Active set of a label}{def:label-state}
\Topic{Adaptive reduction}{def:dialogue}
\Topic{Additive lift, orthogonal group}{lem:orthogonal-lift}
\Topic{Additive mass}{def:mass}
\TopicPair{Affine action}{def:solvable-data}{eq:affine-target}
\TopicPair{Affine vector transport}{prop:solvable-transport}{prop:relative-affine}
\Topic{Agreement of images}{lem:presentations-agreement}
\TopicPair{Algebra, common}{eq:common-equation}{lem:history-cut}
\TopicPair{Algebra, radical}{def:radical}{def:radical-layer}
\TopicPair{Algebra, semisimple quotient}{lem:semisimple}{prop:module-factors}
\Topic{Algebra, units on a subspace}{prop:unit-test}
\Topic{Alternating group, automorphisms}{lem:outer}
\TopicPair{Alternating group, dual line}{prop:alternating-line}{prop:second-line}
\TopicPair{Alternating group, projective lifts}{lem:alternating-scalars}{lem:seven-lifts}
\Topic{Alternating group, quotient maps}{lem:alternating-coordinates}
\Topic{Alternating series, large}{def:alternating-series}
\Topic{Arrow batch}{def:arrow-batch}
\TopicPair{Arrows between rows}{def:four-tables}{lem:arrow-symbols}
\TopicPair{Automorphism groups of graphs}{eq:all-graph-maps}{prop:flags}
\Topic{Automorphisms of equal components}{lem:equal-copies}
\Topic{Automorphisms, outer}{lem:outer}

\SubjectLetter{B}
\TopicPair{Base of a permutation group}{lem:double-base}{lem:bottom-color}
\Topic{Batch, named positions}{def:named-batch}
\TopicPair{Batch, positions}{def:batches}{lem:inner-batch}
\Topic{Batch, relaxed entry}{def:relaxed-entry}
\Topic{Bijections between blocks}{lem:block-pair}
\Topic{Bipartite table}{lem:bipartite}
\TopicPair{Bit cost}{def:bit-model}{prop:algebra-cost}
\TopicPair{Block kernels}{def:block-cover}{def:block-projections}
\Topic{Block motion}{def:block-motion}
\TopicPair{Block projections}{def:block-projections}{lem:separate}
\TopicPair{Blocks of imprimitivity}{lem:presentations-blocks}{lem:faithful-cut}
\TopicPair{Bounded maximum degree}{thm:main}{cor:window}
\Topic{Budget for synchronization}{def:sync-budget}

\SubjectLetter{C}
\TopicPair{Centers, moving}{def:moving-centers}{prop:moving-centers}
\TopicPair{Central kernel}{eq:central-kernel}{prop:kernel-dimension}
\Topic{Character space, rational}{eq:rational-weight}
\TopicPair{Characteristic of a field}{def:field-data}{prop:algebra-cost}
\Topic{Chief factor, active}{def:active-chief}
\TopicPair{Chief series}{def:chief}{def:chief-algebras}
\Topic{Chief series, agreement of pairs}{def:chief-pair}
\Topic{Classical groups, linear cover}{lem:classical-row}
\TopicPair{Classification of simple groups}{prop:cfsg}{sec:finite-simple-groups-and-primitive-actions}
\TopicPair{Cluster of letters}{sec:sparse-labels}{prop:sparse-labels}
\TopicPair{Cocycle, nonprincipal}{lem:nonprincipal-minimal}{prop:affine-components}
\TopicPair{Cocycle, principal}{def:principal}{lem:cocycle-tests}
\TopicPair{Cocycle, target equation}{eq:affine-target}{eq:failed-cocycle}
\TopicPair{Color stabilizer}{eq:flag-color}{lem:flag-service}
\Topic{Column group}{def:tabloid}
\TopicPair{Common algebra}{eq:common-equation}{def:history}
\Topic{Common neighbor}{fig:common-neighbor}
\Topic{Common translation}{lem:common-translations}
\Topic{Common unit for a list}{thm:common-unit}
\Topic{Commutator characters}{eq:elementary-square}
\TopicPair{Commuting corrections}{def:two-units}{thm:two-units}
\TopicPair{Compact domain}{lem:compact-action}{eq:direct-letters}
\TopicTriple{Compatible table}{def:presentations-table}{prop:short-tables}{prop:all-quotients}
\Topic{Component matching in graphs}{prop:flags}
\Topic{Component of linked factors}{def:root-tables}
\TopicPair{Composition factors}{def:presentations-composition}{def:presentations-parameters}
\Topic{Composition length}{lem:primitive-bounds}
\Topic{Compression of generators}{lem:presentations-sift}
\Topic{Congruence, first}{lem:first-congruence}
\TopicPair{Conjugation image}{def:conjugation-layer}{lem:joint-conjugation}
\TopicPair{Coordinate cover}{prop:coordinate-cover}{prop:exact-coordinate}
\Topic{Coordinate projections}{def:permitted-projections}
\Topic{Corrections on one row}{eq:row-repairs}
\TopicPair{Coset chain}{def:refinement}{thm:coset-chain}
\TopicTriple{Coset intersection}{def:presentations-intersection}{prop:all-quotients}{cor:explicit-transport}
\Topic{Cross comparison}{def:four-tables}
\TopicPair{Cubic logarithm}{eq:short-absorption}{sec:further-questions}
\Topic{Cut in the forest}{def:normalized}
\Topic{Cyclic kernel, successive powers}{lem:kernel-fibers}
\TopicPair{Cyclic space}{def:named-comparison}{prop:prime-dimension}

\SubjectLetter{D}
\Topic{Degree of a faithful request}{def:faithful-request}
\TopicPair{Degree parameter}{sec:main-statement}{eq:working-degree}
\TopicPair{Degrees, three bounds}{tab:stages}{sec:further-questions}
\TopicPair{Denominator of a quotient}{def:presentations-presentation}{prop:all-quotients}
\TopicPair{Diagonal subgroup}{prop:diagonals}{eq:local-diagonal}
\Topic{Disjoint copies of an action}{fig:square-actions}
\TopicPair{Displacements}{eq:displacement}{lem:displacement-table}
\Topic{Doubly transitive group}{lem:double-base}
\TopicPair{Dual line}{prop:alternating-line}{prop:second-line}
\Topic{Dual module, permutation embedding}{lem:dual-descent}

\SubjectLetter{E}
\Topic{Elementary layers in a centralizer}{eq:elementary-square}
\Topic{Eligible subgroup}{def:induced-movement}
\TopicPair{Encoding of graphs and replies}{eq:input-word}{eq:graph-output}
\Topic{Endomorphisms, image in a subspace}{eq:subspace-encoding}
\Topic{Extension of a rooted group}{lem:flag-extension}
\TopicPair{External algorithms}{prop:quotient-algorithms}{sec:permutation-group-algorithms}

\SubjectLetter{F}
\TopicPair{Faithful action, smaller degree}{lem:faithful-cut}{prop:faithful}
\TopicPair{Faithful image, linear case}{lem:cyclic-split}{lem:direct-linear}
\Topic{Fibers, recovery from lifts}{lem:restore-fibers}
\Topic{Field, extension and norm}{lem:field-extension}
\Topic{Field, prime subfield cost}{def:field-data}
\TopicPair{Finite simple groups}{sec:the-classification-theorem}{sec:finite-simple-groups-and-primitive-actions}
\Topic{Fixed point of an affine action}{def:principal}
\Topic{Fixed rectangle}{prop:fixed-rectangle}
\TopicTriple{Fixed-parameter tractability}{sec:xp-and-fpt}{proof:first-fpt}{proof:main}
\TopicTriple{Flags}{eq:flag-sets}{fig:eight-flags}{lem:flag-service}
\TopicPair{Forest, persistent}{sec:a-persistent-forest}{prop:normalization}
\Topic{Formal group of coordinates}{def:formal-group}
\Topic{Formal verification}{note:verification}
\Topic{Four transporter tables}{def:four-tables}
\TopicPair{Fourth tensor power}{lem:fourth-coordinates}{thm:sharp-ordinary}
\Topic{Frame tree}{prop:frame-tree}
\TopicPair{Frames}{def:frames}{lem:frame-generation}
\Topic{Frobenius map}{lem:field-factors}

\SubjectLetter{G}
\TopicPair{Generating pair of a simple group}{lem:outer}{sec:finite-simple-groups-and-primitive-actions}
\TopicPair{Generators of graph symmetries}{eq:root-cosets}{eq:petersen-output}
\Topic{Generators, compression}{lem:presentations-sift}
\TopicTriple{Graph isomorphism}{thm:main}{prop:graph-transfer}{proof:main}
\TopicPair{Group order, small logarithm}{prop:small-order}{eq:linear-log-order}

\SubjectLetter{H}
\TopicPair{Heavy positions}{eq:weight-split}{eq:heavy-batches}
\Topic{History, spanning}{prop:spanning-history}
\Topic{Homogeneous corrections at the root}{prop:nonabelian-step}
\Topic{Homomorphism, image and kernel}{lem:presentations-maps}

\SubjectLetter{I}
\Topic{Ideal cut}{lem:ideal-cut}
\Topic{Images of the root}{eq:root-cosets}
\Topic{Independent projections}{def:independent-sides}
\Topic{Individual test on a factor}{def:individual}
\TopicPair{Inherited width}{def:two-representations}{lem:inherited-split}
\TopicPair{Intertwiners}{eq:intertwiners}{prop:module-isomorphism}
\Topic{Isotropic lines}{lem:isotropic-lines}

\SubjectLetter{J}
\TopicPair{Jacobson radical}{def:radical}{lem:radical}
\TopicPair{Joint image}{eq:joint-conjugation}{eq:affine-joint}
\Topic{Joint movement}{prop:joint-movement}

\SubjectLetter{K}
\Topic{Kernel of a paired cover}{def:block-cover}
\Topic{Kernel, products}{lem:kernel-fibers}
\Topic{Kernel, translations}{lem:translation-kernel}
\Topic{Kernels of a history}{lem:history-kernels}

\SubjectLetter{L}
\Topic{Label, restricted injections}{def:label-state}
\Topic{Label, two-unit problem}{def:two-units}
\Topic{Leaf cosets}{def:leaf-cosets}
\Topic{Lean, classification hypothesis}{note:verification}
\Topic{Lift algebra}{def:lift-algebra}
\TopicPair{Light positions}{eq:weight-split}{lem:light-only}
\TopicPair{Light support}{eq:two-movements}{lem:light-charge}
\Topic{Line orbit, orthogonal groups}{prop:rational-orthogonal}
\TopicPair{Linear positions}{def:linear-positions}{thm:named}
\TopicPair{Links between factors}{def:row-links}{lem:link-criterion}
\Topic{Listed factors, merging}{lem:listed-merge}
\TopicPair{Local groups}{tab:local-groups}{lem:candidates}
\TopicPair{Local position}{def:positions}{prop:local-transport}
\Topic{Logarithmic degree window}{cor:window}

\SubjectLetter{M}
\TopicPair{Marked rows}{def:moving-marks}{lem:marked-rows}
\TopicPair{Mass, group}{def:mass}{prop:mass}
\TopicPair{Matrix blocks}{prop:module-factors}{def:edge-data}
\Topic{Matrix lists}{cor:matrix-list}
\Topic{Maximum degree}{sec:main-statement}
\TopicPair{Minimal normal subgroup}{lem:chief-shape}{lem:nonprincipal-minimal}
\TopicPair{Minimum permutation degree}{eq:min-index}{eq:retained-index}
\TopicPair{Mixed transport}{def:mixed-transport}{prop:mixed-time}
\Topic{Module, decomposition}{prop:module-factors}
\Topic{Module, isomorphism}{prop:module-isomorphism}
\Topic{Module, simple}{def:modules}
\TopicTriple{Movement}{def:movement}{def:induced-movement}{prop:linear-index}
\Topic{Movement gap}{def:movement-gap}
\Topic{Multiple uses of a map}{fig:shared-endpoint}

\SubjectLetter{N}
\TopicPair{Named positions}{def:linear-positions}{thm:named}
\TopicPair{Named subspaces}{lem:named-stack}{cor:named-subspace}
\Topic{Neighborhood, rooted}{sec:rooted-neighborhoods}
\TopicPair{Nonabelian layer}{def:conjugation-layer}{prop:nonabelian-step}
\Topic{Norm preimage}{lem:norm-preimage}
\TopicPair{Normalization after cuts}{def:normalized}{prop:normalization}

\SubjectLetter{O}
\Topic{Orbit cut}{lem:faithful-cut}
\Topic{Orbit partition, detecting set}{prop:detect-orbits}
\TopicTriple{Ordinary transport}{def:ordinary-kernel}{prop:ordinary}{thm:sharp-ordinary}
\Topic{Oriented color}{def:oriented-color}
\Topic{Orthogonal groups, elementary maps}{eq:orthogonal-map}
\TopicPair{Outer automorphism group}{lem:outer}{sec:finite-simple-groups-and-primitive-actions}

\SubjectLetter{P}
\Topic{Padding}{lem:padding}
\TopicPair{Paired coset}{eq:paired-coset}{def:chief-pair}
\TopicPair{Paired cover}{def:block-cover}{prop:block-restart}
\Topic{Parallel links}{fig:linked-cycle}
\Topic{Partition, $p$-regular}{def:tabloid}
\TopicPair{Paths of matrix components}{def:edge-data}{prop:path-comparison}
\Topic{Perfect subgroup, support}{def:positions}
\TopicPair{Permutation embedding}{lem:permutation-power}{lem:induced-embedding}
\TopicPair{Permutation group algorithms}{lem:presentations-sift}{sec:permutation-group-algorithms}
\TopicPair{Permutation presentation}{def:presentations-presentation}{prop:quotient-algorithms}
\TopicTriple{Permutation source}{def:permutation-source}{lem:moving-source}{lem:paired-source}
\TopicPair{Petersen graph}{fig:petersen}{ex:petersen-output}
\Topic{Pointwise stabilizer}{lem:presentations-sift}
\Topic{Polynomial range}{cor:window}
\Topic{Polynomial time, unrestricted problem}{sec:further-questions}
\Topic{Polytabloid}{eq:polytabloid}
\Topic{Prescribed map}{prop:proper-relaxation}
\TopicPair{Prescribed scalars}{def:scalar-query}{prop:prescribed-character}
\TopicPair{Primitive permutation group}{lem:primitive-order}{sec:finite-simple-groups-and-primitive-actions}
\TopicPair{Projected tables}{lem:arrow-images}{lem:individual-tables}
\TopicTriple{Projective action}{def:projective}{lem:projective-chief}{sec:prescribed-scalars}
\Topic{Propagation along links}{lem:root-propagation}

\SubjectLetter{Q}
\Topic{Quadratic weight}{eq:inherited-width}
\TopicPair{Quasipolynomial bound}{sec:polynomial-and-quasipolynomial-bounds}{sec:external-strings}
\TopicPair{Quasipolynomial degree dependence}{eq:main-bound}{proof:main}
\TopicPair{Quotient algorithms}{prop:quotient-algorithms}{tab:quotient-inputs}

\SubjectLetter{R}
\TopicPair{Radical layer}{def:radical-layer}{prop:lift-layer}
\TopicPair{Radical lifting}{sec:one-radical-layer}{prop:lift-layer}
\Topic{Rational coordinates}{lem:rational-refinement}
\TopicPair{Rational lines}{def:rational-lines}{cor:rational-fourth}
\Topic{Recurrence, faithful actions}{prop:faithful}
\Topic{Recursion, dimension and letters}{lem:restriction-count}
\Topic{Relaxed table entry}{def:relaxed-entry}
\TopicPair{Request, number and length}{def:dialogue}{prop:localization}
\TopicPair{Restart after a restriction}{prop:block-restart}{fig:restriction}
\TopicPair{Restriction of labels}{def:restriction}{prop:normalized-restriction}
\TopicPair{Retained set}{eq:alternating-letters}{sec:the-retained-set-estimate}
\Topic{Retained socle}{lem:retained-socle}
\Topic{Right action}{sec:orbits-and-transporters}
\TopicPair{Root map}{def:root-tables}{lem:root-propagation}
\TopicPair{Root stabilizer}{lem:root-trial}{eq:root-cosets}
\Topic{Row pairing}{lem:row-pairings}

\SubjectLetter{S}
\TopicPair{Scalar character}{def:scalar-query}{prop:prescribed-character}
\TopicPair{Scalar comparison}{def:scalar-input}{thm:scalar}
\TopicTriple{Scalar recovery}{lem:line-vector}{eq:fourth-contraction}{eq:first-scalar}
\Topic{Schur cover}{lem:rational-lifts}
\Topic{Search from decisions}{lem:degree-recovery}
\Topic{Section of a group}{lem:presentations-section}
\Topic{Semilinear motion}{prop:motion}
\Topic{Semisimple comparison}{prop:semisimple-comparison}
\Topic{Shared endpoint}{fig:shared-endpoint}
\Topic{Short tests on two sets of positions}{eq:two-movements}
\TopicPair{Short wreath request}{def:short-wreath}{prop:short-tables}
\Topic{Simple quotient rank}{def:ss-rank}
\Topic{Simple slots}{prop:simple-slots}
\TopicPair{Single subspace}{def:subspace-task}{prop:sharp-span}
\TopicPair{Single-exponential bound}{prop:sharp-span}{proof:linear}
\TopicPair{Small permutation action}{lem:cyclic-split}{eq:linear-image-degree}
\TopicPair{Small simple sections}{def:small-sections}{prop:small-terminal}
\Topic{Solvable supplement}{prop:linear-index}
\TopicPair{Solvable transport}{prop:solvable-transport}{prop:exact-batches}
\TopicPair{Source, size estimate}{prop:active-weight}{cor:source-price}
\Topic{Specht module}{eq:polytabloid}
\Topic{Special linear group, dual orbit}{prop:rational-linear}
\TopicPair{Square-root cut}{lem:faithful-cut}{lem:candidates}
\Topic{Squared dimensions}{prop:row-squares}
\Topic{Stabilizer, pointwise}{lem:presentations-sift}
\TopicTriple{String isomorphism}{lem:string-recovery}{cor:explicit-transport}{sec:external-strings}
\TopicPair{String on a Cartesian square}{lem:small-domain}{fig:square-actions}
\Topic{Subfield reduction}{prop:subfield-reduction}
\TopicPair{Subspace transport, list}{lem:tuple-units}{thm:common-unit}
\TopicPair{Support, short}{def:positions}{prop:short-support}
\Topic{Symplectic groups, tensor powers}{prop:rational-symplectic}
\TopicPair{Synchronization}{def:sync-budget}{prop:synchronization}

\SubjectLetter{T}
\TopicTriple{Table, compatible}{def:presentations-table}{prop:short-tables}{cor:explicit-transport}
\Topic{Tabloid}{def:tabloid}
\TopicPair{Tensor coordinates}{lem:chief-tensor}{prop:simple-slots}
\Topic{Ternary closure}{sec:ternary-closure}
\Topic{Test subgroup of a marked row}{def:moving-marks}
\Topic{Three-cycle presentation}{eq:three-presentation}
\Topic{Timeline of results}{note:timeline}
\Topic{Transfer to graphs}{thm:transfer}
\Topic{Translation after projection}{eq:separate}
\TopicPair{Transporter, full coset}{eq:transporter}{lem:presentations-solution-coset}
\Topic{Tree of visits}{lem:tree}
\Topic{Two projections of a request}{eq:split-wreath}
\Topic{Two representations}{prop:two-change}
\TopicPair{Two-unit problem}{def:two-units}{thm:two-units}

\SubjectLetter{U}
\Topic{Uniformity}{sec:xp-and-fpt}
\TopicPair{Unit, common}{prop:unit-test}{thm:common-unit}
\Topic{Unitary groups, dual square}{prop:rational-symplectic}

\SubjectLetter{V}
\TopicPair{Vector transport}{def:relative-vector}{prop:relative-affine}
\Topic{Visits and path charges}{eq:path-charge}

\SubjectLetter{W}
\TopicPair{Weight of linear positions}{eq:linear-weight}{eq:source-price}
\Topic{Weight of mixed positions}{def:position-weight}
\TopicTriple{Witness, graph}{sec:problems-and-witnesses}{prop:flags}{ex:petersen-output}
\Topic{Wreath product}{prop:one-wreath}

\SubjectLetter{X}
\Topic{XP and FPT}{sec:xp-and-fpt}
\end{multicols}
\endgroup
  \fi
\fi
\end{document}